\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{lmodern}
\usepackage{mathrsfs}
\usepackage[T1]{fontenc}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage{longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\E}{\mathbb{E}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\SU}{\mathrm{SU}}

\newcommand{\T}{\mathbb{T}}
\newcommand{\cA}{\mathcal{A}}

\newcommand{\cV}{\mathcal{V}}
\newcommand{\fg}{\mathfrak{g}}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Pro}{\mathbb{P}}
\newcommand{\pref}[1]{Proposition~\ref{#1}}
\newcommand{\tref}[1]{Theorem~\ref{#1}}
\allowdisplaybreaks

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\lref}[1]{Lemma~\ref{#1}}
\newcommand{\cref}[1]{Corollary~\ref{#1}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Pf}{\operatorname{Pf}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\Free}{\mathrm{free}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ang}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\hv}{h^{\vee}}
\newcommand{\KC}{K_{\C}}
\AtBeginDocument{\let\matterlabel\label}
\newcommand{\matlabel}[1]{\begingroup\let\label\matterlabel#1\endgroup}

\title{Block averaging of gauge fields}
\author{Stephen Robbins}
\date{}

\begin{document}
\maketitle
\begingroup\renewcommand{\thefootnote}{}\footnotetext{\emph{Use of AI.} I had an idea about averaging. AI developed it: Claude, ChatGPT and some Gemini. AI wrote the proofs and checked them. I understand parts of them. No human has checked them in full. Some details may be wrong. Lean proofs are in progress. Help is welcome. The other papers are at \url{https://github.com/Stephen-Robbins/math}.}\endgroup
\begin{abstract}
Take a lattice gauge field in four dimensions with a compact, simply connected group, and average it over blocks again and again. As long as its strength is large, the averaged field has a local action, uniformly in the number of steps and in the field outside a box. The proof rests on one estimate: a field on the boundary of a cube of side $n$ with energy $P$ extends to the inside with energy at most $C\min\{nP,(nP)^{3/4}\}$. The theorem holds also with massless fermions in a real representation of index $2\le T_K<\frac{11}2h^\vee$, for which an exact symmetry forbids a mass, and under similar conditions for several forces on the same matter. On a torus the continuum limit is the same for a large class of lattice theories.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

A lattice gauge field attaches an element of a compact group $G$ to each edge of $\Z^4$ or of a discrete torus. At a large strength $\beta$ it is smooth at the scale of one edge and fluctuates more and more at larger scales. To follow it, average the field over blocks of side three, with a little noise, and repeat. This gives a Markov chain
\[
 X_0\to X_1\to X_2\to\cdots
\]
from fine to coarse fields. We prove that the law of $X_i$ is again close to a lattice gauge theory, with a smaller strength $b_i$, as long as $b_i$ is large. The estimates are uniform in the number of steps and in the field outside a box. Five companion papers rest on this theorem.
\begin{itemize}[nosep]
\item \emph{Uniqueness on tori}~\cite{One}. On a torus of fixed size the continuum limit of lattice Yang--Mills theory is the same for a large class of actions, up to one unit of length for each simple factor. On $\R^4$, for a simply connected simple group and Wilson's action, there are limits along subsequences. They are Wightman theories, and for each phase one system of conditional identities describes them.
\item \emph{One massless gluino}~\cite{Gluino}. For every simply connected simple group the theory exists on $\R^4$, as a limit along subsequences. Each limit has at least $h^\vee$ vacua, and up to a null set every vacuum has unbroken supersymmetry and a mass gap. The argument for the gap is due to Kai Xu~\cite{Xu}.
\item \emph{Massless quarks}~\cite{Quarks}. For every simply connected simple group and massless quarks in a real representation without fixed vectors, of index $2\le T_K<\frac{11}2h^\vee$, the theory has one limit in every box and limits on $\R^4$ along subsequences. If the quarks have at least three Weyl pieces, up to a null set no vacuum has a mass gap.
\item \emph{Left-handed matter}~\cite{Chiral}. On tori, gauge theories with left-handed Weyl fields have one continuum limit if the anomalies cancel, the theory is asymptotically free and an exact symmetry forbids a mass. Examples are $\SU(5)$ with three families $\bar5\oplus10$, and the quarks and leptons with the strong and weak forces.
\item \emph{Round spheres}~\cite{Spheres}. On $\R\times S^3_R$ there is one limit for every radius $R$. The states made by local fields have one vacuum and a gap $m(R)>0$, and $R\,m(R)\to4$ as $R\to0$.
\end{itemize}

\subsection{The theorem}

Let $G$ be compact, connected, simply connected and simple. The size of a field at a unit square $p$ is the \emph{chord} $d_p=|1-X_p|$, where $X_p$ is the product of the four links around $p$. A law is \emph{free on} a box if its conditional laws inside, given the links outside, are those of the lattice action. Here the box embeds in the lattice. Outside it the field may be anything, and we call the field there the \emph{exterior}.

\begin{theorem}\label{thm:links}
Let the lattice action belong to the class of Definition~\ref{def:class}, for example Wilson's action, at the strength $\beta$. There are constants $B,C<\infty$, $c>0$ and $\theta<1$, which do not depend on $\beta$, and strengths $b_0,b_1,\dots$ with
\[
 b_{i+1}=b_i-s\log3+O(\theta^i+1/b_i),\qquad s>0\ \text{given by \eqref{eq:rate}},
\]
such that the following holds at every level $i$ with $b_0,\dots,b_i\ge B$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{Rough places are rare, whatever is outside.} For each $y>0$ there are $R(y)<\infty$ and $\gamma(y)>0$, which do not depend on $i$ and $\beta$. If $X_0$ is free on the cube of side $3^iR$ about a point and $R\ge R(y)$, then a square of $X_i$ near the centre has a chord above $y$ with probability at most $e^{-\gamma(y)b_i}$, for every exterior.
\item \emph{The exterior is forgotten.} Let $X_i$ have small chords in a cube, over which $X_0$ is free. Given $X_i$, the law of the finer fields over a set of diameter at most $b_i^C$ in this cube, at distance $x\in[C,b_i]$ from its boundary, depends on the exterior by at most $Cb_i^Ce^{-cx}$ in total variation.
\item \emph{The action is local.} On fields with small chords the density of $X_i$ is, up to a constant for each site, $\exp\{-b_iS_i+\sum_xu_{i,x}\}$. The smooth action $S_i$ is gauge invariant, local up to exponential tails, and within $C(\theta^i+1/b_i)$ of one action that does not depend on the initial one. The terms $u_{i,x}$ are gauge invariant, of size at most $Ce^{-cb_i}$, and depend on the links at distance $L\le b_i$ from $x$ by at most $e^{-cb_i-cL}$.
\end{enumerate}
\end{theorem}

Part (a) is contained in \pref{prop:exterior}, part (b) in \pref{prop:rows} and in statement \textup{(W)} of Subsection~\ref{ind:list}, and part (c) in \pref{prop:smooth}. The same holds for products of groups with one strength for each factor, as long as the ratios of the strengths stay bounded (\tref{sev:props}). It also holds if the density is multiplied by $e^{-c_iW/2}$ in step $i$ with bounded numbers $c_i$, as long as the strengths still fall at least linearly (\pref{fw:mchain}).

\subsection{The same with matter}

Let $K$ be a real orthogonal representation of $G$ without invariant vectors. Its index $T_K$ is normalized so that the adjoint representation has $T_K=\hv$, the dual Coxeter number, and $m$ flavours of quarks of $\SU(N)$ have $T_K=m$. Couple the links to one Majorana field $\lambda$ in $K$ with Neuberger's operator, which reads a filled copy of the link field (Section~\ref{S:setting}), and average both fields.

\begin{theorem}\label{thm:matter}
Let $2\le T_K<\frac{11}2\hv$ and start from Wilson's action at the strength $\beta$. There are strengths with
\[
 b_{i+1}=b_i-\Big(1-\frac{2T_K}{11\hv}\Big)s\log3+O(\theta^i+1/b_i)
\]
such that the following holds at every level $i$ with $b_0,\dots,b_i\ge B$, on the tori admitted in \pref{P:flow}.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item \emph{The action is local.} On fields $Y$ with small chords the density is $p_i(Y)\exp\{-\frac12\lambda^{\mathsf T}CD_i(Y)\lambda-V_i(Y,\lambda)\}$ with $p_i>0$. The operator $D_i$ differs from the free one, with the transports of $Y$, by at most $C/b_i+Cv^{99/100}$ if the chords are at most $v$. The even polynomial $V_i$ starts with four legs and has norm at most $C/b_i$.
\item \emph{The symmetry forbids a mass.} At trivial links the mass in $D_i$ is bounded by the terms of $V_i$ with four and more legs, up to an error that is exponentially small in the side of the torus. So it is at most $C/b_i$, and without interaction it is zero in the limit of large sides.
\item \emph{Inserted fields scale.} A local field of weight $w$ inserted at a place is multiplied by $r^{-w}$ over a ratio $r$ of scales, up to small powers of $r$ and an admixture of fields of higher weight, as in \tref{mat:insertions}.
\end{enumerate}
\end{theorem}

Parts (a) and (b) are contained in \pref{P:flow}, and the full list is \tref{fw:main}.

\subsection{Two starts, one theory}\label{ss:onetheory}

In a box the continuum limit does not depend on the lattice action, the filling or the fermion operator. Measure lengths such that the lattice has $\ell=p\,3^i$ links per unit, with $p$ fixed. Let $Z(x)$ be the partition function on the torus with sides $x_\mu\in\Z[1/3]$ and with a choice of signs for the fermions, and let $Q$ be the unit cube with four minus signs. Write $|x|$ for the volume and $\delta_K$ for the number by which the strength falls in one step, $\delta_K=(1-\frac{2T_K}{11\hv})s\log3$.

\begin{theorem}\label{thm:one}
Let $2\le T_K<\frac{11}2\hv$. A start is an action $\beta A$ for the links, a law for the filling and an operator for the fermions, as in Definition~\ref{st:class}. For each start there is a continuous increasing length $L(\beta)$ with
\[
 \log L(\beta)=\frac{\log3}{\delta_K}\,\beta+O(\log\beta)
\]
such that the following holds as $\beta\to\infty$ and $\ell/L(\beta)\to c\in(0,\infty)$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item For every torus $x$ the number $Z(x)/Z(Q)^{|x|}$ converges. The limit is the same for all starts and continuous in $c$. It is positive if $x$ has at least one minus sign.
\item After one invertible linear change of the local fields for each start and each $\beta$, which preserves the filtration by weight and the exact symmetries, the correlations of these fields at separate points converge on all tori with a minus sign. The limits are the same for all starts.
\end{enumerate}
\end{theorem}

This is \tref{st:length}, with more detail in \tref{st:theorem}. It applies to one gluino and to $m$ flavours of massless quarks in the range of $T_K$ (\cref{st:examples}).

The size of a box can be read off from two partition functions. In
\[
 g=\log Z(Q)-\tfrac1{81}\log Z(3Q)
\]
everything proportional to the volume cancels. Average until $V$ sites are left, at the strength $b$. After fixing the gauge there are $3(V-1)$ links with a quadratic cost and four holonomies with a quartic one. So $Z$ is of the order $b^{-(3V-1)\dim G/2}$, up to a logarithm for $\SU(2)$ and a factor exponential in the volume. In $g$ the part $3V$ cancels and the $-1$ remains. Hence $g=\frac{40}{81}\dim G\,\log b+\cdots$, and $g$ fixes the size.

Now join two starts by a path and move the strength along it such that $g$ stays constant. A local change of the action is a sum over cells of invariant fields. Up to weight four there are, besides numbers, only the squared curvature and terms that integrate to zero by parts. The same term $-1$ shows that $g$ sees the squared curvature. So its coefficient has to vanish, up to small errors, and each cell carries a field of weight at least five. With $\ell$ links per unit a cell contributes $\ell^{-5}$ up to a small power. There are of the order $\ell^4$ cells. The change of a correlation is at most $\ell^{-1}$ up to a small power, and this can be summed over $\ell=p\,3^i$.

\subsection{Several forces on the same matter}\label{ss:forces}

Let $G=\prod_aG_a$ be a product of simple groups, and let the matter carry charges of several factors at once. Each factor has its own strength $B_a$, which falls by its own amount $d_a$ in one step. Split $K$ into its real isotypic parts $K_\alpha$, and let $T_{a\alpha}$ be the index of $K_\alpha$ under $G_a$. These are integers. The averaging theorem and the theorem on inserted fields hold under two conditions (\tref{sf:flow}). The first is $2\sum_\alpha T_{a\alpha}<11\hv_a$ for every $a$, so every strength falls. The second says that no coordinate vector $e_\alpha$ is an integer combination of the rows of $T$. It holds exactly when the symmetries that survive on the lattice forbid every mass. For one factor it says $T_K\ge2$. For $m$ copies of quarks in the product of the defining representations of $\SU(3)$ and $\SU(2)$ the two conditions say $m=2$ or $m=3$.

In a box there is again one theory for all starts (\tref{sf:box}). It is labelled by the strengths $B_a$ on one lattice. The numbers $B_a/d_a$ may differ from each other by any fixed amounts if they are large enough. In the first order of the drift these differences are the logarithms, to the base $3$, of the ratios of the scales of the forces. Two cubes give one number, and $n$ strengths need $n$ numbers. They come from the correlation of the squared curvatures $\abs{F_a}^2$ and $\abs{F_c}^2$ at two points. For free fields it vanishes for $a\ne c$, so it separates the strengths also when they fall together. The two numbers $g$ at two sizes then keep all strengths in their range. If the strengths are off by factors $y_a$, both
\[
 \sum_a\dim G_a\log y_a\qquad\text{and}\qquad\sum_a\dim G_a\log\frac{y_a+\frac14}{1+\frac14}
\]
are small. The function $v\mapsto\log(e^v+\frac14)$ is strictly convex, so every $y_a$ is close to one.

\subsection{Why the outside does not matter}\label{ss:principle}

The proof extends an argument for fields of least energy. Let $W(U|Q)=\sum_{p\subset Q}d_p(U)^2$ be the energy in a cube $Q$, and let $Q_t$ be the cube of side $2t$ about $0$.

\begin{proposition}\label{prop:minimal}
Let $U$ have the least energy in $Q_R$ among all fields with the same links outside $Q_R$ and on its boundary. Then
\[
 W(U|Q_r)\le C\,(r/R)^{c}\qquad(1\le r\le R/2),
\]
with constants $C,c>0$ that depend on $G$ only, and not on the links on the boundary.
\end{proposition}
\begin{proof}
Put $e(t)=W(U|Q_t)$, and let $P_t$ be the energy on the boundary of $Q_t$. Squares in the boundary of $Q_t$ are not in $Q_{t-1}$, so $P_t\le e(t)-e(t-1)$. Replace $U$ inside $Q_t$ by the filling of \pref{prop:filling}. Only squares in $Q_t$ change, and $U$ is minimal. Hence
\[
 e(t)\le C\min\{tP_t,(tP_t)^{3/4}\},\qquad P_t\le e(t)-e(t-1)\qquad(1\le t\le R).
\]
The bound with the exponent $\frac34$ gives $e(t-1)\le e(t)\{1-c\,e(t)^{1/3}/t\}$. So as long as $e(t-1)>0$
\[
 e(t-1)^{-1/3}\ge e(t)^{-1/3}+\frac ct .
\]
If $e(t-1)=0$ for some $t>R/2$ there is nothing to prove. Otherwise add this over $R/2<t\le R$ and drop the term $e(R)^{-1/3}>0$. So $e(\lceil R/2\rceil)\le C$, however large $e(R)$ is. From there on use the linear bound. It gives $e(t-1)\le(1-c/t)\,e(t)$, and the product of these factors over $r<t\le\lceil R/2\rceil$ is at most $C(r/R)^c$.
\end{proof}

The energy on the boundary may be of the order $R^3$, and almost nothing of it is left in the middle. This is due to the exponent below one, which comes from a count. Let $nP\ge1$. Keep the boundary field in a collar of width $H$, at a cost of the order $HP$. Beyond the collar let the field be one, and join the two along a mesh of $(n/H)^3$ cells of side $H$. Since $\pi_1(G)=\pi_2(G)=0$, each cell can be filled, and in four dimensions a cell costs a constant at every size $H$. For $H=n(nP)^{-1/4}$ the two costs $HP$ and $(n/H)^3$ are both equal to $(nP)^{3/4}$. In five dimensions the cost of a cell grows with $H$, and the bound is false. It is also false for the circle group, where the cells cannot all be filled. A monopole line that enters a cube has to leave it, and it costs energy along its whole length.

\subsection{The proof in outline}

\emph{Step 1: histories instead of fields.} The density $p_i$ of $X_i$ is an integral over all histories $X_0\to\dots\to X_i$. The cost of the cheapest history that ends in $Y$ takes the place of the energy of $Y$. A history can be changed inside a cube at a cost that is seen only near the cut, with constants that do not depend on the number of levels (\lref{ind:join}). So $-b_i^{-1}\log p_i$ obeys the comparison that minimal fields obey, up to a small error (\pref{ind:charge}).

\emph{Step 2: every exterior.} Run the proof of \pref{prop:minimal} with this comparison. A chord above $y$ in the middle of a large free cube could be removed at a gain of the order $b_i$, so its probability is at most $e^{-\gamma(y)b_i}$. This is Theorem~\ref{thm:links}(a).

\emph{Step 3: forgetting.} Over a place where $X_i$ has small chords the finer fields are close to the cheapest history, except on an event of probability $e^{-cb_i}$, and close to it the cost is uniformly convex. Under a convex cost correlations decay exponentially. A difference between two exteriors gets further only across rough places, and these are rare by Step 2. This is Theorem~\ref{thm:links}(b).

\emph{Step 4: the local action.} Integrate one step over the fields near the cheapest one. The logarithm of the result is $-b_{i+1}S_{i+1}$, plus the mean of the old terms $\sum_xu_{i,x}$, plus the logarithm of the probability that no rough place interferes. By Step 3 each new term depends very little on distant links. One step of averaging puts $3^4$ old terms on one new site. Gauge invariance makes each of them of second order in the curvature, which gains $3^{-4}$ up to a small power (\pref{ind:transport}). So the sum stays of the size $e^{-cb_i}$.

\emph{Step 5: the strength.} The coefficient of $\frac12|F|^2$ in the action is $b_i$. One step changes it by a number that comes from the determinant of the fluctuations. Its value $-s\log3$ is computed on a constant field (\lref{ind:drift}).

Each step uses the others at the levels below, and none returns a constant that is worse than the one it took in. So one induction on the level proves everything. Its list of statements is in Subsection~\ref{ind:list}.

\emph{With matter.} The density of the links can now vanish, because the fermion operator has a kernel on fields with an index. So it has no conditional laws of the kind used above. We divide it by a positive comparison law of the links alone. Steps 1 to 5 apply to that law, and the quotient is bounded from above. What is left is a sum over collections of rough places, each with a small price. The mass is excluded by the symmetry $\lambda\mapsto e^{i(\pi/T_K)\gamma_5}\lambda$, in the form that averaging gives it. It multiplies a mass by a number different from one, so the only mass is the one that the interaction makes, of the order $1/b_i$. This uses $T_K\ge2$, since for $T_K=1$ the number is one. An inserted field is treated as one more factor of the density, and the sum over rough places carries it along.

\subsection{Relation to earlier work}

The use of block variables goes back to Kadanoff~\cite{Kadanoff}, and the evolution of effective interactions under changes of scale to Wilson~\cite{WilsonRG}. For gauge fields Ba{\l}aban~\cite{Balaban} developed Wilson's block averaging~\cite{WilsonLattice} into a scheme with background fields, gauge fixing in blocks and separate estimates for small and large fields. Yang--Mills theory in four dimensions was first constructed by OpenAI~\cite{OpenAIlong}. An exposition of the proof is maintained by Armstrong in collaboration with a project of Hairer~\cite{OpenAI}. Our steps for small fields and those of~\cite{OpenAI} are variants of each other. The proofs part at the rough fields. In~\cite[Definition~5.2]{OpenAI} the density contains a sum over covers of the rough sites by disjoint supports, and the group need not be simply connected. Here the estimate on conditional laws takes the place of this sum. A cluster expansion~\cite{KP} is still used in the integral over the small fluctuations of one step, and in the second part.

Hardt, Kinderlehrer and Lin~\cite{HKL} bound the interior energy of minimizing maps independently of the boundary data, in particular for maps into $S^2$. Their proof uses an extension by projection~\cite{HKL86,HKL}. For extensions to more general targets see Hardt and Lin~\cite{HL}, and for interpolation between nearby maps see Luckhaus~\cite{Luckhaus}. Uhlenbeck~\cite{Uhlenbeck} gives local Coulomb gauges under a small-curvature hypothesis. Petrache and Rivi\`ere~\cite{PR} extend maps and apply the estimates to construct global gauges. The use of conditional laws follows the theory of Gibbs measures, in particular~\cite{DS,Kozlov,Sullivan}.

The relation for a lattice operator with a chiral symmetry is due to Ginsparg and Wilson~\cite{GW}, and the exact symmetry to L\"uscher~\cite{Luscher}. The overlap charge goes back to Narayanan and Neuberger~\cite{NN}. Neuberger~\cite{Neuberger} gave the operator used here, and Hern\'andez, Jansen and L\"uscher~\cite{HJL} proved its locality for sufficiently smooth gauge fields. Hasenfratz, Laliena and Niedermayer~\cite{HLN} proved an index theorem for the fixed-point operator. For chiral identities with interacting fermions and for symmetry relations under blocking see~\cite{IgarashiSoUkita,BergnerBP}. Hasenfratz~\cite{Hasenfratz} proved the absence of additive quark mass renormalization for fixed-point QCD.

For the links alone the independence of the start is proved in~\cite{One} by matching strengths along paths of lattice laws. That a strength can be defined by the size of a box, and followed through a change of this size, is the idea of the finite-size method of L\"uscher, Weisz and Wolff~\cite{LWW}. The role of the constant fields on a small torus is known from~\cite{LuscherTorus}.

\subsection{Organization}

Part I treats the links alone. Section~\ref{sec:filling} proves the filling, Sections~\ref{sec:indA} to~\ref{sec:indP} contain the induction for a simple group, and Sections~\ref{sec:several} and~\ref{sec:chain} treat several factors and steps that change the strength. Part II adds the fermions: the exact symmetry and the index in Sections~\ref{S:proof-chiral} and~\ref{S:proof-index}, then the flow and the inserted fields. Part III compares two starts. Part IV treats several forces.

\part{The links alone}
\section{Setting}\label{sec:setting}

\subsection{Groups, lattices and fields}\label{ss:lattice}

$\widetilde G=\prod_{a=1}^kG_a$ is a product of compact, connected, simply connected, simple Lie groups. Write
$\fg=\bigoplus_a\fg_a$ for its Lie algebra and $Z$ for its centre. Up to Section~\ref{sec:indP} there is one factor, $k=1$, and we write
$G$ for $\widetilde G$. Section~\ref{sec:several} treats several factors.

Fix a faithful unitary representation $\pi$ of each $G_a$, of dimension $d_\pi$. Group elements are read as
matrices, with the norm $|M|^2=\Tr M^*M/d_\pi$. On $\fg_a$ put $|T|^2=-\Tr\pi_*(T)^2/d_\pi$. Let $T_\nu$ be an
orthonormal basis of $\fg_a$ in this norm. The number $C_a=\sum_\nu|[H,T_\nu]|^2$ is the same for all unit vectors
$H\in\fg_a$. Put
\begin{equation}\label{eq:rate}
 s_a=\frac{11\,C_a}{24\pi^2}.
\end{equation}
For $\SU(2)$ in the defining representation $s=11/(3\pi^2)$. If $G$ is simple we write $s$ for $s_1$.

A \emph{lattice} is $\Z^4$ or a torus $\prod_\mu\Z/N_\mu\Z$ with $N_\mu\ge2$. We write $N=(N_1,\dots,N_4)$ for the
sides and $|N|=\prod_\mu N_\mu$. A \emph{field} $U$ gives an element $U_e$ of the group to each directed edge $e$, with
$U_{\bar e}=U_e^{-1}$ on the reversed edge. Edges are also called \emph{links} and unit squares \emph{faces}. $U_p$ is the product of the four links
around the face $p$. A \emph{gauge transformation} $g$ gives a group element to each site and acts by
$U^g_{xy}=g_xU_{xy}g_y^{-1}$. $\dd U$ is the product of the normalized Haar measures. The \emph{chord} of a face and the
\emph{energy} of a field are
\begin{equation}\label{eq:chord}
 d_p(U)=|1-U_p|,\qquad W(U)=\sum_pd_p(U)^2,\qquad W_x=\tfrac14\sum_{p\ni x}d_p(U)^2 .
\end{equation}
For several factors $W^a$ is formed with the component of $U$ in $G_a$.
\emph{Wilson's weight} at the strength $\beta>0$ is $e^{-\beta W(U)/2}$.

\subsection{The class of lattice actions}\label{ss:class}

\begin{definition}\label{def:class}
A weight $w=e^{-\beta A_w}$ on fields with values in $\widetilde G$, with $A_w=\sum_xa_x$, belongs to the class $\cA$ if $a_x$ is
real, gauge invariant, reads links within a fixed distance of $x$, is carried along by all symmetries of the lattice, and if there are
constants $0<c\le C$ with the following two properties for all $\beta\ge1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $c\sum_{p\ni x}d_p^2-C/\beta\le a_x\le C\sum_{p\,\text{near}\,x}d_p^2+C/\beta$.
\item Where the chords near $x$ are below $c$, $a_x$ extends to a bounded analytic function of the links, smooth in $\beta^{-1}$.
Everywhere the derivatives of order $n\ge1$ of $\beta a_x$ are at most $C_n\beta^n$, with constants $C_n$ that depend on the order. Terms of size $e^{-c\beta}$ that do not
extend analytically are allowed.
\end{enumerate}
The \emph{kinetic numbers} $\kappa_a>0$ of $w$ are the coefficients of $\frac12|F_a|^2$ in the quadratic part of $A_w$ on slowly varying
fields. Put $\beta_a=\kappa_a\beta$.
\end{definition}

Wilson's weight is in $\cA$ with $\kappa_a=1$.

\subsection{Twists}\label{ss:tori}

Let $\omega\in H^2(\T^4;Z)\cong Z^6$. The \emph{torus with the twist} $\omega$ has the fields on $\Z^4$ that are periodic up to gauge
transformations with the obstruction $\omega$. Equivalently one multiplies the face products by central elements that represent $\omega$.
For $\omega=1$ the torus is \emph{untwisted}.

\subsection{Averaging}\label{ss:averaging}

One step of averaging takes a field $X$ on a lattice to a random field $Y$ on a lattice three times coarser. Let $e$ be a coarse edge between the
cells of $3^4$ sites about its two ends. For an offset $o\in\{-1,0,1\}^4$ and an order $\varpi$ of the axes the word $W_{e,o,\varpi}(X)$ is the product of the links on
the path that runs in the first cell to the offset $o$, makes three links in the direction of $e$, and runs back in the second cell. Put
\begin{equation}\label{eq:kernel}
 k_b(Y|X)=\prod_e\frac{e^{-bE_e(X,Y_e)}}{\int e^{-bE_e(X,v)}\dd v},\qquad
 f_e(X,v)=\tfrac{\mathsf a}2\operatorname{avg}_{o,\varpi}|v-W_{e,o,\varpi}(X)|^2,\qquad E_e=f_e-\min_v f_e(X,v),
\end{equation}
with a fixed number $\mathsf a>0$. So $Y_e$ is the average of the words, up to noise of size $b^{-1/2}$. The path averages follow Ba{\l}aban~\cite{Balaban}. For a normalized exponential kernel coupling a coarse link to an average of fine transports see~\cite{DeGrand}. For a few statements we use the same step with the width five in place of three.

Where $X$ is rough the average is a bad summary of $X$. There we change the kernel. The \emph{healed} kernel $\widehat k_b$ first replaces every isolated region with a chord above a
fixed $\delta>0$ by a random filling of low energy, and then averages. Its properties are listed in \pref{prop:healed}. A \emph{run} is the Markov chain
\begin{equation}\label{eq:run}
 X_0\to X_1\to X_2\to\cdots,\qquad X_{i+1}\sim\widehat k_{b_i}(\,\cdot\,|X_i),
\end{equation}
where $X_0$ has the lattice law and $X_i$ lives on the grid of spacing $a_i=3^i$. The strengths $b_i$ are read from the smooth part of the law of $X_i$,
\pref{prop:smooth}, and $b_0=\beta$ for Wilson's weight. They obey
\begin{equation}\label{eq:clock}
 b_{i+1}=b_i-s\log3+O(\theta^i+1/b_i),\qquad \theta<1 .
\end{equation}
The run stops at the last level $j_*=j_*(\beta)$ with $b_{j_*}\ge B$, where $B$ is a large fixed number.

\section{The averaging step for links}\label{sec:outline}

This section has the detailed statements behind \tref{thm:links}. Up to the last subsection $G$ is simple and simply connected.

Statements for every exterior hold for all laws that are free on the box in question.

\subsection{A wild boundary has a cheap filling}

\begin{proposition}[Filling]\label{prop:filling}
There is a constant $C$ with the following property. Let $Q$ be a cube of side $n\ge1$ in $\Z^4$, and let $U$ be a field on the links of $\partial Q$ with the energy $P=\sum_{p\subset\partial Q}d_p^2$. Then $U$ extends to a field on the links of $Q$, and to a field on the links outside $Q$ that equals one at distance more than $n/4$ from $Q$, each with energy at most
\begin{equation}\label{eq:fill}
 C\min\{\,nP,\ (nP)^{3/4}\,\}.
\end{equation}
\end{proposition}

The energy of $\partial Q$ can be of the order $n^3$. The filling then has energy of the order $n^3$ as well, while a rough field inside could cost $n^4$. The bound fails for every group with $\pi_1(G)\ne0$. The proof and the examples where it fails are in Section~\ref{sec:filling}.

\subsection{One bound for every exterior}

The scheme of averaging, with its separation of small and large fields, is Ba{\l}aban's~\cite{Balaban}. Gaw\k{e}dzki and Kupiainen~\cite[(2.6)]{GK} fix the block average. Here we use a soft constraint, as in the gauge-field blocking of~\cite{DeGrand}.

\begin{proposition}[The healed kernel]\label{prop:healed}
Let $\delta>0$ be small. There is a family of kernels $\widehat k_b(Y|X)$, $b\ge1$, with these properties. They are positive, continuous probability kernels of fixed finite range. In all factors that see no chord above $\delta/2$ they equal $k_b$ of \eqref{eq:kernel}. They commute with gauge transformations and with the symmetries of the lattice. $|\partial_X^m\partial_Y^n\log\widehat k_b|\le C_{m,n}(1+b)^{m+n}$, and at most $Cb$ for $m+n=1$. $\widehat k_b\ge e^{-Cb}$ for each coarse edge. If the chords above $\delta$ in a fixed cube around a site are surrounded by a shell of small energy, $\widehat k_b$ replaces them by a random filling of small energy before it averages, except with probability at most $Ce^{-cb}$.
\end{proposition}

\begin{proposition}[Every exterior]\label{prop:exterior}
Let $w\in\cA$. There are $B,C$ and functions $\gamma(y)>0$, $F(y)$, $R(y)$ of $y>0$ with the following properties at every level $i$ of the run with $b_i\ge B$, uniformly in $\beta$. Let $X_0$ be free on a cube of side $3^iR$ about a point, $R\ge C$, that embeds in the lattice, with any exterior, and let $X_i$ be the averaged field there. For every face $p$ of $X_i$ within distance $R/4$ of the centre and $2\le q<\infty$
\begin{equation}\label{eq:ext}
 \|d_p(X_i)\|_{L^q}\le C\big(R^{-2}+\sqrt{q/b_i}\,\big),
\end{equation}
and if $R\ge R(y)$, then $d_p(X_i)\ge y$ has the conditional probability at most $e^{-\gamma(y)b_i}$ given the links of $X_i$ outside the cube of radius $F(y)$ about $p$.
\end{proposition}

This is \pref{prop:minimal} for conditional laws. Conditions on conditional laws that are uniform in the exterior go back to Dobrushin and to Dobrushin and Shlosman~\cite{Dobrushin,DS}.

\begin{proposition}[Smooth part and strengths]\label{prop:smooth}
On fields with small chords the density of $X_i$ is, up to a constant for each site,
\begin{equation}\label{eq:smooth}
 \exp\Big\{-b_iS_i(X_i)+\sum_xu_{i,x}(X_i)\Big\},\qquad |u_{i,x}|\le Ce^{-cb_i},
\end{equation}
with $S_i$ a sum of gauge invariant terms that have bounded derivatives through any fixed order and whose dependence on links at distance $L$ is at most $Ce^{-cL}$. That of $u_{i,x}$ is at most $e^{-cb_i-cL}$ for $L\le b_i$ and $e^{-cb_i}(L/b_i)^{-cb_i}+e^{-cb_i^2}$ for $L\ge b_i$. The quadratic form of $S_i$ on faces lies between two constants. $S_i$ is within $C(\theta^i+1/b_i)$ of one action that does not depend on $w$. The strengths obey \eqref{eq:clock}. More precisely, for Wilson's weight and the kernel \eqref{eq:kernel} there are numbers $\delta_i,m_i$ and $\mathsf m$ that do not depend on $\beta$, with
\begin{equation}\label{eq:clock2}
 b_{i+1}=b_i+\delta_i+\frac{m_i}{b_i}+O(b_i^{-2}),\qquad \delta_i=-s\log3+O(\theta^i),\quad m_i=\mathsf m+O(\theta^i).
\end{equation}
\end{proposition}

\begin{proposition}[Forgetting]\label{prop:rows}
Let $b_i\ge B$, and let a band of width $g\in[C,b_i]$ separate an inner from an outer region. Let $X_i$ agree on the band with a field with small chords on a torus with $v$ sites that the band separates too. \textup{(a)} The logarithm of the ratio of the densities of the inner field for two outer fields changes by at most $Cb_ive^{-cg}$ when the inner field changes. \textup{(b)} Given $X_i$, the finer fields $X_0,\dots,X_{i-1}$ over a set of diameter at most $b_i^C$ inside the band, at distance at least $x\in[C,b_i]$ from both sides, forget the exterior up to $Cb_i^Ce^{-cx}$ in total variation. Both hold for every exterior, uniformly in the depth $i$.
\end{proposition}

Propositions~\ref{prop:exterior}, \ref{prop:smooth} and~\ref{prop:rows} are proved together by induction on the level. For spins with finitely many values, Kozlov and Sullivan~\cite{Kozlov,Sullivan} find a potential for positive continuous conditional laws, and~\cite{BCO} constructs one for block averages under strong mixing.
The integral over the small fluctuations of one step does use a cluster expansion~\cite{KP}, and bounds for covariances in convex laws~\cite{BL,HS}.

\subsection{Several factors}

For $\widetilde G=\prod_aG_a$ there is one strength $b_{a,i}$ for each factor. \pref{prop:filling} holds for $\widetilde G$. Propositions~\ref{prop:healed} to~\ref{prop:rows} hold with $b_i=\min_ab_{a,i}$ as long as the ratios of the strengths stay bounded. This is \tref{sev:props}. By \pref{sev:ratio} the ratios stay bounded along a run if the units of the factors are comparable at its start.

\subsection{The list behind the propositions}

The induction proves more than the four propositions. Its list of statements \textup{(S)} to \textup{(X)} is in Subsection~\ref{ind:list}, and \tref{ind:main} says that all of them hold at every level with $b_l\ge B_*$ for $l\le i$. \tref{sev:main} is the same for several factors. A proof that compares two runs, or explores hidden fields across a shell, uses this list and not only the propositions.

\section{Filling a cube}\label{sec:filling}

This section proves \pref{prop:filling}. The reason for the exponent is a count. Below $\partial Q$ we replace the field step by step by coarser ones. At the depth $H$ only its products along the edges of a mesh of spacing $H$ are left. This costs about $HP$, because each unit of depth costs about $P$. Then the field is turned off in one layer of $(n/H)^3$ cells of side $H$. In four dimensions a field of curvature $H^{-2}$ on a cell of side $H$ has the energy $H^4\cdot H^{-4}=1$, so this costs $(n/H)^3$. The two costs are equal for $H=n(nP)^{-1/4}$, and then both are $(nP)^{3/4}$. If $nP\le1$, one takes $H$ comparable to $n$ and turns the field off in a good gauge. Then the cost is $nP$.

In this section $G$ is any compact, connected and simply connected Lie group with a faithful unitary representation. So products of simple groups are included, and for them the proposition may be applied to each factor. $C$ and $c$ are positive constants that depend on $G$ and the representation only. They change from line to line. $|\cdot|_\infty$ is the maximum norm on $\R^4$. Distances between sets are taken in it. The norm of matrices is invariant under multiplication by unitary matrices, so for $g,h\in G$
\begin{equation}\label{eq:fil-chord}
 |1-gh|\le|1-g|+|1-h|,\qquad |1-hgh^{-1}|=|1-g|,\qquad |g-h|=|1-gh^{-1}|\le2 .
\end{equation}
If a closed path bounds a disc that is tiled by cells, then the product along it is a product of conjugates of the products around the tiles. So its chord is at most the sum of the chords of the tiles. No commutation is used.

\subsection{Three lemmas on one cell}\label{ss:fil-cell}

\begin{lemma}[Tree gauge]\label{lem:fil-tree}
Let $X$ be a finite, connected and simply connected complex of cells of dimension at most two. Let $U_{xy}\in G$ be given on its edges, with $U_{yx}=U_{xy}^{-1}$, and let $U_D$ be the product around the two-cell $D$. There are $g_x\in G$ at the vertices with $|1-g_xU_{xy}g_y^{-1}|\le C_X\sum_D|1-U_D|$ for all edges. $C_X$ depends only on the combinatorial type of $X$.
\end{lemma}

\begin{proof}
Choose a spanning tree with a root and let $g_x$ be the product along the tree from the root to $x$. Then $g_xU_{xy}g_y^{-1}$ is the product along a closed path from the root. Since $X$ is simply connected, this path is, up to backtracking, a product of conjugates of boundary paths of two-cells and their inverses. The number of factors depends on $X$ only. Use \eqref{eq:fil-chord}.
\end{proof}

\begin{lemma}[Extension of a gauge]\label{lem:fil-ext}
Let $k\in\{1,2,3\}$, $h\ge1$ and $c_0,K\ge1$. Let $R$ be a $k$-dimensional rectangle with integer sides in $[h/c_0,c_0h]$. Let $q$ map the sites of $\partial R$ to $G$ with $|q_x-q_y|\le\delta/h$ for neighbouring sites of $\partial R$ if $k\ge2$, and $|q_x-q_y|\le\delta$ for the two end points if $k=1$, where $\delta\le K$. Then $q$ extends to the sites of $R$ with $|q_x-q_y|\le C'\delta/h$ for neighbours, where $C'$ depends on $G,c_0,K$.
\end{lemma}

\begin{proof}
\emph{Small $\delta$.} For $k\ge2$ two sites of $\partial R$ at distance $\rho$ are joined in $\partial R$ by a path of length at most $C'\rho$, and $\rho\le C'h$. So all values lie within $C'\delta$ of one value $q_0$. If $\delta\le\delta_0$ with a small $\delta_0=\delta_0(G,c_0)$, then $\xi=\log(q_0^{-1}q)$ is defined, $|\xi|\le C'\delta$, and $\xi$ is Lipschitz on $\partial R$ with the constant $\ell=C'\delta/h$ for the distance of $\R^k$. The same holds for $k=1$. Extend each real component by $\xi^\nu(x)=\min_y(\xi^\nu(y)+\ell|x-y|)$, where $y$ runs over the sites of $\partial R$. Then $\xi$ stays Lipschitz with a constant $C'\delta/h$ and is at most $C'\delta$, and $q=q_0e^\xi$ is the extension.

\emph{$\delta\ge\delta_0$.} Now it is enough to have differences at most $C'/h$. Let $h_1=h_1(G,c_0,K)$ be large. If $h\le h_1$, every extension will do, since differences are at most $2$. Let $h>h_1$. Interpolate $q$ multilinearly on the unit cubes of $\partial R$. The values are within $C'/h$ of $G$ in the space of matrices. The nearest point projection $\varrho$ of a neighbourhood of $G$ onto $G$ is smooth, so $\varrho$ turns this into a Lipschitz map. Scale $R$ to $[-1,1]^k$. This gives a map $\varphi:\partial[-1,1]^k\to G$ with $\varphi=q$ at the sites and a Lipschitz constant $C'$. The set $\mathcal L$ of all maps $\partial[-1,1]^k\to G$ with this Lipschitz constant is compact in the maximum norm.

Every $\varphi\in\mathcal L$ extends continuously to $[-1,1]^k$, because $\pi_{k-1}(G)=0$ for $k-1=0,1,2$. For $k=1$ this says that $G$ is connected, for $k=2$ that it is simply connected, and $\pi_2(G)=0$ for every compact Lie group~\cite[Section~21]{Milnor}. It extends also to a Lipschitz map: put $\varphi(x/|x|_\infty)$ on $|x|_\infty\ge\frac12$ and a continuous extension, scaled by $\frac12$, on $|x|_\infty\le\frac12$. Mollify inside $|x|_\infty\le\frac34$ as a map to matrices, with an error below the width of the neighbourhood of $G$, and glue with a Lipschitz cut-off that changes in $\frac12\le|x|_\infty\le\frac34$. Then apply $\varrho$.

Let $\varphi_1,\dots,\varphi_M$ be a finite $\eta$-net of $\mathcal L$ with Lipschitz extensions $\Phi_1,\dots,\Phi_M$. For small $\eta=\eta(G)$ and $|\varphi-\varphi_i|\le\eta$ the map $\varrho(s\varphi+(1-s)\varphi_i)$, $0\le s\le1$, joins $\varphi_i$ to $\varphi$. Use it on $\frac12\le|x|_\infty\le1$ and $\Phi_i(2x)$ inside. So all $\varphi\in\mathcal L$ have extensions with one Lipschitz constant. Restrict to the sites of $R$.
\end{proof}

\begin{lemma}[Extension of a potential]\label{lem:fil-curl}
Let $R=\prod_{i\le m}[0,\ell_i]$ with $m\in\{2,3,4\}$ and integers $\ell_i\ge\ell>0$. Let $a$ be a function on the positively directed links of $\partial R$ with values in a normed space, $|a|\le\alpha$, and let $|(\operatorname{curl}a)_{ij}|\le\kappa$ on the unit faces of $\partial R$, where $(\operatorname{curl}a)_{ij}=\Delta_ia_j-\Delta_ja_i$ with forward differences $\Delta_i$. Then $a$ extends to the links of $R$ with $|a|\le 2^m\alpha$ and $|\operatorname{curl}a|\le2^m(\kappa+\alpha/\ell)$.
\end{lemma}

\begin{proof}
For a function $\varphi$ of the lattice points let $E_i\varphi$ be the linear interpolation in the direction $i$ between the values of $\varphi$ at $x_i=0$ and $x_i=\ell_i$. The $E_i$ commute, and $E_k$ commutes with $\Delta_i$ for $i\ne k$. Write $a_i$ for the components and give them any values inside $R$. Put
\[
 b_i=\Big[1-\prod_{k\ne i}(1-E_k)\Big]a_i=\sum_{\varnothing\ne S\subset\{k\ne i\}}(-1)^{|S|+1}\prod_{k\in S}E_k\,a_i .
\]
The sum reads $a_i$ only on links with some $x_k\in\{0,\ell_k\}$, $k\ne i$, that is, on $\partial R$. On such a link $(1-E_k)a_i=0$, so $b_i=a_i$ there. Clearly $|b_i|\le2^m\alpha$. Let $\mathsf R=\prod_{k\ne i,j}(1-E_k)$. Then $b_j=(1-\mathsf R)a_j+E_i\mathsf Ra_j$ and $b_i=(1-\mathsf R)a_i+E_j\mathsf Ra_i$. Hence
\[
 \Delta_ib_j-\Delta_jb_i=(1-\mathsf R)(\Delta_ia_j-\Delta_ja_i)+\Delta_iE_i\,\mathsf Ra_j-\Delta_jE_j\,\mathsf Ra_i .
\]
The first term is a signed sum of fewer than $2^{m-2}$ interpolations of $\operatorname{curl}a$ on faces of $\partial R$. It is absent for $m=2$. In the second, $\Delta_iE_i\varphi=(\varphi|_{x_i=\ell_i}-\varphi|_{x_i=0})/\ell_i$, and $\mathsf Ra_j$ at $x_i\in\{0,\ell_i\}$ reads links of $\partial R$ only. So it is at most $2\cdot2^{m-2}\alpha/\ell$. The third is bounded in the same way.
\end{proof}

\subsection{A mesh with prescribed products}\label{ss:fil-mesh}

A \emph{mesh} is a decomposition of a union of unit cubes of $\Z^4$ into closed rectangles of dimensions $0$ to $4$ with sides parallel to the axes and corners in $\Z^4$, the \emph{cells}. The relative interiors of different cells are disjoint, and the boundary of a cell is a union of cells. So a face of a rectangle may be subdivided. An \emph{edge} is a cell of dimension one. It is a string of unit links. A \emph{$c_0$-mesh} has in addition a number $h_D\ge1$ for every cell $D$ of positive dimension, such that all cells of positive dimension in $D$ have sides in $[h_D/c_0,c_0h_D]$. Then a cell contains a bounded number of cells and is contained in a bounded number, and there are finitely many combinatorial types, with bounds that depend on $c_0$ only.

\begin{lemma}[Filling a mesh]\label{lem:fil-mesh}
Let elements $U_e\in G$ be given on the edges of a $c_0$-mesh. For a two-cell $D$ let $U_D$ be the product around $D$. For any cell $D$ let $\epsilon_D=\sum|1-U_{D'}|$ over the two-cells $D'\subset D$. There is a field on the unit links of the mesh whose products along the edges are the $U_e$, such that
\begin{equation}\label{eq:fil-mesh}
 d_p\le C\epsilon_Dh_D^{-2}\ \text{ for all unit faces }p\subset D,\qquad \sum_pd_p^2\le C\sum_{\dim D=2}|1-U_D|^2 ,
\end{equation}
with $C$ depending on $G$ and $c_0$. If all $U_e$ in a cell are one, then the links in it are one.
\end{lemma}

No smallness of the $|1-U_D|$ is assumed. Since a cell contains a bounded number of two-cells, $\epsilon_D$ is comparable to the largest $|1-U_{D'}|$.

\begin{proof}
The second bound follows from the first. A four-cell $D$ has at most $Ch_D^4$ unit faces, each of energy at most $C\epsilon_D^2h_D^{-4}$. So its energy is at most $C\epsilon_D^2$, hence at most $C$ times the sum of $|1-U_{D'}|^2$ over its two-cells. Each two-cell lies in a bounded number of four-cells.

We define the links in cells of dimension $k=1,2,3,4$ in turn, and show that there is for each cell $D$ a gauge $v^D$ on its sites with
\begin{equation}\label{eq:fil-ind}
 |1-U^{v^D}_l|\le C\epsilon_Dh_D^{-1}\ \text{ for all links }l\subset D,\qquad d_p\le C\epsilon_Dh_D^{-2}\ \text{ for all unit faces }p\subset D .
\end{equation}
If all $U_e$ in $D$ are one, put the links in $D$ equal to one and $v^D=1$. This agrees with what was done in the cells of $\partial D$. Suppose this is not so.

\emph{Edges.} Give the first link the value $U_e$ and the others the value one. Let $v^e$ be a gauge in which all links of $e$ are one.

\emph{Cells of dimension $k\ge2$.} Let $\partial D$ be filled, and write $h=h_D$, $\epsilon=\epsilon_D\le C$.

(i) \emph{Vertices.} Let $X$ be the union of the cells of dimension at most two in $D$. If $k=2$, $X=D$. If $k\ge3$, $X$ has the fundamental group of the rectangle $D$. So $X$ is simply connected, and \lref{lem:fil-tree} gives $g$ at the vertices of the mesh in $\partial D$ with $|1-g_xU_eg_y^{-1}|\le C\epsilon$ for the edges $e=xy$.

(ii) \emph{Sites of $\partial D$.} We extend $g$ to the sites of the cells $D'\subset\partial D$ of dimensions $1,\dots,k-1$, in this order, so that
\begin{equation}\label{eq:fil-gauge}
 |1-g_xU_{xy}g_y^{-1}|\le C\epsilon/h\qquad\text{for the links }xy\subset\partial D .
\end{equation}
Let $g$ be given on $\partial D'$ and let $v=v^{D'}$ be the gauge of \eqref{eq:fil-ind}. Put $q=gv^{-1}$ on $\partial D'$. For a link $xy$ of $\partial D'$ one has $g_xU_{xy}g_y^{-1}=q_xU^v_{xy}q_y^{-1}$. So by \eqref{eq:fil-chord}
\[
 |q_x-q_y|=|1-q_xq_y^{-1}|\le|1-g_xU_{xy}g_y^{-1}|+|1-U^v_{xy}|\le C\epsilon/h .
\]
If $D'=e$ is an edge with end points $x,y$, then $U^v=1$ on $e$, and (i) gives $|q_x-q_y|\le C\epsilon$. As $\dim D'\le3$, \lref{lem:fil-ext} extends $q$ to $D'$ with differences at most $C\epsilon/h$. Put $g=qv$ on $D'$. Then $|1-g_xU_{xy}g_y^{-1}|\le|1-U^v_{xy}|+|q_x-q_y|$, which is \eqref{eq:fil-gauge} on $D'$.

(iii) \emph{The interior.} Extend $g$ to the interior sites in any way and set $v^D=g$. We define the links in the interior through $U^g$. Let $h_0$ be a large number that depends on $G$ and $c_0$. If $h\le h_0$, put $U^g=1$ on the interior links. By \eqref{eq:fil-gauge} all new faces have $d_p\le C\epsilon\le Ch_0^2\epsilon/h^2$. If $h>h_0$, let $a=\log U^g$ on the positively directed links of $\partial D$. By \eqref{eq:fil-gauge} $|a|\le C\epsilon/h$. For four elements of this size $e^{a_1}e^{a_2}e^{-a_3}e^{-a_4}=1+a_1+a_2-a_3-a_4+O(\epsilon^2/h^2)$. Every unit face of $\partial D$ lies in a cell of smaller dimension, where $d_p\le C\epsilon/h^2$. So $|\operatorname{curl}a|\le C\epsilon/h^2$ there. Extend $a$ by \lref{lem:fil-curl} and put $U^g=e^a$. Then $|a|\le C\epsilon/h$ and $|\operatorname{curl}a|\le C\epsilon/h^2$ on $D$, and the same expansion gives $d_p\le C\epsilon/h^2$. This is \eqref{eq:fil-ind} for $D$. There are four dimensions, so the constants stay bounded.
\end{proof}

\begin{remark}\label{rem:fil-top}
The topology of $G$ enters at one place, the extension of a gauge over a cell of $\partial D$. Such cells have dimension at most three. So connectedness, $\pi_1(G)=0$ and $\pi_2(G)=0$ are used, and the last is no condition on a compact Lie group. The gauge $g$ on $\partial D$ is never extended over a four-cell with a bound on its differences. If $\dim D=4$, $g$ lives on a three-sphere and may represent a nonzero element of $\pi_3(G)$, which is $\Z$ for simple $G$. Then the field inside $D$ carries a topological charge, and \eqref{eq:fil-mesh} says what it costs.
\end{remark}

\subsection{A projection from a random centre}\label{ss:fil-proj}

Let $Q=[0,n]^4$ with $n\ge32$, $o$ its centre, and $t(x)$ the distance of $x$ from $\partial Q$. At lattice points $t$ is an integer. Let $w$ be uniformly distributed in $[-n/8,n/8]^4$ and $o_w=o+w$. For $x\ne o_w$ let $\Phi_w(x)$ be the point where the ray from $o_w$ through $x$ meets $\partial Q$. We use $\Phi_w$ for $t(x)\le n/4$, inside and outside $Q$. Averages over the centre of a projection are used in the same way by Federer and Fleming~\cite{FF}.

\begin{lemma}\label{lem:fil-proj}
Let $t(x),t(y)\le n/4$. Then $\Phi_w(x)=x$ on $\partial Q$, $|\Phi_w(x)-\Phi_w(y)|_\infty\le14|x-y|_\infty$ and $|\Phi_w(x)-x|_\infty\le15\,t(x)$. If $t(x)\ge1$, then for all $b\in\partial Q$ and $r\ge1$
\begin{equation}\label{eq:fil-hit}
 \Pro\big(|\Phi_w(x)-b|_\infty\le r\big)\le C_r\,t(x)^{-3}.
\end{equation}
\end{lemma}

\begin{proof}
Let $\lambda(z)$ be the least $\lambda\ge0$ with $z\in\lambda(Q-o_w)$. This is a convex function, homogeneous of degree one, and
$\frac8{5n}|z|_\infty\le\lambda(z)\le\frac8{3n}|z|_\infty$, since $Q-o_w$ lies between the cubes $|z|_\infty\le\frac38n$ and $|z|_\infty\le\frac58n$. Put $\lambda_x=\lambda(x-o_w)$. Then $\Phi_w(x)=o_w+(x-o_w)/\lambda_x$ and
\[
 \Phi_w(x)-\Phi_w(y)=\frac{x-y}{\lambda_x}+(y-o_w)\,\frac{\lambda_y-\lambda_x}{\lambda_x\lambda_y}.
\]
As $|x-o|_\infty\ge n/4$, we have $|x-o_w|_\infty\ge n/8$ and $\lambda_x\ge\frac15$. Also $|y-o_w|_\infty\le\frac58n\lambda_y$ and $|\lambda_x-\lambda_y|\le\frac8{3n}|x-y|_\infty$. So the Lipschitz constant is at most $5+\frac{25}3<14$. For the last bound of the first part take $y\in\partial Q$ with $|x-y|_\infty=t(x)$.

Let $t=t(x)\ge1$ and $\Phi_w(x)=y$ with $|y-b|_\infty\le r$. The points $o_w,x,y$ lie on one line, and $x$ is not between the other two if $x\notin Q$, and is between them if $x\in Q$. So $o_w=x\pm s(x-y)$ with $s\ge0$, the sign $+$ inside and $-$ outside. Since $|x-y|_\infty\ge t$ and $|o_w-x|_\infty\le\frac n2+\frac n4+\frac n8<n$, $s\le n/t$. Therefore $o_w$ lies within $rn/t$ of the segment of the points $x\pm s(x-b)$, $0\le s\le n/t$. We have $|x-b|_\infty\le|x-y|_\infty+r\le15t+r$, so the segment has length at most $C_rn$. The volume of this set is at most $C_rn\,(n/t)^3$. Divide by the volume $(n/4)^4$ of the set of the centres.
\end{proof}

We now pull $U$ back. Let $\widehat\Phi_w(x)$ be $\Phi_w(x)$ with each coordinate rounded to the nearest integer, by a fixed rule for ties. It is a site of $\partial Q$, because a coordinate equal to $0$ or $n$ is not changed.

\emph{Paths.} Let $y,y'$ be sites of $\partial Q$ with $|y-y'|_\infty<n$. They are joined by a path in $\partial Q$ of at most $4|y-y'|_\infty$ links that stays in the smallest box with sides parallel to the axes that contains $y,y'$. This is clear if they lie in one facet. Otherwise let $y$ lie in the facet $\{x_i=e\}$ and $y'$ in $\{x_j=e'\}$, with $i\ne j$. First move the coordinate $j$ to $e'$ in the first facet and then the others in the second. Choose one such path for each pair, the reversed path for the reversed pair, and the link itself if $y,y'$ are neighbours. Sites of $\partial Q$ that are neighbours in $\Z^4$ are joined by a link of $\partial Q$.

\emph{Short closed paths.} Let $B$ be a box with integer corners and sides less than $n$ that meets $\partial Q$. It contains at most one of $0,n$ in each coordinate. So $B\cap\partial Q$ is the union of the sets $\{x\in B:x_i=e_i\}$ over a nonempty set of indices $i$. It is star-shaped about each point of $B$ with $x_i=e_i$ for all these $i$, and so it is simply connected. Hence a closed path of links in $B\cap\partial Q$ is a product of conjugates of boundaries of unit faces in $B\cap\partial Q$. If the sides of $B$ and the length of the path are bounded, there are finitely many cases up to translations. So the chord of its product is at most $C$ times the sum of the chords of these faces.

For a link $xy$ with $t\le n/4$ let $V^w_{xy}$ be the product of $U$ along the chosen path from $\widehat\Phi_w(x)$ to $\widehat\Phi_w(y)$. By \lref{lem:fil-proj} these points have distance at most $15$. So $V^w$ is a field on the region $t\le n/4$, inside and outside $Q$, and $V^w=U$ on $\partial Q$. The four paths around a unit face lie in one box of side at most $30<n$.

\begin{lemma}[Pulled back field]\label{lem:fil-pull}
Let $p$ be a unit face in the region $t\le n/4$, and $t_p$ the largest value of $t$ on $p$. Then
\begin{equation}\label{eq:fil-pull}
 d_p(V^w)\le C\max_fd_f(U),\qquad \E\,d_p(V^w)^2\le C(1+t_p)^{-3}\sum_fd_f(U)^2,
\end{equation}
where $f$ runs over the unit faces of $\partial Q$ at distance at most $C(1+t_p)$ from $p$.
\end{lemma}

\begin{proof}
Let $x$ be a corner of $p$ with $t(x)=t_p$. By the remark on closed paths $d_p(V^w)$ is at most $C$ times the sum of $d_f$ over the faces $f$ within a fixed distance of $\Phi_w(x)$. Their number is bounded. This gives the first bound, and $d_p(V^w)^2\le C\sum_fd_f^2\,1\{\dist(f,\Phi_w(x))\le C\}$. Take the mean with \eqref{eq:fil-hit}. For $t_p=0$ no mean is needed.
\end{proof}

\subsection{The collar}\label{ss:fil-collar}

Let $H$ be a power of two with $1\le H\le n/8$. We divide the two collars of $\partial Q$ of width $2H$ into cells whose size is comparable to the distance from $\partial Q$.

\emph{Partitions of an axis.} Let $\mathcal P_H\subset\{0,\dots,n\}$ contain $0,H,2H,n-2H,n-H,n$ and cut $[2H,n-2H]$, which has length at least $4H$, into intervals of integer lengths in $[H,2H]$. Given $\mathcal P_{2h}$ with lengths in $[2h,4h]$, $h\ge2$, halve each interval as evenly as possible. This gives $\mathcal P_h\supset\mathcal P_{2h}$ with lengths in $[h,2h]$. Let $\mathcal P_1=\{0,1,\dots,n\}$. By induction $0,h,2h,n-2h,n-h,n\in\mathcal P_h$.

\emph{Shells.} Inside $Q$ let $\mathsf R_0=\{t\le1\}$ and $\mathsf R_h=\{h\le t\le2h\}$ for $h=1,2,4,\dots,H$. The shell $\mathsf R_h$ is the cube $[h,n-h]^4$ without the interior of $[2h,n-2h]^4$. So it is a union of products of four intervals of $\mathcal P_h$. Outside take the same sets of points outside the interior of $Q$, and $\mathcal P_h$ enlarged by $-2h,-h,n+h,n+2h$. Then again $\mathsf R_h$ is a union of products. $\mathsf R_0$ consists of unit cubes. Let $\mathsf S_h=\{t=h\}$.

\emph{Cells.} The four-cells are these products. The cells of lower dimension are the faces of the four-cells in $\mathsf R_h$, except that the faces in $\mathsf S_h$, $h\ge2$, are divided by $\mathcal P_{h/2}$, as they are as faces of four-cells in $\mathsf R_{h/2}$. This is possible since $\mathcal P_h\subset\mathcal P_{h/2}$ on the box bounded by $\mathsf S_h$, also outside $Q$. We have a mesh of $\{t\le2H\}$ on each side of $\partial Q$. With $h_D=\max(h,1)$ for $D\subset\mathsf R_h$ it is a $c_0$-mesh with $c_0=2$. For a cell in two shells either value may be used.

For an edge $e$ with $t\le H$ let $V^w_e$ be the product of $V^w$ along $e$, and for a two-cell $D$ with $t\le H$ let $V^w_D$ be the product around it.

\begin{lemma}[Collar]\label{lem:fil-collar}
Let $\Delta$ be a set of two-cells of $\mathsf R_h$ with $t\le H$, and $h'=\max(h,1)$. Then
\begin{equation}\label{eq:fil-collar}
 \E\sum_{D\in\Delta}|1-V_D^w|^2\le Ch'\!\!\sum_{f:\,\dist(f,\bigcup\Delta)\le Ch'}\!\!d_f(U)^2,\qquad |1-V^w_D|\le Ch'^2\!\!\max_{f:\,\dist(f,D)\le Ch'}\!\!d_f(U)\quad(D\in\Delta)
\end{equation}
with faces $f$ of $\partial Q$. One random vector $w$ serves all shells. In $\mathsf R_0$ the edges are links, and on $\partial Q$ $V^w=U$.
\end{lemma}

\begin{proof}
$D$ is tiled by at most $Ch'^2$ unit faces $p$. So $|1-V^w_D|\le\sum_{p\subset D}d_p(V^w)$, and the second bound follows from \lref{lem:fil-pull}. By the inequality of Cauchy and Schwarz and \eqref{eq:fil-pull}
\[
 \E|1-V^w_D|^2\le Ch'^2\sum_{p\subset D}\E\,d_p(V^w)^2\le Ch'^2\sum_{p\subset D}h'^{-3}\sum_{f:\dist(f,p)\le Ch'}d_f(U)^2 .
\]
Sum over $D\in\Delta$. A face $f$ has a bounded number of two-cells of $\mathsf R_h$ within $Ch'$, with at most $Ch'^2$ unit faces. So it occurs with the weight $Ch'^2\cdot h'^{-3}\cdot h'^2=Ch'$.
\end{proof}

The exponent $3$ in \eqref{eq:fil-hit} is what makes this work, also at the edges and corners of $Q$. With a fixed projection all the energy could sit under the two-cells of every shell.

\subsection{Proof of \texorpdfstring{\pref{prop:filling}}{the proposition}}\label{ss:fil-proof}

\emph{Small cubes.} Let $n<32$. $\partial Q$ is a three-sphere. So its unit faces form a simply connected complex, one of finitely many, and \lref{lem:fil-tree} gives a gauge $g$ on $\partial Q$ with $|1-U^g_l|\le CP^{1/2}$ on all links. Extend $g$ by one and put $U^g=1$ on all links that are not in $\partial Q$, inside and outside. Only faces that contain a link of $\partial Q$ have a chord, and it is at most $CP^{1/2}$. So both energies are at most $CP$. This is at most $C\min\{nP,(nP)^{3/4}\}$, since $P\le C$. Links outside $Q$ with no end point on $\partial Q$ are one, also in the original gauge.

\emph{Large cubes.} Let $n\ge32$ and let $H\le n/8$ be a power of two, chosen below. We treat both sides of $\partial Q$ with the same $w$. By \lref{lem:fil-collar}, summed over the shells with $h\le H/2$ and $\mathsf R_0$, which contain all two-cells with $t\le H$, the mean of $\sum|1-V^w_D|^2$ over these two-cells is at most $C(1+1+2+4+\dots+H/2)P\le CHP$. Fix $w$ such that
\begin{equation}\label{eq:fil-choice}
 \sum_{D:\,t\le H}|1-V^w_D|^2\le CHP
\end{equation}
on both sides, and write $V=V^w$. The edges with $t\le H$ get the products $V_e$. Let $g$ be a function on the vertices of $\mathsf S_H$ with values in $G$, and $g=1$ at the vertices of $\mathsf R_H$ that are not in $\mathsf S_H$. An edge $e=xy$ of $\mathsf R_H$ that is not contained in $\mathsf S_H$ gets the product $g_x^{-1}g_y$. So these products are one in the gauge $g$. Edges in $\mathsf S_{2H}$ get the product one. \lref{lem:fil-mesh} fills the mesh, with links equal to one on $\mathsf S_{2H}$. All links with $t\ge2H$ are set equal to one. On $\partial Q$ the field is $U$. A unit face lies in $Q$ or in the closed complement, and in one of the sets $\mathsf R_h$ or $\{t\ge2H\}$. So by \eqref{eq:fil-mesh} and \eqref{eq:fil-choice} the energy on each side is at most
\begin{equation}\label{eq:fil-sum}
 C\,HP+C\sum_{D\subset\mathsf R_H,\,D\not\subset\mathsf S_H}|1-U_D|^2 .
\end{equation}
Outside $Q$ the field is one at distance $2H\le n/4$ and more.

\emph{The case $nP>1$.} Take $g=1$. Each chord in the last sum is at most $2$, and there are at most $C(n/H)^3$ terms. So the energy is at most $C(HP+(n/H)^3)$. Let $H_*=\frac n8(nP)^{-1/4}\le n/8$. As $P\le Cn^3$, $H_*\ge c$. Let $H$ be the largest power of two with $H\le H_*$, and $H=1$ if $H_*<1$. Then $\frac12H_*\le H\le CH_*$, and both terms are at most $C(nP)^{3/4}$.

\emph{The case $nP\le1$.} Let $H$ be the largest power of two with $H\le n/8$. Then the mesh has a bounded number of cells in $\mathsf S_H$ and $\mathsf R_H$, and finitely many types. $\mathsf S_H$ is the boundary of a box in $\R^4$, so it is a three-sphere, and its cells of dimension at most two form a simply connected complex. By \lref{lem:fil-tree} and \eqref{eq:fil-choice} there is $g$ with $|1-g_xV_eg_y^{-1}|\le C(HP)^{1/2}$ on the edges of $\mathsf S_H$. In the gauge $g$ all other edges of $\mathsf R_H$ have the product one. So every term in the last sum of \eqref{eq:fil-sum} is at most $CHP$. The energy is at most $CHP\le CnP$.

Since $nP\le(nP)^{3/4}$ exactly for $nP\le1$, this is \eqref{eq:fill}.\qed

\begin{lemma}[Largest chord]\label{lem:fil-max}
The extensions just constructed have $d_p\le C\max_{f\subset\partial Q}d_f(U)$ on all unit faces.
\end{lemma}

\begin{proof}
Let $K$ be the maximum on the right. Then $P\le CK^2n^3$. For $n<32$ the chords are at most $CP^{1/2}\le CK$. Let $n\ge32$. By \eqref{eq:fil-collar} $|1-V_D|\le Ch^2K$ for two-cells with $t\le H$ in $\mathsf R_h$. So \eqref{eq:fil-mesh} gives chords at most $CK$ in the shells with $t\le H$. In $\mathsf R_H$ it gives $C(K+H^{-2}\epsilon)$, where $\epsilon$ is the largest $|1-U_D|$ for $D\subset\mathsf R_H$, $D\not\subset\mathsf S_H$. If $nP>1$, $\epsilon\le2$ and $H^{-2}\le CH_*^{-2}=Cn^{-2}(nP)^{1/2}\le CK$. If $nP\le1$, $H\ge n/16$ and $\epsilon\le C(nP)^{1/2}\le Cn^2K$.
\end{proof}

\begin{remark}\label{rem:fil-borel}
The extension can be chosen as a Borel function of $U$, with the bounds of \pref{prop:filling} and of \lref{lem:fil-max} together. Let $\mathsf X(U)$ be the set of the extensions with energy at most \eqref{eq:fill} and chords at most $C\max_fd_f(U)$, and for the outside with links equal to one at distance more than $n/4$. The new links range over a compact set. The bounds are continuous in $U$ and the links. So $\mathsf X(U)$ is compact, is not empty, and depends on $U$ with a closed graph. Hence it has a Borel selection. The same holds for the extension of least energy. The construction itself gives no bound on derivatives with respect to $U$.
\end{remark}

\subsection{Where the bound fails}\label{ss:fil-fail}

\emph{The circle group.} Let $G=\mathrm U(1)$, $n$ large, and place a magnetic charge in the middle of the spatial cube. The face angles $\theta_p$ are the fluxes of the field $x/(2|x|^3)$ on $\R^3$, whose flux through a sphere is $2\pi$, with $x=0$ in the centre of a unit cube near the centre of $[0,n]^3$. They are defined by link angles, the integrals of a vector potential that is singular on one ray that meets no link. The ray changes face angles by multiples of $2\pi$. Let $U$ on $\partial([0,n]\times[0,n]^3)$ have these spatial links at all times $x_0$, and time links one. Then
\[
 P\le C\sum_{x\in[0,n]^3}(1+|x|)^{-4}+C\,n\cdot n^2\cdot n^{-4}\le C .
\]
Let $U$ be extended to $Q$ in any way and let $x_0\in\{0,\dots,n\}$. Suppose that all faces of the slice $\{x_0\}\times[0,n]^3$ had angles $|\theta_p|<\frac\pi3$. The sum of the six outward angles of a unit cube is a multiple of $2\pi$ of absolute value below $2\pi$, so it is zero. Summing over the cubes we find that the outward angles on the boundary of the slice have the sum zero. But they are of size $O(n^{-2})$ and are the given fluxes, so their sum is $2\pi$. Hence each slice has a face with chord at least one, and the energy of every extension is at least $n+1$, while $(nP)^{3/4}\le Cn^{3/4}$.

\emph{Groups that are not simply connected.} Let $G$ be compact and connected with $\pi_1(G)\ne0$, and $\widetilde G\to G$ the universal cover with the central kernel $\Gamma\cong\pi_1(G)$. There is a homomorphism $\chi:\mathrm U(1)\to G$ whose class is not trivial. Take the boundary field $\chi(U)$ with $U$ from above. Again $P\le C$. Suppose that an extension has all chords in one slice below a small number that depends on $G$. Lift the links of the slice to $\widetilde G$, and let $z_p\in\Gamma$ be the product of the lifts around $p$ divided by the lift of $U_p$ that is near one. The product of the six $z_p$ of a unit cube is one. So the product over the boundary of the slice is one. On this boundary we may lift $\chi(e^{i\theta})$ to $\widetilde\chi(\theta)$ with the homomorphism $\widetilde\chi:\R\to\widetilde G$. The product is then $\widetilde\chi(\pm2\pi)\ne1$, a contradiction. So each slice has energy at least $c$ and the bound fails as before. For these groups \pref{prop:filling} holds for boundary fields that come from fields on $\widetilde G$ with comparable energy.

\emph{Five dimensions.} In $\Z^5$ a cell of side $H$ with curvature $H^{-2}$ has the energy $H$, which grows with $H$. The count at the beginning becomes $HP+H(n/H)^4$ and its minimum is $nP^{3/4}$ and not $(nP)^{3/4}$. The bound \eqref{eq:fill} is false for every $G\ne1$. Let the links of $\partial Q$ be independent with Haar measure. The mean of $d_p^2$ is a positive constant, so there is a boundary field with $P\ge cn^4$. Every extension has energy at least $P$, and $(nP)^{3/4}\le Cn^{15/4}$. In dimension five one would also have to extend gauges over four-cells, where $\pi_3(G)\ne0$ is an obstruction.

\providecommand{\cN}{\mathcal{N}}
\providecommand{\cS}{\mathfrak{S}}
\providecommand{\ph}{\widehat p}
\providecommand{\kh}{\widehat k}
\providecommand{\Eh}{\widehat E}
\providecommand{\dP}{\mathcal{P}}
\section{The induction on the level: statements}\label{sec:indA}

Propositions~\ref{prop:healed}, \ref{prop:exterior}, \ref{prop:smooth} and~\ref{prop:rows} are proved in this and the next sections. The last
three are consequences of one list of statements, proved together by induction on the number of averaging steps. This section contains the list,
the order in which the constants are chosen, and the order of the proofs inside one step. Other sections may quote the list as it stands here.

$G$ is simple and simply connected. For a product of such groups see Subsection~\ref{ind:several}. A weight $w=e^{-\beta A_w}$ of the class $\cA$ is fixed,
and $\mathcal C$ stands for the constants of Definition~\ref{def:class} for $w$. $\dP$ stands for the group, its representation, the words and the number
$\mathsf a$ in \eqref{eq:kernel}, and $\mathcal C$. Constants $C,c>0$ depend on $\dP$ only, unless brackets say more, and may change from line to line.

\subsection{Conventions}\label{ind:conv}

\emph{Units.} The field $X_l$ lives on the grid of level $l$, whose unit is $3^l$ links of level zero. At each place lengths are in units of the level of the
field or output in question. $Q_s(z)$ is the closed cube of radius $s$ about $z$ in the maximum norm, $Q_s=Q_s(0)$, and $D^{+s}$ the $s$-enlargement of a set
$D$. The \emph{column} over a set $D$ of level $j$ at level $l\le j$ is $3^{j-l}D$. $d(\cdot,\cdot)$ is the distance in the maximum norm.
$K(X)$ is the largest chord of $X$, and $W(X|D)=\sum_{p\subset D}d_p(X)^2$. For two fields \emph{$X=Z$ off $Q_s$} means that they agree on all links that are not in the
interior of $Q_s$. Then each face with a changed link lies in $Q_s$. On a torus with a twist the chords are those of the corrected face products.

\emph{Systems.} Let $T$ be a torus of level $j$ with even sides at least $n_*$ and any twist, and let $T_l$, $l\le j$, be the same torus at level $l$. A \emph{system} $\cS$ of level $j$
consists of a set $D\subset T$ of sites, of prescribed values for links outside the columns over $D$, and of a set of links outside these columns that are declared \emph{absent}.
The values are arbitrary group elements, at every level $0,\dots,j$. The links in the columns over $D$ are the \emph{free} links. The \emph{weight} of the system is
\begin{equation}\label{ind:weight}
 \ph_j^{\cS}(Y)=\int w(X_0)\prod_{l=0}^{j-1}\kh_{b_l}(X_{l+1}|X_l)\prod_{l<j}\dd X_l ,\qquad X_j=Y,
\end{equation}
with the integral over the free links of the levels below $j$, and with every factor of $w$ and $\kh$ omitted that reads or produces an absent link. Factors without a free link are constants.
If $D=T$, $\ph_j$ is the density of $X_j$. The \emph{law of the system at the output $Y$} is the probability law of the free links of $X_0,\dots,X_{j-1}$ with density proportional to the integrand.
The distance of a set to the complement of $D$ is its \emph{free radius}. Put $\varphi_j=-b_j^{-1}\log\ph_j$. A law of $X_0$ that is free on a cube and arbitrary outside becomes a mixture of systems when one conditions on everything outside the
columns. So a bound that is uniform in the prescribed values holds for it.

\emph{Slots, centres and tests.} In each cell of $3^4$ sites fix a spanning tree, rooted at the middle. By gauge transformations at the sites that are not roots the links on the trees are set to one. The remaining
links of $X_l$, $l<j$, are called \emph{slots}. If $K(X_{l+1})\le D\rho$ near a slot $\nu$ of level $l$, the slot is measured by the logarithm $v_\nu$ of $X_{l,\nu}$ relative to the copy of $X_{l+1}$, which has the link
$X_{l+1,e}$ on the crossings in the direction of $e$ and one inside the cells. Its \emph{centre} $v_\nu^0$ is the value at the critical point of the smooth cost, given the output $Y$, see \lref{ind:chart}. \emph{Last tests} are conditions on the slots of level $j-1$ over a set of cells. The test at a cell asks
$|v_\nu-v'_\nu|\le d_\nu$ for its slots, with any $d_\nu\in[d/2,d]$ and any $v'_\nu$ that satisfies $|v'_\nu-v^0_\nu|\le d/8$. So the admitted slots form a product of balls.

\emph{The domain.} Let $\vartheta=3^{-19/10}$. For a field $Y$ of level $j$ let $\widehat K(Y)$ be the supremum of $\vartheta^{-m}K$ over the images of $Y$ after $m$ steps of the smooth chart without noise, $0\le m\le\min(j,s_1)$, see \eqref{ind:dom}. Put $\mathcal D=\mathcal D_j=\{\widehat K\le c_2D\rho\}$. Then $\{K\le\rho\}\subset\mathcal D\subset\{K\le D\rho\}$, and the chart maps $\mathcal D_{j+1}$ into $\mathcal D_j$ as long as the noise is small.

Rough fields far away make it necessary to cut the torus. Continuation of a field by reflections keeps $K$, but it may enlarge $\widehat K$ up to the factor $C_1$ in $K\le\widehat K\le C_1K$. So in (D) the domain is smaller on long tori. Let $3^{a_0}\ge C_1$. A torus $T$ of level $j$ has the \emph{type} $a$ if $a\ge0$ is the least integer such that all sides of $T$ are at most $4^a\Lambda_j$, with $\Lambda_j$ as below. Put
\begin{equation}\label{ind:types}
 \mathcal D'_j=\mathcal D'_j(T)=\big\{\widehat K\le3^{-\min(a,a_0)}c_2D\rho\big\}\subset\mathcal D_j .
\end{equation}
The number $3^{-\min(a,a_0)}c_2D\rho$ is the \emph{radius} of $\mathcal D'_j(T)$. Let $Y\in\mathcal D'_{k+1}(T)$, where $T$ has the type $a$ at level $k+1$. Since $3\Lambda_{k+1}\le4\Lambda_k$, its type at level $k$ is at most $a+1$. An image $X$ of $Y$ under the chart with noises at most $2w$ has $\widehat K(X)\le\vartheta\widehat K(Y)+Cw$ by \lref{ind:chartS}(b). As $\vartheta<\frac18$ and $Cw\le\frac1{24}3^{-a_0}c_2D\rho$, this is at most half the radius of $\mathcal D'_k(T)$. So
\begin{equation}\label{ind:half}
 Y\in\mathcal D'_{k+1}(T)\quad\Longrightarrow\quad\widehat K(X)\text{ is at most half the radius of }\mathcal D'_k(T).
\end{equation}

\emph{A concave function.} For $b\ge1$ let $\psi_b(x)=x$ for $0\le x\le b$ and $\psi_b(x)=b(1+\log(x/b))$ for $x\ge b$. It is concave, increasing in $x$ and in $b$, $\psi_b(x+y)\le\psi_b(x)+\psi_b(y)$ and
$\psi_b(x)\le x$. Put $\Lambda_j=e^{c_0b_j}$. Correlations will fall like $e^{-c\psi_{b_j}(x)}$ for $x\le\Lambda_j$. For $x\le b_j$ this is exponential decay.

\subsection{The statements}\label{ind:list}

Let $B_*$ be the last of the constants below. A level $j$ is \emph{admissible} if $b_l\ge B_*$ for all $l\le j$. The following statements refer to an admissible level $j$. Each of them holds uniformly in $\beta$, in $j$, in the torus and
the twist, and in the prescribed values of the system. Dependence on $w$ is only through $\mathcal C$.

\begin{enumerate}[label=\textbf{(\Alph*)},leftmargin=2.6em]
\item[\textbf{(S)}] \emph{Smooth action.} There are numbers $b_j$ and functions $S_j=\sum_xS_{j,x}$ of fields $Y\in\mathcal D$, which are made from $w$ on small fields by a recursion in which no rough field occurs. They do not see the systems.
 \begin{enumerate}[label=(S\arabic*),leftmargin=2.2em]
 \item $S_{j,x}$ is gauge invariant, covariant under the symmetries of the lattice and has derivatives up to order twelve. For $2\le r\le12$ the derivative of order $r$ of $S_j$ in links $e_1,\dots,e_r$ has absolute row sums at most $C$ with the weight $e^{\nu\operatorname{diam}}$, with one link fixed. Here $\nu=\nu[\dP]$.
 \item $S_j=\mathsf C_j+b_j^{-1}g_j$. $\mathsf C_j$ depends on $j$ and on the classical part of $w$, not on $\beta$. Its Hessian at the field one is $H_j$, whose quadratic form lies between $c\sum|dy|^2$ and $C\sum|dy|^2$. $g_j$ has no component along $\frac12|F|^2$, and its norm \eqref{ind:smoothnorm} is at most $C[\rho](1+\theta^jb_0\eps_w)$. Here $\eps_w=\|g_0\|/b_0$, which is zero for Wilson's weight and at most $C/b_0$ in the class.
 \item $\alpha W(V)-C|T|e^{-cn}\le S_j(V)-S_j(1)\le AW(V)+C|T|e^{-cn}$ on a torus $T$ of least side $n$ and $K(V)\le\rho$.
 \item \emph{Force.} In the frame at the initial point of $e$ the derivative of $S_j$ in the link $e$ differs from $(d^*A_jF)_e$, $F_p=\log V_p$, by at most $C\{e^{-cn}+\sum_pe^{-cd(e,p)}d_p^2\}$. $A_j$ is a symmetric translation invariant matrix with exponential range and $|A_j|\le C$, and $\langle F,A_jF\rangle\ge c|F|^2$ for all curls $F=dy$.
 \item $|b_{j+1}-b_j+s\log3|\le C[\rho](\theta^j+1/b_j)$, and $|S_j-S^*|\le C[\rho](\theta^j+1/b_j)$ in the norm \eqref{ind:smoothnorm}, with one function $S^*$ that does not depend on $w$.
 \end{enumerate}
\item[\textbf{(Q)}] \emph{Charge.} Let $s\le S$, and let $Q_s$ have free radius at least $M$ in the system $\cS$. For \emph{all} fields with $X=Z$ off $Q_s$
 \begin{equation}\label{ind:Q}
 \varphi_j(X)-\varphi_j(Z)\ge\kappa_0W(X|Q_s)-\kappa_0^{-1}W(Z|Q_s)-\kappa_0^{-1}\sum_{p\not\subset Q_s}e^{-c_1d(p,Q_s)}d_p(Z)^2-\eta .
 \end{equation}
\item[\textbf{(B)}] \emph{Box.} Let $K(Y)\le D\rho$ on $Q_{2R}(z)$, and let the columns over $Q_R(z)$ be free. Impose any set of last tests. In the law of the system at the output $Y$ every slot of the last $s$ levels over $z$ satisfies $|v_\nu-v_\nu^0|\le t_0$, and the fields are in the domain of the chart, except with probability $e^{-\zeta b_j}$. For the slots of the last $N$ levels the same holds except with probability $C_Ne^{-\zeta b_j}$, if the columns over $Q_{C_NR}(z)$ are free and $K(Y)\le D\rho$ there.
\item[\textbf{(F)}] \emph{Forgetting.} A \emph{box} is a product of four factors, each of which is an interval of at most $n$ sites or a whole circle of the torus with at most $n$ sites. The cube $Q_r(x)$ of a torus is a box with $n=2r+1$. The boundary of a box consists of the ends of its intervals, and the distance from it is measured in the directions of the intervals. Let two systems, on one or two tori, have the same free cells, the same output $Y$ and the same last tests in a box with $n\le\Lambda_j$, with $K(Y)\le D\rho$ there, and let them be arbitrary otherwise. The joint laws of the slots of the last $N$ levels at distance at least $x$ from the boundary of the box differ in total variation by at most
 \begin{equation}\label{ind:F}
 (b_jn)^{C_2}e^{-c_F\psi_{b_j}(x)} .
 \end{equation}
 If $x\le e^4b_j$ this holds for $n\le\Lambda_j^2$. A box without an interval is the whole torus, and then the two systems are equal.
\item[\textbf{(E)}] \emph{Exchange.} Let a band of width $g\ge270R+C$ separate an inside from an outside, with free columns over the band. For $a,a'\in\{1,2\}$ let $\ph_{aa'}$ be the weight at which the inside (fields and prescribed values of all levels, output included) is in the state $a$, the outside in the state $a'$, and the output is the same field $Y$ on the band in the four cases. Suppose that $Y$ agrees on the band with a field $V$ on a torus that contains a copy of the band and is separated by it, and that $K(V)\le\rho/2$. Let $v$ be the number of sites of this torus. Then
 \begin{equation}\label{ind:E}
 \Big|\log\frac{\ph_{11}(Y)\,\ph_{22}(Y)}{\ph_{12}(Y)\,\ph_{21}(Y)}\Big|\le\eps_j(g,v):=C_Nb_jv\exp\{-c_F\,\psi_{b_j}(\min(g,\Lambda_j)/C_3)\},\qquad C_3=2000 .
 \end{equation}
 The states may be rough. The two states of the outside, and likewise those of the inside, may be parts of different tori with different prescribed or absent links. The integrals inside and outside may be carried out in part or not at all.
\item[\textbf{(W)}] \emph{Whole columns.} In the situation of \textup{(E)} let $\mu_1,\mu_2$ be the joint laws of all free links of the levels below $j$ inside the band, for two states of the outside and one output $Y$ on the band and inside. Then $|\log(\dd\mu_1/\dd\mu_2)|\le2\eps_j(g,v)$ everywhere. $Y$ may be rough inside.
\item[\textbf{(D)}] \emph{Density.} Let all columns be free. On $\mathcal D'_j$, on every torus,
 \begin{equation}\label{ind:D}
 \log\ph_j(Y)=-b_jS_j(Y)+F_j(Y),\qquad F_j=\mathrm{const}+\sum_x(u_{j,x}+r_{j,x}).
 \end{equation}
 The constant is the number of sites of $T$ times a number that depends on the run, on $j$ and on the sides of $T$, and not on its twist.
 \begin{enumerate}[label=(D\arabic*),leftmargin=2.2em]
 \item $u_{j,x}$ is gauge invariant and has $\cN_j(u_j)\le e^{-\kappa b_j}$ in the norm \eqref{ind:norm}. $|r_{j,x}|\le e^{-c_*b_j^2}$. On a torus with a side above $4^{a_0}\Lambda_j$ the function $u_{j,x}$ reads the field in $Q_{\Lambda_j/8}(x)$.
 \item Let $\widehat K(Y)$ be at most half the radius of $\mathcal D'_j$. For links $\nu,\nu'$ and $x=\min(d(\nu,\nu'),\Lambda_j/2)$ one has $|\partial_\nu F_j|\le e^{-\kappa b_j/2}$ and $|\partial_\nu\partial_{\nu'}F_j|\le e^{-\kappa b_j/10}e^{-(c_F/8)\psi_{b_j}(x)}$. The derivatives through order four are at most $b_j^C$.
 \end{enumerate}
\item[\textbf{(C)}] \emph{Comparison of values.} (C1) Let $Y=Y'$ off $Q_r$, let the columns over $Q_{r'}$ be free, $g=r'-r\ge270R+C$, and let $V,V'$ be fields on a torus of side $n\le\Lambda_j$ with $K\le\rho/2$ that equal $Y,Y'$ on $Q_{r'}$ and each other off $Q_r$. Then
 \begin{equation}\label{ind:C1}
 \Big|\log\frac{\ph_j(Y)}{\ph_j(Y')}+b_j\{S_j(V)-S_j(V')\}\Big|\le Cb_jn^4e^{-c_F\psi_{b_j}(g/C_3)}+C(1+r)^4e^{-\kappa b_j/2}.
 \end{equation}
 (C2) If $K(X),K(Z)\le v$ on $Q_t$, $X=Z$ off $Q_{t-C_\xi\log t}$, and $Q_t$ has free radius at least $20$, then for $t_*[\xi]\le t\le T_*$
 \begin{equation}\label{ind:C2}
 \varphi_j(X)-\varphi_j(Z)\ge\alpha W(X|Q_t)-AW(Z|Q_t)-\xi .
 \end{equation}
\item[\textbf{(P)}] \emph{Price.} (P1) For $y\ge y_*$ the event $d_f(X_j)\ge y$ has probability at most $e^{-\gamma(y)b_j}$ given $X_j$ off $Q_{F}(f)$, $F=F(y)$, in every system in which $Q_F(f)$ has free radius at least $M$. (P2) For \emph{every} output $Y$ and every system in which $Q_{M}(z)$ is free, the field $X_{j-r_0}$ has a chord above $v$ over $Q_1(z)$ with probability at most $e^{-\gamma b_j}$ ($j\ge r_0$).
\item[\textbf{(X)}] \emph{Every exterior.} If $Q_{R'}$ is free and embeds in the torus, then $\|d_f(X_j)\|_{L^q}\le C(R'^{-2}+\sqrt{q/b_j})$ for $f\subset Q_{R'/2}$, $2\le q<\infty$, also when $X_j$ is prescribed off $Q_{R'}$.
\end{enumerate}

By successive conditioning the bounds (P1) at faces of mutual distance above $2F$ multiply, and so do the bounds (P2) at places of mutual distance above $2M$.

\emph{The norm in} (D). Let $b=b_j$. A \emph{unit direction} at $x$ is a left variation $h=(h_e)$ of the links such that $|h_e|\le\rho\exp\{\gamma\psi_b(d(x,e))\}$ for all $e$. A \emph{family} $u=(u_x)$ consists of gauge invariant functions $u_x$ on $\mathcal D'_j(T)$, for every torus $T$ of level $j$ with any twist and every site $x$ of $T$. Let
\begin{equation}\label{ind:norm}
 \cN_j(u)=\sup|\partial_h\partial_{h'}u_x|+\sup e^{\gamma'\psi_b(L)}|u_x(Y)-u_{x'}(Y')| ,
\end{equation}
the first supremum over $T$, $x$, the field and unit directions $h,h'$ at $x$, the second over $0\le L\le\Lambda_j^{1/2}$, all pairs of tori $T,T'$ of level $j$ with any twists, all sites $x$ of $T$ and $x'$ of $T'$, and all $Y\in\mathcal D'_j(T)$, $Y'\in\mathcal D'_j(T')$ that agree on $Q_L(x)$ and $Q_L(x')$ in the sense of Subsection~\ref{ind:cutsec}, all pairs of fields for $L=0$. If $L$ is larger, the bound with $L=\Lambda_j^{1/2}$ holds, and $\psi_b(\Lambda_j^{1/2})\ge\frac13c_0b^2$ for large $b$.

\emph{The norm in} (S). For a family $g=(g_x)$ of gauge invariant functions near $\mathcal D_j$, normalized by $g_x(1)=0$, let
\begin{multline}\label{ind:smoothnorm}
 \|g\|=\sup_x\Big\{\sum_{e_1,e_2}e^{\nu\max_id(x,e_i)}|\partial_{e_1}\partial_{e_2}g_x(1)|+\sum_{r=3}^{5}\sum_{e_1,\dots,e_r}e^{\nu\max_id(x,e_i)}\sup_Y|\partial_{e_1}\!\cdots\partial_{e_r}g_x(Y)|\Big\}\\
 +\sup\rho^{-2}e^{\lambda L}|g_x(Y)-g_x(Y')|,
\end{multline}
the last supremum over $x$, $L\ge1$ and fields that agree on $Q_L(x)$. In (S5) the norm of $S_j-S^*$ is taken modulo a constant for each site and a redistribution of the terms over the sites.

\begin{theorem}\label{ind:main}
For the kernels $\kh_b$ of \pref{prop:healed} the constants can be chosen so that \textup{(S)}, \textup{(Q)}, \textup{(B)}, \textup{(F)}, \textup{(E)}, \textup{(W)}, \textup{(D)}, \textup{(C)}, \textup{(P)} and \textup{(X)} hold at every admissible level.
\end{theorem}

\subsection{The constants}\label{ind:consts}

The constants are chosen in the order of Table~\ref{ind:table}. Each depends on those before it, and on nothing else. No entry depends on $\beta$, the level, the torus, the system or the last strength.

\begin{table}[ht]
\caption{The constants in the order of their choice}\label{ind:table}
\small
\begin{tabular}{L{4.2cm}L{11.3cm}}
\toprule
Constant & Condition\\
\midrule
$\dP$ & group, representation, words, $\mathsf a$, and $\mathcal C$\\
$C_2^{\rm r}\ge76$, $C_0\ge20C_2^{\rm r}$ & radii of the healed kernel. $2C_2^{\rm r}$ exceeds the range $R_A$ of the falling energy\\
$q$, $\delta$, $\eps_2$, $\eps_1$, $\psi_*$ & $C9^{-q}\le\frac14$; $2C_q\delta\le\frac14$; $\eps_2\ll\delta$; $\eps_1\ll\eps_2^2$; $\psi_*>0$ fixed\\
$\nu,\lambda$, $s_1$, $\alpha_0$ & rates, number of steps in $\widehat K$, width $w=\alpha_0\rho$ of the mask \eqref{ind:smchart}\\
$a_0$, $D$ & domains. $3^{a_0}\ge C_1$ and $3^{-a_0}c_2D\ge\max\{C_1(2+C),24C\alpha_0\}$ with the constant $C_1[\dP,s_1]$ of \eqref{ind:stringK}\\
$\alpha,A$, $C_*$ & the two bounds of the smooth action, constant of the joining lemma. They do not see $\rho$\\
$c_1$, $\kappa_0$ & charge. They see the constants above only\\
$s\ge50$, $d/\rho$, $t_0/d$ & group of levels in the box bound, $C\vartheta^sD\le\frac14$; radii of the tests and of the slots. $d/\rho\le c\alpha_0$, so that the last tests keep all slots inside the mask\\
$r_1$ & depth at which a field of size $C\rho$ comes back with size $\rho/16$. It sees $D$ and $s$\\
$\rho$ & size of the fields in the smooth theory. All conditions are upper bounds on $\rho$\\
$\zeta=c\rho^2$, $\kappa$ & box bound; $\kappa$ is a small multiple of $\zeta$ and at most half the rate in \lref{ind:start}(iii)\\
$C_2$; $c_F$ & $C_2$ is absolute; $c_F\le c\min(\zeta,\kappa,\lambda,c[\dP,s])$\\
$\gamma'\le c_F/2048$, $\gamma\le\gamma'/32$ & weights in \eqref{ind:norm}\\
$c_0\le\min(\gamma,\zeta)/64$, $c_*$ & $\Lambda_j=e^{c_0b_j}$; $c_0\le c_F/(64C')$ with the largest power $C'$ in the uses of \lref{ind:psi}(ii); $c_0C[\rho]\le\frac1{100}$, where $C[\rho]$ bounds $b_k-b_i$ for all $i\le k$; $c_0(s\log3+C[\rho])\le\log\frac43$; $c_*=\gamma'c_0/32$\\
$\epsilon$, $S_0$, $w_1$ & groups in the transport. $\epsilon\le\kappa s/4$; $S_0=S_0[\epsilon,\rho,\gamma,\gamma']$ with $S_0s\log3\ge2+C[\rho]$; $w_1$ is small after $S_0$\\
$N$ & $c_0\,s\log3\cdot N\ge C$ and $N\ge C[\rho]$ with the constant of (S5)\\
$v$; $y_*$, $F$; $\eta$; $\xi,\tau$ & domain of (C2); the price at chords $y\ge y_*=cv$; $\eta\le\min(\tau_0[v],c\rho^2,\eta_0[y_*])$; $\xi,\tau\le\eta/8$\\
$r_{00}$, $R$, $r_0=r_{00}+2\lceil\log_3R\rceil$ & $3^{r_{00}}\ge F$ and $r_{00}\ge s+r_1$; $R$ enters \eqref{ind:E} only through the width $270R+C$\\
$S=3^{r_0}$, $m$, $M$, $T_*$ & $m=C(r_0+\log(S/\eta))$, $M\ge2(m+C_*)$, $T_*\ge(S+m)3^{r_0}$\\
$n_*$, $B_*$ & the last two, larger than a function of all others; $B_*$ also after $n_*$\\
\bottomrule
\end{tabular}
\end{table}

Two points need attention. First, $R$ is chosen after $r_{00}$ and has to satisfy $M\le\frac14 3^{s+r_1}R$, while $M$ grows with $r_0$ and $r_0$ with $R$. Since $M\le C(r_0+\log(1/\eta))+C$ and $r_0=r_{00}+2\lceil\log_3R\rceil$, the condition
is $C(r_{00}+2\log_3R+\log(1/\eta)+1)\le\frac14 3^{s+r_1}R$. It is a lower bound on $R$. Second, the exchange asks for a band of width $270R+C$, and the box bound uses the exchange at the older level $j-s-r_1$ on a band of width $\frac1{16}3^{s+r_1}R$. Since $3^{50}>16\cdot271$ this is
possible whatever $R$ is. That the factor $270$ does not see the rates is a part of the proof of (E).

\subsection{The order inside one step}\label{ind:order}

Write (Q$_j$) for (Q) at level $j$, and so on. A level below zero is replaced by level zero.

\begin{center}
\small
\begin{tabular}{L{1.4cm}L{7.6cm}L{5.4cm}}
\toprule
Statement & uses at older levels & uses at level $j$\\
\midrule
(S$_j$) & (S$_{j-1}$) & \\
(Q$_j$) & (Q$_h$), (C2$_h$) at $h=j-r_0$ if $j>r_0$; (Q$_0$) if $1\le j\le r_0$ & \\
(B$_j$) & (Q$_h$), (C1$_h$), (S$_h$) at $h=j-s-r_1$; (B$_{j'}$) for $j'=j-s,j-2s,\dots$ for $N$ levels & \\
(F$_j$) & (E), (D2) at the levels $j-ms$, $m\le N/s$; (E) at $j-N$ & (B$_j$)\\
(E$_j$) & (F), (B), (D2) at all levels below $j$ & (F$_j$), (B$_j$)\\
(W$_j$) & & (E$_j$)\\
(D$_j$) & (D), (F), (B) below $j$ & (B$_j$), (F$_j$)\\
(C$_j$) & & (E$_j$), (D$_j$), (S$_j$)\\
(P$_j$) & (Q$_{j-r_0}$) for (P2) & (Q$_j$)\\
(X$_j$) & & (C1$_j$), (P1$_j$), (S$_j$)\\
\bottomrule
\end{tabular}
\end{center}

Each entry refers to an older level or to an earlier row. So there is no circle. At level zero the statements follow from Definition~\ref{def:class}, see \lref{ind:start}. There (E) holds with the error zero, because $w$ has finite range. The assumption $s>0$ is used in \eqref{ind:capgain}, in \eqref{ind:agesum} at the cap, in the two sums over the ages in the proof of (D1), and in the proof of \pref{ind:transport}, where $b_j\le b_i-1$ is needed. That $G$ is semisimple is used besides in \eqref{ind:refone}. In the circle group $s=0$, and the sublinear bound in \eqref{eq:fill} fails.

\subsection{What the list gives}\label{ind:gives}

\emph{\pref{prop:exterior}} is (X) and (P1). For $y\ge y_*$ one value of $B$ and of the least $R$ serves. For $y<y_*$ the cube $Q_F$ and the least $R$ depend on $y$, and they must, since an exterior of constant curvature forces chords of the order $R^{-2}$. The constant $B$ does not depend on $y$. The proofs are in Section~\ref{sec:indP}.

\emph{\pref{prop:smooth}} is (S) and (D), and \pref{ind:second} for the second order of the strengths. The function $u_{i,x}$ of \eqref{eq:smooth} is $u_{i,x}+r_{i,x}$ here. Its dependence on links at distance $x$ is bounded by $e^{-\kappa b_i/2-c\psi_{b_i}(x)}$ for $x\le\Lambda_i$, and by $3e^{-c_*b_i^2}$ beyond. For $x\le b_i$ this is exponential decay, and for larger $x$ it is a power $x^{-cb_i}$.

\emph{\pref{prop:rows}} follows from (E) and (W). Part (a) is \eqref{ind:E}: if $270R+C\le g\le b_j$, the change is at most $C_Nb_jve^{-c_Fg/C_3}$. Part (b) is (W) for the shell between the distances $0$ and $x$ from the boundary of the band, for the fields over a set of diameter at most $b_j^C$.

\emph{For later sections.} Two runs on all fields are compared with (P2), (E), (B), (F) and the transport of \lref{ind:transport}. The exploration across a shell uses (W), (B) and (F), since its steps are made under arbitrary and different exteriors. Products of prices over many places follow from (P1) and (P2).

\subsection{Several factors}\label{ind:several}

Let $\widetilde G=\prod_{a\le k}G_a$ with simple, simply connected $G_a$, and $w\in\cA$. Write $X=(X^a)_a$ for a field, $d_p(X)^2=\sum_ad_p(X^a)^2$, so $W=\sum_aW^a$, and $|T|^2=\sum_a|T^a|^2$ on $\fg=\bigoplus_a\fg_a$. There is one strength $b_{a,j}$ for each factor, $b_{a,0}=\kappa_a\beta$. Put
\begin{equation}\label{sev:b}
 b_j=\min_ab_{a,j},\qquad r_{a,j}=b_{a,j}/b_j\ge1,\qquad s=\min_as_a,\qquad\kh_{(b_a)}(Y|X)=\prod_a\kh^{(a)}_{b_a}(Y^a|X^a),
\end{equation}
where $\kh^{(a)}$ is the healed kernel of $G_a$, with the same radii and thresholds for all $a$. Let $\mathcal R\ge1$. A level $j$ is \emph{admissible} if $b_l\ge B_*$ and $\max_ar_{a,l}\le\mathcal R$ for all $l\le j$. The constants $\dP$ now contain $k$, all $G_a$ and $\mathcal R$.

\begin{theorem}\label{sev:main}
For $\widetilde G$ and the kernels \eqref{sev:b} the constants can be chosen in the order of Table~\ref{ind:table} so that the statements \textup{(S)} to \textup{(X)} of Subsection~\ref{ind:list} hold at every admissible level, with $W$, $b_j$ and $s$ as above and with the following form of \textup{(S)}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $b_jS_j=\sum_ab_{a,j}\mathsf C^a_j+g_j$, where $\mathsf C_j^a$ is a function of $X^a$ with the properties \textup{(S1)}, \textup{(S2)} for the group $G_a$. $g_j$ has no component along any $\frac12|F_a|^2$, and $\|g_j\|\le C[\rho](1+\theta^jb_0\eps_w)$. Here $\eps_w=\|g_0\|/b_0\le C$, and $\eps_w\le C/b_0$ if $w$ is a product over the factors. \textup{(S3)} and \textup{(S4)} hold for $S_j$, and $A_j$ in \textup{(S4)} is diagonal in $a$.
\item $|b_{a,j+1}-b_{a,j}+s_a\log3|\le C[\rho](\theta^j+1/b_j)$ for each $a$, and $|S_j-\sum_ar_{a,j}\mathsf C^{*a}|\le C[\rho](\theta^j+1/b_j)$ in the norm \eqref{ind:smoothnorm}, where $\mathsf C^{*a}$ is the limit for $G_a$ alone.
\end{enumerate}
\end{theorem}

The proof is in Section~\ref{sec:several}. There the four propositions are stated for $\widetilde G$, and it is shown that the ratios $r_{a,j}$ stay bounded along a run if the units of the factors are comparable at its start.

\section{The healed kernel}\label{sec:indB}

This section constructs $\widehat k_b$ and proves \pref{prop:healed}. Constants $C,c$ depend on $\dP$ and, after their choice, on the constants of the kernel.

\subsection{The pins}

For a fine field $X$ and a coarse edge $e$ let $f_e$, $E_e$, $k_b$ be as in \eqref{eq:kernel}. $E_e$ is the \emph{excess}. Write $k_{b,e}$ for the factor of $e$.

\begin{lemma}\label{ind:pins}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $e^{-Cb}\le e^{-bE_e}\le k_{b,e}\le Cb^{\dim G/2}e^{-bE_e}$ for $b\ge1$.
\item A derivative of $\log k_b$ of order $m$ in $X$ and $n$ in $Y$, $m+n\ge1$, is at most $C_{m,n}\,b^{m+n}$, and at most $Cb$ if $m+n=1$.
\item For every offset and order, $|v-W_{e,o,\varpi}(X)|^2\le C\{E_e(X,v)+W(X|D_e)\}$, where $D_e$ consists of the faces in the two cells of $e$ and between them.
\item If $v_*$ minimizes $f_e(X,\cdot)$, then $E_e(X,v)\le C|v-v_*|^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $0\le E_e\le C$ and $\int\dd v=1$ give the first two inequalities. For the third one, $E_e(X,v)\le C|v-v_*|^2$ by (iv), and a ball of radius $b^{-1/2}$ in $G$ has the measure at least $cb^{-\dim G/2}$. (iv) In an exponential chart at $v_*$ the function $f_e(X,\cdot)$ has a critical point and bounded second derivatives. Far from $v_*$ use $E_e\le C$.
(ii) The minimum in $E_e$ cancels in the quotient, so $k_{b,e}=e^{-bf_e(X,Y_e)}/\int e^{-bf_e(X,v)}\dd v$ with a smooth function $f_e$. The logarithm of the denominator has as derivatives the cumulants of derivatives of $bf_e$, which are at most $C_{m}b^{m}$.
(iii) Each pair $(o,\varpi)$ has a fixed probability, so $|v-W_{e,o,\varpi}|^2\le Cf_e(X,v)=C\{E_e(X,v)+\min f_e\}$. Take $v=W_{e,o',\varpi'}$ as a trial and average over $(o',\varpi')$. This gives $\min f_e\le C\operatorname{avg}|W_{e,o,\varpi}-W_{e,o',\varpi'}|^2$. Two words have the same ends and differ by boundedly many faces of $D_e$.
\end{proof}

\subsection{Open sites and replacements}\label{ind:rule}

Let $R_A$ be the range in \pref{ind:falling} below. Fix $C_2^{\rm r}\ge76$ with $2C_2^{\rm r}>R_A$ and $C_0\ge20C_2^{\rm r}$, and write $C_2$ for $C_2^{\rm r}$ in this section and the next two. Then choose the number $q$ of \eqref{ind:contract}, then $\delta$, then $\eps_2\ll\delta$ and $\eps_1\ll\eps_2^2$.

Let $\chi:\R\to[0,1]$ be smooth and nondecreasing, zero on $(-\infty,1]$, one on $[\frac95,\infty)$ and $\chi(t)=e^{1-1/(t-1)}$ for $1<t\le\frac54$, with $\chi>0$ on $(1,\infty)$. For a site $z$ of the fine lattice put
\begin{equation}\label{ind:theta}
 m_z=\Big(\sum_{p\subset Q_{C_2}(z)}d_p^{\,n_1}\Big)^{1/n_1},\quad w_z=\sum_{p\subset Q_{C_0}(z),\,p\not\subset Q_{C_2}(z)}d_p^{\,2},\quad
 \theta_z=\chi(m_z/\delta)\,\chi(3-2w_z/\eps_1),
\end{equation}
where $n_1$ is an even integer, so large that $\max d_p\le m_z\le1.1\max d_p$ over $Q_{C_2}(z)$. $\theta_z$ is a smooth function of $X$, since $m_z$ is smooth where it is not zero. A site $z$ is \emph{open} if $\theta_z>0$, that is $m_z>\delta$ and $w_z<\eps_1$. It is \emph{ripe} if $\theta_z=1$, that is $m_z\ge\frac95\delta$ and $w_z\le\frac35\eps_1$.

\emph{Clusters.} Let $z,z'$ be open with $2C_2<d(z,z')\le C_0-C_2$. Then $Q_{C_2}(z')\subset Q_{C_0}(z)$ is disjoint from $Q_{C_2}(z)$. So $w_z\ge(\delta/1.1)^2>\eps_1$, a contradiction. Hence two open sites have distance at most $2C_2$ or more than $C_0-C_2\ge19C_2$. If $z,z'$ and $z',z''$ have distance at most $2C_2$, then $z,z''$ have distance at most $4C_2$, hence at most $2C_2$. So ``distance at most $2C_2$'' is an equivalence relation on the open sites. Its classes are the \emph{clusters}. Cubes $Q_{4C_2}(z)$ of different clusters are disjoint. If $z$ is open, all chords above $\delta$ in $Q_{C_0}(z)$ lie in $Q_{C_2}(z)$.

\emph{Fillings.} For a site $z$ and a signed permutation $\varrho$ of the axes let $\tau=\tau_{z,\varrho}$ be the image under $\varrho$ of a fixed coordinate tree of $Q_{C_0}(z)$ rooted at $z$. Let $X^\tau$ be the field on $Q_{C_0}(z)$ that is gauge equivalent to $X$, equal to one on $\tau$, by a gauge transformation that is one at $z$. A gauge transformation $h$ gives
\begin{equation}\label{ind:cov}
 (X^h)^\tau=\mathrm{Ad}_{h_z}X^\tau .
\end{equation}
Let $z$ be open. By averaging there is a cube $Q_s(z)$, $s\in[C_2+1,2C_2]$, with $W(X|\partial Q_s(z))\le C\eps_1$. By \pref{prop:filling} the links inside $Q_s(z)$ can be replaced such that the energy in $Q_{C_0}(z)$ is at most $C\eps_1$. Only the links on $\partial Q_s(z)$ matter here. Nothing is asked of the field inside.

The set of all tree forms $X^\tau$ of fields for which $z$ is open is relatively compact. Let $(X_a)_{a\in\mathsf A}$ be a finite $\eps_2$-net in it in the Euclidean norm of the links in $Q_{C_0}(z)$, the same one for all $z$ up to translation, and with an index that contains $\varrho$, so that the net is invariant under signed permutations. Let $U_a$ be $X_a$ refilled as above. So $W(U_a|Q_{C_0}(z))\le C\eps_1$.

A \emph{branch} at $z$ is $(z,a,g)$ with $a\in\mathsf A$, $g\in G$. Its weight and its replacement are
\begin{equation}\label{ind:branch}
 u_{z,a,g}(X)=\theta_z(X)\,\chi\big(3-|\mathrm{Ad}_g^{-1}X^\tau-X_a|^2/\eps_2^2\big),\qquad T_{z,a,g}X,
\end{equation}
where $T_{z,a,g}X$ is the field that has in the gauge $X^\tau$ the links of $\mathrm{Ad}_gU_a$ in the interior of $Q_{2C_2}(z)$ and the old links elsewhere, carried back to the gauge of $X$. The branch ``keep'' of a cluster $\gamma$ has $TX=X$ and
\begin{equation}\label{ind:keep}
 u_{\rm keep}(X)=\exp\Big\{-\psi_*\Big(1-\prod_{z\in\gamma}(1-\theta_z)\Big)\Big\},\qquad\psi_*>0\text{ fixed}.
\end{equation}

\begin{lemma}\label{ind:repl}
If $u_{z,a,g}(X)>0$, then $W(T_{z,a,g}X|Q_{C_0}(z))\le C\eps_2^2$. If a site of a cluster is ripe, some branch has the weight one.
\end{lemma}
\begin{proof}
Let $u_{z,a,g}(X)>0$. Then $|\mathrm{Ad}_g^{-1}X^\tau-X_a|^2<2\eps_2^2$. A face of $Q_{C_0}(z)$ has, in the gauge $X^\tau$, either only new links, or only old links, or both. New links are those of $\mathrm{Ad}_gU_a$. Outside $Q_{2C_2}(z)$ the fields $U_a$ and $X_a$ agree, so old links differ there from those of $\mathrm{Ad}_gU_a$ by at most $2\eps_2$. Hence each face product differs by at most $C\eps_2$ from that of $\mathrm{Ad}_gU_a$, and the number of faces is bounded. The energy is at most $2W(U_a)+C\eps_2^2\le C\eps_2^2$.
If $z$ is ripe, $\theta_z=1$. There is $a$ with $|X^\tau-X_a|\le\eps_2$, and then $u_{z,a,1}(X)=1$.
\end{proof}

\subsection{The kernel}

Choose for each cluster, independently, a branch: ``keep'' with the relative weight $u_{\rm keep}^b$, and $(z,a,g)$, $z\in\gamma$, with the relative weight $u_{z,a,g}^b\,\dd g$. Let $TX$ be $X$ after all replacements. They have disjoint supports at distance at least $10C_2$. Put
\begin{equation}\label{ind:khat}
 \widehat k_b(Y|X)=\E\big[k_b(Y|TX)\big].
\end{equation}
An edge $e$ reads a cluster if $e$ is within distance $2C_2+3$ of a member, in units of $X$. It reads at most one. So $\widehat k_b(Y|X)$ is the product of $k_{b,e}(Y_e|X)$ over the edges that read no cluster, and of one factor for each cluster,
\begin{equation}\label{ind:factor}
 \frac{A_\gamma}{B_\gamma},\quad A_\gamma=u_{\rm keep}^b\prod_ek_{b,e}(Y_e|X)+\sum_{z,a}\int u_{z,a,g}^b\prod_ek_{b,e}(Y_e|T_{z,a,g}X)\,\dd g,\quad
 B_\gamma=u_{\rm keep}^b+\sum_{z,a}\int u_{z,a,g}^b\dd g .
\end{equation}

\begin{proposition}\label{ind:K}
For $b\ge1$ the kernel $\widehat k_b$ has these properties.
\begin{enumerate}[label=\textup{(K\arabic*)}]
\item It is a positive continuous probability kernel, a product over clusters and edges. The factor of an edge is determined by $X$ within distance $\frac32C_0$ of the edge.
\item The factors that see no chord above $\delta/1.1$ in this neighbourhood equal those of $k_b$.
\item $\widehat k_b(Y^h|X^h)=\widehat k_b(Y|X)$ for every gauge transformation $h$ of the fine lattice, with $Y^h$ formed with the values of $h$ at the coarse sites.
\item It commutes with the symmetries of the coarse lattice.
\item The derivatives of $\log\widehat k_b$ of order $m$ in $X$ and $n$ in $Y$, $m+n\ge1$, are at most $C_{m,n}b^{m+n}$, and at most $Cb$ for $m+n=1$.
\item Each edge contributes a factor at least $e^{-Cb}$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{(K1)} For each choice of branches $k_b(\cdot|TX)$ is a probability density, so $\widehat k_b$ is one. It is positive since ``keep'' has the weight at least $e^{-\psi_*b}$. Continuity can fail only where a site $z$ begins or ceases to be open. There its branches have the weight zero. If other members of its cluster are open, the cluster goes on without it, and $1-\theta_z=1$ leaves $u_{\rm keep}$ unchanged. If not, $u_{\rm keep}=1$, the branches of the cluster vanish, and its factor is $\prod_ek_{b,e}(Y_e|X)$. An edge that reads a cluster is within $2C_2+3$ of an open site, whose cluster lies within $2C_2$ of this site and is determined by the field within $C_0$ of its members. So distance $C_0+4C_2+3\le\frac32C_0$ is enough.
\emph{(K2)} An open site has $m_z>\delta$, so there is a chord above $\delta/1.1$ within distance $C_2$ of it.
\emph{(K3)} $\theta_z$ and $u_{\rm keep}$ are gauge invariant. By \eqref{ind:cov} $u_{z,a,g}(X^h)=u_{z,a,h_z^{-1}g}(X)$, and in the gauge $(X^h)^\tau=\mathrm{Ad}_{h_z}X^\tau$ the new links of $T_{z,a,g}(X^h)$ are $\mathrm{Ad}_{h_z}\mathrm{Ad}_{h_z^{-1}g}U_a$. So $T_{z,a,g}(X^h)=(T_{z,a,h_z^{-1}g}X)^h$. The words satisfy $k_b(Y^h|X^h)=k_b(Y|X)$. Replace $g$ by $h_zg$ in the integrals. Haar measure does not change.
\emph{(K4)} Translations by three fine units and the signed permutations about a coarse site permute the sites $z$, the net, and the words with their uniform weights.

\emph{(K5)} Let $\xi=-\log\chi\in[0,\infty]$. Where $\chi>0$ the derivative of order $p$ of $\xi$ is at most $C_p(1+\xi)^{p+1}$, by the form of $\chi$ near one. So for $u=e^{-\xi_u}$, $u$ one of the weights \eqref{ind:branch}, the derivatives of $\xi_u$ in $X$ of order $p$ are at most $C_p(1+\xi_u)^{2p}$. The derivatives of order $p$ of $u^b=e^{-b\xi_u}$ are therefore at most $C_pb^p(1+\xi_u)^{C_p}u^b$ for $b\ge1$. Those of $u_{\rm keep}^b$ are at most $C_pb^pu_{\rm keep}^b$. By \lref{ind:pins}(ii) a derivative of order $(m,n)$ of a branch of $A_\gamma$ is at most $C_{m,n}b^{m+n}(1+\xi_u)^{C_m}$ times the branch.
By \lref{ind:pins}(i) each branch of $A_\gamma$ is at most $C b^Cu^b$, and ``keep'' gives $A_\gamma\ge e^{-C'b}$. Let $\Xi=2C'+C''$. If $\xi_u\le\Xi$, the power of $1+\xi_u$ is a constant. If $\xi_u>\Xi$, then $b^{C}(1+\xi_u)^{C_m}e^{-b\xi_u}\le C_me^{-b\xi_u/2+C\log b}\le C_me^{-C'b}$ for all $b\ge1$, with $C''$ large. This is at most $C_mA_\gamma$. So every derivative of $A_\gamma$ of order $(m,n)$ is at most $C_{m,n}b^{m+n}A_\gamma$. The same holds for $B_\gamma$. Hence the claim for $\log A_\gamma-\log B_\gamma$.
\emph{(K6)} The quotient \eqref{ind:factor} is a mean of products of factors $k_{b,e}\ge e^{-Cb}$.
\end{proof}

For a few statements the averaging with width five is used once. The construction is the same. This proves \pref{prop:healed} with $\frac95\delta$ for the number $\delta$ there. Half of it is $\frac9{10}\delta<\delta/1.1$, so (K2) applies if no chord is above it. The last sentence is \lref{ind:repl}: if a chord in $Q_{C_2}(z)$ is at least $\frac95\delta$ and $w_z\le\frac35\eps_1$, then ``keep'' has the relative weight at most $Cb^Ce^{-\psi_*b}$, and in all other branches the chords are replaced by a filling of energy at most $C\eps_2^2$. \qed

\subsection{The excess of the healed kernel}

Put $\psi_\alpha=-\log u_\alpha\in[0,\infty]$ for a branch $\alpha$, and
\begin{equation}\label{ind:Ehat}
 \widehat E(X,Y)=\min_{\alpha}\Big\{\sum_\gamma\big(\psi_{\alpha(\gamma)}-\min_{\alpha'}\psi_{\alpha'(\gamma)}\big)+\sum_eE_e(T_\alpha X,Y_e)\Big\},
\end{equation}
the minimum over the choices of one branch for each cluster. It is a sum of local nonnegative terms, one for each cluster and each edge that reads no cluster. We place the term of a cluster at one of its members. $\widehat E(X,Y|D)$ is the sum of the terms placed in $D$.

\begin{lemma}\label{ind:excess}
\begin{enumerate}[label=\textup{(e\arabic*)}]
\item[\textup{(e0)}] $|b^{-1}\log\widehat k_b+\widehat E|\le Cb^{-1}\log(1+b)$ for each cluster and each edge, $b\ge1$.
\item If a site of a cluster is ripe, then the term of the cluster is at least $\psi_*$, or the minimal branch in \eqref{ind:Ehat} is not ``keep''.
\item For every $X$ there is $Y$ with $\widehat E(X,Y)=0$. Such a $Y$ is called a \emph{best output} of $X$.
\item If no chord of $X$ exceeds $\delta/1.1$, then $\widehat E=\sum_eE_e$.
\item If $Y$ is a best output of $X$, then $\widehat E(X,Y')\le C|Y-Y'|^2$, where $|Y-Y'|^2$ is the sum over the edges. The same holds edge by edge and cluster by cluster.
\item $\widehat E(X^h,Y^h)=\widehat E(X,Y)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(e0) Consider one cluster. The least $\psi_\alpha$ is at most $\psi_*$, because of ``keep''. Let $\alpha$ be a branch with $\psi_\alpha\le C$. Near it $\psi$ and $T$ are Lipschitz in $g$, so on a ball of radius $1/b$ in $g$ the exponents change by $O(1)$. So $B_\gamma$ lies between $cb^{-C}e^{-b\min\psi}$ and $Ce^{-b\min\psi}$. The minimum in \eqref{ind:Ehat} is at most $C$, so a minimal branch has $\psi_\alpha\le C$, and in the same way, with \lref{ind:pins}(i), $A_\gamma$ lies between $cb^{-C}$ and $Cb^C$ times $\exp\{-b\min_\alpha(\psi_\alpha+\sum E_e)\}$.
(e1) For a ripe site $\theta_z=1$, so $\psi_{\rm keep}=\psi_*$, and $\min\psi=0$ by \lref{ind:repl}.
(e2) Take for each cluster a branch with least $\psi$ and then minima of $f_e(T_\alpha X,\cdot)$. (e3) is (K2). (e4) Let $\alpha$ be the branches with least $\psi$ for which $\sum E_e(T_\alpha X,Y_e)=0$, and use \lref{ind:pins}(iv). (e5) is the proof of (K3).
\end{proof}

\section{A local energy that does not rise}\label{sec:indC}

The energy $W$ may grow by a constant factor in one averaging step, and after many steps nothing would be left. The next proposition gives a comparable local energy for which the factor is one.

\begin{proposition}\label{ind:falling}
There are $R_A<\infty$, $c>0$ and continuous gauge invariant functions $A_x\ge0$ of fields, $x$ a site, covariant under translations, which read links within distance $R_A$ of $x$, with the following properties for all fields $X$, $Y$ on a lattice and the coarser one, with coarse periods at least six, and every set $D$ of coarse sites.
\begin{gather}
 A_x(X)\le\sum_{p\text{ at }x}d_p(X)^2,\qquad cW(X|D)\le\sum_{x\in D^{+8}}A_x(X),\label{ind:fallA}\\
 \sum_{x\in D}A_x(Y)\le\sum_{u\in(3D)^{+12}}A_u(X)+C\sum_{e\text{ at }D^{+1}}E_e(X,Y_e).\label{ind:fallB}
\end{gather}
\end{proposition}

Here ``at $x$'' means based at $x$. The proof has three steps. $R=8$ throughout, and $|\cdot|$ is the norm of the real space of matrices.

\subsection{Regular faces}

Let $M\ge1$, $\phi(t)=t^2/(1+Mt)$ and $\mathsf F(Z)=\phi(|Z|)$ for a matrix $Z$. The Hessian of $\mathsf F$ has at radius $t$ the radial eigenvalue $2(1+Mt)^{-3}$ and the tangential eigenvalue $(2+Mt)(1+Mt)^{-2}$. So it is at most two, and at least $\frac14$ for $Mt\le1$. Let $0<\delta'\le(9M)^{-1}$. For a coarse face $p$ let $B_p$ be the box of the four cells about its corners. Call $p$ \emph{regular} if all fine faces in $B_p$, of all orientations, have $d_f(X)\le\delta'$.

\begin{lemma}\label{ind:regular}
There are $M$, then $\delta'$, and $C_1$ with the following property. For every set $\mathcal P$ of regular coarse faces, $\mathcal N$ the set of fine faces in $\bigcup_{\mathcal P}B_p$ and $\mathcal L$ the set of the coarse edges of the faces in $\mathcal P$,
\begin{equation}\label{ind:reg}
 \sum_{p\in\mathcal P}\phi(d_p(Y))\le\sum_{f\in\mathcal N}\phi(d_f(X))+C_1\sum_{e\in\mathcal L}E_e(X,Y_e).
\end{equation}
\end{lemma}
\begin{proof}
Constants $C$ in this proof do not depend on $M$ and $\delta'$ as long as $9M\delta'\le1$.

\emph{Weights.} For an offset $o$ the face $p$ has the translated square of side three with lower corner $3x+o$, which consists of nine fine faces parallel to $p$ in $B_p$. Let $T_{pf}$ be the probability that $f$ belongs to it, for uniform $o$. Then $\sum_fT_{pf}=9$. For a fixed $f$ and each of the nine positions in a square there is exactly one pair $(p,o)$, so $\sum_pT_{pf}=\frac19$ over all coarse faces. Put
\[
 w_f=\sum_{p\in\mathcal P}9T_{pf}\le1,\qquad\pi_{pf}=\tfrac19T_{pf},\quad\sum_f\pi_{pf}=1 .
\]
Each positive $T_{pf}$ is at least $\frac1{81}$.

\emph{The mean flux.} For $p\in\mathcal P$ let $D_p$ be the largest chord in $B_p$. In a coordinate tree gauge of $B_p$ with value one at the lower corner of $p$ all links in $B_p$ are within $CD_p$ of one. Let $Z_f=X_f-1$ in this gauge, and
\[
 m_p=\sum_fT_{pf}Z_f=\sum_f\pi_{pf}9Z_f,\qquad J_p=\sum_f\pi_{pf}\mathsf F(9Z_f)-\mathsf F(m_p).
\]
All arguments of $\mathsf F$ here have norm at most $9\delta'\le1/M$, so
\begin{equation}\label{ind:J}
 J_p\ge\tfrac18\sum_f\pi_{pf}|9Z_f-m_p|^2 .
\end{equation}

\emph{The output.} For $e\in\mathcal L$ let $U_e$ minimize $f_e(X,\cdot)$. It is the point of $G$ closest to the mean of the words, which is within $CD_p$ of one. For small $\delta'$ it is unique, depends smoothly on the mean, and $|Y_e-U_e|^2\le CE_e$. Near $U_e$ this follows from the lower bound of the Hessian, and for the other $Y_e$ from compactness. Let $r_e$ be the projection of $Y_eU_e^{-1}-1$ to $\fg$. For all $g\in G$ the distance from $g-1$ to its projection is at most $C|g-1|^2$. So $|Y_eU_e^{-1}-1-r_e|\le CE_e$. The projection also gives $U_e-1=\operatorname{avg}(W_e-1)+O(D_p^2)$. In the gauge of $B_p$, with $r_{pe}$ the transported $r_e$ and $\eps_{pe}=\pm1$ the direction in which $p$ traverses $e$,
\begin{equation}\label{ind:outface}
 Y_p-1=m_p+\sum_{e\subset p}\eps_{pe}r_{pe}+O\Big(D_p^2+\sum_{e\subset p}E_e\Big).
\end{equation}
Indeed, expand the product of the four links. Products of two small quantities are at most the remainder. The means of the words are taken with one offset and one order for the four edges. Up to $O(D_p^2)$ words are additive, the arms cancel in the sum, and the straight parts bound the translated square, whose flux is the sum of its nine $Z_f$ up to $O(D_p^2)$.

Let $H_p=\nabla\mathsf F(m_p)$, $|H_p|\le2|m_p|\le18D_p$. By Taylor's formula, \eqref{ind:outface}, $|r_e|^2\le CE_e$ and $E_e\le C$,
\begin{equation}\label{ind:taylor}
 \phi(d_p(Y))\le\mathsf F(m_p)+\sum_{e\subset p}\eps_{pe}\langle H_p,r_{pe}\rangle+C\Big(D_p^3+\sum_{e\subset p}E_e\Big).
\end{equation}

\emph{The linear terms.} Let $e\in\mathcal L$ have the direction $\mu$ and consider the two faces $p,q$ in the plane $\mu\nu$ that contain $e$. They traverse $e$ in opposite directions. Let $H_p^e$ be $H_p$ carried to the frame at the initial point of $e$. The supports of $T_{p\cdot}$ and $T_{q\cdot}$ have a common fine face $f$ in the two cells of $e$: in the direction $\nu$ the bases fill the intervals $[-1,3]$ and $[-4,0]$ relative to the cell of $e$, and in the other directions they are the same.

If $p,q\in\mathcal P$, the two terms give $\pm\langle H_p^e-H_q^e,r_e\rangle$. By \eqref{ind:J} $|9Z_f-m_p|^2\le CJ_p$, so $H_p$ is within $CJ_p^{1/2}$ of $\nabla\mathsf F(9Z_f)$. The same holds for $q$. The values of $Z_f$ in the two frames, both carried to the frame at $e$, differ by a conjugation along paths in $B_p\cup B_q$. Comparing both with one path inside $B_p\cap B_q$ one sees that they differ by at most $C(D_p+D_q)d_f$. Hence
\[
 |H^e_p-H^e_q|^2\le C(J_p+J_q+D_p^4+D_q^4).
\]
If $q\notin\mathcal P$, then $1-w_f\ge9T_{qf}\ge\frac19$, and $|H_p|^2\le C(J_p+d_f^2)\le C\{J_p+(1-w_f)d_f^2\}$. Each face and edge is used a bounded number of times. By Cauchy's inequality the sum over $\mathcal P$ of the linear terms in \eqref{ind:taylor} is at most
\[
 \tfrac12\sum_{\mathcal P}J_p+\tfrac14\sum_{\mathcal N}(1-w_f)d_f^2+C\sum_{\mathcal P}D_p^4+C\sum_{\mathcal L}E_e .
\]

\emph{Conclusion.} By the definition of $J_p$ and $w_f$, $\sum_{\mathcal P}\mathsf F(m_p)=\sum_{\mathcal N}w_f\phi(9d_f)/81-\sum_{\mathcal P}J_p$. For $t\le\delta'$ one has $\phi(9t)/81=t^2/(1+9Mt)\ge\frac12t^2$, so $\frac14(1-w_f)d_f^2\le(1-w_f)\phi(9d_f)/81$. Therefore
\[
 \sum_{\mathcal P}\phi(d_p(Y))\le\sum_{\mathcal N}\tfrac1{81}\phi(9d_f)+C\sum_{\mathcal P}D_p^3+C\sum_{\mathcal L}E_e .
\]
Finally $\phi(t)-\frac1{81}\phi(9t)=\dfrac{8Mt^3}{(1+Mt)(1+9Mt)}\ge2Mt^3$ for $9Mt\le1$, and $\sum_{\mathcal P}D_p^3\le C\sum_{\mathcal N}d_f^3$. Choose $M$ with $2M$ above this constant.
\end{proof}

\subsection{A capped energy}

Let $h_0=\phi(\delta')$ and, for a field $X$, $m_x(X)=\sum_{p\text{ at }x}\phi(d_p(X))\le24$. We work on $\Z^4$ with periodic data. Consider arrays $a$ with
\begin{equation}\label{ind:cap}
 0\le a_x\le m_x,\qquad\sum_{x\in C}a_x\le h_0\quad\text{for }\operatorname{diam}C\le R .
\end{equation}
Tile $\Z^4$ by boxes of nine sites a side and colour them with the $16$ parities of their indices. Visit the colours in a fixed order and the sites of a box in lexicographic order. Give each site the largest value allowed by \eqref{ind:cap}, where sites not yet visited count as zero. Boxes of one colour have distance at least ten and do not influence each other. The value at $x$ depends on the data within distance $16\cdot16$. It is a continuous function of them, as it is made with sums and minima. If in the end $a_x<m_x$, then $x$ lies in a \emph{tight} set: $\operatorname{diam}C\le R$ and $\sum_Ca=h_0$. This was so when $x$ was visited, and later steps cannot change it.

\begin{lemma}\label{ind:arrays}
Let $0\le z_x\le m_x$ and $\sum_{x\in C}z_x\le h_0$ whenever $\operatorname{diam}C\le2R$. Then $\sum_Tz\le\sum_{T^{+R}}a$ for every finite $T$.
\end{lemma}
\begin{proof}
Put $z=0$ off $T$. Let $l=\min(z,a)$, $d=z-l$, $s=a-l$. If $d_i>0$, then $a_i<z_i\le m_i$, and $i$ lies in a tight set $C_i$. For $j\in C_i$ let $B(j)=\{k:|k-j|_\infty\le R\}\supset C_i$, a set of diameter $2R$. So
\[
 \sum_{k\in C_i}s_k=h_0-\sum_{C_i}l_k\ge\sum_{B(j)}z_k-\sum_{B(j)}l_k=\sum_{k\in B(j)}d_k\ge d_i>0 .
\]
Distribute $d_i$ over $C_i$ in proportion to $s$. The site $j$ receives at most $s_j\sum_{i\in B(j)}d_i\big/\sum_{B(j)}d_k\le s_j$. All receivers lie in $T^{+R}$. So $\sum_Tz=\sum_T(l+d)\le\sum_{T^{+R}}(l+s)$.
\end{proof}

Let $A_x$ be the average of $a_x$ over the $18^4$ translates of the tiling. $A$ is covariant under translations, has the periods of the data, and \eqref{ind:cap} and \lref{ind:arrays} hold for $A$ in place of $a$, as they are preserved by averages. For periodic data and a periodic set $T$ one applies \lref{ind:arrays} on a large common period and divides by the number of copies.

\begin{proof}[Proof of \pref{ind:falling}]
The first bound in \eqref{ind:fallA} is \eqref{ind:cap}. For the second one take $z=cm$ with $c=h_0/(24(2R+1)^4)$ in \lref{ind:arrays}, and $m_x\ge(1+2M)^{-1}\sum_{p\text{ at }x}d_p^2$.

For \eqref{ind:fallB} split $A_x(Y)$, $x\in D$, among the faces at $x$ in proportion to $\phi(d_p(Y))$, and let $\mathsf u_p\le\phi(d_p(Y))$ be the shares. We distribute them over fine faces in $B_p$ and coarse edges of $p$, such that a fine face $f$ receives at most $\phi(d_f(X))$ and an edge at most $C_1E_e$. \emph{Regular} $p$: for every set $\mathcal P$ of regular faces the sum of $\mathsf u_p$ is at most the capacity of all its receivers, by \lref{ind:regular}. By the theorem on maximal flows and minimal cuts a distribution exists, and it uses only fine faces with $d_f(X)\le\delta'$. \emph{The other} $p$: there is $f\subset B_p$ with $d_f(X)>\delta'$. Give all of $\mathsf u_p$ to one such $f$. Its base $v$ satisfies $|v-3x|_\infty\le4$. So all $x$ that give to $f$ lie in a set of diameter at most $\frac83$, and by \eqref{ind:cap} for $A(Y)$ it receives at most $h_0=\phi(\delta')\le\phi(d_f(X))$.

Let $z_v$ be what the fine faces at $v$ receive. Then $z_v\le m_v(X)$. If $C$ is a set of fine sites of diameter at most $2R$, the $x$ that give to it lie in a set of diameter at most $(2R+8)/3=R$, so $\sum_Cz\le\sum A_x(Y)\le h_0$. The support of $z$ lies in $(3D)^{+4}$. \lref{ind:arrays} for the fine field gives $\sum z\le\sum_{(3D)^{+12}}A_u(X)$. The edges are based in $D^{+1}$.
\end{proof}

\subsection{Histories of bounded depth}\label{ind:hist}

Let $h=j-r\ge0$. A \emph{history} of $Y$ is $X=(X_h,\dots,X_{j-1})$ with $X_j=Y$, a field for each level. In a system of level $j$ the prescribed links are part of it. Put
\begin{equation}\label{ind:Phi}
 \Phi_Y(X)=\varphi_h(X_h)+\sum_{l=h}^{j-1}\widehat E(X_l,X_{l+1}),\qquad
 H_X(D)=W(X_h|3^rD)+\sum_{l=h}^{j-1}\widehat E\big(X_l,X_{l+1}|3^{j-l}D\big)
\end{equation}
for a set $D$ at level $j$. In the first sum only terms with a free link count.

\begin{lemma}[Minimization]\label{ind:lapl}
Let $m',r<\infty$, $\tau>0$ and $b_j\ge B[m',r,\tau]$. Prescribe all columns off $Q_{m'}$, and the levels below $h$ as in a system of level $h$ \textup{(}$h>0$\textup{)}. Given $Y$, the free part of the history has $\Phi_Y\le\min\Phi_Y+\tau$ except with probability $e^{-\tau b_j/3}$. If $Z=Y$ off $Q_{m'/2}$, then
\begin{equation}\label{ind:lap2}
 \varphi_j(Z)-\varphi_j(Y)\le\sup\{\min\Phi_Z-\min\Phi_Y\}+\tau ,
\end{equation}
the supremum over the values of the prescribed columns. The first claim also holds if the history is restricted to sets that contain, with each point, a fixed share of the ball of radius $1/b$ about it.
\end{lemma}
\begin{proof}
The joint density of the free part is $\widehat p_h\prod_l\widehat k_{b_l}$. The derivative of $\log\widehat p_h$ in a link is the conditional mean of the derivative of the last factor $\widehat k_{b_{h-1}}$, so it is at most $Cb_h$ by (K5). At $h=0$ this is a property of the class $\cA$. So $\varphi_h$ changes by at most $C[m',r]$ when the free links change. Since $|b_h-b_j|\le C(r+1)$, writing $b_j\varphi_h$ for $b_h\varphi_h$ costs a factor $e^{O(C[m',r])}$ and a factor that depends only on the prescribed links below level $j$. The second one cancels in the law and in the quotient below. So with \lref{ind:excess}(e0) and $|b_l-b_j|\le C(r+1)$ the density is, up to this factor, $\exp\{-b_j\Phi_Y+O(C[m',r]\log b_j)\}$, and $b_j\Phi_Y$ is Lipschitz with a constant $Cb_j$. The dimension $n$ of the free part is bounded. A ball of radius $1/b_j$ about a minimum has the measure at least $cb_j^{-n}$. So the integral of the density lies between $e^{-b_j\min\Phi_Y\mp C[m',r]\log b_j}$, and the part with $\Phi_Y>\min\Phi_Y+\tau$ contributes at most $e^{-b_j(\min\Phi_Y+\tau)+C[m',r]\log b_j}$. For \eqref{ind:lap2} take the quotient of the two integrals for each value of the columns off $Q_{m'}$. The remaining factors are the same for $Y$ and $Z$. Then integrate over the outer columns.
\end{proof}

\begin{lemma}[Energy, uniform in the depth]\label{ind:energy}
$W(X_l|3^{j-l}D)\le C\,H_X(D^{+C})$ for $h\le l\le j$. $C$ does not depend on $r=j-h$.
\end{lemma}
\begin{proof}
Let $\alpha$ be a minimal branch in \eqref{ind:Ehat} for $(X_l,X_{l+1})$. Use \eqref{ind:fallB} for $T_\alpha X_l$. Since $2C_2>R_A$, $A_u(T_\alpha X_l)=A_u(X_l)$ unless $u\in Q_{4C_2}(z)$ for a cluster where a replacement was made. Over $Q_{4C_2}(z)$ the sum of $A_u(X_l)$ is at least $c\delta^2$ by \eqref{ind:fallA}, since $z$ is open. The sum of $A_u(T_\alpha X_l)$ is at most $C\eps_2^2$ by \lref{ind:repl}, which is smaller. So a replacement lowers the sum of $A$ over every set that contains $Q_{4C_2}(z)$. These cubes are disjoint for different clusters. Enlarge $(3D)^{+12}$ to a set between $(3D)^{+12}$ and $(3D)^{+9C_2}$ that contains each of them that it meets. So
\[
 \sum_{D}A_x(X_{l+1})\le\sum_{(3D)^{+9C_2}}A_u(X_l)+C\,\widehat E\big(X_l,X_{l+1}|(3D)^{+C}\big).
\]
Iterate this down to the level $h$. At level $l$ the set is $3^{j-l}D$ enlarged by at most $9C_2(1+3+\dots+3^{j-l-1})\le5C_2\,3^{j-l}$. The factor of the first sum is one in each step. Use \eqref{ind:fallA} at both ends.
\end{proof}

Both sides are sums over sets, so the lemma holds for sets with their columns of every shape. In particular, for a cube $D$ and the layer $\mathcal L$ about its boundary.

\section{Joining two histories}\label{sec:indD}

A history is changed inside a cube so that it ends in another field. The cost has to be bounded by the energy near the cut, with a constant that does not see the number of levels. From the proof of \pref{prop:filling} we use the filling of a mesh, \lref{lem:fil-mesh}, the pulled back field and the collar, Lemmas~\ref{lem:fil-pull} and~\ref{lem:fil-collar}, and the bound for the largest chord, \lref{lem:fil-max}.

\begin{lemma}[Joining, uniform in the depth]\label{ind:join}
There is $C_*=C_*[\dP]$ with the following property. Let $X$ be a history of $Y$ from the level $h=j-r$ to $j$, let $Z=Y$ off $Q_s$, $t\ge s+C_*$, $\mathcal L=Q_{t+C_*}\setminus Q_{t-C_*}$, with free columns over $Q_{t+C_*}$, and
\begin{equation}\label{ind:calB}
 \mathcal E=W(Z|Q_{t+C_*})+H_X(\mathcal L).
\end{equation}
There is a history $X'$ of $Z$ that equals $X$ off the columns of $Q_t$ and has $H_{X'}(Q_{t+C_*})\le C\mathcal E$. If $K(X_h)\le v$ over $\mathcal L$, then $K(X'_h)\le C(v+9^{-r})$ over $Q_t$. $C$ does not depend on $r$.
\end{lemma}

The proof has seven parts. In it $n=3^r$, positions are in units of level $h$, and $D$ is a set of sites of level $j$. For a link $e'$ of level $l+1$ let its \emph{local cost} be $W(X_l)$ on the faces within distance $C$ of $3e'$ plus the terms of $\widehat E(X_l,X_{l+1})$ within this distance. The local cost of a site $p$ of level $l+1$ is the same with $3p$ for $3e'$. For every word of $e'$
\begin{equation}\label{ind:onelink}
 |X_{l+1,e'}-W_{e',o,\varpi}(X_l)|^2\le C\{\text{local cost of }e'\}.
\end{equation}
If $e'$ reads no cluster or the minimal branch is ``keep'', this is \lref{ind:pins}(iii). Otherwise there is an open site near $e'$, the local cost is at least $c\delta^2$, and the left side is at most four. By \lref{ind:energy} the local costs of the links and sites of one level over $D$ add up to at most $CH_X(D^{+C})$.

\subsection{Random lines}

\emph{(a) Lines with random ends.} Let $o_h,\dots,o_{j-1}$ be independent uniform offsets in $\{-1,0,1\}^4$ with independent uniform orders $\varpi_l$. For a site $y$ of level $j$ let $p_j=y$, $p_l=3p_{l+1}+o_l$. So $p_h=ny+o$, $o=\sum_l3^{l-h}o_l$, and $o$ is uniform on the integer points with $|o_k|\le(n-1)/2$. We condition on $|o_k|\le\frac38n$ for all $k$, an event of probability at least $c$. This multiplies means of nonnegative functions at most by $1/c$.
The \emph{arm} at level $l$ is the product in $X_l$ along the path from $3p_{l+1}$ to $p_l$ in the order $\varpi_l$. Let $g_y$ be the product of the arms for $l=j-1,\dots,h$, and $S^o_e(X_h)$ for $e=(y,y+\mu)$ the product of $X_h$ along the straight line from $ny+o$ to $n(y+\mu)+o$. Then
\begin{equation}\label{ind:line}
 \E\sum_{e\subset D}|g_y^{-1}Y_eg_{y+\mu}-S_e^o(X_h)|^2\le CH_X(D^{+C}).
\end{equation}
Indeed, let $m=j-l-1$. The straight line of level $l+1$ from $p_{l+1}(y)$ to $p_{l+1}(y+\mu)$ has $3^m$ links. Replace each of them by its word in $X_l$ with the offset $o_l$ and the order $\varpi_l$. Arms of consecutive words cancel, those at the two ends become factors of $g_y$ and $g_{y+\mu}$, and the line of level $l$ is left. By \eqref{ind:onelink} the error is at most $C$ times the sum over the line of the roots of the local costs. The position of the line is uniform on $81^m$ points up to a constant, and a given link lies on it for at most $3^m$ of them. So it is met with probability at most $C27^{-m}$, for boundedly many $e$. By Cauchy's inequality the mean square of the error, summed over $e$, is at most $3^m\cdot C27^{-m}H_X(D^{+C})$. The roots $C3^{-m}H_X(D^{+C})^{1/2}$ add up by Minkowski's inequality.

With fixed ends this would fail. If a bad link sits at the root at every level, the arms would meet it at every level.

\emph{(b) Two offsets.} Let $o'$ be a second family with the same law, independent of the first, with its own orders, points $p'_l$ and arms, and let $g'_y$ be the product of these arms. Let $\gamma_l$ be the product in $X_l$ along the coordinate path from $p'_l$ to $p_l$. Then
\begin{equation}\label{ind:two}
 \E\sum_{y\in D}|\mathsf u_y-1|^2\le CH_X(D^{+C}),\qquad\mathsf u_y=g'_y\,\gamma_h\,g_y^{-1}.
\end{equation}
Indeed, let $\mathsf u^{(l)}$ be the same product with the arms of the levels at least $l$ only, and with $\gamma_l$. Then $\mathsf u^{(j)}=1$ and $\mathsf u^{(h)}=\mathsf u_y$. To pass from $\mathsf u^{(l+1)}$ to $\mathsf u^{(l)}$, replace the links of $\gamma_{l+1}$, at most $4\cdot3^m$, by their words with $o_l,\varpi_l$. The inner arms cancel, also at corners. What is left is the arm by $o_l$ at $3p'_{l+1}$, followed by the path of $\gamma_{l+1}$ enlarged by three and moved by $o_l$. Compare this with the arm by $o'_l$ followed by $\gamma_l$. Both paths have the same ends and a bounded distance, so they bound a strip of at most $C3^m$ faces near $\gamma_{l+1}$. Hence $|\mathsf u^{(l)}-\mathsf u^{(l+1)}|$ is at most $C$ times the sum over the links and sites of $\gamma_{l+1}$ of the roots of the local costs. If $p_{l+1}=p'_{l+1}$, the path $\gamma_{l+1}$ is this one site, and the two arms and $\gamma_l$ bound boundedly many faces near $3p_{l+1}$. On the piece of $\gamma_{l+1}$ in the direction $k$ each of the other three coordinates is a coordinate of $p_{l+1}$ or of $p'_{l+1}$. So a given link or site is met with probability at most $C27^{-m}$, for boundedly many $y$. The mean square is again at most $3^m\cdot C27^{-m}H_X(D^{+C})$.

\subsection{The cut and the new first field}

\emph{(c) The cut.} Let $M_o$ be the cell complex of the lattice $n\Z^4+o$, and $\Sigma_1,\Sigma_2$ the unions of its one-cells and two-cells. Let $W_k$ be the energy of $X_h$ on the $k$-cells of $M_o$ over $\mathcal L$, and $W_3(\Sigma,q)$ that on the three-cells over $\mathcal L$ within distance $Cq$ of $\Sigma$. A unit face lies in a three-cell with probability at most $C/n$, as one of its coordinates has to agree with $o$ modulo $n$, and in a two-cell with probability at most $C/n^2$. It lies in a three-cell and within $Cq$ of $\Sigma_2$ with probability at most $Cq/n^2$, and within $Cq$ of $\Sigma_1$ with probability at most $Cq^2/n^3$. So
\begin{equation}\label{ind:cut}
 nW_3+n^2W_2+\sum_{q=1,2,4,\dots\le n}\Big\{\frac{n^2}qW_3(\Sigma_1,q)+nW_3(\Sigma_2,q)\Big\}\le CH_X(\mathcal L)
\end{equation}
holds in mean. By Markov's inequality there is an $o$ for which it holds, for which the left side of \eqref{ind:line} without the mean is at most $CH_X(\mathcal L)$ for the edges in a slightly thinner layer, and for which \eqref{ind:two} holds there as a mean over $o'$. Fix this $o$ and its orders. In the same way one has, by $W_3(\Sigma_1,q)\le Cqn^{-2}H_X(\mathcal L)$ for each $q$,
\begin{equation}\label{ind:cut2}
 n\Big(\sum_{q\le n}W_3(\Sigma_1,q)^{1/2}\Big)^2\le CH_X(\mathcal L).
\end{equation}

Let $\mathsf Q$ be the cube of $M_o$ whose corners are the points $ny+o$ with $y_k\in\{a_k,a'_k\}$, and $\Gamma$ its boundary, chosen in the columns over $Q_{t-3C_0+1}\setminus Q_{t-3C_0-1}$. A root $y$ is \emph{inner} if $a_k\le y_k\le a_k'$ for all $k$, and \emph{outer} otherwise. For an outer root some $y_k\le a_k-1$ or $y_k\ge a_k'+1$. Since $|o_k|\le\frac38n$, the block $y+[-\frac12,\frac12]^4$ has distance at least $\frac12-\frac38=\frac18$ from $\mathsf Q$, in units of level $j$.

\emph{(d) The filling.} Keep $X_h$ on $\Gamma$ and outside $\mathsf Q$. Assign products $a_e$ to the edges of $M_o$ in $\mathsf Q$. On $\Gamma$ take $a_e=S^o_e(X_h)$. On the other edges take $a_e=g_y^{-1}Z_eg_{y'}$, where $g_y$ is replaced by one at inner roots that are not over the thinner layer. Let $a_D$ be the product of the $a_e$ around a two-cell $D$ of $M_o$. Near $\Gamma$ one has $Z=Y$. So $a_D$ is conjugate to the product of $Z$ around a face of level $j$, up to the errors in \eqref{ind:line} for the edges of $D$ on $\Gamma$, and
\begin{equation}\label{ind:assigned}
 \sum_{D\subset\mathsf Q}|1-a_D|^2\le C\mathcal E .
\end{equation}

\emph{The mesh.} Let $n\ge64$ and let $H$ be the power of two in $(n/128,n/64]$. Take a corner of $\mathsf Q$ as the origin, so that $\mathsf Q=[0,\widehat n]^4$, $\widehat n\ge2n$ is a multiple of $n$, and the hyperplanes $x_k\in n\Z$ cut out the cells of $M_o$ in $\mathsf Q$. Let $t(x)$ be the distance to $\Gamma$. In $\{t\le H\}$ take the cells of Subsection~\ref{ss:fil-collar} for the cube $\mathsf Q$, with partitions $\mathcal P_h$ that contain all multiples of $n$. This is possible: these points cut $[2H,\widehat n-2H]$ into intervals of length at least $62H$, which can be divided into intervals with lengths in $[H,2H]$, and the later partitions are refinements. In $\{t\ge H\}=[H,\widehat n-H]^4$ take the products of the intervals between neighbouring points of
\[
 \{H,\,n,\,2n,\dots,\widehat n-n,\,\widehat n-H\},
\]
and their faces, where the faces in $\mathsf S_H=\{t=H\}$ are divided as they are in the collar. The sides of these cells have lengths in $[H/2,n]$, and at least one. So with $h_D=n$ for the cells in $\{t\ge H\}$ the whole is a $c_0$-mesh of $\mathsf Q$ with $c_0=256$, and each cell of $M_o$ in $\mathsf Q$ is a union of cells of the mesh.

\emph{The products.} Let $V^w$ be the field of \lref{lem:fil-pull} for $\mathsf Q$ and $U=X_h$ on $\Gamma$, with $w$ uniform in $[-\widehat n/8,\widehat n/8]^4$. An edge in $\{t\le H\}$ gets the product of $V^w$ along it. An edge of the mesh that is not in $\{t\le H\}$ has transversal coordinates in $\{n,\dots,\widehat n-n\}$. So it is a part of one edge $e\not\subset\Gamma$ of $M_o$, and the rest of $e$ is empty or lies in the collar, at the end of $e$ on $\Gamma$. It gets the product for which the product along $e$ is $a_e$. Since $V^w=X_h$ on $\Gamma$, the products along all edges of $M_o$ in $\mathsf Q$ are the assigned ones.

\emph{The holonomies.} Let $U_D$ be the product around a two-cell $D$ of the mesh. If $D\subset\{t\le H\}$, then $U_D=V^w_D$. By \eqref{eq:fil-collar}, with the set of all two-cells of one shell with $t\le H$ for $\Delta$, and by summation over the shells, the squares $|1-V^w_D|^2$ of all these cells add up in mean to at most $CHW(X_h|\Gamma)\le CnW_3\le C\mathcal E$. If $D\not\subset\{t\le H\}$, its two transversal coordinates are in $\{n,\dots,\widehat n-n\}$, since otherwise $D\subset\mathsf S_H$. So $D=D'\cap\{t\ge H\}$ for a two-cell $D'\not\subset\Gamma$ of $M_o$. The set $D'\cap\{t\le H\}$ is empty, or a strip $\Sigma_e$ of depth $H$ over an edge $e$ of $D'$ on $\Gamma$, or the union of two such strips that meet at a corner. It is simply connected. Hence
\begin{equation}\label{ind:strips}
 |1-U_D|\le|1-a_{D'}|+\sum_{e\subset D'\cap\Gamma}\ \sum_{p\subset\Sigma_e}d_p(V^w).
\end{equation}
Let $W_3(e,q)$ be the energy of $X_h$ on $\Gamma$ within distance $Cq$ of $e$. There are at most $Cnq$ faces $p\subset\Sigma_e$ at depth about $q$. By \eqref{eq:fil-pull} the sum of $\E\,d_p(V^w)^2$ over them is at most $Cq^{2}\cdot q^{-3}W_3(e,q)$, since at most $Cq^2$ of them are within $Cq$ of a given face of $\Gamma$. So the root of the mean square of the sum of their chords is at most $C\{nq\cdot q^{-1}W_3(e,q)\}^{1/2}$. By Minkowski's inequality for the sum over $q=1,2,4,\dots\le H$
\[
 \E\sum_e\Big(\sum_{p\subset\Sigma_e}d_p(V^w)\Big)^2\le Cn\Big(\sum_{q\le H}\Big(\sum_eW_3(e,q)\Big)^{1/2}\Big)^2\le Cn\Big(\sum_{q\le n}W_3(\Sigma_1,q)^{1/2}\Big)^2\le C\mathcal E,
\]
by \eqref{ind:cut2}, since a face of $\Gamma$ is within $Cq$ of boundedly many $e$ for $q\le n$. With \eqref{ind:assigned} the sum of $|1-U_D|^2$ over all two-cells of the mesh has a mean at most $C\mathcal E$.

\emph{The field.} Choose $w$ such that this sum, and the two sums in the proof of \eqref{ind:cells} below, are at most $C\mathcal E$. Fill the mesh by \lref{lem:fil-mesh}. Let $X'_h$ be the new field. It agrees with $X_h$ on $\Gamma$ and outside $\mathsf Q$, and $W(X'_h|3^rQ_{t+C_*})\le C\mathcal E$. In the collar its chords are at most $CK(X_h|\Gamma)$, by the second part of \eqref{eq:fil-collar} and \eqref{eq:fil-mesh}. In the other cells they are at most $Cn^{-2}=C9^{-r}$.

For $n<64$ take for the mesh the cells of $M_o$ in $\mathsf Q$, where the faces in $\Gamma$ are divided into unit cells, with $h_D=1$ and $c_0=64$. The links on $\Gamma$ are those of $X_h$, and the other edges get the products $a_e$. All constants may depend on $n$ here, and $9^{-r}\ge c$.

With $W_k$ now the energy of $X'_h$ on the $k$-cells of $M_o$ over $Q_{t+C_*}$,
\begin{equation}\label{ind:cells}
 W_4+nW_3+n^2W_2\le C\mathcal E .
\end{equation}
Outside $\mathsf Q$ and on $\Gamma$ this is \eqref{ind:cut}. Put $\epsilon_D=\sum|1-U_{D''}|$ over the two-cells $D''\subset D$ of the mesh. In a cell $D$ of side comparable to $n$ the unit chords are at most $C\epsilon_Dn^{-2}$. So its three-cells have energy at most $C\epsilon_D^2n^{-1}$ and its two-cells $C\epsilon_D^2n^{-2}$. In the collar a three-cell of $M_o$ that is not in $\Gamma$ stands on $\Sigma_2$. It meets a cell $D$ of side $q$ in at most $Cq^3$ faces with chords at most $C\epsilon_Dq^{-2}$. So the collar contributes to $nW_3$ at most $C\sum_qnq^{-1}\sum\epsilon_D^2$ over the cells $D$ of side $q$ within $Cq$ of $\Sigma_2$. By \eqref{eq:fil-collar} the mean of this is at most $C\sum_qnW_3(\Sigma_2,q)$. In the same way the contribution to $n^2W_2$ has a mean at most $C\sum_qn^2q^{-2}\cdot qW_3(\Sigma_1,q)$. Both are bounded by \eqref{ind:cut}.

\subsection{The later levels and the end}

\emph{(e) Later levels.} Let $\mathcal R_h=\mathsf Q$. For $l=h,\dots,j-1$ let $X'_{l+1}$ be given by a best output of $X'_l$ in all factors that read a link in $\mathcal R_l$, by $X_{l+1}$ elsewhere, and let $\mathcal R_{l+1}$ be the set of the edges of these factors. The factors have range $\frac32C_0$. So $\mathcal R_l$ lies within $2C_0$ units of level $l$ of the cube $\mathsf Q$, and all changes lie over $Q_{t-C_0+2}$. Let $\widetilde Y=X'_j$. As a history of $\widetilde Y$, $X'$ has $H_{X'}(Q_{t+C_*})\le C\mathcal E$, because new factors have excess zero and the others over $Q_{t+C_*}$ are factors of $X$ over $\mathcal L$, if $C_*>3C_0+2$.

Apply (a) to $X'$ with the offsets $o'$, and let $\widetilde g_y$ be the product of the arms in $X'$. Let $P_y$ be the product in $X'_h$ along the coordinate path from $ny+o'$ to $ny+o$. Then
\begin{equation}\label{ind:move}
 \E_{o'}\sum_e|P_y^{-1}S_e^{o'}(X'_h)P_{y'}-S_e^o(X'_h)|^2\le C\{W_4+nW_3+n^2W_2\}\le C\mathcal E .
\end{equation}
Indeed the line in the direction $\mu$ is moved by one coordinate at a time. A move along $\mu$ changes nothing. Each other move sweeps a strip of at most $n^2$ faces. In the first strip the two coordinates normal to it are coordinates of $o'$, in the second one of them has the value of $o$, in the third both have. So a given face is in the first strip with probability $Cn^{-2}$. The second strip lies in a three-cell, and the probability is $Cn^{-1}$. The third strip lies in a two-cell. Use Cauchy's inequality.

On the edges of $M_o$ in $\mathsf Q$ $S_e^o(X_h')$ is the assigned product, which is $g_y^{-1}Z_eg_{y'}$ up to the errors of \eqref{ind:line} on $\Gamma$. Outside $\mathsf Q$ one has $S^o_e(X'_h)=S^o_e(X_h)$, and \eqref{ind:line} compares it with $g_y^{-1}Y_eg_{y'}$, $Y=Z$. Choose $o'$ such that these bounds and \eqref{ind:two} hold without the mean. With $\overline g_y=g_yP_y^{-1}\widetilde g_y^{-1}$
\begin{equation}\label{ind:close}
 \sum_e|\overline g_y\widetilde Y_e\overline g_{y'}^{-1}-Z_e|^2\le C\mathcal E,
\end{equation}
the sum over the edges $e=(y,y')$ with at least one inner root.

\emph{(f) Outer roots.} Let $\mathcal O$ be the set of outer roots that are neighbours of inner roots. Then
\begin{equation}\label{ind:outer}
 \sum_{y\in\mathcal O}|\overline g_y-1|^2+\sum_{e}|\widetilde Y_e-Y_e|^2\le C\mathcal E,
\end{equation}
the second sum over the edges $e$ between two outer roots. To see this let $K_0$ be least with $3^{K_0}\ge16C_0$. For $l\le j-K_0$ the distance of $\mathcal R_l$ from $\mathsf Q$ is at most $2C_0\,3^{-K_0}\le\frac18$ in units of level $j$. So $X'_l=X_l$ on the blocks of all outer roots. For $l\ge j-K_0$ take a link $e'$ of level $l+1$ in the union of the blocks of two equal or neighbouring outer roots. This union is a box. So the word of $e'$ with the offset zero consists of three links of level $l$ in the same union. By \eqref{ind:onelink} for $X$ and $X'$
\[
 |X'_{l+1,e'}-X_{l+1,e'}|^2\le C\Big\{\sum_{\text{three links}}|X'_l-X_l|^2+\text{local costs of }e'\text{ for }X\text{ and }X'\Big\}.
\]
The left side is zero off the columns of $Q_t$, and the outer roots over $Q_t$ lie over $\mathcal L$. So after $K_0$ steps the sum of the left side over all these links is at most $C\mathcal E$. For $l+1=j$ they include the edges between two outer roots, which gives the bound for the second sum in \eqref{ind:outer}. All arms of $y$ and the path of $P_y$ stay in the block. So $P_y=\gamma_h$, and $\widetilde g_y$ differs from the product $g'_y$ of the arms in $X$ by changes in boundedly many links of the last $K_0$ levels. Hence $|\overline g_y-1|\le|\mathsf u_y-1|+C\,(\text{these changes})$, and \eqref{ind:two} gives the bound for the first sum.

\emph{(g) The end.} Put the gauge transformation with the value $\overline g_y$ at the site $3^{j-l}y$ of each level $l$, for inner roots $y$, and one elsewhere, into $X'$ at all levels. It acts inside $Q_t$. By \lref{ind:excess}(e5) the excesses stay, and $\varphi_h(X'_h)$, $W(X'_h)$ and $K(X_h')$ stay. Between two outer roots $Y_e=Z_e$, and the transformation is one at both ends. So by \eqref{ind:close} and \eqref{ind:outer} the new last output $\widetilde Y$ satisfies $\sum_e|\widetilde Y_e-Z_e|^2\le C\mathcal E$, the sum over all edges. Replace it by $Z$. In the factors made with best outputs this costs at most $C\mathcal E$, by \lref{ind:excess}(e4). In all other factors $\widetilde Y_e=Y_e=Z_e$, and they keep their excess. This is the history $X'$ of the lemma. \qed

\emph{Example.} Let all levels have the value $g\ne1$ on the four links that leave one root in the positive directions, and one elsewhere, where $g^2=1$. Then $H_X=O(1)$ if no factor is healed. The line of level $l+1$ meets the star with probability at most $C27^{-m}$. So the left sides of \eqref{ind:line} and \eqref{ind:two} are bounded uniformly in $r$, as the lemma says.

\section{Minimal histories and the charge}\label{sec:indE}

\subsection{Level zero}

\begin{lemma}\label{ind:start}
Let $w\in\cA$, $b_0=\kappa\beta$ with the kinetic number $\kappa$ of $w$, and $\varphi_0=\beta A_w/b_0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Q)} holds at level zero with $\kappa_0,c_1$ from $\mathcal C$, for all $\eta,S$, as soon as $b_0\ge B[\eta,S]$, with $M$ the range of $w$.
\item The exchange \eqref{ind:E} holds at level zero with the error zero if $g$ exceeds the range of $w$.
\item On $K\le c$ one has $-\beta A_w=-b_0S_0+F_0$, $F_0=\sum_xu_{0,x}$, where $S_0$ is analytic with the properties \textup{(S1)} to \textup{(S4)}, $u_{0,x}$ has finite range, is gauge invariant, and it and its derivatives through order four are at most $e^{-cb_0}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $p$ be the range of the terms $a_x$ and $X=Z$ off $Q_s$. Only terms with $x\in Q_{s+p}$ change. By Definition~\ref{def:class}(i)
\[
 A_w(X)-A_w(Z)\ge cW(X|Q_s)-CW(Z|Q_{s+2p})-C(s+p)^4/\beta .
\]
The part of $W(Z|Q_{s+2p})$ off $Q_s$ is at most $e^{2pc_1}$ times the sum in \eqref{ind:Q}, and $C(S+p)^4/b_0\le\eta$ for large $b_0$.
(ii) No term reads links on both sides of the band.
(iii) $S_0$ is the sum of the analytic parts of $a_x/\kappa$, and $u_{0,x}$ consists of the terms of size $e^{-c\beta}$. By Definition~\ref{def:class}(i) at $\beta^{-1}\to0$ the classical part of $S_0$ lies between two multiples of $W$, and so does its Hessian at the field one. The rest of $S_0$ is of size $1/\beta$ and is $g_0$. The derivatives of $u_{0,x}$ are bounded by interpolation between its size and the bounds $C_n\beta^n$ for its derivatives.
\end{proof}

\subsection{What minimal histories look like}

In this subsection $h=j-r$, and \eqref{ind:Q} is assumed at level $h$ with the constants $\kappa_0,c_1$, with $S\ge3^r$ and the error $\eta$, and $z$ is a site of level $j$ such that the free radius of $3^rQ_3(z)$ at level $h$ is at least $M+3^r$. $\Phi_Y$ and $H_X$ are as in \eqref{ind:Phi}.

\begin{proposition}\label{ind:mini}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $v>0$ there are $r_0$ and $\tau_0>0$, which depend on $\dP,\kappa_0,c_1,v$, such that for $r\ge r_0$, $\eta,\tau\le\tau_0$, \emph{every} output $Y$ and all prescribed columns each history with $\Phi_Y(X)\le\min\Phi_Y+\tau$ has $K(X_h)\le v$ over $Q_1(z)$.
\item For $c',C'>0$ there are $r_1,u_0,c_2>0$, which depend on $\dP,\kappa_0,c_1,c',C'$, with the following property. Let $u\le u_0$, $r=r_1$, $\eta,\tau\le c_2u^2$, $\Phi_Y(X)\le\min\Phi_Y+\tau$ and, with distances in units of level $h$,
\begin{equation}\label{ind:small}
 H_X(Q_3(z))+\sum_{p\not\subset3^rQ_3(z)}e^{-c_1d(p,3^rQ_3(z))}d_p(X_h)^2\le C'u^2 .
\end{equation}
Then $K(X_h)\le c'u$ over $Q_1(z)$.
\end{enumerate}
\end{proposition}

In (b) the depth $r_1$ does not depend on $u$. The sum over the outer faces in \eqref{ind:small} is needed, since $u$ may be small while $r_1$ is fixed.

\begin{proof}
\emph{Step 1, a bounded energy, for \textup{(a)}.} Let $x$ be a site over $Q_1(z)$ at level $h$ and $N=c3^r$. For $s\le N$ refill $X_h$ in $Q_s(x)$ by \pref{prop:filling}, and take best outputs, up to level $j-1$, in all factors with a changed read. Only boundedly many factors with an output in $Y$ are touched. They cost at most $C$. Let $G(s)$ be $W(X_h|Q_s(x))$ plus the excess in $X$ of all changed factors, and $P(s)=W(X_h|\partial Q_s(x))$. Since $X$ is minimal up to $\tau$, \eqref{ind:Q} gives
\begin{equation}\label{ind:G}
 G(s)\le C\Big\{(NP(s))^{3/4}+\sum_{p\not\subset Q_s(x)}e^{-c_1d(p,Q_s(x))}d_p(X_h)^2+1\Big\},\qquad C=C[\dP,\kappa_0,c_1].
\end{equation}
Let $s_i=N(1-2^{-i-1})$ and $G_i=G(s_i)$, so $G_0=G(N/2)$. Average \eqref{ind:G} over $s$ in the middle third of $[s_i,s_{i+1}]$, an interval of length $cN2^{-i}$. The mean of $NP(s)$ is at most $C2^iG_{i+1}$. The mean of the sum is at most $C(2^i/N)G_{i+1}+CN^4e^{-cN2^{-i}}$, where the last term stands for the faces off $Q_{s_{i+1}}$. As $G\le CN^4$, $(2^i/N)G_{i+1}\le C2^iG_{i+1}^{3/4}$. So
\[
 1+G_i\le C2^i(1+G_{i+1})^{3/4}\qquad\text{as long as }N2^{-i}\ge C\log N .
\]
Start with $2^I\approx(\log N)^3$ and $G_I\le CN^4$. Since $(3/4)^I\log N\to0$ and $\prod_i(C2^i)^{(3/4)^i}<\infty$, $G(N/2)\le C_1[\dP,\kappa_0,c_1]$ for every $Y$.

\emph{Step 2, a quiet range of scales.} Suppose that a face at $x$ has chord at least $v$ in $X_h$. In (b) put $c'u$ for $v$. Let $x_m$ be the site of level $h+m$ closest to $3^{-m}x$, and $L$ a large number. Consider the $n_0$ shells $[l,lL)$, $l=1,L,L^2,\dots$, with $lL\le N/2$. A face of $X_h$ at distance $y$ from $x$ belongs to the shell that contains $\max(y,1)$. A term of the excess between the levels $h+m$ and $h+m+1$ at distance $y$ from $x_m$ belongs to the shell that contains $3^m\max(y,1)$. So some shell has energy and excess at most
\[
 e=C_1/n_0,\qquad\text{in (b)}\quad e=C'u^2/n_0 .
\]
$n_0$ is as large as we wish if $r$ is large. Fix this shell.

\emph{Step 3, a cheap change.} There is $s\in[2l,3l]$ with $sP(s)\le Ce$. Refill $Q_s(x)$, now with the linear bound in \eqref{eq:fill}. The energy inside is at most $Ce$. Take best outputs wherever a read has changed. This gives $X'$. Since factors have range $\frac32C_0$, $X'_{h+m}$ differs from $X_{h+m}$ only within distance $3l\,3^{-m}+2C_0$ of $x_m$.

\emph{The energy of $X$ away from the centre.} Put $\varrho_m=3l\,3^{-m}+4C_2$. For $3^m\le l\sqrt L$ the energy of $X_{h+m}$ at distances from $x_m$ between $\varrho_m$ and $3^{-m}lL/C$ is at most $Ce$. For $m=0$ this is the choice of the shell. In the step from $m$ to $m+1$ use \eqref{ind:fallB} for $T_\alpha X_{h+m}$, with $\alpha$ as in \eqref{ind:Ehat}. If $D$ avoids $Q_{\varrho}(x_{m+1})$, then $(3D)^{+12}$ avoids $Q_{3\varrho-14}(x_m)$, and $3\varrho_{m+1}-14\ge\varrho_m+5C_2+C$, as $C_2$ is large. By induction all chords above $\delta/1.1$ near $x_m$ have distance at most $\varrho_m$ from $x_m$. So the cubes $Q_{4C_2}(z')$ of open sites $z'$ do not meet this set, where $A_u(T_\alpha X)=A_u(X)$ holds. The sets of all levels stay in the shell, so the excess they see is at most $e$ in total, and the factor of the energy is one in each step.

Now let $3^m\ge Cl$, so that $\varrho_{m-3}\le5C_2$. If $D$ avoids $Q_{C_2/2}(x_m)$, then three steps below the sets avoid $Q_{11C_2}(x_{m-3})$, since $27(C_2/2-7)>11C_2$ for $C_2\ge76$. So:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item if no cluster near $x_{m-1}$ and $x_{m-2}$ was replaced, the energy of $X_{h+m}$ in $Q_{\sqrt L/C}(x_m)\setminus Q_{C_2/2}(x_m)$ is at most $Ce$;
\item if one was, the energy of $X_{h+m}$ in $Q_{\sqrt L/C}(x_m)$ is at most $C(\eps_2^2+e)$, by \lref{ind:repl}, \eqref{ind:fallB} and the bound off $Q_{5C_2}(x_m)$, where $C_0\ge20C_2$ leaves room;
\item the energy of $X'_{h+m}$ in $Q_{\sqrt L/C}(x_m)$ is at most $Ce$, by \lref{ind:energy}.
\end{enumerate}

\emph{Step 4, the rough place dies.} Let $\mu_m$ be the largest chord of $X_{h+m}$ in $Q_{5C_2}(x_m)$, $Cl\le3^m\le l\sqrt L$.

If $\mu_m\ge2\delta$, then (ii) is excluded, as $\eps_2\ll\delta$. By (i) the face with this chord lies in $Q_{C_2}(x_m)$, and $w_{x_m}\le Ce<\eps_1/2$. So $x_m$ is ripe. The excess is at most $e<\psi_*$. By \lref{ind:excess}(e1) the cluster is replaced, and by (ii) and \lref{ind:energy} all later chords near $x$ in this range are at most $C(\eps_2+\sqrt e)<\delta/1.1$. No site near $x$ opens again.

If $\mu_m<2\delta$, and the minimal branch is ``keep'' in the next $q$ steps, then
\begin{equation}\label{ind:contract}
 \mu_{m+q}\le(C9^{-q}+C_q\mu_m)\mu_m+C_q\sqrt e,\qquad C=C[C_2].
\end{equation}
Indeed, in a tree gauge on a cube of side $C3^q$ all links of $X_{h+m}$ are within $C_q(\mu_m+\sqrt e)$ of one. Since $E_e\le e$, a link of the next level is within $C\sqrt e$ of the minimum of $f_e$, whose logarithm is the mean of the logarithms of the words up to $C_q\mu_m^2$. So after $q$ steps the logarithm of the chord of a face is the mean, over $81^q$ positions, of the flux through a square of side $3^q$, up to $C_q(\mu_m^2+\mu_m\sqrt e+\sqrt e)$. A given fine face lies in the square for $9^q$ positions. The faces with chords above $C\sqrt e$ lie in $Q_{5C_2}(x_m)$, so their number is bounded.
Fix $q$ with $C9^{-q}\le\frac14$, then $\delta$ with $2C_q\delta\le\frac14$. Then $\mu_{m+q}\le\frac12\mu_m+C_q\sqrt e$.

If $\mu_m<2\delta$ and a cluster is replaced in the next $q$ steps, the conclusion of the first case holds from there on.

So after at most $C_q\log(1/e)$ steps all chords near $x_m$ are at most $C_q\sqrt e$. In (b) all chords are at most $Cu$ from the beginning, and $\sqrt e=\sqrt{C'}u/\sqrt{n_0}$. So $C_q\log n_0$ steps are enough. These steps are in the range if $\sqrt L\ge e^{-C}$, in (b) if $\sqrt L\ge n_0^C$.

\emph{Step 5, return.} Let $m$ be the level so reached. $X_{h+m}$ and $X'_{h+m}$ agree outside a cube of bounded size about $x_m$, and both have energy at most $C_qe$ near it. Take a tree in a shell about this cube and extend it into the cube. In the tree gauges both fields are within $C\sqrt e$ of one near the cube, and the two gauge transformations agree outside. So a gauge transformation with support in the cube brings $X'_{h+m}$ within $C\sqrt e$ of $X_{h+m}$. Extend it to the finer levels by its value at $3x$ for the site $x$ and by one at the other sites, and put it into $X'$. No cost changes, by \lref{ind:excess}(e5). Above level $h+m$ let $X'$ be $X$. The factors from level $h+m$ whose reads differ see small chords only. There the minimum of $f_e$ is nondegenerate and Lipschitz in the field. So they cost at most $C(E_e(X)+e)$, together at most $Ce$. By \eqref{ind:Q} for $X_h,X_h'$ and $Q_s(x)$
\begin{equation}\label{ind:contra}
 \Phi_Y(X)-\Phi_Y(X')\ge\kappa_0v^2-C[\kappa_0,c_1]\,e-C\!\!\sum_{d(p,x)\ge lL}\!\!e^{-c_1d(p,Q_s(x))}d_p(X_h)^2-\eta .
\end{equation}
In (a) the sum is at most $Ce^{-cL}$. Take $e$ small, which fixes $n_0$, then $L$ and $r$ large and $\eta,\tau\le\kappa_0v^2/4$. Then \eqref{ind:contra} contradicts the choice of $X$.
In (b) replace $\kappa_0v^2$ by $\kappa_0c'^2u^2$. For $p$ with $d(p,x)=y\ge lL$ one has $d(p,Q_s(x))\ge y-3l$, and $d(p,3^rQ_3(z))\le\max(0,y-3^r)$. Since $lL\le N/2$, the sum is at most $e^{-cL}C'u^2$ by \eqref{ind:small}. All terms are quadratic in $u$, so $n_0$, $L$ and $r_1$ do not depend on $u$.
\end{proof}

\subsection{The charge goes up}

\begin{proposition}\label{ind:charge}
There are $\kappa_0,c_1$, which depend on $\dP$ only, such that \textup{(Q$_j$)} follows from \textup{(Q$_h$)} and \textup{(C2$_h$)}, $h=j-r_0\ge1$, and from \textup{(Q$_0$)} if $1\le j\le r_0$, with the same $\kappa_0,c_1,\eta$, when the other constants are chosen as in Table~\ref{ind:table}.
\end{proposition}
\begin{proof}
Let $Z=Y$ off $Q_s$, $s\le S$. Prescribe all columns off $Q_{2(s+m)}$. By \lref{ind:lapl} it is enough to find, for the minimal history $X$ of $Y$, a history $X'$ of $Z$ with $\Phi_Z(X')-\Phi_Y(X)$ at most minus the right side of \eqref{ind:Q}, with $\eta$ replaced by $\eta/2$. Put $H(t)=H_X(Q_t)$, and $a_1=\min(\alpha,1)$, where $\alpha$ is replaced by $\kappa_0$ of level zero if $j\le r_0$.

\emph{First case, $j>r_0$.} By \pref{ind:mini}(a), $K(X_h)\le v/C$ over $Q_{s+m}$. For $s+C_*\le t\le s+m-C_*$ let $X'$ be the history of \lref{ind:join}. Then $K(X'_h)\le v$ over $Q_t$ for $r_0$ large. $X'_h$ and $X_h$ agree within one unit of level $j$ of the boundary of $Q_t$. These are $3^{r_0}$ units of level $h$, and this is the buffer in (C2) if
\begin{equation}\label{ind:buffer}
 C_\xi\log\big(3^{r_0}(S+m)\big)\le3^{r_0}.
\end{equation}
Use \eqref{ind:C2} on the columns of $Q_t$. The excess of $X$ there is lost, that outside does not change, and $X'$ costs at most $C\mathcal E$. So
\begin{equation}\label{ind:step}
 \Phi_Z(X')-\Phi_Y(X)\le-a_1H(t)+C\{W(Z|Q_{t+C_*})+H(t+C_*)-H(t-C_*)\}+\xi ,
\end{equation}
with $C$ from $\dP$ only. Let $t_k=s+(2k-1)C_*$ and $h_k=H(t_k-C_*)$, so that $H(t_k+C_*)=h_{k+1}$. Call $k$ \emph{good} if $C(h_{k+1}-h_k)\le\frac12a_1H(t_k)$. If $k$ is not good, $h_k\le\theta h_{k+1}$ with $\theta=\theta[\dP]<1$. By \lref{ind:energy}, $W(Y|Q_s)\le CH(t_1)$.
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item Let $k=1$ be good. By \eqref{ind:step} at $t_1$ the difference is at most $-\frac12a_1H(t_1)+CW(Z|Q_{s+2C_*})+\xi$.
\item Let $k\ge2$ be the first good index and $\frac14a_1H(t_k)\ge CW(Z|Q_{t_k+C_*}\setminus Q_{s+C_*})$. By \eqref{ind:step} at $t_k$ the difference is at most $-\frac14a_1H(t_k)+CW(Z|Q_{s+C_*})+\xi$, and $H(t_k)\ge H(t_1)$.
\item Let $k\ge2$ be the first good index and let this inequality fail. Then $h_2\le\theta^{k-2}H(t_k)\le C\theta^kW(Z|Q_{t_k+C_*}\setminus Q_{s+C_*})$. The faces here have distance at most $2kC_*$ from $Q_s$. With $c_1=\log(1/\theta)/(2C_*)$ the right side is at most $C\sum_{p\not\subset Q_s}e^{-c_1d(p,Q_s)}d_p(Z)^2$. Use \eqref{ind:step} at $t_1$. Its right side is at most $C\{W(Z|Q_{s+2C_*})+h_2\}+\xi$. Also $W(Y|Q_s)\le Ch_2$.
\item Let no $k\le m/(3C_*)$ be good. Then $h_2\le C\theta^{m/(3C_*)}H(s+m)$, and $H(s+m)\le C3^{4r_0}(s+m)^4$. For $m=C(r_0+\log(S/\eta))$ this is at most $c\eta$. Use \eqref{ind:step} at $t_1$.
\end{enumerate}
In each case \eqref{ind:Q} follows with a small $\kappa_0=\kappa_0[\dP]$, since $W(Z|Q_{s+2C_*}\setminus Q_s)$ is at most $e^{2C_*c_1}$ times the sum over the outer faces.

\emph{Second case, $1\le j\le r_0$, $h=0$.} No regularity of $X_0$ is known, and (Q$_0$) has a tail. (Q$_0$) is used on cubes of radius up to $3^{r_0}(S+m)$, and \lref{ind:start}(i) allows this for $b_0$ large. \lref{ind:join} holds for all fields. Put $T(t)=\sum_{k\ge1}e^{-c'k}\{H(t+kC_*)-H(t)\}$, $c'=\min(c_1C_*,1)$ with $c_1$ of level zero. A unit of level $j$ is at least one unit of level zero. So \eqref{ind:Q} at level zero on the columns of $Q_t$ gives
\begin{equation}\label{ind:step0}
 \Phi_Z(X')-\Phi_Y(X)\le-a_1H(t)+C\{W(Z|Q_{t+C_*})+H(t+C_*)-H(t-C_*)+T(t)\}+\xi .
\end{equation}
Call $t$ \emph{good} if $C\{H(t+C_*)-H(t-C_*)+T(t)\}\le\frac12a_1H(t)$. If $t$ is not good, there is $k\ge1$ with
\[
 H(t+kC_*)\ge(1+\epsilon e^{c'k/2})H(t-C_*),
\]
where $\epsilon\le1$ depends on $\dP$: otherwise $T(t)$ and $H(t+C_*)-H(t-C_*)$ are at most $C\epsilon H(t)$. Take the least such $k$ and jump to $t'=t+(k+1)C_*$. With $c''=c'\epsilon/16$ one has $1+\epsilon e^{c'k/2}\ge e^{c''(k+1)}$. For $c''(k+1)\le1$ this follows from $e^{c''(k+1)}\le1+2c''(k+1)\le1+\frac14\epsilon c'k$. For larger $k$ one has $\epsilon c'k\ge8$, so $\epsilon e^{c'k/2}\ge e^{c'k/4}$. Therefore
\begin{equation}\label{ind:jump}
 H(t'-C_*)\ge e^{c''(t'-t)/C_*}H(t-C_*),\qquad H(t+k'C_*)\le2e^{c'k'/2}H(t-C_*)\quad(1\le k'<k).
\end{equation}
Start at $t_1=s+C_*$. Stop at the first good $t_N$ or the first $t_N>s+m-C_*$. Write $d_n=(t_n-t_1)/C_*$ and $H_n=H(t_n-C_*)$. Then $H_n\le e^{-c''(d_N-d_n)}H_N$. To bound $H(t_1+C_*)+T(t_1)$ it suffices to sum $e^{-c'p}H(t_1+pC_*)$ over $p\ge1$, up to a constant factor. In a jump of length $k+1$ use the offsets $p-d_n=-1,\dots,k-1$. The first and the positive offsets contribute at most $Ce^{-c'd_n}H_n$ by \eqref{ind:jump} and the geometric series at rate $c'/2$. At offset zero use $H(t_n)\le H(t_n+C_*)$. For $k>1$ this uses the bound at one. For $k=1$ it costs at most $e^{2c'}e^{-c'd_{n+1}}H_{n+1}$. Each next endpoint is charged at most once. Thus the sum before $d_N-1$ is at most
\[
 C\sum_{n\le N}e^{-c'd_n}H_n\le Ce^{-c''d_N}H_N\sum_{d\ge0}e^{-(c'-c'')d}.
\]
If $t_N\le s+m-C_*$ is good, the tail from $d_N-1$ costs at most $Ce^{-c'd_N}\{H(t_N)+T(t_N)\}\le Ce^{-c'd_N}H(t_N)$. Hence
\begin{equation}\label{ind:sumup}
 H(t_1+C_*)+T(t_1)\le Ce^{-c''(t_N-t_1)/C_*}H(t_N).
\end{equation}
In this case argue as before. If $N=1$, \eqref{ind:step0} at $t_1$ is the claim. If $\frac14a_1H(t_N)\ge CW(Z|Q_{t_N+C_*}\setminus Q_{s+C_*})$, use it at $t_N$. If not, use it at $t_1$, where \eqref{ind:sumup} turns $H(t_N)$ into a sum over the outer faces of $Z$ with the rate $c''/C_*$.

If the jumps pass $s+m-C_*$, use $H(t_N+uC_*)\le C3^{4r_0}(t_N+(1+u)C_*)^4$ at every offset $u\ge-1$, by the bounded cost per cell. Thus the tail costs at most $C3^{4r_0}e^{-c'd_N}(1+t_N)^4$. Including the earlier jumps gives at most $C3^{4r_0}e^{-c''d_N}(1+t_N)^4\le c\eta$ by the choice of $m$, since $t_N=t_1+C_*d_N$ and $d_N>m/C_*-2$. Use \eqref{ind:step0} at $t_1$.

Take for $\kappa_0$ and $c_1$ the least values of the two cases and of level zero. The error $\eta$ at level $j$ is made of $\xi$, $\tau$ and the last case at level $j$. The error at level $h$ enters only in \pref{ind:mini}(a), where $\eta\le\tau_0$ suffices. So errors do not add up over the levels.
\end{proof}

\subsection{The price of a rough place}

\begin{proposition}\label{ind:price}
\textup{(P$_j$)} follows from \textup{(Q$_j$)} and, for \textup{(P2)}, from \textup{(Q$_{j-r_0}$)}.
\end{proposition}
\begin{proof}
\emph{(P2)} By \lref{ind:lapl} with $r=r_0$ the history from level $j-r_0$ to $j$ is within $\tau$ of its minimum except with probability $e^{-\tau b_j/3}$, for every $Y$ and all columns off $Q_{M}(z)$. By \pref{ind:mini}(a) $K(X_{j-r_0})\le v$ over $Q_1(z)$ then.

\emph{(P1)} By \lref{ind:lapl} without history, $X_j$ is within $\tau$ of the minimum of $\varphi_j$ in $Q_F=Q_F(f)$, given the links off $Q_F$, except with probability $e^{-\tau b_j/3}$. Compare $X_j$ with the field refilled in cubes, by \eqref{ind:Q} at level $j$. Step 1 in the proof of \pref{ind:mini}, without pins, gives $W(X_j|Q_{F/2})\le C$. For $t\le F/2$ average over $s\in[t/2,\frac34t]$, with the linear bound in \eqref{eq:fill}:
\[
 W(Q_{t/2})\le C\{W(Q_t)-W(Q_{t/2})\}+\frac CtW(Q_t)+C\sum_{i\ge0}e^{-c2^it}W(Q_{2^{i+1}t})+C(\eta+\tau),
\]
where $W(Q)=W(X_j|Q)$. Bring the negative term to the left. For $t\ge t_0[\dP]$ one has $W(Q_{t/2})\le\theta W(Q_t)+\sum_{i\ge1}e^{-c2^{i}t}W(Q_{2^{i}t})+C(\eta+\tau)$ with $\theta<1$. Iterate from $F/2$ down to $t_0$, with $W(Q_u)\le Cu^4$ for $u>F/2$. So $d_f(X_j)^2\le W(Q_{t_0}(f))\le CF^{-a}+C(\eta+\tau)$ with $a=a[\dP]>0$. This is less than $y^2$ if $F$ is large and $\eta,\tau$ are small in terms of $y$.
\end{proof}

\section{The box bound}\label{sec:indF}

Here (B$_j$) is deduced from (Q$_h$), (C1$_h$) and the smooth theory at the older level
\[
 i=(j-s)_+,\qquad h=\max(j-s-r_1,0).
\]
No statement on the law of older fields given rough data is used.

\subsection{The smooth cost}

Let $T$ be a torus of level $j$ and $K(Y)\le D\rho$. In the tree gauges a history from level $h$ to $j$ is given by its slots $v=(v_\nu)$, $\nu$ of the levels $h,\dots,j-1$. Distances between slots are in units of level $j$. Put
\begin{equation}\label{ind:Psi}
 \Psi_Y(v)=S_h(X_h)+\sum_{l=h}^{j-1}\sum_eE_e(X_l,X_{l+1,e}).
\end{equation}

\begin{lemma}\label{ind:chart}
Let $r=j-h$ be fixed and $\rho\le\rho[r]$, $b_h\ge B[r,\rho]$. Constants depend on $\dP$, $D$ and $r$. Let $C'$ be larger than a constant of this kind, and let the bounds for $\rho$ and $b_h$ depend also on $C'$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On the set of slots with $|v_\nu|\le C'\rho$ and $X_h\in\mathcal D_h$ \textup{(}$K(X_0)\le c$ if $h=0$\textup{)} the Hessian $\mathsf M$ of $\Psi_Y$ satisfies $c_r\le\mathsf M\le C_r$ as a form, and $|\mathsf M_{\nu\nu'}|\le C_re^{-c_rd(\nu,\nu')}$.
\item There is exactly one critical point $v^0=v^0(Y)$ in this set. $|v^0_\nu|\le C_r\rho$, and $|v^0_\nu(Y)-v_\nu^0(Y')|\le C_r\rho e^{-c_rL}$ if $Y=Y'$ on $Q_L(\nu)$. The field $X_l$ at $v^0$ has $K\le C\vartheta^{j-l}D\rho$, with $\vartheta<1$ and $C$ depending on $\dP$ only.
\item Let $|v_\nu|\le C'\rho$, and let $F$ be the array of the logarithms of the faces of $X_h$ in a tree gauge. Then $F=\mathsf L_0y+\mathsf L(v-v^0)+O(C_r[C']\rho^2)$ with a linear map $\mathsf L$ whose entries are at most $C_re^{-c_rd}$, where $\mathsf L_0y$ is the value at $v^0$.
\end{enumerate}
\end{lemma}
\begin{proof}
By the free identity \eqref{ind:freeid} the quadratic part of \eqref{ind:Psi} at the field one is $\frac12|z|^2$ in coordinates $z$ with $v=v^{\rm lin}(y)+\mathsf Nz$, where $\mathsf N$ and $\mathsf N^{-1}$ have exponential rows, after $r$ steps with constants depending on $r$. This is (i) at the field one. The third derivatives of $\Psi_Y$ have row sums at most $C_r$ by (S1), and the links of each level are, in a tree gauge of a cube of side $L$, within $C_r[C']L\rho$ of one. So for links at distance at most $L$ the Hessian differs from its value at one by at most $C_r[C']L^C\rho$, and the exponential tail bounds the rest. Take $L=C_r\log(1/\rho)$.
(ii) $|v^{\rm lin}(y)|\le C_r\rho$, and the gradient of $\Psi_Y$ at $v^{\rm lin}(y)$ is at most $C_r\rho^2$ for $b_h\ge B[r,\rho]$. By (i) the inverse Hessian has exponential rows. So the inverse function theorem in the supremum norm gives one critical point within $C_r\rho^2$ of $v^{\rm lin}(y)$, and it depends on $Y$ with exponential rows. Let there be a second one in the set. On the segment between the two the logarithms of the faces of $X_h$ are, up to $C_r[C']\rho^2$, convex combinations of those at the ends. So $S_h$ is defined near the segment, with the bounds of (i), and $\Psi_Y$ is strictly convex on it, a contradiction. The bound for $K$ is the bound \eqref{ind:stringK} for strings of the smooth chart without noise.
(iii) is Taylor's formula at $v^0$ in the tree gauge, where the logarithm of a face is the additive curl up to products of two logarithms.
\end{proof}

\subsection{Energy near the centre}

Let $K(Y)\le D\rho$ on $Q_{2R}(z)$, with free columns over $Q_R(z)$, arbitrary data elsewhere, and any last tests. Let $\tau=c_\tau\rho^2$ with a small $c_\tau=c_\tau[r_1]$, and $\eta\le\tau$. By \lref{ind:lapl} with the product of balls as the restriction, the free history from level $h$ to $j$ over $Q_R(z)$ satisfies $\Phi_Y(X)\le\min\Phi_Y+\tau$ except with probability $e^{-\tau b_j/3}$, where the minimum is over histories that satisfy the tests. \emph{It is enough to show that such an $X$ has $|v_\nu-v^0_\nu|\le t_0$ for the slots of the last $s$ levels over $z$.} Then (B$_j$) holds with $\zeta=\tau/4$. Let $z'\in Q_{R/4}(z)$ and $H(t)=H_X(Q_t(z'))$.

\begin{lemma}\label{ind:boxenergy}
There are $C$ and $C'$, which depend on $\dP$, $D$ and $s$ but not on $r_1$, with
\begin{equation}\label{ind:boxrec}
 H(t-C)\le C\{H(t+C)-H(t-C)\}+C\sum_{k\ge1}e^{-c_13^{r_1}k}H(t+kC)+C(1+t)^4\rho^2\qquad(t\le R/2),
\end{equation}
where the sum is over $k$ with $t+kC\le\frac34R$, up to an error $\rho^2$. If $r_1\ge C$ and $R\ge C[r_1]\log(1/\rho)$, then $H(t)\le C'(1+t)^4\rho^2$ for $t\le R/4$.
\end{lemma}
\begin{proof}
Consider the trial history that has inside $Q_t(z')$ the centres $v^0_\nu$ in the slots of the levels $i,\dots,j-1$, and outside the slots of $X$. Centres are computed from a field on a torus that agrees with $Y$ on $Q_{R}(z)$. The trial satisfies the tests, because each slot is a slot of $X$ or a centre. Inside $Q_{t-C}$ its cost at these levels is at most $C_s(1+t)^4\rho^2$. In the layer $Q_{t+C}\setminus Q_{t-C}$ the distance of a link of $X_l$ from the copy of $X_{l+1}$ is at most $C$ times the root of the cost near it, by \lref{ind:pins}(iii) and the cell trees. So the cost of the trial in the layer is at most $C_s\{H(t+C)-H(t-C)+(1+t)^3\rho^2\}$. Let $Z$ be the trial field of level $i$. It agrees with $X_i$ off the columns of $Q_{t+C}$. If $h<i$ apply \lref{ind:join} to the history $(X_h,\dots,X_{i-1})$ of $X_i$ and to $Z$, with a cut in units of level $i$ right outside. It gives a history $X'$ of $Z$ with $H_{X'}\le C\{W(Z)+H(t+C)-H(t-C)\}$ there. By minimality up to $\tau$ use \eqref{ind:Q} at level $h$. For the tail in \eqref{ind:Q} group the outer faces in layers of width $C$ in the units of $H$. The first layer costs at most $C\{H(t+C)-H(t-C)\}$. Enlarge $C$ so that in layer $k\ge2$ the distance to the cut is at least $3^{i-h}k$ at level $h$. Thus one may in fact use $H(t+kC)-H(t)$ in the sum after increasing the coefficient of the first layer. Beyond $3R/4$ the bounded cost per cell gives $C[r_1](1+R)^4e^{-cR}\le\rho^2$ for the stated lower bound on $R$. This gives \eqref{ind:boxrec} when $i-h=r_1$. At $h=0$ the finite range bound in the proof of \lref{ind:start}(i) even gives it with the first layer alone.

Let $r_1$ be so large that $C\sum_ke^{-c_13^{r_1}k}\theta^{-k}$ is small, where $\theta<1$ is such that the first term gives $H(t-C)\le\theta^2H(t+C)+\dots$. Iterate from $t=R/2$ with $H\le C[r_1](1+R)^4$. After $cR$ steps the starting value has the factor $\theta^{cR}$, which is less than $\rho^2(1+R)^{-4}C[r_1]^{-1}$.

For a shorter history at $h=0$ even the differences in the tail with weight $e^{-c_1k}$ suffice. This also covers the initial comparison of \pref{pa:start}. Use the trial up to radius $5R/8$ with the same outer cutoff $3R/4$. The free margin is sufficient since $M=O(1+\log R)$, and $3^{j-h}R\le S$ for large $R$. Start at $u=t+C$, $t\le R/2$. If $H(u-C)>C'(1+u)^4\rho^2$ with $C'$ large, the shell and tail must pay at least half of $H(u-C)$. Hence for some $k\ge1$,
\[
 H(u+kC)\ge (1+\epsilon e^{c'k/2})H(u-C),\qquad c'=\min(c_1,1).
\]
Indeed otherwise their sum is at most $C\epsilon(1+\sum_{k\ge1}e^{-c'k/2})H(u-C)$. Jump to $u+(k+1)C$ as in \eqref{ind:jump}. At the first stop $u\le5R/8$ the bound $C'(1+u)^4\rho^2$ times $e^{-c''(u-t-C)/C}$ is at most $C''(1+t)^4\rho^2$. At an overshoot use $C[r_1](1+u)^4$ with the same exponential. This costs at most $\rho^2$. Hence in the short case the last term alone in \eqref{ind:boxrec} bounds the left side, with a larger constant independent of $r_1$.
\end{proof}

\subsection{The old end is regular, and convexity}

\begin{proposition}\label{ind:box}
\textup{(Q$_h$)}, \textup{(C1$_h$)} and \textup{(S$_h$)} imply \textup{(B$_j$)}.
\end{proposition}
\begin{proof}
\emph{Step 1, the old end.} Put $r=j-h$. For $h\ge1$ the history $(X_h,\dots,X_{i-1})$ of the output $X_i$ is within $\tau$ of its minimum, as no slot below level $i$ is tested. By \lref{ind:boxenergy} $H_X(Q_3(z'))\le C\rho^2$ for sites $z'$ of level $i$ over $Q_{R/4}(z)$, and the sum in \eqref{ind:small} is at most $C\sum_te^{-c_1t}(1+t)^4\rho^2+Ce^{-cR}\le C\rho^2$. So \pref{ind:mini}(b) with $u=\rho$, $c'=\frac1{16}$ applies. It fixes $r_1=r_1[\dP,\kappa_0,c_1,D,s]$ and gives $K(X_h)\le\rho/16$ over $Q_{R/4}(z)$. If $h=0$, then $K(X_0)\le C\rho\le c$ there, and this is in the domain of $S_0$. On all levels $K(X_l)\le C\rho$ by \lref{ind:energy}. So $\widehat E=\sum E_e$ over $Q_{R/4}(z)$, by \lref{ind:excess}(e3), and $|v_\nu|\le C\rho$.

\emph{Step 2, a comparison.} Let $w=v-v^0$, $\epsilon>0$, $\ell=\epsilon^{-2}\log(1/\rho)\le R/16$, and $\lambda_\nu=e^{-\epsilon d(\nu,z)}$, multiplied by a cutoff that is one for $d\le\ell/8$, zero for $d\ge\ell/4$, and has differences at most $C/\ell$. Let $X'$ be the history with the slots $v^0+(1-\lambda)w$. It satisfies the last tests, since each slot of level $j-1$ is on the segment between $v_\nu$ and $v^0_\nu$ and the ball of the test contains both. For $0\le\sigma\le1$ the field of level $h$ with the slots $v^0+(1-\sigma\lambda)w$ has face logarithms
\[
 \mathsf L_0y+\mathsf L(1-\sigma\lambda)w=\sigma\lambda\mathsf L_0y+(1-\sigma\lambda)(\mathsf L_0y+\mathsf Lw)+O(C_{r}\epsilon\rho)
\]
up to $O(C_r\rho^2)$, since the commutator of $\lambda$ with a matrix with exponential rows is at most $C_r\epsilon$. For $h>0$ we have $|\mathsf L_0y|\le C\vartheta^{r_1+s}D\rho\le\rho/16$ by \lref{ind:chart}(ii), for $r_1$ large. So for small $\epsilon=\epsilon[r_1]$ and then small $\rho$ all these fields have $K\le\rho/4$ over $Q_{R/4}(z)$. For $h=0$ use $K\le C_r\rho\le c$ throughout, also when $r<s+r_1$.

\emph{Step 3, from $\varphi_h$ to $S_h$.} Complete $Y$ on $Q_R(z)$ by reflection and use its centres $v^0$ from the start. Use the least multiple of the reflected period at least $n_*$ at level $j$. We can take $n_*$ polynomial in $R$. Indeed the lengths in Table~\ref{ind:table} from $r_0$ through $T_*$ grow at most polynomially, and the lower bounds for the smooth estimates and transport are fixed before $R$. A centre from another completion agreeing on $Q_R(z)$ differs over $Q_{15R/16}(z)$ by at most $C_r\rho e^{-c_rR}$ by \lref{ind:chart}(ii). This is smaller than $d/8$ and any fixed fraction of $t_0$ for large $R$. Even the trials of radius $5R/8$ about $z'\in Q_{R/4}(z)$ lie within this margin. Thus the centre is still in each test ball used in the trial, and we may aim at $t_0/2$ for the final bound.

On this torus let $\chi_\nu$ equal one up to distance $R/8$ from $z$, decrease linearly to zero at $R/5$, and vanish elsewhere. Use the original slots only where $\chi_\nu>0$. Put $\bar w=\chi w$ there and zero elsewhere. Take $V,V'$ at level $h$ from the histories with slots
\[
 v^0+\bar w,\qquad v^0+(1-\lambda)\bar w .
\]
For $0\le a,\sigma\le1$ use the same interpolation as in Step 2 with multiplier $a(1-\sigma\lambda)\chi$ on $w$. The extra commutator costs $C_r\rho/R$ by the first distance moment of the rows in \lref{ind:chart}(iii). The transition and its fixed read margin lie inside $Q_{R/4}$. Beyond the outer edge of this margin the history is at the centre. Thus every such bottom field has $K\le\rho/2$ for $h>0$, and $K\le C_r\rho$ for $h=0$.

The two fields agree with $X_h,X'_h$ respectively up to radius $3^r(R/8-C_r)$ and with each other off radius $3^r(\ell/4+C_r)$. Indeed the successive copies use only a bounded distance in level $j$ units. Only the original patch changes. For $h>0$ this gives $g\ge3^rR/16\ge270R+C$ in (C1$_h$), with free columns throughout the comparison cube. Take $b_h$ large after $R,n_*$ so that the period is at most $\Lambda_h$ and the width is below $b_h$. Dividing by $b_h$ gives
\[
 |\varphi_h(X_h)-\varphi_h(X'_h)-\{S_h(V)-S_h(V')\}|
 \le C[r_1]R^4e^{-cc_FR}+C[R]e^{-\kappa b_h/2}\le\rho^3 .
\]
Here a decrease of $c$ absorbs the fixed polynomial in the period. At $h=0$ the gap is at least $cR$. All changed terms are in the common patch by finite range, and \lref{ind:start}(iii) costs at most $C[R]e^{-cb_0}/b_0$. For the initial marginal of \pref{pa:start} use instead its (C1) on $K\le C_r\rho$, from \eqref{pa:exchange}. The additional error after division is at most $C_r R^4e^{-cR}$, again absorbed by increasing $R$. All changed pins are ordinary and coincide with those of the completed histories. Write $w$ for $\bar w$ in the smooth cost below. Then with $\Psi$ on the completed torus
\begin{equation}\label{ind:boxdiff}
 \Phi_Y(X)-\Phi_Y(X')\ge\Psi(v^0+w)-\Psi(v^0+(1-\lambda)w)-2\rho^3 .
\end{equation}

\emph{Step 4, convexity.} Since $\nabla\Psi(v^0)=0$, $\nabla\Psi(v^0+u)=\mathsf M(u)u$ with the symmetric matrix $\mathsf M(u)=\int_0^1\Psi''(v^0+tu)\,\dd t$, which has the bounds of \lref{ind:chart}(i), since $\{v^0+tu\}$ is in the domain for the $u$ below by Step 3. With $u_\sigma=(1-(1-\sigma)\lambda)w$
\[
 \Psi(v^0+w)-\Psi(v^0+(1-\lambda)w)=\int_0^1\langle\mathsf M(u_\sigma)u_\sigma,\lambda w\rangle\,\dd\sigma .
\]
Let $\varkappa=\lambda^{1/2}\varpi$ with $\varpi=(1-(1-\sigma)\lambda)^{1/2}\le1$. Where $\lambda_\nu\ge\rho^4$ the function $\lambda^{1/2}$ changes by a factor $1+O(\epsilon d)$ over a distance $d\le1/\epsilon$, and $\varpi$ by at most $C(\epsilon d)^{1/2}$. Where $\lambda_\nu<\rho^{4}$ or the cutoff acts, $\lambda\le\rho^{4}$ for $\epsilon\le\frac1{32}$. So
\[
 \langle\mathsf Mu_\sigma,\lambda w\rangle\ge\langle\mathsf M\varkappa w,\varkappa w\rangle-C_r\epsilon^{1/2}\sum_\nu\lambda_\nu|w_\nu|^2-\rho^3\ge(c_r\sigma-C_r\epsilon^{1/2})\sum_\nu\lambda_\nu|w_\nu|^2-\rho^3,
\]
because $\varkappa^2\ge\sigma\lambda$. Integrate over $\sigma$ and choose $\epsilon$ small in terms of $r_1$. With \eqref{ind:boxdiff} and the choice of $X$
\[
 \tau\ge\Phi_Y(X)-\Phi_Y(X')\ge\tfrac14c_r\sum_\nu\lambda_\nu|w_\nu|^2-3\rho^3 .
\]
In the slots over $z$ one has $\lambda_\nu\ge\frac12$. So $|w_\nu|^2\le C_r(\tau+\rho^3)\le t_0^2/4$ for $c_\tau$ small in terms of $r_1$ and $t_0/\rho$, and for $\rho$ small. This is (B$_j$) for the last $s$ levels.

\emph{$N$ levels.} The steps above hold with $t_0'=t_0/(1+C_s)$ in place of $t_0$, for a smaller $c_\tau$. If all slots of the last $s$ levels over a cube are within $t_0'$ of their centres, $K(X_{j-s})\le C\vartheta^sD\rho+C_st_0\le\rho/2$ over a slightly smaller cube, as $C\vartheta^sD\le\frac14$ and $t_0/\rho$ is small in terms of $s$. Given $X_{j-s}$ the older fields do not see $Y$ and the younger fields. Apply the bound for $s$ levels at the outputs $X_{j-s},X_{j-2s},\dots$, over cubes whose radii in units of level $j$ are bounded by $C_NR$. So the slots of each group are within $t_0'$ of the centres given the output $X_{j-ks}$ of the group. The influence of a change of an output on the centres falls geometrically with the number of levels. So the sum over the groups of $s$ levels is at most $C_st_0'$, with $C_s$ independent of $N$, and the centres given $X_{j-ks}$ and those given $Y$ differ by at most this. Hence the slots are within $(1+C_s)t_0'=t_0$ of the centres given $Y$. The sum of the probabilities is $C_Ne^{-\zeta b_j}$.
\end{proof}

The proof uses no quadratic approximation of the cost, only its convexity near the critical point. So the gap $\tau$ is of order $\rho^2$.

\section{The chord bound for every exterior}\label{sec:indG}

\begin{proposition}\label{ind:ext}
\textup{(X$_j$)} follows from \textup{(S$_j$)}, \textup{(C1$_j$)} and \textup{(P1$_j$)}.
\end{proposition}

Write $b=b_j$. Let $X_j$ be prescribed off $Q_{R'}$ or let the columns over $Q_{R'}$ be free with any exterior. In the second case condition on $X_j$ off $Q_{R'}$ and all other outer data. The cube embeds, so a twist can be moved off it. Let $f$ be a face at the centre $0$. For other faces $f\subset Q_{R'/2}$ use the cube of radius $R'/2$ about $f$. Put
\[
 U=\Big\lfloor\min\big(R'/100,(b/q)^{1/4}\big)\Big\rfloor .
\]
For bounded $U$ the claim follows from $d_f\le2$. So let $U\ge U_0$ with a large constant $U_0$. Then $b/q\ge U^4$. Let $\mathcal A$ be the event that all faces in $Q_{4U+10}$ have chords at most $y_*$, where $y_*=cv$ is such that all fillings and small changes below have $K\le v/2\le\rho/2$, see \lref{lem:fil-max}. By (P1) the complement of $\mathcal A$ contributes at most $2(CU^4e^{-\gamma b})^{1/q}\le CU^{-2}$ to $\|d_f\|_{L^q}$. Let
\[
 \mathsf E_z(t)=W(X_j|Q_t(z)),\qquad\mathsf E=\mathsf E_0 .
\]
On $\mathcal A$ the field $X_j$ on $Q_t$ is completed by the outer filling of \pref{prop:filling} to a field $V$ on a torus of side $n\approx40t$.

\subsection{Energy in a band}

\begin{lemma}\label{ind:band}
Let $a<b'\le U$, $a\ge b'/2$, $\ell=b'-a\ge\sqrt{b'}\ge C$, and $\mathrm{err}=(b'/U)^4+U^{-1}+b'^4e^{-c\sqrt{b'}}$. Except for a part of $\mathcal A$ of mass at most $e^{-cb/U}$, for all centres in $Q_{U/2}$ and all such $a,b'$
\begin{equation}\label{ind:bands}
 \mathsf E(a)\le C\{\mathsf E(b')-\mathsf E(a)\}+C\,\mathrm{err}\ \ (b'=2a),\qquad
 \mathsf E(a)\le2^{-12}\mathsf E(b')+C(b'/\ell)^3+C\,\mathrm{err}.
\end{equation}
\end{lemma}
\begin{proof}
Divide the band $[a,b']$ into $M_1$ equal bands, $M_1$ a constant. In one of them take cuts $s$ and $t$ in the first and in the last third with the energies $P_s,P_t$ of $\partial Q_s,\partial Q_t$,
\begin{equation}\label{ind:cuts}
 P_s+P_t\le\frac{CM_1}{\ell}\{\text{energy of this band}\}.
\end{equation}
Consider a fixed pair $s,t$ and fix the links that are not in the interior of $Q_s$. Let $x$ stand for the links inside. The conditional law of $x$ has a density proportional to $\widehat p_j(x,\cdot)$. Let $x'$ be the filling of $\partial Q_s$ inside by \pref{prop:filling}, $V_x$ and $V_{x'}$ the completions through $Q_t$. By (C1) with $r=s$, $r'=t$, for $x$ in $\mathcal A$ and $x''$ near $x'$
\[
 \widehat p_j(x)\le\widehat p_j(x'')\exp\{-b[S_j(V_x)-S_j(V_{x''})]+\mathrm{err}_1\},\qquad\mathrm{err}_1=Cbn^4e^{-c\ell/M_1}+Cb'^4 .
\]
\emph{Lower bound of the action of $x$.} By (S3) $S_j(V_x)-S_j(1)\ge\alpha\mathsf E(s)-Cn^4e^{-cn}$.
\emph{Upper bound for $x'$.} $S_j(V_{x'})-S_j(1)\le J$, where
\[
 J=C\Big\{\mathsf E(t)-\mathsf E(s)+\min(b'P_s,(b'P_s)^{3/4})+\min(b'P_t,(b'P_t)^{3/4})+n^4e^{-cn}\Big\}
\]
depends on fixed links only.
\emph{Powers of $b$.} $\widehat p_j$ and $S_j$ are invariant under gauge transformations at the sites inside $Q_s$, the former because $\widehat k$ and $w$ are, if one extends the transformation to the finer levels. So in the integrals over $x$ the links on a spanning forest may be set to one, and $n_f\le Cb'^4$ links remain. Let $d_G=\dim G$. For $x$ choose vertical paths as the forest. The remaining links are the horizontal ones and the last link of each column, which ends on the top of $Q_s$. Order the horizontal links from the bottom. Each of them is the upper side of a square whose vertical sides are in the forest or fixed, and whose lower side is fixed or comes earlier. Then take the last links of the columns, in the order of the distance of the column to one fixed side of $Q_s$. Each of them lies in a square with the last link of the next column towards this side, which is fixed or comes earlier, with a fixed link on top and a horizontal link below. No square is used twice. Integrate in the reversed order. Each link enters its square by a translation, and $\int_Ge^{-cb|1-g|^2}\dd g\le Cb^{-d_G/2}$. So $\int e^{-\alpha b\mathsf E(s)/2}\dd x\le(Cb^{-d_G/2})^{n_f}$. For $x''=e^{\mathsf a}x'$ with $|\mathsf a_e|\le cb^{-1/2}$ on the remaining links, the linear term of $S_j$ in $\mathsf a$ has the mean zero, since $\mathsf a\mapsto-\mathsf a$ keeps Haar measure, and the second order term is at most $Cn_f/b$ by (S1). By Jensen's inequality the integral of $e^{-b(S_j-S_j(1))}$ over these $x''$ is at least $(cb^{-d_G/2})^{n_f}e^{-bJ}$.

Multiply the inequality of densities by $e^{-bS_j(V_{x''})}$ and integrate over $x\in\mathcal A$ with $\mathsf E(s)>\zeta'$ and over $x''$. The powers of $b$ cancel up to $C^{n_f}$, and for every exterior
\[
 \Pro\{\mathcal A,\ \mathsf E(s)>\zeta'\}\le\exp\{Cb'^4+bJ+Cbn^4e^{-c\ell/M_1}-\tfrac12\alpha b\zeta'\}.
\]
Since $b'^4/b\le(b'/U)^4$, the event $\mathsf E(s)>C\{J+\mathrm{err}\}$ has on $\mathcal A$ at most the mass $e^{-b/U}$. Sum over all $s,t$ and centres, a number that is a power of $U$. Off this event the bound holds for the cuts that depend on the field.

For $b'=2a$ take $M_1=1$ and the linear terms of $J$. With \eqref{ind:cuts} $J\le C\{\mathsf E(b')-\mathsf E(a)\}+Cn^4e^{-cn}$, and $\mathsf E(a)\le\mathsf E(s)$. For the second claim one of the $M_1$ bands has energy at most $\mathsf E(b')/M_1$. Then $P_s+P_t\le C\mathsf E(b')/\ell$ and $J\le C\mathsf E(b')/M_1+C\{(b'/\ell)\mathsf E(b')\}^{3/4}$ up to $\mathrm{err}$, with $C$ free of $M_1$. With $\mathsf E(b')=(b'/\ell)^3\mathsf z$ the last term is $C(b'/\ell)^3\mathsf z^{3/4}\le(b'/\ell)^3(2^{-14}\mathsf z+C)$, with constants adjusted to the outer factor. Take $M_1$ large.
\end{proof}

\begin{lemma}\label{ind:decay}
Let $\mathcal H\subset\mathcal A$ be the event of \eqref{ind:bands}. There is $\gamma_1=\gamma_1[\dP]>0$ such that on $\mathcal H$
\begin{equation}\label{ind:decayE}
 \mathsf E_z(a)\le C(a/U)^{\gamma_1}\qquad(|z|\le U/4,\ 1\le a\le U/4).
\end{equation}
\end{lemma}
\begin{proof}
Use the second bound in \eqref{ind:bands} with $a=u_i$, $b'=u_{i+1}$, $u_i=U-\lceil U2^{-i-1}\rceil$, as long as the gaps are at least $2\sqrt U$. So $\mathsf E(u_i)\le2^{-12}\mathsf E(u_{i+1})+C2^{3i}$. The last factor is $2^{-12i}\le CU^{-6}$, and $\mathsf E(U)\le CU^4$. Hence $\mathsf E(U/2)\le C$. The first bound gives $\mathsf E(a)\le\theta\mathsf E(2a)+C\,\mathrm{err}$ with $\theta<1$ and $\mathrm{err}\le C(a/U)^4+2U^{-1}+a^4e^{-c\sqrt a}$. Iterate for $a\ge\sqrt U$. This proves the claim for $a\ge\sqrt U$ with some $\gamma_1'$, and for $a<\sqrt U$ one has $\mathsf E(a)\le\mathsf E(\sqrt U)\le CU^{-\gamma_1'/2}$. Take $\gamma_1=\gamma_1'/2$. The centre $0$ may be replaced by $z$, with $U/2$ for $U$.
\end{proof}

\subsection{The force}

Let $V$ be the completion at $t=U$, chosen as a Borel function of the field. For a site $x\in Q_{U/8}$ let $G_z$ be the product of $X_j$ along the coordinate path from $x$ to $z$. The \emph{frame at} $x$ is the gauge $G$. Let $\mathsf s_e\in\fg$ be the derivative of $S_j(V)$ in the left direction at the link $e$ in this frame.

\begin{lemma}\label{ind:force}
For each unit vector $H\in\fg$ and each real array $\nu$ on the links of $Q_{U/4}$ with $\|\nu\|_2\le1$ the sum $T=\sum_e\nu_e\langle H,\mathsf s_e\rangle$ satisfies $\|1_{\mathcal A}T\|_{L^q}\le CU^{-2}$.
\end{lemma}
\begin{proof}
Consider the flow $\dot X_e=\nu_eG_z^{-1}HG_zX_e$, $e=(z,z')$. Each initial piece of a coordinate path is a coordinate path. So $\dot G_z=\mathsf c_zHG_z$ with a real number $\mathsf c_z$, the sum of $\pm\nu$ over the path. Hence $G_z^{-1}HG_z$ is constant along the flow, and each link moves by a one-parameter group from the left. If the path to $z$ runs through $e$, the coefficient depends on $X_e$, but then $\dot X_e=\nu_eX_eG_{z'}^{-1}HG_{z'}$ with $G_{z'}$ independent of $X_e$. So the flow preserves the product of the Haar measures. Along the flow $\frac{\dd}{\dd t}S_j(V)=T$, and the second derivative is at most $C$ by (S1), as $\|\nu\|_2\le1$.
Let $X^{-t}$ be the field after the time $-t$, $0\le|t|\le t_0$. It changes each link by at most $t_0$, so the completions stay in the domain. By (C1) with $r=U/4$, $r'=U-1$, for $X\in\mathcal A$
\[
 \widehat p_j(X)\le\widehat p_j(X^{-t})\exp\{-btT+Cbt^2+\mathrm{err}_2\},\qquad\mathrm{err}_2=CbU^4e^{-cU}+C .
\]
Integrate. So $\E[1_{\mathcal A}e^{btT}]\le\exp\{Cbt^2+\mathrm{err}_2\}$, and $\Pro\{\mathcal A,|T|>\lambda'\}\le2\exp\{\mathrm{err}_2-cb\min(\lambda'^2,t_0\lambda')\}$. Hence
\[
 \|1_{\mathcal A}T\|_{L^q}\le C\{(q/b)^{1/2}+q/b+(\mathrm{err}_2/b)^{1/2}+\mathrm{err}_2/b\}\le CU^{-2},
\]
since $q/b\le U^{-4}$, $1/b\le U^{-4}$ and $U^4e^{-cU}\le CU^{-4}$.
\end{proof}

\subsection{From the force to the field}

\begin{lemma}\label{ind:inverse}
Let $A$ be a translation invariant symmetric matrix on two-forms with exponential range, $|A|\le C$, and $\langle dy,A\,dy\rangle\ge c|dy|^2$ for all one-forms $y$. For two-forms $F$ of finite support
\begin{equation}\label{ind:inv}
 F=K_1*(d^*AF)+K_3*dF,\qquad|K_1(z)|+|K_3(z)|\le C(1+|z|)^{-3}.
\end{equation}
\end{lemma}
\begin{proof}
Let $v_i=e^{i\xi_i}-1$. On the Fourier side $d$ is the exterior product with $v$ and $dd^*+d^*d=|v|^2$ on two-forms. Let $\Pi=dd^*/|v|^2$, a projection, and $F_\perp=(1-\Pi)F=|v|^{-2}d^*dF$. Apply $|v|^{-2}d$ to $d^*AF$. This is $\Pi AF=\Pi A\Pi F+\Pi AF_\perp$. So
\[
 F=F_\perp+(\Pi A\Pi+1-\Pi)^{-1}\{|v|^{-2}d(d^*AF)-\Pi AF_\perp\},
\]
where the inverse is bounded because $\Pi$ is the projection to the curls, so $\Pi A\Pi\ge c\,\Pi$. Both multipliers, acting on $d^*AF$ and $dF$, are smooth off $\xi=0$, and their derivatives of order $k$ are at most $C_k|\xi|^{-1-k}$. Decompose into dyadic shells $|\xi|\approx\sigma'$. Four integrations by parts bound the kernel of a shell by $C\sigma'^3(1+\sigma'|z|)^{-4}$. Sum over $\sigma'\le C$.
\end{proof}

\begin{proof}[Proof of \pref{ind:ext}]
Let $x\in Q_{U/8}$ and $C\le\sigma\le\eps U$. Let $F$ be the array of the logarithms of the faces near $x$ in the frame at $x$, and $a_e=|1-G_zX_eG_{z'}^{-1}|$. For $e\subset Q_r(x)$ a strip of at most $Cr$ faces bounds $a_e$ by the sum of their chords.

\emph{Two identities.} The product of the six faces of a cube $c$, suitably transported, is one. Expand it and remove the transports: $|(dF)_c|\le C\sum_{p\subset c}d_p\big(d_p+\sum_{e\subset c}a_e\big)$. By (S4), carried to the frame at $x$, $(d^*A_jF)_e$ differs from $\mathsf s_e$ by at most $Ce^{-c\sigma}+C\sum_pe^{-cd(e,p)}d_p\big(d_p+\sum a\big)$, with the sum of $a$ over a path from $e$ to $p$.

Let $\chi$ be a cutoff, one on $Q_{\sigma/2}(x)$, zero off $Q_\sigma(x)$, with differences at most $C/\sigma$. Apply \eqref{ind:inv} with $A=A_j$ to $\chi F$ at $x$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item The part $K_1*(\chi\mathsf s)$ is a sum $T$ as in \lref{ind:force} for each $H$, with $\nu$ a row of $K_1$ times $\chi$, and $\sum_z(1+|z|)^{-6}<\infty$ in dimension four. It gives $CU^{-2}$ in $L^q$ on $\mathcal A$.
\item The terms with a difference of $\chi$ have coefficients at most $C\sigma^{-4}$ on $C\sigma^4$ faces at distance comparable to $\sigma$ from $x$, up to exponential tails. By Cauchy's inequality and \eqref{ind:decayE} they are at most $C\sigma^{-2}$ on $\mathcal H$.
\item Let $M_q$ be the largest $\|1_{\mathcal H}d_p\|_{L^q}$ for $p\subset Q_{4\sigma}(x)$. The products of two small quantities in a shell of radius $r\le2\sigma$ about $x$ have the coefficient $Cr^{-3}$. By Cauchy's inequality their sum is at most $Cr^{-3}$ times the roots of $\sum d_p^2\le C(r/U)^{\gamma_1}$ and of $\sum(d_p+\sum a)^2$. The latter is a sum of $Cr^4$ squares of functions with $L^q$ norm at most $CrM_q$, so its root has the norm at most $Cr^3M_q$, as $q\ge2$. The sum over dyadic $r$ is at most $C(\sigma/U)^{\gamma_1/2}M_q$.
\end{enumerate}
So for each face $p$ at $x$
\begin{equation}\label{ind:iterate}
 \|1_{\mathcal H}d_p\|_{L^q}\le C(U^{-2}+\sigma^{-2})+C(\sigma/U)^{\gamma_1/2}M_q .
\end{equation}
Use this with $\sigma_k=\lfloor\eps U2^{-k}\rfloor$, $k=0,1,\dots$, one after the other, until $\sigma_k$ has a fixed size. Choose $\eps$ so small that the last coefficient is at most $\frac1{16}$. The centres move by at most $8\eps U$ and stay in $Q_{U/8}$. The sum of the first terms is at most $C_\eps U^{-2}\sum_k16^{-k}4^k$, and the last $M_q\le2$ has the factor $16^{-k}\le C_\eps U^{-4}$. So $\|1_{\mathcal H}d_f\|_{L^q}\le CU^{-2}$. The mass of $\mathcal A\setminus\mathcal H$ contributes at most $2e^{-cb/(qU)}\le CU^{-2}$. Therefore $\|d_f(X_j)\|_{L^q}\le CU^{-2}\le C(R'^{-2}+\sqrt{q/b})$. All steps are at a fixed exterior.
\end{proof}

\section{Forgetting and the exchange}\label{sec:indH}

Here \textup{(F)}, \textup{(E)} and \textup{(W)} are proved. The exterior is arbitrary in all three. No slot is ever held fixed, and no field has to be typical outside the band.

\subsection{Covariances under a convex cost}

\begin{lemma}\label{ind:covar}
Let $\phi:[0,\infty)\to[0,\infty)$ be nondecreasing and subadditive with $\phi(x)\le x$. Let a probability law on a product of closed balls, one for each slot, or on the full space, have the density $e^{-H}$ with
\[
 H''=b(A+D)-E,\quad A\ge c_A,\quad |A_{\nu\nu'}|\le C_Ae^{-c_1d(\nu,\nu')},\quad
 \sup_\nu\sum_{\nu'}e^{a\phi(d(\nu,\nu'))}|E_{\nu\nu'}|\le\tfrac14c_Ab ,
\]
where $A$ and $E$ are symmetric, and $D\ge0$ is block diagonal with one block for each slot. $A$, $D$, $E$ may depend on the point. If $a\le a_0[c_A,C_A,c_1]$, then for $1\le p\le\infty$, $\frac1p+\frac1{p'}=1$, in the norms of the law,
\begin{equation}\label{ind:covbound}
 |\langle f;g\rangle|\le\frac Cb\sum_{\nu,\nu'}e^{-a\phi(d(\nu,\nu'))}\|\partial_\nu f\|_p\,\|\partial_{\nu'}g\|_{p'},\qquad
 \|f-\langle f\rangle\|_p\le C_pb^{-1/2}\Big(\sum_\nu\|\partial_\nu f\|_p^2\Big)^{1/2}\quad(p\ge2).
\end{equation}
\end{lemma}
\begin{proof}
On balls add to $H$ a smooth convex barrier in $|v_\nu|$ for each slot and let it tend to the indicator. The barrier belongs to $D$. So let the space be the full one. The derivative $J(s)$ of the flow of $\dd v=-\frac12\nabla H\,\dd s+\dd W$ in the initial point solves $\dot J=-\frac12H''J$. Fix $\nu_0$ and put $\omega_\nu=e^{a\phi(d(\nu,\nu_0))}$. Since $\omega_\nu/\omega_{\nu'}\le e^{a\phi(d(\nu,\nu'))}\le e^{ad(\nu,\nu')}$, the norm of $\omega A\omega^{-1}-A$ is at most $C[C_A,c_1]a\le\frac14c_A$. $D$ commutes with $\omega$. The rows and columns of $\omega E\omega^{-1}$ have sums at most $\frac14c_Ab$. Hence $|\omega J(s)\omega^{-1}|\le e^{-c_Abs/4}$ on every path, and $|J_{\nu\nu_0}(s)|\le e^{-c_Abs/4-a\phi(d(\nu,\nu_0))}$. Insert this into $\langle f;g\rangle=\frac12\int_0^\infty\langle\nabla f\cdot\nabla P_sg\rangle\,\dd s$, $P_s$ the semigroup, and use H\"older's inequality. The second bound follows from the logarithmic Sobolev inequality with the constant $C/b$, which holds since $H''\ge\frac12c_Ab$.
\end{proof}

\subsection{Three facts on \texorpdfstring{$\psi_b$}{psi}}

\begin{lemma}\label{ind:psi}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $0\le\psi_b(x+y)-\psi_b(x)\le y$.
\item For $x\ge b$ one has $\psi_b(x/2)-\psi_b(x/4)\ge b/4$. If $C'\log(bx)\le c_Fb/8$, then $(bx)^{C'}e^{-c_F\psi_b(x/2)}\le e^{-c_F\psi_b(x/4)}$. For $x\le\Lambda^2=e^{2c_0b}$ this is the case if $c_0\le c_F/(32C')$ and $b$ is large.
\item If $|b-b'|\le C'$ and $x\le\Lambda^2$, then $|\psi_b(x)-\psi_{b'}(x)|\le C'(2+2c_0b)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) $\psi_b$ is concave with slope one at zero. (ii) The difference is $x/4$ for $x\le2b$, $b(1+\log\frac x{2b})-\frac x4\ge\frac b2$ for $2b\le x\le4b$, and $b\log2$ beyond. (iii) $\partial_b\psi_b(x)=\log(x/b)$ for $x\ge b$ and zero for $x\le b$.
\end{proof}

So powers of $b$ and $x$ are paid by a factor two in the argument, and the rate $c_F$ does not change. This is why (F) and (E) can be proved by induction with one rate.

\subsection{Forgetting}

\begin{proposition}\label{ind:forget}
\textup{(F$_j$)} follows from \textup{(B$_j$)}, from \textup{(E$_k$)}, \textup{(S$_k$)}, \textup{(D2$_k$)} at $k=(j-s)_+$ and at the levels $(j-ms)_+$, $m\le N/s$, and from \textup{(E)} at $(j-N)_+$.
\end{proposition}
\begin{proof}
Write $b=b_j$. Since $|b_l-b|\le C_N$ for the levels used, strengths are exchanged at the cost of constants or by \lref{ind:psi}(iii).

\emph{Boxes.} A box has at most $n^4$ sites. Layers and shells are sets of points of the box with a given range of distances from its boundary. The distance changes by at most one in each step, so no pin reads two sets that a layer of width $C$ separates. If the ends of the intervals move inwards, a box with the same $n$ is left. From level $j$ to $j-ms$ a box goes to a box with $3^{ms}n$ for $n$. Circles have at least $n_*$ sites, so the cubes in (B) are embedded. If an interval has at most $n_*$ sites, the right side of \eqref{ind:F} exceeds one, since $B_*$ is chosen after $n_*$.

\emph{Completion.} (E) asks for a torus that the band separates. Continue the output in the box by reflections at the ends of the intervals and keep the circles. This gives a torus with twice the length of each interval and at most $16n^4$ sites, and $K$ does not grow. A twist in a plane with an interval is moved off the box. In the plane of two circles the torus has the twist of the two systems.

\emph{Case $x\le e^4b$, $n\le C_N\Lambda_j^2$, the last $s$ levels.} For $x\le C[R]$ the claim is empty, as the right side of \eqref{ind:F} exceeds one. Let $k=(j-s)_+$. From the boundary of the box inwards take four layers $L_0,U_1,U_2,U_3$ of width $x/5$ and let $I$ be the rest. Let $G$ be the event that all slots of the last $s$ levels over $U_1\cup U_2\cup U_3$ are within $t_0$ of their centres. By (B$_j$) $G$ fails with probability at most $C[s]n^4e^{-\zeta b}$ in both systems. Let $\omega$ stand for the fields of the levels $k,\dots,j-1$ over $L_0\cup U_1$ and outside. By Markov's inequality, except for a set of $\omega$ with probability at most $Cn^4e^{-\zeta b/2}$, the conditional probability of $G$ given $\omega$ is at least $1-e^{-\zeta b/2}$. Call the other $\omega$ \emph{good}.

Let $\omega$ be good. Given $\omega$, the density of the fields $u$ over $U_2$, $\mathsf b$ over $U_3$ and $\mathsf i$ over $I$ is proportional to $\widehat p_k(\omega,u,\mathsf b,\mathsf i)$ times the pins. On $G$ the field $X_k$ has chords at most $C\vartheta^sD\rho+C[s]t_0\le\rho/2$ over the three layers. Apply (E$_k$) twice, with a completion that has all slots at their centres beyond the band.
\begin{itemize}
\item Band $U_1$: replace $\omega$ beyond $U_1$ by centres. This multiplies $\widehat p_k$ by a factor that depends on $\omega$ only, up to $e^{\pm\eps}$.
\item Band $U_3$: with $\mathsf i_*,u_*,\omega_*$ the centres, $\widehat p_k(\omega,u,\mathsf b,\mathsf i)\,\widehat p_k(\omega_*,u_*,\mathsf b,\mathsf i_*)$ and $\widehat p_k(\omega,u,\mathsf b,\mathsf i_*)\,\widehat p_k(\omega_*,u_*,\mathsf b,\mathsf i)$ differ by a factor $e^{\pm\eps}$.
\end{itemize}
Here $\mathsf i$ may be rough. The width of a band at level $k$ is $3^{s}x/5$, less a constant, and $3^{50}>5\cdot2000e^5$. So $\eps\le C[s]bn^4e^{-c_F\psi_b(ex)}$, and $\eps=0$ if $k=0$. The pins have range $C$, and no pin reads both $U_1$ and $U_3$, or both $U_2$ and $I$. So on $G$ the weight of $(\mathsf b,\mathsf i)$ given $\omega$ is
\[
 f(\mathsf b,\mathsf i)\,e^{h_\omega(\mathsf b)}\,e^{\pm2\eps},\qquad e^{h_\omega(\mathsf b)}=\int_{|u-u^0|\le t_0}\widehat p_k(\omega',u,\mathsf b,\mathsf i_*)\prod(\text{pins that read or produce }u)\,\dd u,
\]
where $\omega'$ is $\omega$ over $U_1$ and the centre beyond, and $f$ does not depend on $\omega$, nor on the system.

Let $\omega_1,\omega_2$ be good, from the two systems. We bound the oscillation of $h_{\omega_1}-h_{\omega_2}$ in $\mathsf b$. Join the slots of $\omega'_1$ and $\omega'_2$ over $U_1$ by segments. For all $\omega',u,\mathsf b$ here the fields are regular, and the law of $u$ has the density $e^{-H}$ with
\[
 H=b_kS_k+\sum_lb_l\sum_eE_e-F_k+(\text{normalizers and Haar terms}).
\]
By \lref{ind:chart}(i) and (D2$_k$) its Hessian in all slots is as in \lref{ind:covar} with $\phi(x)=\min(x,e^4b)$ and $a=20c_F$: the entries of $F_k''$ times $e^{a\phi}$ are at most $e^{-\kappa b/10+20e^4c_Fb}\le e^{-\kappa b/20}$, since $c_F\le c\kappa$, and there are at most $C_Nn^4\le e^{9c_0b}$ slots. By \eqref{ind:covbound} and Taylor's formula
\[
 |\partial_{\mathsf b}(h_{\omega_1}-h_{\omega_2})|\le C[s]b^2n^{8}e^{-20c_Fx/6}\le C[s]b^2n^8e^{-3c_Fx}
\]
in each slot of $\mathsf b$. So the two conditional laws of $(\mathsf b,\mathsf i)$ given $\omega_1,\omega_2$ differ by at most $C[s]\{b^2n^{12}e^{-3c_Fx}+bn^4e^{-c_F\psi_b(ex)}+n^4e^{-\zeta b/2}\}$. Since $\psi_b(x)\le\min(x,5b)$ and $c_F\le\zeta/20$, this is at most $\frac12(bn)^{C_2}e^{-c_F\psi_b(x)}$ with an absolute $C_2$, and in fact with $1.1x$ in place of $x$. Average over $\omega_1,\omega_2$.

\emph{The last $N$ levels, same range of $x$.} Couple the fields of the last $s$ levels at distance at least $0.95x$. If they agree, the output $X_{j-s}$ is the same there, and by (B$_j$) it is regular. Apply the first part with the output $X_{j-s}$, where the free distance is measured in units that are $3^s$ times smaller, and go on. The total distance used is at most $0.95x(1+2\cdot3^{-s})\le x$. At the older levels there are no tests, and $3^{ms}n\le C_N\Lambda_j^2$. The constants $C_N$ are absorbed in $b^{C_2}$.

\emph{Case $x\ge e^4b$, $n\le\Lambda_j$.} Let $T(x)$ be the largest distance in total variation for given $b$, over all boxes with $n\le\Lambda_j$. We show
\begin{equation}\label{ind:Trec}
 T(x)\le T(x/4)\,T(x/2)+\tfrac12e^{-c_F\psi_b(x)}.
\end{equation}
Couple the slots of the last $N$ levels over the layer $L$ of the distances between $x/4$ and $x/2$ such that they differ with probability at most $T(x/4)$.

If they differ, condition on everything at distance at most $x/2$, at all levels. What is left is a system with the free box of the distances above $x/2$, and two exteriors. Its $n$ is the same, and the points at distance $x$ from the old boundary have the distance $x/2$ from the new one. So the laws there differ by at most $T(x/2)$.

If they agree, let $\lambda$ be the common value. Divide $L$ into $2^i$ shells of equal width, $i=0,1,\dots$, as long as the width is at least $C[R,N]$. Call a shell \emph{regular} if all its slots are within $t_0$ of their centres, except in the outer and inner thirds. By (B$_j$) a shell is not regular with probability at most $C_Nn^4e^{-\zeta b}\le e^{-3\zeta b/4}$ under every condition on the other shells at all levels. So no shell of the $i$-th division is regular with probability at most $e^{-3\zeta2^ib/4}$. Let $i(\lambda)$ be the least $i$ for which there is a regular one. Let $k=(j-N)_+$. In a regular shell $X_k$ is regular, and it is determined by $\lambda$. So (E$_k$) applies, where the outside is integrated. The cross ratio of the weights of two inner fields under the two exteriors is at most $\eps_{(i)}$ in the logarithm, with the width $3^Nx/(12\cdot2^{i})$ at level $k$. Hence, given $\lambda$, the laws inside differ by at most $2\eps_{(i)}$. Here
\[
 \eps_{(i)}\le C_Nb\,n^4\exp\Big\{-c_F\psi_{b_k}\Big(\min\Big(\frac{3^Nx}{12C_32^i},\frac{\Lambda_k}{C_3}\Big)\Big)\Big\}.
\]
Let first the minimum be the first entry, and $3^N\ge12C_3e^3$. Then $\psi_{b_k}(\cdot)\ge\psi_b(x)+3b-ib\log2-C_Nc_0b-C_N$ by \lref{ind:psi}(iii). When it is the second one,
\begin{equation}\label{ind:capgain}
 \psi_{b_k}(\Lambda_k/C_3)-\psi_b(\Lambda_j)\ge c_0(b_k^2-b^2)-C(b+b\log b_k/b)\ge2c_0b(b_k-b)-Cb\ge3b,
\end{equation}
since $b_k-b\ge\frac12s\log3\cdot N$ by (S5), and $c_0s\log3\cdot N$ is large. Here $s>0$ is used, and it fixes $N$ after $c_0$. For $C_Nc_0$ in the first case one uses that $b_k\ge b$, so that \lref{ind:psi}(iii) is only needed for the finitely many early levels, where $|b_k-b|\le C$. So in both cases $\eps_{(i)}\le C_Nbn^4e^{-c_F\psi_b(x)-2c_Fb+c_Fib}$. Since $n^4\le e^{4c_0b}$ and $c_F\le\zeta/8$, the sum over $i$ of $\eps_{(i)}\Pro\{i(\lambda)\ge i\}$ is at most $\frac14e^{-c_F\psi_b(x)}$. The event that no division has a regular shell has at most the probability $e^{-c[R,N]\zeta xb}$, which is smaller. If $k=0$, $\eps_{(i)}=0$. This is \eqref{ind:Trec}.

Now \eqref{ind:F} follows by induction on $x$ from the first case. With $\mathsf P=(bn)^{C_2}$ the first term of \eqref{ind:Trec} is at most $\mathsf P^2\exp\{-c_F[\psi_b(x/4)+\psi_b(x/2)]\}$, and $\psi_b(\frac x4)+\psi_b(\frac x2)-\psi_b(x)=b(1+\log\frac xb-\log8)\ge2.9b$ for $x\ge e^4b$. As $\mathsf P\le(be^{c_0b})^{C_2}\le\frac12e^{c_Fb}$, this is at most $\frac12\mathsf Pe^{-c_F\psi_b(x)}$.
\end{proof}

\subsection{The exchange}

\begin{proposition}\label{ind:exch}
\textup{(E$_h$)} follows from \textup{(F$_l$)}, \textup{(B$_l$)}, $l\le h$, and \textup{(D2$_l$)}, \textup{(S$_l$)}, $l<h$.
\end{proposition}
\begin{proof}
\emph{The recursion.} Let $\varrho(x)$ be the distance of $x$ to the inside, $d(x)=\varrho(x)-g/2$ in the band, and $d<0$, $d>0$ on the two sides. At a finer level distances are tripled. Put $G_0=\lfloor g/2\rfloor-C$. Consider at a level $l$ four fields $Y_1,\dots,Y_4$, the \emph{sources} $Y_1,Y_2$ and the \emph{targets} $Y_3,Y_4$, for systems with the same free columns in $\{|d|\le u+G+C\}$. Outside the \emph{core} $|d|\le u$ the targets are the exchange of the sources: $Y_3=Y_2$, $Y_4=Y_1$ with all data inside, $Y_3=Y_1$, $Y_4=Y_2$ with all data outside. Each $Y_a$ has a \emph{reference} $V_a\in\mathcal D'_l$ on the torus $T'$ of $V$ that equals $Y_a$ on $\{|d|\le u+G\}$, and the references obey the same rule off the core. Let $\Delta$ be the sum over the sources minus the sum over the targets and
\[
 \mathsf D_l=\sup\Big|\Delta\big\{\log\widehat p^{(a)}_l(Y_a)-\log\widehat p_l^{T'}(V_a)\big\}\Big| .
\]
At the start $l=h$, $u=0$, $G=G_0$, the sources have the states $(1,1)$, $(2,2)$, the targets $(2,1)$, $(1,2)$, and $V_a=V$ for all $a$. So the references cancel, and $\mathsf D_h$ bounds the left side of \eqref{ind:E}. At level zero $\mathsf D_0=0$ if $G$ exceeds the range of $w$: a term that reads the band near the core has the same value for $Y_a$ and $V_a$, and every other term moves whole.

We prove for $l=h$, and in the same way for every $l\ge1$, with $b=b_{l-1}$, $v_l$ the number of sites of $T'$ at level $l$, $\Lambda=\min(\Lambda_l,\Lambda_{l-1})$ and every integer $t$ with
\begin{equation}\label{ind:twidth}
 2t\ge2R+C,\qquad10t\le G,
\end{equation}
that
\begin{equation}\label{ind:Drec}
 \mathsf D_l\le\mathsf D_{l-1}+Cb\,v_l\exp\{-c_F\psi_b(\min(t,\Lambda)/4)\},
\end{equation}
where $\mathsf D_{l-1}$ has the core $3(u+t)+C$ and the width $3(G-3t)-C$.

\emph{(a) Tests.} Let $\mathsf I=\{|d|\le u+G-2t\}$. In the systems of the $Y_a$ impose the last tests at the cells in $\mathsf I$, in those of $V_a$ at all cells, first at those in $\mathsf I$, in both cases about the centres $v^0(V_a)$. Each test at $x\in\mathsf I$ has a regular output and free columns in $Q_{2R}(x)$ by \eqref{ind:twidth}. So it fails with probability at most $e^{-\zeta b}$, given the earlier ones. The logarithm of a weight is that of the weight with tests minus the sum of the logarithms of these conditional probabilities.
For $x\in\mathsf I$ compare $Y_a$ with $V_a$. They agree, with their tests, within distance $t$. For $x\notin\mathsf I$ only references occur. The distance to the core is at least $8t$, and one compares $V_3$, $V_4$ with $V_1$, $V_2$. The centres of the tests differ at distance $y$ from the core by at most $Ce^{-cy}$, by \lref{ind:chart}(ii). As the density of a slot is at most $b^C$, moving them changes probabilities by at most $b^Ct^4e^{-ct}$. So in both cases two probabilities of one failure are compared, which are at most $e^{-\zeta b}$ and differ by at most $(bt')^{C}e^{-c_F\psi_{b_l}(t'/2-1)}$, $t'=\min(t,\Lambda)$, by (F$_l$) on the cube of radius $t'/2$. For $t'\le b$ use the first bound, for $t'>b$ the second one and \lref{ind:psi}(ii),(iii). In both cases the difference is at most $Ce^{-c_F\psi_b(t'/4)}$. The sum over all cells is bounded by the last term of \eqref{ind:Drec}.

\emph{(b) A formula for the quotient.} Let $W_a$, $W_a'$ be the weights with tests of $Y_a$, $V_a$. In the cells of $\mathsf I$, and in all cells of $T'$, set the links of the trees to one. Let $\mu_a$ be the law of the slots $x$ of level $l-1$ in the system $T'$ at the output $V_a$ with all tests. For such an $x$ and values $z$ of all free links of level $l-1$ off $\mathsf I$ let $(x,z)$ be the field with the slots of $x$ in $\mathsf I$ and $z$ elsewhere. Let $\mathsf u_a(x)$ be the constant density of the slots off $\mathsf I$ in their balls, with respect to Haar measure. Then
\begin{equation}\label{ind:quot}
 \frac{W_a}{W_a'}=\int\dd z\int\mu_a(\dd x)\,\mathsf u_a(x)\,\mathsf R_a(x,z),\qquad
 \mathsf R_a=\frac{\widehat p^{(a)}_{l-1}(x,z)\;\widehat k(Y_a|x,z)}{\widehat p^{T'}_{l-1}(x)\;\widehat k(V_a|x)},
\end{equation}
since $\mu_a$ cancels the denominator and $\mathsf u_a$ has integral one. If the integral over a part of the inside or outside is not carried out, the same holds without it. $(x,z)$ may be rough off $\mathsf I$.

\emph{(c) A coupling.} Measure the slots from the centres, $x=v^0(V_a)+w_a$. All four laws live on one product $\mathcal K$ of balls of radius $d$. By \eqref{ind:stringK} all fields made in this way at the levels $h-1,h-2,\dots$ have $\widehat K\le C_1(\rho/2+Cd)$, which is at most half the radius of $\mathcal D'$ on every torus. So (D2) applies to them. Let $(w_1,w_2)$ have the law $\mu_1\otimes\mu_2$, and let $(w_3',w_4')$ be the exchanged pair, $w'_3$ equal to $w_2$ for $d<0$ and to $w_1$ for $d>0$, $w'_4$ the other way round. For a slot $\nu$ let $l_\nu\ge1$ be its distance to the core, one in the core, $l'=\min(l_\nu,\Lambda)$, and
\[
 \omega_\nu=\exp\{c_F\psi_b(l'_\nu/4)\}.
\]
\emph{Claim: there is a coupling of $(w_3,w_4)\sim\mu_3\otimes\mu_4$ with the exchanged pair such that $|w_{\nu}-w'_{\nu}|\le C\omega_\nu^{-1}$ for all slots, almost surely.}

Let $e^{-bh^{\rm t}}$ and $e^{-bh^{\rm s}}$ be the densities of the two pairs on $\mathcal K^2$. Each exponent is the sum for two fields of $S_{l-1}$, the pins, the logarithms of normalizers and Haar densities, and $-F_{l-1}/b$.

\emph{Step 1, one argument.} $\omega_\nu|\partial_\nu h^{\rm t}-\partial_\nu h^{\rm s}|\le C$ at each point of $\mathcal K^2$. In the core this holds because all derivatives are at most $C$ and $\omega\le C$. At distance $l$ from the core the fields that enter $h^{\rm t}$ and $h^{\rm s}$ near $\nu$ agree to distance $l$, up to the differences of centres and copies, which are at most $Ce^{-cl}$. The pins then contribute $Ce^{-cl}$, and $S_{l-1}$ also, by (S1). For $F_{l-1}/b$ and $l'\le b$ the bound $e^{-\kappa b/2}$ of (D2) suffices, as $c_F\le\kappa$. For $l'>b$ note that $\partial_\nu\log\widehat p_{l-1}$ is the mean of the derivative of the last pin, a function of size $Cb$ of the slots of one level near $\nu$. By (F$_{l-1}$) on radius $l'/2$ two values differ by $Cb(bl')^{C_2}e^{-c_F\psi_b(l'/2-C)}$, and \lref{ind:psi}(ii) applies.

\emph{Step 2, two arguments.} Let $w$, $w'$ be two points of $\mathcal K^2$, $\delta=w-w'$ and $m=\max_\nu\omega_\nu|\delta_\nu|$. Let $h_0$ be $h^{\rm s}$ without the part $F_{l-1}$. By \lref{ind:chart}(i) its Hessian $\mathsf M$ on $\mathcal K^2$ satisfies $\mathsf M\ge c$ and $|\mathsf M_{\nu\nu'}|\le Ce^{-cd(\nu,\nu')}$. We show
\begin{equation}\label{ind:Fforce}
 \omega_\nu b^{-1}|\partial_\nu F(w)-\partial_\nu F(w')|\le e^{-\kappa b/40}m+C .
\end{equation}
Let $\widehat w$ be $w$ within distance $l'_\nu/2$ of $\nu$ and $w'$ beyond. \emph{Near part.} Between $w'$ and $\widehat w$ use (D2). If $d(\nu,\nu')\le l'_\nu/2$, then $l'_{\nu'}\ge l'_\nu/2$, and $\omega_\nu/\omega_{\nu'}\le\exp\{c_F[\psi_b(l'/4)-\psi_b(l'/8)]\}\le e^{c_Fb}$, because the bracket is at most $l'/8$ for $l'\le8b$ and $b\log2$ beyond. Also $\sum_{d\le\Lambda}e^{-(c_F/8)\psi_b(d)}\le C[c_F]+C\Lambda^4e^{-c_Fb/8}\le C[c_F]$. So this part is at most $C[c_F]e^{-\kappa b/10+c_Fb}m$. \emph{Far part.} $w$ and $\widehat w$ agree within $l'/2$ of $\nu$. If $l'\le2b$ use $|\partial_\nu F|\le e^{-\kappa b/2}$ and $\omega_\nu\le e^{c_Fb}$. If $l'>2b$ use (F$_{l-1}$) on radius $l'/2$ as in Step 1. No second derivative of $F$ is used at these distances. This is necessary, since (D2) has the rate $c_F/8$, and the claim has the rate $c_F$.

\emph{Step 3, the flow.} Let both pairs solve $\dd w=-\frac b2\nabla h\,\dd s+\dd W$ with reflection at the boundary of $\mathcal K^2$ in the normal direction and with the same Brownian motion, with $h=h^{\rm t}$ for $w$ and $h=h^{\rm s}$ for $w'$, started in their invariant laws. Fix a slot $\nu_0$ and let $\mathsf w_\nu=\omega_\nu e^{-a|\nu-\nu_0|}$ with a small $a=a[\dP]$. By \lref{ind:psi}(i) $\mathsf w_\nu/\mathsf w_{\nu'}\le e^{(a+c_F)d(\nu,\nu')}$. So for $a$ and $c_F$ small in terms of $\dP$ the symmetric part of $\mathsf w\mathsf M\mathsf w^{-1}$ is at least $c/2$. Since $\mathsf w$ is constant on each ball and the balls are convex, the reflection does not increase $|\mathsf w\delta|$. With $\sum_\nu e^{-2a|\nu-\nu_0|}\le C$, Steps 1 and 2 give
\[
 \frac{\dd}{\dd s}|\mathsf w\delta|\le\frac b2\Big\{-\frac c2|\mathsf w\delta|+C+Ce^{-\kappa b/40}m(s)\Big\}.
\]
The constant does not see the volume. Since $|\mathsf w\delta|\ge\omega_{\nu_0}|\delta_{\nu_0}|$, one may take the maximum over $\nu_0$. Let $\overline m=\limsup_sm(s)$, a finite number as $\mathcal K$ is compact. Then $\overline m\le C+Ce^{-\kappa b/40}\overline m$, and $\overline m\le2C$. The laws of $(w,w')$ at time $s$ are couplings of the two invariant laws. A limit of them as $s\to\infty$ proves the claim.

\emph{(d) The clip.} For $|d|>u+t$ replace the target fields by the exact exchange of the source fields. Call them $\widehat x_3,\widehat x_4$, and $\widehat x_a=x_a$ for the sources. By (c) each slot changes by at most $C\omega_\nu^{-1}$, $l_\nu\ge t$, and $\widehat K$ stays below half the radius of $\mathcal D'_{l-1}$. In \eqref{ind:quot} for the targets name the variables $z$ by the exchange rule too. Haar measure does not change, since the free cells inside belong to the inner state.

\emph{(e) The pins.} For the clipped fields the contribution of $\widehat k$ to $\Delta\log\mathsf R_a$ is zero. In $|d|\le u+t+3C_0$ all reads are in $\mathsf I$ and regular. There $\widehat k=k_b$ by (K2), and the factors for $Y_a$ and $V_a$ are equal. Every other factor, also that of a cluster, reads and produces only fields that are moved whole, as its range is $\frac32C_0$ and $t\ge C_0$.

\emph{(f) The price of the clip.} The derivative of $\log\widehat k$ and of $\log\widehat p_{l-1}$ in a link is at most $Cb$ for all fields, by (K5) and since the latter is a mean of the former. At level zero it is a property of $w$. So going back from $\widehat x$ to $x$ costs in $\Delta\log\mathsf R_a$ at most $Cb\sum_{l_\nu\ge t}\omega_\nu^{-1}$, which is bounded by the last term in \eqref{ind:Drec}. The densities $\mathsf u_a$ are constants whose product is the same for sources and targets, up to the Haar density at points that differ by $C\omega^{-1}$.

\emph{(g) The next level.} What is left of $\Delta\log\mathsf R_a$ is the quantity in $\mathsf D_{l-1}$ for the fields $(\widehat x_a,z)$ with the references $\widehat x_a$. They agree on $\mathsf I$, and off $|d|\le u+t$ the exchange rule holds. In units of level $l-1$ the core has the width $3(u+t)+C$ and the band the additional width $3(G-3t)-C$. The bound is uniform in $z$ and in the sample. Integrate it over the coupling and $z$, once for the sources over the targets and once the other way round. This proves \eqref{ind:Drec}.

\emph{The widths.} At age $l$, $l=0,1,\dots$, take $t_l=\lfloor3^lG_0/(100(l+1)^2)\rfloor$. Then the width $G_l$ satisfies $3^{-l}G_l\ge G_0-\frac3{100}G_0\sum_{a\ge1}a^{-2}-C\ge0.9G_0$, so $10t_l\le G_l$. The least of the numbers $3^l/(l+1)^2$ is $\frac34$, at $l=1$. So \eqref{ind:twidth} holds at every age if $\frac3{400}G_0\ge R+C$, and this follows from $g\ge270R+C$. The factor $270$ sees no rate. The sets $\{|d|\le u+G\}$ shrink, in units of level $h$, so they stay in the band.

\emph{The sum.} The ratio $(9/4)^l/(l+1)^2$ has minimum $9/16$ at $l=1,2$. For large $g$ we have $G_0\ge4g/9$, so $\frac14t_l\ge\frac g{1600}(\frac43)^l-\frac14\ge1.2\,(\frac43)^l\frac g{C_3}$. Let $y=\min(g,\Lambda_h)/C_3$, $b=b_h$, $\beta_l=b_{h-l-1}$ and $H_l=\min(\Lambda_{h-l},\Lambda_{h-l-1})$ as in \eqref{ind:Drec}. By (S5) both strengths at this cut are at least $z_l=b+d l-C$ with $d=\frac12s\log3>0$, and $\beta_l\le b+C(l+1)$. We claim
\begin{equation}\label{ind:agesum}
 \sum_{0\le l<h}C\beta_l\,81^l\exp\{-c_F\psi_{\beta_l}(\tfrac14\min(t_l,H_l))\}\le Cb\,e^{-c_F\psi_b(y)} .
\end{equation}
Use this $C$ also for the bound on upward changes in the choice of $c_0$ in Table~\ref{ind:table}. The proof uses only these strength bounds. Put $t=l\log(4/3)+\log(1.2)$. Before the cap the argument is at least $e^t y$. First use strength $b$. For $e^t y\le b$ the gain over $\psi_b(y)$ is $(e^t-1)y$. It pays $l\log81$ with a summable excess after multiplication by $c_F$, since $y\ge cR$ and $R$ is large after $c_F$. For $y\le b\le e^ty$ the gain divided by $b$ is
\[
 1-y/b+t-\log(b/y)\ge1-e^{-\min(t,\log b)}+(t-\log b)_+ .
\]
Indeed $1-e^{-u}+t-u$ decreases for $0\le u=\log(b/y)\le\min(t,\log b)$ since $y\ge1$. For $y\ge b$ the gain divided by $b$ is $t$. Thus for $t\le\log b$ on these last two branches there is a gain at least $b/6$, against only a fixed power of $b$ for all these ages together. Beyond $\log b$ there is in addition $b(t-\log b)$, giving a geometric tail.

Only boundedly many ages have $\beta_l<b$. At the argument $e^ty$ on the first branch the loss is at most $C\log(b/(b-C))$ by differentiation in the strength. On the other branches it is at most $C\log_+(e^ty/(b-C))\le C(1+c_0b)$, less than $b/12$ for small $c_0$ and large $b$.

At the cap use monotonicity in both arguments. Then $\psi_{\beta_l}(H_l/4)\ge f(z_l)$, where $f(z)=z(1+c_0z-\log(4z))$. For $z\ge b-C$ and large $b$, $f'(z)=2c_0z-\log(4z)\ge c_0b/2$. Also
\[
 f(b-C)-\psi_b(\Lambda_h/C_3)\ge b\log(C_3/4)-2Cc_0b\ge b
\]
by the choice of $c_0$. Thus the gain is at least $b+c_0bd l/2$. This sums even with the factor $(1+C(l+1)/b)81^l$. Now \eqref{ind:Drec}, \eqref{ind:agesum} and $v_l=81^lv$ give \eqref{ind:E}. The rate $c_F$ and the constant $C_3$ come out as they went in.
\end{proof}

\subsection{Whole columns}

\begin{proposition}\label{ind:whole}
\textup{(W$_j$)} follows from \textup{(E$_j$)}.
\end{proposition}
\begin{proof}
Let $\mathsf p_a(\mathbf i)$ be the weight of the system with the outside in the state $a$ and the free links $\mathbf i$ inside prescribed, where only the columns over the band are integrated. Then $\mu_a(\mathbf i)=\mathsf p_a(\mathbf i)/\int\mathsf p_a$, and by \eqref{ind:E}
\[
 \Big|\log\frac{\mu_1(\mathbf i)\,\mu_2(\mathbf i')}{\mu_2(\mathbf i)\,\mu_1(\mathbf i')}\Big|\le\eps_j(g,v)\qquad\text{for all }\mathbf i,\mathbf i'.
\]
So $\log(\dd\mu_1/\dd\mu_2)$ oscillates by at most $\eps_j$. Both laws have mass one, so this function has a value at most zero and a value at least zero.
\end{proof}

\section{The smooth part: free strings and the chart}\label{sec:indI}

The next four sections prove (S). They treat fields with small chords only, and no rough field occurs. We write the text for a simple group and one strength $b$. In this part $i$ is the level, $l=3^m$ stands for the scale of a group of $m$ steps, $\mathsf a$ is the number in \eqref{eq:kernel}, $d$ is also the additive curl, and $C_\circ$ is a constant that depends on $\dP$ and $\sigma$ only. Rates are chosen in the order $\sigma$, $\lambda\ll\sigma$, $\nu\ll\lambda$. \emph{Rows at rate $u$} of a kernel are the sums of the norms of its entries with the weight $e^{u\,\mathrm{dist}}$, one index fixed. If the kernel depends on a field, the supremum over the fields is taken inside the sum.

A field on a torus is also a field on $\Z^4$ that is periodic up to gauge transformations. The \emph{frame at} $x$ is the gauge in which the coordinate paths from $x$ have links one. The link $e$ at distance $r$ from $x$ is then a product over a strip of at most $4(r+1)$ faces, up to conjugation. Two paths of length $r$ with the same ends differ by at most $Cr^2$ conjugated faces.

\subsection{Free strings}

Let $B$ be a real, translation invariant matrix on the additive fields (link functions) on $\Z^4$ that commutes with the signed permutations, kills gradients, has an analytic symbol in a strip, and satisfies $B\ge c\,d^*d$, with the coefficient one of $p_1^2$ in the entry $22$ of its symbol. $\mathsf C_0$ has such a Hessian at the field one, by Definition~\ref{def:class} and the choice of $b_0$. Let $Q$ be the additive mean of the words, $\iota$ the insertion of zeros on the cell trees, and
\begin{equation}\label{ind:freerec}
 H_0=B,\quad L_i=\iota^*(H_i+\mathsf aQ^*Q)\iota,\quad P_i=\iota L_i^{-1}\mathsf a\,\iota^*Q^*,\quad H_{i+1}=\mathsf a(1-QP_i).
\end{equation}
So $H_{i+1}$ is the minimum over the fine field of $\langle x,H_ix\rangle+\mathsf a|Qx-y|^2$, and $P_iy$ is the minimizer. For all $x=P_iy+\iota L_i^{-1/2}z$
\begin{equation}\label{ind:freeid}
 \langle x,H_ix\rangle+\mathsf a|Qx-y|^2=\langle y,H_{i+1}y\rangle+|z|^2 .
\end{equation}

\begin{lemma}[Free strings]\label{ind:free}
Uniformly in $i$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $H_i$ has the properties of $B$ with constants $C$, $L_i\ge c$, $H_iP_i=Q^*H_{i+1}$, and $P_i$ maps gradients to gradients. The entries of $H_i$, $P_i$, $\log L_i$, $L_i^{\pm1/2}$ are at most $Ce^{-4\sigma\,\mathrm{dist}}$, with distances in units of the coarse lattice.
\item For $P^\circ=P_i\cdots P_{i+m-1}$, $l=3^m$, with any cell trees, a fine face $f$ and a coarse link $e$,
\[
 |(dP^\circ)_{fe}|\le C_\circ l^{-2}e^{-4\sigma|f/l-e|},\qquad|\Delta_f(dP^\circ)_{fe}|\le C_\circ l^{-3}(1+m)^4e^{-4\sigma|f/l-e|}
\]
for a difference $\Delta_f$ over one fine unit. A field of constant curl $F$ goes to one of constant curl $l^{-2}F$.
\item For two matrices $B$, the differences of the kernels in \textup{(a)} at level $i$ are at most $C\theta_0^ie^{-3\sigma\,\mathrm{dist}}$, $\theta_0<1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use the midpoints of links as their positions, $h_\mu=2\sin(p_\mu/2)$, $D_l(t)=\sin(lt/2)/(l\sin(t/2))$, $l=3^i$, and $u_k=(p+2\pi k)/l$ with $k$ centred modulo $l$. On tests orthogonal to gradients the arms of the words do not contribute. The means of $i$ steps compose to the mean over a cube of side $l$ of the straight products of $l$ links. Its multiplier is diagonal,
\[
 \mathsf b_{l,\mu}(u_k)=(-1)^{k_\mu}l\,D_l(u_{k,\mu})\,\mathsf d_l(u_k),\quad\mathsf d_l(u)=\prod_\nu D_l(u_\nu),\qquad \mathsf b_lh(u_k)=\mathsf d_l\,h(p).
\]
The minimum of a sum of two quadratic forms has as its inverse the sum of the inverses. So for real $p\ne0$, on vectors orthogonal to $h(p)$, $H_i$ is the inverse of
\begin{equation}\label{ind:freeinv}
 \mathcal G_i(p)=l^{-4}\sum_k\mathsf b_l\,\mathcal G_0(u_k)\,\mathsf b_l^*+\mathsf a^{-1}\!\!\sum_{r=1,3,\dots,l/3}r^{-4}\sum_{k\bmod r}\mathsf b_r\mathsf b_r^*,\qquad\mathcal G_0=(B+hh^*)^{-1},
\end{equation}
where the sum over $k$ in the second term uses the scale $r$. The added $hh^*$ has no effect on these vectors.

A gradient that vanishes at the roots of the cells clears the trees and changes neither term in the minimum. If $x$ is zero on the trees, then each link inside a cell closes with the tree, and a crossing differs from a word by bounded loops. So $|x|^2\le C(|dx|^2+|Qx|^2)$, and $L_i\ge c$ if $H_i\ge c\,d^*d$. Stationarity in all links gives $H_iP_i=Q^*H_{i+1}$.

\emph{Uniform bounds.} In a small strip about the real cube $|D_l(u_{k,\nu})|\le C/(1+|k_\nu|)$. The inverse $\mathcal G_0(u)$ is at most $C|u|^{-2}$ for $|\operatorname{Im}u|\le c|\operatorname{Re}u|$. So the terms of \eqref{ind:freeinv} with $k\ne0$ in the first sum are at most $C(1+|k|)^{-2}\prod_\nu(1+|k_\nu|)^{-2}$, and the sum at the scale $r$ is at most $Cr^{-2}$. Write $\mathcal G_i=N^{-1}+G$, where $N^{-1}$ is the term $k=0$ and $G$ is bounded and analytic, nonnegative for real $p$. Thus $N=l^4\mathsf b_l^{*-1}(B+hh^*)(p/l)\,\mathsf b_l^{-1}$ with the multipliers at $k=0$, which are $l$ times invertible matrices. $N$ is comparable to $|p|^2$ for real $p$. So $\mathsf W=(1+NG)^{-1}N=\mathcal G_i^{-1}$ is analytic in a smaller strip, and
\[
 H_i=\mathsf W-\frac{\mathsf Whh^*\mathsf W}{h^*\mathsf Wh}.
\]
Let $\mathsf q=l^2|h(p/l)|^2$ and $n=l^2\mathsf b_l^{*-1}h(p/l)/\mathsf d_l$. Since $\mathsf b_l^{-1}h(p)=h(p/l)/\mathsf d_l$ one has $Nh=\mathsf qn$ and $h^*Nh=\mathsf q^2\mathsf d_l^{-2}$. So the subtracted matrix is
\[
 \frac{(1+NG)^{-1}n\,n^*(1+GN)^{-1}}{\mathsf d_l^{-2}-n^*G(1+NG)^{-1}n},
\]
and its denominator $h^*\mathsf Wh/\mathsf q^2$ is at least $c$ on the real cube, hence it has no zero in a smaller strip. This is the point where a singularity at $p=0$ could occur, and it does not. So $H_i$ is analytic in a strip that does not depend on $i$. Its expansion at zero starts with $|p|^2I-pp^*$: by the symmetries the quadratic part of $B$ has diagonal entries $\alpha_1p_\mu^2+\alpha_2\sum_{\nu\ne\mu}p_\nu^2$ and the others $\alpha_3p_\mu p_\nu$, and $Bh=0$ gives $\alpha_1=0$, $\alpha_3=-\alpha_2$, with $\alpha_2=1$ by normalization. The upper bound on $\mathcal G_i$ gives $H_i\ge c\,d^*d$. A shift of the contour gives exponential decay. Conjugation of $L_i$ with $e^{t\,\mathrm{dist}}$ changes it by $O(t)$ in norm. So the resolvent on a contour about the spectrum gives the decay of $P_i$, $\log L_i$, $L_i^{\pm1/2}$. This is (a).

(b) Iterate $H_iP_i=Q^*H_{i+1}$. On a coarse wave with momentum $p$ the fine field $P^\circ y$ has, modulo gradients, at $u_k$ the amplitude $l^{-4}\mathcal G_i(u_k)\mathsf b_l^*H_{i+m}(p)y$. For $k=0$ replace this, modulo gradients, by $\mathsf b_l^{-1}(1-G'H_{i+m})y$, where $G'$ is $\mathcal G_{i+m}$ without the term $k=0$: $1-\mathcal G_{i+m}H_{i+m}$ has its range in the gradients. By the bounds above these representatives are analytic in a strip and at most $Cl^{-1}(1+|k|)^{-2}\prod_\nu(1+|k_\nu|)^{-1}$. The curl costs $C(1+|k|)/l$. The sum of $(1+|k|)^{-1}\prod_\nu(1+|k_\nu|)^{-1}$ over the shell $|k|\approx2^u$ is at most $C2^{-u}(1+u)^4$, and it converges. One more difference costs again $C(1+|k|)/l$, and the sum of $\prod_\nu(1+|k_\nu|)^{-1}$ over $|k|\le Cl$ is at most $C(1+m)^4$. The symbol of $dP^\circ$ at each residue is exact, hence periodic in $p$, and a shift of the contour along $f/l-e$ gives (b). At $p=0$ the amplitude at $k=0$ is $1/l$, and those at $k\ne0$ vanish to second order. Differentiate a wave at $p=0$ for the last claim.

(c) The quadratic parts at zero of two matrices $B$ are equal and odd powers do not occur. So they differ by $O(|p|^4)$, their inverses by $O(1)$ for real $p$, and \eqref{ind:freeinv} by $C9^{-i}$. Multiply by the two $H_i$ from both sides: $H_i$ differs by $C9^{-i}$ for real $p$, and so do the entries. By (a) they differ by $2Ce^{-4\sigma\,\mathrm{dist}}$. Take the first bound to the power $\frac18$ and the second to the power $\frac78$. The identity for the difference of two resolvents carries this to the other kernels.
\end{proof}

\subsection{The chart}

For a coarse field $Y$ let $IY$ be the fine field that has the link $Y_e$ on the crossings in the direction of $e$ and one inside the cells. Let $\chi_G$ be a smooth class function on $G$ with values in $[0,1]$ that is one for $|1-U|\le r_G$ and zero for $|1-U|\ge2r_G$, where $\log$ is smooth on $|1-U|<3r_G$. Put $y^{[x]}_e=\chi_G(U)\log U$, where $U$ is the link of $Y$ at $e$ in the frame at $x$. At the distance $r$ from $x$ this is $\log U$ as long as $(1+r)K(Y)\le c$. For a kernel $A$ on coarse additive fields $[A]_Y$ is the kernel with the values carried along coordinate paths from the parent of the column to that of the row, summed over all lifts on a torus. Put $\mathsf N_i=\exp(-\frac12\operatorname{sym}[\log L_i]_Y)$. A fine field is given by a noise $\zeta$, one element of $\fg$ for each slot, by
\begin{equation}\label{ind:smchart}
 X_\nu=e^{\xi_\nu}(IY)_\nu,\qquad\xi_\nu=((P_i-I)y^{[x]})_\nu+(\mathsf N_i\zeta)_\nu\quad\text{for a slot }\nu\text{ with parent }x .
\end{equation}
The noise is $\zeta=\tau z$ with a radial map for each slot: $\tau z$ has the direction of $z$ and the length $wh_\tau(|z|/w)$, $h_\tau(u)=u$ for $u\le1$ and $h_\tau(1+t)=1+t/(1+te^{-1/t})$. So $|\tau z|<2w$, $|D\tau|\le1$, and $w=\alpha_0\rho$ with a small $\alpha_0$. The cell trees may be moved by a signed permutation $\omega$ of the axes, and in the end one averages over $\omega$.

\begin{equation}\label{ind:dom}
 \widehat K(Y)=\sup_{0\le m\le\min(i,s_1)}\vartheta^{-m}K(Y_m),\qquad Y_0=Y,\qquad\vartheta=3^{-19/10},
\end{equation}
where $Y_{m+1}$ is the image of $Y_m$ under \eqref{ind:smchart} with $\zeta=0$. The supremum is also over the choices of $\omega$.

\begin{lemma}[Chart]\label{ind:chartS}
Let $\rho$ be small after $\alpha_0$, $s_1$, and let $|\zeta|_\infty\le2w$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The chart is covariant under gauge transformations and lattice symmetries, and Haar measure on the slots is $\det\mathsf N_i\prod_\nu j_G(\xi_\nu)\,\dd\zeta$.
\item $\widehat K(X)\le\vartheta\widehat K(Y)+C|\zeta|_\infty$. A string of fields $Y_0,Y_1,\dots$ made by the chart with noises at most $2w$ satisfies
\begin{equation}\label{ind:stringK}
 K(Y_m)\le C_1\Big(\vartheta^mK(Y_0)+\max_{u\le m}|\zeta_u|_\infty\Big),\qquad C_1=C_1[\dP,s_1].
\end{equation}
\item The derivatives of $\xi$ of order $n\le12$ in left coordinates of $Y$ and in $\zeta$ have entries at most $C_ne^{-2\sigma\mathsf R}$, $\mathsf R$ the largest distance of the arguments to the output. Those of first order are $P_i-I$ and $\iota L_i^{-1/2}$, carried along paths, up to $C\widehat K e^{-2\sigma\mathsf R}$, $\widehat K$ the larger of $\widehat K(Y)$ and $|\zeta|_\infty$. For $X$ in left coordinates the first derivatives are $P_i$ and $\iota L_i^{-1/2}$ with the same errors.
\item Let $m$ charts follow each other, $l=3^m>100$, at fixed noises, and let $\widehat K\le\rho$ with $\rho$ small after $m$. Let $x$ be a fine site and $[x]$ its ancestor. Modulo covariant gradients the derivative of the last field in $Y$ has at a fine link $e$, $r=d(x,e)$, the row
\[
 \sum_{e'}e^{\nu d(e',[x])}|(\partial X)_{ee'}|\le(C_\circ l^{-2}+\epsilon)(1+r)^2e^{2\nu r/l}+\epsilon e^{\nu r/24},
\]
with $\epsilon\to0$ as $\rho\to0$. Each column has modulo covariant gradients a representative with $\sum_e e^{\nu d([e],e')}|(\partial X)_{ee'}|\le C_\circ l^{3.1}+\epsilon$.
\end{enumerate}
\end{lemma}
A covariant gradient is a variation $V_e=\omega_x-\mathrm{Ad}(X_e)\omega_y$, $e=(x,y)$, of left coordinates.
\begin{proof}
(a) A gauge transformation that is constant on the cells rotates $y^{[x]}$ and $\zeta$ at their parents and maps the copy to the copy. The Jacobian is that of an affine map, followed by exponentials.

(c) A word of length $n'$ has derivatives of order $n$ at most $C_n(1+n')^n$. In the exponential series for $\mathsf N_i$ a chain of $u$ kernels costs $C^{u+1}(1+u)^n/u!$, if a part of the exponential weight pays for the total length. Replacing a composed path by a direct one costs $C\widehat K$ times the square of the length. In the frame at the parent the derivative of a framed logarithm is the input plus a gradient, which $P_i-I$ kills since the copy of a gradient gives zero free cost and satisfies the tree conditions, plus commutators at most $C\widehat K(1+\mathsf R)^C$, by the strip bound. This holds for $(1+\mathsf R)\widehat K\le c$. If $(1+\mathsf R)\widehat K>c$, the derivatives of $\chi_G\log$ along the path are at most $C(1+\mathsf R)^C$, and the kernels have the weight $e^{-4\sigma\mathsf R}(1+\mathsf R)^C\le C\widehat K^2e^{-2\sigma\mathsf R}$. So these links are in the error. Differentiating the copy in $X$ adds $\operatorname{Ad}_{e^\xi}I=I+O(\widehat K)$ on crossings. The differential of the exponential in left coordinates differs from the identity by $O(\widehat K)$.

(b) For fixed $m$ and $\zeta=0$
\begin{equation}\label{ind:contr}
 K(Y_m)\le(C_\circ3^{-2m}+C_mK(Y))K(Y).
\end{equation}
Indeed, in the frame at the ancestor of the tested face the input links are at most $C(1+r)K$, and the image is the linear string of \lref{ind:free}(b) plus an error $C_m(1+r)^{C_m}K^2$, by induction on $m$, as exponential kernels preserve polynomial growth. Fix $s_1$ with $C_\circ3^{-2s_1}\le\frac18\vartheta^{s_1}$, and then $\rho$ so small that \eqref{ind:contr} with $m=s_1$ gives $K(Y_{u+s_1})\le\frac14\vartheta^{s_1}K(Y_u)$. Let $Y_1$ be the image of $Y$. For $u+1\le s_1$ one has $\vartheta^{-u}K(Y_{1+u})=\vartheta\,\vartheta^{-(1+u)}K(Y_{1+u})\le\vartheta\widehat K(Y)$, and for $u=s_1$ one has $\vartheta^{-s_1}K(Y_{1+s_1})\le\frac14K(Y_1)\le\frac14\vartheta\widehat K(Y)$. With noise the image changes by $C|\zeta|_\infty$ on each link, and $\widehat K$ is Lipschitz with the constant $C_{s_1}$ under small changes of links. This proves the first claim. \eqref{ind:stringK} follows by iteration, since $K\le\widehat K\le C_1K$ by \eqref{ind:contr}.

(d) For fixed $m$ the derivative is $P^\circ$, carried along paths, up to $C_m\rho$ in weighted rows and columns: replace one factor after the other by (c). Subtract the covariant gradient whose potentials are the sums over coordinate paths from $x$. What remains at the link $e$ is additively a sum of $C(1+r)$ rows of the curl, each at most $C_\circ l^{-2}e^{\nu(r/l+3)}$ by \lref{ind:free}(b). The change of frames costs $C_m\rho(1+r)^{C_m}e^{\nu r/l}$. On a torus of side $n$ cut the potentials off at distance $n/8$. Beyond, the raw bound $C_m(1+r)^2e^{\nu r/l}$ is at most $\epsilon e^{\nu r/24}$ for $n\ge n_*$.

For the column let $V$ be a column of $P^\circ$, centred over its input, and $\mathsf r=lC_3(m+1)$ with $C_3=C_3[\dP,\sigma]$. Within $2\mathsf r$ subtract the gradient of the potential by paths from the centre. The rest is at most $CC_\circ\mathsf rl^{-2}$ per link. On the annulus between $\mathsf r$ and $2\mathsf r$ the field $V$ is at most $l^{-10}$ by the exponential decay, so up to a constant the potential is at most $CC_\circ\mathsf r^2l^{-2}$ there. Cut it off across the annulus with slope $C/\mathsf r$. In total the representative sums to at most $CC_\circ\mathsf r^5l^{-2}e^{3\nu\mathsf r/l}\le C_\circ'l^{3.1}$, if $\nu$ is small after $C_3$ and $C_\circ'$ absorbs the powers of $m$. The passage to the curved field costs $C_m\rho$.
\end{proof}

\subsection{The smooth recursion}

Let $\mathcal A=b\,\mathsf C_i+g$ be an action on $\mathcal D_i$, see (S), $S=\mathcal A/b$. Put $\Omega_b(\zeta,Y)$ for the logarithm of the Jacobian in (a), of $\det D\tau$, and of the normalized pins $(b/2\pi)^{-\dim G/2}\big(\int e^{-bE_e(X,v)}\dd v\big)^{-1}$, and
\begin{equation}\label{ind:Psi2}
 \Psi(Y,z)=\mathcal A(X)+b\Big\{\sum_eE_e(X,Y_e)+\tfrac12\big(|z|^2-|\tau z|^2\big)\Big\}-\Omega_b,\qquad X=X(Y,\tau z),
\end{equation}
\begin{equation}\label{ind:smrec}
 \mathcal A'(Y)=-\operatorname{avg}_\omega\log\int e^{-\Psi(Y,z)}\prod_\nu(b/2\pi)^{\dim G/2}\dd z_\nu .
\end{equation}
The term with $|z|^2-|\tau z|^2$ is zero for $|z_\nu|\le w$. So \eqref{ind:smrec} is one exact step of the run, where the slots are restricted by a smooth mask to $|\zeta_\nu|<2w$. In $z$ the cost is defined on a full space and has no boundary. By \eqref{ind:freeid} its leading part is $\frac12b|z|^2$, since the quadratic term in \eqref{ind:Psi2} completes the square.

\section{The smooth part: one step}\label{sec:indJ}

\subsection{Laws}\label{ss:laws}

Let $g=(g_x)$ be gauge invariant functions on $\mathcal D_i$ on all tori, covariant under the symmetries, twelve times differentiable, with $g_x(1)=0$ on tori without twist. Where a family is normalized by subtracting its value at the field one, the number subtracted on a torus $T$ with a twist is the one for the torus without twist that has the sides of $T$. So the constants that are dropped do not see the twist. Put
\[
 M(g)=\sup_x\sum_{e,e'}e^{\nu\mathsf R_x}|\partial_e\partial_{e'}g_x(1)|,\qquad
 N_r(g)=\sup_x\sum_{e_1,\dots,e_r}e^{\nu\mathsf R_x}\sup_Y|\partial_{e_1}\cdots\partial_{e_r}g_x(Y)|,
\]
$\mathsf R_x$ the largest distance of the arguments to $x$, and let $A_\lambda(g)$ be the supremum of $\rho^{-2}e^{\lambda L}|g_x(Y)-g_x(Y')|$ over $L\ge1$ and fields, also on different tori, that agree on $Q_L(x)$. For a large number $\Xi\ge1$ and $R=4,5$ let
\begin{equation}\label{ind:normR}
 \|g\|_R=\Xi^{R+1}M(g)+\sum_{r=3}^R\Xi^{R+1-r}N_r(g)+A_\lambda(g).
\end{equation}
For $\Xi=1$, $R=5$ this is \eqref{ind:smoothnorm}. We also write $g$ for the sum $\sum_xg_x$. Two families are \emph{equivalent} if their sums differ by a constant for each site. For constant two-forms $F,F'$ with values in $\fg$ let $y_F$ be the additive field with $dy_F=F$ that vanishes on the coordinate paths from $x$. Define the \emph{coefficient} $c(g)$ by
\begin{equation}\label{ind:coef}
 D^2g_x(1)[y_F,y_{F'}]=c(g)\langle F,F'\rangle .
\end{equation}

\begin{lemma}\label{ind:coeflem}
\eqref{ind:coef} defines a number. $c(g)$ is the coefficient of $p_1^2$ in the entry $22$ of the symbol of the Hessian of $\sum_xg_x$ at one. So it depends on the sum only.
\end{lemma}
\begin{proof}
At the field one gauge invariance gives $D^2g_x(1)[d\omega,\cdot]=0$, also for polynomials $\omega$, because of the weight in $M$. So the left side of \eqref{ind:coef} does not depend on the choice of $y_F$. Invariance under conjugation makes it a scalar on the simple algebra $\fg$. Different coordinate planes have different characters under reflections, and permutations identify the diagonal entries. Take the waves $e^{\pm ip x_1}$ in the direction $2$. By translations the sum over sites of the second derivatives at all sites is the symbol, and equals the second derivative of $g_0$ on the pair of waves. Constants are gradients. So to second order in $p$ only the two linear terms count, and their curl is that in \eqref{ind:coef}.
\end{proof}

A \emph{law} at level $i$ is an action $\mathcal A=b\,\mathsf C+g$ on $\mathcal D_i$ with these properties.
\begin{enumerate}[label=(L\arabic*),leftmargin=2.6em]
\item $\|\mathsf C\|_5\le\overline C$ with $2\lambda$ for $\lambda$, and the sum of $\mathsf C$ has at one a Hessian $H$ as $B$ in \eqref{ind:freerec}, so $c(\mathsf C)=1$.
\item $\|g\|_5\le\overline Gb$, $M(g)\le\rho^{1/2}b$ and $c(g)=0$.
\item For $3\le r\le12$ the derivatives of order $r$ of $\mathcal A/b$ and of $\mathsf C$, with one link fixed, have sums at most $\overline B$ with the weight $e^{\nu\operatorname{diam}}$, the supremum over fields inside.
\item $b\ge b_*$.
\end{enumerate}
Let $\eta\le\rho$ be the row norm at $2\sigma$ of $H-H_i$, where $H_i$ is the matrix of the chart. The constants are chosen in the order
\begin{equation}\label{ind:smorder}
 \sigma,\ \lambda,\ \nu,\ s_1,\ \alpha_0,\ D,\ l_0,\ \overline B,\ m,\ \Xi,\ \overline C,\ \overline G,\ \theta,\ \rho,\ n_*,\ b_*,
\end{equation}
where $D$ is the number in the definition of $\mathcal D_i$, $l_0$ is an auxiliary length, $m$ the number of steps in a group and $l=3^m$. In this and the next two sections $C$ may depend on all up to $\overline B$, $C_m$ also on $m$, $C'$ also on $\Xi,\overline C,\overline G$, and $C[\rho]$ on $\rho$. $\epsilon$ stands for numbers that tend to zero as $\rho\to0$, for $n\ge n_*[\rho]$ and $b\ge b_*[\rho]$.

\subsection{Taylor bounds}

\begin{lemma}\label{ind:taylorS}
Let $\widehat K(Y)$ be at most half the radius of $\mathcal D_i$, $n$ the least side, $\delta_1=\nu/1000$ and $\varkappa=\sup_pe^{-\delta_1d(x,p)}|\log Y_p|$, in the frame at $x$. With $|g|=\|g\|_4$ at $\Xi=1$
\begin{gather}
 |\partial_{e}g_x(Y)|\le C\{M(g)+\varkappa|g|\}\varkappa\,e^{-.8\nu d(x,e)}+C|g|e^{-cn},\notag\\
 |\partial_e\partial_{e'}g_x(Y)-\partial_e\partial_{e'}g_x(1)|\le C|g|\{\varkappa+e^{-cn}\}e^{-.8\nu\mathsf R_x},\label{ind:tay}\\
 |g_x(Y)-\tfrac12D^2g_x(1)[y,y]|\le C|g|\{\varkappa^3+e^{-cn}\},\quad|\partial_eg_x(Y)|\le C\rho|g|e^{-.7\lambda d(x,e)},\label{ind:tay2}
\end{gather}
where $y$ are the logarithms of the links in this frame, with a cutoff at a distance where $\varkappa e^{\nu r/10}$ is still small. The same bounds hold for the sums over the links with the weight $e^{.75\nu\mathsf R_x}$, and with the supremum over the fields with a given $\varkappa$ inside the sums.
\end{lemma}
\begin{proof}
\emph{Interpolation.} If the differences of a function in $m'$ directions with steps up to $t$ are at most $\mathsf U$, and its derivatives of order $q>m'$ that contain these directions at most $\mathsf V$, then the mixed derivative is at most
\begin{equation}\label{ind:interp}
 C_q(\mathsf Ut^{-m'}+\mathsf Vt^{q-m'}).
\end{equation}
Indeed $t^{-m'}$ times the difference is the mean of the derivative over a cube of side $t$. Extrapolate from the steps $ut/q$, $1\le u\le q-m'$, to zero by Taylor's formula.

Let $e$ be a link with $d(x,e)\ge3$. Two fields that differ near $e$ only agree on a cube of radius $d(x,e)-1$. So the differences of $g_x$ in directions that contain $e$ are at most $C|g|\rho^2e^{-\lambda d(x,e)}$. Use \eqref{ind:interp} with $q=4$ and $t=c\rho e^{-\lambda d/4}$. This gives for one or two directions, $m'=1,2$,
\begin{equation}\label{ind:agree}
 C|g|\rho^{2-m'}e^{-(1-m'/4)\lambda\mathsf R_x}\quad\text{and}\quad C|g|\rho^{2-m'}e^{-(1-m'/4)\lambda L}
\end{equation}
as bounds for the derivative and for its difference at two fields that agree on $Q_L(x)$. The first one contains the last bound of \eqref{ind:tay2}. The second one shows that $D^2g_x(1)$ has a limit on large tori, with an error $C|g|e^{-cn}$.

\emph{A path to one.} In the frame at $x$ the logarithms $y_e$ satisfy $|y_e|\le C(1+r)\min(\rho,\varkappa e^{\delta_1r})$, $r=d(x,e)$. Let $\mathsf r=\rho^{-1/10}$ and $n_*>50\mathsf r^2$. Let $\chi$ be a cutoff function of $r$. If $\varkappa<e^{-\delta_1\mathsf r}$, $\chi$ falls linearly from one to zero between $\mathsf r'$ and $2\mathsf r'$, $\mathsf r'=\min(n/50,30\nu^{-1}\log\frac1\varkappa)$. There $|\chi y|\le C\mathsf r'\varkappa^{.94}$, which is much smaller than $\rho$. If $\varkappa\ge e^{-\delta_1\mathsf r}$, it falls from $\mathsf r$ to $\mathsf r^2$ with the slope $C/((1+r)\log\mathsf r)$. Then the faces of the field with the logarithms $t\chi y$ are $t\chi\log Y_p$ up to $C\rho/\log\mathsf r+C\mathsf r^4\rho^2$, and the same holds for the images that define $\widehat K$, by \lref{ind:chartS}(c). So all fields $e^{t\chi y}$, $0\le t\le1$, are in $\mathcal D_i$.

$Y$ and $e^{\chi y}$ agree to the distance $\mathsf r'$ or $\mathsf r$. By \eqref{ind:agree} the derivatives through order two differ by at most $C|g|(\varkappa^4+e^{-cn})$ at the rate $.8\nu$, as $\lambda\gg\nu\gg\delta_1$. Along $t\mapsto e^{t\chi y}$ the $t$-derivative of a derivative of $g_x$ contains $\chi y$ as one more argument, and terms from the chart at a marked link with one factor $\chi y$. Since $\sup|\chi y|\le1$, orders one and two stay bounded by $C|g|$ at $.9\nu$, by Gronwall's lemma. A share $.05\nu$ of the rate pays for $(1+r)e^{\delta_1r}$. So orders one and two change by at most $C|g|\varkappa$, which is the second bound of \eqref{ind:tay}. Integrate once more, with $Dg_x(1)=0$ by conjugation: $Dg_x=D^2g_x(1)[\chi y,\cdot]+O(|g|\varkappa^2)$, and once more for the value. This proves \eqref{ind:tay} and \eqref{ind:tay2}.

One entry is at most the sum over all entries. There are at most $C(1+\mathsf r'')^{4m'}$ tuples with $\mathsf R_x\le\mathsf r''$. So the sum with the rate $.75\nu$ converges, and the bound for each entry does not see the field.
\end{proof}

The last remark is used often below. Kernels are taken at random fields, and norms in $L^q$ of their entries are summed.

\begin{lemma}[Force and Hessian]\label{ind:forceS}
For a law at $Y$ with $\widehat K=\widehat K(Y)$ at most half the radius, in the frame at the anchored link $e$,
\begin{gather}
 \big|b^{-1}\partial_e\mathcal A-(Hy)_e\big|\le C'\{\widehat K^2+\widehat KM(g)/b+e^{-cn}\},\label{ind:frc}\\
 \text{the rows at }.35\nu\text{ of }b^{-1}\mathcal A''-[H]_Y\text{ are at most }C'\{\widehat K+M(g)/b+e^{-cn}\}.\label{ind:hes}
\end{gather}
So these errors are at most $\rho^{4/3}$ and $\rho^{1/3}$. The rows at $.39\lambda$ of the same difference are at most $\rho^{1/200}$. If two fields agree within $L$ of $e$, the force differs by at most $C[\rho]e^{-.45\lambda L}$, and the derivatives of order two and three by $C[\rho]e^{-.37\lambda L}$ in rows. For $\mathsf C$ alone these rates may be doubled.
\end{lemma}
\begin{proof}
Sum \eqref{ind:tay} over the sites near $e$. All $\varkappa$ are at most $C\widehat K$, and $\operatorname{diam}\le2\mathsf R_x$. Changing the frame from $x$ to $e$ changes the logarithms, after a common rotation, by a gradient, which $H$ kills, and $C(1+\mathsf R_x)^C\widehat K^2$. This gives \eqref{ind:frc} and \eqref{ind:hes}. (L2) gives the two powers of $\rho$.

For the rates in $\lambda$ use \eqref{ind:interp} for the sum $\mathcal A/b$ with $q=12$, where (L3) bounds $\mathsf V$. For directions of diameter $T$ one of them has distance at least $T/2$ from each site. So differences that contain all directions are at most $C'\rho^2(1+T)^4e^{-\lambda T/2}$. The same holds with $T=L$ for the difference at two fields that agree within $L$ of the anchor: sites beyond $L/2$ are paired in the anchor, and nearer ones use $A_\lambda$. With $t=c\rho e^{-\lambda T/24}$ all rates below $(1-\frac{m'}{12})\frac\lambda2$ are reached at the order $m'$, that is $.45\lambda$, $.41\lambda$ and $.37\lambda$ for $m'=1,2,3$. Interpolate the entries of order two between $C'e^{-.414\lambda T}$ and the small bound: $(\rho^{1/3})^{.04}$ remains, and $.96\cdot.414>.39$.
\end{proof}

\subsection{The stationary representation}

Let $\Omega=(\Omega_\nu(t))$ be independent stationary Ornstein--Uhlenbeck processes with values in $\fg$, $\dd\Omega=-\Omega\,\dd t+\sqrt2\,\dd W$, with the standard normal law at each time. Put $(\mathcal Tu)(t)=\int_0^\infty e^{-r}u(t-r)\,\dd r$ and, for a law and $Y\in\mathcal D_{i+1}$,
\begin{equation}\label{ind:OU}
 Z=b^{-1/2}\Omega-\mathcal T\,\mathsf B(Y,Z),\qquad\mathsf B=b^{-1}\partial_z\Psi-z .
\end{equation}

\begin{proposition}\label{ind:stat}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $|\mathsf B|\le C\rho^{4/3}+C[\rho]/b$, and the derivatives of $\mathsf B$ in $z$ and in $Y$ have rows at $1.14\lambda$ at most $\rho^{1/300}$, distances in units of the coarse lattice.
\item \eqref{ind:OU} has exactly one solution within a bounded distance of $b^{-1/2}\Omega$. This distance is at most $w/8$. $Z(t)$ has for each $t$ the density proportional to $e^{-\Psi(Y,z)}$.
\item $Z$ has derivatives in $Y$ through order eleven in every $L^q$, $q<\infty$. The sums of the $L^q$ norms of their entries, with the weight $e^{\nu\operatorname{diam}}$, are at most $C_q$, and for the first order at most $C_q\rho^{1/300}$.
\item If two fields, also on different tori, agree within $L$ of a slot and the processes $\Omega$ are the same there, the two values of $Z$ at the slot differ in $L^q$ by at most $C_q\rho e^{-c'\sigma L}+C_q\rho^{1+c}e^{-1.11\lambda L}$.
\item For $b=\infty$, $g=0$ the solution is the constant $z_*(Y)$, the only critical point of the cost in $|z|_\infty<w/2$. The critical field is independent of the cell trees up to gauge. With $\eta$ as in Subsection~\ref{ss:laws} and $n$ the least side,
\[
 |z_*|\le C'(\widehat K^2+\eta\widehat K+e^{-cn}),\qquad
 |\partial_Yz_*|\le C'(\widehat K^{1/2}+\eta^{1/2}+e^{-cn}),\qquad
 |\partial_Y^2z_*|\le C'
\]
in the supremum norm for values and in rows at $\nu$ for derivatives.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) \emph{The pins.} The words are within $C\rho$ of each other. So $f_e(X,\cdot)$ has one nondegenerate minimum, with a Hessian $\mathsf a(1+O(\rho^2))$, and $E_e=\frac{\mathsf a}2|Qx-y|^2$ up to third order in the logarithms. After the substitution $v-v_*=b^{-1/2}u$ the normalized integral of $e^{-bE_e}$ is a smooth even function of $b^{-1/2}$, with derivatives in $X$ bounded for $b\ge1$.

\emph{The leading part.} To first order the logarithms of $X$ in a common frame are $P_iy+\iota L_i^{-1/2}\zeta$, with an error $C\rho^2$ times a polynomial in the distance, by \lref{ind:chartS}(c). Insert this into $b^{-1}\mathcal A+\sum E_e$ with \lref{ind:forceS}. Replacing $H$ by $H_i$ in the linear force costs $C\eta\rho$ by the strip bound in the frame of each row. In the Hessian this costs $C\eta$ in rows at $1.15\lambda$. Both fit in the errors below since $\eta\le\rho$. By \eqref{ind:freeid} the force in $\zeta$ is $\zeta+O(\rho^{4/3})$, and the second derivatives in $\zeta\zeta$ and $\zeta Y$ are $1$ and $0$ up to rows $C\rho^{1/200}$ at $1.15\lambda$. In units of the coarse lattice the rate $.39\lambda$ is $1.17\lambda$. In the terms with second derivatives of the chart the force is $O(\rho)$.

\emph{The mask.} In \eqref{ind:Psi2} the square $\frac12|\tau z|^2$ cancels exactly, and $\frac12|z|^2$ is left. Since $\mathsf B$ contains $D\tau$ with $|D\tau|\le1$, and the derivatives of $\tau$ of order $n'$ are at most $Cw^{1-n'}$, the second derivative of $\tau$ costs $C\rho^{4/3}/w$. The derivatives of $\log\det D\tau$ of order $n'\ge1$ are at most $Cw^{-n'}$, since $h_\tau'(1+t)=(1-e^{-1/t})(1+te^{-1/t})^{-2}>0$ is comparable to $t^{-3}$ for large $t$, with bounded derivatives of its logarithm. Divided by $b$ this is $C[\rho]/b$.

(b) The map $u\mapsto-\mathcal T\mathsf B(Y,b^{-1/2}\Omega+u)$ is a contraction in the supremum over slots and times. Its solution is stationary and satisfies $\dd Z=-b^{-1}\partial_z\Psi\,\dd t+\sqrt{2/b}\,\dd W$, for which $e^{-\Psi}$ is invariant. Two solutions with the same noise approach each other at the rate $\frac12$ in the supremum norm, by the rows of $\mathsf B_z$. So the invariant law is unique.

(c) Differentiate \eqref{ind:OU}. The inverse $(1+\mathcal T\mathsf B_z)^{-1}=\sum_u(-\mathcal T\mathsf B_z)^u$ has absolute rows at most two. At the order $n'$ the equation for $Z^{(n')}$ has on the right side the terms of the chain rule with lower orders. Products of kernels that are connected through their indices are summed from the leaves to the output, since diameters add up. H\"older's inequality is used with $q$ times the number of factors. (L3) bounds the derivatives of the action. A derivative of $\tau$ of order at least two is different from zero only for $|\Omega_\nu|\ge cwb^{1/2}$, an event of probability $e^{-cbw^2}$, which pays $w^{-n'}$ for $b\ge b_*$. Difference quotients converge by the same bounds.

(d) Let the two fields agree within $L$ in coarse units, $L$ large. Parts of the chart that reach beyond contribute at a fine distance $r$ from the slot at most $C\rho e^{-c\sigma(L-r/3)}$. Change one of the fine fields by this amount so that they agree within $2.98L$ fine units. \lref{ind:forceS} bounds the change of the force. For equal arguments $Z$ the force $\mathsf B$ near the slot then differs by at most $C\rho e^{-c'\sigma L}$ from the leading part, and for the remainder one interpolates $\rho^{4/3}$ with $C'\rho e^{-2.97\cdot.45\lambda L}$, which leaves $\rho^{1+c}e^{-1.18\lambda L}$. Insert the second solution, continued by zero, into the first equation and sum the inverse series at the rate $1.12\lambda$. The outer part of size $C_q\rho$ enters through small rows.

(e) For $b=\infty$, $g=0$ put $\mathsf G(Y,z)=z+\mathsf B(Y,z)$ with $\Omega_b$ omitted. The equation is $\mathsf G(Y,z)=0$. Part (a) gives the unique solution, inside $w/8$. Put $N=\iota L_i^{-1/2}$ and $D_H=H-H_i$. At $z=0$ the quadratic cost for $H_i$ has zero slot force and zero mixed derivative by \eqref{ind:freeid}. Thus in the frame of each row the remaining linear force is $N^*D_H P_i y$, and the remaining constant mixed derivative is $N^*D_H P_i$. The first is bounded by $C\eta\widehat K$, since framed links at distance $t$ cost $C(1+t)\widehat K$ and the kernels have exponential rows. The second has rows at most $C\eta$ at $\nu$. By \eqref{ind:frc}, \eqref{ind:hes} and \lref{ind:chartS}(c) the errors are at most $C'(\widehat K^2+e^{-cn})$ and $C'(\widehat K+e^{-cn})$, respectively. Indeed the errors in the first derivatives of the chart multiply a force of order $\widehat K+e^{-cn}$ in the first estimate. In the second, $.35\nu$ in fine units gives $1.05\nu$ in coarse units.

Invert the average of $\mathsf G_z$ on the segment from zero to $z_*$ by (a). This gives the bound for $z_*$. Inside the mask $\mathsf G$ has bounded second derivative rows by (L3) and the chart bounds. Thus $\mathsf G_Y$ changes by at most $C'|z_*|_\infty$ in rows. The identity $\partial_Yz_*=-\mathsf G_z^{-1}\mathsf G_Y$ gives even the first powers of $\widehat K$ and $\eta$ at this rate. One more differentiation gives the last bound. Finally a change of trees preserves the unmasked cost by gauge invariance. Its linear change carries the free minimum to the free minimum by uniqueness modulo gauge. Hence the transformed noise is at most $C'(\rho^2+\eta\rho+e^{-cn})<w/2$ by the same framed expansion. Uniqueness identifies the two fields up to gauge.
\end{proof}

\section{The smooth part: orders and transport}\label{sec:indK}

\subsection{Derivatives of high order}

For a gauge invariant $f$ and a covariant gradient $V_e=\omega_x-\mathrm{Ad}(Y_e)\omega_y$ one has $Df[V]=0$. In left coordinates at $Y$ differentiate this identity $r-1$ times. So in $D^rf$ a covariant gradient in one argument may be replaced by derivatives of $f$ of orders below $r$, in which $\omega$ is multiplied at one link by other arguments. We call this the \emph{gauge identity}.

\begin{lemma}\label{ind:orders}
Let \textup{(L1)}, \textup{(L2)}, \textup{(L4)} hold below level $i$, and let the strengths of successive levels differ by a factor at most $1+\rho$. If the action of level zero satisfies \textup{(L3)} with a constant that depends on $\mathcal C$, then \textup{(L3)} holds at level $i$, with $\overline B$ chosen as in \eqref{ind:smorder}.
\end{lemma}
\begin{proof}
Assume (L3) at the levels below $i$. Differentiate \eqref{ind:smrec} first in the fixed link. The result is the mean of $\partial_Y\Psi$ at the solution of \eqref{ind:OU}. Differentiate $r-1$ more times by \pref{ind:stat}(c). The result divided by $b$ is the mean of
\[
 b^{-1}D^r\mathcal A(X)[\partial_YX,\dots,\partial_YX]
\]
with fixed noises, plus terms of two kinds. First, terms that contain the order $r$ of $\mathcal A$ and a derivative of $Z$ of first order, or that come from $Z^{(r-1)}$ behind the small second derivative of $\Psi$ in $zY$. These are at most $\epsilon$ times the constant of order $r$ at the older level. Secondly, terms with lower orders of $\mathcal A$, which are polynomials in the constants of the orders $3,\dots,r-1$. The coefficients of these polynomials do not depend on $\overline B$, since they use the first two orders, \lref{ind:forceS}, and the bound two for the inverse.

Iterate over $m_0$ steps, $l_0=3^{m_0}$, and use in the leading term the chain of charts. In the argument that carries the fixed link replace the column by the representative of \lref{ind:chartS}(d). The discarded covariant gradient gives lower orders by the gauge identity. The sum over the column is at most $C_\circ l_0^{3.1}+\epsilon$. Fix its fine link $x$ and use in all other arguments the rows of \lref{ind:chartS}(d) about $x$, again up to lower orders. The polynomial and exponential factors in $r'=d(x,\cdot)$ are at most $e^{11\nu r'/24}(1+r')^C$ for $r\le12$, and the weight $e^{\nu\operatorname{diam}}$ of the older level pays for them. So the order $r$ is multiplied by at most
\[
 CC_\circ^{r-1}l_0^{\,3.1-2(r-1)}+\epsilon .
\]
For $r\ge3$ the exponent is at most $-.9$. Choose $l_0$ such that this is at most $\frac12$ for $3\le r\le12$, then the bounds for the orders $3,4,\dots,12$ one after the other, each above twice the polynomial in the earlier ones and above the values after at most $m_0$ steps from the start. The largest is $\overline B$. It was chosen before $\rho$.
\end{proof}

\subsection{Transport}

For a family $g$ and laws of the form \eqref{ind:Psi2} let
\[
 (\mathsf Tg)_{x'}(Y)=\operatorname{avg}_\omega\sum_{x\in\text{cell}(x')}\E\,g_x\big(X(Y,\tau Z)\big),\quad\text{minus its value at }Y=1,
\]
with the convention of Section~\ref{sec:indJ} on tori with a twist. $\mathsf T^m$ is the product of $m$ such operators at successive levels, with laws of one run or with averages of laws over a parameter. Let $v=1/b$ for the smallest strength $b$ of these levels.

\begin{proposition}\label{ind:transS}
For $R=4,5$, $3\le r\le R$ and $\|\cdot\|=\|\cdot\|_R$,
\begin{align}
 |c(\mathsf T^mg)-c(g)|&\le C[\rho]\,v\|g\|,\label{ind:tc}\\
 M(\mathsf T^mg)&\le C_mM(g)+C[\rho]v\|g\|,\notag\\
 M(\mathsf T^mg)&\le(C_\circ l^{-.9}+\epsilon)M(g)+C[\rho]v\|g\|\qquad\text{if }c(g)=0,\label{ind:tm}\\
 N_r(\mathsf T^mg)&\le(C_\circ^rl^{4-2r}+\epsilon)N_r(g)+C_m\Big(M(g)+\sum_{3\le u<r}N_u(g)\Big)+\epsilon\|g\|,\label{ind:tn}\\
 A_\lambda(\mathsf T^mg)&\le\tfrac14A_\lambda(g)+C_m\Big(M(g)+\sum_{3\le u\le R}N_u(g)\Big)+\epsilon\|g\|.\label{ind:ta}
\end{align}
So $\|\mathsf T^mg\|\le\frac12\|g\|$ if $c(g)=0$, for $m$ and then $\Xi$ large. One step costs a factor that does not depend on $\rho$.
\end{proposition}
\begin{proof}
\emph{Order $r$.} In $D^r\E g_x(X)$ the term with $D^rg_x$ and $r$ first derivatives of the chart at fixed noises is bounded with \lref{ind:chartS}(d) about $x$ and the gauge identity. There are $l^4$ sites over $x'$. This gives $C_\circ^rl^{4-2r}$, and $e^{\nu\mathsf R_x}$ pays for the factors $e^{2\nu r/l}$ and $e^{\nu r/24}$. A first derivative of $Z$ costs $\epsilon$. The other terms contain lower orders of $g_x$, for which \lref{ind:taylorS} gives rows at $.75\nu$, and $.75>\frac13$ is enough after one step.

\emph{Agreement.} For one step let $Y,Y'$ agree within $L$ of $x'$, take the same processes $\Omega$ there, and change the image of $Y'$ within the fine radius $2L$ about $x$ such that it agrees with that of $Y$. By \pref{ind:stat}(d) the change at the fine distance $r$ is at most $C_q\{\rho e^{-c'\sigma(L-r/3)}+\rho^{1+c}e^{-1.11\lambda(L-r/3)}\}$ in $L^q$. Use the last bound of \eqref{ind:tay2} for this change, and $A_\lambda(g)$ with the radius $2L$. Divided by $\rho^2$ the difference of the values is at most
\[
 C\|g\|_4\{e^{-c'\sigma L}+\rho^ce^{-1.1\lambda L}\}+A_\lambda(g)e^{-2\lambda L}.
\]
For $L$ below a large constant use \eqref{ind:tay2} for the values, which gives the terms with $M$ and $N_u$. The first exponential is then at most $\frac1{16}e^{-\lambda L}$. Iterate.

\emph{The second derivative at one.} Multiply all processes by $u/\sqrt v$, $|u|\le\sqrt v$, and the strengths that occur in $\Omega_b$ by $v/u^2$. Then $u=\sqrt v$ is the given law. By \pref{ind:stat} the second derivative of $\mathsf T^mg$ at one is a function of $u$ with two derivatives, at most $C[\rho]\|g\|$. It is even, because $(u,\Omega)\mapsto(-u,-\Omega)$ changes nothing. So it differs from its value at $u=0$ by $C[\rho]v\|g\|$.

At $u=0$ the field one is mapped to the field one, and the derivative of $X$ is the minimizer for the quadratic form with the actual Hessian $H'$ of the sum of the action at one. By \eqref{ind:hes} it differs from $P_i$ by $\epsilon$ in rows at $\nu$. It maps a field of constant curl $F$ to one of constant curl $F/9$, exactly. Indeed, $P_iy_F$ has this curl, modulo gradients. $H'$ kills every field of constant curl, because it kills gradients and has no term of first order in $p$. The difference $QP_iy_F-y_F=-\mathsf a^{-1}H_{i+1}y_F$ is zero too. So $P_iy_F$ is stationary for $H'$ as well. Each cell has $81$ sites, and $81\cdot9^{-2}=1$. So $c$ is preserved at $u=0$. This is \eqref{ind:tc}. Here the dimension four enters.

Let $c(g)=0$. For a product of $m$ free maps use for each of the two arguments the frame at $x$. A row is at most $C_\circ l^{-2}(1+r)e^{\nu r/l}$. Subtract from one argument the field of constant curl that has the same curl at $x$. By \lref{ind:free}(b) the rest is at most $C_\circ l^{-3}(1+m)^4(1+r)^2e^{\nu r/l}$. Gradients do not count, and the pair of two fields of constant curl gives $c(g)=0$. There are $l^4$ sites, so the sum is at most $Cl^{-1}(1+m)^4M(g)$. The perturbation of the strings costs $\epsilon M(g)$.
\end{proof}

\subsection{The dependence on the strength}

\begin{proposition}\label{ind:strength}
Let $\mathcal A=b\,\mathsf C+g$ be a law at level $i$. Up to equivalence \eqref{ind:smrec} has the form
\begin{equation}\label{ind:split}
 \mathcal A'=b\,\mathsf C'+J(b)+\mathsf F,\qquad\mathsf F=\int_0^1\mathsf T_{b,ug}\,g\,\dd u,
\end{equation}
where $\mathsf C'$ is the critical value of $\mathsf C(X)+\sum_eE_e(X,Y_e)$, $\mathsf T_{b,ug}$ the transport in the law of $b\mathsf C+ug$, and $J$ does not depend on $g$. With $\mathsf D=b\,\partial_b$ at fixed $\mathsf C$ and $g$
\[
 \|J\|_5+\|\mathsf DJ\|_4+b\,|c(\mathsf DJ)|\le C[\rho],\qquad\|\mathsf F\|_5+\|\mathsf D\mathsf F\|_4+b\,|c(\mathsf D\mathsf F)|\le C[\rho]\,\|g\|_5 .
\]
In particular the limit $\mathsf j=\lim_{b\to\infty}c(J(b))$ exists, and $|c(J(b))-\mathsf j|\le C[\rho]/b$. It is $\mathsf j=c(\frac12\log\det\mathsf L-\frac12\log\det\mathsf A)$, where $\mathsf L(Y)$ is the Hessian of the cost in the slots at the critical point, in frames that are invariant under the group, and $\mathsf A(Y)$ is the direct sum of the Hessians of the pins at their minima.
\end{proposition}
\begin{proof}
The derivative of $-\log\int e^{-\Psi_{ug}}$ in $u$ is the mean of $g(X)$ in the law of $ug$. This is \eqref{ind:split}, with $J$ the remainder at $g=0$.

\emph{$\mathsf F$.} The bound for $\mathsf F$ is \pref{ind:transS}. For $\mathsf D\mathsf F$ differentiate \eqref{ind:OU} in $\log b$. The equation for $\mathsf DZ$ has the same inverse, and on the right side $-\frac12b^{-1/2}\Omega$, the derivatives of $\Omega_b$, and $-b^{-1}$ times the force of $ug$. So $\mathsf DZ$ has the bounds of \pref{ind:stat} with $C[\rho]$. It costs one more derivative of $g$, which is why $\|\cdot\|_4$ stands on the left. For the agreement let two fields agree within $L$. \lref{ind:forceS} at order two and \pref{ind:stat}(d) give the rate $1.06\lambda$ for $\mathsf DX$. The derivative $Dg_x$ is compared by \eqref{ind:agree} within $2L$, and the change of $X$ there costs $D^2g_x$, which falls at the rate $.5\lambda$ in fine units, and $3\cdot.5>1.06$. For the coefficient use the scaling $u$ of the proof of \pref{ind:transS}: it is an even function of $b^{-1/2}$ whose value at zero does not depend on $b$.

\emph{$J$.} Put $a=b^{-1/2}$, $\Phi=(\Psi+\Omega_b)/b$ at $g=0$, $z_*$ its critical point, $z=z_*+a\xi$ and
\[
 \beta(\xi)=\int_0^1(1-u)\langle\xi,(\Phi_{zz}(z_*+ua\xi)-1)\xi\rangle\,\dd u-\Omega_b(z_*+a\xi).
\]
Then $\Psi=b\,\mathsf C'+\frac12|\xi|^2+\beta(\xi)$, and $J=\int_0^1\E\,\beta(\Xi_u)\,\dd u$, where $\Xi_u$ has the density $e^{-|\xi|^2/2-u\beta}$. It is the solution of $\Xi=\Omega-u\,\mathcal T\beta_\xi(\Xi)$. Here $\beta_\xi(0)$ is bounded, and $\beta_{\xi\xi}=\Phi_{zz}-1-a^2(\Omega_b)_{zz}$ has small rows by \pref{ind:stat}(a). So the equation is solved as in \pref{ind:stat}, with moments of all orders. Give each row of the quadratic form to the parent of its slot, each local density to its place, and the trace in $\log\det\mathsf N_i$ to its diagonal blocks. Average over $\omega$ and subtract the values at one. This defines $J_{x'}$ as a gauge invariant function with the symmetries of the lattice, since $\xi$ is rotated with its parent, and $\Omega$ has an invariant law. Each derivative in $a$ brings one factor $\xi$ and one derivative of the cost. So five field derivatives, or four and two derivatives in $a$, need at most eight derivatives of the cost, and (L3) has twelve. The rates of agreement are twice those of \pref{ind:stat}, as only $\mathsf C$ occurs. They leave $2.1\lambda$ for $J$, and by \eqref{ind:interp} $1.05\lambda$ after one derivative in $a$. $J$ is even in $a$, as $(a,\xi)\mapsto(-a,-\xi)$ shows. So $\mathsf DJ=-\frac12a\,\partial_aJ=O(a^2)$ on the coefficient, and the limit exists.

At $a=0$ the integral is Gaussian. It gives $\frac12\log\det\Phi_{zz}$ minus the limit of $\Omega_b$. At a critical point $\Phi_{zz}=\mathsf t^*\mathsf L\mathsf t$ with the derivative $\mathsf t$ of the chart into invariant frames, and $\log\det\mathsf t$ cancels the Jacobian in $\Omega_b$. The normalized integral over a pin tends to a constant times $(\det\mathsf A_e)^{-1/2}$.
\end{proof}

\section{The smooth part: runs}\label{sec:indL}

Let $w\in\cA$, $b_0=\kappa\beta$, $\mathsf C_0$ the classical part of $A_w/\kappa$ and $g_0=\beta A_w-b_0\mathsf C_0$ without the terms of size $e^{-c\beta}$. By Definition~\ref{def:class} $\|g_0\|_5\le C$, and $c(g_0)=0$ if $\kappa$ is the exact coefficient, which depends on $\beta^{-1}$ smoothly. For Wilson's weight $g_0=0$. Define by \pref{ind:strength}, with $U_i=J_i(b_i)+\mathsf F_i$ and $\gamma_i=c(U_i)$,
\begin{equation}\label{ind:runrec}
 \mathsf C_{i+1}=\mathsf C_i',\qquad b_{i+1}=b_i+\gamma_i,\qquad g_{i+1}=U_i-\gamma_i\mathsf C_{i+1}.
\end{equation}
So $\mathcal A_{i+1}=b_{i+1}\mathsf C_{i+1}+g_{i+1}$ is the new action up to a constant for each site, and $c(g_{i+1})=0$, since $c(\mathsf C_{i+1})=1$ by \lref{ind:free}(a) and \lref{ind:coeflem}. Put $S_i=\mathcal A_i/b_i$.

\begin{theorem}\label{ind:run}
As long as $b_0,\dots,b_i\ge b_*$ the actions $\mathcal A_0,\dots,\mathcal A_i$ are laws. With $\theta<1$ and $\mathsf j_i=\lim_{b\to\infty}c(J_i(b))$
\begin{equation}\label{ind:runb}
 \|g_i\|_5\le C[\rho](1+\theta^i\|g_0\|_5),\qquad|\gamma_i|\le C[\rho],\qquad|\gamma_i-\mathsf j_i|\le C[\rho]\,(1+\|g_i\|_5)/b_i .
\end{equation}
There are a family $\mathsf C^*$ and a number $\mathsf j$ that do not depend on $w$, with $\|\mathsf C_i-\mathsf C^*\|_5\le C[\rho]\theta^i$, modulo equivalence, and $|\mathsf j_i-\mathsf j|\le C[\rho]\theta^i$. Moreover $\alpha W(Y)\le\sum_x\mathsf C_{i,x}(Y)\le AW(Y)$ on $\mathcal D_i$.
\end{theorem}
\begin{proof}
\emph{The classical part.} By \eqref{ind:freerec} the Hessians of $\mathsf C_i$ at one are the $H_i$. The second derivative of $\mathsf C_{i,x'}$ at one is the cost of the free history that ends at $y$, $y_u=P^\circ y$, for the sites over $x'$:
\[
 \sum_xD^2\mathsf C_{0,x}(1)[y_0,y_0]+\sum_{u<i}\ \sum_{\text{pins of level }u}\mathsf a\,|Qy_u-y_{u+1}|^2 .
\]
The rows of $P^\circ$ over $3^i$ levels in the frame at $x$ are at most $C_\circ3^{-2i}(1+r)e^{\nu r3^{-i}}$, and there are $3^{4i}$ sites. So the first sum has a bounded norm $M$. In the second one $Qy_u-y_{u+1}=-\mathsf a^{-1}H_{u+1}y_{u+1}$, and $H_{u+1}$ kills fields of constant curl. With $l=3^{i-u-1}$ the rest of the row is at most $Cl^{-3}(1+i-u)^4$, and there are $Cl^4$ pins. So the level contributes $Cl^{-2}(1+i-u)^8$, and the sum over $u$ is bounded. Hence $M(\mathsf C_i)\le C$.
For $N_r$ and $A_\lambda$ use \eqref{ind:tn}, \eqref{ind:ta} with zero noise and the rate $2\lambda$. The pins that are added in each step have bounded norms. So $\|\mathsf C_{i+m}\|_5-\Xi^6M\le\frac12\|\mathsf C_i\|_5+C[m,\Xi]$, and (L1) holds with a suitable $\overline C$. Orders up to twelve are \lref{ind:orders}.

\emph{The remainder.} Unroll $m$ steps of \eqref{ind:runrec}. By \pref{ind:transS}, as $c(g_i)=0$, and \pref{ind:strength}
\[
 \|g_{i+m}\|_5\le\tfrac12\|g_i\|_5+C[\rho]\Big(1+\max_{i\le u<i+m}b_u^{-1}\|g_u\|_5\Big).
\]
So $\|g\|_5\le C[\rho](1+\theta^i\|g_0\|_5)$. The same recursion for $M(g)$ alone by \eqref{ind:tm} gives $M(g_i)\le C[\rho]$. Both are below the limits in (L2) for $b_*$ large. Then $|\gamma_i|\le C[\rho]$, so $b_{i+1}/b_i$ is within $\rho$ of one, and \lref{ind:orders} applies. This proves by induction that all actions are laws. The last bound of \eqref{ind:runb} is \pref{ind:strength} for $J$, and $|c(\mathsf F_i)|\le C[\rho]b_i^{-1}\|g_i\|_5$ by \eqref{ind:tc}.

\emph{The limits.} Let $\mathsf C_i,\overline{\mathsf C}_i$ belong to two starts. By \lref{ind:free}(c) the charts of level $i$ differ by $C\theta_0^i$, and for $i\ge i_0[\rho]$ one chart serves both. The critical value does not depend on the chart. Interpolate the actions linearly. The derivative of the critical value along the segment is the value of $\mathsf C_i-\overline{\mathsf C}_i$ at the critical point. So the difference is transported by an average of operators $\mathsf T$ with zero noise, and its coefficient is zero. Both families have bounded norms $\|\cdot\|_5$, so by \pref{ind:transS} with $R=5$ the norm $\|\cdot\|_5$ of the difference falls geometrically. A constant for each site stays one. Apply this to the starts $\mathsf C_0$ and $\mathsf C_1$ too. So $\mathsf C_i$ converges, and the limit does not depend on the start. For $\mathsf j_i$ use the formula at the end of \pref{ind:strength}. It contains second derivatives of the cost at the critical point and two derivatives in $Y$, at the field one. By \eqref{ind:interp} and the bounds of order twelve, the differences of the derivatives through order nine fall geometrically, and so does the difference of the charts. Hence $\mathsf j_i$ converges, with a limit that does not depend on the start.

\emph{The two bounds.} At fixed small chords let $\beta\to\infty$ in Definition~\ref{def:class}(i). After kinetic normalization $cW\le\mathsf C_0\le CW$. Along the successive small critical points ending at $Y$ the value of $\mathsf C_i$ is $\mathsf C_0(X_0)+\sum_{u<i,e}E_e(X_u,X_{u+1,e})$. Telescope \eqref{ind:fallB} on the whole torus and use \eqref{ind:fallA} at the two ends. This gives the lower bound.

On a cover of degree $D'$ the classical value at the lifted field is $D'$ times its value below. Indeed the chart lifts by summation over paths in \eqref{ind:smchart}, also for the exponential by its series. Use the lifted trees and transition functions. Inductively the preceding value and the pin cost multiply by $D'$ on repeated configurations. Their derivative there is invariant under deck transformations in these frames. Thus stationarity on repeated variations gives stationarity on all variations by averaging. Uniqueness in the small slot balls identifies this point with the critical point on the cover.

For $i>0$ compare the critical value with the value at zero noise by convexity. The image $X$ lies in the half domain. By \eqref{ind:tay2} and summability of the weights in $\varkappa_x^2$,
$\mathsf C_{i-1}(X)\le CW(X)+C|T|e^{-cn}$,
with the fixed volume ratio absorbed in $C$. Moreover $W(X)+\sum_e E_e(X,Y_e)\le CW(Y)$ by the chart and the local pin bound. Indeed at zero noise the strip bound gives
$|\xi_\nu|\le C\sum_p e^{-cd(x,p)}d_p(Y)$
at parent $x$, by summing the exponential row of $P_{i-1}-I$ over the lifted paths. Square and sum. Each face of the copy is trivial or a coarse face, and the pins vanish on the copy with flat local data. Apply this on covers clearing the twists, divide by their degrees and let all periods grow.
\end{proof}

\subsection{The drift}

\begin{lemma}\label{ind:drift}
$\mathsf j=-s\log3$ with $s=11C_G/(24\pi^2)$, where $C_G=\sum_u|[T,T_u]|^2$ for a unit vector $T$ and an orthonormal basis $(T_u)$ of $\fg$.
\end{lemma}

The proof is in Section~\ref{sec:indO}. It uses only the formula for $\mathsf j$ in \pref{ind:strength} and \tref{ind:run}. The sign is what matters for the induction: $b_i$ grows with the age.

\begin{proof}[Proof of \textup{(S)} from \lref{ind:drift}]
(S1) is (L1) to (L3) with the normalization $S_i=\mathsf C_i+b_i^{-1}g_i$. (S2) is \eqref{ind:runb}. For (S3) sum \eqref{ind:tay2} on $T$ itself, taking $D$ large enough that $K\le\rho$ lies in the half domain by \eqref{ind:stringK}. Add $b_i^{-1}|g_i(Y)|\le Cb_i^{-1}\{(M(g_i)+\rho\|g_i\|_5)W(Y)+\|g_i\|_5|T|e^{-cn}\}$, which changes $\alpha$ and $A$ by little. For (S4) let $H'=H_i+b_i^{-1}D^2g_i(1)$ be the Hessian of $S_i$ at the field one. It kills gradients, and $H'\ge(c-\epsilon)d^*d$ since $M(g_i)/b_i$ is small. So $H'=d^*A_id$ with a symmetric translation invariant matrix $A_i$ that has exponential range, and $\langle F,A_iF\rangle\ge c|F|^2$ for $F=dy$. In the frame at $e$ sum the first bound of \eqref{ind:tay} in the form $|\partial_eg_x(Y)-D^2g_x(1)[y,\cdot]|\le C\|g\|_4(\varkappa_x^2+e^{-cn})e^{-cd(x,e)}$ of its proof. Since $\varkappa_x^2\le\sum_pe^{-cd(x,p)}|\log Y_p|^2$ and $F_p=\log Y_p$ differs from $(dy)_p$ by products of this kind, the force differs from $(d^*A_iF)_e$ by at most $C\{\sum_pe^{-cd(e,p)}d_p^2+e^{-cn}\}$. (S5) is \eqref{ind:runb}, $\mathsf j_i=-s\log3+O(\theta^i)$, and $S_i-\mathsf C^*=O(\theta^i+b_i^{-1})$, with $S^*=\mathsf C^*$.
\end{proof}

\subsection{Two runs}

\begin{proposition}\label{ind:tworun}
Let two runs with strengths $b_k^\pm$, remainders $g_k^\pm$ have $|\log(b_k^+/b_k^-)|=:\Delta_k\le1$ for $k\ge i_0[\rho]$. Put $v_k=\max_\pm1/b_k^\pm$ and $\mathsf E_k=(1+\|g_k^+\|_5+\|g_k^-\|_5)(\Delta_k+\theta^k)$. Then for a representative $\delta g_k$ of the difference of the remainders
\[
 \|\delta g_i\|_4\le C[\rho]\Big(\theta^{i-i_0}\|\delta g_{i_0}\|_4+\sum_{i_0\le k<i}\theta^{i-k}\mathsf E_k\Big),\qquad
 |\gamma_i^+-\gamma_i^-|\le C[\rho]\{v_i(\|\delta g_i\|_4+\mathsf E_i)+\theta^i\}.
\]
If two runs of depths at least $J$ are compared by their age $h$, and $|b^+(0)-b^-(0)|=\Delta\le1$ with last strengths at least $B_*$, then $|b^+(h)-b^-(h)|\le C[\rho](\Delta+e^{-\xi_0(J-h)})$ for $0\le h\le J-i_0$.
\end{proposition}
\begin{proof}
Change one datum after the other in \eqref{ind:split}.

\emph{References.} At fixed $b$ and $g$ let the classical parts and the charts of level $k$ change, by $C\theta^k$ in all kernels. In \eqref{ind:OU} use the same processes $\Omega$ and the same $\tau$. The forces differ by $C[\rho]\theta^k$ with rows, so $|\delta Z|\le C[\rho]\theta^k$, and the same holds for the derivatives in $Y$ through order four, as one derivative more of the cost pays for the change of an argument. So $J$ and $\mathsf F$ change by $C[\rho]\theta^k$ and $C[\rho]\theta^k\|g\|_5$ in $\|\cdot\|_4$. For the coefficient of $\mathsf F$ use the scaling $u$. Its value at $u=0$ is $c(g)$ for both references, by the proof of \eqref{ind:tc}. It is even, and its second derivative in $u$ changes by $C[\rho]\theta^k\|g\|_5$. So $|\delta c(\mathsf F)|\le C[\rho]\theta^kv\|g\|_5$. Only $J$ contributes $C[\rho]\theta^k$ without the factor $v$.

\emph{Strengths.} Integrate \pref{ind:strength} in $\log b$. \emph{Remainders.} The derivative of $-\log\int e^{-\Psi}$ in the remainder is an averaged transport of $\delta g$. So $\delta g_{k+1}$ is the transport of $\delta g_k$ plus a source with norm at most $C[\rho](\mathsf E_k+v_k\|\delta g_k\|_4)$, and its coefficient is zero by the projection in \eqref{ind:runrec}. \pref{ind:transS} gives the contraction over $m$ steps, and the claims follow.

\emph{Two depths.} Let $B=\min b^\pm(0)$, $m_h=B+h$ and $u_h=|b^+(h)-b^-(h)|$. By (S5) $b^\pm(h)$ is comparable to $m_h$, and summing (S5) for both runs gives $u_h\le\Delta+C[\rho](1+\log(1+h/B))$. So $u_h/m_h$ is small for $B\ge B_*$. At the age $h$ the level is $k=J-h$, up to a shift, $\Delta_k\le Cu_h/m_h$ and $\|g_k\|_5\le C[\rho]$ if both starts have $\|g_0\|_5\le C$. Sum the bound for $\gamma^+-\gamma^-$ from the age $h$ to zero and insert the first bound. With $N_1=J-i_0$ and some $r_1<1$
\[
 u_h\le\Delta+C[\rho]r_1^{N_1-h}+C[\rho]\sum_{t=1}^h\sum_{k'=t}^{N_1}r_1^{k'-t}m_{k'}^{-1}m_t^{-1}u_{k'}.
\]
Divide by $\Delta+e^{-\xi_0(N_1-h)}$ with $r_1e^{\xi_0}<1$ and take the supremum. The double sum is at most $C[\rho]\sum_tm_t^{-2}\le C[\rho]/B$ times it. For $B\ge B_*$ it is absorbed.
\end{proof}

\section{The density}\label{sec:indM}

Here (D) and (C) are proved. The function $F_j$ collects the effects of rough fields. It is carried from level to level by a linear map, the transport, which is estimated in the next section.

\subsection{One exact step}

\emph{A step law.} Let $Y\in\mathcal D'_{k+1}(T)$, $b=b_k$, and let $\mathcal A$ be a law at level $k$ in the sense of Section~\ref{sec:indJ}. Let $F$ be a function on $\mathcal D'_k(T)$ such that at all fields with $\widehat K$ at most half the radius
\begin{equation}\label{ind:tilt}
 |\partial_\nu F|\le e^{-\kappa b/2},\qquad|\partial_\nu\partial_{\nu'}F|\le e^{-\kappa b/10-(c_F/8)\psi_b(x)},\qquad |\partial^uF|\le b^C\ (1\le u\le4),
\end{equation}
where $x=\min(d(\nu,\nu'),\frac12\Lambda_k)$.
The \emph{step law} $\mathsf Q_Y$ is the law on the space of all $z=(z_\nu)$ with the density proportional to $\exp\{-\Psi(Y,z)+F(X(Y,\tau z))\}$, see \eqref{ind:Psi2}. It depends on the trees $\omega$. By \eqref{ind:half} $\widehat K(X(Y,\tau z))$ is always at most half the radius of $\mathcal D'_k(T)$.

For a single run use the tilt $uF_k$, $0\le u\le1$. For two runs use the strength $ub^++(1-u)b^-$, $\mathcal A=u\mathcal A^++(1-u)\mathcal A^-$, the pins $(k_{b^+})^u(k_{b^-})^{1-u}$ and the tilt $uF^++(1-u)F^-$, where $b^+$ and $b^-$ are within a factor two and the matrices $H^+$ and $H^-$ of the two classical parts differ by at most $\rho$ in rows at $2\sigma$, so that one chart serves both. Use one fixed run for the chart throughout, the minus run in the second case. If $p_k$ is the lesser input depth, the discrepancy $\eta_k$ of the interpolated classical Hessian from this chart is at most $C\theta_0^{p_k}$ by \lref{ind:free}(c). For unequal depths compare also consecutive levels by starting \eqref{ind:freerec} at $H_1$ and summing the geometric tail. For two runs require $p_k\ge i_0[\rho]$ throughout. For the second kind of law $b_k$ stands for the smaller one of $b^+$, $b^-$ in all bounds, in $\Lambda_k$ and in $\mathcal D'_k$. With the strength $ub^++(1-u)b^-$ the classical part has weights proportional to $ub^+$ and $(1-u)b^-$. The remainder is $ug^++(1-u)g^-$. Use both normalizers with the indicated powers. The common images have a fixed margin inside both half domains. Indeed the smaller strength can only increase the type, and the zero noise strings of length at most $s_1$ differ by $C[s_1]\theta_0^{p_k}$ by \eqref{ind:smchart} and \lref{ind:free}(c), increasing $i_0$ by $s_1$ if necessary. This fits in the slack $1/2-3\vartheta-1/24>0$ of \eqref{ind:half} times the least radius. On this common image domain the law bounds follow by convexity. In the proofs of \lref{ind:forceS} and \pref{ind:stat} use the force and Hessian estimates of each run on its own half domain and take the indicated combinations in the common chart.

\emph{Coordinates.} Let $z_*(Y)$ be the critical point of the classical cost, \pref{ind:stat}(e), and $z=q+z_*(Y)$. We \emph{freeze the noise} by fixing $q$. Write $H(Y,q)$ for the negative logarithm of the density in $q$, and $\widehat v=v^{\rm lin}(Y)+\mathsf N_kz$, an affine function of $z$, with $v^{\rm lin}=(P_k-I)y$.

\begin{lemma}\label{ind:stepH}
Let $\mathsf c\ge1$, let the torus have sides at most $\mathsf c\Lambda_k$, and let $b$ be large after $\mathsf c$. In $q$, in $z$, and in $\widehat v$ the cost is as in \lref{ind:covar} with $\phi=\psi_b$ and $a=c_F/16$. For the following moment bounds suppose also that the derivatives of the sum $g$ of orders one to three have rows bounded by $C[\rho]$ with one link fixed and weight $e^{.4\nu\operatorname{diam}}$ on the images. Measure distances in the mixed derivatives in coarse units. Then for $1\le p<\infty$
\begin{align*}
 \|q_\nu\|_{L^p}&\le C_pb^{-1/2},\qquad\|\partial_{q_\nu}\partial_hH\|_{L^p}\le C_p[\rho]\,b^{1/2}\sum_ee^{-\nu d(\nu,e)}|h_e|,\\
 \|\partial_{q_\nu}\partial_h\partial_{h'}H\|_{L^p}&\le C_p[\rho]\,b^{1/2}\sum_{e,e'}e^{-\nu\max(d(\nu,e),d(\nu,e'))}|h_e||h'_{e'}|,
\end{align*}
up to $e^{-\kappa b/40}$ times the same sums with $e^{-(a/2)\psi_b}$ for the exponentials. On a torus with longer sides the Hessian assertion holds for the slots in a cube of side $\Lambda_k$, at fixed values of the others.
\end{lemma}
\begin{proof}
Let $\bar b$ be the strength in the smooth cost, so $b\le\bar b\le2b$. Then $\bar b^{-1}\Psi_{zz}$ is one plus small rows at $1.14\lambda$, by \pref{ind:stat}(a). The second derivative of $F(X(\tau z))$ has entries bounded by \eqref{ind:tilt}, as the chart has exponential rows. For $d\le\mathsf c\Lambda_k$ one has $\psi_b(d)\le\psi_b(\min(d,\frac12\Lambda_k))+C[\mathsf c]b$, and the last term occurs only for $d\ge\frac12\Lambda_k$, where $\psi_b(\frac12\Lambda_k)\ge\frac12c_0b^2$. So times $e^{a\psi_b(d)}$ the rows of these entries are at most $e^{-\kappa b/20}(C[c_F]+C[\mathsf c]\Lambda_k^4e^{-c_Fb/32})$. So \lref{ind:covar} applies in $z$ and $q$. $\widehat v$ is an affine image of $z$ by a matrix with exponential rows, and so is the inverse. This changes $c_A$, $C_A$, $c_1$ only. For a conditional cube first convolve the capped entry bound with the exponential rows on both sides. This preserves the bound up to a constant by subadditivity of $\psi_b(\min(d,\Lambda_k/2))$. Restrict both indices to the cube before summing. The same proof then applies.

The extra hypothesis holds for \tref{ind:run} by \eqref{ind:runb}, \eqref{ind:tay2} and \eqref{ind:agree}. For order three sum $N_3$ over sites with $\operatorname{diam}\le2\mathsf R_x$, retaining $.2\nu$ for the site sum. The bound passes to the interpolated remainder.

At $q=0$ the classical cost has the derivative zero in $q$ for every $Y$. Thus its derivatives $\partial_q\partial_Y$ and $\partial_q\partial_Y^2$ vanish there. Both cost at most $C[\rho]b|q|$ in exponential rows by the derivatives through order four. The remaining terms $g$ and $-\Omega_{\bar b}$ have derivative rows bounded by $C[\rho]$ through order three. For interpolated pins use the weighted sum of the two logarithmic normalizers. So these derivatives are at most $C[\rho](b|q|+1)$ near $\nu$. For the mixed third derivative of the tilt retain the slot and the more distant link in the second derivative. Interpolate in the other link against the fourth derivative by \eqref{ind:interp}, using the strict margin in \eqref{ind:half}. With $d$ the larger distance this costs
$b^C e^{-\kappa b/20-a\psi_b(\min(d,\Lambda_k/2))}$
before convolution with the exponential chart rows. Above the cut, $\psi_b(d)\le\psi_b(\Lambda_k/2)+C[\mathsf c]b\le2\psi_b(\Lambda_k/2)$. Subadditivity preserves the resulting rate $a/2$ in the convolution, and the polynomial costs at most $e^{\kappa b/40}$. To bound $q$ take $\omega_\nu=e^{-\delta d(\nu,\nu_0)}$ with $\delta>0$ small. The smooth Hessian conjugated by $\omega^{1/2}$ has symmetric part at least $cb$ by its exponential rows. At $q=0$ the smooth gradient is bounded by $C[\rho]$, and the tilt gradient is bounded everywhere. Integrating the divergence of $(\omega_\nu q_\nu e^{-H})_\nu$ and absorbing the linear terms gives
\[
 cb\,\E\sum_\nu\omega_\nu|q_\nu|^2\le (C+C[\rho]/b)\sum_\nu\omega_\nu .
\]
The boundary term at infinity vanishes by the quadratic lower bound on $H$. This bounds the mean at $\nu_0$. Apply \eqref{ind:covbound} to each coordinate for the centred moments and insert these bounds in the derivative estimates. The exponential rows leave rate $\nu$ in coarse units since $3\cdot .4\nu>\nu$.
\end{proof}

\emph{The identity.} Here $v^0$ is the one-step critical point of \eqref{ind:Psi}, including $g_k/b_k$. It is an allowed test centre. Indeed for any string of at most $s+r_1$ steps the last linear minimum is the same by successive elimination in \eqref{ind:freeid}. By \lref{ind:chart} and its proof the last slots differ from this linear value by $C_{s+r_1}\rho^2$ for large $n_*,b_k$, less than $d/16$ and $t_0/4$ by the choice of $\rho$. Let $\Theta$ be the event that all last tests hold, with the radius $d$ about the centres, so $|v_\nu-v^0_\nu|\le d$. Let $d/\rho$ be so small after $\alpha_0$ that $|v_\nu-v_\nu^0|\le d$ for all slots implies $|z_\nu|\le w$ for all slots. On $\Theta$ then $\tau z=z$, $v=\widehat v$, the mask in \eqref{ind:Psi2} is absent, and the kernel is $k_b$. So with $\mathsf Q_Y$ for the tilt $F=F_{j-1}$, $k=j-1$,
\[
 \widehat p_j(Y)\,\Pro_Y(\Theta)=\int_\Theta e^{-\mathcal A_{j-1}+F_{j-1}}\prod_ek_{b,e}=\Big(\int e^{-\Psi+F}\dd z\Big)\mathsf Q_Y(|\widehat v_\nu-v_\nu^0|\le d\text{ for all }\nu),
\]
up to one factor for each slot, which is a number that depends on $b_k$ and $G$ only, where $\Pro_Y$ is the law of the free system at the output $Y$. Take logarithms, use $\log\int e^{-\Psi+F}=\log\int e^{-\Psi}+\int_0^1\langle F\rangle_u\,\dd u$ with the step law for $uF$, and average over $\omega$. By \eqref{ind:smrec}, up to a number for each site that does not depend on the twist,
\begin{equation}\label{ind:Frec}
 \log\widehat p_j=-b_jS_j+F_j,\qquad F_j=\mathcal T F_{j-1}+\mathcal L_j,\quad
 \mathcal L_j(Y)=\operatorname{avg}_\omega\{\log\mathsf Q_Y(\Theta)-\log\Pro_Y(\Theta)\}.
\end{equation}
Here $(\mathcal Tu)(Y)=\operatorname{avg}_\omega\int_0^1\langle u(X(Y,\tau z))\rangle_{u'}\,\dd u'$ is the mean in the step laws. This identity is exact. The masks of \eqref{ind:smrec} are functions of $\zeta$, and $\zeta$ is not a local function of the slots. The tests are local, and the two do not meet: on $\Theta$ no mask acts, and under $\mathsf Q_Y$ there is no boundary besides the tests.

\subsection{Families on different tori}\label{ind:cutsec}

Let $x$ be a site of $T$ and $x'$ a site of $T'$. Two fields $Y$ on $T$ and $Y'$ on $T'$ \emph{agree on} $Q_L(x)$ and $Q_L(x')$ if there is an isometry $\iota$ of the first cube to the second one that maps $x$ to $x'$ and $Y$ to $Y'$, after a gauge transformation, and after the central elements of the twists have been moved off the set in every plane where this is possible. They \emph{agree on} $Q_L(x)$ if this holds with $x'=x$. A cube wraps around in the directions with a side at most $2L$. In the planes of two such directions the twists are the same. All functions in (F), (E) and (D) are invariant under both operations. The same is meant in (F) and (E) when outputs on two tori are called equal. At $L=\Lambda_j^{1/2}$ one has $\gamma'\psi_{b_j}(L)\ge\frac13\gamma'c_0b_j^2\ge4c_*b_j^2$. So for a family $u$ and two fields that agree on $Q_L(x)$ and $Q_L(x')$ with $L\ge\Lambda_j^{1/2}$ the values $u_x(Y)$ and $u_{x'}(Y')$ differ by at most $e^{-4c_*b_j^2}\cN_j(u)$.

The isometry maps cells to cells. So it acts on the sites, links and slots over the two cubes at all lower levels. If a family is carried along by the translations and the signed permutations of the axes, then it is enough in \eqref{ind:norm} to take $x'=x$ and for $\iota$ the identity. The families $u_{0,x}$ of \lref{ind:start} are of this kind by Definition~\ref{def:class}.

\emph{The cut.} Let all sides of $T$ be at most $4^{a_0}\Lambda_j$. We call such a torus \emph{short} and every other one \emph{long}. Let a family be given on the short tori. We continue it to the other tori. Let $\mathsf r'=\lfloor\Lambda_j/8\rfloor$. Given $Y\in\mathcal D'_j(T)$ and $x$, cut $T$ in the directions with a side above $4\mathsf r'$ at the distance $\mathsf r'$ from $x$, and continue $Y$ by reflections to a torus $T^\flat$ with the side $4\mathsf r'$ in these directions. A twist between a cut and an uncut direction is first removed by a central transformation on the cut region. Call the field $Y^\flat$. All sides of $T^\flat$ are at most $\Lambda_j$, so $T^\flat$ has the type zero, and with \eqref{ind:stringK}
\begin{equation}\label{ind:flat}
 \widehat K(Y^\flat)\le C_1K(Y^\flat)=C_1K(Y)\le C_13^{-a_0}c_2D\rho\le c_2D\rho .
\end{equation}
So $Y^\flat\in\mathcal D'_j(T^\flat)$. Put $u_x(Y)=u_x^{T^\flat}(Y^\flat)$. This reads $Y$ on $Q_{\mathsf r'}(x)$. A reflection does not increase the distance to $x$ of a folded link, so unit directions go to unit directions, and if $Y$ and $Y'$ agree on $Q_L(x)$, $L\le\mathsf r'$, then so do $Y^\flat$ and $Y'^\flat$: a direction that wraps in $Q_L(x)$ has a side at most $2\mathsf r'$ and is not cut in either torus. The same holds if only one of the two tori is long and cut. Hence $\cN_j$ does not increase.

So the functions of a long torus are made from those of $T^\flat$, and they depend on $T$ only through its sides up to $4\mathsf r'$ and the twist between them.

\begin{lemma}\label{ind:slotmoment}
Let $\mathsf Q$ be a step law at level $k$, $b=b_k$, conditioned on any set of last tests in $\widehat v$. Use for $v^0$ the critical point in $|z|_\infty<w/2$ of the full one-step cost \eqref{ind:Psi} with $S_k=\mathcal A/\bar b$, where $\bar b$ is the strength of the smooth cost. The test balls must contain this point. On every torus, for every slot and every integer $p\ge1$,
\[
 \E_{\mathsf Q}|\widehat v_\nu-v^0_\nu|^{2p}\le\Big(\frac{C[\rho]+Cp}b\Big)^p .
\]
So $|\widehat v_\nu-v^0_\nu|>cd$ has probability at most $e^{-c'bd^2}$, $c'=c'[c]$, for $b$ large after $\rho$.
\end{lemma}
\begin{proof}
Let $u=\widehat v-v^0$ and let $e^{-\mathsf H}$ be the density in $u$. Fix $\nu_0$, let $\omega_\nu=e^{-\varepsilon d(\nu,\nu_0)}$ and $\mathsf W=\sum_\nu\omega_\nu|u_\nu|^2$. Integrate the divergence of the field with the components $\omega_\nu u_\nu\mathsf W^{p-1}e^{-\mathsf H}$. The domain of a tested slot is a ball that contains $u_\nu=0$. So the flux through the boundary is not negative, and
\[
 \Big\langle\mathsf W^{p-1}\sum_\nu\omega_\nu u_\nu\cdot\partial_\nu\mathsf H\Big\rangle
 \le\Big\langle C\sum_\nu\omega_\nu\mathsf W^{p-1}+2(p-1)\mathsf W^{p-2}\sum_\nu\omega_\nu^2|u_\nu|^2\Big\rangle
 \le(C_\varepsilon+2p)\langle\mathsf W^{p-1}\rangle .
\]
By \pref{ind:stat}(a) the second derivative of $\Psi$ in $u$ is at least $cb$ and has exponential rows, for all $u$. For small $\varepsilon$ the conjugation with $\omega^{1/2}$ changes it by at most $\frac c2b$ in norm. At $u=0$ the cost $\Psi+\Omega_b$ is critical. Indeed the equation with the full action and without $\Omega_b$ is a contraction by the proof of \pref{ind:stat}(a), with solution in $|z|_\infty<w/2$. There the mask is absent. Thus only $-\Omega_b$ contributes to $\partial_\nu\Psi$ at zero, with bound $C[\rho]$, and the tilt has derivatives at most $Ce^{-\kappa b/2}$ everywhere by \eqref{ind:tilt}. So
\[
 \sum_\nu\omega_\nu u_\nu\cdot\partial_\nu\mathsf H\ge\tfrac c2b\mathsf W-C[\rho]\mathsf W^{1/2}\ge\tfrac c4b\mathsf W-C[\rho],
\]
and $\langle\mathsf W^p\rangle\le b^{-1}(C[\rho]+Cp)\langle\mathsf W^{p-1}\rangle$. Iterate. For the last claim take for $p$ a small multiple of $bd^2$ in Markov's inequality.
\end{proof}

The second derivatives of the tilt were not used. They do not decay beyond $\frac12\Lambda_k$, and on a long torus their rows are not bounded.

\begin{lemma}\label{ind:losses}
There is a family $l$ with $\cN_j(l)\le e^{-3\kappa b_j/2}$, also with $2\gamma'$ for $\gamma'$ in the second part of \eqref{ind:norm}, such that $\mathcal L_j=\sum_xl_x$ on short tori, and $\mathcal L_j=\sum_x(l_x+r_x')$ with $|r_x'|\le e^{-4c_*b_j^2}$ on the others.
\end{lemma}
\begin{proof}
Give the cells independent uniform marks in $[0,1]$ and order them by their marks. $-\log\Pro_Y(\Theta)$ is for each order the sum over the cells of $-\log(1-\mathsf l_x)$, where $\mathsf l_x$ is the probability that the test at $x$ fails given the earlier ones. Take the mean of this function over the marks and over $\omega$. The shares are then carried along by the translations and the signed permutations of the axes, and two fields are compared at one site. For two tori use the same marks where the fields agree.

By (B$_j$) $0\le\mathsf l_x\le e^{-\zeta b_j}$. By (F$_j$) $\mathsf l_x$ differs by at most $(bL)^Ce^{-c_F\psi_b(L/2)}$ for two fields, on one or two tori, that agree on $Q_L(x)$, $L\le\Lambda_j/2$. The centres change by $Ce^{-cL}$, and moving the tests costs $b^C$ times this. For $L\ge b$ the powers of $b$ and $L$ are paid by \lref{ind:psi}(ii). By \lref{ind:slotmoment} a test fails with probability at most $e^{-cbd^2}\le e^{-\zeta b}$ under $\mathsf Q_Y$, given any set of earlier tests.

Let two fields, on one or two tori, agree on $Q_L(x)$, $b\le L\le\Lambda_j^{1/2}$. Under $\mathsf Q_Y$ with earlier tests work in $u=\widehat v-v^0$, where some slots have balls and the others the full space. Fix the slots off $Q_L(x)$ in both systems, with the values $u^{\rm o}$, $u'^{\rm o}$, and let
\[
 \mathsf M=\sum_{\nu\notin Q_L(x)}e^{-c\,d(\nu,Q_L(x))}|u^{\rm o}_\nu|+\sum_{\nu'\notin Q_L(x)}e^{-c\,d(\nu',Q_L(x))}|u'^{\rm o}_{\nu'}|,
\]
the first sum over slots of the first torus, the second over slots of the second one. The values are not bounded, and no bound below is uniform in them. By the proof of \lref{ind:slotmoment} the slots inside have conditional moments at most $C_p(1+\mathsf M)$, in all laws on the segment between the two costs. At the depth $l'$ inside $Q_L(x)$ the derivatives of the two costs differ in $L^p$ by at most
\[
 b^C(1+\mathsf M)\{e^{-cl'}+e^{-c_F\psi_b(l'/2)}\}.
\]
For $\Psi$ this holds because $z$ is an affine function of $u$ with exponential rows, by (S1), and since $\mathsf B$ in \pref{ind:stat}(a) has exponential rows. For the tilt the two images agree at depth $t$ up to $C_p[\rho](1+\mathsf M)e^{-ct}$ in $L^p$. Match them as in \eqref{ind:far} below. If a change exceeds the domain margin, use the first bound of \eqref{ind:tilt} and Markov's inequality on that displacement. The sum over the changed links costs a polynomial in $1+l'$ absorbed by the first exponential. For the matched fields use (F$_{j-1}$) if $j>1$, and \lref{ind:start}(iii) or \lref{pa:hidden} if $j=1$. For large $l'$ the reads have depth at least $9l'/16$, since $3/4-1/8=5/8$. For $l'\le b$ keep the powers of $b$. For $l'\ge b$ the gain $\psi_b(9l'/16)-\psi_b(l'/2)\ge b/16$ pays the powers of $1+l'$ by the choice of $c_0$.

Let $f$ be the conditional probability that the test at $x$ fails, given the slots in $Q_L(x)$ that do not belong to the cell of $x$. The Hessian bound of \lref{ind:stepH} applies on this cube of side $2L+1\le\Lambda_{j-1}$, and the variance of these slots is at most $C/b$. So $|\partial_\nu f|\le b^Ce^{-a\psi_b(d(x,\nu))}$, and the functions $f$ of the two systems differ in the mean by at most $b^C(1+\mathsf M)e^{-a\psi_b(L/2)}$. The means of one function $f$ in the two laws differ by \eqref{ind:covbound} along the segment between the two costs. There are at most $C\Lambda_j^4$ pairs of slots in $Q_L(x)$. So the conditional probabilities differ by at most $b^C(1+\mathsf M)\Lambda_j^4e^{-a\psi_b(L/4)}$. By \lref{ind:slotmoment} the mean of $\mathsf M$ over the outer slots of both systems is at most $CL^3$. So the two probabilities differ by at most $b^C\Lambda_j^8e^{-(c_F/16)\psi_b(L/4)}$.

For $L\le b$ use the size $e^{-\zeta b}$, and for $L\ge b$ the geometric mean of both bounds. Since $2\gamma'\le c_F/512$ and $\kappa\le c\zeta$, this gives the second part of the norm with $2\gamma'$, for pairs of tori. At $L=0$ it is the size.

All derivatives of $\mathsf l_x$ through order three are at most $b^C$, since they are cumulants of derivatives of the last pins and, for $\mathsf Q$, of $H$ near a link. Interpolate the size, the agreement and the third derivatives as in \eqref{ind:interp}. The entries of the second derivatives are at most $e^{-2\kappa b-\sigma_1\psi_b(t)}$ with $t=\min(\max d(x,\cdot),\Lambda_j^{1/2})$ and $\sigma_1=c_F/400$. On a short torus $\psi_b(d)\le4\psi_b(\Lambda_j^{1/2})$, and $2\gamma\le\sigma_1/16$. So against two unit directions the entries sum to at most $C[\rho,a_0]e^{-2\kappa b}(C[\gamma]+\Lambda_j^8e^{-\sigma_1b/2})\le e^{-3\kappa b/2}$. This defines $l$ on short tori. Continue it by the cut. On a long torus $r'_x$ is the difference of the values at $Y$ and at $Y^\flat$, which agree on $Q_{\mathsf r'}(x)$. The bound just proved at $L=\Lambda_j^{1/2}$ with the rate $2\gamma'$ gives $|r'_x|\le e^{-4c_*b_j^2}$.
\end{proof}

\subsection{The transport, and the proof of (D)}\label{ss:density}

\begin{proposition}[Transport]\label{ind:transport}
For every $\epsilon>0$ there is $S_0$, then $n_*$ and then $B$, with the following property. Let $S\le2S_0$ steps lead from level $i$ to $j$, let $b_k\ge B$ there, and let $\mathcal T_{i+1},\dots,\mathcal T_j$ be means in one of the two kinds of step laws specified after \eqref{ind:tilt}, averaged over $\omega$ and the uniform parameter on $[0,1]$. Use the same run or pair of runs on all tori, with the same initial local factors and admissible strengths. Require (S) and (D2) for each run at each input, and (F) there for positive levels. At zero require \lref{ind:start}(iii) or the initial force comparison of \lref{pa:hidden} for \pref{pa:start}. Let $S\ge S_0$ and $b_j\le b_i-1$. Then for each family $u$ at level $i$ with $\cN_i(u)<\infty$ there is a family $\widetilde u$ at level $j$ with
\begin{equation}\label{ind:transp}
\begin{aligned}
 \cN_j(\widetilde u)&\le3^{\epsilon S}\cN_i(u),\\
 \sup\Big|\sum_{x\text{ over }x'}(\mathcal T_j\cdots\mathcal T_{i+1}u_x)(Y)-\widetilde u_{x'}(Y)\Big|&\le3^{5S}e^{-4c_*b_i^2}\cN_i(u).
\end{aligned}
\end{equation}
The supremum is over all tori and $Y\in\mathcal D'_j$, and the difference is zero on short tori. If $S<S_0$, the same holds with $C[S_0]$ in place of $3^{\epsilon S}$ and with $2\gamma'$ for $\gamma'$ in $\cN_i(u)$. The constants do not depend on the levels.
\end{proposition}

There are $81^S$ sites over $x'$. So the gain is $3^{-(4-\epsilon)S}$ for each of them. It is the gain of a function that is of second order in the curvature.

\begin{proof}[Proof of \textup{(D$_j$)}]
\emph{\textup{(D1)}.} Iterate \eqref{ind:Frec}. So $F_j$ is the sum over the ages $a$ of $\mathcal T_j\cdots\mathcal T_{j-a+1}\mathcal L_{j-a}$, and of the transport of $F_0$, which has the properties of $l$ by \lref{ind:start}, since its terms have finite range and are the same functions on all tori. The tilts are $uF_k$ with $k<j$. Thus (D2) gives \eqref{ind:tilt} and (F) is available at every positive input level. Take $\epsilon$ with $\epsilon\log3\le\frac14\kappa s\log3$, and $S_0$ so large that $b_j\le b_i-1$ for $S\ge S_0$, by (S5). An age $a<S_0$ is one group of steps. An age $a\ge S_0$ is a sum of numbers between $S_0$ and $2S_0$. Apply \pref{ind:transport} to the groups, one after the other, starting with the family $l$ of level $j-a$. The sum of the norms at level $j$ is at most
\[
 C[S_0]\sum_{0\le a\le j}3^{\epsilon a}e^{-3\kappa b_{j-a}/2}\le e^{-\kappa b_j},
\]
since $b_{j-a}\ge b_j+\frac12s\log3\cdot a-C$. Group errors by the level $k$ at which they first occur. For a block of length $t$ ending there the total incoming norm over all starting families is at most $e^{-\kappa b_{k-t}}$ by the same sum at $k-t$. A short block acts only on a new family with twice the agreement rate. Include the $r'_x$ of \lref{ind:losses} at $t=0$. Later means preserve supremum bounds. By \eqref{ind:transp} the cost at one final site is at most
\[
 C[S_0]\sum_{k=0}^j81^{j-k}\sum_{0\le t\le\min(k,2S_0)}
 e^{-4c_*b_{k-t}^2}\le e^{-c_*b_j^2},
\]
since $b_{k-t}^2\ge b_j^2+cb_j(j-k)-Cb_j$.

Let $\widehat T$ be the torus that has the sides of $T$ and no twist. The field one is in $\mathcal D'_j(\widehat T)$. On $T$ subtract from $u_{j,x}$ the number $u_{j,x}^{\widehat T}(1)$, which does not depend on $x$ by translation invariance. Then $u_{j,x}(1)=0$ on tori without twist. If $T$ and $T'$ have fields that agree on $Q_L(x)$, then the fields one on $\widehat T$ and $\widehat T'$ agree on $Q_L(x)$. So $\cN_j$ at most doubles, and the room in the bound above pays for this. What is dropped before \eqref{ind:Frec} is one number for each slot, and what is dropped in \eqref{ind:runrec} is the value at the field one on $\widehat T$. So the constant in \eqref{ind:D} is as stated in \textup{(D)}.

\emph{\textup{(D2)}.} Let $\Lambda=\Lambda_j$. We prove the first bound for $\widehat K(Y)$ up to two thirds of the radius. Let first the torus be short. Interpolate between the two parts of \eqref{ind:norm} with steps of size at most $c\rho$. This gives for a link $\nu$ at the distance $q$ from $x$ and $\widehat K(Y)$ at most two thirds of the radius
\begin{equation}\label{ind:du}
 |\partial_\nu u_x|\le C\rho^{-1}\cN_j(u)\,e^{-\gamma'\psi_b(\min(q,\Lambda^{1/2}))/2}.
\end{equation}
The sum over $x$ is at most $C[\rho]e^{-\kappa b}(C[\gamma']+C[a_0]\Lambda^4e^{-\gamma'b/2})\le e^{-3\kappa b/4}$. The sum of the $r_{j,x}$ is at most $C[a_0]\Lambda^4e^{-c_*b^2}$, and its second derivatives in one link are at most $b^C$. Interpolate. So $|\partial_\nu F_j|\le e^{-2\kappa b/3}$. On a longer torus $\partial_\nu\log\widehat p_j$ is the mean of a function of size $Cb$ that reads the slots of one level near $\nu$. Let $Y^\flat$ be the cut field about $\nu$. By \eqref{ind:flat} $\widehat K(Y^\flat)$ is at most two thirds of the radius $c_2D\rho$ of the short torus $T^\flat$. By (F$_j$) the derivatives at $Y$ and $Y^\flat$ differ by at most $b^{C}\Lambda^{C}e^{-c_F\psi_b(\Lambda/16)}$. The same holds for $S_j$. This proves the first bound on every torus.

Now let $\widehat K(Y)$ be at most half the radius, change the link $\nu'$ only, by at most $c\rho$, and let $x=\min(d(\nu,\nu'),\frac12\Lambda)$. The force at $\nu$ changes by at most $2e^{-\kappa b/2}$ and, by (F$_j$) on radius $x$, by $b^C(1+x)^Ce^{-c_F\psi_b(x-1)}$. Take the product of the two bounds, each to the power $\frac12$. By \eqref{ind:interp}, with third derivatives of $\log\widehat p_j$ at most $b^C$, the mixed derivative is at most $b^C$ times the square root. This is at most $e^{-\kappa b/10-(c_F/8)\psi_b(x)}$: the powers of $1+x$ are $e^{Cc_0b}$ at most, and $c_0\le c\min(\kappa,c_F)$.
\end{proof}

\subsection{Comparison of values}\label{ss:values}

\begin{proof}[Proof of \textup{(C$_j$)}]
\emph{\textup{(C1)}.} Apply (E$_j$) to the band between $Q_r$ and $Q_{r'}$. The inside has the two states $Y$, $Y'$. The outside has the state of the system and that of the torus with the field $V=V'$. So the quotient $\widehat p_j(Y)/\widehat p_j(Y')$ in the system and the quotient $\widehat p_j^{T'}(V)/\widehat p_j^{T'}(V')$ on the torus differ in the logarithm by at most $\eps_j(g,v)$, $v=n^4$. The torus is short, and $\widehat K(V),\widehat K(V')\le C_1\rho/2$, so these fields are in $\mathcal D'_j$. By (D1) the second quotient is $-b_j\{S_j(V)-S_j(V')\}+F_j(V)-F_j(V')$, where $F_j$ is given by the $u_x$ and $r_x$. The $r_x$ add up to at most $n^4e^{-c_*b_j^2}$, and $n\le\Lambda_j$. The terms $u_x$ with $x$ at distance $L$ from $Q_r$ change by at most $e^{-\kappa b_j-\gamma'\psi_{b_j}(\min(L,\Lambda_j^{1/2}))}$. There are at most $\Lambda_j^4$ of them, so the sum is at most $C(1+r)^4e^{-\kappa b_j}$.

\emph{\textup{(C2)}.} Let $r=t-C_\xi\log t$. Reflect the fields on $Q_t$ in the sides of the cube. This gives fields on a torus with the sides $4t$, and $K$ stays. Let $X^{16}$, $Z^{16}$ be the fields that have $X$, $Z$ in all $16$ images of $Q_t$, and $V$ the field that has $X$ in $Q_t$ and $Z$ in the other images. Then $V=Z^{16}$ off $Q_r$. By (C1), with $v\le\rho/2$,
\[
 \varphi_j(X)-\varphi_j(Z)\ge S_j(V)-S_j(Z^{16})-\tfrac14\xi .
\]
For large $C_\xi$ and $t\ge t_*$ the width of the band is at least $270R+C$, and the first error in \eqref{ind:C1} is small because $t\le T_*\le b_j$ makes it $Ct^4e^{-cC_\xi\log t}$. The images of $Q_r$ have distance at least $2C_\xi\log t$. By (S1) the effects of changes in different images add up to an error $Ct^4e^{-cC_\xi\log t}$, so
\[
 S_j(V)-S_j(Z^{16})\ge\tfrac1{16}\{S_j(X^{16})-S_j(Z^{16})\}-\tfrac14\xi .
\]
By (S3) the bracket is at least $16\,\alpha W(X|Q_t)-16\,AW(Z|Q_t)-Ct^4e^{-ct}$.
\end{proof}

\subsection{The end of the induction}

\begin{proof}[Proof of \tref{ind:main}]
Choose the constants in the order of Table~\ref{ind:table}. (S) is proved in Section~\ref{sec:indL} for all levels at once. It does not use the other statements. At level zero (Q), (E), (D) are \lref{ind:start}, and (B), (F), (W), (C), (P), (X) follow from them as at every other level, where the statements that refer to negative levels are empty. Let all statements hold below $j$. Then (Q$_j$) is \pref{ind:charge}, (B$_j$) \pref{ind:box}, (F$_j$) \pref{ind:forget}, (E$_j$) \pref{ind:exch}, (W$_j$) \pref{ind:whole}, and (D$_j$), (C$_j$) were proved in this section. (P$_j$) is \pref{ind:price} and (X$_j$) is \pref{ind:ext}. Each of them uses only what the table in Subsection~\ref{ind:order} allows. The constants are the same at each level, because none of these propositions returns a constant that is worse than the one it uses: the rate in (F) and (E) by \lref{ind:psi}(ii) and \eqref{ind:agesum}, the numbers $\kappa_0,c_1,\eta$ by \pref{ind:charge}, and the bounds in (D) by the sums above.
\end{proof}

\section{The transport}\label{sec:indN}

This section proves \pref{ind:transport}. $i$ is the lower level, $b=b_i$, $b'=b_j$, $\Lambda=\Lambda_i$, $\Lambda'=\Lambda_j$, and $S$ steps lead from $i$ to $j$. Distances between slots of one level are in units of this level. $C[S]$ may depend on $a_0$ and $S_0$, and $b$ is large after all these constants.

\subsection{Sums over slots}

Let $c_0\le\gamma/64$, so $\Lambda^4\le e^{\gamma b/16}$. For $m\ge1$ and $b_{i+m}\le b+C$, $q\le C[S]\Lambda$,
\begin{equation}\label{ind:gainpsi}
\begin{aligned}
 \psi_b(q)-\psi_{b_{i+m}}(2q/3^m)&\ge\min(q/4,b/3),\\
 \sum_\nu e^{-\gamma\min(d(x,\nu)/4,\,b/3)}\le C[\gamma],&\qquad\sum_\nu e^{-\gamma\psi_b(d(x,\nu))}\le C[\gamma],
\end{aligned}
\end{equation}
sums over the slots within $C[S]\Lambda$ of $x$. For $q\le b$ the first difference is at least $q-2q/3$. Let $u=q/b\ge1$. If $2u\le3^m$, the difference is $b(1+\log u-2u3^{-m})$ up to $C$, a concave function of $u$ that is at least $b/3$ at $u=1$ and at $2u=3^m$. If $2u>3^m$, it is at least $b\log(3^m/2)-C(1+c_0b)-C[S]$.

\subsection{Images of growing directions}

A direction at the site $x'$ of level $j$ may grow like $e^{\gamma\psi_{b'}}$. Its image at level $i$ is a small multiple of a direction of this kind at $x$. The factor is $3^{-2S}$ up to a small power, which is the gain of one curvature.

\begin{lemma}[Images]\label{ind:images}
Use the charts and classical centres of \pref{ind:transport} with fixed interpolation parameters. In \textup{(iii)} take the same parameters and the same trees and frozen noises on common columns. Let $\epsilon>0$ and $\theta_S=C_\epsilon3^{-(2-\epsilon/8)S}$, $C_\epsilon=C[\epsilon,\rho,\gamma]$. Let $S\ge S[\epsilon,\rho,\gamma,\gamma']$, let $w_1$ be small after $S$ and $n_*,b$ large after $w_1$. Let $Y\in\mathcal D'_j$, and let $X_i$ be the image of $Y$ after $S$ steps with frozen noises $q$. Let $h,h'$ be unit directions at $x'$, $x$ a site of level $i$ over $x'$, $r$ the distance from $x$, and $\mathsf R=C[\rho,\gamma,\gamma']S$. If $|q_\nu|\le w_1$ within distance $C[S]$ of $x$, then in the frame at $x$, for $r\le\mathsf R$,
\begin{enumerate}[label=\textup{(\roman*)}]
\item the chords of $X_i$ are at most $\theta_S\rho$,
\item $|\partial_hX_i|\le\theta_S\rho(1+r)$ and $|\partial_h\partial_{h'}X_i|\le\theta_S\rho(1+r)^2$,
\item if $Y=Y'$ on $Q_L(x')$, $L\ge1$, the links of the two images differ by at most $\theta_S\rho(1+r)e^{-\lambda L/4}$.
\end{enumerate}
For all noises and all $r$
\begin{equation}\label{ind:rough}
 |\partial_hX_i|\le C^S\rho(1+r)^2e^{\gamma\psi_{b'}(2r/3^S)},\qquad|\partial_h\partial_{h'}X_i|\le C^S\rho(1+r)^3e^{2\gamma\psi_{b'}(2r/3^S)} .
\end{equation}
\end{lemma}
\begin{proof}
\emph{\eqref{ind:rough}.} In left coordinates relative to the links of $Y$ each step has bounded derivatives with exponential rows, by \lref{ind:chartS}(c) and \pref{ind:stat}(e), for all noises. As $\psi_{b'}$ is subadditive and at most linear, and $\gamma\le\sigma$, such a row maps the weight $e^{\gamma\psi_{b'}(r')}$ into itself at the ancestor. The change to the frame at $x$ costs a product over $C(1+r)$ faces.

Let now $|q_\nu|\le w_1$ everywhere. The noises beyond $C[S]$ change all quantities by $C[S]e^{-c\,\mathrm{dist}}$. We write $o_S$ for numbers that tend to zero as $w_1\to0$ and $b,n_*\to\infty$ at fixed $S$. Only finitely many lengths up to $2S_0$ are used. Choose $n_*$ after these lengths, before the strength threshold.

\emph{Groups.} Let $C'_\circ$ be the constant in \eqref{ind:Lgroup} below, which depends on $\dP$ and $\sigma$ only. Take $m$ with $C'_\circ\le3^{\epsilon m/16}$ and $l=3^m$. Let $Y_n$ be the image after $nm$ steps, and $z_n$ the ancestor at its level of a fixed site $z$ of level $i$ near $x$. Let $\kappa_n=\widehat K(Y_n)$. At a single step with input size $u=\widehat K(Y)$, \lref{ind:chartS}(b) and \pref{ind:stat}(e) bound the next size by
$\vartheta u+C'(u^2+\eta_k u+w_1+e^{-cn_*})$
since $z=q+z_*(Y)$. Fix $\vartheta<\vartheta_1<1/3$. Here $\eta_k=0$ in a single run and $\eta_k\le C\theta_0^{p_k}\le\rho$ for two runs. The constant is independent of $\rho$, so take $\rho$ small enough that $C'(c_2D+1)\rho<\vartheta_1-\vartheta$. Iteration gives $\kappa_n\le\vartheta_1^{nm}\kappa_0+o_S$.

For a variation $\eta$ of $Y_n$ in the frame at $z_n$, in left coordinates, put $|\eta|_{\lambda'}=\sup_p|d\eta(p)|e^{-\lambda'r_p}$, where $d$ is the additive curl, $r_p$ the distance from $z_n$, and $2\gamma\le\lambda'\le\lambda/2$. Since $\eta$ vanishes on the coordinate paths, $|\eta(e)|\le C(1+r_e)e^{\lambda'r_e}|\eta|_{\lambda'}$. Put $E_n=\max_k\eta_k$ over the steps of this group. Let $\mathsf L_n$ be the derivative of the map from $Y_n$ to $Y_{n+1}$, each in its frame. We claim
\begin{equation}\label{ind:Lgroup}
 |\mathsf L_n\eta|_{\lambda'}\le\big(C_\circ'l^{-2}+C[m,\rho,\lambda']\,(\kappa_n^{1/5}+E_n^{1/5}+e^{-c3^{nm}n_*})+o_S\big)|\eta|_{\lambda'} .
\end{equation}

Here the fields are lifted to $\Z^4$. The cube of radius $\mathsf R$ is embedded in the torus, and the last exponential accounts for the finite period in the kernels at the level of $Y_n$.\par\emph{The linear part.} Use the string $P^\circ$ of the reference chart for the linear part, modulo gradients. The changes due to the centres are estimated below. Let $f$ be a fine face and $\pi$ its parent. Since $dP^\circ$ kills gradients, we may take $\eta$ in the frame at $\pi$. Then $\eta$ at distance $t$ from $\pi$ is a sum of $d\eta$ over at most $C(1+t)$ faces within $t$ of $\pi$. With \lref{ind:free}(b) and $r_\pi\le r_f/l+1$
\[
 |dP^\circ\eta(f)|\le\sum_eC_\circ l^{-2}e^{-4\sigma t}\,C(1+t)\,e^{\lambda'(r_f/l+1+t)}|\eta|_{\lambda'}\le C'_\circ l^{-2}e^{\lambda'r_f/l}|\eta|_{\lambda'},\qquad t=|f/l-e| .
\]

\emph{The rest.} In the chart the first derivatives differ from the linear ones by $C\kappa_n$ in exponential rows, by \lref{ind:chartS}(c). By \pref{ind:stat}(a),(e) the rows of $\partial_Yz_*$ are at most $C[\rho](\kappa_n^{1/2}+E_n^{1/2})+o_S$ at the rate $\nu$, up to the error of the finite period, and bounded at the rate $1.1\lambda$. Interpolate the entries. So at the rate $.6\lambda$ the rows are at most $C[\rho](\kappa_n^{1/5}+E_n^{1/5})+o_S$, apart from the period error. Indeed the small row bound can be taken to power $2/5$ since $.6\cdot1.1>.6$. Telescope the $m$ derivatives against the reference string. Each difference contains a chart error or one derivative of $z_*$, and all other rows are bounded. The change of frames costs $C_m(1+r)^{C_m}\kappa_n$ as long as $(1+r)^C\kappa_n\le1$, and for larger $r$ the whole derivative is at most $C_m(1+r)^{C_m}$. The input contributes the weight $e^{\lambda'r/l}$ at the fine distance $r$. So the factor $e^{-2\lambda'r/3}$ is left. It pays for the powers of $1+r$, and for large $r$ also for a factor $\kappa_n^{1/5}$. This proves \eqref{ind:Lgroup}.

The lesser depths $p_k$ are distinct. Hence $\sum_n E_n^{1/5}\le C\sum_{p\ge i_0}\theta_0^{p/5}$ uniformly in the length and the parameters. By summability of $\vartheta_1^{nm/5}$ and smallness of $S(o_S)^{1/5}$, $\prod_n(1+C[m,\rho,\lambda']l^2(\kappa_n^{1/5}+E_n^{1/5}+e^{-c3^{nm}n_*})+l^2o_S)$ is bounded. A last incomplete group costs a constant. So for a variation $\eta_n$ that is carried along
\begin{equation}\label{ind:mun}
 |\eta_n|_{\lambda'}\le\mu_n|\eta_0|_{\lambda'},\qquad\mu_n=C_\epsilon3^{-(2-\epsilon/16)nm} .
\end{equation}

\emph{\textup{(i)}.} At each step of the group the centre costs at most $C'(\kappa_n^2+E_n\kappa_n)+o_S$. The remaining charts have bounded rows. Thus \eqref{ind:contr} and $\kappa_n\le C_1K(Y_n)$ give
\[
 K(Y_{n+1})\le(C_\circ l^{-2}+C_m\kappa_n+C_m E_n)K(Y_n)+C_m\kappa_n^2+o_S .
\]
The term with $E_n$ costs at most a factor $\exp(C_m l^2\sum_n E_n)$ in the product. As $\vartheta_1^2<3^{-2}$, the sequence $\kappa_n^2\le2\vartheta_1^{2nm}\kappa_0^2+o_S$ is summable relative to $3^{-2nm}$. So $K(Y_n)\le\mu_n\rho+o_S$.

\emph{\textup{(ii)}, first derivative.} $z_0$ is within $2$ of $x'$ if $\mathsf R\le3^S$. So $|h|_{2\gamma}\le C\rho$, by $\psi\le r$. Use \eqref{ind:mun}.

\emph{Second derivative.} Use $\lambda'=4\gamma$. The mixed variation satisfies $\eta_{n+1}''=\mathsf L_n\eta_n''+\mathcal Q_n(\eta_n,\eta_n')$. $\mathcal Q_n$ is the second derivative of the map. The chart contributes $C_m$ and $z_*$ contributes $C'$, \pref{ind:stat}(e), with polynomials in $r$ from the frames. So $|\mathcal Q_n(\eta_n,\eta_n')|_{4\gamma}\le C[m,\rho,\gamma]\mu_n^2\rho^2$, and $\mu_n^2\ll\mu_{n+1}$. The sum over $n$ relative to $\mu_n$ converges, so $|\eta''_n|_{4\gamma}\le C_\epsilon\mu_n\rho$.

\emph{\textup{(iii)}.} For $L\le C[\rho]$ this is (i). For larger $L$ the two fields differ after one step at the distance $r$ of the ancestor by at most $C[\rho]e^{-1.1\lambda(L-r)}$, by \lref{ind:chartS}(c) and \pref{ind:stat}(d) for $z_*$. Let $\Delta_n$ be the logarithm of the difference of the images, in frames, cut off at the distance $3^{nm}L/2$. Then $|\Delta_1|_{\lambda/2}\le C[\rho]e^{-\lambda L/2}$. Move along $e^{t\Delta_n}Y_n'$, $0\le t\le1$, and apply \eqref{ind:Lgroup} with $\lambda'=\lambda/2$. The cut costs $C[\rho]e^{-c3^{nm}L}$, which is summable relative to $\mu_ne^{-\lambda L/4}$.

\emph{One frame.} These bounds hold next to $z$ in the frame at $z$. In the frame at $x$ a variation of a link at distance $r$ is a sum over a strip of $C(1+r)$ faces, each of which is bounded in the frame at a site next to it. The frames at $x$ and $z$ differ by a rotation, whose own variation is a sum of variations of at most $r$ links. With $\mathsf m$ the supremum of $|\eta(e)|/(1+r_e)$ over $r_e\le\mathsf R$ this gives $\mathsf m\le C\mu\rho+C\mathsf R^C\theta_S\rho\,\mathsf m$, hence $\mathsf m\le2C\mu\rho$ for $S$ large. The factor $3^{-\epsilon S/16}$ between $\mu$ and $\theta_S$ pays for the constants.
\end{proof}

\subsection{Proof of \pref{ind:transport}}\label{ss:transportproof}

Let $U=\cN_i(u)$. \eqref{ind:du} holds at level $i$ with $U$ for $\cN_j(u)$.

\emph{The new family.} On a short torus let $\widetilde u_{x'}(Y)$ be the sum of $(\mathcal T_j\cdots\mathcal T_{i+1}u_x)(Y)$ over the sites $x$ over $x'$. Here nothing is cut. The same torus has at the levels $k\ge i$ sides at most $C[S]\Lambda_k$. By \eqref{ind:half} the images $X_k$ lie in $\mathcal D'_k$, with $\widehat K$ at most half the radius for $k<j$, so the step laws, the functions $u_x$ of this torus at $X_i$, and \eqref{ind:du} are available. \lref{ind:stepH} applies to all slots. Continue $\widetilde u$ to the other tori by the cut of Subsection~\ref{ind:cutsec}. So on a long torus $T$
\[
 \widetilde u_{x'}(Y)=\sum_{x\text{ over }x'}(\mathcal T_j\cdots\mathcal T_{i+1}u_x)(Y^\flat),
\]
where the step laws, the images and the functions $u_x$ are those of $T^\flat$. The functions $u_x$ of $T$ do not enter. They are compared with those of $T^\flat$ in part (d). Since the cut does not increase $\cN_j$, the norm has to be bounded on short tori only, and for pairs of them. In (a) to (c) all tori are short.

Let $u_k$ be the mean of $u_x$ down from level $k$, $u_i=u_x$. At frozen noises, by differentiating the density of the step law,
\begin{align}
 \partial_h\partial_{h'}u_j&=\E\,\partial_h\partial_{h'}u_x(X_i)\notag\\
 &\quad+\sum_k\E\big\{-\langle\partial_hf;\partial_{h'}H\rangle-\langle\partial_{h'}f;\partial_hH\rangle-\langle f;\partial_h\partial_{h'}H\rangle+\langle f;\partial_hH;\partial_{h'}H\rangle\big\},\label{ind:fiveterms}
\end{align}
where $f=u_k(X_k)$ and the braces are in the step law from $k+1$ to $k$. In the braces crude bounds are enough.

\emph{The isometry.} Let $Y$ on $T$ and $Y'$ on $T'$ agree on $Q_L(x')$ and $Q_L(x'')$, with the isometry $\iota$. For $L=0$ let $\iota$ be the translation of the cell of $x'$ to that of $x''$. It maps the $81^S$ sites over $x'$ one to one to those over $x''$. We compare $u_x$ at the images of $Y$ with $u_{\iota x}$ at the images of $Y'$, and we write $u_k$ on $T'$ also for the mean of $u_{\iota x}$. In each mean the trees $\omega$ on $T$ are paired with their images under $\iota$ on $T'$. This preserves the average over $\omega$. The charts, the costs and the step laws are carried along by the translations and the signed permutations of the axes. So we write everything on $T'$ in the coordinates of $T$. There the trees, the parameters and the frozen noises are the same on common columns.

\emph{Crude bounds.} There is $C=C[\rho,\gamma,\gamma']$ such that with $U_k=C^{k-i}U$ the second derivatives of $u_k$ in unit directions are at most $U_k$, and $|u_k(Y)-u_k(Y')|\le U_ke^{-\gamma'\psi_{b_k}(L)}$ for fields on two tori, one of them with sides at most $C[S]\Lambda_k$, that agree on $Q_L$ about the ancestors of $x$ and $\iota x$, $L\le2^{-(k-i)}\Lambda_i^{1/2}$. In particular \eqref{ind:du} holds for $u_k$ with $U_k$, and with this cap for $\Lambda^{1/2}$. Let this hold at $k$. One step of \eqref{ind:rough} and \eqref{ind:gainpsi} give $|\partial_hX_k|\le C\rho e^{\gamma\psi_{b_k}(r)}$ and $|\partial_h\partial_{h'}X_k|\le C\rho e^{2\gamma\psi_{b_k}(r)}$. So $\partial_hX_k$ is $C$ times a unit direction, and by \eqref{ind:du} and $\gamma\le\gamma'/32$ the first term in \eqref{ind:fiveterms}, for one step, is at most $CU_k$. By (b) each other term is at most $C[S]b_k^{-1/2}U_k\le U_k$. For the agreement use \eqref{ind:far} at $k$ and $\psi_{b_k}(2L)\ge\psi_{b_{k+1}}(L)-C$ if $L\ge C$, and $|u_{k+1}(Y)-u_{k+1}(Y')|\le U$ if $L<C$. The bounds (b) and \eqref{ind:far} for the step from $k+1$ to $k$ use the crude bounds at $k$ only. So the claim follows by induction on $k$.

\emph{\textup{(a)} The first term.} The noises near $x$ are not at most $w_1$ with probability at most $C[S]e^{-cbw_1^2}$. In this case \eqref{ind:rough} and \eqref{ind:gainpsi} give $C[S]U$. Otherwise $\partial_hX_i$ is $C\theta_S$ times a unit direction at $x$: for $r\le\mathsf R$ by \lref{ind:images}(ii), and for $r>\mathsf R$ by \eqref{ind:rough}, since $C^S(1+r)^2e^{-\gamma\min(r/4,b/3)}\le\theta_S$ for $\mathsf R=C[\rho,\gamma,\gamma']S$ and $b\ge C[S]$. So the term $u''[\partial_hX_i,\partial_{h'}X_i]$ is at most $C\theta_S^2U$.

The term $u'[\partial_h\partial_{h'}X_i]$ has a direction that is at most $\theta_S\rho(1+r)^2$ for $r\le\mathsf R$ and, by \eqref{ind:rough} and \eqref{ind:gainpsi}, at most $\theta_S\rho e^{\gamma\psi_b(r)}$ up to $r\le3^Sb$. By \eqref{ind:du} and $\gamma\le\gamma'/32$ the contribution of larger $r$ is at most $C[S]\Lambda^7e^{-\gamma'b/4}U$. It is left to bound the derivative of $u_x$ at $X_i$ in unit directions.

\emph{The field one.} On a torus with a twist the field one does not belong to the domain. So we pass to another torus. Let $T_0$ be a torus of level $i$ without twist that has one even number between $\max(4\mathsf R,n_*)$ and $4\mathsf R+n_*+2$ as all its sides. It has the type zero. For $S\ge S_0$ the cube $Q_{\mathsf R}(x)$ is embedded in the torus of $X_i$, whose sides at level $i$ are at least $3^Sn_*$. Let $A$ be the logarithms of the links of $X_i$ in the frame at $x$, and let $X^\circ=\exp(\chi A)$ on $T_0$, where $\chi=1$ on $Q_{\mathsf R/2}(x)$, $\chi=0$ off $Q_{\mathsf R}(x)$ and $|\nabla\chi|\le C/\mathsf R$. By \lref{ind:images}(i) $|A|\le C\theta_S\rho(1+r)$. So $K(\exp(t\chi A))\le C\theta_S\rho(1+\theta_S\mathsf R^2)$ for $0\le t\le1$, and these fields are in $\mathcal D'_i(T_0)$.

$X^\circ$ and $X_i$ agree on $Q_{\mathsf R/2}(x)$, and so do the fields that arise from them by one variation on $Q_{\mathsf R/4}(x)$. The values of $u_x$ at two such fields differ by at most $Ue^{-\gamma'\mathsf R/2}$. Let $h$ be a unit direction that is supported in $Q_{\mathsf R/4}(x)$. Interpolate with the second derivatives and steps of size $ce^{-\gamma'\mathsf R/4}$ times $h$, which stay in the domains since $\gamma\le\gamma'$. So the derivatives in the direction $h$ differ by at most $C[\rho]Ue^{-\gamma'\mathsf R/4}$. The part of a unit direction off $Q_{\mathsf R/4}(x)$ contributes at most $C[\rho,\gamma']Ue^{-\gamma'\mathsf R/10}$ at each field, by \eqref{ind:du}. For $\mathsf R=C[\rho,\gamma,\gamma']S$ all this is at most $\theta_S^2U$.

On $T_0$ constant gauge transformations fix the field one. So $Du_x(1)[\operatorname{Ad}_g\eta]=Du_x(1)[\eta]$ for all $g\in G$. Since $\fg$ has no invariant vector except zero, $\int\operatorname{Ad}_g\eta\,\dd g=0$, and $Du_x(1)=0$ on $T_0$. The field $\chi A$ is $C\theta_S$ times a unit direction. By the second derivatives on the segment $\exp(t\chi A)$ the derivative of $u_x$ at $X^\circ$, and hence at $X_i$, is at most $C\theta_SU$ in unit directions. So the term is at most $C\theta_S^2U$. One more integration along the segment gives
\begin{equation}\label{ind:refone}
 |u_x(X_i)-u_x^{T_0}(1)|\le C\theta_S^2U .
\end{equation}
The number $u_x^{T_0}(1)$ is the same for all tori and all twists.

\emph{\textup{(b)} The covariances.} Consider the step from $k+1$ to $k$. In this part $b=b_k$, $\Lambda=\Lambda_k$. Let $\nu,\nu'$ be slots of level $k$ at the distances $q,q'$ from the ancestor of $x$, and $\bar q=\min(q,2^{-S}\Lambda_i^{1/2})$. By \lref{ind:stepH}, one step of \eqref{ind:rough} and \eqref{ind:du}
\begin{equation}\label{ind:grads}
 \|\partial_{\nu'}\partial_hH\|_{L^p}\le C[S]b^{1/2}e^{\gamma\psi_{b_{k+1}}(2q'/3)},\quad\|\partial_\nu f\|\le C[S]Ue^{-\gamma'\psi_b(\bar q)/2},\quad\|\partial_\nu\partial_hf\|\le C[S]Ue^{-\gamma\psi_b(q)},
\end{equation}
and the first with $2\gamma$ for $\partial_h\partial_{h'}H$. For the last one use that $\partial_\nu$, up to the factor $\rho e^{\gamma\psi_b(q)}$, is a unit direction. Insert this into \eqref{ind:covbound} with $\phi=\psi_b$, $a=c_F/32\ge64\gamma'$, and use $\psi_b(q')\le\psi_b(q)+\psi_b(d(\nu,\nu'))$. In the second and third term of \eqref{ind:fiveterms} the factor $e^{-\gamma\min(q'/4,b/3)}$ is left by \eqref{ind:gainpsi}. In the fourth one $e^{-\gamma'\psi_b(\bar q)/8}$ is left. For $q=\bar q$ this follows from $2\gamma\le\gamma'/16$. For $q>\bar q$ one has $\psi_b(q)\le(1+o(1))c_0b^2$ and $\psi_b(\bar q)\ge(\frac12-o(1))c_0b^2$ as $b\to\infty$, and $\frac12\cdot\frac12-\frac1{16}>\frac18\cdot\frac12$. This factor pays for the sums over all slots, whose number is at most $C[S]\Lambda^4$. So each of these terms is at most $C[S]b^{-1/2}U$.

For the fifth term write $\partial_hH$ and $\partial_{h'}H$ as sums of local terms $g_y$, $g'_{y'}$, and let $t=d(x,y)\ge d(x,y')$. If $d(y,y')\ge t/2$ separate $g_y$ from the other two, and if not, separate $f$. In both cases the distance is at least $t/2$. Let $\bar t=\min(\frac t2,2^{-S}\Lambda_i^{1/2})$. By \eqref{ind:covbound} and H\"older's inequality
\[
 |\langle f;g_y;g'_{y'}\rangle|\le C[S]b^{-1/2}U\exp\{-\tfrac{\gamma'}2\psi_b(\bar t)+2\gamma\psi_{b_{k+1}}(\tfrac{2t}3)\}.
\]
Since $\psi_b(\frac{2t}3)\le2\psi_b(\frac t2)$ and $2\gamma\le\gamma'/16$, the exponent is at most $-\frac{\gamma'}8\psi_b(\bar t)$ up to a constant, for $\bar t=t/2$ and, as before, for $\bar t<t/2$. There are at most $C[S]\Lambda^8$ pairs, and $\Lambda^8\le e^{\gamma'b/64}$. So this term is at most $C[S]b^{-1/2}U$, too.

The second derivatives of $\widetilde u_{x'}$ in unit directions are therefore at most
\[
 81^S\{C\theta_S^2+C[S,w_1]b^{-1/2}\}U,\qquad81^S\theta_S^2=C_\epsilon^2\,3^{\epsilon S/4}.
\]
Choose $S_0$ such that $CC_\epsilon^23^{\epsilon S/4}\le\frac14\,3^{\epsilon S}$ for $S\ge S_0$, then $w_1$, and then $b$ large for all $S\le2S_0$. So this is at most $\frac12\,3^{\epsilon S}U$.

\emph{\textup{(c)} Agreement, $0\le L\le C_1S$.} Let $C_1=C_1[\rho,\gamma,\gamma']$ be a large constant. Let $Y$ on $T$ and $Y'$ on $T'$ agree on $Q_L(x')$ and $Q_L(x'')$, and let $\mathsf R/S$ be large after $C_1$. On $T_0$ the isometry extends to a symmetry of the whole torus. So by \eqref{ind:norm} the functions $u_x$ and $u_{\iota x}$, the second one in the coordinates of $T$, differ on $T_0$ by at most $e^{-4c_*b^2}U$.

\emph{$L=0$.} If the noises near $x$ are at most $w_1$, the two values differ from $u_x^{T_0}(1)$ and $u_{\iota x}^{T_0}(1)$ by at most $C\theta_S^2U$, by \eqref{ind:refone}, and these numbers differ by at most $e^{-4c_*b^2}U$. If not, the values differ by at most $U$, and this has probability at most $C[S]e^{-cbw_1^2}$. So the sums over the $81^S$ sites differ by at most $81^S\{C\theta_S^2+C[S]e^{-cbw_1^2}\}U$. No comparison of laws is needed.

\emph{$1\le L\le C_1S$.} Replace the noises by $q=0$, one level after the other. By the crude bounds and $\|q_\nu\|_{L^1}\le Cb^{-1/2}$ this costs $C[S]b^{-1/2}U$, which for $b$ large after $S$ is at most $81^{-S}\frac1{16}e^{-\gamma'L}U$. Let $X_i$, $X_i'$ be the images at $q=0$, and $X^\circ$, $X'^\circ$ their cuts on $T_0$ as in (a). Passing to the cuts costs $2Ue^{-\gamma'\mathsf R/2}$, and passing from $u_{\iota x}$ to $u_x$ on $T_0$ costs $e^{-4c_*b^2}U$. By \lref{ind:images}(iii) the logarithms of $X^\circ$ and $X'^\circ$ differ by at most $C\theta_S\rho(1+r)e^{-\lambda L/4}$. This is $C\theta_Se^{-\lambda L/4}$ times a unit direction, and on the segment between the logarithms the derivative of $u_x$ is at most $C\theta_SU$. So the values at $X^\circ$ and $X'^\circ$ differ by at most $C\theta_S^2e^{-\lambda L/4}U$. Since $\gamma'\le\lambda/16$, the sum over the sites is at most $\frac14\,3^{\epsilon S}e^{-\gamma'L}U$ for $S\ge S_0$.

\emph{\textup{(d)} Agreement at larger distances.} Let $\mathsf D_k(L)$ be the supremum of $|u_k(X)-u_k(X')|$ over all pairs of tori $T,T'$, where $T'$ has sides at most $C[S]\Lambda_k$ and $T$ is arbitrary, all $x$ and $\iota$, and all $X\in\mathcal D'_k(T)$, $X'\in\mathcal D'_k(T')$ that agree on $Q_L$ about the ancestors of $x$ and $\iota x$ with this isometry. We claim, with $b=b_k$ and $a=c_F/16$,
\begin{equation}\label{ind:far}
 \mathsf D_{k+1}(L)\le2\,\mathsf D_k(2L)+CU_k\cdot\begin{cases}e^{-aL/16},&C\le L\le b,\\ b^C\Lambda^8e^{-a\psi_b(L/8)},&b\le L\le C[S]\Lambda^{1/2}.\end{cases}
\end{equation}
Let $X_{k+1}$ on $T$ and $X_{k+1}'$ on $T'$ agree on $Q_L$. For a noise $z$ on $T$ or $T'$ let $\bar z$ be equal to $z$ in the cube $Q_{17L/8}$ of level $k$ and zero off this cube. Let $f'(z)$ be the value of $u_k$ on $T'$ at the image $X(X_{k+1}',\tau\bar z)$. This image belongs to $\mathcal D'_k(T')$, since its noise is at most $2w$. On $Q_{2L}$ it differs by at most $C[\rho]e^{-cL}$ from $X(X_{k+1},\tau z)$, for $z$ on $T$, and from $X(X'_{k+1},\tau z)$, for $z$ on $T'$. Change it on $Q_{2L}$ by this amount. So by the crude bound for the derivatives of $u_k$ on $T'$
\[
 |u_k(X(X_{k+1},\tau z))-f'(z)|\le\mathsf D_k(2L)+CU_ke^{-cL},
\]
and the same for $X'_{k+1}$. It is left to compare the means of $f'$, a function of the slots in $Q_{17L/8}$, in the two step laws. Fix the noises $z$ off $Q_{9L/4}$ in both, with arbitrary values. The bounds are uniform in them, because the fields read $\tau z$ only, which is at most $2w$, and $|z|^2$ is a sum over the slots. By \lref{ind:stepH} the laws of the slots in $Q_{9L/4}$ are then as in \lref{ind:covar}, also along the segment between the two costs. At depth $t$ in this cube the images agree up to $C[\rho]e^{-ct}$. The derivatives of the two costs there differ by at most
\[
 Cbe^{-ct}+\min\{Ce^{-\kappa b/2},\,(b(1+t))^Ce^{-c_F\psi_b(t/2)}\}.
\]
For $\Psi$ use the exponential chart rows and \lref{ind:forceS}. For the tilt compare each input run separately. The first bound in the minimum follows from \eqref{ind:tilt}. For the second take $t$ larger than a fixed constant. In the slot derivative retain links within $t/8$ of the slot. The tail costs $Ce^{-ct}$. Match the second image to the first within $3t/4$ of the slot by short link arcs. Each change is at most $Ce^{-ct/4}$ with a fixed exponential rate. The half domain margin allows these arcs, and \eqref{ind:tilt} bounds the cost in the link force by $C(1+t)^4e^{-ct/4}$. The differentiated chart rows themselves agree up to an exponential error by \eqref{ind:smchart}.

At a retained link $e$ the tilt uses the force
\[
 \partial_e F_k=\partial_e\log\widehat p_k+\partial_e\mathcal A_k .
\]
For a positive input level the first term is the conditional mean of the derivative of the logarithm of the last kernel. By (K1), (K3) and (K5) of \pref{ind:K} this function has size at most $Cb$ and reads the preceding slots within a fixed distance of $e$. In a chain with the factor of \eqref{fw:m} add its local logarithmic derivative, identical in the two images. The reads have depth at least $t/2$ in the matched box. Its sides are at most $C(1+t)\le\Lambda_k$ since $L\le C[S]\Lambda_k^{1/2}$. Thus (F$_k$) compares the means within $(b(1+t))^Ce^{-c_F\psi_b(t/2)}$, using monotonicity in the strength for two runs. For $\partial_e\mathcal A_k$ use the agreement bound of \lref{ind:forceS}. At zero use finite range by \lref{ind:start}(iii), or \lref{pa:hidden} for the local force under the hidden integral. All exponential errors fit the second bound for small $c_F$. The parameter averages are common to both tori, and the trees are paired by $\iota$.

The slots in $f'$ have the depth $L/8$ at least, and $|\partial_\nu f'|\le CU_k$. Insert this into \eqref{ind:covbound}. The factor $b$ of the first term cancels. For a pair of slots at distance $d$ with the second at depth $t$, $d+t\ge L/8$ up to a fixed loss. Thus $a\psi_b(d)+c_F\psi_b(t/2)\ge a\psi_b(L/8)+7a\psi_b(t)-C$ by concavity and subadditivity. There are at most $CL^8$ pairs. For $b\le L\le C[S]\Lambda^{1/2}$ the factor $e^{-7a\psi_b(t)}$ pays any fixed power of $1+t$ for large $b$, and $L^8\le\Lambda^8$. For $L\le b$ the tilt contributes at most $CL^8 U_ke^{-\kappa b/2}$, and the powers of $L$ cost at most half of the rate $a/8$. This proves \eqref{ind:far}.

Iterate \eqref{ind:far} over the $S$ steps. At the level $k$ it is used at $2^{j-k-1}L\ge L$. We have $b_k\ge b'-C$, $\psi_{b'}(L/8)\ge\frac18\psi_{b'}(L)$ and $a\ge64\gamma'$. So every error is at most $2^SCU_k$ times $e^{-aL/16}\le e^{-4\gamma'\psi_{b'}(L)}$ or, if $2^{j-k-1}L\ge b_k$, times $b^C\Lambda^8e^{-a\psi_{b_k}(L/8)/2-ab_k/16}$, which is smaller than $e^{-4\gamma'\psi_{b'}(L)}$ by \lref{ind:psi}(iii) and the choice of $c_0$. With $U_k\le C^SU$ this gives
\begin{equation}\label{ind:farS}
 \mathsf D_j(L)\le2^S\mathsf D_i(2^SL)+C^SUe^{-4\gamma'\psi_{b'}(L)}\qquad(C\le L\le\Lambda'^{1/2}),
\end{equation}
where $C$ does not depend on $S$.

\emph{The norm.} Let $C_1S\le L\le\Lambda'^{1/2}$ and $M=\min(2^SL,\Lambda^{1/2})$. By \eqref{ind:norm} $\mathsf D_i(2^SL)\le Ue^{-\gamma'\psi_b(M)}$. If $M=2^SL$ and $L\le b'/3$, then $\psi_b(M)\ge2L=\psi_{b'}(L)+L$. If $M=2^SL$ and $L\ge b'/3$, then $\psi_b(M)\ge\psi_{b'}(L)+\frac14b$. If $M=\Lambda^{1/2}$ and $S\ge S_0$, then $b'\le b-1$ gives $\psi_b(M)-\psi_{b'}(L)\ge\psi_b(\Lambda^{1/2})-\psi_{b-1}(\Lambda^{1/2})\ge\frac14c_0b$. For $S<S_0$ the rate $2\gamma'$ is available at level $i$, and $2\psi_b(M)\ge\psi_{b'}(L)+\frac14b$. So in all cases $2^S\mathsf D_i(2^SL)+C^SUe^{-4\gamma'\psi_{b'}(L)}$ is at most $(2C)^S\{e^{-\gamma'C_1S}+e^{-\gamma'c_0b/4}\}Ue^{-\gamma'\psi_{b'}(L)}$. For $C_1$ large and $b$ large after $S$ the sum over the $81^S$ sites is at most $\frac14Ue^{-\gamma'\psi_{b'}(L)}$. With (a), (b), (c) this proves the first claim of \eqref{ind:transp}.

\emph{Long tori.} Let $T$ be long. $Y$ and $Y^\flat$ agree on $Q_{\mathsf r'}(x')$ with $\mathsf r'\ge L:=\Lambda'^{1/2}$. Since $\Lambda\le(\frac43)^S\Lambda'$, $2^SL\ge\Lambda^{1/2}$, and so $\mathsf D_i(2^SL)\le e^{-4c_*b^2}U$. The second term in \eqref{ind:farS} is at most $e^{-5c_*b^2}U$, as $4\gamma'\psi_{b'}(L)\ge\frac43\gamma'c_0b'^2$. Sum over the $81^S$ sites. This bounds the difference in \eqref{ind:transp}, since $162^S+81^Se^{-c_*b^2}\le3^{5S}$.

For $S<S_0$ use \eqref{ind:rough} in place of \lref{ind:images} throughout. Then \eqref{ind:refone} is not needed: for $L\le C_1S$ the bound with $C[S_0]$ is the one at $L=0$, and \eqref{ind:du} bounds the first derivatives. \qed

\section{The drift of the strength}\label{sec:indO}

This section proves \lref{ind:drift}. Let $\mathsf C^*$ be the limit in \tref{ind:run}. Then $\mathsf C^*$ is a fixed point of the classical step, modulo constants, and $\mathsf j=c(\ell)$, where $\ell=\frac12\log\det\mathsf L-\frac12\log\det\mathsf A$ for $\mathsf C^*$. We evaluate $\ell$ on a constant magnetic field and compare the step with a mass regulator on two scales. All expansions are in the strength $z$ of the field, through order two.

\subsection{A constant field}

Let $T\in\fg$ be a unit vector, $x\wedge y=x_1y_2-x_2y_1$, and
\[
 B_\mu(x;z)=\exp\big(\tfrac z2(x\wedge e_\mu)T\big).
\]
This field is commuting, and its curvature is $zT$ in the plane $12$. Insertions that grow like a polynomial are allowed in kernels with exponential rows. So the value of \eqref{ind:coef} at $F=F'=T$ in the plane $12$ gives
\begin{equation}\label{ind:magn}
 \mathsf j=\partial_z^2\,\ell_0(B(z))\big|_{z=0},
\end{equation}
where $\ell_0$ is the part of $\ell$ at the site zero: $\frac12$ times the trace of the diagonal blocks of $\log\mathsf L$ at the cell of zero minus the same for $\mathsf A$. The kernels of the logarithms are $\int_0^\infty\{(1+u)^{-1}-(M+u)^{-1}\}\dd u$, and the derivatives of the resolvents that occur are summable with polynomial weights.

Let the coarse field be $B(z)$ and the fine field $B(z/9)$ in the coordinates of the fine lattice. The product of three fine links is then the coarse link. The word with the offset $r$ is the coarse link times $\exp(\frac z3(r\wedge e_\mu)T)$. Opposite offsets have a positive Hermitian mean relative to the coarse link, and so the coarse link is the unique minimum of the pin. The derivatives of the cost in the fine field vanish. For the pins this holds because $E_e$ is $f_e$ minus its minimum. For the action let $j_\mu(x)\in\fg$ be the derivative in the link $(x,x+e_\mu)$ in left coordinates. A translation maps the field to itself up to a gauge transformation with values in $\exp(\R T)$, and all links commute with $T$. So $j_\mu(x)$ is fixed by $\mathrm{Ad}(\exp tT)$, and it does not depend on $x$. For $\mu=1,2$ the rotation by $\pi$ in the plane $12$, and for $\mu=3,4$ the reflection of the axis $\mu$, map the field to itself up to such a gauge transformation and reverse the link. So $j_\mu=-j_\mu=0$. Hence this pair is critical at all levels and in the limit, by uniqueness of the critical point.

Let $\mathsf K(z)$ be the Hessian of $\sum_x\mathsf C^*_x$ in left coordinates at $B(z)$, $(d_zh)_\mu(x)=\mathrm{Ad}_{B_\mu(x;z)}h(x+e_\mu)-h(x)$, and let $f,c$ stand for the fine and the coarse lattice. Let $P_0$ be the restriction of a site function to the roots, $Q_z$ the derivative of the minimum of the pins in the fine field, and $\mathsf A$ the Hessian of the pins. Then
\begin{equation}\label{ind:gaugeid}
 \mathsf K\,d_z=0,\qquad Q_zd_f=d_cP_0,\qquad\text{second variation of the pins}=\langle y-Q_zx,\mathsf A(y-Q_zx)\rangle .
\end{equation}

\emph{Symbols.} In the complexified adjoint representation $T$ acts on charge spaces as $iq$, and $\sum q^2=C_G$ with multiplicities. There kernels that are covariant under translations of $B(z)$ are sums of the magnetic shifts $(T_rv)(x)=e^{iqz\,x\wedge r/2}v(x+r)$, and $T_rT_s=e^{iqz\,r\wedge s/2}T_{r+s}$. Describe such a kernel by the Fourier series $f(p)$ of its coefficients. The product is, modulo $z^3$,
\begin{equation}\label{ind:star}
 f\star h=fh-\frac{iqz}2(f_1h_2-f_2h_1)-\frac{q^2z^2}8(f_{11}h_{22}-2f_{12}h_{12}+f_{22}h_{11}),
\end{equation}
with derivatives in $p$ as indices. Let $\mathfrak t$ be the integral over the momenta with total mass one of the trace of the symbol, a trace per site. It is cyclic, and $\partial\,\mathfrak t\log M=\mathfrak t(M^{-1}\partial M)$. Triangular changes of variables with units on the diagonal and unitary ones do not change $\mathfrak t\log$.

\subsection{Two regulators}

For $m>0$ put
\[
 \mathcal E(m,z)=\tfrac12\mathfrak t\log(\mathsf K+d_zd_z^*+m^2)-\mathfrak t\log(d_z^*d_z+m^2),\qquad E(m)=\partial_z^2\mathcal E(m,0).
\]

\begin{lemma}\label{ind:regul}
$\mathsf j=\lim_{m\to0}\{E(m)-E(3m)\}$.
\end{lemma}
\begin{proof}
Consider pairs $(x,y)$ of a fine and a coarse variation, and pairs of site functions with
\[
 \mathsf K'=\begin{pmatrix}\mathsf K_f+Q_z^*\mathsf AQ_z&-Q_z^*\mathsf A\\-\mathsf AQ_z&\mathsf A\end{pmatrix},\qquad D'=\binom{d_f}{d_cP_0},\qquad\mathsf K'D'=0 .
\]
For positive metrics $\mathsf W$ on the pairs and $V_0$ on the site functions let
\[
 \mathcal A=\mathsf K'+\mathsf WD'V_0^{-1}D'^*\mathsf W+m^2\mathsf W,\quad\mathcal M=D'^*\mathsf WD'+m^2V_0,\quad
 \Phi=\tfrac12\mathfrak t\log\mathcal A-\mathfrak t\log\mathcal M+\tfrac12\mathfrak t\log V_0 .
\]
From $\mathcal AD'=\mathsf WD'V_0^{-1}\mathcal M$ one gets $\mathcal A^{-1}\mathsf WD'=D'\mathcal M^{-1}V_0$. So for a change of the metrics
\begin{equation}\label{ind:metric}
 \dot\Phi=\tfrac{m^2}2\big\{\mathfrak t(\mathcal A^{-1}\dot{\mathsf W})-\mathfrak t(\mathcal M^{-1}\dot V_0)\big\}.
\end{equation}

\emph{First choice.} Take the identity metrics in the coordinates $(x,y-Q_zx)$ and on the sites. In these coordinates $\mathsf K'$ is $\operatorname{diag}(\mathsf K_f,\mathsf A)$ and $D'=(d_f,0)$. A trace per coarse site is $81$ traces per fine site. So
\[
 \Phi_1=81\,\mathcal E(m,z/9)+\tfrac12\mathfrak t\log(\mathsf A+m^2).
\]

\emph{Second choice.} Let $d_I$ be $d_f$ on site functions that vanish at the roots, and write a fine variation as $x=\iota u+d_I\eta+\mathsf M'y$, where $\iota u$ has zeros on the trees and $\mathsf M'=\iota\mathsf L^{-1}\iota^*Q_z^*\mathsf A+d_I\mathsf c$ with a fixed matrix $\mathsf c$ in each cell. On the trees $d_I$ is triangular with units on the diagonal. So this change of variables does not change $\mathfrak t\log$. Eliminating $x$ gives $\mathsf K_c$ by the fixed point property, and $\mathsf K'$ becomes $\operatorname{diag}(\mathsf L,0,\mathsf K_c)$. Choose $\mathsf c$ such that at $z=0$ and momentum zero $\mathsf M'y$ is the constant field $y/3$. This is possible, since the pair $(y/3,y)$ has cost zero. Lift a coarse site function $h$ to $R_0h$ with the values $h$ at the roots and such that $d_fR_0h=\mathsf M'd_ch$ on the trees. By \eqref{ind:gaugeid} this equation then holds on all links. In the coordinates $\xi+R_0h$, $\xi$ zero at the roots, $D'$ is $(\xi,h)\mapsto(0,\xi,d_ch)$. Take the metrics $(1,1,9)$ on $(u,\eta,y)$ and $(1,81)$ on $(\xi,h)$. The coarse blocks are $\mathsf K_c+d_cd_c^*+9m^2$ and $9(d_c^*d_c+9m^2)$. So
\[
 \Phi_2=\mathcal E(3m,z)+\tfrac12\mathfrak t\log(\mathsf L+m^2)+\text{a constant in }z.
\]

\emph{The difference.} If $\partial_z^2(\Phi_1-\Phi_2)\to0$ at $z=0$ as $m\to0$, the lemma follows from \eqref{ind:magn}, since $81/9^2=1$ and $\mathsf L$, $\mathsf A$ have positive lower bounds.
At momentum zero and $z=0$ the two metrics agree on the constant pairs $y=3x$, as $81|x|^2=9|y|^2$, and on constant site functions, where both are $81|h|^2$. Interpolate linearly. For all metrics between, the kernels of $\mathcal A$ and $\mathcal M$ at $m=0$, $p=0$, $z=0$ are exactly these spaces, which are orthogonal to the range of $D'$ in both metrics. There $\dot{\mathsf W}$ and $\dot V_0$ vanish. We call these directions \emph{low}, the orthogonal ones \emph{high}.

At $z=0$ both operators are at least $c(|p|^2+m^2)$: the first one is bounded below by $c|p|^2$ on the range of $D'$ by the gauge term and on its complement by $\mathsf H\ge c\,d^*d$ and the pins. Put $u=m^2+|p|^2$ and let $\mathsf w=1$ for low and $\mathsf w=0$ for high indices. The coefficients of $z^n$, $n\le2$, of $\mathcal B=\mathcal A,\mathcal M$ and of the inverses satisfy near $p=0$
\begin{equation}\label{ind:lowhigh}
 |\partial_p^k\mathcal B^{[n]}_{ab}|\le Cu^{(\mathsf w_a+\mathsf w_b-2n-k)/2},\qquad|\partial_p^k(\mathcal B^{-1})^{[n]}_{ab}|\le Cu^{-(\mathsf w_a+\mathsf w_b+2n+k)/2}.
\end{equation}
For $n=0$ the block of the low indices begins with the second order in $p$, the mixed blocks with the first, and the high block is invertible. So the second bound follows with the Schur complement. For $n\ge1$ the first bound is trivial, and the second one follows from $\mathcal B\star\mathcal B^{-1}=1$, since in \eqref{ind:star} each power of $z$ comes with one derivative on each factor.

In $\partial_z^2$ of \eqref{ind:metric} a term of the size $u^{-3}$ can occur only with two low indices. There $\dot{\mathsf W}$ and $\dot V_0$ are $O(|p|)$. So all terms are at most $Cu^{-5/2}$, and
\[
 \big|\partial_z^2(\Phi_1-\Phi_2)\big|\le Cm^2\int(m^2+|p|^2)^{-5/2}\dd p\le Cm .\qedhere
\]
\end{proof}

If the metrics did not agree on the low directions, the last integral would be $m^2\int u^{-3}\dd p$, which does not tend to zero. This is why the mass has to be $3m$ on the coarse lattice.

\subsection{The logarithm}

\begin{proof}[Proof of \lref{ind:drift}]
Work in one charge space. In magnetic shifts $d_\mu=e^{ip_\mu}-1$, and $d^*\star d=\widehat p^{\,2}=\sum_\mu|d_\mu|^2$ does not depend on $z$ explicitly. Let $\mathsf F=\mathsf K+d\star d^*$. At $z=0$ it is $|p|^2+O(|p|^3)$ by \lref{ind:free}(a). By \eqref{ind:gaugeid} $\mathsf F\star d=d\star\widehat p^{\,2}$. Compare the coefficients of $z$. By \eqref{ind:star} the product corrections of $|p|^2\star(ip)$ and $(ip)\star|p|^2$ are $q(p_1e_2-p_2e_1)$ and its negative, to first order in $p$. So $\mathsf F^{[1]}(0)\,ip=-2q(p_1e_2-p_2e_1)$, that is
\[
 \mathsf F^{[1]}(0)=\mathsf w=2iq\,(e_2e_1^{\,t}-e_1e_2^{\,t}),\qquad\operatorname{tr}\mathsf w^2=8q^2 .
\]
The gauge identity alone determines this coupling of the spin. No term of higher order in $\mathsf C^*$ can change it.

Let $\mathsf s=m^2$, $u=|p|^2+\mathsf s$. Solving $(\mathsf F+\mathsf s)\star\mathsf X=1$ with \eqref{ind:star} gives near $p=0$
\[
 \mathsf X^{[0]}=u^{-1}+O(u^{-1/2}),\quad\mathsf X^{[1]}=-\mathsf wu^{-2}+O(u^{-3/2}),\quad
 \mathsf X^{[2]}=\mathsf w^2u^{-3}+\frac{q^2}{4u}(\partial_1^2+\partial_2^2)u^{-1}+O(u^{-5/2}).
\]
The first order correction for two functions of $|p|^2$ vanishes. In the second order $u_{11}=u_{22}=2$, $u_{12}=0$. The term with $\mathsf F^{[2]}$ is $O(u^{-2})$. The errors of order $|p|^3$ in $\mathsf F^{[0]}$ and of order $|p|$ in $\mathsf F^{[1]}$ gain a factor $u^{1/2}$. For $\widehat p^{\,2}+\mathsf s$ the same holds with $\mathsf w=0$.

Differentiate $E(\sqrt{\mathsf s})$ in $\mathsf s$. This gives twice the integral of the second coefficients, with the factor $\frac12$ for the four components of the field and $-1$ for the site functions. Away from $p=0$ everything is bounded, and the error near $p=0$ is $O(\mathsf s^{-1/2})$. With the measure $\dd p/(2\pi)^4$
\begin{align*}
 \int u^{-3}&=\frac1{16\pi^2}\int_0^\infty\frac{t\,\dd t}{(t+\mathsf s)^3}=\frac1{32\pi^2\mathsf s}=:\mathsf i,\\
 \int\frac{q^2}{4u}(\partial_1^2+\partial_2^2)u^{-1}&=q^2\int\Big\{-u^{-3}+\frac{2(p_1^2+p_2^2)}{u^4}\Big\}=-\frac{q^2}3\,\mathsf i,
\end{align*}
since $\int|p|^2u^{-4}=\frac1{16\pi^2}\int_0^\infty t^2(t+\mathsf s)^{-4}\dd t=\frac1{48\pi^2\mathsf s}=\frac23\mathsf i$. The spin contributes $2\cdot\frac12\cdot8q^2\,\mathsf i$, the scalar part $2(\frac42-1)(-\frac{q^2}3)\mathsf i$. Together this is $\frac{22}3q^2\mathsf i$. Sum over the charges:
\[
 \frac{\dd}{\dd\mathsf s}E(\sqrt{\mathsf s})=\frac{11\,C_G}{48\pi^2\,\mathsf s}+O(\mathsf s^{-1/2}).
\]
By \lref{ind:regul} $\mathsf j=-\lim_{\mathsf s\to0}\int_{\mathsf s}^{9\mathsf s}\frac{11C_G}{48\pi^2t}\,\dd t=-\frac{11C_G\log9}{48\pi^2}=-\frac{11C_G}{24\pi^2}\log3$.
\end{proof}

For the circle group $C_G=0$, and the strength does not move.

\section{The second order, and the proof of the propositions}\label{sec:indP}

\subsection{The second coefficient}

\begin{proposition}\label{ind:second}
Let $w$ be Wilson's weight. There are numbers $\mathsf m_i$ and $\mathsf m$ that do not depend on $\beta$, with
\begin{equation}\label{ind:secondeq}
 \Big|b_{i+1}-b_i-\mathsf j_i-\frac{\mathsf m_i}{b_i}\Big|\le C[\rho]\,b_i^{-2},\qquad|\mathsf j_i+s\log3|+|\mathsf m_i-\mathsf m|\le C[\rho]\,\theta^i
\end{equation}
at every admissible level $i$.
\end{proposition}
\begin{proof}
\emph{More derivatives.} Propositions~\ref{ind:transS}, \ref{ind:strength} and \tref{ind:run} hold also for $R=7$ in \eqref{ind:normR}, with the same proofs and other constants. The term $J$ with seven field derivatives needs at most ten derivatives of the cost, and (L3) has twelve. In the proof of \eqref{ind:agree} use \eqref{ind:interp} with $q=7$ for such families. Then the rates are $(1-m'/7)\lambda$, and a term with two derivatives in the noise falls at the rate $3\cdot\frac57\lambda>2\lambda$ in units of the coarse lattice. So $\|g_i\|_7\le C[\rho]$. Here $g_0=0$.

\emph{$J$.} By the proof of \pref{ind:strength} $J_i(b)$ is an even function of $a=b^{-1/2}$. Five field derivatives with two in $a$, and two field derivatives with four in $a$, need at most ten derivatives of the cost. So
\[
 \|J_i(b)-J_i(\infty)\|_5\le C[\rho]\,b^{-1},\qquad|c(J_i(b))-\mathsf j_i-\mathsf j_i'b^{-1}|\le C[\rho]\,b^{-2}.
\]

\emph{$\mathsf F$.} Let $c(g)=0$ and $\|g\|_7\le C[\rho]$. In the scaling by $u$ of the proof of \eqref{ind:tc} $b^{-1}g$ is fixed in the cost, and the coefficient of the transport is an even function of $u$ with the value $c(g)=0$ at $u=0$. Two field derivatives and four in $u$ need six derivatives of $g$. So the coefficient is $b^{-1}$ times half its second derivative at $u=0$, up to $C[\rho]b^{-2}$. Replace the term $b^{-1}g$ in the cost by zero. This changes the second derivative by at most $C[\rho]b^{-1}$. Hence
\[
 |c(\mathsf F_i(b,g))-b^{-1}\mathsf q_i(g)|\le C[\rho]\,b^{-2},
\]
with a linear function $\mathsf q_i$ that depends on $\mathsf C_i$ and the chart only, and $|\mathsf q_i(g)|\le C[\rho]\|g\|_4$.

\emph{The remainder at infinite strength.} Let $G_0=0$ and $G_{i+1}=J_i(\infty)+\mathsf T^\infty_iG_i-\mathsf j_i\mathsf C_{i+1}$, where $\mathsf T^\infty_ig$ is $g$ at the critical point of the cost for $\mathsf C_i$, summed over the sites and averaged over $\omega$. Since $c(\mathsf T_i^\infty g)=c(g)$, all $c(G_i)$ vanish, and $\|G_i\|_7\le C[\rho]$ as for $g_i$. Two derivatives in the noise give $\|\mathsf F_i(b,g)-\mathsf T_i^\infty g\|_5\le C[\rho]b^{-1}$ for $\|g\|_7\le C[\rho]$. So $g_i-G_i$ obeys the recursion of a transport with a source of norm $\|\cdot\|_5$ at most $C[\rho]/b_i$, and its coefficient is zero. By \pref{ind:transS}
\[
 \|g_i-G_i\|_5\le C[\rho]\sum_{k<i}\theta^{i-k}b_k^{-1}\le C[\rho]\,b_i^{-1},
\]
because $b_k\ge b_i-C$ for $k<i$. So \eqref{ind:secondeq} holds with $\mathsf m_i=\mathsf j_i'+\mathsf q_i(G_i)$. None of these objects depends on $\beta$.

\emph{The limit.} $\mathsf C_i$ and the charts converge geometrically, with the derivatives through order nine, by the proof of \tref{ind:run}. So do $J_i(\infty)$ in $\|\cdot\|_5$, $\mathsf j_i'$ and $\mathsf q_i$ on bounded sets of $\|\cdot\|_5$. The difference $G_{i+1}-G_i$ obeys the recursion with sources of size $C[\rho]\theta^i$ and the coefficient zero. So $G_i$ converges geometrically in $\|\cdot\|_4$, and $\mathsf m_i$ converges. For $\mathsf j_i$ use \lref{ind:drift}.
\end{proof}

\subsection{Proof of \pref{prop:healed}}

This is \pref{ind:K} and \lref{ind:repl}, with $\frac95\delta$ for the number $\delta$ of \pref{prop:healed}. The threshold $\frac9{10}\delta$ is less than $\delta/1.1$ in (K2).\qed

\subsection{Proof of \pref{prop:exterior}}

Let $X_0$ be free on the cube of side $3^iR$. Condition on everything outside the columns over a cube $Q_{R'}$ of level $i$, $R'=R/2-C$. This is possible since the range of the kernels adds up to at most $C$ units of level $i$. The conditional law is that of a system in which $Q_{R'}$ is free, so (X$_i$) gives \eqref{eq:ext} for faces in $Q_{R'/2}$, which contains the faces within $R/4-C$ of the centre. Apply this to cubes about other points for the remaining faces, with $R/8$ in place of $R'$.

For the second claim let $y\ge y_*$. Then it is (P1$_i$), $\gamma(y)$ being the constant there, if $R\ge C$ is so large that $Q_F(p)$ has free radius $M$.

Let $y<y_*$. Here the claim holds for $R\ge R(y)$, and this condition is necessary. An exterior of constant curvature forces chords of the order $R^{-2}$ in the whole cube, whatever $b_i$ is. The constants of (Q) depend on $y$ through $\eta$, and through the condition $S\ge F(y)$. So there are $B(y)$, $F(y)$ and $R(y)$ such that (P1$_i$) holds for this $y$ if $b_i\ge B(y)$ and $R\ge R(y)$. Let $B\le b_i\le B(y)$. The conditional density of the links of $X_i$ in $Q_F(p)$ given all others and $X_{i-1}$ lies between $e^{-C[F]b_i}$ and $e^{C[F]b_i}$ by \pref{ind:K}, and for $i=0$ by Definition~\ref{def:class}. The set $d_p<y$ has a positive Haar measure. So $\Pro\{d_p\ge y\}\le1-c(y)$, and this is at most $e^{-\gamma(y)b_i}$ with $\gamma(y)=c(y)/B(y)$. So $B$ does not depend on $y$.\qed

\subsection{Proof of \pref{prop:rows}}

\emph{\textup{(a)}} Let $\mathcal R(Y^{\rm in};Y^{\rm out},\widetilde Y^{\rm out})$ be the logarithm of the ratio of the two densities at one inner field. Its change from one inner field to another is the left side of \eqref{ind:E}, with the four states given by the pairs of the inner and the outer fields, and no other prescribed values. For $270R+C\le g\le b_i$ one has $\psi_{b_i}(g/C_3)=g/C_3$, and the claim is (E$_i$) with $c=c_F/C_3$. $v$ is the number of sites of the torus that completes the band. If the band is a shell about a cube, this is at most a constant times the volume of the cube.

\emph{\textup{(b)}} Let $D$ be the given set and $270R+C\le x\le b_i$. Use the shell of width $x$ about $D$ in the band, with $D$ on the inside. A fixed loss at the end links is absorbed in the lower bound on $x$. Take the completing field on a box about a point of $D$ of radius $\lceil b_i^C+x\rceil+2$. Keep whole circles of length at most four times this radius and reflect at the ends in the other directions. Move twists off the cut intervals first. Reflection preserves the chord bound, and the shell separates $D$ from the rest on this torus too. Thus $v\le C'(1+b_i^C+x)^4$. By (W$_i$) the density ratio lies in $[e^{-2\eps},e^{2\eps}]$ with $\eps\le C_Nb_iv e^{-c_Fx/C_3}$, since $\psi_{b_i}(x/C_3)=x/C_3$. The total variation is at most $\min(1,4\eps)$ by integration. This is at most $(4\eps)^\delta$ for $0<\delta\le1$. Choose $\delta$ with $\delta(1+4C)\le C$, taking $C\ge1$. This gives the stated power with a smaller positive rate.\qed

\subsection{Proof of \pref{prop:smooth}}

\eqref{eq:smooth} is (D$_i$). The constant for each site is normalized by $u_{i,x}(1)=0$ on tori without twist. By (D$_i$) it depends on the run, on $i$ and on the sides of the torus, and it is the same for all twists. Let $u=u_{i,x}+r_{i,x}$, a function on $\mathcal D'_i$, which contains all fields with $K\le\rho$. Then $|u|\le2e^{-\kappa b_i}$, and if two fields, on one or two tori, agree on $Q_L(x)$, the values of $u$ differ by at most
\begin{equation}\label{ind:uloc}
 e^{-\kappa b_i-\gamma'\psi_{b_i}(L)}+3e^{-c_*b_i^2}.
\end{equation}
For $L\le\Lambda_i^{1/2}$ this is (D1). For larger $L$ use the bound at $\Lambda_i^{1/2}$ and $\gamma'\psi_{b_i}(\Lambda_i^{1/2})\ge\frac13\gamma'c_0b_i^2\ge c_*b_i^2$. This is the sense in which $u$ is local. For $L\le b_i$ the first term falls exponentially, and for larger $L$ it equals $e^{-(\kappa+\gamma')b_i}(L/b_i)^{-\gamma'b_i}$. The properties of $S_i$ are (S1) to (S3) and (S5), and \eqref{eq:clock} is (S5). The first part of \eqref{eq:clock2} is \pref{ind:second}, with $\delta_i=\mathsf j_i$ and $m_i=\mathsf m_i$.

The number twelve of derivatives in (S1) may be replaced by any other number $r$, with constants that depend on $r$.\qed

\emph{The number of steps.} By summation over the levels \eqref{ind:secondeq} gives, for the number $j_*$ of steps from $\beta$ to the last strength
\begin{equation}\label{ind:depth}
 j_*(\beta)\log3=\frac\beta s+\frac{\mathsf m}{s^2\log3}\log\beta+O(1).
\end{equation}
Indeed $\sum_i(\mathsf j_i+s\log3)$ converges. By \eqref{ind:secondeq}
\[
 \log\frac{b_i}{b_{i+1}}=\frac{s\log3}{b_i}+O\Big(\frac{\theta^i}{b_i}+\frac1{b_i^2}\Big),
\]
and $\sum_ib_i^{-2}$ is bounded, since $b_i$ falls by at least $\frac12s\log3$ in each step after the first ones and is at least $B_*$. So $\sum_{i<j_*}b_i^{-1}=(s\log3)^{-1}\log\beta+O(1)$.

\providecommand{\kh}{\widehat k}
\providecommand{\dP}{\mathcal{P}}
\section{Several factors}\label{sec:several}

This section proves \tref{sev:main} and the four propositions of Section~\ref{sec:outline} for $\widetilde G=\prod_{a\le k}G_a$. The kernel \eqref{sev:b} and Haar measure are products over the factors. Only $w$ couples them. We go through Sections~\ref{sec:indB} to~\ref{sec:indP} and prove what changes. Constants may depend on $k$ and $\mathcal R$.

Since $b_{a,l+1}-b_{a,l}$ is bounded, so is $b_{l+1}-b_l$, and over a bounded number $r$ of levels
\begin{equation}\label{sev:slow}
 |b_{a,l}/b_j-r_{a,j}|\le C[r]/b_j ,\qquad j-r\le l\le j.
\end{equation}

\subsection{Kernel, histories and charge}\label{ss:sevhist}

\begin{lemma}\label{sev:geom}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The kernel \eqref{sev:b} has the properties \textup{(K1)} to \textup{(K6)} of \pref{ind:K} with $b=\min_ab_a$. The factors of $\kh^{(a)}$ that see no chord of $X^a$ above $\delta/1.1$ equal those of $k_{b_a}$, whatever the other components are.
\item Let $\widehat E^a$ be the excess for $G_a$ and $\widehat E=\sum_a\widehat E^a(X^a,Y^a)$. In \lref{ind:excess} use (e0) separately for each factor. The remaining assertions are componentwise. \pref{ind:falling}, \lref{ind:energy} and \lref{ind:join} hold for $\widetilde G$, and \pref{prop:filling} too.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Take for the radii $C_2^{\rm r}$, $C_0$ the largest and for $\delta,\eps_1,\eps_2,\psi_*$ small values that serve all factors. Each property holds for each $a$.
(ii) Taking logarithms in \eqref{sev:b} gives for each local term
\[
 -b^{-1}\log\widehat k=\sum_a(b_a/b)\widehat E^a+O_{\mathcal R}(b^{-1}\log(1+b)),
\]
with absent terms zero. The sum lies between $\widehat E$ and $\mathcal R\widehat E$ by nonnegativity. \eqref{ind:fallA} and \eqref{ind:fallB} hold for each $X^a$, $Y^a$. Add them, with $A_x=\sum_aA_x^a$. The replacement of a cluster of $X^a$ changes $X^a$ only. So the proof of \lref{ind:energy} applies to each $a$. In \lref{ind:join} apply the lemma for each $a$ to $X^a$, $Z^a$ with the same cube $Q_t$. The histories $(X'^a)_a$ form the history $X'$, and $\mathcal E=\sum_a\mathcal E^a$. Fill the components one by one. Then $\sum_a\min\{nP_a,(nP_a)^{3/4}\}\le k\min\{nP,(nP)^{3/4}\}$.
\end{proof}

By (i) a rough place of one factor is healed without regard to the others.

\emph{Histories.} Replace \eqref{ind:Phi} by
\begin{equation}\label{sev:Phi}
\begin{aligned}
 \Phi_Y(X)&=\varphi_h(X_h)+\sum_ar_{a,j}\sum_{l=h}^{j-1}\widehat E^a(X^a_l,X^a_{l+1}),\\
 H_X(D)&=W(X_h|3^rD)+\sum_a\sum_{l=h}^{j-1}\widehat E^a\big(X^a_l,X^a_{l+1}|3^{j-l}D\big).
\end{aligned}
\end{equation}
By \eqref{sev:slow} and boundedness of each local excess, replacing $b_{a,l}/b_j$ by $r_{a,j}$ costs $O(1)$ per term in the logarithm. Thus the density of a history of bounded depth is $\exp\{-b_j\Phi_Y+O(\log b_j)\}$. So \lref{ind:lapl} holds.

\begin{proposition}\label{sev:charge}
For $\widetilde G$ \pref{ind:mini}, \pref{ind:charge} and \pref{ind:price} hold, with $\kappa_0,c_1$ that depend on $\dP$ only.
\end{proposition}
\begin{proof}
\emph{Level zero.} Definition~\ref{def:class}(i) is a bound for the sum over the factors, and $\kappa_a\beta/b_0\le\mathcal R$. So \lref{ind:start}(i), (ii) hold as they stand.

\emph{\pref{ind:mini}.} In Step 1 refill all components in $Q_s(x)$. The excess of $X$ counts in $\Phi_Y$ with $r_{a,j}\ge1$, and the new factors cost at most $C\mathcal R$. So \eqref{ind:G} holds for the sum. In Step 2 choose one quiet shell for the sum of the energies and excesses of all factors. Let $X_h^a$ have a chord at least $v/\sqrt k$ at $x$. In Step 3 refill all components.

Apply Step 4 to each component $X^c$ by itself. It uses that in the shell the energy and the excess of $X^c$ are at most $Ce$, and it concerns the clusters, ripe sites and chords of $X^c$, which are determined by $X^c$. So after at most $C_q\log(1/e)$ steps the chords of $X^c$ near $x_m$ are at most $C_q\sqrt e$. They stay so in the later steps of the range: no site is open then, and \eqref{ind:contract} applies with ``keep''. So there is one $m$ that serves all $c$. In Step 5 return at this level in all components. \eqref{ind:contra} follows from (Q$_h$) for the sum, with $\kappa_0v^2/k$ from the component $a$ and $C\mathcal R$ in place of $C$. For (b) the same holds with $c'u$.

\emph{\pref{ind:charge}.} In \eqref{ind:step} and \eqref{ind:step0} the lost excess has the weight at least one, and the new history costs at most $C\mathcal R\mathcal E$ by \lref{sev:geom}. So these inequalities hold for $H$ in \eqref{sev:Phi} with constants from $\dP$. The rest concerns the one function $H(t)$.

\emph{\pref{ind:price}.} Refill all components. The rest is a statement on $W(X_j|Q_t)$.
\end{proof}

\subsection{The smooth part}\label{ss:sevsmooth}

\begin{lemma}\label{sev:mixed}
Let $g=(g_x)$ be a gauge invariant family on fields with values in $\widetilde G$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In $D^2g_x(1)$ and $D^3g_x(1)$ all entries vanish in which some factor $c$ occurs in exactly one argument. In particular $D^2g_x(1)$ has no entry between two factors, and there are numbers $c_a(g)$ with
\begin{equation}\label{sev:coef}
 D^2g_x(1)[y_F,y_{F'}]=\sum_ac_a(g)\,\langle F_a,F'_a\rangle .
\end{equation}
\item Let $g^{(a)}(X)=g(1,\dots,X^a,\dots,1)$ and $g^{\rm m}=g-\sum_ag^{(a)}$, where $g_x(1)=0$. Then $g^{\rm m}_x$ and its first, second and third derivatives vanish at the field one.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) At the field one a constant gauge transformation with values in $G_c$ acts on a variation by the adjoint representation. An entry with one argument in $\fg_c$ and the others in $\bigoplus_{a\ne c}\fg_a$ is an invariant linear form on the simple algebra $\fg_c$. It is zero. On $\fg_a\times\fg_a$ the proof of \lref{ind:coeflem} applies. (ii) The derivatives of $g^{\rm m}$ with all arguments in one factor vanish at one. If two factors occur among at most three arguments, one of them occurs once.
\end{proof}

So a term in which two factors occur begins at the fourth order, with two arguments in each of two factors, and has at least the weight eight. Such terms are kept in $g$.

\emph{Laws.} A law is now an action $\mathcal A=\sum_ab_a\mathsf C^a(X^a)+g$ with $b=\min_ab_a\ge b_*$, $b_a\le\mathcal Rb$, (L1) for each $\mathsf C^a$, (L2) with $c_a(g)=0$ for all $a$, and (L3) for $\mathcal A/b$. The chart \eqref{ind:smchart} is formed for each component with its own matrices $P_i^a$, $\mathsf N_i^a$, $\zeta^a=\tau z^a$, and with common cell trees. So $X^a$ depends on $Y^a$ and $z^a$ only, \lref{ind:chartS} holds for each $a$, and $\mathcal D_i$ is the product of the domains. In \eqref{ind:Psi2} excess and mask of $G_a$ have the factor $b_a$, and $\Omega_b=\sum_a\Omega^a_{b_a}$. Replace \eqref{ind:OU} by
\begin{equation}\label{sev:OU}
 Z^a=b_a^{-1/2}\Omega^a-\mathcal T\,\mathsf B^a(Y,Z),\qquad\mathsf B^a=b_a^{-1}\partial_{z^a}\Psi-z^a .
\end{equation}

\begin{lemma}\label{sev:onestep}
Lemmas~\ref{ind:taylorS}, \ref{ind:forceS}, \ref{ind:orders} and Propositions~\ref{ind:stat}, \ref{ind:transS}, \ref{ind:strength} hold for these laws, with \eqref{ind:tc} for each $c_a$, with ``$c_a(g)=0$ for all $a$'' in place of ``$c(g)=0$'', and with $\mathsf D_a=b_a\partial_{b_a}$ for each $a$ in place of $\mathsf D$. Moreover
\begin{equation}\label{sev:split}
 \mathcal A'=\sum_ab_a\,\mathsf C'^a+\sum_aJ^a(b_a)+\mathsf F,\qquad\mathsf F=\int_0^1\mathsf T_{(b_a),ug}\,g\,\dd u ,
\end{equation}
where $\mathsf C'^a$ and $J^a(b_a)$ are the objects of \pref{ind:strength} for the group $G_a$ alone.
\end{lemma}
\begin{proof}
\lref{ind:taylorS} concerns one gauge invariant family and uses $Dg_x(1)=0$, which holds since no $\fg_a$ has an invariant vector. In \lref{ind:forceS} the matrix $H$ is $\operatorname{diag}(r_aH^a)$, $r_a=b_a/b$.

\emph{Stationary representation.} The solution of \eqref{sev:OU} satisfies
\[
 \dd Z^a=-b_a^{-1}\partial_{z^a}\Psi\,\dd t+\sqrt{2/b_a}\,\dd\mathsf W^a
\]
with independent Brownian motions $\mathsf W^a$. The matrix $\operatorname{diag}(b_a^{-1})$ is constant, so $e^{-\Psi}$ is the invariant density. In $b_a^{-1}\partial_{z^a}\Psi$ the part $b_a(\mathsf C^a+\sum_eE^a_e)$ gives $z^a$ plus the errors for the group $G_a$, and $g$ contributes $b_a^{-1}\partial g$, which is at most $b^{-1}|\partial g|$. So $\mathsf B$ has the bounds of \pref{ind:stat}(a).

\emph{Orders.} Each implicit derivative of $Z^a$ has the factor $b_a^{-1}\le b^{-1}$. So every vertex of the action is divided by $b$, and the bound (L3) for $\mathcal A/b$ returns.

\emph{Transport.} Let $v=1/b$. Multiply $b_a^{-1/2}\Omega^a$ by $u/\sqrt v$ and the inverse strengths in $\Omega_b$ by $u^2/v$, and keep $b_a^{-1}\Psi$ fixed otherwise. The second derivative at the field one is even in $u$. At $u=0$ the derivative of $X$ is the minimizer for a Hessian $\operatorname{diag}(r_aH^a)+b^{-1}D^2g(1)$ plus the pins with the weights $r_a$. By \lref{sev:mixed} it is diagonal in $a$, and it kills gradients and has no term of first order in the momentum. So the field of constant curl $F=(F_a)$ goes to the one of constant curl $(F_a/9)$, and $81\cdot9^{-2}=1$ gives $c_a(\mathsf Tg)=c_a(g)$ at $u=0$, for each $a$. This is \eqref{ind:tc}. In the proof of \eqref{ind:tm} the pair of two fields of constant curl gives \eqref{sev:coef}, which is zero.

\emph{Strengths.} At $g=0$ the density $e^{-\Psi}$ is a product over $a$, since chart, cost, mask, normalizers and Jacobians split, and the trees $\omega$ are common. This gives \eqref{sev:split}.
\end{proof}

\emph{Runs.} For $w\in\cA$ let $\mathsf C_0^a$ be the classical part of $A_w(1,\dots,X^a,\dots,1)/\kappa_a$, $b_{a,0}=\kappa_a\beta$, and $g_0=\beta A_w-\sum_ab_{a,0}\mathsf C_0^a$, without the terms of size $e^{-c\beta}$. By Definition~\ref{def:class}(i) with the other components equal to one, $\mathsf C_0^a$ lies between two multiples of $W^a$. Define with $U_i=\sum_aJ_i^a(b_{a,i})+\mathsf F_i$
\begin{equation}\label{sev:runrec}
 \mathsf C^a_{i+1}=(\mathsf C_i^a)',\qquad b_{a,i+1}=b_{a,i}+c_a(U_i),\qquad g_{i+1}=U_i-\sum_ac_a(U_i)\,\mathsf C^a_{i+1}.
\end{equation}

\begin{lemma}\label{sev:constant}
There is a number $C_0$ that depends on the constants through $\overline B$ in \eqref{ind:smorder}, and not on $\Xi$, $\overline C$, $\overline G$, $\rho$, such that for one step in the laws above $\|\mathsf Tg\|_5\le C_0\,\Xi^6\|g\|_5$ for every family $g$, if $\rho$ is small after $\overline G$ and $b\ge b_*$.
\end{lemma}
\begin{proof}
Let $|g|$ be the norm $\|g\|_5$ for $\Xi=1$. Then $|g|\le\|g\|_5\le\Xi^6|g|$. So it is enough to show $|\mathsf Tg|\le C_0|g|$.

A derivative of order $r\le5$ of $\E g_x(X(Y,\tau Z))$ is a sum of means of derivatives of $g_x$ of order $q\le r$ with derivatives of $X$ as arguments. At fixed noise these are bounded by \lref{ind:chartS}(c), with constants from $\dP$. The derivatives of $Z$ solve the differentiated equation \eqref{sev:OU}. Its right sides contain the derivatives of $\Psi/b$ of the orders $3$ to $6$, which (L3) bounds by $\overline B$, and the inverse is bounded by two as soon as the rows of $\mathsf B_z$ are at most $\frac12$. These rows are at most $C'\rho^{1/3}+C[\rho]/b$ before interpolation. So $\overline C$ and $\overline G$ occur in this condition only, and $\rho$, $b_*$ are chosen after them. The derivatives of $g_x$ of order one and two are bounded by $C|g|$, by \lref{ind:taylorS}, where the second bound of \eqref{ind:tay} has the factor $|g|$ and no other norm. There are $81$ sites over $x'$, and the weight $e^{\nu\mathsf R_x}$ is kept as in the proof of \pref{ind:transS}. This bounds $M(\mathsf Tg)$ and $N_r(\mathsf Tg)$. For $A_\lambda$ the proof of \eqref{ind:ta} for one step gives $A_\lambda(\mathsf Tg)\le C|g|$. The constants $C_q$ in \pref{ind:stat}(d) come from the same inverse.
\end{proof}

\begin{proposition}\label{sev:run}
At the levels with $b_i\ge b_*$ and $\max_ar_{a,i}\le\mathcal R$ the actions are laws. The functions $\mathsf C_i^a$ are those of the run of $G_a$ alone. There are families $g_i^a$ of functions of $X^a$ and a family $g_i^{\rm m}$ with
\begin{equation}\label{sev:dec}
 g_i=\sum_ag^a_i+g_i^{\rm m},\qquad\|g_i^a\|_5\le C[\rho],\qquad\|g_i^{\rm m}\|_5\le2C_*\theta^i\|g_0^{\rm m}\|_5\le C\theta^ib_0 ,
\end{equation}
all with zero coefficients. $g^{\rm m}=0$ if $w$ is a product over the factors. With $\mathsf j_i^a$ and $\mathsf F_i^a$ for $G_a$ alone
\begin{equation}\label{sev:inc}
 b_{a,i+1}-b_{a,i}=c\big(J_i^a(b_{a,i})+\mathsf F_i^a(b_{a,i},g^a_i)\big)+O\big(C[\rho]\,\theta^i\,b_0/b_i\big).
\end{equation}
\textup{(S)} holds in the form of \tref{sev:main}.
\end{proposition}
\begin{proof}
The first claim on $\mathsf C_i^a$ is \eqref{sev:split}.

\emph{The start.} Let $g_0^a=g_0^{(a)}$ and $g_0^{\rm m}$ be as in \lref{sev:mixed}(ii). Then $g_0^a$ is the remainder of the weight $w(1,\dots,X^a,\dots,1)$ for $G_a$, and $\|g_0^a\|_5\le C$. $c(g_0^a)=0$ by the choice of $\kappa_a$. The term $g_0^{\rm m}$ contains the coupling in the classical part of $A_w$. By \lref{sev:mixed} $M(g_0^{\rm m})=0$, $c_a(g_0^{\rm m})=0$, and $|g^{\rm m}_{0,x}|\le Cb_0\rho^{7/2}$ on the domain, since $g^{\rm m}_{0,x}$ has finite range and vanishes to third order, and $\rho$ is small after $D$. So $A_\lambda(g_0^{\rm m})\le Cb_0$, and $\|g_0^{\rm m}\|_5\le C[\mathcal C,\Xi]\,b_0$ with a constant that does not depend on $\rho$. Hence (L2) holds at level zero for $\overline G$ large.

\emph{The recursion.} For a sum $\sum_ag^a$ of functions of one component the density $e^{-\Psi}$ is a product. So $\mathsf F((b_a),\sum_ag^a)=\sum_a\mathsf F^a(b_a,g^a)$. Hence, with an average of transports in the laws with the remainders $\sum_ag^a+tg^{\rm m}$,
\begin{equation}\label{sev:homog}
 \mathsf F\Big((b_a),\sum_ag^a+g^{\rm m}\Big)=\sum_a\mathsf F^a(b_a,g^a)+\overline{\mathsf T}g^{\rm m},\qquad\overline{\mathsf T}=\int_0^1\mathsf T_{(b_a),\,\sum g^a+tg^{\rm m}}\,\dd t .
\end{equation}
Define
\[
 g^a_{i+1}=J^a_i+\mathsf F_i^a(b_{a,i},g_i^a)-c(\,\cdot\,)\,\mathsf C_{i+1}^a,\qquad g^{\rm m}_{i+1}=\overline{\mathsf T}_ig_i^{\rm m}-\sum_ac_a(\overline{\mathsf T}_ig^{\rm m}_i)\,\mathsf C_{i+1}^a ,
\]
where $c(\,\cdot\,)$ is the coefficient of the two terms before it. By \eqref{sev:runrec} the sum is $g_{i+1}$. The recursion for $g^{\rm m}$ has no source. Let $\mu_i=\|g_i^{\rm m}\|_5$ and $C_*=(2C_0\Xi^6)^m$, with $C_0$ from \lref{sev:constant}. By \pref{ind:transS} $|c_a(\overline{\mathsf T}_ig^{\rm m}_i)|\le C[\rho]b_i^{-1}\mu_i$. So for $b_*$ large $\mu_{i+1}\le2C_0\Xi^6\mu_i$, and $\mu_{i+u}\le C_*\mu_i$ for $u\le m$. Unroll $m$ steps. The product of the transports gives at most $\frac12\mu_i$, and the projections give at most $C[\rho]b_*^{-1}C_*\mu_i\le\frac14\mu_i$. So $\mu_{i+m}\le\frac34\mu_i$, and with $\theta=(3/4)^{1/m}$
\begin{equation}\label{sev:mixdecay}
 \|g_i^{\rm m}\|_5\le2C_*\theta^i\|g_0^{\rm m}\|_5 .
\end{equation}
$C_*$ depends on $m$, $\Xi$ and the constants through $\overline B$ only. For $g_i^a$ use the proof of \tref{ind:run} for $G_a$ with the strengths $b_{a,i}$, whose successive quotients are within $\rho$ of one. \eqref{sev:inc} follows.

\emph{The laws in \eqref{sev:homog}.} Put $\mathcal A_i^a=b_{a,i}\mathsf C_i^a+g_i^a$ and $\delta_i^a=c_a(\overline{\mathsf T}_ig_i^{\rm m})$. By the definition of $g_{i+1}^a$ one exact step for $G_a$, applied to $\mathcal A_i^a$, gives $\mathcal A^a_{i+1}-\delta_i^a\mathsf C^a_{i+1}$ up to constants. By \eqref{sev:inc} and \eqref{sev:transient} below $|\delta_i^a|\le C[\rho]$. So in the proof of \lref{ind:orders} for $\mathcal A_i^a/b_{a,i}$ each step has one more term, whose derivatives of the orders three to twelve sum to at most $C[\rho]\overline B/b_{a,i}\le1$ for $b_*$ large. Hence these derivatives are at most $\overline B$, if $\overline B$ is enlarged by a constant from $\dP$. For $b_i=\min_ab_{a,i}$ and $0\le t\le1$
\[
 \frac1{b_i}\Big(\sum_a\mathcal A_i^a+tg_i^{\rm m}\Big)=(1-t)\sum_a\frac{b_{a,i}}{b_i}\,\frac{\mathcal A_i^a}{b_{a,i}}+t\,\frac{\mathcal A_i}{b_i},
\]
and $b_{a,i}\le\mathcal Rb_i$. So \textup{(L3)} holds in the laws of \eqref{sev:homog} with $(k\mathcal R+1)\overline B$ in place of $\overline B$, $k$ the number of factors. This number takes the place of $\overline B$ in \eqref{ind:smorder}, and it may, since the bounds in \lref{ind:orders} do not use it. In the induction on the level \textup{(L3)} at $i$ comes before $\overline{\mathsf T}_i$, and $\delta_i^a$ before \textup{(L3)} at $i+1$.

\emph{The laws persist.} Let $b_0,\dots,b_i\ge b_*$. By \eqref{sev:inc} the increments at the level $u$ are at most $C[\rho](1+\theta^ub_0/b_u)$. Let $\theta<\theta_1<1$. By induction on $u$ they are at most $3C[\rho]$, so $b_0\le b_u+3C[\rho]u$, and for $b_*$ large after $\rho$
\begin{equation}\label{sev:transient}
 \theta^u\,b_0/b_u\le\theta^u\{1+3C[\rho]\,u/b_*\}\le2\theta_1^{u}.
\end{equation}
So \eqref{sev:mixdecay} gives $\|g_i\|_5\le4C_*C[\mathcal C,\Xi]\,b_i+C[\rho]\le\overline Gb_i$, if $\overline G\ge8C_*C[\mathcal C,\Xi]$ and $b_*$ is large after $\rho$. This choice of $\overline G$ is made after $m$ and $\Xi$ and before $\rho$, as in \eqref{ind:smorder}. For $M(g_i^{\rm m})$ iterate \eqref{ind:tm}: the start is zero and each source is at most $C[\rho]b_u^{-1}\|g_u^{\rm m}\|_5\le C[\rho]$. So $M(g_i)\le C[\rho]\le\rho^{1/2}b_i$. (L3) is \lref{ind:orders} for $\mathcal A/b$.

\emph{The statement \textup{(S)}.} We write $\theta$ for $\theta_1$. The claims on the strengths follow from \eqref{sev:inc}, \eqref{sev:transient}, \eqref{ind:runb} and \lref{ind:drift} for each $G_a$, with $\lim_ic(J_i^a(\infty))=-s_a\log3$. Those on $S_j$ follow from \eqref{sev:dec} and the limits $\mathsf C^{*a}$. For (S3) the sum $\sum_ar_a\mathsf C^a$ lies between two multiples of $W$ by \tref{ind:run}, and by \eqref{ind:tay2}
\[
 b_i^{-1}|g_i(Y)|\le C\{M(g_i)/b_i+\rho\overline G\}W(Y)+C\overline G|T|e^{-cn}.
\]
The bracket is small for small $\rho$. (S4) is proved as for one factor. The Hessian at the field one is $\operatorname{diag}(r_aH^a)+b^{-1}D^2g(1)$, which is diagonal in $a$ by \lref{sev:mixed}, and the quadratic error is a sum of products of chords of all components, at most $C\sum_pe^{-cd(e,p)}d_p^2$.
\end{proof}

\begin{proposition}[Second order]\label{sev:second}
Let $\mathsf m_a$ be the number $\mathsf m$ of \pref{ind:second} for $G_a$. For every $w\in\cA$ at every admissible level
\begin{equation}\label{sev:secondeq}
 \Big|b_{a,i+1}-b_{a,i}+s_a\log3-\frac{\mathsf m_a}{b_{a,i}}\Big|\le C[\rho]\,(\theta^i+b_i^{-2}).
\end{equation}
If $w$ is the product of Wilson's weights, \eqref{ind:secondeq} holds for each $a$ with the numbers of $G_a$ alone.
\end{proposition}
\begin{proof}
For a product of Wilson weights the runs separate. In general compare factor $a$ with a Wilson run started at $b_{a,0}$. Write $\bar b_i,\bar g_i$ for its data, $d_i=b_{a,i}-\bar b_i$, $u_i=g_i^a-\bar g_i$. Stop at the first $|d_i|>D$ or Wilson strength below its threshold. Until then take $b_*$ large compared with $D$. By \eqref{sev:inc} and \eqref{sev:transient} the mixed term costs $C[\rho]\theta_1^i$ in the increment. It is absent from the recursion for $g_{i+1}^a$.

Apply the comparison of \pref{ind:tworun} after its fixed initial segment. Indeed \eqref{sev:dec} bounds both remainders in norm five. On the segment of full costs the normalized cost is a convex combination, so (L3) holds. In a common chart the remainder derivative transports $u_i$. Changing references costs $C[\rho]\theta^i$ and changing strength costs $C[\rho]|d_i|/b_i$ in norm four by \pref{ind:strength}. The coefficient of the latter change gains another $b_i^{-1}$, and the projection of the transport costs $C[\rho]\|u_i\|_4/b_i$ by \eqref{ind:tc}. Thus the contraction over $m$ steps gives, for some $\theta_2<1$,
\[
 \|u_i\|_4\le C[\rho](\theta_2^i+D/b_i),\qquad
 |d_{i+1}-d_i|\le C[\rho](\theta_2^i+D/b_i^2).
\]
Here we used $b_l\ge b_i+c(i-l)-C$ for $l\le i$ by the first order decrements of \pref{sev:run}. The bounded initial segment increases the constant only. Summation through the step reaching a stop gives $|d_{i+1}|\le C_0+C_1D/b_*$ with constants independent of $D$. Choose $D>2C_0$, then increase $b_*$ so that neither stop is possible on the stated range. Apply \eqref{ind:secondeq} to the Wilson run and use $|\bar b_i^{-1}-b_{a,i}^{-1}|\le CD/b_i^2$. The bounded range of smaller strengths is covered by increasing the constant in \eqref{sev:secondeq}.
\end{proof}

\subsection{The ratios of the strengths}

Let $\mu_a=\mathsf m_a/(s_a^2\log3)$ and $L_a(b)=b^{\mu_a}e^{b/s_a}$.

\begin{proposition}\label{sev:ratio}
Let $\mathcal R=2\max_{a,c}s_a/s_c$, and let $|\log L_a(b_{a,0})-\log L_c(b_{c,0})|\le\mathcal M$ for all $a,c$. There is $B[\mathcal M]$ such that every level $j$ with $b_l\ge B[\mathcal M]$ for all $l\le j$ is admissible, and
\begin{equation}\label{sev:units}
 \big|\log L_a(b_{a,i})-\log L_a(b_{a,0})+i\log3\big|\le C[\rho]\qquad(i\le j).
\end{equation}
\end{proposition}
\begin{proof}
Let the levels through $i$ be admissible, $l\le i$, $b=b_{a,l}$ and $\gamma=b_{a,l+1}-b$. By \eqref{sev:secondeq}
\[
 \log\frac{L_a(b+\gamma)}{L_a(b)}=\frac\gamma{s_a}+\mu_a\frac\gamma b+O(b^{-2})
 =-\log3+\frac1b\Big\{\frac{\mathsf m_a}{s_a}-\mu_as_a\log3\Big\}+O(\theta^l+b_l^{-2}).
\]
The bracket is zero. Since $b_l\ge b_i+c(i-l)-C$, the sum of $b_l^{-2}$ is bounded. This proves \eqref{sev:units} through the level $i+1$, with $C[\rho]$ independent of $\mathcal M$. So
\[
 \Big|\frac{b_{a,i+1}}{s_a}-\frac{b_{c,i+1}}{s_c}\Big|\le\mathcal M+2C[\rho]+C\log(b_{a,i+1}+b_{c,i+1}),
\]
and for $b_{i+1}\ge B[\mathcal M]$ the quotient of the two terms on the left is at most $\frac32$. So the level $i+1$ is admissible. At level zero the hypothesis gives the same.
\end{proof}

\subsection{Box bound, forgetting, exchange, chord bound}\label{ss:sevbox}

\emph{The box bound.} The smooth cost \eqref{ind:Psi} is $S_h(X_h)+\sum_ar_{a,j}\sum_{l,e}E^a_e$. At the field one its quadratic part is $\sum_a\frac12r_{a,j}|z^a|^2$ by \eqref{ind:freeid} for each $a$, up to $C[r]M(g_h)/b_h$ and the differences \eqref{sev:slow}. Third derivatives are bounded by (L3). So \lref{ind:chart} holds, with bounds for the Hessian that depend on $\mathcal R$. The image $X_l$ at the critical point is, up to the noise $C'(\widehat K^2+\widehat KM(g)/b+e^{-cn})$ of \lref{sev:centre} below, the string of the charts of the factors, and \eqref{ind:stringK} applies. At level zero the cost is convex for $K(X_0)\le c$, since $D^2A_w(1)$ is diagonal in $a$ and positive modulo gradients, and the third derivatives are bounded.

\emph{Forgetting and exchange.} The cost $H$ in the proof of \pref{ind:forget} is $b_kS_k+\sum_{l,a}b_{a,l}\sum_eE^a_e-F_k$ and normalizers. Its Hessian is $b(A+D)-E$ with $b=b_j$ and $c\le A\le C\mathcal R$ on the slots with values in $\fg$. So \lref{ind:covar} applies. The same holds for $h^{\rm s}$, $h^{\rm t}$ in the proof of \pref{ind:exch}. In its part (e) the field on $\mathsf I$ is regular in all components, so there each $\kh^{(a)}$ is $k_{b_a}$, and a cluster of any component reads and produces fields that are moved whole. \eqref{ind:capgain} and \eqref{ind:agesum} use
\begin{equation}\label{sev:grow}
 b_{j-u}\ge b_j+\tfrac12\,s\log3\cdot u-C,\qquad s=\min_as_a>0,
\end{equation}
which follows from \tref{sev:main}(ii) for the factor with the least strength at the level $j-u$.

\emph{The chord bound.} In \lref{ind:band} fill all components. With $d_G=\sum_a\dim G_a$ and $b=\min_ab_a$ the powers of $b$ cancel as before, by (S3) and the ball $|\mathsf a_e|\le cb^{-1/2}$. In \lref{ind:force} take a unit vector $H\in\fg_a$. The flow moves $X^a$ and keeps the other components. In \lref{ind:inverse} use the matrix $A_j$ for each $a$, which is possible as it is diagonal in $a$. The products of two small quantities in the error terms are bounded by Cauchy's inequality, also if they come from different components.

\subsection{The density and the transport}\label{ss:sevdens}

For a coupled $w$ the remainder $g_k$ has at the first levels the order $b_k$. So we measure the noise from the critical point of the whole cost.

\begin{lemma}\label{sev:centre}
Let $\mathcal A$ be a law and let $\eta$ be the maximum of the discrepancies of Subsection~\ref{ss:laws} over the factors. Put $\delta=\eta+M(g)/b$. The function $b^{-1}(\Psi+\Omega_b)$ has exactly one critical point $z_*(Y)$ in $|z|_\infty<w/2$, and
\[
 |z_*|\le C'\{\widehat K^2+\delta\widehat K+e^{-cn}\},\quad|\partial_Yz_*|\le C'\{\widehat K^{1/2}+\delta^{1/2}+e^{-cn}\}\text{ in rows},\quad|\partial_Y^2z_*|\le C'.
\]
With $z=q+z_*(Y)$ and this $z_*$ the conclusions of \lref{ind:stepH} hold for the laws of Subsection~\ref{ss:sevsmooth} under \eqref{ind:tilt}, without a separate bound on the first three derivatives of $g$.
\end{lemma}
\begin{proof}
The critical point is the solution of \eqref{sev:OU} without $\Omega$ and $\Omega_b$. Divide the slot equation in factor $a$ by $b_a$. In the proof of \pref{ind:stat}(e), \eqref{ind:frc} adds at most $C'\widehat K M(g)/b$ to the force error and \eqref{ind:hes} adds $C'M(g)/b$ to the mixed derivative error. The inverse series of \eqref{sev:OU} is bounded as before, giving the stated estimates. Put $\Psi_1=\Psi+\Omega_b$. By the choice of $z_*$, $\partial_q\Psi_1(Y,z_*(Y)+q)=0$ at $q=0$ for every $Y$. So $\partial_q\partial_Y\Psi_1$ vanishes at $q=0$, as does $\partial_q\partial_Y^2\Psi_1$, and by (L3) both are at most $C[\rho]b|q|$ near the slot, with rows. The functions $\Omega_b$ have derivatives at most $C[\rho]$. The Hessian in $q$ is
\[
 b\{\operatorname{diag}(r_a)+\text{rows that are small}\}-F'' ,
\]
so \lref{ind:covar} applies with $c_A=\frac12$ and $C_A=2\mathcal R$. The moments of $q$ follow by integration by parts as in \lref{ind:stepH}.
\end{proof}

\begin{proposition}[Transport for several strengths]\label{sev:transport}
\pref{ind:transport} holds for $\widetilde G$, for the single run with strengths $(b_{a,k})_a$ at admissible levels and tilt $uF_k$, with $b_k=\min_ab_{a,k}$ in $\cN_k$, $\psi_{b_k}$, $\Lambda_k$ and in the remainder. For two admissible runs require the lesser input depth to be at least $i_0[\rho]$ and the two minimum strengths to be within a factor two. Use their minimum in all bounds and domains, the minus chart and the tilt $tF^++(1-t)F^-$. In both cases require the same input estimates and averages as in \pref{ind:transport}. The interpolated law has
\begin{equation}\label{sev:mix}
 b_a^t=tb_a^++(1-t)b_a^-,\qquad\mathsf C^a_t=\frac{tb_a^+\mathsf C^{a,+}+(1-t)b_a^-\mathsf C^{a,-}}{b_a^t},\qquad g_t=tg^++(1-t)g^-,
\end{equation}
with the pins $\prod_a(k_{b_a^+})^t(k_{b_a^-})^{1-t}$.
\end{proposition}
\begin{proof}
On the common images \eqref{sev:mix} has the law bounds as after \eqref{ind:tilt}, component by component. Each $\mathsf C^a_t$ is a convex combination, so $c(\mathsf C_t^a)=1$. The minimum over $a$ is concave, so $b^t\ge tb^++(1-t)b^-$, and $b_a^t\le\mathcal Rb^t$, since $b^{\pm}_a\le\mathcal Rb^{\pm}$.

\emph{Images.} Use \eqref{ind:Lgroup} with the norm of $\fg$ and one fixed reference string of free maps $P^a$ per component. Write $k$ for the lesser depth of the two inputs to a step. The Hessian at one is diagonal in the factors by \lref{sev:mixed}. Divide the stationary equation in factor $a$ by $b_a^t$. The quadratic pin then has the reference coefficient. The remaining Hessian differs from the reference in exponential rows by at most
\[
 C\theta^k+C'M(g_t)/b^t\le C\theta^k+C[\rho]/b^t
\]
by \lref{ind:free}(c) and the bound on $M$ in the proof of \pref{sev:run}. The inverse on the slots has bounded rows for both Hessians. Subtracting their equations gives the same order of error in the linear minimizer. In the common chart the extra classical term in the force at zero slots is $O(\theta^k\widehat K)$ up to the period error, by the framed Taylor estimate. This is the term $\eta\widehat K$ in \lref{sev:centre}, with $\eta\le C\theta^k$ by the comparison after \eqref{ind:tilt}. For one run $\eta=0$ at every depth. Take $i_0$ large enough to absorb its linear contribution in the choice of $\vartheta_1<1/3$ in \lref{ind:images}.

Telescope the derivatives in a group of $m$ steps, keeping the exponential rows as in \eqref{ind:Lgroup}. With $k$ now the least depth in the group the extra bound is $C[m,\rho,\lambda']\theta^{ck}+o_S$ for some $c>0$, allowing the loss from interpolation. For $M(g_t)/b^t$ the bound $C[\rho]/b^t$ contributes only to $o_S$ at fixed $S$. The least depths are distinct. Thus for two runs the additional factors in the product for \eqref{ind:mun} cost at most $\exp(C[m,\rho,\lambda']3^{2m}\sum_{k\ge i_0}\theta^{ck})$. For the chords use $\widehat K(Y_n)\le C K(Y_n)$ by \eqref{ind:stringK} at zero noise. The extra displacement of the centre in this group costs at most $C[m,\rho]\theta^k K(Y_n)+o_S$. It therefore adds the same kind of summable factor to the coefficient of $K(Y_n)$ in part (i) of \lref{ind:images}. This gives the stated gain for the images and their variations.

\emph{First term.} The norm \eqref{ind:norm} is taken over directions with components in all factors. So the bound $C\theta_S^2U$ holds for functions in which several factors occur, too. The term with $u'$ uses $Du_x(1)=0$ on a torus without twist, which holds for $\widetilde G$, since its algebra has no invariant vector except zero.

\emph{Covariances, agreement, remainder.} The bounds \eqref{ind:grads} are \lref{sev:centre}. By \eqref{ind:covbound} with $b$ the least strength each covariance has the factor $1/b$, and two derivatives of $H$ with respect to slots bring at most $C[\rho]b^{1/2}$ each. So the terms in \eqref{ind:fiveterms} are at most $C[S]b^{-1/2}U$. \eqref{ind:gainpsi} and the types of tori use $b_{k+1}\le b_k+C$ and $3\Lambda_{k+1}\le4\Lambda_k$, which hold for the minimum, and $b_j\le b_i-1$ for $S\ge S_0$ follows from \eqref{sev:grow}. The cut acts on all components at once. In parts \textup{(c)} and \textup{(d)} compare each tilt force separately as in \eqref{ind:far}. The two conditional means use (F) for their respective runs and the smooth forces use \lref{ind:forceS}. All strengths of the step are between the common minimum and $2\mathcal R$ times it. Thus the covariance and agreement estimates hold at that minimum.
\end{proof}

\begin{proof}[Proof of \textup{(D)} for $\widetilde G$]
The identity \eqref{ind:Frec} uses the exact formula for one step, and that on the event $\Theta$ no mask acts. The ball of a test is a ball in $\fg$, and it implies $|z^a_\nu|\le w$ for each $a$. So \eqref{ind:Frec} holds with $b_jS_j=\sum_ab_{a,j}\mathsf C_j^a+g_j$. \lref{ind:losses} uses (B), (F), \lref{ind:slotmoment} and \lref{ind:stepH}. The last one is \lref{sev:centre} here. In the proof of \lref{ind:slotmoment} the second derivative of $\Psi$ is at least $cb$ with the least strength $b$, and the centre $v^0$ is the one-step critical point of the whole smooth cost. If the pin ratios in the box are taken at the output, \eqref{sev:slow} changes the undivided gradient by at most $C$ per slot. The moment proof needs only this bound. By \eqref{ind:freeid} in each component and the Hessian comparison in Subsection~\ref{ss:sevbox}, the last centres of the longer strings differ from the one-step centre by at most $C[s,r_1](\rho^2+\rho(1+M(g_h))/b_h+e^{-cn})$. This fits the test tolerance since $M(g_h)\le C[\rho]$. In the sums over the ages use \eqref{sev:grow}.
\end{proof}

\begin{proof}[Proof of \tref{sev:main}]
(S) is \pref{sev:run}. It holds at all levels with $b_i\ge b_*$ and bounded ratios, independently of the other statements. The others are proved in the order of Subsection~\ref{ind:order}, by \pref{sev:charge}, Subsection~\ref{ss:sevbox} and this subsection.
\end{proof}

\begin{lemma}\label{sev:tworun}
For $\widetilde G$ \pref{ind:tworun} holds, with the maximum over $a$ of $|\log(b^+_{a,k}/b^-_{a,k})|$ for $\Delta_k$, and with the maximum of $|b_a^+(h)-b_a^-(h)|$ for $|b^+(h)-b^-(h)|$.
\end{lemma}
\begin{proof}
Compare the $\mathsf C^a$ and the coefficients $c_a$ for each $a$. What is new is $\|g_k\|_5\le C[\rho](1+\theta^kb_0)$ for coupled weights. With $m_h=\min_\pm b^{\pm}(0)+h$ one has $\theta^kb_0\le C[\rho]\theta_1^km_h$ at the level $k=J-h$. So the terms without $u$ in the last sum of the proof grow by at most $C[\rho]\theta_1^{N_1-h}$, and the double sum by
\[
 C[\rho]\sum_{t\le h}\sum_{k'\ge t}r_1^{k'-t}\,\theta_1^{N_1-k'}\,m_t^{-1}u_{k'} .
\]
The sum of these coefficients is at most $C[\rho]/B$, so it is absorbed in the same way.
\end{proof}

\subsection{The four propositions}

\begin{theorem}\label{sev:props}
Let $\widetilde G=\prod_aG_a$, $w\in\cA$ and $\mathcal R\ge1$, and consider admissible levels. Let $b_i=\min_ab_{a,i}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The kernels \eqref{sev:b} have the properties in \pref{prop:healed} with $b=\min_ab_a$, where a region that is rough in $X^a$ is replaced in the component $X^a$.
\item \pref{prop:exterior} holds as stated, with $d_p(X)^2=\sum_ad_p(X^a)^2$.
\item On fields with small chords in all components the density of $X_i$ is, up to a constant for each site, $\exp\{-\sum_ab_{a,i}\mathsf C_i^a-g_i+\sum_xu_{i,x}\}$. Here $\mathsf C_i^a$, $g_i$ are as in \tref{sev:main}, and $u_{i,x}$ is as in \pref{prop:smooth}. Each strength obeys \eqref{eq:clock} with $s_a$. For the product of Wilson's weights \eqref{eq:clock2} holds for each factor with the numbers of $G_a$.
\item \pref{prop:rows} holds as stated, where the band field is completed by a field with small chords in all components.
\end{enumerate}
If $\mathcal R=2\max_{a,c}s_a/s_c$ and the hypothesis of \pref{sev:ratio} holds, every level $i$ with $b_l\ge B[\mathcal M]$ for all $l\le i$ is admissible.
\end{theorem}
\begin{proof}
(i) is \lref{sev:geom}(i) and \lref{ind:repl} for each factor. (ii) follows from (X) and (P1), (iv) from (E) and (W), as in Section~\ref{sec:indP}. In the range $B\le b_i\le B(y)$ use the lower bound of the product kernel, and that the fields with $d_p(X^a)<y/\sqrt k$ for all $a$ have a positive Haar measure. (iii) is (D), \pref{sev:run} and \pref{sev:second}. The last claim is \pref{sev:ratio}.
\end{proof}

\section{Steps that change the strength}\label{sec:chain}

Matter changes the strength of the links by a bounded amount in each step. This section allows such changes in the chain of averages. $G$ is simple again, and the start is Wilson's action.

\subsection{Sides of either parity}\label{ss:parity}

The sides of the tori may be even or odd. We collect what the proof of
Theorems~\ref{ind:main} and~\ref{sev:main} uses about them. Take the cells about $3x$ in the torus of
sides $3N$. They partition it for every $N$. The trees, lifted coordinate
paths, Haar changes of variables and the sums over preimages in
\eqref{ind:freerec} and \eqref{ind:freeinv} are unchanged. The latter
formula is on the infinite lattice and restriction to a period groups
the frequencies in fibres of size $3^4$ per step. All cubes of bounded
radius in the charge, box and price proofs embed by increasing $n_*$.
For a box of (F), keep each circular direction with its own period and
reflect each interval. This gives the completion in the proof of
\pref{ind:forget} with the same bound $16n^4$ and the same twists between
circular directions. Layers are defined by integer distance from the
ends of intervals. Neither the layers nor the bands of \pref{ind:exch}
subdivide a circle. In the cut of Subsection~\ref{ind:cutsec} only the
cut directions acquire the period $4\mathsf r'$. The auxiliary torus
in \eqref{ind:refone} can still be even. These are all the period
constructions in the induction, including its initial step
\lref{ind:start}, which uses only the range of the action.

We spell out the agreement estimate \eqref{ind:ta} for different sides.
Agreement is that of Subsection~\ref{ind:cutsec}. For the two uncentred
means take the same tree choice and the same processes in the common
box, rotating the noises in the common frame. A signed permutation
of the axes carries the uniform choice of trees to itself. The
common box lifts cell by cell, with the same transitions in the
circular directions. If an odd side is exactly $2L+1$, use $L-1$
to avoid the end links. Such fixed losses cost constant factors.
Write $U=\|g\|_R$.
At distance $t\le 2L$ from a fine site over the centre, the two images
differ in $L^p$ by at most
\[
 C_p\rho\{e^{-c\sigma(L-t/3)}+\rho^{c}e^{-1.11\lambda(L-t/3)}\}
\]
by \pref{ind:stat}(d) and \lref{ind:chartS}. Fixed offsets enter the
constant. Directions already circular are common to the two boxes.
For large $L$, change the second image inside this fine box to the
first one. This is allowed if the maximum change is at most $c'\rho$,
by the margin in \lref{ind:chartS}(b). On the exceptional event use
$C\rho^2 U$ from \eqref{ind:tay2}. Its probability is at most
$C_p(1+L)^4(e^{-cp\sigma L/3}+\rho^{cp}e^{-1.11p\lambda L/3})$.
On the complement integrate the last derivative bound of
\eqref{ind:tay2} along the short link arcs. The sum with weight
$e^{-.7\lambda t}$ costs at most
\[
 C\rho^2U\{e^{-1.2\lambda L}+\rho^ce^{-1.1\lambda L}\}.
\]
Indeed $.7>1.11/3$ and $\lambda\ll\sigma$. The two fields now agree
within $2L$, so the remaining cost is
$\rho^2 A_\lambda(g)e^{-2\lambda L}$. Take $p$ large. Exactly the same
bounds hold for the two subtracted means, since the fields one on the
two untwisted tori agree within $L$. Thus the cost at large $L$,
including the $81$ sites and the two comparisons, is at most
$\epsilon_1 U$ in $A_\lambda$, for an arbitrarily small fixed $\epsilon_1$
by increasing the lower cutoff on $L$. At bounded $L$ use
\eqref{ind:tay2} on the images, including those of the fields one.
This gives $C_{\epsilon_1}M(g)+o(1)U$, where $o(1)$ tends to zero with
$\rho$ and $1/n_*$. Over the fixed $m$ steps use the one-step bounds
on $M,N_r$ in \pref{ind:transS} and take $\epsilon_1$ small after $m$.
This gives \eqref{ind:ta}, with the coefficient of $A_\lambda$ at most
$1/4$, also for these pairs. In applying the Taylor bound on a twisted
torus the field $\exp(\chi y)$ in the proof of \lref{ind:taylorS} is
taken on the untwisted torus with the same sides. Its agreement near
$x$ and the estimates along the path there suffice.

\subsection{The chain}\label{fw:chain}

Let $c_1,c_2,\dots$ be real numbers. Put $m_0(X)=e^{-\beta W(X)/2}$ and
\begin{equation}\label{fw:m}
 m_{l+1}(Y)=e^{-c_{l+1}W(Y)/2}\int m_l(X)\,\widehat k_{b_l}(Y\mid X)\,dX .
\end{equation}
It is a positive density of the links. For a system $\mathcal S$ let $m_j^{\mathcal S}(Y)$ be the integral of the same product over the free links below the level $j$, with every factor omitted that reads or produces an absent link.

\begin{proposition}\label{fw:mchain}
Let $d_0>0$ and $C_{\rm c}$ be given, let $\abs{c_l}\le C_{\rm c}$ and $b_0,\dots,b_j\ge B_*$, and suppose that $b_{l'}-b_l\ge d_0(l-l')-C_{\rm c}$ for $l'<l\le j$ and that the smooth action of $m_l$ has the coefficient $b_l$ for $l\le j$. Then all statements \textup{(S)} to \textup{(X)} of Subsection~\ref{ind:list} hold for $(m_l)$ at the levels up to $j$, for $B_*$ large in terms of $C_{\rm c}$ and $d_0$. Use $C\abs{\Lambda_l}e^{-cn}$ for the error in \textup{(S3)} at least side $n$. In \textup{(S5)} the first bound is replaced by
\begin{equation}\label{fw:mdrift}
 b_{l+1}=b_l+c_{l+1}-\delta_0+O(\theta^l+1/b_l),\qquad\delta_0=\frac{11C_G}{24\pi^2}\log3 .
\end{equation}
\end{proposition}
\begin{proof}
The factors $e^{-c_lW/2}$ split into terms that read single faces, are gauge invariant and symmetric, and each of them lies between $e^{-C}$ and $e^C$, with all derivatives of its logarithm bounded.

\emph{Smooth part.} If $\mathcal A_l=b_l\mathsf C_l+g_l$ is the action of $m_l$, one step gives $b_l\mathsf C_{l+1}+U_l$ with $U_l=J+\mathsf F$ as in \tref{ind:run}. The new action is
\[
 b_{l+1}\mathsf C_{l+1}+g_{l+1},\quad b_{l+1}=b_l+c(U_l)+c_{l+1},\quad g_{l+1}=U_l-c(U_l)\mathsf C_{l+1}+c_{l+1}\big(\tfrac12W-\mathsf C_{l+1}\big).
\]
The last term has coefficient zero and a norm at most $C$. So the recursion for the remainder in the proof of Theorem~\ref{ind:run} has one more bounded source, and $\norm{g_l}\le C[\rho]$ follows as there, with $g_0=0$. The classical parts $\mathsf C_l$ are the same. The value of $c(U_l)$ is that of Lemma~\ref{ind:drift} and (\ref{ind:runb}). This is \eqref{fw:mdrift}.

For (S3) the Taylor estimate of Lemma \ref{ind:taylorS} gives
\[
 |g_{l,x}(Y)-g_{l,x}(1)|\le C[\rho](\varkappa_x^2+e^{-cn}),
 \qquad \varkappa_x=\sup_p e^{-\nu d(x,p)/1000}|\log Y_p|.
\]
Indeed the quadratic term sums the exponential Hessian against link logarithms bounded by $C(1+d)e^{\nu d/1000}\varkappa_x$. Bounding the squared supremum by the sum gives $\sum_x\varkappa_x^2\le CW(Y)$. Divide by $b_l$ and absorb this term in the two classical bounds. The remaining sum has $\abs{\Lambda_l}$ terms. On the auxiliary cubes this is $n^4$.

\emph{Derivatives of the density.}
 The derivative of $\log m_h$ in a link is the conditional mean of that of the last kernel plus a bounded number. So it is at most $Cb_h$, which is what Lemma~\ref{ind:lapl} and Section~\ref{sec:indH} use.

\emph{Histories of bounded depth.} In Lemma~\ref{ind:lapl} the integrand gets a factor $e^{O(1)}$ for each site of a bounded set. This is smaller than the error $e^{C\log b}$ that is allowed there. So (Q), (C), (B), (P) and (X) follow as in Sections~\ref{sec:indC} to~\ref{sec:indG}. In (Q) the last factor adds $c_j\{W(X)-W(Z)\}/(2b_j)$, which is at most $CS^4/b_j\le\eta/4$.

\emph{Forgetting and exchange.} In the proof of (F) the Hessian gets a bounded term with finite range, which is small against $b$. In the recursion for (E) each level contributes the sum of $\pm\frac12c_lW(Y_a)$ over the four states $a$. A face that is read in the band near the core has the same value for $Y_a$ and for its reference. Every other face moves whole from one factor to another. So the sum is zero, by the argument that is used there at level zero. The exchange of sources and targets in the proof of Proposition~\ref{ind:exch} is not changed, since the law of the older field given the younger one contains $e^{-c_{l-1}W/2}$ as part of its density, and its gradient is bounded.

\emph{The sums over the levels} use that the strength grows with the age at least linearly. This is the assumption with $d_0$, in place of (S5). \emph{The density} (D). The rough part is $F_l=\log m_l+\mathcal A_l$. The last factor cancels in it. So its recursion, (\ref{ind:Frec}), is the same.
\end{proof}

\part{Links with matter}
\section{Links with matter}\label{S:setting}\label{qk:S:setting}

\subsection{The colours}\label{qk:S:matter}

Let $G$ be compact, connected, simply connected and simple. Fix $\pi$ and the
form on $\fg$ of Section~\ref{ss:lattice}. The matter is one Majorana field
in a finite dimensional real orthogonal representation $R$ of $G$ on $K$
without nonzero fixed vectors. Write $dR$ for its Lie algebra action and
$\hv$ for the dual Coxeter number. For a single real isotypic part $K$
is a sum of copies of one real irreducible representation. In general write
$K=\bigoplus_\alpha K_\alpha$ for its real isotypic decomposition and
$1_\alpha$ for the projections.

Write
\[
 \KC=K\otimes\C=V_1\oplus\dots\oplus V_n,\qquad d_j=\dim V_j ,
\]
with irreducible $V_j$. The $V_j$ are the \emph{pieces}, and $n\ge1$ is their number. An irreducible real representation of complex type gives two pieces $V,\overline V$, one of quaternionic type gives two equivalent pieces, and one of real type gives one piece.

Let $\mathfrak{su}(2)\subset\mathfrak g$ belong to a long root. The \emph{index} $I_j>0$ of $V_j$ is defined by
\begin{equation}\label{qk:e:index}
 \tr_{V_j}(XY)=I_j\,\tr_{\C^2}(XY)\qquad(X,Y\in\mathfrak{su}(2)),
\end{equation}
and $T_K=\frac12\sum_jI_j$. The adjoint representation has the index $2\hv$.

\begin{lemma}\label{qk:L:integer}
$T_K$ is an integer. For invariant forms on $\mathfrak g$ one has $\hv\Tr_{\KC}(dR(X)dR(Y))=T_K\Tr_{\fg}(\ad X\ad Y)$.
\end{lemma}
\begin{proof}
Restrict $\KC$ to the long-root $\SU(2)$. The representation of dimension $m+1$ has the index $\frac16m(m+1)(m+2)$. For $m=2k$ this is $4(1^2+\dots+k^2)$, which is even. For odd $m$ the representation is quaternionic, and it occurs an even number of times in the complexification of a real representation. So $\sum_jI_j$ is even. Both forms in the second claim are invariant, so they are proportional. On the long-root $\mathfrak{su}(2)$ their quotient is $T_K/\hv$.
\end{proof}

Throughout we assume
\begin{equation}\label{qk:e:window}
 2\le T_K<\tfrac{11}2\,\hv .
\end{equation}

For $\abs T=1$ put
\begin{equation}\label{qk:e:speeds}
\begin{gathered}
 C_G=-\Tr\big((\ad T)^2\big),\qquad C_K=-\Tr_{\KC}\big(dR(T)^2\big),\qquad C_K/C_G=T_K/\hv,\\
 \delta_0=\frac{11C_G\log3}{24\pi^2},\qquad
 \delta_K=\frac{(11C_G-2C_K)\log3}{24\pi^2}>0,\qquad C_T=2+10/\delta_K .
\end{gathered}
\end{equation}
Both traces are independent of $T$. The upper bound on $T_K$ gives the sign of
the drift. The lower bound is used for the phase in the mass estimate.
With the unnormalized trace in the squared chord, $W$ and the form on
$\fg$ would be multiplied by $d_\pi$. The same law would have strength
$\beta/d_\pi$ and the trace constants and drifts would be divided by $d_\pi$.

\begin{lemma}\label{mat:poly}
The entries of $R$ are polynomials in the entries of $\pi$. They give an orthogonal
representation on the complexification $G_\C$, the Zariski closure of $\pi(G)$.
\end{lemma}
\begin{proof}
$\det\pi=1$ by connectedness and simplicity. Thus the conjugate entries on
$G$ are cofactors. The algebra of coefficients of tensor products of $\pi$ and
its conjugate separates points, contains constants and is closed under conjugation.
It is dense by the Stone-Weierstrass theorem. The coefficients of any
irreducible representation absent from all these products would be orthogonal
to the algebra by Schur orthogonality. Thus all occur. Linear combinations
give the polynomials. The identity $\det R=1$ follows from connectedness. The product and transpose identities extend by Zariski
density, in each argument separately for the product.
\end{proof}

In analytic variations of transports and in the power series of the small field
charts we multiply a link by $\exp Z$, $Z\in\fg_\C$ near zero. This lies in
$G_\C$ by analytic continuation from $\fg$. All complex link products are
taken in this group. At real links $\norm{R(g)-1}\le C\abs{1-g}$ by compactness
and faithfulness of $\pi$. Derivatives of a transport of length $l$ of fixed
order $k$ are bounded by $C_k(1+l)^k$ by the product rule.

\paragraph{Symmetries of the colours.}
We fix bases of the multiplicity spaces and one automorphism.

\begin{lemma}\label{qk:L:chevalley}
There are a decomposition of $\KC$ into irreducible pieces, an automorphism $\sigma$ of $G$ that inverts a maximal torus, and a real orthogonal map $B$ of $K$ with $B\,R(g)B^{-1}=R(\sigma g)$ for the action $R$ of $G$ on $K$, such that $v\mapsto\overline{Bv}$ maps each piece onto itself.
\end{lemma}
\begin{proof}
Take the Chevalley involution $\sigma$, with $\sigma^2=1$. On the simple generators of the complex Lie algebra it sends $H_i,E_i,F_i$ to $-H_i,-F_i,-E_i$. It preserves the defining relations and the compact real form. It integrates since $G$ is simply connected. Then $R_\tau\circ\sigma\cong\overline{R_\tau}$ for each irreducible $R_\tau$, by the weights. Write $\KC=\bigoplus_\tau V_\tau\otimes M_\tau$ over the classes $\tau$. Complex conjugation $c$ maps $V_\tau\otimes M_\tau$ onto $V_{\bar\tau}\otimes M_{\bar\tau}$.

If $\tau$ is not self-conjugate, choose a unitary $b:V_\tau\to V_{\bar\tau}$ that intertwines $R_\tau\circ\sigma^{-1}$ with $R_{\bar\tau}$, a basis $e_k$ of $M_\tau$, the basis $\overline{e_k}$ of $M_{\bar\tau}$, and put $B(v\otimes e_k)=bv\otimes\overline{e_k}$. On $V_{\bar\tau}\otimes M_{\bar\tau}$ let $B=cBc$. If $\tau$ is of real type, then $V_\tau=R\otimes\C$ and $M_\tau=\C^m$ with the real structures of both factors, the intertwiner $b$ can be taken real, and $B=b\otimes1$. If $\tau$ is quaternionic, then $c=j_V\otimes j_M$ with antilinear $j_V$, $j_M$ of square $-1$, $M_\tau=\C^{2m}$ and $j_Me_k=e_{m+k}$, $j_Me_{m+k}=-e_k$. The map $j_Vbj_V^{-1}$ is another unitary intertwiner, so it is a phase times $b$, and after multiplication of $b$ with a phase it is $b$. Let $B=b\otimes m_\tau$ with the linear map $m_\tau e_k=e_{m+k}$, $m_\tau e_{m+k}=-e_k$, which commutes with $j_M$. In all cases $cB=Bc$, so $B$ is real. In all cases $cB$ acts on the multiplicity spaces by an antilinear map that preserves each line $\C e_k$. The pieces are $V_\tau\otimes e_k$.
\end{proof}

From now on the $V_j$ are these pieces.

\subsection{The lattice law}\label{S:lattice}\label{qk:S:lattice}

\paragraph{Links.}
Let $\Lambda=\prod_{\mu=1}^4\Z/n_\mu\Z$. The links $X$ have Wilson's weight $e^{-\beta W(X)/2}$ of Section~\ref{ss:lattice}, and the torus is untwisted.

\paragraph{Matter.}
At each site put $4\dim K$ anticommuting variables $\lambda$, with one spin index and one index in $K$. Let $\gamma_\mu$ be hermitian with $\{\gamma_\mu,\gamma_\nu\}=2\delta_{\mu\nu}$, $\gamma_5=\gamma_1\gamma_2\gamma_3\gamma_4$, and $C$ a unitary antisymmetric matrix of charge conjugation, $\gamma_\mu^{\mathsf T}=-C\gamma_\mu C^{-1}$. Let $T_\mu$ be the shift by one site with transport $R(X)$ along the links, and with the sign $-1$ across the seam in direction $\mu$ if the field is \emph{antiperiodic} in this direction. Wilson's operator is
\[
 D_{\rm W}=\sum_\mu\Big(1-\tfrac12(T_\mu+T_\mu^*)+\tfrac12\gamma_\mu(T_\mu-T_\mu^*)\Big).
\]
For Neuberger's overlap operator~\cite{Neuberger}
put $D=1+\gamma_5\sgn(\gamma_5(D_{\rm W}-1))$, with $\sgn(0)=1$. Then
\begin{equation}\label{e:GW}\matlabel{\label{qk:e:GW}}
 \{\gamma_5,D\}=D\gamma_5D,\qquad D^{\mathsf T}=CDC^{-1},\qquad D^\dagger=\gamma_5D\gamma_5 .
\end{equation}
The first relation is due to Ginsparg and Wilson~\cite{GW}. The middle one uses the
reality of $R$. Both follow in Section~\ref{S:proof-chiral}.
The matter has the weight $e^{-\frac12\lambda^{\mathsf T}CD\lambda}$, integrated with the normalization $\int e^{-\frac12\lambda^{\mathsf T}C\lambda}d\lambda=1$. The integral is $\Pf(CD)/\Pf(C)$.

\paragraph{The filled copy.}
The operator $D$ reads $\Phi_\omega X$. Fix $q_0\in3^{\mathbb N}$ large and
$0<\delta_{\rm f}\le q_0^{-2}$ small after $G,\pi,K$ as in Theorem~\ref{IX:T}.
Take periods divisible by $q_0$. Use the cubical mesh of side $q_0$ with
origin zero. Keep every unit link on its edges. Keep also every closed
four-cell with all chords at most $\delta_{\rm f}$, including its boundary.
Fill the remaining cells in order of increasing dimension from two to four,
using the boundary values already assigned.

Here are details for sides in $[q_0,2q_0]$, which will also serve for the
auxiliary fillings. In each kept cell a coordinate tree gauge gives links
within $C/q_0$ of one by commuting paths across at most $Cq_0$ faces.
On an edge all links can be made one. These are the induction bounds
\eqref{eq:fil-ind} with a fixed constant in place of $\epsilon_D$.
For the next cell use steps (i) to (iii) of Lemma~\ref{lem:fil-mesh}
with the same convention, also when all its edge products are one.
The resulting cell admits such a gauge and has chords at most $C/q_0^2$.
This construction reads only its boundary. The allowed links and gauges
form nonempty compact fibres with closed graph. Successively intersect with
the first closed ball in a finite cover of radius $2^{-l}$ meeting the
current fibre, $l=1,2,\ldots$. Compact projection makes each test Borel
and the nested intersections select one point.

Before this choice apply independent Haar gauges at the sites of the cell,
a uniform choice of coordinate frame and a uniform choice of $1,\sigma$.
Undo them afterwards. These choices, independent between cells, constitute
$\omega$. Their law gives covariance under gauge transformations, mesh
symmetries and $\sigma$. Indeed $\sigma g$ is conjugate to $g^{-1}$, so
$\sigma$ preserves the chord and the cell bounds. The gauge action reads $X$.
The partition function is
\begin{equation}\label{e:Z}\matlabel{\label{qk:e:Z}}
 Z_\beta(\Lambda)=\int e^{-\beta W(X)/2}\;\E_\omega\frac{\Pf(CD(\Phi_\omega X))}{\Pf(C)}\;dX .
\end{equation}
Write $P_0$ for the density before the Berezin integral, including the mean
over $\omega$.

\paragraph{Averaging.}
Fix blocks of side three. One averaging step sends a density $P(X,\lambda)$ on a lattice with sides $3n_\mu$ to
\begin{equation}\label{e:step}
 P'(Y,\eta)=\int P(X,\lambda)\,\widehat k_b(Y\mid X)\,\E_\tau\mathcal K(\eta\mid X,\tau,\lambda)\,d\lambda\,dX
\end{equation}
on the lattice with sides $n_\mu$. Use \eqref{ind:khat} at the current
strength $b$. In \eqref{ind:branch} include with every pair $(X_a,U_a)$
its image under $\sigma$, with multiplicities. The tree gauge uses
only link products and inverses. Also
$\abs{\sigma g-\sigma h}=\abs{1-\sigma(g^{-1}h)}=\abs{g-h}$.
Thus all tests and pin costs are unchanged and the branches are
permuted by $\sigma$, with the Haar variable $g$ replaced by $\sigma g$. The estimates of
Section~\ref{sec:indB} hold with this finite net. The matter kernel
\eqref{CH:K} uses one transport per site and independent draws $\tau$.
Both kernels have integral one in their output. Denote the successive
densities by $P_j$.

\subsection{Tori and places}\label{S:tori-def}

Let $\Lambda_j$ be the lattice of level $j$, with spacing $3^j$ in original
units or $u_j=3^j/\ell$ in units of a length $\ell$. All four signs are
antiperiodic unless other signs are specified. Transform the seams and
the mesh along with the lattice. A place is rough if some incident face
has chord greater than $v_0\le\delta_{\rm f}$. Otherwise it is quiet.
A quiet field has only quiet places.

\subsection{Free fields}\label{S:lists}\label{S:spinors}\label{qk:S:free}

Put $P_L=(1-\gamma_5)/2$, $P_R=(1+\gamma_5)/2$.
Let $\Pi_k$ be the orthogonal projection on $V_k$.
The fields $\chi_k=P_L\Pi_k\lambda$ and
$\bar\chi_k=P_R\overline{\Pi_k}\lambda$ have opposite charges in coordinate $k$.
Write $\lambda_\pm=(1\pm\gamma_5)\lambda/2$.
The weights are $\frac32$ for $\chi_j$, $\bar\chi_j$, $2$ for the two halves $F^\pm$ of the curvature, and $1$ for a derivative. $\cV_d^{\Free}$ is the space of $G$-invariant polynomials of weight at most $d$ in these letters and their derivatives at one point, modulo the free equations. It has finite dimension and contains $1$. Elements are Wick ordered, and $\Free(\cdots)$ denotes the words of the free theory on $\R^4$ with the propagators
\begin{equation}\label{qk:e:prop}
 \Free(\chi_j(x)\bar\chi_j(0))=\frac{P_L\,\gamma\!\cdot\!x}{2\pi^2\abs x^4}\otimes1_{V_j}
\end{equation}
with the second spin index lowered by $C$, and the free curvature in $\fg$, with covariance obtained by applying the curl at both ends of $(-\Delta)^{-1}$ on one-forms. The \emph{charge} of a monomial is the vector $q\in\Z^n$ whose entry $q_j$ is the number of $\chi_j$ minus the number of $\bar\chi_j$.

Two groups act on $\cV_d^{\Free}$.
\begin{itemize}[nosep]
\item $\Spin(4)$, and in it the finite group $\mathsf B$ of the lifts of signed permutations of the axes with determinant one.
\item The torus of phases $\chi_j\mapsto e^{i\theta_j}\chi_j$, $\bar\chi_j\mapsto e^{-i\theta_j}\bar\chi_j$, and in it
\begin{equation}\label{qk:e:T0}
 \mathbb T_0=\Big\{\theta\in(\R/2\pi\Z)^n:\ \sum_jI_j\theta_j\in2\pi\Z\Big\}.
\end{equation}
$\mathbb T_0$ contains the rotation by the common angle $\pi/T_K$.
\end{itemize}

\section{The theory on tori}\label{S:tori}

\subsection{One averaging step}

Write $D_j^0(Y)=[D_j^0]_Y$ for the free kernel with the transports of $Y$
as in Section~\ref{fw:rule}. For an exterior polynomial $F$ with
coefficients $F_I$ in ordered monomials, put
\[
 \norm F=\sup_a\sum_{I\ni a}\kappa_{\rm p}^{\abs I}
             e^{\nu_{\rm p}\operatorname{diam} I}\abs{F_I}.
\]
Here $a$ runs over the generators and $I$ over finite sets of generators
on the torus. Use the diameter of their sites. This is the incident norm.
For a pair use the norm of $\lambda^{\mathsf T}CD\lambda/2$.
Take $\kappa_{\rm p}=\kappa/2$ with the large radius of \eqref{fw:core}
and $\nu_{\rm p}>0$ sufficiently small as in Section~\ref{fr:first}.
Use $\gamma<\nu_{\rm p}/16$ in the error estimates.

\begin{proposition}[Flow]\label{P:flow}
Assume \eqref{qk:e:window}. First let $K$ have one real isotypic part.
Use \eqref{e:step} with the transports of Section~\ref{fw:rule}.
There are constants in the order \eqref{fw:order}, $M<\infty$,
$\gamma>0$, $0<\theta<1$ and strengths $b_l$, $b_0=\beta$,
and factors $z_l$ common to all tori and signs at given $\beta$.
Suppose $b_l\ge B_*$ for $0\le l\le j$, the least side $n_j$ of
$\Lambda_j$ is at least $n_*$ and $\abs{\Lambda_j}\le e^{C_T b_j}$.
The initial sides are multiples of $q_0$ and of $3^j$. The mesh has
origin zero. Either parity is allowed. The signs are arbitrary in
\textup{(i)} to \textup{(iii)}.
\begin{enumerate}[label=(\roman*),nosep]
\item At quiet $Y$
\[
 P_j(Y,\lambda)=p_j(Y)\exp\Big(-\tfrac12\lambda^{\mathsf T}CD_j(Y)\lambda
                                    -V_j(Y,\lambda)\Big)
\]
with $p_j(Y)>0$. If all face chords are at most $v\le v_0$, then
$\norm{D_j(Y)-D_j^0(Y)}\le M/b_j+Mv^{99/100}$.
The even polynomial $V_j$ has at least four legs in each term and
$\norm{V_j}\le M/b_j$.
\item At trivial links sum the row of $D_j-D_j^0$ at the mesh origin over
displacements shorter than $n_j/4$, undoing seam signs. The sum is a
scalar $m_j$, the mass. With $V_{j,n}$ the part of $V_j(1,\cdot)$
of degree $n$,
\[
 \abs{m_j}\le M\sum_{n\ge4}\norm{V_{j,n}}+
                     M e^{-\gamma n_j}/b_j\le C/b_j .
\]
\item For $0\le l<j$,
\[
 b_{l+1}=b_l-\delta_K+O(\theta^l+1/b_l),\qquad
 \delta_K=\frac{(11C_G-2C_K)\log3}{24\pi^2}>0 .
\]
\item Assume at least one antiperiodic direction or the adjoint action
on $\fg$. Take $\abs{\Lambda_j}\le N$ and $b_j\ge B_*(N)$.
The joint integral is positive. For each set $A$ of places of level
$l\le j$ the integral restricted to fields rough at all places of $A$,
divided by the whole integral, is at most $C(N)e^{-\gamma b_l\abs A}$.
\end{enumerate}
For several real isotypic parts take one factor $z_{l,\alpha}$ and
one mass $m_{j,\alpha}$ on each part. In \textup{(ii)} take the
maximum of the absolute masses, with the full norm on the right.
The comparison density $m_j(Y)$ of \eqref{fw:m} is distinguished
by its link argument. The assertions with insertions are \textup{(v)} to \textup{(xi)}
of Theorem~\ref{mat:insertions}.
\end{proposition}

\subsection{Inserted fields}

\paragraph{Full marks.}
Use the test $v_{\rm a}\le v_0$ and the prices of
Section~\ref{ct:prices}. They may differ from those of
clause~\ref{fw:l-price} of Theorem~\ref{fw:main}. At level $j$ an auxiliary
local filling $Y\mapsto Y^\natural$ gives a quiet field that
agrees with $Y$ away from places failing the test. It is covariant
in law under gauge transformations and lattice symmetries with the
mesh carried along. For $G=\SU(2)$ no rule without draws has
these properties by Proposition~\ref{mk:centre}. Use common draws
in all factors of a product. Average the complete density with its
insertions over these draws before the next step. Use blocks of
sides between $L$ and $3L$, $L=\lceil C_L\log b_j\rceil$, taking
the whole period on a shorter axis. A cluster is a component of
the blocks containing places failing the test, joining blocks
at distance at most $2L$.

For a nonempty list $A$ of labelled places, $t_A(U)$ is $L$ times
the minimum number of edges of a block tree joining $U$ to the
blocks of $A$, with the blocks of $A$ identified. Without places
take the ordinary tree length. Use the conventions on reads,
collars and witnesses of Section~\ref{mk:sec}. Put $t=t_A$.
For quiet $Y$ put
\[
 \mathsf x_x=\sqrt{b_j}\,\sup_pe^{-\mu_1\abs{p-x}}\abs{1-Y_p},\qquad \mathsf X_A=\prod_{x\in A}(1+\mathsf x_x)^{\mathsf g_x},\qquad \mathsf r_A=\mathsf r_0+\lambda_0\log\big(2+\max_{x\in A}\mathsf x_x\big).
\]
Here $p$ runs over all plaquettes.
A \emph{full mark} at $A$ is a pair $\mathbf G=(G,B)$ of definite
parity. Its \emph{multiplier} $G(Y,\lambda)$ is gauge invariant at
quiet $Y$. Its \emph{rough part} consists of gauge invariant functions
$B_S(Y,\lambda)$ reading in the collar of $S$. They may read the auxiliary
draws of the filling, and then a gauge transformation acts on the draws
too. The support $S$ contains
the blocks of $A$ and carries at least one cluster. The exponents
$\mathsf g_x\ge\mathsf d+2$ add at a common place. Set
$\mathsf r_0=A_0\log r$. Write $\abs\cdot_\kappa$ for the sum of
absolute coefficients with a factor $\kappa$ per leg.

Use measurable presentations. Let $[G]$ be the infimum of the bounds
$M$ for presentations $G=G_0+\sum_UG_U$ by gauge invariant terms.
The core $G_0$ reads within $aL$ of the places, with $a$ fixed.
The sum runs over labelled block sets $U$ with $t(U)>0$.
Each $G_U$ reads in the core range and the collar of $U$.
Require for all quiet $Y,Y'$ and $R\ge0$, in matching frames,
\begin{equation}\label{e:mark-quiet}
\begin{gathered}
 \abs{G_0(Y)}_\kappa\le M\,\mathsf X_A,\qquad \sum_Ue^{2wt(U)}\sup_Y\frac{\abs{G_U(Y)}_\kappa}{\mathsf X_A}\le b_j^{-7}M,\\
 \abs{(1-\mathsf P_R)G_0(Y)}_\kappa\le2M\,\mathsf X_Ae^{-w(R-\mathsf r_A)_+},\qquad \abs{G_0(Y)-G_0(Y')}_\kappa\le2M\,\mathsf X_Ae^{-w(R-\mathsf r_A)_+} .
\end{gathered}
\end{equation}
Here $\mathsf P_R$ removes the terms with a leg at a distance larger than $R$ from $A$. In the last bound $Y=Y'$ within the distance $R$ of $A$, and $\mathsf X_A$, $\mathsf r_A$ are the larger of the two values. $[\![B]\!]$ is the least $M$ such that for each set $\mathcal Z$ of clusters, with $\mathsf n$ blocks,
\begin{equation}\label{e:mark-rough}
 \sum_{S}e^{2wt(S)}\sup_Y\frac{\abs{B_S(Y)}_\kappa}{\prod_{Z\in\mathcal Z}g_Z(Y)}\le M\,e^{\mathsf n\log^5b_j} ,
\end{equation}
where $S$ runs over the supports with exact cluster list $\mathcal Z$,
and $g_Z\ge0$ are the prices in \textup{(v)}. Take the suprema
over the indicated fields and common draws, with the specified
clusters in \eqref{e:mark-rough}. A term at zero price must vanish.
The norm is
\begin{equation}\label{e:mark-norm}
 \norm{\mathbf G}=\max\big([G],\,r^{-\mathsf d-1}[\![B]\!]\big).
\end{equation}
Here $w>0$ is a small rate, $\mathsf d$ is the largest cap in use, $(\mathsf g_x)$ is the \emph{growth}, and $r=3^s$ is the ratio of a \emph{packet} of $s$ averaging steps. A join of marks and a change of the periods may each raise the growth by a fixed small amount $\eta$ per place. An upper bound for all growths is fixed in advance. A \emph{star} $\mathbf G_1\star\dots\star\mathbf G_m$ is the simultaneous insertion of marks. In \eqref{e:fl-density} below each mark either multiplies by $G_i(Y^\natural,\lambda)$ or replaces one factor $B^0_S$ by $B_{i,S}$, different marks different factors, and all choices are added, with the signs of the order. We write $P_j[\mathbf G_1\star\dots\star\mathbf G_m]$ for the density with this insertion. Its \emph{cost} is $\prod\norm{\mathbf G_i}$. For a sum of stars the cost is the sum. A packet maps $P_j[\mathbf F]$ to $P_{j+s}[\mathcal T\mathbf F]$. So $\mathcal T1=1$.

\paragraph{Rows.}
Let $\mu_j$ be the free law on the infinite lattice at level $j$
of Section~\ref{mk:rows}. The potential $\mathsf a$ is taken modulo
gradients. The spin covariance is $(D_j^0)^{-1}C^{-1}$ separately
on each real orthonormal colour. Take an integral cap $d\ge3$ for
even marks and half a positive odd integer for odd marks. Use the parity of
the mark in $\mathsf E_d$ and $\cV_d^{\Free}$. All invariants of
letters are under $G$ alone. Curvature, the potential and its sources
take values in $\fg$. The odd letters and their sources take values in the spin
space tensored with $\KC$. Products are symmetric in even letters
and exterior in odd letters.

Let $\mathsf E_d$ consist of invariant polynomials through weight $d$
in the independent jets at $x$ of the curl and spinor of polynomial
backgrounds $(\mathsf a',\psi)$ solving the free lattice equations
with sources. The spinor source is constant of weight $5/2$.
The link source $J_\mu(z)=\alpha_\mu+\beta_\mu z_\mu$ at bond
midpoints has $\sum_\mu\beta_\mu=0$, with constants and slopes
of weights $3$ and $4$. Use the coordinates of Section~\ref{mk:rows}.
Restriction to zero sources maps onto $\cV_d^{\Free}$ by identification
of the independent jets. Its kernel $\mathsf I_d$ is the invariant
part of the source ideal. Fix a splitting
$\mathsf E_d=\cV_d^{\Free}\oplus\mathsf I_d$ equivariant under
lattice symmetries fixing $x$. The \emph{row} at $x$ is
\begin{equation}\label{e:mark-row}
 \mathsf c_j(\mathbf G)=\Big[\int G\big(e^{b_j^{-1/2}(\mathsf a'+\mathsf a)},\psi+\lambda\big)\,d\mu_j(\mathsf a,\lambda)\Big]_{\le d}\in\mathsf E_d ,
\end{equation}
the part of weight at most $d$. The sum of the random field and the background is cut off as in Section~\ref{mk:rows}, at a distance from $x$ that grows with $b_j$. For a star one cut is made for all its factors together, and this cut is used in $\mathsf L_j$ below.

\begin{theorem}[Inserted fields]\label{mat:insertions}
Use the density parameters of Proposition~\ref{P:flow}.
Fix the number $m\ge1$ of places allowed, caps, bounds on the growth,
$0<\eps<1/10$, $0<c_1\le1/(8m)$ and $0<\eta<\eps/(100m)$.
Choose the remaining mark constants as in Section~\ref{mk:sec}.
There are $\omega,\gamma'>0$ and $C$ such that for each sufficiently
large $r=3^s$ there are $C_r$, $B_*(r)$ and $n_*(r)$ with the
following properties. Take admissible levels and periods as in
Theorem~\ref{fw:main} at both ends of the packet, all signs,
$b_{j+s}\ge B_*(r)$, $n_{j+s}\ge n_*(r)$.
All constants are uniform in the level, torus, signs, positions and
starting strength. The errors $\tau_j$ tend to zero as $b_j,n_j$
tend to infinity at fixed $r$.
\begin{enumerate}[label=(\roman*),nosep,start=5]
\item \emph{(All fields.)} Let $P_j^\natural(Y,\lambda)$ be the right side of (i) at $Y^\natural$. Then
\begin{equation}\label{e:fl-density}
 P_j(Y,\lambda)=P_j^\natural(Y,\lambda)\sum_{\Gamma}\prod_{S\in\Gamma}B^0_S(Y,\lambda) .
\end{equation}
Here $\Gamma$ runs over partitions of the cluster list of $Y$
into nonempty parts with one member $S$ for each part. Each member
has the exact tag of its part. Compatibility means disjoint tags.
The sum includes all support labels of the members. The identity holds
for each choice of the auxiliary draws.
There are prices $g_Z\ge0$ for which $B^0$ satisfies \eqref{e:mark-rough} with $M=1$. The normalized positive comparison integral with the product of these prices obeys the bound of Lemma~\ref{mk:cut}(a) at prescribed places.
\item \emph{(One mark.)} For a mark at any set $A$ of at most $m$ places there is a number $k(\mathbf G)$, zero if $\mathbf G$ is odd, with $\abs{k(\mathbf G)}\le C\norm{\mathbf G}$ and $\norm{\mathcal T\mathbf G-k(\mathbf G)}\le Cr^{-3+\eps}\norm{\mathbf G}$.
\item \emph{(One row.)} $\mathsf c_j(1)=1$ in even parity. For each cap and each position of the place in its next cell there are sections $\mathsf S_j$, $\mathsf c_j\mathsf S_j=1$, and $\abs{\mathsf c_j(\mathbf G)}\le r^\eps\norm{\mathbf G}$, $\norm{\mathsf S_j}\le r^\eps$. Call a place \emph{good} if its distance from the faces of its cell in the next packet is at least $c_1r$. For marks at a good place
\begin{equation}\label{e:fl-row}
\begin{gathered}
 \abs{\mathsf c_{j+s}(\mathcal T\mathbf G)-(1+N_j)r^{-w}\mathsf c_j(\mathbf G)}\le\tau_j\norm{\mathbf G},\\
 \norm{\mathcal T\mathbf G-\mathsf S_{j+s}\mathsf c_{j+s}(\mathcal T\mathbf G)}\le r^{-d-1+\eps}\norm{\mathbf G} .
\end{gathered}
\end{equation}
$r^{-w}$ acts on the part of weight $w$. $N_j$ raises the weight, maps $\mathsf I_d$ to itself, and $\norm{N_j}\le r^\eps$.
\item \emph{(Joins.)} For marks $\mathbf G_i$ at sets $A_i$ with at most $m$ places together
\begin{equation}\label{e:fl-join}
 \mathcal T(\mathbf G_1\star\dots\star\mathbf G_q)=\sum_\pi\mathop{\star}_{I\in\pi}\mathbf N_I,\qquad \norm{\mathbf N_I}\le C_re^{-2\omega T_I}\prod_{i\in I}\norm{\mathbf G_i-k_i}\quad(\abs I\ge2),
\end{equation}
where $\pi$ runs over the partitions, $\mathbf N_{\{i\}}=\mathcal T\mathbf G_i$, the $k_i$ are arbitrary numbers, zero for odd marks, and $T_I$ is the length, in units of the output lattice, of the shortest tree that joins the sets $A_i$, $i\in I$, each taken as one point.
\item \emph{(Old rough parts.)} Consider a star of marks at one common place in which at least one mark has the multiplier zero. In $\mathcal T$ of it, alone or inside a larger star, the terms in which it does not join another mark have a cost of at most $C_re^{-\gamma'b_j}$ times the cost of the star.
\item \emph{(Two tori.)} Let two tori have a common lift of a ball of radius $n\ge n_*(r)$ about the places of a star, and let $T_I\le n/8$. Match the grids, the meshes, the draws and the seams on the common chart, and let $\mathsf J_n$ be the restriction of marks from one torus to the other of Lemma~\ref{mk:period}, at the output for $\mathsf J_n$ and at the input for $\mathsf J_{rn}$. The commutator \eqref{mk:comm} of the packet map with these restrictions has norm at most $C_re^{-\omega n}$ times the product of the norms. This includes the images of single marks, the $\mathbf N_I$, their rows and the rough parts. The rate $\omega$ is the same for all $b_j\ge B_*(r)$. This holds for the sum of multiplier and rough part, in the norm \eqref{e:mark-norm}.
\item \emph{(Free comparison.)} Let $\mathsf L_j(\mathbf G_1\star\dots\star\mathbf G_q)=\int\prod G_i\,d\mu_j$ with the common cut of Section~\ref{mk:rows}. Then $\abs{\mathsf L_j}$ is at most $C$ times the cost, and for stars of diameter at most $n$
\[
 \abs{\mathsf L_{j+s}(\mathcal T(\mathbf G_1\star\dots\star\mathbf G_q))-\mathsf L_j(\mathbf G_1\star\dots\star\mathbf G_q)}\le\tau_j(n)\prod\norm{\mathbf G_i},
\]
where $\tau_j(n)\to0$ as $b_j,n_j\to\infty$ at fixed $n$, $r$. Let $v_1,\dots,v_q$ run over a compact set of distinct points, and let $\mathbf G_i$ be a mark at a lattice point $nv_i$ with $\widehat y_i=n^{-w}\mathsf c_j(\mathbf G_i)$ for a cap $d_i$ of the parity of $\mathbf G_i$. Then for $n\ge n_0(r)$ and $b_j,n_j\ge B(n,r)$
\begin{equation}\label{e:fl-free}
 \Big|\mathsf L_j(\mathbf G_1\star\dots\star\mathbf G_q)-\Free\Big(\prod_i\widehat p_i(v_i)\Big)\Big|\le C\,n^{-1+\eps}\prod_i\big(\abs{\widehat y_i}+n^{-d_i}\norm{\mathbf G_i}\big),
\end{equation}
where $\widehat p_i$ is the part of $\widehat y_i$ in $\cV^{\Free}_{d_i}$.
Use the metric on $\fg$ for curvature and the complex bilinear
extension of the real metric on $K$ for matter. Take the product
in the indicated order.
\end{enumerate}
All assertions on marks hold for several isotypic parts.
In a substitution use $z_{l,\alpha}$ on each leg of colour in
$K_\alpha$. The free rows use $z=1$ throughout.
\end{theorem}

\paragraph{Trivial links.}
Let $d=3$, let $\mathbf G$ be an even mark at the centre of its cells for $k$ admissible packets, $R=r^k$, and let $G'$ be the multiplier of $\mathcal T^k\mathbf G$. The coefficients of all quadratic monomials in constant odd generators, in an orthonormal colour basis and a fixed spin basis, in $G'(1,\lambda)$ on constants $\lambda$ differ from those in $\mathsf c_{j+ks}(\mathcal T^k\mathbf G)$ by at most $(CR^{-4+\eps}+\tau_{j,k})\norm{\mathbf G}$, where $\tau_{j,k}\to0$ as $b_{j+ks},n_{j+ks}\to\infty$ at fixed $k$, $r$.
Use the nearest lifts of Lemma~\ref{mk:flatread}, with seam signs
undone. This estimate for the whole quadratic polynomial includes
the projections onto $\lambda_\pm^{\mathsf T}C\lambda_\pm$.

\subsection{Two representations}\label{fw:used}

\begin{corollary}
The adjoint action gives one gluino, with one $z_l$,
index $2\hv Q$, angle $\pi/\hv$ and drift $\frac9{11}\delta_0$.
All clauses of Theorems~\ref{fw:main} and~\ref{mat:insertions} and Proposition~\ref{P:flow}
hold for all signs.
\end{corollary}
\begin{proof}
Simplicity gives one real part and $C_K=C_G$.
Apply Lemma~\ref{fw:lower} also for the periodic spin structure.
\end{proof}

\begin{corollary}
Let $W$ be a unitary representation without fixed vectors.
Write $I(W)$ for the sum of the indices with multiplicity.
For $m$ Dirac fields in $W$ with $2\le mI(W)<11\hv/2$,
Theorems~\ref{fw:main} and~\ref{mat:insertions} and
Proposition~\ref{P:flow} hold with the signs specified there,
$T_K=mI(W)$ and $C_K=-2m\Tr_W\big(dW(T)^2\big)$ for $\abs T=1$.
For irreducible $W$ there is one $z_l$.
\end{corollary}
\begin{proof}
Take $K$ underlying $W^{\oplus m}$ over the reals. Each irreducible
summand gives one real isotypic type, also when it has a real form.
The real isotypic projections commute with the complex structure. The two eigenspaces of multiplication
by $i$ in $\KC$ are $W^{\oplus m}$ and its dual. The bilinear
metric pairs them and vanishes on each separately. Indeed the metric is preserved by the complex structure, so the
pairing on either eigenspace is its own negative. Write the two
fields as $\psi,\xi$ in dual bases. The transpose relation gives
$\lambda^{\mathsf T}CD\lambda/2=\xi^{\mathsf T}CD_W\psi$,
with $D_W$ acting on the copies of $W$. Thus $\bar\psi=\xi^{\mathsf T}C$
gives the Dirac integral. Dividing by the integral with $D_W=1$ gives
the $m$th power of the single flavour determinant. The same change
of variables applies to every pin and every insertion. The two
summands of $\KC$ give equal traces in $C_K$.
\end{proof}

\section{Exact symmetries}\label{S:proof-chiral}\label{qk:S:exact}

\subsection{The overlap operator}

Left derivatives in the Grassmann variables are denoted by $\partial$.
From $\gamma_\mu^{\mathsf T}=-C\gamma_\mu C^{-1}$ one gets $\gamma_5^{\mathsf T}=\gamma_4^{\mathsf T}\gamma_3^{\mathsf T}\gamma_2^{\mathsf T}\gamma_1^{\mathsf T}=C\gamma_4\gamma_3\gamma_2\gamma_1C^{-1}=C\gamma_5C^{-1}$. So
\begin{equation}\label{CH:C}
 C^{-1}\gamma_5^{\mathsf T}=\gamma_5C^{-1},\qquad \gamma_5^{\mathsf T}C=C\gamma_5 .
\end{equation}

\begin{lemma}[Overlap operators]\label{CH:L3}
Let $D=1+\gamma_5\epsilon$ with $\epsilon^\dagger=\epsilon$ and $\epsilon^2=1$ on a space of finite dimension on which $\gamma_5$ acts with trace zero. Then \eqref{e:GW} holds without its middle relation, $D^\dagger D=D+D^\dagger$ commutes with $\gamma_5$, and for each $\Lambda\in(0,4)$
\begin{equation}\label{CH:ind}
 \ind D=\tfrac12\Tr\gamma_5(1-D)=-\tfrac12\Tr\epsilon=n_+(\Lambda)-n_-(\Lambda) .
\end{equation}
Here $\ind D$ counts positive minus negative chirality in $\ker D$, and $n_\pm(\Lambda)$ is the dimension of the spectral subspace of $D^\dagger D$ for the interval $[0,\Lambda]$ on the spinors with $\gamma_5=\pm1$.
\end{lemma}
\begin{proof}
$D^\dagger=1+\epsilon\gamma_5=\gamma_5D\gamma_5$, and $D^\dagger D=(1+\epsilon\gamma_5)(1+\gamma_5\epsilon)=2+\epsilon\gamma_5+\gamma_5\epsilon=D+D^\dagger$. Multiply $\gamma_5D\gamma_5D=D+\gamma_5D\gamma_5$ by $\gamma_5$ from the left to get $D\gamma_5D=\gamma_5D+D\gamma_5$. Also $DD^\dagger=D+D^\dagger$, so $D$ is normal. Put $B=D^\dagger D=D+D^\dagger$ and $K=D-D^\dagger$. Then $B$ commutes with $\gamma_5$, $K$ anticommutes with it, $B$ and $K$ commute, and $K^2=B^2-4B$.

Let $E_s$ be the eigenspace of $B$ for the eigenvalue $s\in[0,4]$. For $0<s<4$ the operator $K$ is invertible on $E_s$ and exchanges the two chiralities. So they have the same dimension in $E_s$, and $\Tr_{E_s}\gamma_5=0$. Also $\Tr_{E_s}\gamma_5D=\frac s2\Tr_{E_s}\gamma_5+\frac12\Tr_{E_s}\gamma_5K=0$, since $\gamma_5K=-K\gamma_5$. On $E_0$ one has $D=0$. On $E_4$ one has $\norm D\le2$ and $D+D^\dagger=4$, so $D=2$. Hence
\[
 \Tr\gamma_5(1-D)=\Tr_{E_0}\gamma_5-\Tr_{E_4}\gamma_5,\qquad 0=\Tr\gamma_5=\Tr_{E_0}\gamma_5+\Tr_{E_4}\gamma_5 .
\]
The difference is $2\Tr_{E_0}\gamma_5=2\ind D$. Since $\gamma_5(1-D)=-\epsilon$, this is the second and the third expression in \eqref{CH:ind}. The last one follows since the spaces $E_s$ with $0<s\le\Lambda$ do not contribute.
\end{proof}

The operator $D$ of Section~\ref{S:lattice} is of this form for every link field, with $\epsilon=\sgn(\gamma_5(D_{\rm W}-1))$ and $\sgn(0)=1$. The middle relation in \eqref{e:GW} holds for every link field too. The transports are real, so $T_\mu^{\mathsf T}=T_\mu^*$ and $(D_{\rm W}-1)^{\mathsf T}=C(D_{\rm W}-1)C^{-1}$. With \eqref{CH:C} the operator $h=\gamma_5(D_{\rm W}-1)$ satisfies $h^{\mathsf T}=C(D_{\rm W}-1)\gamma_5C^{-1}=C\gamma_5\,h\,(C\gamma_5)^{-1}$. This passes to polynomials in $h$, so to $\epsilon$, and $D^{\mathsf T}=1+\epsilon^{\mathsf T}\gamma_5^{\mathsf T}=C(1+\gamma_5\epsilon)C^{-1}$. In particular $(CD)^{\mathsf T}=D^{\mathsf T}C^{\mathsf T}=-CD$.

\begin{lemma}\label{qk:L:positive}\label{fw:pf}
For every field on every torus with any signs,
$0\le\Pf(CD)/\Pf(C)\le4^{\abs\Lambda\dim K}$.
With at least one antiperiodic direction $Z_\beta(\Lambda)>0$.
\end{lemma}
\begin{proof}
$CD$ and $C$ are antisymmetric, by \eqref{e:GW}. So $C(D+t)$ is antisymmetric for each real $t$. Put $f(t)=\Pf(C(D+t))/\Pf(C)$.

\emph{$f$ is real.} We take $C$ unitary. This does not change $f$. Since $\gamma_\mu$ is hermitian, $\bar\gamma_\mu=\gamma_\mu^{\mathsf T}=-C\gamma_\mu C^{-1}$. So the spin matrix $B=C\gamma_5$ in this proof satisfies $B\gamma_\mu B^{-1}=\bar\gamma_\mu$, hence $B\gamma_5B^{-1}=\bar\gamma_5$. The transports and the signs are real. So $\overline{D_{\rm W}}=BD_{\rm W}B^{-1}$, and the same holds for $D$, which is a function of $D_{\rm W}$, $\gamma_5$ and the adjoint. Since $C$ is unitary and antisymmetric, $\bar C=-C^{-1}$. With \eqref{CH:C} one gets $B^{\mathsf T}\bar CB=(-C\gamma_5)(-C^{-1})(C\gamma_5)=C$. So for $M=D+t$
\[
 \overline{CM}=\bar CBMB^{-1}=(B^{-1})^{\mathsf T}\,CM\,B^{-1},\qquad \overline{\Pf(CM)}=\det(B^{-1})\Pf(CM).
\]
The same identity with $M=1$ shows $\overline{f(t)}=f(t)$.

\emph{$f$ is nonnegative.} By the first relation of \eqref{e:GW} and $D^\dagger=\gamma_5D\gamma_5$ one has $D+D^\dagger=D^\dagger D\ge0$. So $\operatorname{Re}\ang\lambda{(D+t)\lambda}\ge t\abs\lambda^2$, the operator $D+t$ is invertible for $t>0$, and $f$ has no zero on $(0,\infty)$, since $f(t)^2=\det(D+t)$. For $t\to\infty$ one has $t^{-2\abs{\Lambda}\dim K}f(t)\to1$. So $f>0$ on $(0,\infty)$ and $f(0)\ge0$. Finally $\norm D\le2$ and $f(0)^2=\det D\le2^{4\abs{\Lambda}\dim K}$.
At $X=1$ the free symbol vanishes only at zero and is invertible elsewhere
by \eqref{IX:free}. With one antiperiodic sign all momenta are nonzero.
The quotient stays positive on a neighbourhood where the filling is the
identity by \eqref{IX:gap}. This neighbourhood has positive Haar measure.
\end{proof}

\subsection{The matter kernel}

We write out the kernel $\mathcal K$ of \eqref{e:step}. Let $B_x$ be the block of $3^4=81$ places with centre $3x$. The rule uses for each $u\in B_x$ \emph{one} element of $G$, a transport from $u$ to $3x$. It is a function of the links $X$ and of auxiliary variables $\tau$, for instance the transport along one path that $\tau$ selects. The $\tau$ are independent of $X$ and of the matter. Let $\mathsf O_{x,u}(X,\tau)$ be the matrix of this element in $K$, times the sign $-1$ if the matter is antiperiodic and the path crosses the seam. So $\mathsf O_{x,u}$ is a real orthogonal matrix. It acts on the colour index only. Put
\begin{equation}\label{CH:Q}
 (\mathsf Q\lambda)(x)=\tfrac1{81}\sum_{u\in B_x}\mathsf O_{x,u}\,\lambda(u),\qquad\text{so that}\qquad \mathsf Q\mathsf Q^{\mathsf T}=\tfrac1{81} .
\end{equation}
For one isotypic part choose $0<z_j\le2$ and put
\begin{equation}\label{CH:K}
 \mathcal K_j(\eta\mid X,\tau,\lambda)=\mathsf c_j
 \exp\Big(-\tfrac32\zeta^{\mathsf T}Cz_j^{-1}\zeta\Big),\qquad
 \zeta=\eta-\sqrt{27z_j}\,\mathsf Q\lambda .
\end{equation}
For several parts put $z_j=\sum_\alpha z_{j,\alpha}1_\alpha$ with
$0<z_{j,\alpha}\le2$. These matrices commute with all transports.
The normalizing constant $\mathsf c_j$ makes the integral in $\eta$ one.
The $z_j$ depend only on the level and the starting strength.
\begin{equation}\label{qk:e:aj}
 a_0=1,\qquad a_{j+1}=\tfrac13z_j(a_j+2),\qquad 0<a_j\le4 .
\end{equation}
The bound follows by induction on each part. For $z_j=1$ throughout, $a_j=1$.

\begin{remark}\label{CH:path}
The identity $\mathsf Q\mathsf Q^{\mathsf T}=\frac1{81}$ needs one group element for each place $u$. For an arithmetic mean of several transports to the same $u$ the normalized colour trace of a diagonal block of $\mathsf Q\mathsf Q^{\mathsf T}$ is smaller than $\frac1{81}$ wherever two matrices in $K$ differ. It then depends on the links, and the proof below does not apply. A mean in the group, or a random choice of one path, has no such defect.
\end{remark}

\subsection{The chiral identity}

Let $Q$ denote the integer of Proposition~\ref{P:index}. Thus
$\ind D_k=I_k Q$ on $V_k$ and $\ind D=2T_KQ$. Write $P_j^{(Q)}$ for the
contribution from starting fields and fillings with this integer.
Let $\Pi_k$ be the projection of $\KC$ on $V_k$. By the choice of the pieces in Lemma~\ref{qk:L:chevalley} complex conjugation permutes them, $\overline{\Pi_k}=\Pi_{k^*}$, and all $\Pi_k$ commute. For $\theta\in\R^n$ the rotation $\chi_k\mapsto e^{i\theta_k}\chi_k$, $\bar\chi_k\mapsto e^{-i\theta_k}\bar\chi_k$ is $\lambda\mapsto e^{i\mathcal G_\theta}\lambda$ with
\begin{equation}\label{qk:e:Gtheta}
 \mathcal G_\theta=\sum_k\theta_k\big(P_L\Pi_k-P_R\overline{\Pi_k}\big)=-\gamma_5S_\theta+A_\theta,\quad
 S_\theta=\sum_k\theta_k\frac{\Pi_k+\overline{\Pi_k}}2,\quad A_\theta=\sum_k\theta_k\frac{\Pi_k-\overline{\Pi_k}}2 .
\end{equation}
$S_\theta$ is real and symmetric, and $iA_\theta$ is real and antisymmetric. Both commute with $G$ and with each other. Write $\partial$ for the left derivatives in $\lambda$ and
\[
 \mathsf H_j=\sum_\alpha a_{j,\alpha}\,\partial^{\mathsf T}C^{-1}1_\alpha\partial,\qquad
 \mathsf N_\theta=\sum_x(\mathcal G_\theta\lambda)_x\partial_x,\qquad
 \mathsf R_j^\theta=e^{-\mathsf H_j/4}\,e^{i\mathsf N_\theta}\,e^{\mathsf H_j/4}.
\]
These operators act place by place and read no link.

\begin{proposition}[Chiral identity]\label{P:chiral}\label{qk:P:chiral}
For all $\beta>0$, all signs and all levels,
\[
 \mathsf R_j^\theta P_j^{(Q)}
 =e^{iQ\sum_k I_k\theta_k}P_j^{(Q)},\qquad
 \mathsf R_j^\theta P_j=P_j\quad(\theta\in\mathbb T_0).
\]
In particular, with $\mathsf N_5=\sum_a(\gamma_5\lambda)_a\partial_a$,
$\mathcal R_j^\alpha=e^{-\mathsf H_j/4}e^{i\alpha\mathsf N_5}e^{\mathsf H_j/4}$
and $\nu=2T_KQ$,
\[
 \mathcal R_j^\alpha P_j^{(Q)}=e^{-i\alpha\nu}P_j^{(Q)},\qquad
 e^{-\mathsf H_j/4}e^{i(\pi/T_K)\mathsf N_5}e^{\mathsf H_j/4}
 P_j(Y,\lambda)=P_j(Y,\lambda).
\]
\end{proposition}

For a real symmetric $S=\sum s_k\Pi_k$ and $a=\sum a_\alpha1_\alpha$ put
\[
 N_S=\sum_b(\gamma_5 S\lambda)_b\partial_b,\quad
 H_a=\partial^{\mathsf T}C^{-1}a\partial,\quad
 K_{a,S}=\partial^{\mathsf T}\gamma_5C^{-1}aS\partial.
\]
Here $b$ runs over places, spins and colours. In particular $H_{a_j}=\mathsf H_j$.

\begin{lemma}\label{CH:L1}
$e^{i\alpha N_S}$ substitutes $e^{i\alpha\gamma_5 S}\lambda$ for $\lambda$, and
\begin{equation}\label{CH:conj}
 e^{-H_a/4}N_Se^{H_a/4}=N_S-\tfrac12K_{a,S}.
\end{equation}
\end{lemma}
\begin{proof}
$N_S$ is an even derivation with $N_S\lambda=\gamma_5 S\lambda$ and
$[N_S,\partial]=-(\gamma_5 S)^{\mathsf T}\partial$. By \eqref{CH:C},
$[N_S,H_a]=-2K_{a,S}$, which commutes with $H_a$.
\end{proof}

We also need transposes. On the Grassmann algebra of a finite lattice let $\langle f,g\rangle=\int fg\,d\lambda$. The number of generators is even, so the integral sees only pairs $f,g$ of the same parity, and the form is not degenerate. For an even linear operator $A$ let $A^{t}$ be defined by $\langle Af,g\rangle=\langle f,A^tg\rangle$.

\begin{lemma}\label{CH:L2}
$N_S^t=-N_S$ and $H_a^t=H_a$.
\end{lemma}
\begin{proof}
The integral of $N_Sh$ is $\Tr(\gamma_5S)$ times that of $h$, so it is zero. $N_S$ is a derivation. Hence $\int(N_Sf)g+\int f\,N_Sg=0$. For $H_a$ use $\int\partial_a(fg)=0$ twice. If $f$ and $g$ have the same parity, then $\int(\partial_a\partial_bf)g=-\int f\partial_b\partial_ag=\int f\partial_a\partial_bg$.
\end{proof}

\begin{lemma}[L\"uscher's symmetry]\label{CH:L4}
At the start let $V=\frac12\lambda^{\mathsf T}CD\lambda$ for fixed filled links.
Then $(N_S-\frac12 K_{1,S})e^{-V}=-Q\sum_k s_k I_k\,e^{-V}$.
\end{lemma}
\begin{proof}
This is the density form of L\"uscher's symmetry~\cite{Luscher}. With $\partial V=CD\lambda$ and $DS=SD$,
two left derivatives give
\begin{equation}\label{CH:log}
\begin{aligned}
 (N_S-\tfrac12 K_{1,S})e^{-V}
 &=\big(-N_S V-\tfrac12(\partial V)^{\mathsf T}\gamma_5C^{-1}S\partial V
             +\tfrac12 K_{1,S}V\big)e^{-V}\\
 &=\Big(\tfrac12\lambda^{\mathsf T}C(D\gamma_5D-\{\gamma_5,D\})S\lambda
              +\tfrac12\Tr(\gamma_5 SD)\Big)e^{-V}.
\end{aligned}
\end{equation}
The pair cancels by \eqref{e:GW}. Apply \eqref{CH:ind} on each piece.
\end{proof}

\begin{lemma}\label{CH:L5}
For fixed links and $\tau$ let $f'$ be the image of $f$ under \eqref{CH:K}.
If $f=e^{-H_a/4}g$, then $f'=e^{-H_{a'}/4}\mathsf J^tg$ with
$a'=z_j(a+2)/3$ and $(\mathsf Jh)(\lambda)=h(\sqrt{27z_j}\mathsf Q\lambda)$.
The transpose intertwines the substitutions $e^{i\mathsf N_\theta}$.
\end{lemma}
\begin{proof}
The centered Gaussian $d\nu_z$ in \eqref{CH:K} has covariance $zC^{-1}/3$,
$z=z_j$. Pairing the generators of a monomial gives
\begin{equation}\label{CH:gauss}
 \int h(\xi+\zeta)\,d\nu_z(\zeta)=(e^{-H_z/6}h)(\xi).
\end{equation}
Thus $f'=e^{-H_z/6}\mathsf J^t f$ by Lemma~\ref{CH:L2}.
The chain rule and \eqref{CH:Q} give $H_a\mathsf J=\mathsf J H_{za/3}$.
Transposing and combining the two exponentials gives $a'$.
The substitution in $\mathsf J$ intertwines $\mathcal G_\theta$ since all
$\Pi_k,\overline{\Pi_k}$ commute with the transports and $z$. Both phase
substitutions have determinant one since $\Tr\mathcal G_\theta=0$.
The same intertwining therefore holds for $\mathsf J^t$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{P:chiral}]
\emph{The vector part.} $e^{iA_\theta}$ is real orthogonal and commutes with $G$. It commutes with $D$, $\mathsf Q$ and the noise. So $\lambda\mapsto e^{iA_\theta}\lambda$ leaves $P_j^{(Q)}$ invariant, it commutes with $\mathsf H_j$, and it commutes with the rest of $\mathsf R_j^\theta$. By $I_{k^*}=I_k$ we have $\sum_k\theta_kI_k=\sum_ks_kI_k$ with $S_\theta=\sum_ks_k\Pi_k$.
Apply Lemmas~\ref{CH:L4} and~\ref{CH:L1} with $S=S_\theta$ and the sign
$-\gamma_5 S_\theta$ of \eqref{qk:e:Gtheta}. This gives the first equation at
level zero for each history. Lemma~\ref{CH:L5} passes it to every level.
The operator reads no links or auxiliary draws, so it passes through their
integral even on a restricted set of histories. Sum over $Q$. Taking all
$\theta_k=-\alpha$ gives the common rotation.
\end{proof}

\begin{corollary}\label{CH:O}
Let $F$ be a product of the operators $\mathsf A=\lambda+\frac12C^{-1}\partial$ at the level $0$ which, with $\mathsf A$ in the place of $\lambda$, has the charge $q\in\Z^n$. Then the density $P_j^{(Q)}[F]$ that one gets in $j$ steps from $FP_0$ satisfies
\begin{equation}\label{qk:e:charged}
 \mathsf R_j^\theta P_j^{(Q)}[F]=e^{i\sum_k(q_k+QI_k)\theta_k}P_j^{(Q)}[F],
\end{equation}
and its integral over the matter vanishes unless $q=-QI$.
In particular put $A_\pm=(1\pm\gamma_5)\mathsf A/2$,
$O_x=(A_+^{\mathsf T}CA_+)_x$ and $\bar O_x=(A_-^{\mathsf T}CA_-)_x$.
For $m$ factors $O$ and $m'$ factors $\bar O$ the common rotation
$\mathcal R_j^\alpha$ gives $e^{i\alpha(2m-2m'-\nu)}$.
\end{corollary}
\begin{proof}
$[H_1,\lambda]=-2C^{-1}\partial$ gives $\mathsf A=e^{-H_1/4}\lambda e^{H_1/4}$. So $\mathsf R_0^\theta\mathsf A(\mathsf R_0^\theta)^{-1}=e^{i\mathcal G_\theta}\mathsf A$, and $F e^{-V}$ is an eigenvector with the additional factor $e^{iq\cdot\theta}$. Apply Lemma~\ref{CH:L5}. The integral of $\mathsf R^\theta_jf$ over $\lambda$ is that of $f$, since the substitution has determinant one and integrals of derivatives vanish. So the integral vanishes unless $q\cdot\theta+Q\,I\cdot\theta=0$ for all $\theta$.
\end{proof}

\subsection{Colour matrices}\label{qk:S:places}

Write $\mathsf C=O(K)^G$ for the orthogonal commutant.
Call a density symmetric if it is gauge invariant, covariant under the
signed permutations of the axes with mesh, signs and periods carried along,
and satisfies
\begin{equation}\label{qk:e:sym}
 F(Y,M\lambda)=F(Y,\lambda)\quad(M\in\mathsf C),\qquad
 F(\sigma Y,B\lambda)=F(Y,\lambda).
\end{equation}

\begin{lemma}\label{qk:L:exact}
The densities $P_j$ are symmetric. They are invariant under the antilinear
map $\mathsf K_{\rm spin}$ conjugating coefficients and sending $\lambda$ to
$C\gamma_5\lambda$. They obey the phase identities of Proposition~\ref{P:chiral}.
\end{lemma}
\begin{proof}
The matrix $M=i\gamma_5\gamma_\mu$ satisfies $M^{-1}\gamma_\mu M=-\gamma_\mu$, $M^{-1}\gamma_\nu M=\gamma_\nu$ for $\nu\ne\mu$, $M^{\mathsf T}CM=C$ and $\det M=1$. On the filled fields the Wilson kernel has a gap by \eqref{IX:gap}. Thus reversal of $\gamma_5$ reverses the sign function under reflection. So $D_{\rm W}$ and $D$ are covariant and $\Pf$ does not change.
Proper rotations lift to $\Spin(4)$, and permutations of negative determinant
are obtained by one further reflection. The gauge action and the link kernel
commute with $\sigma$ by Section~\ref{S:lattice}. The transports of
Section~\ref{fw:rule} transform by $B$ under $\sigma$ and commute with
$\mathsf C$. This holds also for $D$, $z_j$ and $a_j$. Each colour change
has Jacobian one on four spins. The reality computation of Lemma~\ref{fw:pf}
applies also to the real transports and covariance of the step.
On even products of $2k$ generators the antilinear reflection obtained
by composing the spin reflection with $\mathsf K_{\rm spin}$ can equivalently be
written with reversed order and matrix $-C\gamma_\mu$. Reversal contributes
$(-1)^k$, the factor from $i^{2k}$.
\end{proof}

\begin{lemma}\label{qk:L:colour}
Let $M$ be a complex matrix on $\KC$ that commutes with $G$, $\mathsf C$ and $B$. Then $M=\sum_\alpha u_\alpha1_\alpha$ with numbers $u_\alpha$.
\end{lemma}
\begin{proof}
Let $K_\alpha=R_\alpha\otimes_{\mathbb F}\mathbb F^m$ with an irreducible $R_\alpha$ of the type $\mathbb F\in\{\R,\C,\mathbb H\}$. The real algebra $\mathcal A$ of matrices that commute with $G$ is $\bigoplus_\alpha M_{m}(\mathbb F)$, and it is the linear span of its orthogonal elements. Indeed subtract a sign change from the identity to obtain twice a diagonal unit. Multiplying by permutations and unit scalars gives every matrix unit with each of the real basis coefficients of $\mathbb F$. So $M$ commutes with $G$ and with $\mathcal A$. It lies in the centre of $\mathcal A\otimes\C$. For $\mathbb F=\R,\mathbb H$ the part $\alpha$ of this centre is $\C1_\alpha$. For $\mathbb F=\C$ it is spanned by the projections on the isotypic parts of $\KC$ for $\tau$ and $\bar\tau$. By the proof of Lemma~\ref{qk:L:chevalley} $B$ exchanges these two. So $M$ has the same number on both.
\end{proof}

For each symmetric pair $\frac12\lambda^{\mathsf T}CE(Y)\lambda$, the
reflections $1-2\cdot1_\alpha\in\mathsf C$ make $E(Y)$ block diagonal
at every $Y$. At $Y=1$ every matrix entry in places and spins commutes with
$G,\mathsf C,B$, hence is scalar on each $K_\alpha$. On the infinite
lattice, for translation invariant pairs with exponential rows and the
reality $\mathsf K_{\rm spin}$, the symbol on one such part has the form
\begin{equation}\label{qk:e:jets}
 E^0_\alpha(p)=\mu_\alpha+\nu_\alpha i\gamma\!\cdot\!p+O(\abs p^2),
 \qquad\mu_\alpha,\nu_\alpha\in\R .
\end{equation}
Indeed a product of distinct $\gamma_\mu$, $\mu\in A$, changes sign under reflection in direction $\nu$ according to $\nu\in A$. So the value contains only $A=\emptyset$, and the derivative in $p_\mu$ only $A=\{\mu\}$. Reality follows from $\mathsf K_{\rm spin}$.
The common phase on the free fields multiplies two letters of the same
chirality by $e^{\pm2\pi i/T_K}\ne1$. In the density the contractions
in $\mathcal R_j^{\pi/T_K}$ enter the mass bound \eqref{fw:mass}.

\section{Proof of the index formula}\label{S:proof-index}

Use the distance $d$ of the form of Part~I. In this section alone put $\abs g=d(1,g)$ for group elements. Fix a piece $V=V_k$ with action $R_k$ and write $D$ for its overlap operator. Then
\begin{equation}\label{IX:size}
 \abs{gh}\le\abs g+\abs h,\qquad \abs{hgh^{-1}}=\abs{g^{-1}}=\abs g,\qquad \norm{R_k(g)-1}\le C\abs g,
\end{equation}
and for $\abs g$ below a fixed number $\log g\in\mathfrak g$ is defined with $\abs{\log g}=\abs g$. In a faithful unitary representation $\abs{1-g}$ and $\abs g$ are comparable. A link field $U$ is \emph{$\eps$-small} if $\abs{U_p}\le\eps$ for all squares $p$.

\begin{theorem}\label{IX:T}
There is $\eps_*>0$ depending only on $G,\pi,K$ such that each $\eps_*$-small
field $U$ on any torus of integer sides $n_\mu\ge1$ determines a principal
$G$-bundle over $\R^4/\prod n_\mu\Z$ with instanton number $Q(U)$.
For every piece and all signs,
\[
 \ind D_k(U)=\tfrac12\Tr\gamma_5(1-D_k(U))=I_k Q(U).
\]
For samples of a smooth connection of instanton number $Q$ on a torus,
at all sufficiently small spacings the index is $I_k Q$.
\end{theorem}

\begin{proposition}[Index]\label{P:index}\label{qk:P:index}
(i) For large enough mesh $q_0$ and $\delta_{\rm f}\le q_0^{-2}$, every
$\Phi_\omega X$ has the formula of Theorem~\ref{IX:T} on all pieces.
(ii) On fine samples the filled index equals the continuum index.
\end{proposition}

Narayanan and Neuberger~\cite{NN} defined the overlap charge by spectral flow. It is the index of Neuberger's operator~\cite{Neuberger,Adams}.
Hasenfratz, Laliena and Niedermayer~\cite{HLN} proved an index theorem for the fixed-point operator.
Adams~\cite{Adams} proved the classical continuum limit of the overlap charge for smooth $\SU(N)$ fields on a four-torus.
The bundle construction goes back to L\"uscher~\cite{LuscherTop}
and Phillips and Stone~\cite{PhillipsStone}.

\subsection{Bounds that do not see the lattice}

Let $U$ be a link field on $\Z^4$. A \emph{stencil} is an operator on $\ell^2(\Z^4;\C^4\otimes V)$ of the form
\[
 (K\psi)(x)=\sum_\pi c_\pi(x)\,U_{\pi,x}\,\psi(x+u_\pi),
\]
a finite sum over shapes of paths, where $U_{\pi,x}$ is the transport in the representation $R_k$ along the path of shape $\pi$ from $x+u_\pi$ to $x$, and the spin matrices $c_\pi(x)$ do not depend on $U$ and are periodic in $x$ with period three in each direction. A \emph{rule} is a map $U\mapsto K(U)$ that is a limit of stencils, in operator norm and uniformly over the $\eps$-small fields on $\Z^4$ for some $\eps>0$. Sums, products and adjoints of rules are rules. So are operators between functions on $\Z^4$ and functions on $3\Z^4$, which we view as functions on $\Z^4$ that vanish off $3\Z^4$.

If $U$ is periodic with periods $n_\mu$, a rule acts also on the space $\mathcal F_\theta$ of functions with $\psi(x+n_\mu e_\mu)=e^{i\theta_\mu}\psi(x)$. (For period three require $3\mid n_\mu$.) The matter on the torus is the case $\theta_\mu\in\{0,\pi\}$.

\begin{lemma}\label{IX:box}
Let $K$ be a hermitian rule with $K(1)\ge b$ on $\ell^2$, where $1$ is the trivial field. For each $\eta>0$ there is $\eps>0$ with $K(U)\ge b-\eta$ for every $\eps$-small $U$ on $\Z^4$. For periodic $U$ the same bound holds on $\mathcal F_\theta$ for all periods and all $\theta$. Also $\norm{K(U)}_{\mathcal F_\theta}\le\norm{K(U)}_{\ell^2}$.
\end{lemma}
\begin{proof}
Choose a hermitian stencil $S$ with $\norm{K(U)-S(U)}\le\eta/8$ for all small $U$. Let $\varrho$ bound the lengths of its paths and $\mathsf c$ the sum of the norms of its coefficients. Let $1_c$ be the indicator of a cube $c$ with $L^4$ places. The sum over all translates of the cube is $\sum_c1_c=L^4$, and a term of $S$ with displacement $u$ gets the factor $\prod_\mu(1-\abs{u_\mu}/L)_+$ in $L^{-4}\sum_c1_cS1_c$. So $\norm{S-L^{-4}\sum_c1_cS1_c}\le\mathsf c\varrho/L$. Fix $L$ with $\mathsf c\varrho/L\le\eta/8$.

Consider one cube $c$ and enlarge it by $\varrho$ on all sides. Choose frames in the enlarged cube by transport from its lowest corner along the path that uses the directions $1,2,3,4$ in this order. In these frames a link is the transport around a loop that is a product of at most $3(L+2\varrho)$ conjugates of faces and their inverses. So by \eqref{IX:size} its size is at most $3(L+2\varrho)\eps$. Hence in these frames $1_cS(U)1_c$ differs from $1_cS(1)1_c\ge(b-\eta/8)1_c$ by at most $C(S,L)\eps$. For small $\eps$ this is below $\eta/8$. Sum over $c$.

\emph{Periodic fields.} For $\psi\in\mathcal F_\theta$ let $\psi_M$ be its restriction to a box of $M^4$ periods. For a stencil the terms of $\langle\psi_M,S\psi_M\rangle$ and $\norm{S\psi_M}^2$ that see the boundary of the box are $O(M^3)$. So these numbers divided by $\norm{\psi_M}^2$ tend to the corresponding quotients for $\psi$ on one period. This gives the bounds for stencils, then for their limits.
\end{proof}

\emph{The overlap operator.} Put $A=D_{\rm W}-1$. With $W_\mu=\frac12(1-\gamma_\mu)T_\mu+\frac12(1+\gamma_\mu)T_\mu^*$, which is unitary, $A=3-\sum_\mu W_\mu$. So $\norm A\le7$. For the trivial field and a plane wave with momentum $k$ put $s_\mu=1-\cos k_\mu$ and $w=\sum_\mu s_\mu$. Then
\begin{equation}\label{IX:free}
 A(k)=w-1+i\gamma\!\cdot\!\sin k,\qquad A(k)^*A(k)=\omega_k^2,\qquad \omega_k^2=1+2\sum_{\mu<\nu}s_\mu s_\nu ,
\end{equation}
since $(w-1)^2+\sum_\mu(2s_\mu-s_\mu^2)=1+w^2-\sum_\mu s_\mu^2$. So $1\le A^*A\le49$ for the trivial field. By Lemma~\ref{IX:box} there is $\eps_1>0$ with
\begin{equation}\label{IX:gap}
 \tfrac12\le A^*A\le49\qquad\text{for $\eps_1$-small fields, on $\ell^2$ and on all $\mathcal F_\theta$.}
\end{equation}
Put $h=1-\frac1{50}A^*A$, so $0\le h\le q:=\frac{99}{100}$. The series
\begin{equation}\label{IX:series}
 D=1+A(A^*A)^{-1/2}=1+\tfrac1{\sqrt{50}}\sum_{l\ge0}\beta_l\,A\,h^l,\qquad \beta_l=4^{-l}\tbinom{2l}l\le1,
\end{equation}
converges in norm, uniformly. So $D$ is a rule. On any one piece no transpose identity is needed. As $(\gamma_5A)^2=A^*A$, this is the operator of Section~\ref{S:lattice}, and Lemma~\ref{CH:L3} applies on each $\mathcal F_\theta$.

\begin{lemma}\label{IX:path}
On a fixed torus the index of $D$ on $\mathcal F_\theta$ is constant along continuous paths of $\eps_1$-small link fields, and it does not depend on $\theta$.
\end{lemma}
\begin{proof}
By \eqref{IX:gap}, \eqref{IX:series} $D$ is continuous in the links. For $\theta$ write functions in $\mathcal F_\theta$ as $e^{i\theta\cdot x/n}$ times periodic functions. This multiplies the shifts by phases that are continuous in $\theta$, and \eqref{IX:gap} holds for all $\theta$. By \eqref{CH:ind} the index is half the trace of $\gamma_5(1-D)$, so it is a continuous integer.
\end{proof}

\subsection{Two lattices with the same index}

Let $U$ be a link field on a torus whose sides are divisible by three. Its \emph{coarse field} $U_{\rm c}$ lives on the places $3\Z^4$, and its links are the products of three links of $U$ on a line. Each face of $U_{\rm c}$ is a product of nine conjugates of faces of $U$.

\begin{lemma}\label{IX:coarse}
There is $\eps_2\in(0,\eps_1/9]$ with $\ind D(U)=\ind D(U_{\rm c})$ for all $\eps_2$-small $U$ on all such tori, with the same signs.
\end{lemma}
\begin{proof}
Work on $\Z^4$ first. All operators below are rules.

\emph{(a) Elimination.} For $v$ on $3\Z^4$ and $u\in\{0,1,2\}^4$ let $(\mathsf Tv)(3x+u)$ be $\frac19$ times the transport of $v(3x)$ along the path that uses the directions in the order $1,2,3,4$. Then $\mathsf T^*\mathsf T=1$. Put $\Pi=\mathsf T\mathsf T^*$ and $\Pi'=1-\Pi$. For the trivial field $\operatorname{Re}D+\Pi\ge c$ with some $c>0$. At momentum $p$ of the coarse lattice this is a hermitian matrix of finite size that is continuous in $p$, so it suffices that it has no null vector. By Lemma~\ref{CH:L3} $\operatorname{Re}D=\frac12D^*D\ge0$. By \eqref{IX:free} $D(k)=1+A(k)/\omega_k$ is invertible for $k\ne0$, and $D(0)=0$. Indeed a null vector needs $\sin k=0$ and $w<1$. So a null vector of the sum is a constant function, and $\Pi$ is the identity on it, a contradiction. By Lemma~\ref{IX:box} $\operatorname{Re}D+\Pi\ge c/2$ for small fields. Put $F=\Pi'D\Pi'+\Pi$. Then
\[
 \operatorname{Re}\langle\psi,F\psi\rangle=\operatorname{Re}\langle\Pi'\psi,D\Pi'\psi\rangle+\norm{\Pi\psi}^2\ge c_0\norm\psi^2,\qquad c_0=\min(\tfrac c2,1),
\]
and $\norm{1-tF}^2\le1-2tc_0+t^2\norm F^2<1$ for a small $t>0$. So $F^{-1}=t\sum_l(1-tF)^l$ is a rule. $F$ commutes with $\Pi$. Put $\mathcal G=\Pi'F^{-1}\Pi'$, so that $\Pi'D\mathcal G=\Pi'=\mathcal GD\Pi'$, and
\[
 D_B=\mathsf T^*(D-D\mathcal GD)\mathsf T,\qquad \mathsf L=(1-\mathcal GD)\mathsf T,\qquad \mathsf M=\mathsf T^*(1-D\mathcal G).
\]
Then $\Pi'D\mathsf L=0$, hence $D\mathsf L=\mathsf TD_B$, and in the same way $\mathsf MD=D_B\mathsf T^*$. Since $\mathcal G\mathsf T=0$ and $\mathsf T^*\mathcal G=0$, also $\mathsf T^*\gamma_5\mathsf L=\gamma_5=\mathsf M\gamma_5\mathsf T$ and $\mathsf T^*\mathsf L=1$. Multiply $\{\gamma_5,D\}=D\gamma_5D$ by $\mathsf M$ from the left and by $\mathsf L$ from the right to get
\[
 \{\gamma_5,D_B\}=D_B\gamma_5D_B .
\]
$D^*=\gamma_5D\gamma_5$ gives $\mathcal G^*=\gamma_5\mathcal G\gamma_5$ and $D_B^*=\gamma_5D_B\gamma_5$. So $D_B=1+\gamma_5\epsilon_B$ with $\epsilon_B=\epsilon_B^*$ and $\epsilon_B^2=1$.

On $\mathcal F_\theta$ let $D\psi=0$. The part $\Pi'D\psi=0$ gives $\Pi'\psi=-\mathcal GD\Pi\psi$, so $\psi=\mathsf L\mathsf T^*\psi$, and $D_B\mathsf T^*\psi=\mathsf MD\psi=0$. If $D_Bv=0$, then $D\mathsf Lv=0$ and $\mathsf T^*\mathsf Lv=v$. So $\mathsf T^*$ maps $\ker D$ one to one onto $\ker D_B$. It commutes with $\gamma_5$. Hence $\ind D=\ind D_B$.

\emph{(b) The trivial field.} Let $D_{\rm c}=1+\gamma_5\epsilon_{\rm c}$ be the overlap operator of $U_{\rm c}$, and $V_B=D_B-1$, $V_{\rm c}=D_{\rm c}-1$. We show that $V_B+V_{\rm c}$ is invertible for the trivial field, at each momentum $p$ of the coarse lattice, $p_\mu\in(-\pi,\pi]$.

By \eqref{IX:free}, for $k\ne0$
\begin{equation}\label{IX:inv}
 D(k)^{-1}=\tfrac12-i\gamma\!\cdot\!v(k),\qquad v_\mu(k)=\frac{\sin k_\mu}{2(\omega_k+w-1)},
\end{equation}
where $\omega_k+w-1\ge w>0$. Let $p\ne0$. The places of the fine lattice see the $81$ momenta $k$ with $3k_\mu=p_\mu$ modulo $2\pi$, none of them zero. From $D\mathsf L=\mathsf TD_B$ one gets $1=\mathsf T^*\mathsf L=\mathsf T^*D^{-1}\mathsf TD_B$. Expand the constant on a cell in the plane waves. So
\[
 D_B(p)^{-1}=\tfrac12-i\gamma\!\cdot\!v_B,\qquad v_B=\sum_k\alpha_kv(k),\qquad \alpha_k=\prod_\mu\Big|\frac{1+e^{ik_\mu}+e^{2ik_\mu}}3\Big|^2=\prod_\mu\frac{\sin^2(p_\mu/2)}{9\sin^2(k_\mu/2)},
\]
with the first form where $k_\mu=0$. The $\alpha_k$ have the sum one.

\emph{Claim: $v_{B,\mu}$ has the sign of $\sin p_\mu$, and both are zero together.} If $p_\mu=0$, only $k_\mu=0$ has $\alpha_k\ne0$, and $v_{B,\mu}=0$. If $p_\mu=\pi$, then $k_\mu\in\{\frac\pi3,-\frac\pi3,\pi\}$, the first two cancel and $\sin\pi=0$. Let $0<p_\mu<\pi$. Fix the other components of $k$ with a nonzero weight. The three values of $k_\mu$ are, in increasing absolute value, $\frac{p_\mu}3$, $\frac{p_\mu-2\pi}3$, $\frac{p_\mu+2\pi}3$. Their contributions to $v_{B,\mu}$ have the signs $+,-,+$ and, up to a common factor, the sizes
\[
 \frac{\cot(\abs{k_\mu}/2)}{\omega_k+w-1} .
\]
The numerator decreases in $\abs{k_\mu}\in(0,\pi)$, and $\omega_k$ and $w$ increase. So the sizes decrease and the sum is positive. For $p_\mu<0$ reflect.

For a real vector $v$ the unitary that belongs to $D^{-1}=\frac12-i\gamma\!\cdot\!v$ is
\begin{equation}\label{IX:V}
 D-1=\frac{\frac14-\abs v^2+i\gamma\!\cdot\!v}{\frac14+\abs v^2} .
\end{equation}
So $V_B+V_{\rm c}=r+i\gamma\!\cdot\!y$ with real $r$ and $y=v_B(\frac14+\abs{v_B}^2)^{-1}+v(p)(\frac14+\abs{v(p)}^2)^{-1}$. If some $p_\mu\notin\{0,\pi\}$, then $y_\mu\ne0$ by the claim, and $(V_B+V_{\rm c})^*(V_B+V_{\rm c})=r^2+\abs y^2>0$. If all $p_\mu\in\{0,\pi\}$ and $p\ne0$, then $v_B=v(p)=0$ and $V_B+V_{\rm c}=2$. At $p=0$ the constants are in the kernel of $D$, so by (a) $D_B(0)=0$, as $D_{\rm c}(0)=0$, and $V_B+V_{\rm c}=-2$. The operators are continuous in $p$. So there is $b_0>0$ with $(V_B+V_{\rm c})^*(V_B+V_{\rm c})\ge b_0$.

\emph{(c) Small fields.} The links of $U_{\rm c}$ are paths of $U$. So $(V_B+V_{\rm c})^*(V_B+V_{\rm c})$ is a rule, and it is at least $b_0/2$ for small fields, by Lemma~\ref{IX:box} on functions on $3\Z^4$. Now work on $\mathcal F_\theta$, which has finite dimension on the torus. $V_B+V_{\rm c}=\gamma_5(\epsilon_B+\epsilon_{\rm c})$ is invertible. Suppose that $\Tr\epsilon_B>\Tr\epsilon_{\rm c}$. Then the dimensions of the eigenspaces $\{\epsilon_B=1\}$ and $\{\epsilon_{\rm c}=-1\}$ add up to more than that of the whole space. So they share a vector $v\ne0$, and $(\epsilon_B+\epsilon_{\rm c})v=0$, a contradiction. The case $<$ is the same. So $\ind D_B=\ind D_{\rm c}$ by \eqref{CH:ind}.
\end{proof}

\begin{corollary}\label{IX:step}
There is $\eps_3>0$ with the following property. Let $X$ be $\eps_3$-small on a torus with sides $3n_\mu$, and let $Y$ on the torus with sides $n_\mu$ have $d(Y_b,(X_{\rm c})_b)\le\eps_3$ for each bond $b$. Then $\ind D(X)=\ind D(Y)$.
\end{corollary}
\begin{proof}
$Y_b(t)=\exp(t\log(Y_b(X_{\rm c})_b^{-1}))(X_{\rm c})_b$ is a path from $X_{\rm c}$ to $Y$ with faces of size at most $9\eps_3+4\eps_3$. Use Lemma~\ref{IX:path} and Lemma~\ref{IX:coarse}.
\end{proof}

\subsection{Refinement}

\begin{lemma}\label{IX:refine}
There are $\eps_4>0$ and $C$ such that for $e\le\eps_4$ each $e$-small link field $U$ on a torus with sides $n_\mu$ is the coarse field of a field $U^{(1)}$ on the torus with sides $3n_\mu$ with faces of size at most $\frac e9(1+Ce)$.
\end{lemma}
\begin{proof}
Divide the bonds in one direction $a$ by three. At an old place $x$ let $A_x=U_a(x)$, and let the three new links from $x$ be $1,1,A_x$. For $j\ne a$ put
\[
 B_0=U_j(x),\qquad B_3=A_xU_j(x+e_a)A_{x+e_j}^{-1},\qquad B_s=\exp\big(\tfrac s3Z\big)B_0,\quad Z=\log(B_3B_0^{-1}).
\]
$B_3B_0^{-1}$ is the face of $U$ at $x$ in the plane $aj$. Let $B_s$, $s=0,1,2$, be the link in direction $j$ at the new place number $s$ above $x$. The new faces in the plane $aj$ are $B_{s+1}B_s^{-1}=\exp(Z/3)$, also for $s=2$, where the link $A$ enters. So these faces are divided by three exactly.

Let $j,k\ne a$. The face $H_s$ in the plane $jk$ in the layer $s$ is the product of four factors $B_s^{\pm1}$. Let $H(t)$ be the same product with $s/3$ replaced by $t\in[0,1]$. Move the links $B_0$ to the right. This gives
\[
 H(t)=e^{tZ_1}e^{tZ_2}e^{tZ_3}e^{tZ_4}H(0),\qquad\abs{Z_i}\le e,
\]
with conjugates $Z_i$ of $\pm Z$. $H(0)$ is a face of $U$, and $H(1)$ is $A_x$ times a face of $U$ times $A_x^{-1}$. By the formula of Campbell, Baker and Hausdorff $\log H(t)=\log H(0)+t\sum_iZ_i+O(e^2)$, uniformly in $t$. Eliminating $\sum_iZ_i$ at $t=1$ gives
\[
 \log H(t)=(1-t)\log H(0)+t\log H(1)+O(e^2).
\]
So the largest face in the plane $jk$ grows by at most $Ce^2$. Do this for the four directions one after the other. Each plane is divided by three twice and grows twice. The rule respects the old periods, and the products of new links along old bonds are the old links.
\end{proof}

Let $e_0\le\eps_4$ be small. Repeat the lemma. The field $U^{(r)}$ on the torus with sides $3^rn_\mu$ has faces of size at most $e_r$ with $e_{r+1}\le\frac{e_r}9(1+Ce_r)$, so
\begin{equation}\label{IX:faces}
 e_r\le9^{-r}e_0\exp\Big(C\sum_{r'<r}e_{r'}\Big)\le2\cdot9^{-r}e_0 .
\end{equation}

\subsection{The bundle of a small field}

\begin{proposition}\label{IX:bundle}
There is $\eps_*>0$ with the following property. Let $U$ be $\eps_*$-small on the torus with sides $n_\mu$, and $\Gamma=\prod n_\mu\Z$. There are a smooth principal $G$-bundle $P'$ over $\R^4/\Gamma$ and, for every smooth connection $\mathcal A$ on $P'$, a number $r_0$ such that for $r\ge r_0$ the samples $V^{(r)}$ of $\mathcal A$ on the lattice with spacing $3^{-r}$ satisfy $\ind D(U)=\ind D(V^{(r)})$.
\end{proposition}
\begin{proof}
Let $\eps_*\le\min(\eps_2,\eps_4)$ be so small that \eqref{IX:faces} holds for $e_0=\eps_*$. Regard $U^{(r)}$ as a $\Gamma$-periodic field on $\Lambda_r=3^{-r}\Z^4$. By Lemma~\ref{IX:coarse} $\ind D(U)=\ind D(U^{(r)})$ for all $r$. The transport along a path of bonds of $\Lambda_r$ is the same for all $U^{(r')}$, $r'\ge r$.

\emph{A frame.} For $p\in\Lambda_\infty=\bigcup\Lambda_r$ let $s(p)$ be the transport from $p$ to $0$ along the path that goes from $0$ to $p$ in the directions $1,2,3,4$ in this order. It does not depend on $r$. For neighbours $p,q$ in $\Lambda_r$ put $u^{(r)}(p,q)=s(p)U^{(r)}(p,q)s(q)^{-1}$. This is the transport around a loop that bounds at most three strips with at most $3\cdot3^r\varrho$ faces if $\abs{p_\nu}\le\varrho$. By \eqref{IX:size} and \eqref{IX:faces}
\begin{equation}\label{IX:links}
 \abs{u^{(r)}(p,q)}\le3\cdot3^r\varrho\cdot2\cdot9^{-r}e_0=6\varrho e_0\,3^{-r} .
\end{equation}

\emph{Transition functions.} For $t\in\Gamma$ put $g_t(p)=s(p+t)s(p)^{-1}$. Then $g_{t+t'}(p)=g_t(p+t')g_{t'}(p)$, and since $U^{(r)}$ is periodic
\begin{equation}\label{IX:law}
 u^{(r)}(p+t,q+t)=g_t(p)\,u^{(r)}(p,q)\,g_t(q)^{-1} .
\end{equation}
So $d(g_t(p),g_t(q))\le C_{\varrho,t}3^{-r}$ for neighbours in $\Lambda_r$, by \eqref{IX:links}. Two points of $\Lambda_\infty$ at a distance of order $3^{-r}$ are joined by a chain with a bounded number of steps in each $\Lambda_{r'}$, $r'\ge r$. The sum of $3^{-r'}$ over $r'\ge r$ is of order $3^{-r}$. So $g_t$ is Lipschitz on bounded parts of $\Lambda_\infty$. It extends to a locally Lipschitz map $\R^4\to G$, and the cocycle relation persists. So $(p,g)\sim(p+t,g_t(p)g)$ defines a principal $G$-bundle $P$ over $\R^4/\Gamma$.

\emph{A smooth model.} $P$ is isomorphic to a smooth bundle $P'$. Over $\R^4$ it is trivial. So there are a smooth cocycle $g'_t$ and a continuous map $h:\R^4\to G$ with $h(p+t)g_t(p)=g'_t(p)h(p)$. We make $h$ locally Lipschitz. Let $G$ be a group of unitary matrices, $\chi\ge0$ smooth with compact support and $\sum_t\chi(p+t)=1$, and $k$ a smooth matrix function that is uniformly close to $h$ on the support of $\chi$. Put
\[
 h_1(p)=\sum_{t\in\Gamma}\chi(p+t)\,g'_t(p)^{-1}k(p+t)g_t(p) .
\]
This is locally Lipschitz, it is uniformly close to $h$, and the cocycle relations give $h_1(p+t)g_t(p)=g'_t(p)h_1(p)$. Compose $h_1$ with the map to the nearest point of $G$ in the Hilbert-Schmidt norm. This map is smooth near $G$ and commutes with the multiplication by elements of $G$ on both sides. The result replaces $h$.

\emph{The path.} In the frame of $P'$ over $\R^4$ the samples $V^{(r)}(p,q)$ of $\mathcal A$ obey \eqref{IX:law} with $g'_t$, and $\abs{V^{(r)}(p,q)}\le C3^{-r}$ on bounded sets. The links $U'(p,q)=h(p)u^{(r)}(p,q)h(q)^{-1}$ obey the same law. By \eqref{IX:links} and the Lipschitz bound for $h$ also $\abs{U'(p,q)}\le C3^{-r}$. They are gauge equivalent to $U^{(r)}$. For large $r$ put
\[
 W_\tau(p,q)=\exp\big(\tau\log(U'(p,q)V^{(r)}(p,q)^{-1})\big)\,V^{(r)}(p,q),\qquad0\le\tau\le1 .
\]
The logarithm is conjugated by $g'_t(p)$ under the shift by $t$. So $W_\tau$ obeys the same law, and after a choice of a frame at each place of the torus it is a link field there. Its links have size $C3^{-r}$ near one period. So its faces have size $4C3^{-r}\le\eps_1$ for large $r$. Lemma~\ref{IX:path} gives $\ind D(U^{(r)})=\ind D(V^{(r)})$.
\end{proof}

\subsection{Fine lattices}

\begin{proposition}\label{IX:fine}
Let $\mathcal A$ be a smooth connection on a $G$-bundle over $\mathbb T=\R^4/\Gamma$, $\Gamma$ a product of periods in $n^{-1}\Z$, $V_n$ its samples on the lattice with spacing $1/n$, and $\mathcal D=\sum_\mu\gamma_\mu\nabla_\mu$ on spinors with values in the bundle associated to $V$. For $n\ge n(\mathcal A)$ and all signs $\ind D(V_n)=\dim\ker\mathcal D_+-\dim\ker\mathcal D_-$, where $\mathcal D_\pm$ is the restriction to $\gamma_5=\pm1$.
\end{proposition}
\begin{proof}
The continuum index is independent of the signs since a flat line has Chern character one. By Lemma~\ref{IX:path} take periodic signs. Write $D_n=D(V_n)$, $\norm v^2=n^{-4}\sum\abs{v(p)}^2$, and $\varphi_n$ for the restriction of a section. The faces of $V_n$ are $O(n^{-2})$, so \eqref{IX:gap} holds for large $n$.

\emph{(1) Consistency.} For a smooth section $\varphi$ one has $T_\mu\varphi_n=(\varphi+n^{-1}\nabla_\mu\varphi)_n+O(n^{-2})$. So $A\varphi_n=(-\varphi+n^{-1}\mathcal D\varphi)_n+O(n^{-2})$ and $A^*\varphi_n=(-\varphi-n^{-1}\mathcal D\varphi)_n+O(n^{-2})$, hence $A^*A\varphi_n=\varphi_n+O(n^{-2})$. With $x^{-1/2}-1=-(x-1)/(\sqrt x(\sqrt x+1))$ and \eqref{IX:gap} this gives $(A^*A)^{-1/2}\varphi_n=\varphi_n+O(n^{-2})$. So
\begin{equation}\label{IX:cons}
 nD_n\varphi_n=(\mathcal D\varphi)_n+O(1/n),\qquad nD_n^\dagger\varphi_n=-(\mathcal D\varphi)_n+O(1/n)
\end{equation}
in the norm. The second follows from $D_n^\dagger=\gamma_5D_n\gamma_5$.

\emph{(2) A lower bound.} We show
\begin{equation}\label{IX:garding}
 \norm{nD_nv}^2\ge c\,n^2\sum_\mu\norm{(T_\mu-1)v}^2-C\norm v^2 .
\end{equation}
For smooth $\vartheta$ the commutators with $A$ and $h$ are $O(1/n)$, and that with $Ah^l$ is at most $C(l+1)q^{l-1}/n$. So $\norm{[nD_n,\vartheta]}\le C$. Let $\sum_i\vartheta_i^2=1$ with $\vartheta_i$ supported in small balls $B_i$. Over a larger ball $B_i'$ choose a smooth frame, and continue the connection form from $B_i'$ to $\R^4$ with compact support. The links of its samples are $1+O(1/n)$. So its overlap operator differs from the one of the trivial field, $D_0$, by $O(1/n)$ in norm, by \eqref{IX:series}. On $w=\vartheta_iv$ it differs from $D_n$ only by the terms of \eqref{IX:series} with $l\ge cn$, which are $O(q^{cn})$. Hence $\norm{(D_n-D_0)w}\le\frac Cn\norm w$. By \eqref{IX:free}, $1\le\omega_k\le7$ and $D_0^*D_0=D_0+D_0^*$
\[
 D_0(k)^*D_0(k)=\frac{2(\omega_k+w-1)}{\omega_k}\ge\tfrac27w=\tfrac17\sum_\mu\abs{e^{ik_\mu}-1}^2 .
\]
So \eqref{IX:garding} holds for each $\vartheta_iv$, as the shifts of the frame are $T_\mu+O(1/n)$. Sum over $i$. All commutators cost $C\norm v^2$.

\emph{(3) Counting.} Let $\Lambda>0$ lie below the first nonzero eigenvalue of $\mathcal D^*\mathcal D=-\mathcal D^2$. Let $m_\pm=\dim\ker\mathcal D_\pm$ and let $N_\pm(n)$ be the number of eigenvalues of $n^2D_n^\dagger D_n$ in $[0,\Lambda]$ on the spinors with $\gamma_5=\pm1$. By \eqref{IX:cons} $\norm{nD_n\varphi_n}\to0$ uniformly on the unit ball of $\ker\mathcal D_\pm$. So $N_\pm(n)\ge m_\pm$ for large $n$.

Suppose that $N_+(n)\ge m:=m_++1$ for infinitely many $n$. Take orthonormal $v_n^1,\dots,v_n^m$ in the spectral subspace. Every unit vector $v_n$ in their span has $\norm{nD_nv_n}^2\le\Lambda$, so $n\norm{(T_\mu-1)v_n}\le C$ by \eqref{IX:garding}. Extend the $v^i_n$ in local smooth frames as constants on cells of side $1/n$. The change under a shift by $y$ is at most $C(\abs y^2+\abs y/n)^{1/2}+C\abs y$ in $L^2$. By the criterion of Kolmogorov and Riesz a subsequence converges in $L^2$ to orthonormal $v^1,\dots,v^m$ with $\gamma_5=1$. For a smooth $\varphi$ and $v_n=\sum c_iv_n^i\to v$ \eqref{IX:cons} gives
\[
 \langle nD_nv_n,\varphi_n\rangle=\langle v_n,nD_n^\dagger\varphi_n\rangle\to-\langle v,\mathcal D\varphi\rangle .
\]
So $\mathcal Dv\in L^2$ in the weak sense, with $\norm{\mathcal Dv}^2\le\Lambda\norm v^2$. $\mathcal D$ is elliptic, so $v$ is in its domain. Thus $\mathcal D^*\mathcal D$ has at least $m$ eigenvalues in $[0,\Lambda]$ on $\gamma_5=1$, but only $m_+$ of them exist. So $N_+(n)=m_+$ for large $n$, and in the same way $N_-(n)=m_-$. By \eqref{CH:ind}, with $\Lambda/n^2<4$, $\ind D_n=N_+(n)-N_-(n)$.
\end{proof}

\subsection{The index of a piece}

A principal $G$-bundle over the four-torus is trivial off a ball since
$G$ is connected with $\pi_1=\pi_2=0$. Its clutching class in $\pi_3(G)=\Z$
determines it. A long-root $\SU(2)$ generates this group
by Bott's calculation~\cite{Bott} and the explicit identification of the generator in~\cite[Section~8]{AHS}.
Thus the bundle comes from an $\SU(2)$-bundle. By the index theorem of Atiyah and Singer~\cite{AtiyahSinger} the twisted Dirac index on the
flat torus is the integral of $\mathrm{ch}_2$ up to orientation. Choose
the sign of the instanton number $Q$ so that the doublet has index $Q$.
The trace of the squared curvature on $V_k$ is $I_k$ times that on the doublet
by \eqref{qk:e:index}. Thus the index is $I_kQ$.

In particular on the highest root coroot the sum of squared root values is
$4\hv$. The values are $\pm2$ once each and otherwise $0,\pm1$. Hence
with $W_d$ the $d$-dimensional irreducible of $\SU(2)$,
\begin{equation}\label{IX:split}
 \fg_\C\simeq W_3\oplus(2\hv-4)W_2\oplus\text{trivial}.
\end{equation}
For the corresponding index and instanton parameter counts see~\cite[Section~8]{AHS} and~\cite{BCGW}.
The weights give index $4$ for $W_3$, hence $2\hv$ for $\fg_\C$.

\begin{proof}[Proof of Theorem~\ref{IX:T} and Proposition~\ref{P:index}]
Take the minimum threshold over the finitely many pieces.
The refinement and cocycle of Proposition~\ref{IX:bundle} use only $U$.
Apply Proposition~\ref{IX:fine} to a smooth connection on this same bundle
for every piece. The index just computed gives the formula. The bound
$C/q_0^2$ on filled chords implies smallness for large $q_0$.
For fine samples all cells are kept since their chords tend uniformly to zero.
\end{proof}

\section{The flow of the density}\label{fw:secA}\label{qk:S:step}

Use the conventions of Section~\ref{ind:conv} for units, cubes, columns, slots and systems. The letters (S) to (X) refer to Section~\ref{ind:list}.
All constants depend only on $G,\pi,K$ with the words and pin width fixed as in \eqref{eq:kernel}. First take one real isotypic part.

\subsection{The averaging rule}\label{fw:rule}

The kernel for the links at the step from $l$ to $l+1$ is $\widehat k_{b_l}$ of Proposition~\ref{ind:K}. The strengths $b_l$ are defined one after the other, $b_0=\beta$. On fields with small chords $\widehat k_b$ is the product over the coarse links $e$ of $e^{-bE_e(X,Y_e)}$, divided by its integral over $Y_e$. The function $E_e\ge0$ is analytic there, and its minimum over $Y_e$ is zero.

\emph{The transports of the matter.} In \eqref{CH:Q} we use this rule. Let $u\in B_x$, and let $W_1,\dots,W_q$ be the transports from $u$ to $3x$ along all shortest lattice paths. If all faces in the block have size at most $\delta_1$, a small number from $G$, then $\mathsf O_{x,u}$ is given by $R$ of the mean of $W_1,\dots,W_q$ in $G$, the minimizer of $\sum_id(W_i,W)^2$. Indeed all paths differ by a bounded number of faces. A minimizer lies in the same small ball up to a fixed enlargement by comparison at $W_1$. There the Hessian is uniformly positive by continuity from coincident points. Thus the minimizer is unique, is analytic in the links by the implicit function theorem, and commutes with gauge transformations, with the symmetries of the lattice and with $\sigma$. If some face is larger than $2\delta_1$, then $\tau$ selects one of the paths, with equal probabilities. In between, $\tau$ selects one of the two rules with a probability that is a smooth function of the sizes of the faces. So $\tau$ plays no role at fields with faces below $\delta_1$. Take the same seam sign on every path in the lifted cell. Choose the transition probability symmetric in the faces, for instance as a product of smooth cutoffs of the squared chords. Choose $\delta_1$ for uniqueness up to $2\delta_1$. We take $\rho$ so small that all fields in the regular charts of Section~\ref{fr:scales} have faces below $\min(\delta_{\rm f},\delta_1)$, and $v_0<\delta_1$.

\begin{remark}\label{fw:random}
At small faces the rule uses the mean in $G$ and no mixture of paths, because a mixture produces terms with four legs in the logarithm. For $Q_1=\eta_1\eta_2$ and $Q_2=\eta_3\eta_4$ the logarithm of $\frac12(e^{-Q_1}+e^{-Q_2})$ contains $-\frac14Q_1Q_2$.
\end{remark}

\emph{Several steps.} Let $i<j$ and $s=j-i$. At fixed links and $\tau$ the integral over the matter of the levels $i+1,\dots,j-1$ is Gaussian. By \eqref{CH:Q} the composition of the kernels \eqref{CH:K} is
\begin{equation}\label{fw:K}\matlabel{\label{qk:e:packet}}
 \mathcal K_{ij}(\eta\mid\lambda)=\mathsf c\,e^{-\frac12\xi^{\mathsf T}C\mathsf h\xi},
 \quad \xi=\eta-\mathsf c_0\mathsf Q\lambda,\qquad
 \mathsf Q=\mathsf Q_{j-1}\cdots\mathsf Q_i,\quad\mathsf Q\mathsf Q^{\mathsf T}=81^{-s}.
\end{equation}
Starting with mean factor one and noise zero, each step multiplies the
mean factor by $\sqrt{27z_l}$ and takes the noise coefficient $t$ to
$z_l(t+1)/3$ by \eqref{CH:Q}. The final factors are $\mathsf c_0$ and
$\mathsf h^{-1}$. For $z_l=1$ these give $\mathsf c_0=3^{3s/2}$ and
$\mathsf h=2/(1-3^{-s})$.

\emph{Filling.} Let $q\in3^{\mathbb N}$ be large. The field $Y^\natural$ is made from $Y$ as the filled copy in Section~\ref{S:lattice}, with the mesh $q$ and with $v_0$ in place of $\delta_{\rm f}$, where $v_0\le q^{-2}\le162\,v_0$. If a side is not a multiple of $q$, the mesh has intervals of lengths in $[q,2q]$ on it. So $Y^\natural=Y$ on the closed mesh cubes without a rough face, and all faces of $Y^\natural$ have size at most $C_\natural v_0$, with $C_\natural$ from $G$. The rule contains independent draws, one for each mesh cell, and commutes with gauge transformations and symmetries in law. For $G=\SU(2)$ a deterministic gauge-equivariant local filling is impossible by Proposition~\ref{mk:centre}. We fix the draws. Everything below holds for each value of the draws with the same constants.

\emph{Blocks.} $L_j=\lceil C_L\log b_j\rceil$. The lattice of level $j$ is divided into blocks. Each axis is divided into intervals with lengths between $L_j$ and $3L_j$, or is one interval if its period is shorter. Blocks are \emph{neighbours} if their closures meet. A set of blocks is connected if it is so for this relation. $\abs S$ is the number of blocks of $S$, and $S^{+m}$ adds $m$ layers of neighbours. A block is \emph{rough} if it contains a rough place. The \emph{clusters} of $Y$ are the connected components of its set of rough blocks. A tree of blocks with $e$ edges has the length $L_je$, and $t(S)$ is the length of the shortest tree of neighbours in $S$ that visits all its blocks. So $t(S)\le L_j\abs S$.

\subsection{Norms}\label{fw:norms}

$\abs f_\kappa$ is the sum of the absolute values of the coefficients of an element $f$ of the Grassmann algebra, with a factor $\kappa\ge1$ for each leg. So $\abs{fg}_\kappa\le\abs f_\kappa\abs g_\kappa$. For the density estimates take the supremum of this norm over orthonormal spin and colour frames at each site. This preserves the product bound. It costs at most $(4\dim K)^{n/2}$ on degree $n$ by the column sums. We use the same frame convention at entrance and exit, so the symmetry averages are contractions. All matrix row bounds below allow the corresponding fixed factor per substituted leg.

\emph{Regular fields.} Let $\rho$, $\widehat K$, $D$, $a_0$, $c_2$ be as in Part~I, and let $\mathcal D^{\rm r}_j$ be the set of fields with $\widehat K\le\frac12\,3^{-a_0}c_2D\rho$. It contains the fields with $K\le\rho$, and it is contained in the half domains of Part~I for all its types. We take $v_0=c_\natural\rho$ with a number $c_\natural$ from $G$ that is so small that all fields with faces at most $C_\natural v_0$ satisfy $K\le\rho/4$ and lie in $\mathcal D^{\rm r}_j$. So every quiet field and every $Y^\natural$ is in $\mathcal D^{\rm r}_j$.

\emph{Core terms.} A core term is a sum $F=\sum_xF_x(X,\lambda)$ of gauge invariant functions, covariant under the symmetries of the lattice, where $F_x$ reads links and legs in $Q_{L_j}(x)$. Let $F_{x,I}$ be the coefficient of the set $I$ of legs, in the frame at $x$, and $\partial_e$ derivatives in left coordinates of the link $e$, with the multilinear norm over unit directions. For $\nu>0$ and $\Xi\ge1$ let
\begin{equation}\label{fw:core}
\begin{aligned}
 N_q(F)&=\sup_{x,X}\sum_{e_1,\dots,e_q}\sum_Ie^{\nu d(x;e,I)}\kappa^{\abs I}\abs{\partial_{e_1}\cdots\partial_{e_q}F_{x,I}(X)}\\
 &\quad+\sup e^{\nu R}\sum_{e_1,\dots,e_q}\sum_I\kappa^{\abs I}\abs{\partial^q_eF_{x,I}(X)-\partial^q_eF_{x,I}(X')},\qquad
 [F]=\sum_{q=0}^{5}\Xi^{-q}N_q(F).
\end{aligned}
\end{equation}
$d(x;e,I)$ is the largest distance of an argument from $x$. The first supremum runs over sites and regular fields on the grids in question, including the infinite lattice for the local rules. Link sums run over oriented positive links and leg sums over finite sets of distinct generators. Compare after identifying the generators and links in the common cube in matching frames, with zero extension for unmatched indices outside. The second supremum is over $x$, $R\ge1$ and fields in $\mathcal D^{\rm r}_j$ that agree on $Q_R(x)$, on one torus or on two tori with any signs that contain this cube. It is part of $N_q$ for $q\le2$ only. For a kernel $E$ we write $[E]$ for the expression \eqref{fw:core} of $\frac12\lambda^{\mathsf T}CE\lambda$, also if the reads of $E$ are not compact. Similarly for $\norm\cdot$ below. The statement on the supports in \eqref{fw:reg} concerns the combined cores.

\emph{Long terms.} A long term is a sum $F=\sum_UF_U$ over connected sets $U$ of blocks, where $F_U$ is gauge invariant and reads links and legs in $U^{+1}$. With $\abs{F_U}_*=\sup_X\sum_{q\le12}\Xi^{-q}\sum_{e_1,\dots,e_q}\abs{\partial^q_eF_U(X)}_\kappa$ and $\omega>0$ let
\begin{equation}\label{fw:long}
 \{F\}=\sup_\beta\sum_{U\ni\beta}e^{8\omega L_j\abs U}\abs{F_U}_* ,
\end{equation}
the supremum over blocks $\beta$. In $\abs{\cdot}_*$ use all regular fields, $0\le q\le12$ and all ordered lists of $q$ links.

\emph{Scalar functions of the links} are measured by the norm $\norm\cdot$ of Part~I, its formula (\ref{ind:smoothnorm}). For the sum $b_j\mathsf C_j+g_j$ below we have besides the bounds of its condition (L3) for the derivatives up to order twelve. $c(g)$ is its coefficient of $\frac12\sum_p\abs{F_p}^2$, formula (\ref{ind:coef}), computed on the infinite lattice. So $c(W/2)=1$.
For the classical actions $\mathsf C_j$ themselves, at zero noise, the bound (L3) holds for the derivatives of every fixed order, with a constant that depends on the order. Indeed the proof of Lemma~\ref{ind:orders} applies with the order $n$ in place of twelve, if the rate $\nu/24$ in its Lemma~\ref{ind:chartS}(d) is replaced by $\nu/(2n)$. The derivatives of order $n\ge3$ of the leading term have the factor $C_\circ^nl^{3.1-2(n-1)}$, and all other terms contain lower orders only. We use this for $n\le24$.

\subsection{Classical parts}

$\mathsf C_j$ are the classical actions of Part~I for the start $W/2$, with $\mathsf C_j(1)=0$ and $c(\mathsf C_j)=1$. For $Y\in\mathcal D^{\rm r}_{l+1}$ let $\widehat X=\widehat X_l(Y)$ be the critical point of $\mathsf C_l(X)+\sum_eE_e(X,Y_e)$ near the copy of $Y$. It is unique up to gauge transformations. Put
\begin{equation}\label{fw:Dcl}
 D_0^{\rm cl}=D,\qquad D^{\rm cl}_{l+1}(Y)=3-243\,\mathsf Q\big(D^{\rm cl}_l(\widehat X)+81\mathsf Q^{\mathsf T}\mathsf Q\big)^{-1}\mathsf Q^{\mathsf T},\qquad\mathsf Q=\mathsf Q_{\widehat X}.
\end{equation}
This is the quadratic form that the integral over $\lambda$ with \eqref{CH:K} leaves if $z_l=1$. Here the filled copy of $X$ is $X$ itself. $D^0_j$ is $D^{\rm cl}_j$ at the trivial field, as a translation invariant kernel on $\Z^4$. For a field $Y$ on a torus with signs, $[D^0_j]_Y$ is the sum over the lifts of the second argument of the kernel $D^0_j$, with the transport of $Y$ along shortest paths of the covering, averaged over ties and with the signs of the seams that the path crosses.

\emph{The comparison chain} is the chain $m_l$ of \eqref{fw:m}, for numbers $c_1,c_2,\dots$ that are chosen with the strengths.

\emph{Prices.} For a cluster $Z$ of $Y$ let $Y_Z$ be $Y^\natural$ with the links restored to those of $Y$ that the filling has changed near $Z$, see Section~\ref{fr:columns}. Let $\mathcal S_Z$ be the system with free columns over the sites at distance at most $L_j/3$ from $Z$ and absent exterior. Put
\begin{equation}\label{fw:price}
 g_Z(Y)=\frac{m_j^{\mathcal S_Z}(Y_Z)}{m_j^{\mathcal S_Z}(Y^\natural)} .
\end{equation}

\subsection{The constants}\label{fw:consts}

After the constants of Part~I that stand before $s$ in its Table~\ref{ind:table}, the constants are chosen in the order
\begin{equation}\label{fw:order}
 \nu,\ k_0,\ A,\ u,\ s_0,\ \kappa,\ \Xi,\ \rho,\ v_0,\ \gamma,\ s_1,\ C_L,\ \omega,\ \mathsf G,\ \mathsf K,\ C_b,\ n_*,\ B_* .
\end{equation}
The constants of Part~I after $\rho$ are chosen after $v_0$ and before $\gamma$. Section~\ref{fr:scales} gives the conditions. A \emph{packet} is a string of $s$ steps, and $r=3^s$. The regular form uses packets of $s_0$ or $s_0-1$ steps, and the cover uses packets of $s_1$ steps. The levels below these lengths are reached by one packet from the level zero. $C_\circ$ and $C_D$ denote constants that do not depend on $s_0$ or any later constant. $C_r$ may depend on all constants up to $\omega$, and never on $\mathsf G,\mathsf K$ or $C_b$.

\subsection{The list}\label{fw:list}

\emph{Range.} A level $j$ is \emph{admissible} if $b_l\ge B_*$ for $l\le j$. The tori of level $j$ have sides of either parity, the shortest of which is $n_j\ge n_*$, and at most $e^{C_Tb_j}$ sites, $C_T=2+10/\delta_K$. The starting periods are multiples of $q_0$ and of $3^j$, and the mesh has its origin at zero. All signs are allowed except as specified in \ref{fw:l-iv}. The constants are independent of $\beta$, level, torus, signs, system and draws. In \eqref{fw:ext} the cap denoted by $\Lambda_j$ in Part~I is written $e^{c_0 b_j}$.

\begin{theorem}\label{fw:main}\label{qk:T:flow}
Assume \eqref{qk:e:window}. There are numbers $b_l,z_l,c_l$, the same for all tori and signs, and constants in the order \eqref{fw:order}, such that the following hold at every admissible level $j$.
\begin{enumerate}[label=\textup{(G\arabic*)},leftmargin=3em]
\item\label{fw:l-run} \emph{Strengths.} There is $\theta\in(0,1)$ such that for $l<j$
\begin{equation}\label{fw:drift}\matlabel{\label{qk:e:drift}}
 \abs{b_{l+1}-b_l+\delta_K}+\abs{c_{l+1}-\delta_0+\delta_K}
 \le C_b(\theta^l+1/b_l),\qquad
 \abs{z_l-1}+\abs{a_l-1}\le C_b/b_l .
\end{equation}
The noise bound holds also for $a_j$.

\item\label{fw:l-one} \emph{The constant at the trivial field.} Let $e^{\epsilon_j(T)\abs{\Lambda_j}}$ be the coefficient without legs of $P_j(1,\lambda)$ on the torus $T$. It is positive. With $\epsilon_0=0$ there are numbers $d_l$, which do not depend on the torus and the signs, such that for $1\le l\le j$
\begin{equation}\label{fw:eps}\matlabel{\label{qk:e:eps}}
 \abs{\epsilon_l(T)-81\,\epsilon_{l-1}(T)-d_l}\le C_b\,e^{-\gamma n_l},\qquad\abs{d_l}\le C_b\log b_l .
\end{equation}

\item\label{fw:l-reg} \emph{Regular form.} For $Y\in\mathcal D^{\rm r}_j$
\begin{equation}\label{fw:reg}\matlabel{\label{qk:e:regular}}
\begin{gathered}
 P_j(Y,\lambda)=e^{\epsilon_j(T)\abs{\Lambda_j}}\,e^{-\mathcal S_j(Y,\lambda)},\qquad \mathcal S_j(1,0)=0,\\
 \mathcal S_j=b_j\mathsf C_j(Y)+g_j(Y)+\tfrac12\lambda^{\mathsf T}C\big(D_j^{\rm cl}(Y)+E_j(Y)\big)\lambda+V_j(Y,\lambda)+\mathcal L_j(Y,\lambda).
\end{gathered}
\end{equation}
All terms are symmetric in the sense of \eqref{qk:e:sym} and have the reality $\mathsf K_{\rm spin}$ of Lemma~\ref{qk:L:exact}, with the divisions carried along. The three combined expressions $b_j\mathsf C_j+g_j$, $D_j^{\rm cl}+E_j$ and $V_j$ are core terms with zero, two and at least four legs. $\mathcal L_j$ is a long term, of even degree in $\lambda$. $g_j(1)=\mathcal L_j(1,0)=0$, $c(g_j)=0$, and the kernel $E_j(1)$ on $\Z^4$ has no term of first order $i\gamma\cdot p$ at zero momentum. The bounds are
\begin{equation}\label{fw:regb}
 \norm{g_j}\le\mathsf G,\qquad [E_j]\le\mathsf K/b_j,\qquad[V_j]\le\mathsf K/b_j,\qquad\{\mathcal L_j\}\le b_j^{-7}.
\end{equation}
In particular $\abs{\log\big(p_j(Y)/p_j(1)\big)+b_j\mathsf C_j(Y)}\le(C\mathsf G+1)\abs{\Lambda_j}$ for the coefficient $p_j$ without legs.

\item\label{fw:l-cl} \emph{The classical operator.} $[D_j^{\rm cl}]\le C_D\kappa^2$ on $\mathcal D^{\rm r}_j$. $D_j^{\rm cl}(Y)$ is the sum over the lifts of the kernel of the lift of $Y$. It satisfies $D^{\mathsf T}=CDC^{-1}$, $D^\dagger=\gamma_5D\gamma_5$ and $\operatorname{Re}\ang\lambda{D\lambda}\ge0$. If all faces of $Y$ have size at most $v\le v_0$, then
\begin{equation}\label{fw:curved}
 \sup_x\sum_{x'}e^{\nu d(x,x')}\abs{D_j^{\rm cl}(Y)-[D_j^0]_Y}(x,x')\le C_Dv .
\end{equation}
$D_j^{\rm cl}$ commutes with $\mathsf C$. The symbol of $D_j^0$ is scalar on colours and satisfies $\abs{D_j^0(p)-i\gamma\cdot p}\le C_D\abs p^2$ and $D^0_j(p)^\dagger D^0_j(p)\ge C_D^{-1}\abs p^2$ on $[-\pi,\pi]^4$, and $\{\gamma_5,D_j^0\}=D_j^0\gamma_5D_j^0$.

\item\label{fw:l-kernel} \emph{Kernels of a packet.} Let $i=j-s$ with $s_0-1\le s<2s_0$, or $i=0$ and $1\le s=j<2s_0$, and $r=3^s$. For $Y\in\mathcal D^{\rm r}_j$ let $\widehat X$ be its centre at level $i$, $\mathsf A=D_i^{\rm cl}(\widehat X)+\mathsf h\mathsf c_0^2\mathsf Q^{\mathsf T}\mathsf Q$ and $\mathsf M=\mathsf h\mathsf c_0\mathsf A^{-1}\mathsf Q^{\mathsf T}$. Then $\mathsf A$ is invertible, and with distances in units of level $j$
\begin{equation}\label{fw:rows}
\begin{gathered}
 \sup_x\sum_u\abs{\mathsf M(x,u)}e^{2\nu d(x,u)}\le C_\circ r^{-3/2},\qquad
 \sup_{x,\mu}\sum_u\abs{\nabla_\mu\mathsf M(x,u)}e^{2\nu d(x,u)}\le C_\circ(1+s)^4r^{-5/2},\\
 \sup_x\sum_{x'}\abs{\mathsf A^{-1}(x,x')}e^{2\nu d(x,x')}\le C_r .
\end{gathered}
\end{equation}
$\nabla_\mu$ is the covariant difference between neighbouring sites of level $i$. $C_\circ$ and $\nu$ do not depend on $s$.

\item\label{fw:l-mass} \emph{Mass.} Let $\widehat D_j$ be the full kernel with two legs of $\mathcal S_j(1,\cdot)$ and $\widehat V_{j,n}$ the part with $n\ge4$ legs. Use the incident norm of Proposition~\ref{P:flow}. The sum $m_j$ of the coefficients of $\widehat D_j-D_j^0$ in the row at the mesh origin over the displacements shorter than $n_j/4$, with the signs of the seams undone, is a multiple of the identity, and
\begin{equation}\label{fw:mass}
 \abs{m_j}\le C_b\sum_{n\ge4}\norm{\widehat V_{j,n}}+C_b\,e^{-\gamma n_j}/b_j\le 2C_b\mathsf K/b_j .
\end{equation}

\item\label{fw:l-chain} \emph{The comparison chain.} $c(-\log m_j)=b_j$ for the coefficient of the smooth action of $m_j$. All statements \textup{(S)} to \textup{(X)} of Subsection~\ref{ind:list} hold for the chain $(m_l)$ at level $j$, with the domain $v\le v_0/C$ in \textup{(C2)} and the least chord $y_*\le v_0/C$ in \textup{(P1)}. In \textup{(S3)} on a torus of least side $n$ the error on each side is $C\abs{\Lambda_j}e^{-cn}$. In \textup{(S5)} the first bound
 is replaced by \eqref{fw:drift}.

\item\label{fw:l-ext} \emph{Two exteriors.} Let $Z$ be a set of sites that lies in $n$ blocks, $g\ge L_j/32$, and let $Z_g$ be the set of sites at distance at most $g$ from $Z$. Let $Y=Y'$ off $Z$, let their common values on the band $Z_g\setminus Z$ have a completion with $K\le\rho/2$, and let $\mathcal S_1,\mathcal S_2$ be systems in which the columns over $Z_g$ are free, with output $Y$ or $Y'$ on $Z_g$ and any output elsewhere. They may belong to two tori. Then with a number $c_{\rm e}>0$ that depends on the constants before $C_L$ only
\begin{equation}\label{fw:ext}
 \Big|\log\frac{m_j^{\mathcal S_1}(Y)}{m_j^{\mathcal S_1}(Y')}-\log\frac{m_j^{\mathcal S_2}(Y)}{m_j^{\mathcal S_2}(Y')}\Big|\le n\,b_j^{C_\circ}\exp\{-c_{\rm e}\psi_{b_j}(\min(g,e^{c_0b_j})/2000)\}\le n\,b_j^{-10}.
\end{equation}

\item\label{fw:l-price} \emph{Rough regions.} $\gamma>0$ and $M_*$ depend on $v_0$ and not on $C_L$.
\begin{enumerate}[label=\textup{(\alph*)},nosep,leftmargin=1.6em]
\item Let $n(Y)$ be the number of rough blocks of $Y$. For each system in which the columns over $\mathsf Z^{+4}$ are free for all clusters $\mathsf Z$ of $Y$, in particular for the torus,
\begin{equation}\label{fw:comp}\matlabel{\label{qk:e:prices}}
 \Big|\log\frac{m_j^{\mathcal S}(Y)}{m_j^{\mathcal S}(Y^\natural)}-\sum_{\mathsf Z}\log g_{\mathsf Z}(Y)\Big|\le n(Y)\,b_j^{-9}.
\end{equation}
\item Let $U$ be a set of blocks and $\beta_1,\dots,\beta_n$ different blocks in $U$. Let the price cubes of all possible witnessing faces in the $\beta_a$ lie in $U$, for instance let $U$ be the whole torus. For every system in which the columns over $U^{+1}$ are free, and for every output off $U$,
\begin{equation}\label{fw:present}
 \int_{\beta_1,\dots,\beta_n\text{ rough}}m_j^{\mathcal S}(Y)\,dY_U\le e^{-\gamma b_jn}\int m_j^{\mathcal S}(Y)\,dY_U .
\end{equation}
\item Let $h\le j-r_0$, with the number $r_0$ of Part~I. For \emph{every} output $Y$, every system and every set of $n$ places $x$ of level $h$, of distance at least $M_*3^{r_0}$ from each other and from the links that are not free, the probability in the law of $m_j^{\mathcal S}$ at the output $Y$ that all these places are rough is at most $e^{-\gamma b_hn}$.
\end{enumerate}

\item\label{fw:l-all} \emph{All fields.} For every $Y$ and every value of the draws
\begin{equation}\label{fw:all}
 P_j(Y,\lambda)=e^{\epsilon_j(T)\abs{\Lambda_j}}\,e^{-\mathcal S_j(Y^\natural,\lambda)}\sum_\Gamma\prod_{S\in\Gamma}B^0_S(Y,\lambda).
\end{equation}
$\Gamma$ runs over the sets of connected sets of blocks that cover the rough blocks, such that each $S\in\Gamma$ contains a cluster, contains each cluster that it meets, and no two elements of $\Gamma$ meet or are neighbours. $B^0_S$ is even in $\lambda$ and reads links, draws and legs in $S^{+1}$. For each set $\mathcal Z$ of clusters, with $\mathsf n$ blocks together,
\begin{equation}\label{fw:Bb}
 \sum_S e^{4\omega t(S)}\sup_{Y,\,\text{draws}}
 \frac{\abs{B^0_S(Y)}_\kappa}{\prod_{Z\in\mathcal Z}g_Z(Y)}
 \le e^{\frac12\mathsf n\log^5b_j},
\end{equation}
where the division is fixed and $S$ runs over connected supports containing every cluster of $\mathcal Z$. For each $S$ take the supremum over fields with these clusters at the prescribed locations and no other cluster meeting $S$. Empty classes contribute zero. In particular, with $\abs T=\abs{\Lambda_j}$,
\begin{equation}\label{qk:e:allfields}
 \abs{P_j(Y,\cdot)}_1\le e^{\epsilon_j(T)\abs T}
 \abs{e^{-\mathcal S_j(Y^\natural,\cdot)}}_1\abs T^{\abs T}
 e^{\abs T\log^5 b_j}\prod_Z g_Z(Y).
\end{equation}

\item\label{fw:l-pos} \emph{Positivity.} Prescribe any values of any set of links at the levels $0,\dots,j$. Use $P_{0,\omega}$ for the integrand before the filling average. The integral of $P_{0,\omega}(X_0,\lambda_0)\prod_{l<j}\widehat k_{b_l}(X_{l+1}|X_l)\,\mathcal K(\lambda_{l+1}|X_l,\lambda_l)$ over all other links and over all spinors of the levels $0,\dots,j$ is nonnegative, for each value of $\omega$ and $\tau$. In particular $N_j(Y)=\int P_j(Y,\lambda)\,d\lambda\ge0$ for \emph{every} $Y$. At level zero $0\le N_0\le4^{\abs{\Lambda_0}\dim K}m_0$.

\item\label{fw:l-lift} \emph{Common lifts.} Let two tori of level $j$, with any signs, both contain the cube $Q_R(x)$, and match the blocks, the mesh and the draws in it. Undo the signs of the seams in the cube. Then $F_x(Y)$ and $F'_x(Y')$ differ by at most $e^{-\nu R}[F]$ in $\abs\cdot_\kappa$ for the core terms $F$ in \eqref{fw:reg}, if $Y=Y'$ in $Q_R(x)$. The functions $\mathcal L_{j,U}$ and $B^0_S$ are the same on the two tori for $U^{+1},S^{+1}\subset Q_R(x)$.

\item\label{fw:l-iv} \emph{Rough places of older levels.} Assume at least one antiperiodic direction, or $K=\fg$ with the adjoint action. Let the torus of level $j$ have at most $N$ sites and let $b_j\ge B_*(N)$. Then $Z(T)=\int N_j(Y)\,dY>0$, and for each $l\le j$ and each set $A$ of places of level $l$
\begin{equation}\label{fw:iv}
 \int_{A\text{ rough}}P_0\prod_{l'<j}\widehat k_{b_{l'}}\mathcal K\;\le\;C(N)\,e^{-\gamma'b_l\abs A}\,Z(T),
\end{equation}
where the integral is over the fields of all levels with $X_l$ rough at all places of $A$. $\gamma'>0$ does not depend on $N$.
\end{enumerate}

For several real isotypic parts the assertions hold with one $z_{l,\alpha}$,
$a_{l,\alpha}$ and $m_{j,\alpha}$ per part. The mass matrix is
$\sum_\alpha m_{j,\alpha}1_\alpha$. The slope of $E_j$ vanishes on each part.
Use maxima in the bounds on these numbers. In \eqref{fw:K} and
\eqref{fw:rows} use the diagonal matrices of the indicated factors.
There is one strength and one comparison chain.
\end{theorem}

The inequality \eqref{qk:e:allfields} follows from \eqref{fw:Bb} by summing first at
fixed partition of the clusters. There are at most $\abs T^{\abs T}$ such
partitions. For the auxiliary cover in Section~\ref{mk:sec} use its smaller
threshold throughout, also in the prices.

Clause (i) of Proposition~\ref{P:flow} is \ref{fw:l-reg} with \eqref{fw:curved}, where the two-leg and the many-leg parts of $\mathcal L_j$ are added to $E_j$ and $V_j$. Clause (ii) is \ref{fw:l-mass}, clause (iii) is \ref{fw:l-run}, and clause (iv) is \ref{fw:l-iv}.

\section{The comparison chain and its prices}\label{fw:secB}

This section proves \ref{fw:l-chain}, \ref{fw:l-ext}, \ref{fw:l-price} and \ref{fw:l-pos} of Theorem~\ref{fw:main} at the level $j$. Except for the value of $c_j$, these statements concern the links only.

\subsection{The comparison chain}

\emph{Proof of \ref{fw:l-chain}.} Let $b_1,\dots,b_j$ be the strengths of the density with the matter. They and the kernels $\widehat k_{b_l}$, $l<j$, do not depend on $c_j$. By the smooth recursion at $j-1$ the coefficient of $m_j$ is $b_{j-1}+c(U_{j-1})+c_j$. So there is exactly one $c_j$ for which it is $b_j$. By \ref{fw:l-run}, which is proved in Section~\ref{fw:secG} using only earlier comparison densities as in Lemma~\ref{fr:order}, $c_j=b_j-b_{j-1}+\delta_0+O(\theta^j+1/b_j)$, so $\abs{c_j-\delta_0+\delta_K}\le C_b(\theta^j+1/b_j)$, and $b_{l'}-b_l\ge\frac12\delta_K(l-l')-C$. Proposition~\ref{fw:mchain} applies with $d_0=\frac12\delta_K$. The domain in (C2) and the number $y_*$ are free in Table~\ref{ind:table}, as long as they are chosen after $\rho$. \qed

\subsection{Two exteriors}

\emph{Proof of \ref{fw:l-ext}.} Apply the recursion of Proposition~\ref{ind:exch}
to the band $Z_g\setminus Z$, with distance measured from $Z$. Use the
given completion within the volume bound of Section~\ref{fw:list}.
For $B_*$ large the width exceeds $270R+C$. We give the count replacing
the volume in \eqref{ind:Drec}.

At age $a=0,\ldots,j-1$ write $b=b_{j-a-1}$ and let $H$ be the smaller
of the two successive caps $e^{c_0 b_l}$. Use $t=t_a$ from the width
calculation there. For the cells of $\mathsf I$ the error per cell in (a)
is at most $Cb e^{-c_F\psi_b(\min(t,H)/4)}$. There are at most
$Cn81^a(L_j+g+1)^4$ of them since the band stays over $Z_g$.
Outside $\mathsf I$ only the references occur. At distance $y\ge t$
from the core use $y$ for $t$ in their comparison in (a). Indeed on
the cube of radius $\min(y,H)/2$ the exchange rule identifies the
outputs, and the centres differ by $Ce^{-cy/2}$. The argument of (a)
gives $Cb e^{-c_F\psi_b(\min(y,H)/4)}$. This also bounds each term in
(f). Up to distance $y+1$ there are at most
$Cn81^a(L_j+g+1+y)^4$ cells.

For $t\le H$, $g\le C(t+1)$. Sum the terms below the cap, retaining
half the exponent at $t$. The rest costs at most a polynomial in $b$,
since $\sum_{y\ge0}(1+y)^4 e^{-c_F\psi_b(y/4)/2}\le C b^5$,
by splitting the integer sum at $4b$. For terms at the cap use the full
volume $81^a e^{C_T b_j}$ and $\psi_b(H/4)\ge c_0 b^2/2$.
Half the exponent pays for $e^{C_T b_j}$ since
$b\ge b_j+\delta_K a/2-C$. This includes the case $t>H$.
Now \eqref{ind:agesum} with rate $c_F/4$ sums the ages. The spare
quarter absorbs the polynomial in $b\le b_j+C(a+1)$ beyond a fixed
power of $b_j$, since $t_a$ grows at least as $(4/3)^a g/500$
and the cap grows exponentially in $a$. This gives \eqref{fw:ext}
with $c_{\rm e}=c_F/4$, also on two tori by the same exchange.
Choose $C_L$ after this rate for the last inequality. \qed

\subsection{Prices}

\emph{Proof of \ref{fw:l-price}\textup{(a)}.} $Y$ and $Y^\natural$ differ only at links at distance at most $4q$ from a rough place. Let $Z_1,\dots,Z_k$ be the clusters, and let $Y^{(a)}$ be $Y$ at distance at most $4q$ from $Z_1,\dots,Z_a$ and $Y^\natural$ elsewhere. So $Y^{(0)}=Y^\natural$ and $Y^{(k)}=Y$. Different clusters are not neighbours, so their distance is at least $L_j$. At distance at most $L_j/32+4q$ from $Z_a$ no other cluster occurs, and the faces of $Y^{(a)}$ and $Y^{(a-1)}$ outside the $4q$-neighbourhood of $Z_a$ have size at most $C_\natural v_0$ there, which means $K\le\rho/4$. The columns over this region are free in $\mathcal S$ and in $\mathcal S_{Z_a}$. Apply \ref{fw:l-ext} with the $4q$-neighbourhood of $Z_a$, which lies in $81\abs{Z_a}$ blocks, with $g=L_j/32$, to the pair $Y^{(a)},Y^{(a-1)}$ in $\mathcal S$ and the pair $Y_{Z_a},Y^\natural$ in $\mathcal S_{Z_a}$. The two pairs agree at distance at most $L_j/32$ from the changed region. So
\[
 \Big|\log\frac{m_j^{\mathcal S}(Y^{(a)})}{m_j^{\mathcal S}(Y^{(a-1)})}-\log g_{Z_a}(Y)\Big|\le81\abs{Z_a}b_j^{-10}.
\]
Add over $a$. \qed

\emph{Proof of \ref{fw:l-price}\textup{(b)}.} The graph of neighbours has degree at most $80$. So there are $n'\ge n/81$ blocks among the $\beta_a$ no two of which are neighbours. Each of them has a place with a face of size above $v_0$. There are at most $(3L_j)^4$ places and $24$ incident faces at each. Fix the faces $f_1,\dots,f_{n'}$. Their mutual distances are at least $L_j-2$, which is above $2F(v_0)$, and the free radius of each is at least $L_j-2\ge M+F$. Condition on all links off $Q_F(f_a)$ for one $a$ after the other. By (P1) for the chain $m$, which holds in every system, the probability that the chords at all $f_a$ exceed $v_0$ is at most $e^{-\gamma(v_0)b_jn'}$. Here a face of size above $v_0$ has a chord above $v_0\ge y_*$. The sum over the faces costs $(1944L_j^4)^{n'}\le e^{\frac12\gamma(v_0)b_jn'}$. So \eqref{fw:present} holds with $\gamma=\gamma(v_0)/162$. \qed

\emph{Proof of \ref{fw:l-price}\textup{(c)}.} Let $h'=h+r_0\le j$. Given the field $X_{h'}$ and the prescribed links the fields of the levels below $h'$ have the law of a system of level $h'$ at the output $X_{h'}$, and they do not see $Y$. So it is enough to take $j=h'$ and to have a bound for every output $X_{h'}$. This is (P2) for $m_{h'}$, with the domain $v\le v_0/C$ of (C2), such that a place with a face above $v_0$ has a chord above $v$. By the remark after the list in Part~I the bounds (P2) at places with mutual distance above $2M$ multiply. Decrease $\gamma$ once more. \qed

\begin{corollary}\label{fw:cor-present}
Let $\beta_1,\dots,\beta_n$ be different blocks. Then
\begin{equation}\label{fw:majorant}
 \int_{\beta_1,\dots,\beta_n\text{ rough}}m_j(Y^\natural)\prod_Zg_Z(Y)\,dY\le e^{-\frac12\gamma b_jn}\big(1+e^{-\frac12\gamma b_j}\big)^{\abs{\Lambda_j}}\int m_j(Y)\,dY ,
\end{equation}
and on a torus with at most $N$ sites and $b_j\ge B_*(N)$
\begin{equation}\label{fw:mtotal}
 \int m_j(Y)\,dY\le2e^{C_rN(1+\mathsf G)}\,m_j(1).
\end{equation}
\end{corollary}
\begin{proof}
By \eqref{fw:comp} the integrand in \eqref{fw:majorant} is at most $e^{n(Y)b_j^{-9}}m_j(Y)$. Let $\beta_1,\dots,\beta_{n+k}$ be all rough blocks of $Y$. By \eqref{fw:present} the fields with this set of rough blocks contribute at most $e^{(b_j^{-9}-\gamma b_j)(n+k)}\int m_j$, and $b_j^{-9}\le\frac12\gamma b_j$. The sum over the sets of $k$ further blocks, for all $k$, is at most $(1+e^{-\frac12\gamma b_j})^{\abs{\Lambda_j}}$. For \eqref{fw:mtotal}, by \eqref{fw:present} with $n=1$ the fields with a rough block contribute at most $Ne^{-\gamma b_j}\le\frac12$ of the integral. At quiet $Y$ one has $-\log(m_j(Y)/m_j(1))\ge b_j\mathsf C_j(Y)-C(1+\mathsf G)N-Ne^{-\kappa b_j/2}$ by (S) and (D), and $\mathsf C_j\ge0$ there. Haar measure has total mass one.
\end{proof}

\subsection{The sign}

\emph{Proof of \ref{fw:l-pos}.} Fix all links, $\omega$ and $\tau$. Integrate over the spinors, first over $\lambda_j$, then $\lambda_{j-1}$, and so on. By \eqref{CH:K} each kernel $\mathcal K$ has integral one in its first argument for every value of the second. What remains is $\int P_{0,\omega}(X_0,\lambda)\,d\lambda=e^{-\beta W(X_0)/2}\Pf(CD(\Phi_\omega X_0))/\Pf(C)$, which is nonnegative by Lemma~\ref{fw:pf} and at most $4^{\abs{\Lambda_0}\dim K}m_0(X_0)$. The kernels of the links are nonnegative. The integral over the links, $\omega$ and $\tau$ keeps the sign. \qed

So the joint law of the links of all levels, with the spinors integrated, is a positive measure. Its value depends on the signs of the torus.

\section{The quadratic part of the matter}\label{fw:secC}

Take $z_l=1$. At trivial links every operator below acts on spins and places tensored with the identity on $\KC$. At arbitrary links the classical recursion \eqref{fw:Dcl} commutes with $\mathsf C$ by induction. \emph{Rows at rate $u$} of a kernel are the sums of the norms of its entries with the weight $e^{u\,\mathrm{dist}}$, one index fixed, and likewise columns. $\varepsilon$ stands for numbers that tend to zero as $\rho\to0$ at fixed $s$.

\subsection{The trivial field}

\begin{lemma}\label{fw:free}
There are $\sigma>0$ and $C_\circ$ from $G,\pi,K$ and the averaging rule such that for all $j$ and $s\ge1$, $i=j-s\ge0$, $r=3^s$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item For $p\ne0$, $D_j^0(p)^{-1}=\frac12-i\gamma\cdot v_j(p)$ with a real odd vector $v_j$, and $\abs{v_j(p)}\le C_\circ/\abs p$ on $[-\pi,\pi]^4$. $D_j^0$ is analytic and bounded by $C_\circ$ for $\abs{\operatorname{Im}p_\mu}\le4\sigma$, and $\abs{D^0_j(p)-i\gamma\cdot p}\le C_\circ\abs p^2$.
\item \eqref{fw:rows} holds at the trivial field with $4\sigma$ in place of $2\nu$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) First take $D$ invertible. By the formula for the inverse of a Schur complement the map in \eqref{fw:Dcl} is $D^{-1}\mapsto27\mathsf QD^{-1}\mathsf Q^{\mathsf T}+\frac13$. By \eqref{IX:inv} $D^0_0(k)^{-1}=\frac12-i\gamma\cdot v(k)$. The number $\frac12$ is fixed by the map, since $27\cdot\frac1{81}\cdot\frac12+\frac13=\frac12$. The means of $j$ steps compose to the mean over a cube of side $l=3^j$. So
\begin{equation}\label{fw:vj}
 v_j(p)=l^{-1}\sum_{k\bmod l}F_k(p)^2\,v(u_k),\qquad u_k=\frac{p+2\pi k}l,\quad F_k=\prod_\mu\frac{\sin(lu_{k,\mu}/2)}{l\sin(u_{k,\mu}/2)},
\end{equation}
with $k$ centred modulo $l$. By \eqref{IX:inv} and \eqref{IX:free}
\[
 v_\mu(u)=\frac{\sin u_\mu}{2(\omega_u+w-1)},\qquad \omega_u+w-1=\frac{\sum_\mu\sin^2u_\mu}{\omega_u+1-w}.
\]
The second equality is used near zero. Thus $v$ is analytic off the zero $u=0$, $\abs{v(u)}\le C/\abs u$ if $\abs{\operatorname{Im}u}\le c\abs{\operatorname{Re}u}$, and $v(u)=u/u^2+O(\abs u)$.

In a strip of fixed width $\abs{F_k}\le C\prod_\mu(1+\abs{k_\mu})^{-1}$. The terms with $k\ne0$ in \eqref{fw:vj} are analytic there, and their sum is at most $C\sum_k(1+\abs k)^{-1}\prod_\mu(1+\abs{k_\mu})^{-2}\le C$. Call it $G(p)$. The term $k=0$ has in $-i\gamma\cdot v$ the inverse $N(p)=l\,F_0^{-2}\,(-i\gamma\cdot v(p/l))^{-1}$. Section~\ref{fr:jets} inverts it in a fixed ball about zero, where $N$ is analytic and $N(p)=i\gamma\cdot p+O(\abs p^2)$ uniformly in $l$, and bounds $D_j^0$ directly outside the ball. This gives the strip for $D_j^0$ and its expansion at zero, and $\abs{v_j}\le C/\abs p$ is the sum of the two bounds.

(b) On a wave of momentum $p$ of the level $j$ the mean of $\lambda$ given $\eta$ is the cross covariance times the inverse of the covariance of $\eta$. So $\mathsf M\eta$ has at $u_k=(p+2\pi k)/r$, now with $l=r$, the amplitude
\begin{equation}\label{fw:Mk}
 \mathsf M_k(p)=r^{-5/2}F_k(p)\,D_i^0(u_k)^{-1}D_j^0(p).
\end{equation}
For $k\ne0$ it is at most $C_\circ r^{-3/2}(1+\abs k)^{-1}\prod_\mu(1+\abs{k_\mu})^{-1}$ in a strip, by (a). For $k=0$ write $D_i^0(p/r)^{-1}D_j^0(p)$ with the formula above at the level $i$ and at the level $j$. The central product identity of Section~\ref{fr:jets} cancels the poles, and it is analytic and at most $C_\circ r$. The sum of $(1+\abs k)^{-1}\prod(1+\abs{k_\mu})^{-1}$ over the shell $\abs k\approx2^u$ is at most $C2^{-u}(1+u)^3$. So $\sum_k\abs{\mathsf M_k}\le C_\circ r^{-3/2}$. One difference in $x$ costs $C(1+\abs k)/r$, and $\sum_{\abs k\le Cr}\prod(1+\abs{k_\mu})^{-1}\le C(1+s)^4$. The sum over $k$ of $e^{iu_k\cdot x}\mathsf M_k(p)$ is periodic in $p$. After decreasing $\sigma$ shift its contour by $5\sigma$ along $x/r-u$. This gives the first two bounds.

$\mathsf A^{-1}$ is the conditional covariance. On the fibre of $p$ it is
\[
 D_i^0(u_k)^{-1}\delta_{kk'}-r^{-1}F_kF_{k'}D_i^0(u_k)^{-1}D_j^0(p)D_i^0(u_{k'})^{-1}.
\]
For $p\ne0$ put $a=D_i^0(p/r)^{-1}$. Then $D_j^0(p)^{-1}=r^{-1}F_0^2a+b$, where $b$ contains the terms $k\ne0$ and the noise, so $b$ is analytic and bounded. The entry $k=k'=0$ is $a-r^{-1}F_0^2aD_j^0a=aD^0_jb$. It has no pole. The same holds for the entries with one index zero. So the matrix with $r^4$ rows is analytic in the strip and bounded by $C_r$.
\end{proof}

\subsection{The centres}

\begin{lemma}\label{fw:centre}
Let $Y\in\mathcal D_j^{\rm r}$, $s\ge1$ with $r=3^s>100$, and let $\widehat X$ be the centre of level $i=j-s$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $K(\widehat X)\le(C_\circ r^{-2}+\varepsilon)K(Y)$, and $\widehat X\in\mathcal D^{\rm r}_i$.
\item Modulo covariant gradients the derivative of $\widehat X$ in $Y$ has at a fine link $e$, $d=d(x,e)$, a row with $\sum_{e'}e^{\nu d(e',[x])}\abs{(\partial\widehat X)_{ee'}}\le(C_\circ r^{-2}+\varepsilon)(1+d)^2e^{2\nu d/r}+\varepsilon e^{\nu d/24}$. The derivatives of orders two to eleven have rows at most $C_r$ at the rate $2\nu$.
\item If $Y=Y'$ on $Q_R([x])$, also on two tori, then the values of $\widehat X$ near $x$ differ in the frame at $x$ by at most $C_r\rho e^{-c\sigma R}$. $\widehat X$ of a periodic field is the centre of its lift.
\end{enumerate}
\end{lemma}
\begin{proof}
$\widehat X$ is the image of $Y$ under $s$ charts, formula (\ref{ind:smchart}), in which the noise of each level is the critical value $z_*$ of Proposition~\ref{ind:stat}(e), for the action $\mathsf C_l$ and $b=\infty$. By this proposition $\abs{z_*}\le C\widehat K^2$ and $\abs{\partial z_*}\le C\widehat K^{1/2}$ in rows, up to $e^{-cn}$, which drops out on lifting to larger covers. Indeed the classical recursion starts with the plaquette sum. At each step the lifted stationary field solves the same local critical equations, by summing the differentiated rows over images, and uniqueness identifies it with the new stationary field. Equivalently one can first take the stationary field on the infinite lift, where uniqueness makes it periodic. Thus the estimates with no additive error hold on every torus. By part (c) of the proposition the higher derivatives have bounded rows. So (a) is the bound (\ref{ind:contr}) for the string of charts with this noise, with $\widehat K(\widehat X)\le\vartheta\widehat K(Y)+C\widehat K(Y)^2$, and (b) is Lemma~\ref{ind:chartS}(c), (d). (c) is Proposition~\ref{ind:stat}(d) without noise, and uniqueness of the critical point.
\end{proof}

\subsection{Curved fields}

\begin{lemma}\label{fw:curvedA}
Let \ref{fw:l-cl} hold at the level $i=j-s$, except for \eqref{fw:curved}, which is replaced by the bound $\Delta_i$ for the left side at all fields of $\mathcal D_i^{\rm r}$ with $K\le C_\circ K(Y)$. Let $\Delta_i\le\varepsilon$. Then $\mathsf A$ is invertible, \eqref{fw:rows} holds with constants twice as large, and
\begin{equation}\label{fw:MminusM}
 \mathsf M-[\mathsf M^0]_{\widehat X},\quad\mathsf A^{-1}-[(\mathsf A^0)^{-1}]_{\widehat X}\quad\text{have rows at $2\nu$ at most }C_r(K(Y)+\Delta_i).
\end{equation}
\end{lemma}
\begin{proof}
Here $[\,\cdot\,]_X$ transports the entries along shortest paths and sums over the lifts with the signs of the seams, and the superscript $0$ denotes the trivial field. Paths with the same ends and lengths at most $d$ differ by at most $Cd^2$ conjugated faces. So the product of two transported kernels is the transported product up to $C(1+d)^2K(X)$ in the entries, and $\mathsf Q^{\mathsf T}\mathsf Q$ is the transported kernel up to $C_rK(\widehat X)$. Hence $\mathsf A(\widehat X)\,[(\mathsf A^0)^{-1}]_{\widehat X}=1+\mathsf R$, where $\mathsf R$ has rows at $2\nu$ at most $C_r(K(Y)+\Delta_i)\le\varepsilon$, for $\nu$ small after $\sigma$. The same holds for the product in the other order. So $\mathsf A^{-1}=[(\mathsf A^0)^{-1}]_{\widehat X}(1+\mathsf R)^{-1}$, and $\mathsf M=\mathsf h\mathsf c_0\mathsf A^{-1}\mathsf Q^{\mathsf T}$. Use Lemma~\ref{fw:free}(b). For the differences $\nabla_\mu\mathsf M$ the same argument applies.
\end{proof}

\emph{Proof of \ref{fw:l-cl} and \ref{fw:l-kernel}.} At the level zero Proposition~\ref{mk:initial} and Section~\ref{fr:jets} give exponential rows of $D_0^{\rm cl}=D$ on small fields, with all derivatives in the links, and the bound \eqref{fw:curved}. $D$ is the sum over the lifts.

\emph{Algebra.} $\mathsf Q$ is real and commutes with $\gamma_\mu$ and $C$. So $D^{\mathsf T}=CDC^{-1}$ and $D^\dagger=\gamma_5D\gamma_5$ pass to the next level. If $D$ is invertible with $\operatorname{Re}D^{-1}\ge0$, then the next inverse $27\mathsf QD^{-1}\mathsf Q^{\mathsf T}+\frac13$ has a positive real part, and so has its inverse. Apply this to $D+t$, $t\downarrow0$. The kernel on a torus is the sum over the lifts at each level, because the decaying inverse of $\mathsf A$ on the lift, summed over the lifts, is the inverse on the torus, and by Lemma~\ref{fw:centre}(c). The statements on the symbol of $D_j^0$ follow from Lemma~\ref{fw:free}(a). Indeed $(D_j^{0\dagger}D_j^0)^{-1}=\frac14+\abs{v_j}^2\le C/\abs p^2$, and the relation with $\gamma_5$ is $D^{-1}+\gamma_5D^{-1}\gamma_5=1$.

\emph{The curvature bound.} Choose a number $t$ of steps, $r=3^t$, that depends on $C_\circ$ only. Let $\mathsf L_i$ be the least number such that the left side of \eqref{fw:curved} at the level $i$ is at most $\mathsf L_iv$ for all fields of $\mathcal D_i^{\rm r}$ with $K\le v$. Put $\delta=\mathsf A(\widehat X)-[\mathsf A^0]_{\widehat X}$. Its rows at $\nu$ are at most $\mathsf L_iK(\widehat X)+C_rK(\widehat X)$. Since $D^{\rm cl}_j(Y)=\mathsf h-\mathsf h^2\mathsf c_0^2\mathsf Q\mathsf A^{-1}\mathsf Q^{\mathsf T}$, and the same formula with transported kernels gives $[D_j^0]_Y$ up to $C_rv$,
\begin{equation}\label{fw:resolv}
 D_j^{\rm cl}(Y)-[D_j^0]_Y=\widetilde{\mathsf M}^{\mathsf T}\delta\,\mathsf M^{(0)}+O\big(C_rv+C_r\mathsf L_i^2v^2\big),\qquad \widetilde{\mathsf M}=C\mathsf M^{(0)}C^{-1},\quad\mathsf M^{(0)}=[\mathsf M^0]_{\widehat X}.
\end{equation}
$\widetilde{\mathsf M}$ has the bounds of $\mathsf M^{(0)}$. Its columns are at most $r^4$ times $C_\circ r^{-3/2}$. So the rows of the product are at most $C_\circ r^{4-3}(\mathsf L_i+C_r)K(\widehat X)$, and with Lemma~\ref{fw:centre}(a)
\[
 \mathsf L_j\le C_\circ r^{-1}\mathsf L_i+C_r+\varepsilon(1+\mathsf L_i)^2 .
\]
Fix $r$ with $C_\circ r^{-1}\le\frac14$. So $\mathsf L_j\le C_D$ for all $j$, for $\rho$ small, and $\Delta_i\le C_DC_\circ\rho$ in Lemma~\ref{fw:curvedA}. This proves \eqref{fw:curved} and, for each $s<2s_0$ and $\rho$ small after $s_0$, \eqref{fw:rows}.

\emph{The norm $[D_j^{\rm cl}]$.} $N_0$ is bounded by what was shown, with the factor $\kappa^2$ of the two legs. Let $1\le q\le5$. The derivative of order $q$ of $D_j^{\rm cl}=\mathsf h-\mathsf h^2\mathsf c_0^2\mathsf Q\mathsf A^{-1}\mathsf Q^{\mathsf T}$ contains the order $q$ of $D_i^{\rm cl}$ once, in $\widetilde{\mathsf M}^{\mathsf T}\,\partial^qD_i^{\rm cl}[\partial\widehat X,\dots,\partial\widehat X]\,\mathsf M$. All other terms contain lower orders, or derivatives of $\mathsf Q$. By Lemma~\ref{fw:subst} below with $n=2$ the first is at most $C_\circ^{q}r^{1-2q}N_q(D_i^{\rm cl})+\varepsilon N_q(D_i^{\rm cl})$ up to lower orders. So $N_q(D_j^{\rm cl})\le\frac12N_q(D_i^{\rm cl})+C_r(N_0,\dots,N_{q-1})$ for the $r$ chosen, and all $N_q$ are bounded, one after the other. The agreement in \eqref{fw:core} holds at the rate $\lambda$ of Part~I, $\nu\ll\lambda\ll\sigma$, by the same recursion. If $Y=Y'$ on $Q_R(y)$, then by Lemma~\ref{fw:centre}(c) the fields $\widehat X$ agree up to $C_r\rho e^{-c\sigma R}$ within $2R$ fine units about the sites over $y$, and $D_i^{\rm cl}$ changes by at most its constant times $e^{-2\lambda R}$. The derivatives of the difference for $q\le2$ follow by interpolation with the order five, formula (\ref{ind:interp}), at the rate $\frac35\lambda\ge\nu$. \qed

\subsection{Substitution of the centres}

\begin{lemma}\label{fw:subst}
Let $F=\sum_xF_x(X,\lambda)$ be a gauge invariant local function on $\mathcal D_i^{\rm r}$ with $n\ge2$ legs in each term and $N_q(F)<\infty$ for $q\le5$, and let $F'(Y,\eta)=\sum_xF_x(\widehat X,\mathsf M\eta)$, where the terms with $x$ over $y$ are collected in $F'_y$. Then for $0\le q\le5$
\begin{equation}\label{fw:substb}
 N_q(F')\le\big\{C_\circ^q\,r^{4-2q}(C_\circ r^{-3/2})^n+\varepsilon2^{-n}\big\}N_q(F)+C_r2^{-n}\sum_{q'<q}N_{q'}(F).
\end{equation}
Here $N_q$ is the first sum in \eqref{fw:core}. The agreement is in Lemma~\ref{fr:orders}.
\end{lemma}
\begin{proof}
\emph{Weights.} Distances of level $j$ are $r^{-1}$ times those of level $i$. Let $x$ lie over $y$. An argument $e'$ of $F'$ enters through an argument $e$ of $F_x$ and a kernel. So $d(y,e')\le1+r^{-1}d(x,e)+d([e],e')$. The largest of these distances is at most $1+r^{-1}\max_ed(x,e)$ plus the sum of the distances in the kernels. Each kernel carries the rate $2\nu$ or the weight in Lemma~\ref{fw:centre}(b).

\emph{$q=0$.} Each leg of $F_x$ is replaced by a row of $\mathsf M$, at most $C_\circ r^{-3/2}$ by \eqref{fw:rows}. There are $r^4$ sites over $y$.

\emph{$q\ge1$.} Differentiate $F_x(\widehat X,\mathsf M\eta)$. The term with the order $q$ of $F_x$ has $q$ factors $\partial\widehat X$. In each argument subtract the covariant gradient of Lemma~\ref{fw:centre}(b) in the frame at $x$. By the gauge identity, Section~\ref{sec:indK}, which holds also for functions of $\lambda$ if $\omega$ acts on the legs, this changes the term by derivatives of $F_x$ of lower order. The remaining rows are at most $(C_\circ r^{-2}+\varepsilon)(1+d)^2e^{2\nu d/r}+\varepsilon e^{\nu d/24}$ at the distance $d$ from $x$. The weight $e^{\nu d(x;e,I)}$ of $F_x$ pays for the growth, for $r>100$, since $e^{\nu d/r}(1+d)^{2q}e^{2q\nu d/r}e^{5\nu d/24}\le C e^{\nu d}$. This gives the factor $C_\circ^qr^{-2q}+\varepsilon$.
All other terms contain at most $q-1$ derivatives of $F_x$ in links. They contain derivatives of $\mathsf M$ or higher derivatives of $\widehat X$, with rows at most $C_r$. At most five of the $n$ legs are differentiated, and $n^5(C_\circ r^{-3/2})^{n-5}\le C2^{-n}$.

\emph{Agreement.} The agreement terms are estimated separately in Section~\ref{fr:regular}.
\end{proof}

For $n\ge4$ and $q=0$ the factor in \eqref{fw:substb} is at most $C_\circ r^{-2}2^{-(n-4)}$, for $n=2$, $q\ge1$ it is at most $C_\circ r^{-1}$. What remains is the order $q=0$ with two legs.

\begin{lemma}\label{fw:twoleg}\label{qk:L:split}
Let $\tfrac12\lambda^{\mathsf T}CE(X)\lambda$ be symmetric with the reality
of Lemma~\ref{qk:L:exact}, translation invariant on the infinite lattice
and $[E]<\infty$. Use the first leg as anchor in the kernel norms.
At one let $E^0$ be its value on $\Z^4$. For one isotypic part
$E^0(p)=\mu+\alpha i\gamma\cdot p+O(\abs p^2)$ with real $\mu,\alpha$.
For $\tfrac12\eta^{\mathsf T}CE'\eta=
\tfrac12(\mathsf M\eta)^{\mathsf T}CE(\widehat X)\mathsf M\eta$ and large $s$,
\begin{equation}\label{fw:twolegb}
 N_0(E')\le C_r(\abs\mu+\abs\alpha)+\big\{C_\circ(1+s)^8r^{-1}+\varepsilon\big\}N_0(E)+\varepsilon N_1(E)
\end{equation}
on $\Z^4$, where $N_0,N_1$ are the first sums in \eqref{fw:core}. On a torus of level $i$ with shortest side $n_i$ the right side has the further term $C_re^{-cn_i}[E]$.
\end{lemma}
\begin{proof}
The assertion at one is \eqref{qk:e:jets}.

Write $E^0=\mu+\alpha\,\mathsf s+E^1$, where $\mathsf s=\frac12\sum_\mu\gamma_\mu(T_\mu-T_\mu^*)$. Then $E^1$ has no sum and no first moments. So $E^1=\sum_{\mu\nu}\nabla_\mu^*\tilde e_{\mu\nu}\nabla_\nu$ with kernels $\tilde e_{\mu\nu}$ whose rows at $\frac34\nu$ are at most $CN_0(E)+C(\abs\mu+\abs\alpha)$. Indeed telescope a translation into successive unit differences on a shortest path. In each summand subtract the corresponding forward difference at the origin with its orientation sign. The subtractions sum to zero by the first moments. Telescope the difference of the two base translations once more and reverse the first factor, shifting its base by one. There are at most $(1+\abs z)^2$ terms of range at most $\abs z+2$ for displacement $z$. Use $(1+\abs z)^2\le Ce^{\nu\abs z/4}$. At the field $\widehat X$ take $[E^1]_{\widehat X}$ with covariant differences. It equals the sum of the same form up to rows $CN_0(E)K(\widehat X)$ at half rate. Indeed each path comparison costs at most $C(1+\abs z)^2 K(\widehat X)$ by Lemma~\ref{mat:poly} and the face bound. This loss is summable at half rate. By \eqref{fw:rows} its substitution is at most $r^4(C_\circ(1+s)^4r^{-5/2})^2CN_0(E)$. The error costs $C_rK(\widehat X)N_0(E)$. The parts $\mu$ and $\alpha$ give the first term.

Let $X=\widehat X$ and $K=K(X)$. Take $r$ large and then $\rho$ small, so $K\le\rho/10$ by Lemma~\ref{fw:centre}(a). We bound the row at $x$ of $E(X)-[E^0]_X$ on the lift at rate $\nu/2$. Clamp the coordinates about $x$ to $[-R,R]$ and pull back the field, giving collapsed edges the identity. Every face is a face or collapses. At $R=0$ the difference is zero. Increase $R$ by one, moving one side at a time. Identify the frames by the link from each old image to the new one. This fixes $x$. Each edge displacement is then the boundary of at most one face, of size at most $K$, at distance at least $R-1$ from $x$.

Interpolate any finite set of these displacements by short arcs. The intermediate chords are at most $(5+o(1))K<\rho$. Integration of the first derivative costs at most $Ce^{-\nu(R-1)/2}K N_1(E)$, since the weight in \eqref{fw:core} pays half its rate on the legs and half on the changed link. The change of a coordinate transport costs at most its length times $CK$. It reaches distance $R-1$, so the change of the transported row costs $Ce^{-\nu R/4}K N_0(E)$. This bound also pays for changes of the row frame if derivatives are taken in that frame. Use the invariant matrix norm for the comparison at the second end. Exhaust the links and then the cubes. Agreement on growing cubes and the row tails give convergence in both limits. Summation gives $CK(N_0(E)+N_1(E))$.

On a torus compare with the lift through $n_i/8$ in matching frames. By agreement on the inner legs and exponential tails on the others the additional cost is $Ce^{-cn_i}[E]$ at a smaller fixed rate. The substitution needs only rate $\nu/r$ between the old legs. The two means in \eqref{fw:rows} cost together $C_\circ r^4(r^{-3/2})^2$, also for distinct means. Thus the curved term on the lift has coefficient at most $C_\circ rK\le\varepsilon$, chosen small after $\Xi$.

For several parts decompose $E^0$ by Lemma~\ref{qk:L:colour}
and subtract the two moments on each $K_\alpha$. Take maxima in
\eqref{fw:twolegb}. Transport, differences and means preserve the parts.
For $z_l$ within $C/b_i$ of one, the pinned matrices at the stationary
history differ by $O_r(1/b_i)$ in the same exponential rows on each
part by \eqref{fw:K}. The inverse identity gives the same change of their
inverses and means. Thus \eqref{fw:rows} holds with enlarged constants
for these pins as well.
\end{proof}

\section{A packet on regular fields}\label{fw:secD}

Let $i=j-s$ with $s$ as in \ref{fw:l-kernel}, $r=3^s$, and let Theorem~\ref{fw:main} hold at the level $i$. Put $b=b_i$ and $v=1/b$. In this section we write the integrand of a packet near the centre of a regular output as a Gaussian times the exponential of a small local function, and estimate the cumulants of this function. They give the core terms at the level $j$. The remainder and all other histories are treated in Section~\ref{fw:secE}. We assume $\abs{b_l-b}\le C_r$ and $\abs{z_l-1}\le\mathsf K v$ for $i\le l<j$, with $z_{j-1}=1$. The last number $z_{j-1}$ is fixed in Section~\ref{fw:secF}.

\subsection{Coordinates}\label{fw:coord}

The constants are those of Section~\ref{fr:scales}, and
\begin{equation}\label{fw:omega}
 L'=\ell_j=J=\lceil A\log b\rceil .
\end{equation}
The \emph{cells} have sides between $J$ and $3J$, and shorter circles are kept whole. Lengths and incident sums of supports are those of Section~\ref{fr:reference}, and $k(V)$ is the length of $V$.

\emph{Stronger long terms.} We carry two bounds through the induction that are stronger than those of the list. The core terms of level $j$ read $Q_{C_*J}(x)$ only, and are the same functions on all tori that contain this cube. The long term is $\mathcal L_j=\sum_V\mathcal L_{j,V}$ over connected sets $V$ of cells, and
\begin{equation}\label{fw:longc}
 \{\mathcal L_j\}_{\rm c}=\sup_\beta\sum_{V\ni\beta}b_j^{u\,k(V)}\abs{\mathcal L_{j,V}}_*\le b_j^{-P} .
\end{equation}
Here the supremum runs over cells $\beta$. Assign $V$ to the set $U$ of the blocks that it meets. With the choice of $\omega$ in Section~\ref{fr:scales}, the estimate \eqref{fw:longc} implies the bound of $\mathcal L_j$ in \eqref{fw:regb}. Finally let $N_q(g)$ be the sums of the derivatives of order $q$ in the norm of Part~I. We carry
\begin{equation}\label{fw:gseven}
 N_q(g_j)\le C_r(1+\mathsf G)\qquad(q=6,7).
\end{equation}

All fields $Y$ in this section are regular. In Section~\ref{fw:secE} the cover uses $Y^\natural$.

\emph{Folded fields.} For a site $x$ of level $j$ let $Y^{(x)}$ be the field on the torus with sides $2\lceil L'/10\rceil$ that equals $Y$ on a cube of half the side about $x$ and is continued by reflections. In a direction in which the period of the torus is shorter than this side nothing is changed, and no cut is made below. The field $Y^{(x)}$ has $K(Y^{(x)})\le K(Y)$. So $\widehat K(Y^{(x)})\le C_1K(Y)$ with the constant $C_1$ of Part~I, and $Y^{(x)}$ is in the domain $\mathcal D_j$, since $Y\in\mathcal D_j^{\rm r}$ and $3^{a_0}\ge C_1$. A function at $x$ that is computed from $Y^{(x)}$ reads $Y$ in $Q_{L'/10+1}(x)$ and is the same on all tori that contain this cube. The first chart contracts $\widehat K$, and so the bounds of Section~\ref{fw:secC} hold for these fields too. If a stationary row agrees at a fixed classical rate $\nu'$, the error of this replacement at $x$ is at most $e^{-\nu'L'/20}\le b^{-100}$, for $A$ large.

\emph{The links.} We use the raw slots, the chart \eqref{fr:chart} and the triangular changes of variables of Sections~\ref{fr:scales} and~\ref{fr:reference}.

\emph{The matter.} Fix the stationary links and start with
$\widetilde D_i=D_i^{\rm cl}$. At each step take the Schur complement
\[
 \mathsf A_l=\widetilde D_l+81\mathsf Q_l^{\mathsf T}\mathsf Q_l,\qquad
 \widetilde D_{l+1}=z_l^{-1}(3-243\mathsf Q_l\mathsf A_l^{-1}\mathsf Q_l^{\mathsf T}).
\]
Completing the square in \eqref{CH:K} gives
$\lambda_l=\mathsf M_l\lambda_{l+1}+\mathsf N_l\chi'_l$ with
$\mathsf M_l=3\sqrt{27}\,z_l^{-1/2}\mathsf A_l^{-1}\mathsf Q_l^{\mathsf T}$
and $\mathsf N_l=\mathsf A_l^{-1/2}$. The coefficient $81$ is independent
of $z_l$. The factor $z_l$ in the squared mean cancels the inverse
factor in the precision.

\begin{lemma}\label{fw:spin}
$\operatorname{Re}\mathsf A_l\ge c$ with $c$ from $G,\pi,K$ and the averaging rule. $\mathsf A_l^{-1/2}$ and $\log\mathsf A_l$ have rows at most $C$ at a rate $4\nu$. If the $\chi'_l$ at different sites are independent with the covariance $C^{-1}$ at each site, the law of $\chi=\mathsf N_l\chi'_l$ has the covariance $\mathsf A_l^{-1}C^{-1}$. For $C$ unitary the mean of a monomial in the $\chi'$ has modulus at most one. The normalization is $\Pf(C\mathsf A_l)/\Pf(C)=\exp(\frac12\Tr\log\mathsf A_l)>0$.
\end{lemma}
\begin{proof}
First take the unit normalizations. On the fibre of $p$ the form $\operatorname{Re}D_l^0(u_k)=\frac12D_l^{0\dagger}D_l^0$ is at least $c$ for $k\ne0$ by \ref{fw:l-cl}, and the form of $81\mathsf Q^{\mathsf T}\mathsf Q$ is at least $c$ on $k=0$. Both are nonnegative. A vector for which both are small has small components with $k\neq0$, so a small component with $k=0$ too. This gives $\operatorname{Re}\mathsf A_l^0\ge c$. At curved fields $\mathsf A_l$ differs from $[\mathsf A_l^0]$ by rows $\varepsilon$, and Lemma~\ref{IX:box} applies to the form of $[\mathsf A_l^0]$. The uniform form of the last comparison follows by the square root argument in Section~\ref{fr:jets}. For the given normalizations the pivots differ from these by $O_r(1/b)$ in rows by the inverse identity at each of the finitely many steps. Decrease the floor of accretivity by half. Conjugation with $e^{t\,\mathrm{dist}}$ changes $\mathsf A_l$ by $O(t)$. So the resolvent on a contour about the spectrum in the right half plane gives the rows. From $\mathsf A^{\mathsf T}=C\mathsf AC^{-1}$ we get $(\mathsf A^{-1/2})^{\mathsf T}C\mathsf A\mathsf A^{-1/2}=C$. This is the claim on the covariance. The mean of a monomial is the Pfaffian of a submatrix of the unitary matrix $C^{-1}$, and its square is a determinant of modulus at most one. The path $1+t(\mathsf A_l-1)$ has no zero of its Pfaffian, which is real as in Lemma~\ref{fw:pf}. Both expressions for the quotient are continuous square roots of the determinant, equal at the identity.
\end{proof}

So we have
\begin{equation}\label{fw:lam}
 \lambda_i=\mathsf M\eta+\mathsf N\chi',\qquad\mathsf M=\mathsf M_i\cdots\mathsf M_{j-1},\quad\mathsf N\chi'=\sum_l\mathsf M_i\cdots\mathsf M_{l-1}\mathsf N_l\chi_l',
\end{equation}
where $\mathsf M$ is the kernel of \ref{fw:l-kernel} for $D_i^{\rm cl}$, including the factors $z_l$, and $\mathsf N$ has rows at most $C_r$ at the rate $2\nu$. In \eqref{fw:lam} we compute the rows over $x$ at the centre of $Y^{(x)}$ and cut them off at the distance $J/100$ with total read $J/10$. Let $\pi$ be the product of the normalized tapered laws of the $z_\nu$ in Section~\ref{fr:scales} and of the functionals of the $\chi'$ at the sites.

\emph{Weights.} A leg $\eta$ has the weight $2\kappa$, a leg $\chi'$ the weight $\kappa_0=\kappa/C_r\ge e^3$. For the regular lengths with $i>0$, choose the constants so $\lambda_i=\mathsf M\eta+\mathsf N\chi'$ has the weight at most $C_\circ r^{-3/2}2\kappa+\tfrac14\kappa\le\kappa/2$. The $\pi$-mean of an element is at most its norm with the weight one for $\chi'$, integrated over $z$. For shorter lengths $i=0$ and only quadratic spin terms enter. Bounded rows suffice there.

\subsection{The small function}

Let $e^{\epsilon_i\abs{\Lambda_i}-\mathcal S_i}$ be the regular form at the level $i$. Insert \eqref{fr:chart}, \eqref{fw:lam} into the integrand of the packet, multiply by the unnormalized tapers as in Lemma~\ref{fr:station} and divide by the density of $\pi$. The result is $\mathcal Je^{-\mathsf w}$. Here $\mathsf w=0$ at $z=0$, $\chi'=0$ up to the contributions of $E_i$, $V_i$, $\mathcal L_i$ and the cuts, which are all in $\mathsf w$, and
\begin{equation}\label{fw:J}
 -\log\mathcal J=-\epsilon_i\abs{\Lambda_i}+b\,\mathsf C_j(Y)+\tfrac12\eta^{\mathsf T}C\widetilde D_j(Y)\eta+g_i(\widehat X)+u(Y)+\sum_{l,e}(b_l-b)E_e(X_l^*,X_{l+1,e}^*)
\end{equation}
up to cuts. $\widetilde D_j$ is $D_j^{\rm cl}$ with the given $z_l$ in \eqref{fw:Dcl}. The last sum is \eqref{fr:offset}. $u$ contains $-\log\det H$, $-\frac12\Tr\log\mathsf A_l$, the normalizations of the pins and the Jacobians at the centre, and $\frac12\log(b/2\pi)$ for each dimension of the slots.

\begin{lemma}\label{fw:small}
The exponent $\mathsf w$ satisfies the estimates of Lemma~\ref{fr:station}(a).
\end{lemma}

The proof is in Section~\ref{fr:reference}.

\subsection{Cumulants}

Let $\hat{\mathsf w}^<$ be the short exponent of Lemma~\ref{fr:station}(a). Put
\begin{equation}\label{fw:cum}
 \mathcal C(Y,\eta)=\sum_{k=1}^{k_0}\frac{(-1)^{k+1}}{k!}\,\langle\hat{\mathsf w}^<;\dots;\hat{\mathsf w}^<\rangle_\pi ,
\end{equation}
the sum of the joint cumulants of order $k$ under $\pi$. Formally $\mathcal C$ is the beginning of $-\log\int e^{-\mathsf w}d\pi$.

\begin{proposition}\label{fw:smooth}
Let $0<\delta_3\le\frac14$ be a number that is fixed before $s_0$. For $r$ large after $\delta_3$, $\kappa$ large after $r$, $\Xi$ large after $\kappa$, $\rho$ small after $\Xi$, and $B_*$ large after $\mathsf G,\mathsf K$, the function $-\log\mathcal J+\mathcal C+\epsilon_i\abs{\Lambda_i}$ is, up to a constant, equal to
\begin{equation}\label{fw:Ssm}
 b\,\mathsf C_j+g'+\tfrac12\eta^{\mathsf T}C(D_j^{\rm cl}+E')\eta+V',
\end{equation}
where the terms with no, two and at least four legs, $b\,\mathsf C_j$ together with $g'$ and $D_j^{\rm cl}$ together with $E'$, are sums of local functions that read cubes of radius $C_*J$, and
\begin{align}
 \norm{g'}&\le\tfrac12\norm{g_i}+C_r,\label{fw:smg}\\
 [V']&\le\delta_3[V_i]+C_r(1+\mathsf G)v,\label{fw:smV}\\
 [E']&\le\delta_3[E_i]+C_r\big(\abs{\mu(E_i)}+[V_i]+\max_l\abs{z_l-1}+(1+\mathsf G)v\big).\label{fw:smE}
\end{align}
\eqref{fw:gseven} passes to $g'$. \eqref{fw:smV} and \eqref{fw:smE} hold with $2\kappa$ in place of $\kappa$ on the left, and $\mu(E_i)$ is the number in Lemma~\ref{fw:twoleg}. The derivatives of order twelve of \eqref{fw:Ssm}, with one link fixed, are at most $\overline Bb$, as in \textup{(L3)} of Part~I.
\end{proposition}
\begin{proof}
This is part of Lemma~\ref{fr:orders}, which proves the bounds in stronger weighted norms and through the order twelve.
\end{proof}

For several parts the displayed Schur complements, means and noise factors
are diagonal in $\alpha$. A stationary Pfaffian ratio is the product of
the ratios on the $K_\alpha$, each positive by the same path. In
\eqref{fw:J} the spin traces sum over the parts. In \eqref{fw:smE}
take the largest mass and the maximum over $i\le l<j$ and all parts.
The interaction may contain legs from different parts. Its substitution
uses the row bound on each leg separately.

\section{All histories of a packet}\label{fw:secE}

We use two lengths of integration. The expansion of the regular
logarithm starts at $i=\max(0,j-s_0)$, or one step later for the
comparison of successive ends. For the cover start at
$i=\max(0,j-s_1)$, where $s_1$ is a fixed multiple of $s_0$ at
least $r_0$. Here $r_0$ is the depth in
\ref{fw:l-price}(c). Thus whenever the cover has a nonzero
entrance level, every prescribed old rough face has a price
at every output. At a bare entrance use the original integral.
We apply the positive estimates through $j$, the regular and
cover inductions only at strictly earlier levels. In particular
the two lengths may use different divisions into local terms.

\subsection{Free columns and prices}\label{fr:columns}

We work on the torus with local comparisons in free
columns. Use $V=Y^\natural$ and let $Y^D$ restore in $V$ just
the edits belonging to a sublist $D$ of the clusters of $Y$.
Each edit is within a fixed filling radius of one cluster,
unique since different clusters have distance at least $L_j$.
In \eqref{fw:price} use $Y^{\{Z\}}$ and absent exterior outside
the $L_j/3$ neighbourhood of $Z$. At zero use the plaquette
ratio. In particular no centre outside a price box is read.
One can equally use the enlargement and separation of
Section~\ref{mk:sec}. With $n=\sum_{Z\in D}|Z|$, put
$g_D=\prod_{Z\in D}g_Z$. Then
\begin{equation}\label{fr:ratio}
 e^{-n b_j^{-9}}g_D\le
 \frac{m_j(Y^D)}{m_j(V)}\le e^{n b_j^{-9}}g_D .
\end{equation}
The same inequalities hold with any common nonnegative integrable
exterior weight of positive integral beyond distance $L_j/8$
from the restored blocks, including a prescription on earlier
levels. Indeed restore one cluster at a time and use
\eqref{fw:ext} across a band of width $L_j/32$ with completion
$V$. The summation over sites and ages is the same. Compare
at fixed exterior and integrate the cross inequalities.
If the whole torus is inside, the comparison is exact.
This proves \eqref{fw:comp} again.

In \eqref{fw:present} the price cubes of the witnesses must
lie in the region integrated at the top. For example take one
block $U$ at level zero and a plaquette starting at its upper
corner in directions 1 and 2. Consider also the other two
plaquettes there in the three
positive directions $1,2,3$ at this corner. Write $a_i$ for
the unknown outgoing links and $B_{ij}$ for the fixed transport
from the end of $a_i$ to the end of $a_j$ around the other
two sides. All three face products are $a_iB_{ij}a_j^{-1}$,
$i j=12,23,31$. The six prescribed edges are distinct.
Choose $|1-B_{12}B_{23}B_{31}|>3v_0$. The triangle inequality
forces a rough place in $U$ for every extension. With the
price cubes included, the conditioning argument for
\ref{fw:l-price}(b) applies verbatim. In particular it applies
on the full torus.

\subsection{Scales and reference variables}\label{fr:scales}

Here are precise choices for the cutoffs in Section~\ref{fw:coord}.
All statements hold for either parity of every period, with the
size and volume restrictions of Section~\ref{fw:list}.
The parity and agreement estimates are proved in Proposition~\ref{fw:mchain}.
The original mesh divides the starting periods. Fix it centred
at the origin, invariant under reflections. Require $3^{s_0-1}$
divisible by $q_0$. For the finitely many earlier ends preserve
the original mesh on comparing lifts. Constants below are
uniform in levels, signs, matched meshes, auxiliary draws and
prescribed exteriors. Write $b=b_i$, $r=3^{j-i}$ and $L=L_j$.
Constants $C_r$ in this section may depend on the fixed packet
and previously fixed bounds. All polynomial losses in $b$ below
are independent of its length.

Use a working length $J=\lceil A\log b\rceil$ and cells of
sides between $J$ and $3J$, keeping shorter circles whole.
One may use $b_j$ here instead of $b$ with a factor two of slack.
Use $J$ in place of $L'$ in Section~\ref{fw:coord}. Choose the
following constants in order.
\begin{enumerate}[nosep]
\item Fix the classical exponential rates as in
Lemma~\ref{fr:station} below. Take $P=1000$, $k_0=10^6$,
$C_*=1000 k_0$. Choose $A$ large enough that the stationary
cuts below, with their derivatives, cost $b^{-5P}$.
Core radii are at most $C_*J$. Use sufficiently small positive
rates in the correction norms so that the largest exponential
on $10C_*J$ is at most $b^{1/100}$. Keep the ratios of the
agreement to derivative rates sufficiently large as in
Proposition \ref{ind:transS}.
\item Use the cell weight $b^{u k}$ on $k$ cells.
Choose $u>0$ so small that even $b^{100u k}$ on a read of
diameter $20J$ costs at most $b^{1/100}$. In
\eqref{fw:longc} use this weight and right side $b_j^{-P}$.
In converting walks and projecting reads below, let $C_0$
dominate the absolute geometric constants, including the fixed
enlargements. Take $m_0>100P/u$, then $s_0$ large for Section~\ref{fw:secC}, scalar contraction,
$3^{s_0-1}>10^4 C_0^2(m_0+C_*+1)$ and
$(C_\circ 3^{-2(s_0-1)}+\varepsilon)c_2 D\rho<v_0/4$,
first leaving a strict margin at $\varepsilon=0$.
\item Choose $\kappa,\Xi,\rho,v_0$ as in \eqref{fw:order},
with $v_0/\rho$ fixed small from the filling constants before
choosing $s_0$. In Table~\ref{ind:table} take the box length
$s=s_0-1$ and $t_0/\rho$ sufficiently small for strings of
length at most $2s_0$. Choose the positive constants through
$r_0$, then $s_1$, then $C_L$ large for the bands below and
$L>10^4 C_*J$. Take $16\omega C_L<u/10$. Use the correction
bounds and floors last. The bounded drift used in the positive
estimates can be fixed before their constants as explained
in Lemma~\ref{fr:order} below.
\end{enumerate}
These choices imply \eqref{fw:long} with the stated bound,
since one cell meets at most $81$ blocks, or one if the cells
subdivide blocks. In the former case decrease $\omega$ also by
$81$. The number of cells incident to a block is bounded at
fixed $C_L/A$.

In a regular expansion put $V=Y$, even for $O(Y)\ne\emptyset$,
where $O(Y)$ denotes the rough blocks with five extra layers.
Use no restorations. In a cover expansion use $V=Y^\natural$,
$W=Y^D$. The raw slots $v$ are group links after clearing the
cell trees, without division by the parent copy. Thus the lower
fields $X_l(v)$ are independent of $W$ at fixed $v$. As in
Section~\ref{ct:jets}, retain independent Haar frames if
needed. The frame changes use a bounded margin and have
determinant one on the spinors. Use the chart
\begin{equation}\label{fr:chart}
 v_\nu=\exp\{b^{-1/2}(H z)_\nu\}d_\nu ,
 \qquad |z_\nu|\le T=b^{1/16}.
\end{equation}
Here $d,H$ are the cut stationary links and triangular factor
of Lemma~\ref{ct:hessian}. Use left logarithms and the
corresponding Hessian at the minimum. This changes the rows
of the stationary slot map by the coordinate differential there.
Let $\gamma$ be the product standard normal multiplied in
each slot by a smooth radial taper one through $T/2$ and zero
from $T$ on, then normalized. Let $T_x$ be the product over
the slots above a block $x$ of smooth radial success tests,
one through $t=b^{1/32}$ and zero from $2t$ on, in
$\sqrt b\log(v_\nu d_\nu^{-1})$. Extend by zero outside the
logarithm chart. The simultaneous successes lie where all
tapers equal one by the inverse row bound.

\begin{lemma}\label{fr:fail}
In the law of the comparison run conditional on $W$, a block
failure, meaning a displacement at least $t$ in some slot of
the block, costs at most $\exp(-b^{1/40})$ given the exterior
of its $L/4$ enlargement if $W=V$ on that enlargement.
\end{lemma}
\begin{proof}
For a cover expansion this is Lemma~\ref{ct:shrink}. Its
proof uses only the positive estimates and the classical
section. At the exchange in that proof use the site sum
in \eqref{fw:ext} directly at width $H=A'\log b$.
Choose $A'$ large for $b^C H^4 e^{-c H}\le1$, then
$C_L$ large for the geometric sum of these widths.
Choose the bound on $K(V)$ sufficiently small
compared with $\rho$ by the choice of $v_0/\rho$. For a
regular expansion the top can be larger. Use the whole
fixed string of $s_0$ or $s_0-1$ levels in the box argument,
or all remaining levels at a bare start. We give the details.

Take $H_0=\lceil A_0\log b\rceil$ with $A_0$ large for
exchange and Hessian decay, then $L>100H_0$. Over a cube
of radius $4H_0$ around a slot, (B) gives displacement
at most $2t_0$ in the coordinates of the box proof except
with probability $C_r H_0^4e^{-cb}$. Indeed the smooth
and classical minima differ by $O_r(1/b)$ by the bounded
gradient of the remainder and the inverse Hessian rows,
and changing the completion costs $C_r e^{-cH_0}$.
Use the completion $V$. The fixed depth box proof of
Section \ref{sec:indF} stops at zero if fewer levels
remain. Use whole short directions. On these balls the
bottom field if $i>0$ has $K<\rho/2$ with slack by
Lemma~\ref{fw:centre}(a), the choice of $s_0$ and the box
tolerance. Continue the slots outside by their centres.
The same inequality holds across the cut since all raw
displacements there are at most $C_r t_0$.

Fix the recent slots outside radius $2H_0$, retaining the
balls inside. Compare the bottom marginal with that on the
completed torus. For two choices inside, (E) at level $i$
on the common annulus, with the preceding completion, gives
a log cross ratio at most $C_r b^C H_0^4 e^{-cH_0}\le1$
by the site sum of \eqref{fw:ext}. At $i=0$ locality gives
this directly. The recent pins involving varying slots are
identical. This comparison also holds on conditioning on the
earlier exterior columns, then integrating them. The resulting
normalized comparison costs at most $e$.

In the balls, use the log coordinates of the box proof,
centred at the stationary values, writing the displacement
as $u$. The negative log $J_0$ on the completion has Hessian
between $c_r b$ and $C_r b$ with exponential rows after
division by $b$. This follows from Lemma \ref{ind:chart}
for the classical cost and the bounded derivatives of the
normalizers. For (D2) on this box one can use a smaller
rate for the rows. Indeed its diameter is $O_r(\log b)<b_i$
in bottom units. The bottom is in the half
domain. At zero the gradient at $a$ is bounded by
$C_r(1+b e^{-c_r d(a,\partial)})$ from stationarity and
the held boundary values. For $w_a=e^{-\sigma d(a,0)}$,
conjugation by $\sqrt w$ changes the Hessian divided by
$b$ by $O_r(\sigma)$ by the row and column sums. Hence
\[
 \sum_a w_a u_a\cdot\partial_a J_0
 \ge c_r b\sum_a w_a|u_a|^2-C_r .
\]
Here $b\sum w_a e^{-2c_r d(a,\partial)}$ is bounded for
large $A_0$. The same holds on subtracting
$\delta b\sum w_a|u_a|^2$ for $0\le\delta\le c_r/4$.
Integrate the divergence of $(w_a u_a)_a$ times this tilted
density. The flux on the balls is nonnegative. Thus the
mean of $b\sum w_a|u_a|^2$ is bounded uniformly in $\delta$.
Integrating in $\delta$ bounds its exponential moment.
A raw displacement is a bounded local combination of these
displacements up to the stationary cut error. The union
bound over $C_r L^4$ slots proves the assertion.
\end{proof}

\subsection{A change on the failed blocks}\label{fr:change}

Use the notation of \eqref{ct:likelihood} with $h=i$.
Write $F$ for the failed blocks, $f=|F|$, $f_1$ for their
number farther than $2L$ from $D$. If $D$ is empty put
$f_1=f$. Replace the slots over $F$ by independent Haar
variables in the actual history $v'$. In the reference
history use normalized smooth dummy densities $a_x$ in
these slots supported at scaled distances below $t/2$.
All other slots coincide. Let $p_i$ be the entering regular
body and $K$ the product of the link pins. Set
\begin{equation}\label{fr:changeH}
 H_{D,F}=
 \frac{p_i(X_i(v')^\natural)K(W,v')}{p_i(X_i(v))K(V,v)}
 \prod_{x\in F}a_x(v_x)(1-T_x(v'_x))
 \prod_{Z\text{ old}}g_Z(X_i(v')) .
\end{equation}
At an unrestricted bare start take the Wilson body on both
sides and omit the old prices. For transport of an event
starting at zero one may also use the repaired expression.
Every old rough block in the latter convention lies above
$F$ up to a fixed margin and one old block, since the bottom
of the passing chart has faces below $v_0/2$. This follows
from Lemma~\ref{fw:centre} at the regular lengths and
Lemma~\ref{ct:class} for the long string. At a shorter
bare start only the identity range of the original filling
is needed.

Keep in the log of the scalar ratio only differences with
diameter below $L/100$, counting projected old reads and
their collars. Write $H^0_{D,F}$ for this expression with
the remaining factors of \eqref{fr:changeH}. By the
projection bound in Lemma~\ref{fr:station} the two are
within factors $\exp(\pm C_r b^{-30}(n+f))$. The near
expression reads within $L/4$ of $D\cup F$ in product
coordinates, with fixed margins. In particular all the
old prices there are local.

\begin{lemma}\label{fr:charge}
Require $q$ specified distinct old rough blocks and, optionally,
$a$ specified old rough places at mutual distances above
$M_*3^{r_0}$ at level $i$. For $j-i\ge r_0$,
\begin{equation}\label{fr:pay}
 \int H^0_{D,F}\one_{\rm required}\,d\gamma\,dv'_F
 \le g_D\exp\{C_r L^4(n+f)-c b^{1/40} f_1-\chi b_i(q+a)\}.
\end{equation}
For shorter lengths take $q=a=0$. The constants are
independent of the volume and exterior. Any fixed twelve
tapers may be replaced by the indicators of their support
balls. Up to twelve slot dummy densities may be replaced
by other probability densities supported within $t$.
\end{lemma}
\begin{proof}
We verify the use of Lemmas~\ref{ct:insert} and
\ref{ct:charge} here. The scalar chart law is a product
perturbed by small increments as in Lemma~\ref{fr:station}.
For the test differences in Lemma~\ref{ct:insert} a
displacement at least $t$ forces $|z_\nu|\ge c_r t$
in an enlarged block. Greedy selection gives a disjoint
fraction, hence cost $e^{-c_r t^2}$ per block after summing
the choices. This holds also for the indicated untapered
balls. Thus the two rooted sums there apply unchanged.
They allow insertion of the successes $T_O$ farther than
$3L/4$ from $D\cup F$ in the normalized scalar law at
cost $\exp(C_r L^4(n+f))$. With some tapers removed take
the scalar chart law with precisely these tapers removed
in both numerator and denominator. The product normalizers
change by a bounded factor.

Restore the discarded differences and change to raw variables.
Cancel the reference density in the numerator. Retain the
reference chart restriction until the replacement by the
exterior weight below. Then drop it and integrate out the
dummies of mass one. In the denominator restrict to successes
everywhere, where all tapers are one. For $i>0$ use
\eqref{fr:ratio} at $i$ to recover $m_i(X_i(v'))$ at
cost $e^{C_r f}$. In the repaired convention at zero
this equality is exact. The remaining ratio is bounded
by \eqref{ct:ratio}, with the events specified here.
Indeed on regular fields $\log(p_i/m_i)$ modulo a constant
has oscillation $C k$ for a change on $k$ sites by
Section~\ref{ct:positive}, using just the entering
\eqref{fw:reg}, (S), (D) and the volume bound.
The comparison pins contribute $U=-\sum_{i<l\le j}c_l W(X_l)/2$
to the log weight. Thus the log correction is $\log(p_i/m_i)-U$,
with the same oscillation bound.
Use the extension there and freeze the slots within $L/2$
of $D\cup F$ in the common exterior weight. The change costs
$C_r L^4(n+f)$ in its log on either history. In the numerator
keep the original chart restriction until this replacement
has been made.

For the denominator, under this weight before any tests
a failure conditional off its enlargement costs
$p=\exp(C_r L^4-b^{1/40})$ by Lemma~\ref{fr:fail}.
Given any subset of other successes it costs at most $2p$.
Indeed introduce independent uniforms for smooth tests,
keep first only the nonneighbours of the enlargement,
then restore the at most $d$ neighbours at cost
$(1-2p)^{-d}$ by induction on the size of the subset.
Remove the $O(n+f)$ inner successes in the denominator
at this cost. Now \eqref{fr:ratio} applies at fixed exterior
since $T_O$ tests raw variables. Under the numerator law
without events a separated fraction of the far failures
costs $e^{-c b^{1/40} f_1}$ by successive conditioning.
For old blocks take one face per block, at most
$(C L_i^4)^q$ choices. Condition on the field at $i+r_0$
and use (P2) in disjoint boxes for a separated fraction.
Use the same argument for the $a$ places. If a required
witness is outside the possible projection of $F$, the
original term is zero. Otherwise these fixed boxes lie in
the deletion region since $r$ is fixed and $L_i/r<L/20$.
H\"older's inequality for the three events in this one
probability law gives \eqref{fr:pay}. No price is raised
to a fractional power.
\end{proof}

\subsection{Stationary inverses and the first jets}\label{fr:jets}

We record the analytic bounds for the cuts used below.
In Lemma~\ref{fw:free}(a) use the inverse of the central
vector term only in a fixed ball about zero. For $l=1$
at $(\pi,0,0,0)$ the vector is zero by \eqref{IX:inv}.
Along the first axis its inverse has a pole. In the ball
the quotient
$2\sin u/(\omega_u+1-w)$ is analytic with linear part
$u$. Thus $N$ in that proof is analytic there and
$N=i\gamma\cdot p+O(|p|^2)$ uniformly in $l$.
Outside the smaller ball the central summand itself
has the analytic bound $C$ on a complex neighbourhood
of fixed width by $l^{-1}|v(p/l)|\le C/|p|$ near
zero and the absence of other real poles in
\eqref{IX:inv}. Add the bounded noncentral sum.
The Hermitian part of the inverse symbol on the real
zone is $1/2$. Cauchy's estimate and the inverse series
now give a common smaller strip for the direct symbol.
These two continuations agree on their overlap.

For the central term of \eqref{fw:Mk} take
$D_j^0(p)^{-1}=r^{-1}F_0^2 D_i^0(p/r)^{-1}+B(p)$.
Thus
\[
 D_i^0(p/r)^{-1}D_j^0(p)=rF_0^{-2}(1-B(p)D_j^0(p)).
\]
This proves cancellation including complex momenta
in the small ball. The same identity with reversed
products gives the other order for the conditional
covariance. In the contour shifts of Lemma~\ref{fw:free}
use a slightly wider strip than the row rate and sum
the remaining exponential. Uniform accretivity in
Lemma~\ref{fw:spin} can also be seen by transporting
the square root of the free Hermitian part minus
half its floor. Its rows have a uniform exponential
bound by the contour formula. The product of the
transported root with its adjoint differs from the
transported square by $O(K)$ in rows, since closing
two paths costs at most their squared length in faces.
Use lifted paths with like ends before periodization.
This retains half the original floor up to $O(K)$
uniformly in the level.

For the curvature estimate at the bare end the grouped
powers in Proposition~\ref{mk:initial} supply the
needed row estimate. Compare each grouped entry with
its free entry carried between its lifted ends. A fixed
group of range $2k$ has error at most $C_k K$ by
commuting the finitely many paths. Telescope the product
by the changed group, and then compare the concatenated
transports with a direct transport. For $a$ groups
the latter cost $C_k(1+a)^2K$ times the row majorant.
The remaining geometric series converges with a small
exponential weight. In \eqref{fw:resolv} one may use
the transported transpose free mean on the left in
the term linear in $\delta$. With the actual pin
instead of its transported free value the difference
is $O_r(K)$ and belongs to the error. For the finitely
many lengths before contraction use the same inverse
comparison with bounded constants. All row bounds
here are matrix bounds before inserting the two leg
weights.

For use in Lemma~\ref{fw:classlim}, set $l=3^i$.
In \eqref{fw:vj} the main continuum summand has
weight $\prod_\mu \operatorname{sinc}^2((p_\mu+2\pi
k_\mu)/2)$, where $\operatorname{sinc}(x)=\sin(x)/x$
with value one at zero. The relative correction in
the finite $F_k^2$ is $O(|p+2\pi k|^2/l^2)$ by
the sine quotient on $[-\pi/2,\pi/2]$. The error in
the vector after dividing by $l$ is
$O(|p+2\pi k|/l^2)$, also away from zero on this
zone by compactness. Summing against
$C\prod(1+|k_\mu|)^{-2}$ costs $O(1/l)$, and the
omitted continuum tail has the same bound since
$|k|\ge c l$. Thus differences of the direct symbols
cost $O(1/l)$ on the real zone by the inverse identity.
Interpolate their Fourier coefficients with the uniform
strip bound to obtain exponential convergence in rows.
For the curved difference use the exact mixed resolvent
identity, with the mean of one operator on the left
and that of the other on the right. Both means satisfy
the same bounds. In particular the two differences in
Lemma~\ref{fw:twoleg} can act on different means.
Every derivative falling on either mean leaves a
strictly lower order of the difference. This gives
the contraction in Lemma~\ref{fw:classlim} without
a product estimate on two differentiated differences.

Finally the homogeneous contribution of $E_i(1)$ to
the pair in Lemma~\ref{fw:slope}, per output site, is
\[
 r^4\sum_k \mathsf M_{-k}(-p)^{\mathsf T}
       C E_i^0(u_k)\mathsf M_k(p).
\]
This follows by summing over the $r^4$ residues of
a cell. With the actual pin strengths at the stationary
history use $\mathsf c_0 r^{-4}$ from \eqref{fw:K}
in place of $r^{-5/2}$ and the corresponding free
output operator in \eqref{fw:Mk}. On each $K_\alpha$ its inverse
has the singular part multiplied by $\prod_{l=i}^{j-1}z_{l,\alpha}$
by \eqref{CH:K}. The noncentral amplitudes vanish to
second order and the central one is regular by the
same cancellation. Hence the first jets of this contribution
cost $C_r\max_\alpha|\mu_\alpha(E_i)|$. Use the symmetry
average before extracting the slopes.

\subsection{Constants on a capped family}\label{fr:capped}

In \eqref{fw:eps} the two packet constants with common
entrance can be compared without a volume limit. Choose
one auxiliary cubic end of level $l$ with period the largest
multiple of $q_0$ at most $e^{C_T b_l/4}$. Use the difference
$\mathsf d_l-81\mathsf d_{l-1}$ of Section~\ref{fw:secF}
on this grid and its parent. Its side is at least half the
least side of any allowed end at $l$, above the strength floor.
For the ancestral enlargement of Lemma~\ref{fr:order} the same
comparison holds with a smaller fixed fraction.
Compute at both ends per site, sharing a label equally
among the sites of its support. For $3^l<3q_0$ average
these shares over a period of the original mesh on the
output grid. All such periods divide the sides, and the
average compares identical phases. At the bare entrance
$h=i$ the corresponding increment is zero.

Here is the error for an end with shortest compared
side $n$. Scalar log constants from Haar rescaling,
Gaussian normalization and the free pin strengths agree
exactly per site. The remaining compact scalar at one
has bounded size by Lemma~\ref{fr:orders} and the bounded
stationary determinant rows. Its agreement error is
$C_r e^{-c n}$ by the same estimates, before removing
its value at one. In detail, the stationary links there
are trivial and the classical and offset costs vanish.
On short circles compare the inverse rows and local traces
on the inner half as in Lemma~\ref{fr:station}. The
nonconstant normalizer estimates are uniform after removal
of the dimension factors. For the short cumulants use
the noise balls of Lemma~\ref{fr:orders}. A term of total
radius at least $c n$ has an exponential tail. The other
terms have common reads or the agreement bound there.
Terms with cut errors or a projected short part of an
entering long label cost $O(b^{-P/2})$ and agree exactly
when $n>10 C_*J$. This suffices since $J=O(\log b)$.
For the discarded terms only reads of length at least
$c n/J$ can differ by Proposition~\ref{fw:log}, and the
cell weight pays $e^{c' n}$. This proves \eqref{fw:eps}
by subtraction. The same argument permits reference
values on the lift whenever the absolute series there
are used.

\subsection{Local terms in the reference integral}\label{fr:reference}

A support in this proof records a connected set through all
the reads, including integration variables, and the cells
visited in reaching them. Count the cells of the actual read
with margins. When comparing lifts keep also the path to a
period identification. A short read may include a whole
short direction. A term with a witness round a circle uses
that circle also in the test for embedding. Fix any division
into cells of scale $J$ for estimates. Give a support meeting
$k$ cells weight $b^{u k}$. An incident sum is a sum over
labels meeting one cell, including the supremum over arguments
for a smooth label. Inside an integral use the old cover
sums at the given arguments. For estimates uniform in the
output keep the blocks of a read fixed. For a length
independent of the division cover the support by a least
number of cubes of radius $J$ on the lift, allowing projections
and retaining the lifted paths. Multiply by $81$. This
dominates the cell count and is subadditive. Include these
absolute factors in $C_0$
and the smallness choice of $u$.

In tests involving a cutoff use the carried walk or covering
of a label before projection, counting lifted lengths.
Record the ranges needed to determine any choice of a periodic
rule also on a grid where no identification occurs. In
particular for an average of interval divisions of spacing
$l$ on an arc of span $d$ include a straight segment of
length $100l+20d$ along that axis through the read.
Stop at the first full turn. These segments test whether
the short-circle or long-arc case of
Section~\ref{mt:divisions} occurs. The cost is linear in
the sum of the read lengths, by the walk estimate below,
plus $O(l/J+1)$ per division. A division of scale $L$
enters only at failures, test differences or restorations.
For classification of a projected long term use a
prescribed covering carried with it. Thus no minimization
using the exterior is needed to decide a cutoff.

A walk of length $d$ with a margin $O(J)$ meets at most
$C_0(1+d/J)$ cells, by division into pieces of length $J$.
Keep these walks separate before estimating the bare tail.
A bound on diameter alone would allow $(d/J)^4$ cells.
A connected old support of length $k$ in this convention
projects into length at most $C_0(1+k/r)$, including
the new short margin. Indeed walk a tree of its covering
cubes twice, with edges of length at most $2J_i+2$,
then project. Here $J_i/J\in[1/2,2]$. A connected set
of $k$ cells containing a prescribed cell has at most
$C^k$ possible shapes, by the same doubled walk on the
neighbour graph. These estimates hold for short circles
too. We use the stronger length before collecting labels
on the chosen cells in \eqref{fw:longc}.

\begin{lemma}\label{fr:station}
Use the scalar and spinor bounds at $i$ with the higher
orders specified in Lemma~\ref{fr:orders}. At zero one
can use the bare operator. Multiply the chart integrand
by the product of the unnormalized tapers. This product
equals one with the dummies and successes imposed.
The resulting regular integral on
\eqref{fr:chart}, relative to the tapered product and
independent spinor Gaussians, is
$\mathcal J\exp(-\hat{\mathsf w})$, with the cut
stationary factor of \eqref{fw:J} including the pin offsets.
Its body is positive at stationarity. The following estimates
hold with output leg weight $2\kappa$ at the regular lengths,
and $\kappa$ for the cover.
\begin{enumerate}[nosep,label=\textup{(\alph*)}]
\item The short exponent $\hat{\mathsf w}^{<}$ has reads
of diameter $\le 20J$ and incident bound $b^{-1/5}$ with
weight $b^{50u k}$. The remaining exponent has bound
$b^{-3P}$ with this weight, through twelve derivatives at
the regular lengths. A short label differentiated up to
twelve times costs at most $b^{30}$ in place of its small
bound, with the same summation.
\item On changing raw slots in $F$ and output in $D$ use
the same spinor substitution. The short changed odd
exponent costs $C_r L^4(n+f)$ in norm. All changed
exponents outside the near reads, including the discarded
scalar differences of \eqref{fr:changeH}, have incident
bound $b^{-3P}$ as in \textup{(a)} in values. Every changed
label meets a change with its read margin.
\item An old generator at a nonzero entrance has substituted
norm at most $\kappa/2$, with the internal variables given
weight at least one. All short substituted reads are included
within $J$ of the projected generator.
\end{enumerate}
\end{lemma}
\begin{proof}
Use the classical section for the links and the actual
normalizations in the stationary spin pivots. For a fixed
history the successive pivots use the previous
Schur complement at that history. At a stationary history
and unit normalizations these are exactly \eqref{fw:Dcl}.
The rows of the mean from the entering legs to the end
and the independent noise rows are those in \eqref{fw:lam}.
Use Lemma~\ref{fw:spin} at one step. For an elementary
length $s_0-1$ through $2s_0-1$, Lemma~\ref{fw:free}
and the perturbation in Lemma~\ref{fw:curvedA} bound the
mean row by $C_\circ r^{-3/2}$. The sum of the absolute
noise rows is bounded by a constant for these finitely
many lengths. Choose the mean cost below $1/16$ and then
$\kappa$ above sixteen times the noise cost, including
fixed changes of spin frame. The bounds persist under
the cuts and a fixed $O_r(1/b)$ change of the pins.
Concatenating elementary strings gives a geometric sum
as in Lemma~\ref{ct:substitution}. A short bare start
needs only bounded rows since it has no high degrees.
Interior spinors likewise occur only quadratically.
The normalized site functional on the noises has norm
at most one by Lemma~\ref{fw:spin}.

Here are details on rates and truncation. For the link
factor use the triangular construction of
Lemma~\ref{ct:hessian}. For the spinors use the one-step
triangular translation and inverse square root of
Lemma~\ref{fw:spin}. Use their full products for the rows
mapping independent noises and external variables to each
level. Their exponential bounds and agreement, through
twelve derivatives, follow from the stationary bounds
in Lemma~\ref{fr:orders}. Indeed in top units the distance
along a product is at most the sum of the individual distances
plus the cell offsets in those units. A step at depth $a$
contributes $3^{-a}$ times its distances and offsets.
For agreement in a ball of radius $R$, paths leaving the
inner half have a tail $C_r e^{-cR}$, and every remaining
factor has agreement through at least $R/2$ in its own
units, less fixed margins. Thus the rate is fixed before
the length, with prefactor $C_r$.

Use rows evaluated by reflection on boxes and cut at
distance $J/100$ with $J/10$ for the total read, keeping
short directions and seams as in Section~\ref{fw:coord}.
Use a common folded field for the entire calculation of
each row. Include both orientations for a skew coefficient.
The error is $C_r e^{-c J}$ in rows and columns at a
smaller rate, by summing entries at distance $d$ with
the smaller of the agreement and tail estimates.
This applies also to the stationary slot values. For
the link change the diagonal blocks before cutting are
positive inverse square roots in left coordinates. For
the spin change they are the inverse square roots of
strictly accretive pivots, with the principal branch.
They have uniformly positive Hermitian part, by the
integral of $(t+A)^{-1}t^{-1/2}/\pi$ on $t>0$, using
$\operatorname{Re}(t+A)\ge t+c$ and bounded $A$.
Thus the two cut triangular changes are invertible with
exponential inverse rows. Their determinants are real
positive, using the real structure of Lemma~\ref{fw:pf}
for the spin change.

For a cut diagonal block $B$ use
\[
 \log\det B=\int_0^1\Tr\big((1+x(B-1))^{-1}(B-1)\big)\,dx .
\]
Rows of the inverse have exponential decay by conjugation
as in Lemma~\ref{fw:spin}, uniformly in $x$. Compute a
local approximate inverse $R$ by the same folded calculation
on the uncut block. Then $(1+x(B-1))R=1+E$, where $E$
has range below $J$, exponential row and column sums
$C_r e^{-cJ}$ and the same derivative bounds. Insert
$R\sum_{a\ge0}(-E)^a$. Retain the leading local trace in
the stationary factor, with the inverse determinant for
a Berezin change. The rest consists of walks of $a+O(1)$
short reads. Twelve derivatives mark at most twelve
factors and cost $C_r(1+a)^{12}$. This proves the required
tail estimate after increasing $A$. Include also the
taper normalizers in $\mathcal J$. This uses the actual
Jacobian of each cut change.

For the stationary scalar retain the values of the
combined compact scalar and the pins at the cut centre,
including
\begin{equation}\label{fr:offset}
 \sum_{i\le l<j}(b_l-b)\sum_e E_e(X_l^*,X_{l+1,e}^*) .
\end{equation}
Here a star denotes the successive minima, cut in local
expressions. In the varying action keep just the change
from this value. In particular the offsets must be kept
even at a stationary history. The derivative in the final
output of the minimized action is the partial derivative
of the last pin sum, nonzero to first order on transverse
waves by Theorem~\ref{ind:run}.
For the external quadratic use a folded
stationary row. Collect coefficients of the force, Hessian
and odd quadratic before taking absolute values.
On the uncut section the classical force is zero, the
transformed Hessian is $b$ times the identity before
rescaling, and the odd quadratic is the independent
quadratic plus the external Schur complement. Their cut
errors cost $C_r b e^{-cJ}$, with derivatives, by the
preceding row bounds. For this comparison separate the
classical terms at the same argument as their
corrections. The actual local formula uses only the
combined compact reads. At the centre the remaining
force and Hessian errors are $O_r(1)$ by the entering
bounds and the pin normalizers of
Proposition \ref{ind:stat}. Thus on the product domain
the largest scalar Taylor remainder per site is at most
$C_r(1+J)^C b^{-1/2}T^3$. The odd variation is bounded
by $C_r(1+J)^C T/\sqrt b$ plus the incoming corrections.
Here a pair of entries is added before using the bound
on $E_i$, anchoring at its first leg. The scalar estimate
also holds for the link density alone. Differentiating
short labels at fixed noise uses the entering derivatives
through twelve, with only the undifferenced factor $b$
needed if a Taylor estimate loses a derivative. Derivatives
of substitutions on $p$ legs cost $C_r(1+p)^{12}2^{-p}$
relative to the old radius, with a constant for the
differentiated factors. All polynomial factors in $J$
fit the indicated powers.

Project old long terms with the preceding walk bound.
On $k\le m_0$ the old read fits inside $J$ after projection.
For $k>m_0$ half the old weight pays $b^{5P}$, and
$50u C_0(1+k/r)\log b$ fits in the remainder. There
are at most $C_r(1+J)^4$ possible incident origins per
new cell, using incidence at the read, or one end of a
neighbouring covering cube. This proves (a). When raw
slots change, take the differences of the same compact
terms, old long terms and pins on the two histories.
The odd costs per entering site are bounded, also on
the repaired side. The unchanged bottom is in the
identity range of the repair. The finite filling radius
therefore gives (b). At the bare start use the grouped
walks of Proposition~\ref{mk:initial}. In a product with
$a$ full groups the sum with fixed initial or final
point costs $C4^{-a}$, and through twelve derivatives
at most $C(1+a)^{12}4^{-a}$ by retaining the marked
factors. Walks longer than $J$ have the stated tail by
increasing $A$. On a changed bare field use this estimate
in values on the filled copy at fixed draws.
\end{proof}

\subsection{Connected integration}\label{fr:connected}

Use the algebra of commuting letters $\sigma_Z$ with
$\sigma_Z^2=0$. For a list $D$ write
$\sigma_D=\prod_{Z\in D}\sigma_Z$. A tag is a nonempty
sublist. We carry the following identity, with $V=Y^\natural$,
at every level including zero.
\begin{equation}\label{fw:allc}
 \sum_D\sigma_D P_j(Y^D,\eta)
 =P_j(V,\eta)\exp\Big(\sum_{D\ne\emptyset}\sigma_D
                   \sum_S B_{D,S}(Y,\eta)\Big).
\end{equation}
Each support $S$ contains the tagged blocks and the tests
for membership, with all reads of links, legs and draws.
It can meet untagged blocks. Denote its length in cells
as above by $k(S)$. Use the bound
\begin{equation}\label{fr:tag}
 \sum_S b_j^{u k(S)}|B_{D,S}(Y)|_\kappa
 \le g_D\exp(C_{s_1} L_j^4 n).
\end{equation}
Here and below constants in exponents include the fixed
leg radius. We give also the bound at fixed block support.
Let $U(S)$ be the blocks met by the support including
its margins. For fixed $D$ and $U$ put
\[
 M_D(U)=\sup_{Y,\,\text{draws}}
  \frac{\sum_{S:\,U(S)=U} b_j^{u k(S)/2}|B_{D,S}(Y)|_\kappa}
       {g_D(Y)} .
\]
Require the clusters of $D$ to occur at their prescribed
locations. Use zero for an empty class. For a fixed division
$U$ is connected and contains a prescribed block of $D$.
Each covering cube of radius $J$ meets at most $3^4$
blocks since $L_j>2J$. Thus $|U|\le81 k(S)$, and
\eqref{fr:tag} at each argument gives
\[
 M_D(U)\le b_j^{-u|U|/162}\exp(C_{s_1}L_j^4 n).
\]
There are at most $C^d$ sets of $d$ blocks through this
block, by a doubled tree walk. Thus the $M_D(U)$ sum to
at most $\exp(C_{s_1}L_j^4 n)$ for a high enough floor.
Only the blocks are collected in this estimate. The
individual reads remain available for projection.

At level zero use the subset differences in
Section~\ref{ct:cover}, with the grouped powers just
estimated. The difference of a path touching $d$ clusters
costs $3^d$ summed over its possible tags. Since
$d\le C(1+a/L_0)$ for $a$ full groups, this fits the
geometric sum. The full cluster reads cost $O(L_0^4 n)$
in the log. The same proof gives \eqref{fr:tag} with
the cell weight since a walk costs $b_0^{C u(1+a/J)}$
outside those reads. More precisely include all short
walks within distance $J$ of a cluster in its mandatory
read before exponentiating. Only longer walks incur the
extra weight. This avoids a power of $b_0$ per short
bilinear. The independent original draws are integrated
once on each component.

\begin{proposition}\label{fw:gas}
At the lengths of Section~\ref{fr:scales} write
\begin{equation}\label{fw:gasP}
 \sum_D\sigma_D P_j(Y^D,\eta)
 =\mathcal J(V,\eta)\sum_{\{N_1,\ldots,N_p\}}
                     \prod_a \mathsf k_{N_a}.
\end{equation}
The sum is over disjoint supports of connected groups
of reads, including the empty family. At the regular
lengths use only the coefficient with no letter, with
argument $V$ itself. Give a letter the norm
$e^{-D_* L^4|Z|}/g_Z$ with $D_*$ sufficiently large.
The groups and the terms of the logarithm of their sum
have incident absolute sums at most $b^{-1/12}$ with
weight $b^{4u k}$ in the sum of the constituent lengths.
At the regular lengths the part of this logarithm other
than the first $k_0$ cumulants of the short exponent
has incident sum at most $b^{-P-2}$ through twelve
derivatives, with weight $b^{2u k}$.
\end{proposition}
\begin{proof}
For each $D,F$ insert \eqref{fr:changeH} and the
successes on the unchanged blocks. Use independent
reference noises everywhere, including above $F$.
On the support of the dummies and all successes the
change to reference slots is bijective and the taper
equals one. The Haar Jacobian cancels, and each dummy
integrates to one. The sum over $F$ therefore gives
the original integral. Use \eqref{fw:allc} at the entrance,
taking the coefficient of the whole old list. Divide
each old member by the prices of its own tag, which
occur once in \eqref{fr:changeH}. This is an identity
even for $X_i(v')$ in the regular domain with rough
blocks. Use no such expansion at an unrestricted bare
entrance.

Expand the reference increments as $1+(e^{-w}-1)$,
the successes as $1+(T_x-1)$, and the discarded
differences by the same exponential rule. Keep the near
likelihood and the near odd differences exponentiated.
Use intersection of supports including integration
coordinates and all conflict tests. A failure carries
the local calculation within $L/4$, with margins for
the old cluster tests. A restoration carries its blocks
and the corresponding margins. Include all short
substitutions in a read. If two changes enter one near
term their enlarged supports intersect. A selected
distant difference carries all the changes in its read.
A success difference conflicts with failure at its own
block. All possible old rough blocks are near failures,
so any chain determining an old cluster lies in one
connected group. Old members on overlapping reads are
joined before integration. There is no exclusion on
their tags except using each cluster once. Consequently
components can be evaluated with just their own changes
and recombined uniquely, as in Lemma~\ref{ct:gas}.
Unselected increments have value one. Product integration
now proves \eqref{fw:gasP}. One may take the actual
sets of sites with fixed margins for intersection, then
majorize intersection by common cells for counting.
This keeps the construction independent of the counting
grid.

Here are details on the majorants. The near odd terms
cost $e^{C_r L^4(n+f)}$. Test differences outside
a fixed enlargement of $D\cup F$ have independent
Gaussian tail cost $e^{-c_r t^2}$ per block after
separated selection. For those inside, take the sum
over subsets at cost $2^{C(n+f)}$. There are at most
$C_r f$ candidate old blocks. For each subset of $q$
actual ones use Lemma~\ref{fr:charge}. By \eqref{fr:tag}
and the projection estimate the remaining cost of the
old cover, with weights on its new supports, is at most
\[
 \exp\{C_r f+C_{s_1} L_i^4 q+C_r q\log b\}.
\]
To justify the count, start at the first unassigned
block in a fixed order. A tag of length $k$ can be
specified by a tree of at most $C k$ old cells through
that block and the subset of the blocks it meets.
This costs $C^k$ including a choice of integer length.
Use a quarter of $u k\log b_i$ for this count, and
another quarter to specify a projected extension of
length $k'\le C_0(1+k/r)$. A short projection is
already in the enlargement of its failure. For one
leaving this enlargement $k'\le C k/r$ and
$k\ge c r$. Thus the remaining old weight pays
$b^{20u k'}$ and leaves $b^{-c u r k'}$ for each such
extension by the choice of $s_0$. The same calculation
works with the old support sum inside the integral.
First specify its projected cells, then use the old
sum at the given arguments. Summing these extended
trees at any incident cell costs at most $b^{-2}$ by
the choice of $r$, since there are $C^{k'}$ shapes
and at most $C_r$ potential old starting blocks per
cell. This count, including the choice of a subset of
candidate blocks, uses no bound by the number of
partitions of an arbitrary list.

For a cover with $i>0$, the exponent $-\chi b_i q$
absorbs the old block charges. For a regular expansion
$f_1=f$, so the failure gain absorbs them even at
the shorter length. For $i=0$ with no old members
there is no charge. Thus before letter weights and
ordinary small attachments the cost is at most
\begin{equation}\label{fr:net}
 g_D\exp(C_r L^4 n-c_r b^{1/40}f_1).
\end{equation}
The constants in the new $L^4 n$ charge are independent
of $C_{s_1}$ in the old bound. Near failures have only
$C n$ possible positions. Assign them to the first
incident restoration and include their whole possible
region in its read for counting. At most $C(L/J)^4$
cells per block are needed. Their weights and any
fixed exponential in their number fit in the new
charge. With the stated discount a restoration has
incident sum below $b^{-2}$, since distinct clusters
occupy distinct blocks. A far failure has the same
bound. These estimates hold with any fixed exponential
in the number of cells, by increasing the floor.

For the remaining increments use Lemma~\ref{fr:station}
and $|e^w-1|\le |w|e^{|w|}$. For reference scalar and
odd terms one may keep the short labels separately.
For old members the preceding scan bounds the sum at
specified failures and specified extended trees by the
product of the corresponding costs. Allow the trees
independently after this bound. They are small attachments
rooted in the failure enlargements. Hence all elementary
objects have incident sum below $b^{-1/8}$ with the
weight $b^{8u k}e^{10k}$. A connected subset is bounded
by summing trees rooted at one of its objects. Children
of a vertex of length $k$ with their descendants cost
at most $\exp(k b^{-1/8})$ by induction on the depth,
using $1/d!$ for $d$ ordered children. This gives
the group bound. For the log expand exclusions including
self-exclusion. At fixed vertices order all edges.
Connected graphs giving one increasing greedy spanning
tree differ by arbitrary subsets of the edges later than
the tree path joining their ends. The alternating sum
is at most one per tree. The same rooted bound applies
again, with repetitions and the exponential factorial.
This is the argument of Lemma~\ref{ct:insert}. Absolute
convergence and exponentiation give the identity at
unit activities. It proves the first incident estimates.

\paragraph{Derivatives of the discarded terms.}
In a group with a failure, hold \emph{every} reference
raw slot $v$ and every extra slot $v'_F$ fixed. A
passing neighbour may enter a merely measurable coefficient.
Holding every raw slot fixed keeps its argument fixed.

Include unused variables with integral one. At fixed
raw slots all old densities, tests of old roughness,
draws, repairs and old coefficients have fixed arguments.
The reference law in these coordinates is the product
of the Gaussian densities and tapers at
\[
 z=H^{-1}\sqrt b\log(vd^{-1})
\]
times the inverse Jacobian of \eqref{fr:chart}. At
fixed output links $e_1,\ldots,e_p$, $1\le p\le12$,
\[
 \sum_\nu |\partial_{e_1}\cdots\partial_{e_p}z_\nu|
 \le C_r b^{2p} .
\]
Indeed differentiate $Hz=\sqrt b\log(vd^{-1})$.
For the first derivative sum the column of the
differential at $e_1$ and use $|z|_\infty\le T$.
Every further term has a summable column at one
differentiated link or a lower differentiated $z$ in
$\ell^1$, with bounded rows and columns for the other
factors. The inverse has both bounds. The trace of
$H^{-1}\partial H$ and its derivatives have the same
property. For the product Haar Jacobian sum its local
log derivatives in the same way. These sums hold even
when the differentiated slots are outside the original
group. Thus a derivative of the product law costs at
most $C_r b^{4}$ per differentiation, allowing up to
twelve tapers replaced by the indicators of their balls.
For these replacements sum the absolute derivative
coefficients before integrating, using the exponential
entry envelopes in the preceding column argument.
There is no factor equal to the volume. The integrand
extends by zero through the edge of each coordinate
chart.

Derivatives on dummies cost a fixed power per slot
against normalized enlarged smooth dummies, still within
$t$. A derivative of a failure or test difference
retains a slot above $t$. In \eqref{fr:pay} one may
replace a differentiated $1-T_x$ by the indicator of
that displacement after taking out the derivative cost.
The comparison of positive densities uses only the
bound by one and the support of this factor.
A derivative of the near
scalar ratio costs at most $C_r b^{2p}$ times a polynomial
in its read size times the undifferentiated ratio without
the differentiated tests. Use Proposition \ref{ind:K}
for the last pin. The other raw pins do not move.
For stationary substitutions mark the differentiated
rows, using the spare leg radius in Lemma~\ref{fr:station}.
An expanded smooth increment may lose its small factor
when differentiated. The long tail estimate still holds
for its raw derivatives by the old twelve orders or
the differentiated determinant series. Cost at most
$b^{40}$ per derivative for a marked smooth factor,
including the change to fixed raw slots. These bounds
also cover smooth products at fixed noises in groups
without a failure. Integration is justified by domination
on each finite torus. The integral itself is independent
of links outside its original read. Summing over links
in that read, choosing marked positions and applying
Leibniz' rule costs at most $C_r(1+J)^C(1+k)^C$ for
a term of total length $k$. The available exponential
in $k$ absorbs this polynomial. Altogether $b^{800}$
bounds the loss through order twelve, allowing also
the indicated tapers in Lemma~\ref{fr:charge}. This
estimate uses the full product law separately on each
group in the logarithm.

Every contribution containing a failure or test
difference therefore still has an arbitrary inverse
power of $b$ to spare. A distinguished discarded
exponent has $b^{-3P}$ before losses. For the remaining
groups multiply the short exponent by a common complex
parameter of modulus at most $b^{1/100}$. The same tree
estimates apply. Cauchy's inequality bounds the tail
above $k_0$ by $2b^{-k_0/100}$ times the bound on the
circle. With no tests, failures or discarded increments
the log is exactly the log of the product integral of
this exponential. Its first coefficients are minus
\eqref{fw:cum}, with the tapered law. This proves the
last assertion.
\end{proof}

\subsection{The logarithm and the cover}\label{fr:logarithm}
\begin{proposition}\label{fw:log}
At a regular output, with the conventions of
Section~\ref{fr:scales},
\begin{equation}\label{fw:logP}
 -\log P_j(Y,\eta)=-\log\mathcal J(Y,\eta)
                       +\mathcal C(Y,\eta)+\mathcal L'(Y,\eta).
\end{equation}
The long remainder has the incident bound $b_j^{-P-1}$
with weight $b_j^{u k}$ through twelve derivatives.
At every output \eqref{fw:allc}, \eqref{fr:tag} and
\ref{fw:l-all} hold. The readings satisfy \ref{fw:l-lift}.
\end{proposition}
\begin{proof}
For the first assertion take the regular expansion in
Proposition~\ref{fw:gas}. The scalar log is real by the
antilinear change of basis of Lemma~\ref{fw:pf}, which
preserves each spinor integration and commutes with
real link operations. Use invariant groupings, retaining
whole fibres. Exponentiation proves positivity. A
cumulant vanishes unless its independent reads connect,
so its radius about a first anchor is at most $C_*J$.

For the second assertion take the cover length and read
the log coefficients with letters. Its constant in the
letters is the log at $V$ relative to $\mathcal J$.
The density there is exactly the one already constructed
at the regular length, by composition of the integrals.
Rooting at a block of a given tag and undoing its discounts
gives \eqref{fr:tag}. Read $V$ in the original field
with the fixed filling margin, included in every support.
To recover \eqref{fw:all}, take the coefficient of the full
list and group the selected members by connected components
of the blocks that their supports meet. A component
contains every cluster it meets since each occurs once
and is connected. The sum of products with that component
depends only on its blocks and the neighbouring tests.
Two components with no common or neighbouring block
recombine freely. Fix the clusters of one component and
its block support $S$. For each partition into tags $D$
and each choice of their block supports $U_D$, the union
of the $U_D$ must equal $S$. After division by the prices
the contribution in absolute value is at most
\[
 \prod_D\big(b_j^{-u|U_D|/162} M_D(U_D)\big).
\]
Indeed $b_j^{u k/2}\ge b_j^{u|U_D|/162}$ for each read
of length $k$ with block support $U_D$. The bound is
independent of the field and draws.
Take the supremum at this $S$ and then sum. Each choice
of tags and supports enters once, and $t(S)\le L_j\sum_D|U_D|$.

Start each tag at the first remaining cluster in a fixed
order. Given $U_D$ there are at most $2^{|U_D|}$ choices
of the clusters it carries. The factor
$2^{|U_D|}e^{4\omega L_j|U_D|}$ fits in
$b_j^{u|U_D|/162}$ by Section~\ref{fr:scales}, decreasing
$\omega$ if necessary. Use the fixed-support bound after
\eqref{fr:tag} with $C^{|U_D|}$ for the shapes, summing
the sizes after extracting $\exp(C_{s_1} L_j^4 |D|_{\rm b})$
where $|D|_{\rm b}$ counts tagged blocks. These counts
sum to $\mathsf n$. The remaining geometric sum costs at
most one per tag. Thus \eqref{fw:Bb} follows from
$C_{s_1}L_j^4\le\frac12\log^5 b_j$.
The coefficients before this regrouping can be used at
the next entrance by Lemma~\ref{ct:canonical}.

\paragraph{Common lifts.}\label{mt:divisions}
Only earlier long terms introduce auxiliary divisions
into a regular core. Average after integration.
At period
$N>100l$ and spacing $l$, take two or three exceptional
intervals of lengths $l+a$ with $0\le a<l$ uniform subject
to their sum being $N$ modulo $l$. Space them evenly
by ordinary intervals and translate uniformly. Three
times the first law minus twice the second has mass
one and variation at most five. On arcs shorter than
$N/10$ the only corrections to the infinite translated
law are sums of single exceptional interval corrections.
Indeed sum over complete ordinary intervals on either
side of each exception, covering the affected centres.
Each other complete interval has exactly its infinite
average. The single residue marginals are uniform and
$3\cdot2-2\cdot3=0$. On circles with $N\le100l$
translate any admissible division. Take products in
the axes. Apply this also to the auxiliary repair mesh.
Keep the output division and draws in a cover. Average
only the internal choices, using invariance of each tag
sum. For the regular log average also the failure
division. No cancellation is used in the bounds. Each
new operation costs a fixed variation, since earlier
averages are already included in the entering labels.
The fixed variation for a cover is included in the
$L^4 n$ allowance. The regular stationary terms independent
of these divisions are unchanged.

If an interval needed with its margins exceeds $N/10$,
record the circle as a witness, within a fixed multiple
of the read length. If $N\le100l$ record it at the cost
of at most $100l$. For a failure or restoration this
cost is included in its block allowance. For cuts on
the scale $J$ include this geometric factor in $C_0$
and the short weight choice. For the original mesh the
periods are multiples of $q_0$ and translations at ends
$3^j\ge q_0$ preserve the mesh. At earlier ends only
the discarded bare integrals see that mesh. Embedded
reads now have common expressions. If a common cube
contains the support and its margins, no witness can
round a missing direction. This proves exact agreement
of the long and cover terms and of the compact rules
on their full reads. The norm agreement for smaller
cubes is given in Lemma~\ref{fr:orders}. Average over
chart symmetries as in \eqref{fw:newcore} before taking
the two jets. All these operations commute with
subtraction of the values at one.
\end{proof}

\subsection{The derivative orders in the regular induction}\label{fr:regular}

\begin{lemma}\label{fr:orders}
With the cutoffs of Section~\ref{fr:scales}, the estimates
of Proposition~\ref{fw:smooth} hold at both regular lengths
$s_0,s_0-1$. At a shorter bare length the sources have
the same bounds with a constant depending on the length.
One can carry bounded site derivative sums of orders six
through twelve for $g_i,E_i,V_i$, in addition to the
bounds through five. The bound for $g_i$ through seven
can be taken as in \eqref{fw:gseven}.
\end{lemma}
\begin{proof}
We specify the stronger norms used for this assertion.
Use the weights of Proposition \ref{ind:transS} for
scalar orders through five, with $\Xi$ large. They
dominate (\ref{ind:smoothnorm}) at the correction rates. In
\eqref{fw:smg} and the induction of Proposition~\ref{fw:bounds}
use these weights on both sides. Likewise use the same
weighted agreement seminorms on both sides of the spin
recursions. The final constants in \eqref{fw:regb} include
the fixed norm conversion. At higher orders sum over differentiated
links with the supremum inside. For spin terms one can
also put this supremum inside the link sum, after taking
the leg norm. Keep the largest distance including
the legs. Take the pair coefficient at its first leg,
combining all contributions there. Take this convention
also on passing from level zero. For terms with more legs
keep their original anchors and collect at the parent.
For agreement carry the difference of values at a rate
$\lambda$ large compared with the derivative rate $\nu$,
weighted by a separate small fixed factor. Include legs
outside a common box by their tails, or use the smaller
rate for those tails as specified below. All agreements
compare in a common frame. Use norms on a slightly larger
regular domain in the induction, with a fixed factor of
slack in the half domains of (D). This is possible by
taking the half-domain restriction on the output in
Section~\ref{fw:norms} and using the strict contraction
into its interior at the two regular lengths. Equivalently
run the estimates up to the given boundary, using derivative
interpolation only at the strictly interior images.

\paragraph{Stationary derivatives.}
We give the details that permit cuts before the choice
of the correction rates. For the total classical scalar
use the order extension following \eqref{fw:long}.
For a site use the stationary formula in the proof of
Theorem \ref{ind:run}, grouping fine sites above the
anchor and adding the pin values there. Derivatives of
the section through order eighteen have exponential rows
by differentiating the stationary equation. The term in
its highest derivative has the pinned Hessian as coefficient,
whose inverse has exponential rows by the spectral floor
and conjugation. Each remaining term is a product of
lower derivatives joined by the higher rows of the
total cost. At one descent the rates can be fixed through
these finitely many orders. This also gives the estimates
along a string by the path bound in Lemma~\ref{fr:station}.

For a site derivative of order $p\ge 3$ the only term
with the old order $p$ has $p$ first derivatives of the
section. Use Lemma \ref{ind:chartS}(d) and the gauge
identity at the anchor. Over a fixed large ratio $R$ its
coefficient is at most $C_p R^{4-2p}+o_\rho(1)$.
Indeed the $R^4$ fine anchors each cost $p$ rows bounded
by $(C R^{-2}+o_\rho(1))(1+d)^2e^{2\nu d/R}
+o_\rho(1)e^{\nu d/(2p)}$, at old distance $d$.
The exponential in the old maximum distance absorbs
their product and the new distance when $R>10p$,
with a fixed constant. The rate $\nu/(2p)$ follows
by the same path subtraction as in Section~\ref{fw:norms}.
A gradient insertion is eliminated by differentiating
gauge invariance with the parameter held fixed. It acts
on another direction or a leg and reduces the link order.
All lower terms have bounded sums by induction in order.
For the stationary spin kernel the leading derivative
is the same one between the two mean matrices, by the
inverse identity. Its coefficient for $p\ge1$ is
$C_p R^{1-2p}+o_\rho(1)$ by \eqref{fw:rows}.
For a fixed first leg, sum the first mean down its column,
which costs $C R^4$ times the row bound, by summing over
ancestor sites and offsets with a spare exponential.
Sum the second mean along its row. Frame derivatives
cost polynomial factors in distance, absorbed as above.
Start this induction with the curvature and free row
estimates of Section~\ref{fw:secC}. These arguments
use a fixed preliminary length and give uniform site
sums through order sixteen for both classical fields.

For agreement of classical values use
Theorem \ref{ind:run} and the agreement proof in
Section~\ref{fw:secC}. For a short common circular
direction first lift to repetitions, then sum over the
lifts of the second leg with its signs. The section
repeats by uniqueness, and so do the scalar site values.
For derivatives through fourteen one can difference in
the common interior, using the two spare orders. Explicitly
an order $p$ difference quotient of mesh $h$ costs
$C_p h^{-p}$ times the value difference and has error
$C_p h$ by order $p+1$. Take $h=e^{-cR/(p+1)}$
for value agreement $O(e^{-cR})$, absorbing polynomial
counts by decreasing the rate. Outside the inner half
use the derivative tails. The classical estimates hold
on the larger domains of Part~I, so these variations
are allowed. This proves the fixed stationary rates used
in Lemma~\ref{fr:station}. For an inverse or a square
root use the resolvent identity on the inner half and
the two exterior row tails as in Lemma~\ref{ct:hessian}.

\paragraph{First cumulant.}
Write $X(z)$ for the lower chart field. The linear transport
of each correction is its expectation at $X(z)$ with the
stationary spin substitution. For $g_i$ add back the value
subtracted at the centre before estimating this expectation.
All the statements below allow the cut errors of
Lemma~\ref{fr:station}. To compare a cut scalar classical
term with its uncut value one uses the same site grouping
in both. For a pair use the same first leg. The errors
through order twelve, after multiplication by $b$ and
the read weights, are $O(b^{-3P})$. In a separated
correction the uncut tails are estimated from the
classical summand beyond the compact read. Thus estimates
on the separated summands require no finite range for
either of them.

\paragraph{Displaced arguments.}\label{rd:shift}
At fixed $z$, $X(z)$ and its differential differ from
the stationary map by $O_r(b^{-7/16})$ in sup and in
exponential rows respectively, by \eqref{fr:chart}.
At the highest link derivative use the old derivative
at $X(z)$ itself. Subtract the gradient with the
stationary parameter at this displaced argument. The
change in that gradient costs $C_r b^{-7/16}$ times
the parameter, bounded by summing along the paths in
Lemma~\ref{ind:chartS}(d). Transport noises in the anchor
frame along these paths. This preserves their law.
Differentiation inserts $dR$ on spin transports and
$\ad$ on link frames. Path lengths cost polynomials
in the old distance, absorbed by the exponential.
The leading coefficients change by $o_b(1)$ at fixed $r$.

Thus the diagonal coefficients on link orders $p$ are
bounded, up to $o_\rho(1)+o_b(1)$, by
\[
 C_p r^{4-2p}\quad(p\ge3,\ \text{scalar}),\qquad
 C_p r^{4-2p}(C_\circ r^{-3/2})^d
                 \quad(d\ge2\ \text{uncontracted legs}).
\]
Derivatives of substituted rows leave lower link orders
of the correction. A frame change acts on legs as well,
and any polynomial in the degree fits the spare radius.
For contracted terms take the internal weight to be one.
At least two noise legs are needed. For $d$ input legs
the sum of terms with such a pair, divided by the
entering weight, is bounded by
$C_r\kappa^{-2}d^2 2^{2-d}$ by reserving two noise
rows and summing all other choices with the half-radius
bound. This also applies at fixed derivative order on
the entering coefficient. If reanchoring at a surviving
leg is required, first sum at twice the target rate with
a spare exponential. The distance to the new anchor
is at most twice the old radius and the spare exponential
sums the old anchors. This is possible on a projected
term since the old rate gains the factor $r$.
Terms from $V_i$ to the pair and from either positive
degree to the scalar need only a bounded coefficient.

For the scalar Hessian at one use
Proposition \ref{ind:transS} at zero noise on $c(g_i)=0$.
The change at order two costs $O_r(b^{-1})$ times the
bounds through four by taking two derivatives in the
displacement parameter and using evenness. For the pair
in values use Lemma~\ref{fw:twoleg} at the centre and
one spare derivative for noise displacement. The flat
comparison there includes $C_r e^{-c n_i}[E_i]$ on
a finite torus, where $n_i$ is its shortest side.
Use agreement on the inner cube and the tail for other legs.
For the zero-jet flat kernel telescope a displacement
into first differences, subtract its linear part and
telescope each difference of translations once more.
The resulting two difference kernels have total row
cost bounded by the second absolute moment at a smaller
rate. Reversing the first differences gives the form
used in Lemma~\ref{fw:twoleg}. The side error is small
by the last choice of $n_*$.

Here is a convenient precise agreement convention for
spin terms. Carry the bound in values at rate $\lambda$
on differences of the entire polynomials, with coefficient
distance weights in all derivative sums at a smaller
rate $\nu$. In comparing two transports agreeing to $R$,
couple the product noises in that cube. For anchors over
its centre change one bottom field to the other inside
$2R$ fine units. The cost is $C_r e^{-c R}$ times the
first derivative bound by the stationary agreement and
the small displacement. The splice stays inside the
strict interior for $R$ large. Compare the entering
coefficients by their value agreement there. For legs
outside $2R$ use the same argument with radius
$\lfloor rR/4\rfloor$ instead of $2R$, and bound the
leg tails by $C_r e^{-\nu rR/5}$. Rows starting inside
that radius agree up to $C_r e^{-cR}$ with the same
tail convention. Thus the old value agreement coefficient
costs at most $C_r e^{-2\lambda R}$, with all other
rates larger than $2\lambda$ by the choice of $r,\lambda$.
Below a fixed $R$ use the value sums. Weight this
agreement seminorm sufficiently lightly after fixing
the derivative weights. In Lemma~\ref{fw:twoleg} agreement enters on the lift only in passing to limits. On a torus its coefficient is $O_r(e^{-c n_i})$.
 This permits
the light weight before taking $\rho$ small. For
differences through order two use the difference quotient
argument on the inner cube, with the derivative tails
outside. More explicitly, for derivatives outside a
common cube one needs the rate $\nu$ only, which the
individual sums supply. For those inside use the
interpolation on a strictly larger domain at the entering
images, or differentiate the transport there and use
entering derivative agreement on the inner cube.
The latter gives $C_r e^{-\nu r R/5}$ times that agreement,
plus the stationary errors and the terms with distant
legs. This proves the derivative agreement by induction
also on the boundary. The scalar value agreement is
estimated in exactly the comparison of
Proposition \ref{ind:transS} at zero noise. The extra
displacement changes values by $O_r(b^{-7/16})$ times
the entering derivative bound. Its agreement costs
$o_b(1)$ by the same comparison, taking the smaller
of the uniform small bound and the faster exponential.
The factor $\rho^{-2}$ is fixed here.

\paragraph{Other cumulants.}
On a short read a derivative through twelve of the
classical cubic remainder costs $C_r b^{-1/2}T^3$ in
the unweighted sums, with a polynomial in $J$ allowed.
Use the third order integral remainder and the stationary
derivatives just proved. For the other classical variations
one power of $T$ suffices. The pin normalizers with
the minimum subtracted have bounded derivatives at each
fixed order on this domain by the change of variables
in Proposition \ref{ind:stat}(a). The variation of
$g_i$ through order eleven costs $C_r b^{-1/2}T$ using
one more order. Its twelfth derivative costs a bounded
sum. For $E_i,V_i$ use their size $O(1/b)$ through
five, and bounded higher orders. In every cumulant
of order at least two with at most twelve derivatives
there is a small differentiated or undifferentiated
factor. The only possible exception at order twelve
is two positive-degree factors each differentiated six
times. At interior arguments order six is $O_r(b^{-1/2})$
by differencing order five with step $b^{-1/2}$ and
using order seven. Use this entrywise with polynomial
counts on compact reads, and classical tails beyond.
The number of anchors and link choices in the connected
read costs a polynomial in $J$ for fixed $k_0$. Its
exponential costs at most $b^{1/100}$. Thus all these
terms are $o(1)$ through twelve, also in value agreement
by compactness of the combined reads. In this last
estimate keep classical cut differences with their own
agreement. Mixed cumulants through five containing
$E_i$ or $V_i$ are $o(1/b)$ by the same count.

For the sharp $1/b$ source estimate through five remove
the powers of $J,T$ as follows. For each classical
increment and for $g_i(X(z))-g_i(X(0))$ take the
difference of successive restrictions to noise balls
of radii $a$ and $a-1$, setting other noises to zero.
For the spin noises use the row tails. For a link noise
integrate its differential along the segment setting
it to zero, with all intervening fields in the chart.
The resulting bound in any fixed Gaussian moment norm,
through five derivatives, is
$C_r b^{-1/2}e^{-c a}$ for a classical increment,
with the additional factor $1+\mathsf G$ for $g_i$.
Indeed the old differential sums have one more order
for that segment, and summing over noise positions
uses their exponential rows. Each occurrence of a
noise has bounded moments under the tapered law.
For $g_i$ the seventh order permits a further difference
or one spare derivative for comparison. The distance
weight on external arguments can be taken at a rate
larger than $10\lambda$ before these estimates, since
the old rate is multiplied by $r$ and the stationary
rates are fixed. The difference of evaluations on a
common cube has the same estimate at a smaller rate.
Use the inner half comparison for the stationary rows
and interpolate the old value agreement for one old
derivative, as in Lemma \ref{ind:taylorS}. Only values
need the faster agreement rate. For orders one and
two use interpolation with the five derivative sums
or the same comparison with two further derivatives.
A nonzero cumulant has overlapping balls along a
spanning tree. Distances of its centres from the first
one are at most twice the sum of radii. The exponentials
therefore sum over radii and centres with the required
rate left. H\"older's inequality uses only finitely many
moments. A classical first cumulant starts at order
$b^{-1}$ since the cubic and linear leading noises
are odd. Its remainder has the same estimates by one
further Taylor order. Two or more increments cost at
most $C_r/b$. For a contribution with legs and a scalar
correction there must also be a spin increment. With
two or more scalar variations the extra $b^{-1/2}$
absorbs their fixed bounds. This gives the linear
dependence $C_r(1+\mathsf G)/b$ in the sources. The
offset \eqref{fr:offset} is counted once. Its coefficient
vanishes by Lemma~\ref{fw:onepacket}.

Choose the scalar bound through five by the zero
coefficient contraction, using a strict margin below
$1/2$ by increasing the length in the proof of
Proposition \ref{ind:transS}. Choose the degree at
least four bound next, then the pair bound as in
Proposition~\ref{fw:bounds}. At orders six through
twelve choose bounded constants in order, at equal
order first for $V$, then $E$, then $g$. The diagonal
factors above are below $1/4$ after choosing the
length and leg radius. All terms with lower derivatives
are bounded, and the other cumulants are $o(1)$ after
these choices. At orders six and seven the positive
degrees feeding the scalar are $o(1)$ by interpolation
of order five with order twelve at the interior images.
Thus the scalar bounds there need only $C_r(1+\mathsf G)$.
This closes the simultaneous induction by taking the
floor last. Summing over anchors with a smaller rate
gives (L3) for the totals. At a bare start use the
grouped overlap directly, with no linear correction
to transport. The same source bounds hold at all
the finitely many shorter lengths.
\end{proof}

\subsection{Choosing the scalar bounds}\label{fr:choose}

\begin{lemma}\label{fr:order}
The comparison constants can be fixed before the final
bounds on the corrections and on the errors in the drift.
Both regular lengths can be used in the extraction of
\eqref{fw:newcore} and in comparisons at the preceding end.
\end{lemma}
\begin{proof}
Use the cut radius computed with the entering strength
in the two extractions. This avoids a dependence on the
outgoing number. At that end all definitions of support
weights can use the actual strength, since for fixed
length the ratios of logarithms tend to one. The spare
factors of two in the read estimates and the factor two
in the exponent of the last estimate of
Proposition~\ref{fw:gas} allow this change.

First take the leading scalar numbers $c(u_{l,l+1})$
of Lemma~\ref{fw:additive}, with unit spin pins and
the limiting pin normalizers, omitting \eqref{fr:offset}.
They are bounded and converge exponentially to
$-\delta_K$ by Lemma~\ref{fw:classlim} and
Proposition~\ref{fw:number}. These classical assertions
use no positive comparison. Reserve for the actual
one-step differences an error
$\min(1,\delta_K/4)$ about these numbers. Likewise
reserve error one about the link numbers of
Lemma \ref{ind:drift} before adding $c_j$.
These bounds fix a bound for $|c_j|$ and the intercept
in $b_i-b_j\ge\delta_K(j-i)/2-C$. Use them in
Proposition~\ref{fw:mchain} and the choices following
$\rho$. In the smooth comparison recursion the bounded
multiple of $W/2-\mathsf C_j$ adds only a bounded
zero-coefficient source. Its transported coefficient
costs $O(1/b)$ by Proposition \ref{ind:transS}.
Choose the resulting comparison remainder bound before
requiring its $O(1/b)$ error to be below one.

At the actual step, form the short expression first
using the entering long bound and both previous ends.
To compare two computations of a previous end, put
them on one cube of side between $b$ and $2b$, large
enough for both compact rules. The same full logarithm
occurs by \eqref{fw:logP}. Take its two-leg row and
the Hessian of its scalar sum at one. The difference
of the two compact answers is the difference of the
long answers, including after rescaling. Hence the
first displacement moment for the pair and the second
for the scalar cost $O(b^{-P+4})$, using the incident
sums and the diameter of the cube. Compact moments
here equal the infinite moments exactly. Take the normalized
spin and colour trace separately on each $K_\alpha$ for
the slope. For the scalar use Lemma~\ref{ind:coeflem}. Constants cancel. Thus the
preceding slope is one and its strength is $b_{j-1}$
to this precision in the shorter computation.
The slope and scalar subtractions in
\eqref{fw:zbound} and Lemma~\ref{fw:onepacket}
now give the reserved drift up to $O(1/b)$ with a
fixed constant after choosing the correction bounds.
For the scalar use the exact addition of the leading
stationary coefficients by Gaussian elimination in
Lemma~\ref{fw:additive}. Increase the floor last.
This closes the reservations before the use of the
positive comparison at the new end.

For volume bookkeeping include at $h$ all ancestors of allowed
last grids under the reserved drift. Their volumes
are at most $e^{C_T(b_h+C)}$ by the preceding inequality,
since $C_T\delta_K/2>\log81$. One can take the union
over all continuations within the reservations. It is
closed under taking earlier grids. The additive constant
does not affect the capped $e^{-c b_h^2}$ errors.
\end{proof}

\section{The next level}\label{fw:secF}

This section carries out the induction for \ref{fw:l-one}, \ref{fw:l-reg}, \ref{fw:l-all}, \ref{fw:l-mass} and \ref{fw:l-lift}. It uses Sections~\ref{fw:secB} to~\ref{fw:secE}. The order of the steps is as follows. Statements \ref{fw:l-cl}, \ref{fw:l-kernel} and \ref{fw:l-pos} are proved for all levels without induction on the rest. Let the theorem hold below the level $j$.
\begin{enumerate}[label=\textup{\arabic*.},nosep]
\item Proposition~\ref{fw:smooth}, on $\Z^4$ and on all tori, gives the core terms. They define $z_{j-1}$ and $b_j$.
\item \ref{fw:l-run} follows from the formula for $b_j$, by Section~\ref{fw:secG}.
\item The number $c_j$ and \ref{fw:l-chain}, \ref{fw:l-ext}, \ref{fw:l-price} are in Section~\ref{fw:secB}.
\item Section~\ref{fw:secE} gives the long terms, the cover and \ref{fw:l-lift}.
\item \ref{fw:l-one} and \ref{fw:l-mass} are proved last. The bound for the mass is used at later levels only.
\end{enumerate}
\ref{fw:l-iv} uses the other statements at all levels and is proved in Section~\ref{fw:secH}.

\subsection{Level zero}

\begin{lemma}\label{fw:start}
The theorem holds at the level zero, with $b_0=\beta$, $g_0=0$, $V_0=0$, $\epsilon_0=0$, $[E_0]\le\beta^{-P}$, $\{\mathcal L_0\}_{\rm c}\le\beta^{-P}$, and \eqref{fw:allc}, \eqref{fr:tag} hold.
\end{lemma}
\begin{proof}
Let $X\in\mathcal D_0^{\rm r}$. All faces are at most $\delta_{\rm f}$, so the filled copy of $X$ is $X$, and
\[
 P_0(X,\lambda)=e^{-\frac12\beta W(X)}e^{-\frac12\lambda^{\mathsf T}CD(X)\lambda} .
\]
Write $D$ by the grouped walks of Lemma~\ref{fr:station}, and let $D_<$ be the part with walks shorter than $J$. Average this cutoff over the signed permutations and transpose the reversed paths with $C$ to retain a skew pair. Its free part is scalar in colour, since every path is one at trivial links. Let $D_<+t\,\mathsf s$ have the coefficient one at $i\gamma\cdot p$, with $\mathsf s$ as in Lemma~\ref{fw:twoleg}. The first moment that is left out in $D_<$ is at most $C(1+J)^Ce^{-cJ}$, and so is $\abs t$. Put $E_0=D_<+t\mathsf s-D$ and $\mathcal L_0=\frac12\lambda^{\mathsf T}C(D-D_<-t\mathsf s)\lambda$. For $A$ large the bounds of the walks give \ref{fw:l-reg} and its stronger form \eqref{fw:longc}.

Let $X$ be any field. The factor $e^{-\frac12\beta\{W(X)-W(X^\natural)\}}$ is the product of the prices of the clusters, since the two fields differ near rough places only and $W$ is a sum over faces. The cover of the other factor of $P_0(X,\cdot)/P_0(X^\natural,\cdot)$ is constructed in Section~\ref{fr:connected}, with the bound \eqref{fr:tag}. \ref{fw:l-chain} at the level zero is part of Part~I, and \ref{fw:l-mass} is trivial, since $D(1)$ on a torus is the sum over the lifts of $D_0^0$.
\end{proof}

\subsection{Normalization of the matter}

Let $P_j^{(z)}$ be the density for $z_{j-1}=z$. By \eqref{CH:K} a change of variables gives
\begin{equation}\label{fw:scale}\matlabel{\label{qk:e:rescale}}
 P_j^{(z)}(Y,\eta)=z^{2\abs{\Lambda_j}\dim K}\,P_j^{(1)}(Y,z^{-1/2}\eta) .
\end{equation}
Indeed the Berezin Jacobian for $\eta=\sqrt z\,\xi$ is
$z^{-2\abs{\Lambda_j}\dim K}$. We include in the symmetry average
the two maps $1$ and $(Y,\eta)\mapsto(\sigma Y,B\eta)$ before either
moment is taken. The symmetry of the local operations under $\mathsf C$
follows from the transport and Gaussian formulas. Group all indices of
one fibre before cutting. Since $B$ normalizes $\mathsf C$ and
$B^2\in\mathsf C$, the average satisfies \eqref{qk:e:sym}. It preserves
the reality of Lemma~\ref{qk:L:exact}. The scalar coefficient $c$ is
unchanged since $\sigma$ is an isometry. The full regular logarithm
is unchanged, with the transformed grids and divisions carried along.
For the packet from $i$ to $j$ let $\mathsf D_{ij}(p)$ be the kernel with two legs of the core terms \eqref{fw:Ssm} at the trivial field on $\Z^4$, with $z_i,\dots,z_{j-1}$ in the kernels.

\begin{lemma}\label{fw:slope}\label{qk:L:norm}
Let the packet from $i$ to $j$ be one of the regular computations of Section~\ref{fr:scales}, averaged over the lattice and colour symmetries before the numbers are read off, and let $\abs{z_l-1}\le\mathsf Kv$. Put $\mathsf S_i=\abs{\mu(E_i)}+[V_i]+(1+\mathsf G)v$. Then
\[
 \mathsf D_{ij}(p)=\mu'+\alpha'\,i\gamma\cdot p+O(\abs p^2),\qquad \abs{\mu'}\le C_r\mathsf S_i,\qquad \Big|\alpha'\prod_{l=i}^{j-1}z_l-1\Big|\le C_r\mathsf S_i .
\]
\end{lemma}
\begin{proof}
Proposition~\ref{fw:smooth} is used only for its sources, with the bounds of Lemma~\ref{fr:orders}.

\emph{The free part.} With general $z_l$ the recursion is $D^{-1}\mapsto z_l(27\mathsf QD^{-1}\mathsf Q^{\mathsf T}+\frac13)$. In $27\mathsf QD^{-1}\mathsf Q^{\mathsf T}$ only the term $k=0$ has a pole at $p=0$. If $D=A\,i\gamma\cdot p+O(\abs p^2)$, its pole is $(A\,i\gamma\cdot p)^{-1}$. So $A$ becomes $A/z_l$, and there is no term of order zero.

\emph{The term with $E_i$.} Its first order is the mean over $z$ of $(\mathsf M\eta)^{\mathsf T}CE_i(X_i)\mathsf M\eta/2$, and $X_i$ differs from the trivial field by $b^{-1/2}z$ times bounded rows. The mean of the first order in $z$ vanishes. So $E_i(X_i)$ may be replaced by $E_i(1)$ with an error $C_r\mathsf Kv^2\log^Cb\le v$. The result is the last display of Section~\ref{fr:jets}, with the amplitudes there for the given $z_l$. For $k\ne0$ one has $F_k=O(\abs p)$, so $M_k=O(\abs p^2)$. For $k=0$ one has $E_i^0(p/r)=\mu(E_i)+O(\abs p^2)$, since $\alpha(E_i)=0$, and $M_0$ is analytic. So the contribution to $\mu'$ and $\alpha'$ is at most $C_r\abs{\mu(E_i)}$.

All other terms with two legs are sources in the proof of \eqref{fw:smE}. They are at most $C_r\mathsf S_i$.
\end{proof}

\emph{Choice of $z_{j-1}$.} Let $i=\max(j-s_0,0)$. Compute $\mathsf D_{ij}$ with $z_{j-1}=1$ and let $z_{j-1}$ be its number $\alpha'$. It is real by \eqref{qk:e:jets} and close to one by the lemma and the earlier bounds on $z_l$. By \eqref{fw:scale} the kernel with two legs is divided by $z_{j-1}$. So the core terms of the level $j$ have at the trivial field exactly the slope one. At the preceding end the shorter computation has slope $1+O(b^{-P+4})$ by Lemma~\ref{fr:order}. Hence, if $j-1>i$, the lemma for the packets from $i$ to $j-1$ and from $i$ to $j$ gives
\begin{equation}\label{fw:zbound}
 \Big|\prod_{l=i}^{j-2}z_l-1\Big|\le C_r\mathsf S_i,\quad\Big|\prod_{l=i}^{j-1}z_l-1\Big|\le C_r\mathsf S_i,\qquad\text{so}\qquad\abs{z_{j-1}-1}\le C_r\mathsf S_i .
\end{equation}
Use the empty product if $j-1=i$. To estimate the second product,
first use the lemma at $z_{j-1}=1$, then substitute the chosen
$\alpha'$. Thus no bound on the new normalization is needed as input.

\subsection{The strength and the core terms}

Let $\mathsf G_\varpi=\sum_x\mathsf G_{\varpi,x}$ be the local functions \eqref{fw:Ssm} for the packet from $i$ to $j$, where the charts and kernels are those of Section~\ref{fw:coord}, moved by one of the $384$ symmetries $\varpi$ of the lattice that fix the site zero. Let $\overline{\mathsf G}$ be their mean over $\varpi$ and the two colour transformations just specified, with $z_{j-1}^{-1/2}\eta$ in place of $\eta$. The charts commute with gauge transformations and with translations of level $j$. So $\overline{\mathsf G}$ is gauge invariant and covariant under the symmetries of the lattice. Write
\begin{equation}\label{fw:newcore}
\begin{gathered}
 b_j=c\big(\overline{\mathsf G}(\cdot,0)\big)\ \text{ on }\Z^4,\qquad g_j=\overline{\mathsf G}(\cdot,0)-\overline{\mathsf G}(1,0)-b_j\mathsf C_j,\\
 \tfrac12\eta^{\mathsf T}C(D_j^{\rm cl}+E_j)\eta=\text{the part of $\overline{\mathsf G}$ with two legs},\qquad V_j=\text{the part with more legs}.
\end{gathered}
\end{equation}
$\mathsf C_j$ and $D_j^{\rm cl}$ have the symmetries themselves. So $c(g_j)=0$, and $E_j(1)$ has no term of first order.

\begin{proposition}\label{fw:bounds}
There are $\mathsf G$, $\mathsf K$ in the order \eqref{fw:order} such that $\norm{g_j}\le\mathsf G$, $[E_j]\le\mathsf K/b_j$, $[V_j]\le\mathsf K/b_j$ and $\abs{z_{j-1}-1}\le\mathsf K/b_j$. For $b_j\mathsf C_j+g_j$, $E_j$, $V_j$ the derivatives through the order twelve satisfy \textup{(L3)} of Part~I. $\abs{b_j-b_i}\le C_r$, and the bounds are the same on all tori.
\end{proposition}
\begin{proof}
\emph{$g_j$.} Let $g'$ be as in \eqref{fw:smg}. The coefficient of $g_i(\widehat X)$ is $c(g_i)=0$, by the proof of Proposition~\ref{ind:transS} at zero noise. The mean over the noise changes it by $C_rv\norm{g_i}\le1$. The other scalar terms have norms at most $C_r$. So $\abs{b_j-b_i}=\abs{c(g')}\le C_r$, and $\norm{g_j}\le\norm{g'}+\abs{c(g')}\norm{\mathsf C_j}\le\frac12\norm{g_i}+C_r$. Take $\mathsf G=2C_r$.

\emph{$V_j$.} Put $z=z_{j-1}$. A part with $n$ legs is multiplied by $z^{-n/2}\le2^n$. Since \eqref{fw:smV} holds with $2\kappa$, this is allowed. So $[V_j]\le\delta_3[V_i]+C_r(1+\mathsf G)/b_i$. As $b_j/b_i$ is close to one, $[V_j]\le\mathsf K_V/b_j$ with $\mathsf K_V=2C_r(1+\mathsf G)$.

\emph{$E_j$.} By \ref{fw:l-mass} at the level $i$ and \eqref{fw:mutom} below, $\abs{\mu(E_i)}\le C_r\mathsf K_V/b_i$. So $\mathsf S_i\le C_r\mathsf K_V/b_i$ and, by \eqref{fw:zbound} at the levels up to $j$, $\abs{z_l-1}\le C_r\mathsf K_V/b_i$ for $i\le l<j$. Here the levels $l<j-1$ are estimated from $l+1-s_0\ge i+1-s_0$. Now $E_j=z^{-1}E'+(z^{-1}-1)D_j^{\rm cl}$, where $E'$ is the kernel in \eqref{fw:smE}. So
\[
 [E_j]\le2\delta_3[E_i]+2C_D\kappa^2\abs{z-1}+C_r\mathsf K_V/b_i\le\tfrac12[E_i]+C_r\mathsf K_V/b_i .
\]
This gives $[E_j]\le\mathsf K/b_j$ with $\mathsf K=4C_r\mathsf K_V$. None of the constants $C_r$ here depends on $\mathsf K$. Take the last $C_r$ also larger than the conversion factor of Section~\ref{fr:first} from $[V_j]$ to the sum of incident norms.

The order twelve is part of Proposition~\ref{fw:smooth}. The functions read cubes of radius $C_*J$, and are the same on all tori that contain the cube. On tori with shorter sides the estimates are the same.
\end{proof}

\emph{Proof of \ref{fw:l-reg}, \ref{fw:l-lift} and \ref{fw:l-all} at the level $j$.} By \eqref{fw:logP} for each $\varpi$, $-\log P_j^{(1)}=-\epsilon_i\abs{\Lambda_i}+\mathsf G_\varpi+\mathcal L'_\varpi$. Take the same symmetry mean. The local groupings are made in the transported frames of \eqref{fw:core}. The set of cells is mapped to itself by $\varpi$, or to the cells of the torus with permuted axes. So the mean of the $\mathcal L'_\varpi$ is a long term for the given cells. Insert $z^{-1/2}\eta$. This costs $2^n$ for $n$ legs, which is covered by the weight $2\kappa$ of Section~\ref{fw:secE}. Subtract from each $\mathcal L'_V$ its value at $Y=1$, $\eta=0$, and call the sum $\mathcal L_j$. Then $\{\mathcal L_j\}_{\rm c}\le2^{13}b_j^{-P-1}\le b_j^{-P}$. Define $\epsilon_j(T)\abs{\Lambda_j}=\log P_j(1,0)$. This is \eqref{fw:reg} with \eqref{fw:regb} and \eqref{fw:longc}. The last sentence of \ref{fw:l-reg} follows, since $\norm{g_j}$ bounds the value of $g_{j,x}$ by $C\mathsf G$. \ref{fw:l-lift} is proved in Section~\ref{fw:secE} for the long terms and the cover, and for core terms by the finite range and \eqref{fw:core}. \ref{fw:l-all} is Proposition~\ref{fw:log}. There one fixed $\varpi$ is used, and $\mathcal S_j$ does not depend on it, since $P_j(Y^\natural,\cdot)$ does not. \qed

\subsection{The constant at the trivial field}

\emph{Proof of \ref{fw:l-one}.} Let $l\ge1$ and $i=\max(l-s_0,0)$. For $h=l$ and, if $l-1>i$, for $h=l-1$ we have with \eqref{fw:logP}
\[
 \epsilon_h(T)\abs{\Lambda_h}=\epsilon_i(T)\abs{\Lambda_i}-\sum_x\mathsf G_{x}(1,0)-\sum_V\mathcal L'_V(1,0)+2\dim K\,\abs{\Lambda_h}\log z_{h-1},
\]
where the functions are those of the packet from $i$ to $h$. Put $\mathsf d_h(T)=\epsilon_h(T)-81^{h-i}\epsilon_i(T)$, and $\mathsf d_i=0$. Let $\mathsf d_l$ and $\mathsf d_{l-1}$ be the same numbers on the auxiliary cubic end of Section~\ref{fr:capped} and on its parent. Then $\epsilon_l(T)-81\epsilon_{l-1}(T)=\mathsf d_l(T)-81\,\mathsf d_{l-1}(T)$. Let $d_l=\mathsf d_l-81\,\mathsf d_{l-1}$.

\emph{The size.} $\mathsf C_h(1)=0$. In $\mathsf G_x(1,0)$ the normalizations of the slots and of the pins give numbers of the form $\frac12\log(b_u/2\pi)$, at most $C_r$ such numbers for each site. The rest is at most $C_r$. So $\abs{d_l}\le C_b\log b_l$.

\emph{The dependence on the torus.} Section~\ref{fr:capped} compares $\mathsf d_l(T)-81\,\mathsf d_{l-1}(T)$ with $d_l$. Since $n_{l-1}=3n_l$, this gives \eqref{fw:eps}. The numbers $z_h$ are the same for all tori.

$P_j(1,0)>0$, since it is the exponential of a real number. Indeed all terms in \eqref{fw:logP} are real at $\eta=0$, by the spin reality in the proof of Lemma~\ref{fw:pf}. \qed

\subsection{The mass}

Let $T$ be a torus of level $j$ with least side $n=n_j$, and $\alpha=\pi/T_K$. We use the action at the trivial field only, $S(\lambda)=\mathcal S_j(1,\lambda)=\frac12\lambda^{\mathsf T}C\widehat D\lambda+\widehat V(\lambda)$.

\begin{lemma}\label{fw:conv}
Let $\mathsf c=\frac{a_j}2(e^{2i\alpha\gamma_5}-1)$. Then for the integral over $\zeta$ with the normalized Gaussian weight of covariance $\mathsf c\,C^{-1}$ at each site
\begin{equation}\label{fw:ward}\matlabel{\label{qk:e:ward}}
 \int e^{-S(e^{i\alpha\gamma_5}\lambda+\zeta)}\,d\nu_{\mathsf c}(\zeta)=e^{-S(\lambda)} .
\end{equation}
\end{lemma}
\begin{proof}
Proposition~\ref{P:chiral} gives $\mathcal R_j^\alpha P_j(1,\cdot)=P_j(1,\cdot)$. By Lemma~\ref{CH:L1} $e^{i\alpha\mathsf N_5}$ is the substitution $\lambda\mapsto e^{i\alpha\gamma_5}\lambda$, and by the proof of this lemma $e^{-i\alpha\mathsf N_5}\,\partial\,e^{i\alpha\mathsf N_5}=e^{i\alpha\gamma_5^{\mathsf T}}\partial$. So
\[
 \mathcal R^\alpha_j=e^{i\alpha\mathsf N_5}
 \exp\Big(-\tfrac14\,\partial^{\mathsf T}a_j(e^{2i\alpha\gamma_5}-1)C^{-1}\partial\Big),
\]
where \eqref{CH:C} was used. By \eqref{CH:gauss} the operator $e^{-\frac12\partial^{\mathsf T}\mathsf cC^{-1}\partial}$ is the convolution with the Gaussian of covariance $\mathsf cC^{-1}$.
\end{proof}

\begin{lemma}\label{qk:L:stepmass}
For $3^j\ge q_0$ the bound \eqref{fw:mass} holds and
$\abs{\mu(E_j)}\le C[V_j]+b_j^{-6}$.
\end{lemma}
\begin{proof}
Translations of the output preserve the starting mesh since
$q_0$ divides $3^j$. Thus the full kernels are translation
invariant with the given seam signs.

\emph{The free operator.} Let $D_0$ stand for $[D_j^0]$ on $T$ and $\mathsf c_0=\frac12(e^{2i\alpha\gamma_5}-1)$. Where $D_j^0(p)$ is invertible, its inverse is $\frac12-i\gamma\cdot v_j$, and
\[
 \big(D_j^0(p)^{-1}+\mathsf c_0\big)^{-1}=\big(\tfrac12e^{2i\alpha\gamma_5}-i\gamma\cdot v_j\big)^{-1}=\big(\tfrac14+v_j^2\big)^{-1}\big(\tfrac12e^{-2i\alpha\gamma_5}+i\gamma\cdot v_j\big)=e^{-i\alpha\gamma_5}D_j^0(p)\,e^{-i\alpha\gamma_5}.
\]
At zero \eqref{fw:freeward} holds since the symbol vanishes. Thus $(1+D_0\mathsf c_0)^{-1}=1-D_0(1+\mathsf c_0D_0)^{-1}\mathsf c_0$ is a kernel with bounded rows at the rate $2\nu$, and
\begin{equation}\label{fw:freeward}\matlabel{\label{qk:e:freeward}}
 e^{i\alpha\gamma_5}\,D_0(1+\mathsf c_0D_0)^{-1}\,e^{i\alpha\gamma_5}=D_0 .
\end{equation}

\emph{The quadratic part of \eqref{fw:ward}.} Let $\delta=\widehat D-D_0$. It is the sum of $E_j(1)$ and of the part of $\mathcal L_j$ with two legs, and has norm at most $2\mathsf K/b_j$. We have $a_0=1$ and $a_{l+1}-1=\frac{z_l}3(a_l-1)+(z_l-1)$. So $\abs{a_j-1}\le C_b/b_j$ and $\abs{\mathsf c-\mathsf c_0}\le C_b/b_j$. In \eqref{fw:ward} the Gaussian integral with the quadratic form of $\widehat D$ and $\mathsf c$ has the covariance $\mathsf c(1+\widehat D\mathsf c)^{-1}C^{-1}$, with bounded rows. So its logarithm with $\widehat V$ in the exponent is given by a convergent sum of connected terms, and
\begin{equation}\label{fw:quadward}
 \widehat D=e^{i\alpha\gamma_5}\big\{\widehat D(1+\mathsf c\widehat D)^{-1}+\mathsf T\big\}e^{i\alpha\gamma_5},\qquad \norm{\mathsf T}\le C\sum_{n\ge4}\norm{\widehat V_{j,n}} ,
\end{equation}
where $\mathsf T$ is estimated below. Here
$e^{i\alpha\gamma_5^{\mathsf T}}C=Ce^{i\alpha\gamma_5}$.

\paragraph{Connected pairs.}\label{rd:mass}
Put $A=(1+\mathsf c\widehat D)^{-1}$. Completing the square translates
the argument of $\widehat V$ by $A e^{i\alpha\gamma_5}\lambda$ and
leaves covariance $A\mathsf c C^{-1}$. Both matrices have bounded
exponential rows and columns at a fixed smaller rate by
\eqref{fw:freeward}, the inverse series and the bounds of
Section~\ref{fr:first}. The scalar determinant is nonzero and drops
out of the pair. Each remaining vertex comes from $\widehat V$.

Multiply the covariance between distinct vertices
$u,v$ by $x_{uv}$. In the Wick polynomial with $k$ labelled vertices
start all these variables at one. Lower them together to zero, integrating
the sum of their derivatives. In each derivative term join the two
endpoints, freeze all variables internal to the resulting components
at their current values and repeat on the remaining pairs of components,
from the current value down to zero. The fundamental theorem of calculus
gives one term per forest after summing the orders of its edges.
Each edge supplies a derivative and an integral on $[0,1]$. The final
$x_{uv}$ is the minimum along the forest path, zero between components,
one on the diagonal. Disconnected terms factor since each vertex is
even, so the logarithm retains trees.

The matrix $(x_{uv})$ is the integral from zero to one of the matrices
of membership in a common component above the threshold. It is a Gram
matrix of unit vectors. Tensor these with the row and coordinate vectors
representing the covariance. A remaining Wick Pfaffian with $m$ entries
of the field has modulus at most $C^m$, by squaring and applying the
Gram determinant bound. A tree edge fixes two legs and contributes a
covariance entry. Root at one of the two external legs. Sum the tree
from the leaves using the incident vertex norms and the covariance
rows. The exponential in the distance between the two external legs
is paid by the vertex diameters and the edge lengths along their path.
The two external rows of $A$ have the same bound. At a vertex of degree
$p$ in the fields and tree valence $d$, the choices of ends cost at most
$p^{d+2}$. Take the input radius large enough for the Gram factors and
$p^{d+2}2^{-p}\le C^{d+1}d!$. For $k\ge2$ the number of labelled
trees with valences $d_i$ is $(k-2)!/\prod_i(d_i-1)!$ by the
tree code. After division by $k!$ the remaining factors $\prod_i d_i$
and the number of valence lists are at most exponential in $k$.
One vertex is bounded directly. Thus the sum is bounded by
$\sum_{k\ge1}(C\sum_{p\ge4}\norm{\widehat V_{j,p}})^k$.
The same estimate with no external legs and one free root sum gives
absolute convergence of the scalar log on each finite torus.
Exponentiation, first as a power series and then at unit activity,
justifies \eqref{fw:quadward}.

\emph{The sum over displacements.} For a translation invariant kernel $A$ on $T$ let $\mathsf m(A)$ be the sum of its coefficients over the displacements shorter than $n/4$ with the signs undone. Use the exponential row norm at rate $\nu_{\rm p}$ here, decreasing this rate for the resolvents if necessary. Then $\mathsf m(AB)=\mathsf m(A)\mathsf m(B)+O(e^{-\gamma n}\norm A\norm B)$. Indeed products of two displacements shorter than $n/8$ match on the lift and at least one longer step pays the error in every remaining term. Applying this to an inverse and its matrix gives the same error for inversion whenever the short sum has bounded inverse. The factor $e^{-\gamma n}$ uses $\gamma<\nu_{\rm p}/16$. The kernel $\delta$ at the trivial field commutes with the group $G$, $\mathsf C$, $B$ and with the reflections of $T$ at a site, which act on spinors by $i\gamma_5\gamma_\mu$. These four matrices generate all spin matrices, so by Lemma~\ref{qk:L:colour} $\mathsf m(\delta)=m_j$ is a multiple of the identity. Moreover $\abs{\mathsf m(D_0)}\le Ce^{-\gamma n}$, since $D_j^0(0)=0$.

Subtract \eqref{fw:freeward} from \eqref{fw:quadward}. By the resolvent formula
\[
 \widehat D(1+\mathsf c\widehat D)^{-1}-D_0(1+\mathsf c_0D_0)^{-1}=(1+\widehat D\mathsf c)^{-1}\delta\,(1+\mathsf c_0D_0)^{-1}-(1+\widehat D\mathsf c)^{-1}\widehat D(\mathsf c-\mathsf c_0)D_0(1+\mathsf c_0D_0)^{-1}.
\]
Apply $\mathsf m$. In the second term the last factors give $\mathsf m(D_0)$ and $\abs{\mathsf c-\mathsf c_0}\le C_b/b_j$. So its contribution is at most $C_be^{-\gamma n}/b_j$. In the first term $\mathsf m(\widehat D)=m_j+\mathsf m(D_0)$. Since $\norm\delta\le2\mathsf K/b_j$, up to errors $C_be^{-\gamma n}/b_j$
\[
 m_j=e^{i\alpha\gamma_5}\big\{(1+\mathsf cm_j)^{-1}m_j+\mathsf m(\mathsf T)\big\}e^{i\alpha\gamma_5}.
\]
Take the part $\gamma_5=1$, and let $c_+$ be the value of $\mathsf c$ there. Then
\begin{equation}\label{qk:e:masseq}
 m_j\Big(1-\frac{e^{2\pi i/T_K}}{1+c_+m_j}\Big)=O\Big(\sum_{n\ge4}\norm{\widehat V_{j,n}}\Big)+O(C_be^{-\gamma n}/b_j).
\end{equation}
Here $\abs{m_j}\le C\mathsf K/b_j$ is small and
$\abs{1-e^{2\pi i/T_K}}=2\sin(\pi/T_K)>0$.
Thus the modulus of the bracket is bounded below. This proves
\eqref{fw:mass} by the norm conversion of Section~\ref{fr:first}.

On a torus with $b_j\le n_j\le2b_j$ the number $\mu(E_j)$ for $\Z^4$ differs from $m_j$ by $C\mathsf Ke^{-\nu n_j/4}/b_j$ and by the part of $\mathcal L_j$ with two legs. So
\begin{equation}\label{fw:mutom}
 \abs{\mu(E_j)}\le C\,[V_j]+b_j^{-6} .
\end{equation}
Indeed the long terms cost $O(b_j^{-7})$ in incident sums, with
the same bound for the pair. The row outside the short displacements
is exponentially small for $E_j$. Choose the auxiliary sides divisible
by $q_0$.
\end{proof}

For $3^j<q_0$ the same conclusions follow from
Lemma~\ref{fr:early} and the level zero identity.

\subsection{Several isotypic parts}

The multiplier in \eqref{fw:scale} is
$\prod_\alpha z_\alpha^{2\abs{\Lambda_j}\dim K_\alpha}$.
Thus the last summand in the recursion for $\epsilon_h\abs{\Lambda_h}$
is $2\abs{\Lambda_h}\sum_\alpha\dim K_\alpha\log z_{h-1,\alpha}$.
The free pole and the first moments in Lemma~\ref{fw:slope} are computed
on each part as in Section~\ref{fr:jets}. A change of the last
$z_\alpha$ divides the pair on that part by $z_\alpha$ by
\eqref{fw:scale}. Hence \eqref{fw:zbound} holds separately with
$\mathsf S_i$ using the largest mass. Rescaling a higher term costs
at most $\prod_{\text{legs}}\max_\alpha z_\alpha^{-1/2}$.
The formula for $E_j$ uses left multiplication by $z^{-1}$ since
every pair commutes with the projections. Thus the same induction
bounds hold. In \eqref{fw:quadward} the connected sum uses the full
vertex norm, including terms with mixed colours. Only after this sum
take the short row and restrict \eqref{qk:e:masseq} to each part.
The phase is common. The lower bound on the bracket is uniform over
the parts, giving \eqref{fw:mass} and \eqref{fw:mutom} with maxima.

\section{The drift of the strength}\label{fw:secG}

This section proves \ref{fw:l-run} at the level $j$. It uses the statements at the levels below $j$, and at the level $j$ only \eqref{fw:newcore} and Proposition~\ref{fw:bounds}. No statement on the chain $m$ at the level $j$ enters. All functions live on $\Z^4$.

\subsection{Classical limits}

\begin{lemma}\label{fw:classlim}
There is $\theta<1$ such that $\mathsf C_i$ and $D_i^{\rm cl}$ converge to limits $\mathsf C^*$, $D^*$ as $i\to\infty$, with the errors $C\theta^i$ in the norm of Part~I and in $[\,\cdot\,]$.
\end{lemma}
\begin{proof}
For $\mathsf C_i$ this is Theorem~\ref{ind:run}. By its proof the centres and charts of the levels $i$ and $i+1$ differ by $C\theta^i$, with their derivatives in the links. For the higher orders needed here difference the lower orders
on an interior domain with a common step $h$. A difference of size
$\epsilon$ with two bounded additional derivatives gives derivative
difference $O(\sqrt\epsilon)$ by taking $h=\sqrt\epsilon$.
Iterate through the finitely many required orders using the bounds
of Section~\ref{fr:regular}. Interpolation with the row tails retains
an exponential rate and geometric convergence.

Let $\delta_i=D_{i+1}^{\rm cl}-D_i^{\rm cl}$, as functions of a field, and $j=i+s_0$. Let $D'$ be the result of $s_0$ steps \eqref{fw:Dcl} that start from $D_i^{\rm cl}$ and use the centres of the packet from $i+1$ to $j+1$. Then $[D'-D_j^{\rm cl}]\le C_r\theta^i$. By the mixed identity of Section~\ref{fr:jets} the kernel $D_{j+1}^{\rm cl}-D'$ is $\delta_i$ between the mean of one operator on the left and that of the other on the right. The comparison there shows that the symbol of $\delta_i$ at the trivial field is at most $C\theta^i$. Both symbols have no term of order zero and the same term of first order. Hence Lemma~\ref{fw:subst} for the orders $1\le q\le5$ and Lemma~\ref{fw:twoleg} with $\mu=\alpha=0$ give $[\delta_{i+s_0}]\le\frac12[\delta_i]+C_r\theta^i$.
\end{proof}

\subsection{The coefficient of one packet}

Let $u_{ij}$ be the function $u$ in \eqref{fw:J} for the packet from $i$ to $j$ without cuts, with the limiting normalizers of the pins and $z_l=1$, without the constants $\frac12\log(b_l/2\pi)$. It depends on classical data only.

\begin{lemma}\label{fw:onepacket}
Let the packet from $i$ to $j$ be one of the regular computations of Section~\ref{fr:scales}, averaged over the symmetries of the lattice and the colour involution. Then the coefficient of the scalar part of the core terms of level $j$, computed from the level $i$, is $b_i+c(u_{ij})+O(C_b/b_j)$.
\end{lemma}
\begin{proof}
It is $b_i$ times $c(\mathsf C_j)=1$, plus the coefficient of $g'$. We go through the scalar terms of Proposition~\ref{fw:smooth}. $g_i(\widehat X)$ has the coefficient $c(g_i)=0$. The mean over the noise changes it by at most $C_r\mathsf G/b$. The mean is even in $b^{-1/2}$, and two derivatives in $b^{-1/2}$ and two in $Y$ need four derivatives of $g_i$. The scalar terms from $E_i$ and $V_i$ have norms at most $C_r\mathsf K/b$. The cumulants of classical terms are even in $b^{-1/2}$ and vanish at zero, so they are at most $C_r/b$. The mixed cumulants with $g_i$ are at most $C_r\mathsf G/b$ by the same symmetry. The strengths of the pins are $b_l=b_i+O(C_r)$. In the exponent this changes the classical critical value by $(b_l-b_i)E_e$ at the centre. This term is the last sum in \eqref{fw:J}. Its coefficient is zero, because $E_e$ at the centre of a field of constant curl vanishes to second order, by the formula for the free history in Theorem~\ref{ind:run}. Indeed $\mathsf Qy_l-y_{l+1}$ is $H_{l+1}y_{l+1}$ up to a constant matrix, and $H_{l+1}$ kills fields of constant curl. In $u$ the numbers $b_l/b_i-1$ and $z_l-1$ are $O(C_b/b)$. This leaves $c(u_{ij})$.
\end{proof}

\begin{lemma}\label{fw:additive}
There is a number $\mathsf j_*$ with $\abs{c(u_{ij})-(j-i)\mathsf j_*}\le C_r\theta^i$ for $1\le j-i\le s_0$.
\end{lemma}
\begin{proof}
For $i\to\infty$ and fixed $s=j-i$ the classical data converge by Lemma~\ref{fw:classlim}, and $c(u_{ij})$ is a Lipschitz function of them. Let $\mathsf j_s$ be the limit. The integral over the slots and the spinors of $s+s'$ steps in the limit $b\to\infty$ is a Gaussian integral at the centre. It can be done in two parts, over the lower $s$ steps and over the rest. So
\[
 u_{i,i+s+s'}(Y)=u_{i+s,i+s+s'}(Y)+u_{i,i+s}(\widehat X_{i+s}(Y)) ,
\]
up to a constant. The coefficient of the last term is $c(u_{i,i+s})$, since the centre of a field of constant curl $F$ over $s'$ steps has the constant curl $3^{-2s'}F$, see the proof of Proposition~\ref{ind:transS}. So $\mathsf j_{s+s'}=\mathsf j_s+\mathsf j_{s'}$, and $\mathsf j_s=s\,\mathsf j_1$.
\end{proof}

\subsection{The number}

\begin{proposition}\label{fw:number}\label{qk:L:drift}
$\mathsf j_*=-\delta_0+C_K\log3/(12\pi^2)=-\delta_K$.
\end{proposition}
\begin{proof}
$u_{ij}$ is the sum of a part from the links and a part from the matter. The first is $\frac12\log\det$ of the Hessian of the slots minus the same for the pins. Its coefficient for one step is the number $\mathsf j$ of Proposition~\ref{ind:strength} and Lemma~\ref{ind:drift} in the limit. This is $-\delta_0$. The matter part is, by Lemma~\ref{fw:spin},
\[
 u^{\rm mat}_{ij}=-\tfrac12\sum_{l=i}^{j-1}\Tr\log\mathsf A_l
 =-\tfrac12\sum_{l=i}^{j-1}\sum_\alpha\Tr_{K_\alpha}\log\mathsf A_l .
\]
In each partial trace include all spins and sites. This equality
uses orthogonal decomposition on real parts before complexifying.
\emph{Telescoping.} Take a torus that is antiperiodic in all directions, and vary the links near one at fixed volume. All $D_l^{\rm cl}$ at one are invertible by Lemma~\ref{fw:free}(a). They remain invertible in a neighbourhood by continuity of the stationary maps and the operator rows. The integral of $e^{-\frac12\lambda^{\mathsf T}CD_i^{\rm cl}(\widehat X)\lambda}$ with the kernels \eqref{CH:K} can be done directly or in steps. Since the kernels have integral one, this gives
\[
 \Pf(CD_i^{\rm cl}(\widehat X))=\mathrm{const}\cdot\prod_{l=i}^{j-1}\Pf(C\mathsf A_l)\cdot\Pf(CD_j^{\rm cl}(Y)),
\]
and with $\mathsf w_l=\frac12\Tr\log D_l^{\rm cl}$
\begin{equation}\label{fw:tele}
 u^{\rm mat}_{ij}(Y)=\mathsf w_j(Y)-\mathsf w_i(\widehat X(Y))+\mathrm{const} .
\end{equation}

\emph{The second derivative.} Let $y$ be the plane wave $y_\nu(x)=\epsilon_\nu e^{ik\cdot(x+e_\nu/2)}T$ with $\epsilon\in\R^4$, $\epsilon\cdot k=0$, $\abs\epsilon=1$ and a unit vector $T\in\mathfrak g$, and let $\Pi_l(k)$ be the second derivative of $\mathsf w_l$ at the trivial field on the pair $y,\bar y$, for each site, in the limit of expanding cubes along allowed wave numbers tending to $k$. The first derivatives of $\mathsf w_l$ at the trivial field vanish, since they are invariant under $G$ and linear in $\mathfrak g$. We claim
\begin{equation}\label{fw:Pi0}
 \Pi_0(k)=\frac{C_K}{24\pi^2}\,\abs k^2\log\abs k^2+O(\abs k^2),\qquad \abs{\Pi_l(k)}\le C(k_0)\ \text{ for }k_0\le\abs k\le2k_0,
\end{equation}
where $C(k_0)$ does not depend on $l$. Indeed
\begin{equation}\label{fw:bubble}
 \Pi_l(k)=\tfrac12\Tr\big(D_l^{-1}\partial_y\partial_{\bar y}D_l\big)-\tfrac12\Tr\big(D_l^{-1}\,\partial_yD_l\,D_l^{-1}\,\partial_{\bar y}D_l\big)
\end{equation}
per site, where derivatives are taken before evaluation of $D_l=D_l^{\rm cl}$ at one. The differentiated kernels
have uniformly bounded rows and $\abs{D_l^0(p)^{-1}}\le C/\abs p$.
The integrals are bounded by $C+C\int_{[-\pi,\pi]^4}\abs p^{-1}
\abs{p+k}^{-1}\,dp$, with distances taken modulo $2\pi$.
The shifted sums converge to them. On a ball of radius $h$ about
either pole the normalized sum of the inverse squared distance is
$O(h^2)$ uniformly, by counting lattice shells from the first
antiperiodic frequency. Apply Cauchy and Schwarz there and ordinary
Riemann convergence outside.

\emph{The logarithm at level zero.} In \eqref{fw:bubble}
the part with $\abs p\ge\varepsilon_0$ is analytic for small $k$.
Near zero $D_0(p)^{-1}=-i\gamma\cdot p/p^2+O(1)$ with derivatives
of order $q$ of the error bounded by $C_q\abs p^{-q}$.
The vertex is $\gamma\cdot\epsilon\otimes dR(T)+O(\abs p+\abs k)$.
Indeed at $k=0$ diagonalize $dR(T)$ with eigenvalues $i q$.
A constant link $e^{t\epsilon_\mu T}$ shifts $p$ by $tq\epsilon$
on this space. Differentiate the linear term of \eqref{IX:free}
in the overlap symbol. Analyticity gives the error for varying $k$.
The first trace and products with an error have Taylor integrals
through second order with remainder $O(\abs k^3\log(1/\abs k))$
by the split at $2\abs k$ in Section~\ref{fr:wave}.
The colour factor in the remaining term is
$-\frac12\Tr_{\KC}dR(T)^2=C_K/2$. With $S(p)=-i\gamma\cdot p/p^2$
this term is
\[
 \frac{C_K}2\int_{\abs p\le\varepsilon_0}\tr\big(S(p)\,\gamma\cdot\epsilon\,S(p+k)\,\gamma\cdot\epsilon\big)\frac{dp}{(2\pi)^4}.
\]
Denote the integral for the vectors $e_\mu,e_\nu$ by $I_{\mu\nu}(k)$. By Euclidean invariance its part with a logarithm is $(\mathsf a\,k^2\delta_{\mu\nu}+\mathsf b\,k_\mu k_\nu)\log k^2$. The full second derivative of $\mathsf w_0$ kills gradients, and so does its part with the logarithm, as the rest is a polynomial up to $O(\abs k^{5/2})$. So $\mathsf b=-\mathsf a$, and the trace over $\mu=\nu$ is $3\mathsf ak^2\log k^2$. From $\sum_\mu\gamma_\mu(\gamma\cdot q)\gamma_\mu=-2\gamma\cdot q$ and $\tr1=4$
\[
 \sum_\mu\tr\big(S(p)\gamma_\mu S(p+k)\gamma_\mu\big)=\frac{8\,p\cdot(p+k)}{p^2(p+k)^2}=4\Big(\frac1{p^2}+\frac1{(p+k)^2}-\frac{k^2}{p^2(p+k)^2}\Big).
\]
The first two terms give no logarithm. For the shifted term translate
the ball, leaving the singularity in its fixed interior.
On $2\abs k<\abs p\le\varepsilon_0$ replace
$1/(p^2(p+k)^2)$ by $\abs p^{-4}$ at cost
$C\abs k\int_{2\abs k}^{\varepsilon_0}t^{-2}\,dt=O(1)$.
The inner ball costs $O(1)$ by scaling. The sphere has area $2\pi^2$.
Thus the integral with measure $dp/(2\pi)^4$ is
$\frac1{16\pi^2}\log(1/k^2)+O(1)$.
The third term gives $\frac{k^2}{4\pi^2}\log k^2$.
So $3\mathsf a=1/(4\pi^2)$ and $\mathsf a=1/(12\pi^2)$.
Multiplication by $C_K/2$ gives \eqref{fw:Pi0}.

\emph{The coefficient.} Let $i=0$ and let $j$ be large. By Lemma~\ref{fw:additive}, for packets of length $s_0$ put together, $c(u^{\rm mat}_{0j})=j\,\mathsf j_{\rm mat}+O(1)$ with the contribution $\mathsf j_{\rm mat}$ of the matter to $\mathsf j_*$. By the same addition $u_{0j}^{\rm mat}$ is the sum of at most $1+j/s_0$ functions $u^{\rm mat}$ at the centres of $Y$. Each has a second derivative at the trivial field that is analytic in $k$, uniformly. So the second derivative of $u_{0j}^{\rm mat}$ on $y,\bar y$ is $c(u^{\rm mat}_{0j})\abs k^2+O(j\abs k^3)$.
On the other hand insert \eqref{fw:tele}. The derivative of $\widehat X$ at the level zero on $y$ is, up to a gradient, a sum of waves with the momenta $u_m=3^{-j}(k+2\pi m)$. The wave $m=0$ has the amplitude $3^{-j}(1+O(\abs k))$. For $m\ne0$ the curl of its amplitude is at most $C3^{-2j}\abs k^2$ times a summable factor, by Section~\ref{fr:wave}. Each site of the level $j$ stands for $3^{4j}$ sites. So by \eqref{fw:Pi0} and its bound $C\abs{u}^2\log(2+1/\abs u)$ for all $u$
\[
 \Pi_j(k)-\frac{C_K}{24\pi^2}\abs k^2\log(3^{-2j}\abs k^2)+O(\abs k^2)+O(j\abs k^3)=c(u_{0j}^{\rm mat})\abs k^2+O(j\abs k^3).
\]
Divide by $j\abs k^2$ and let $j\to\infty$ at fixed $k$ with $k_0\le\abs k\le2k_0$. By the second claim in \eqref{fw:Pi0} the first term disappears. So $\mathsf j_{\rm mat}=\frac{C_K}{24\pi^2}\log9+O(k_0)$ for every small $k_0$, hence
\[
 \mathsf j_{\rm mat}=\frac{C_K\log3}{12\pi^2} .\qedhere
\]
\end{proof}

\subsection{End of the proof}

\emph{Proof of \ref{fw:l-run}.} Set $u_{ii}=0$. Let $l+1=j$ and $i=\max(j-s_0,0)$. By Lemma~\ref{fw:onepacket} $b_j=b_i+c(u_{ij})+O(C_b/b_j)$. If $l>i$, the coefficient of level $l$ computed from the level $i$ is $b_i+c(u_{il})+O(C_b/b_j)$. By Lemma~\ref{fr:order} it differs from $b_l$ by at most $b_l^{-2}$. Subtract and use Lemma~\ref{fw:additive} and Proposition~\ref{fw:number}. This gives
\[
 b_{l+1}-b_l=c(u_{ij})-c(u_{il})+O(C_b/b_l)=-\delta_K+O(C_b(\theta^l+1/b_l)).
\]
The constants $C_b$ are chosen after $\mathsf K$. The bound of $z_l-1$ is in Proposition~\ref{fw:bounds}, and with it $a_{l+1}-1=\frac{z_l}3(a_l-1)+(z_l-1)$ gives the bound of $a_l-1$, on each part. Indeed $z_l/3\le2/3$, and $b_l/b_{l-1}\le1+C/b_{l-1}$ by the bounded increments. Multiply by $b_{l+1}$ and sum the resulting geometric bound. The bound of $c_{l+1}$ is in the proof of \ref{fw:l-chain} in Section~\ref{fw:secB}. All numbers are defined on $\Z^4$. So they are the same for all tori and signs. \qed

\section{Rough places of older levels}\label{fw:secH}
\subsection{The first periods and the constant mode}\label{fr:first}

To pass from the anchored norms to the incident norms of Proposition~\ref{P:flow}
use half the leg radius, still large, and a smaller rate.
Indeed for a fixed leg at $y$ and anchor $x$ the diameter
is at most twice the largest distance from $x$. The spare
exponential sums over $x$. On $k$ cells the diameter is
at most $C J k$, paid by half the cell weight. The spare
$2^{-p}$ on degree $p$ sums the separate suprema over degrees.
Use $\nu_{\rm p}<\nu/4$ small enough for the cell bound.
Thus the sum of incident norms is at most $C[V_j]+O(b_j^{-7})$.
Take $\mathsf K\ge 2C\mathsf K_V+2$ in Proposition~\ref{fw:bounds}
for the second bound of \eqref{fw:mass}. At the levels
$3^j<q_0$ take the row at the mesh origin for the mass.
At all subsequent levels translations of the output preserve
the original filling in law. Reflection about the origin
always preserves it, with seam signs undone on a lifted
box. Hence the short row sum commutes with the four spin
reflections, $G$, $\mathsf C$ and $B$. It is scalar on each
real isotypic part by Lemma~\ref{qk:L:colour}.

\begin{lemma}\label{fr:early}\label{qk:L:early}
For $1\le j$ with $3^j<q_0$ the four-leg part at one
has local norm at least $c/b_j$, with $c>0$ independent
of the grid above the side and strength floors.
\end{lemma}
\begin{proof}
Use the bare packet from zero, of fixed ratio $r=3^j$.
At one its stationary spin integral is quadratic.
Put $a=b_0^{-1/2}$. The coefficient of degree four in
the negative log to order $a^2$ is minus one half the
variance of the part quadratic in the external spinors
in the first variation of the action in the real noises.
Indeed a single vertex has degree at most two after
the affine substitution, and in two vertices four
external legs use both quadratics without a noise leg.
The pin changes $z_l-1$ and the relative strength errors
are $O_r(a^2)$ and do not affect this coefficient.
The remaining error is $o(a^2)$ in absolute sums per
site, uniformly on tori. To see this use
Proposition~\ref{fw:gas} and Taylor expand the bounded
number of short cumulants through order two at zero
noise displacement. Each remainder costs at most
$C_r a^3 T^9(1+J)^C$ if $T$ is replaced by
the maximum of the noises in the read plus one.
Its mean is $O_r(a^3(1+J)^{C'})$ by the product moments.
Equivalently in higher products bound all further
increments by their small suprema. The cut errors are
$O(b^{-P})$ by Lemma~\ref{fr:station} and the taper
changes fixed moments by $O(e^{-cT^2})$. The order
two coefficient before the cuts has exponential tails
on the lift by the stationary rows. Thus a fixed finite
relative coefficient on a torus differs from that on
the lift by $O_r(e^{-c n_j})$ at this order, by summing
the paths leaving the inner half.

Evaluate this translation invariant coefficient on
constant external generators $\eta$, per output site
on large periodic cubes. At unit normalizations the
conditional stationary spin mean at level zero is the
constant $r^{-3/2}\eta$. Indeed this field and the
corresponding intermediate constants kill the free
operator and all pin differences. The pinned matrix is
invertible. Thus the derivative of every spin pin
on these means vanishes. The derivative of the bare
operator between constant spinors is its zero momentum
vertex $\gamma_\mu\otimes dR(T_c)$
for a constant link variation $T_c$ in direction $\mu$.
This follows by differentiating \eqref{IX:free} on a
commuting constant background. For an arbitrary variation
only its spatial mean contributes by translation invariance.
Here $(T_c)$ is an orthonormal basis.

The real Gaussian of link variations has strictly positive
variance on every nonzero linear combination of these
averages. Indeed a constant fine variation can be made
with the other levels fixed before clearing trees.
A linearized gauge change adds a gradient and leaves
the spatial mean unchanged. More explicitly normalize
the sum of fine variations by the square root of the
output volume. On the subspace periodic in one output
cell the map to the normalized sum is onto by this
argument, and the Hessian there is a fixed positive
matrix by the pinned floor. This gives a positive
lower bound independent of volume. Only this cell-periodic
subspace contributes since the sum kills the other frequencies.
The covariance is
a scalar in direction and colour by reflections,
permutations and the simple adjoint action, since
clearing the trees just selects representatives of
the same quadratic integral. Hence the variance per
output site is a positive multiple of
\[
 \sum_{\mu,c}\big(\eta^{\mathsf T}
      (C\gamma_\mu\otimes dR(T_c))\eta\big)^2 .
\]
Choose two colours $u,w$ of the orthonormal basis with $a_c=\ang u{dR(T_c)w}\ne0$
for some $c$. They exist since $C_K>0$ and each $dR(T_c)$ is real skew.
Retain the two positive chirality generators $\xi$ in colour $u$ and
the two negative ones $\zeta$ in colour $w$. Since $C\gamma_\mu$ is
symmetric, the bilinear restricts to $2a_c\xi^{\mathsf T}H_\mu\zeta$,
$H_\mu=(C\gamma_\mu)_{+-}$. Its square has coefficient
$-8a_c^2\det H_\mu$ on $\xi_1\xi_2\zeta_1\zeta_2$.
Use a Weyl basis with upper right blocks $1$ for $\gamma_4$
and $-i\sigma_j$ for $\gamma_j$, $1\le j\le3$. All have determinant one.
Thus all four determinants equal $\det C_{++}\ne0$ by \eqref{CH:C}.
Absolute summability now gives a nonzero coefficient
at fixed relative displacements on the lift. Its lower
bound persists for every sign by the period and Taylor
errors. There are only finitely many lengths.
\end{proof}

For these finitely many lengths the bare packet gives
$[E_j]\le C_r/b_j$ by \eqref{fw:smE} and \eqref{fw:zbound}.
Thus the lemma implies \eqref{fw:mass}, also for the largest
mass among several parts. On sides between $b_j$ and $2b_j$
divisible by $q_0$ the long terms contribute $O(b_j^{-7})$.
The same lower bound with half the constant therefore holds
for $C[V_j]$. This gives \eqref{fw:mutom} independently of
$\mathsf K$. At zero the full difference is zero and the
walk cutoff in Section~\ref{fw:secF} costs at most $b_0^{-7}$.

\subsection{Uniformity of the logarithmic coefficient}\label{fr:wave}

We give details of two estimates in Proposition~\ref{fw:number}.
In the small momentum ball the terms with an error vertex
or an error propagator can be expanded on
$|p|>2|k|$ through order two. The integrated remainder
is bounded by $C|k|^3\int_{2|k|}^{1}t^{-1}dt$ since
three derivatives there cost at most $C|p|^{-4}$.
On $|p|\le2|k|$ the original error integral and the
integrals of the same Taylor polynomials are $O(|k|^3)$
by rescaling, with integrable singularities at zero
and $-k$. This avoids differentiating through the moving
pole. For the leading term the second homogeneous order
on the annulus integrates radially against $dt/t$,
and the third order remainder has integral $O(|k|^2)$.
Gauge invariance kills the constant tensor by transversality
at all small momenta and reflection kills the linear term
in midpoint coordinates. This justifies isolating the
logarithm by the trace calculation there.

For the alias sum use $R=3^j$ and the proof of
Lemma \ref{ind:free}(b). Up to gradients the amplitude
at $u_m=(k+2\pi m)/R$, $m\ne0$, is bounded by
\[
 C R^{-1}|k|^2(1+|m|)^{-2}
                      \prod_\nu(1+|m_\nu|)^{-1}.
\]
Indeed the fine inverse costs $C R^2/(1+|m|)^2$,
the word multiplier $C R\prod(1+|m_\nu|)^{-1}$,
the normalization $R^{-4}$ and the final Hessian
$C|k|^2$. The central representative is
$R^{-1}(\epsilon+O(|k|))$. These estimates hold for
any intermediate starting level too. For a bounded
packet Hessian use the Taylor expansion through second
order with uniform third derivative by exponential
rows. It kills gradients. After multiplication by
$R^4$ the noncentral contributions sum to $O(|k|^4)$,
and the central error is $O(|k|^3)$. For the bare
bubble the extra logarithm costs at most
$C(1+j+|\log |k||)$ on the central mode and
$C(1+j)$ on the others. The replacement error is
therefore $O(j|k|^3+|k|^2)$. Orthogonality here is
between distinct fine frequencies. The argument uses
the tensor estimate for the bubble, obtained by the
same coordinate polarization and transversality as
\eqref{fw:Pi0}. It gives the required uniformity before
taking $j$ to infinity at fixed nonzero $k$.

\subsection{One insertion for a set of places}

We prove the numerator estimate of \ref{fw:l-iv} for all signs.
Only the final lower bound uses a minus sign for general $K$.
We use the preceding clauses at all levels. Only the last
integration requires a floor depending on the last volume.

Fix a nonempty set $A$ of level $l$ and let $a=|A|$.
The left side of \eqref{fw:iv} is
\begin{equation}\label{fw:Nl}
 I(A)=\int_{A\text{ rough}}N_l(X)\,dX ,
 \qquad Z(T)=\int N_h(Y)\,dY\quad(0\le h\le j).
\end{equation}
Indeed each subsequent kernel has integral one in its output.
By \ref{fw:l-pos}, deleting places increases the first integral.
Select greedily a subset of at least $a/C$ places separated
by more than $M_*3^{r_0}+4F(v_0)+10$. Here $F(v_0)$ is
the price radius in (P1). One deletion removes only a bounded
number of sites. We use $A,a$ for the selected set and its
size until the final estimate.

Let $h=l+k s_1$, $k\ge1$, $h\le j$, and let $P_h^A$
be the result at $h$ of inserting the indicator of this
event at $l$. Use a single commuting letter $t_A$ of square
zero. Write $R_h$ for the blocks containing the ancestors
of the specified places, with ten layers of neighbours added.
Then $|R_h|\le C a$. We identify all its components for
connectivity. Fix the auxiliary divisions and draws at $h$.
At $V=Y^\natural$ use the polynomial
\begin{equation}\label{fw:oldrep}
 \log\left(P_h(V)^{-1}\sum_D\sigma_D
     \big(P_h(Y^D)+t_A P_h^A(Y^D)\big)\right)
 =\sum_{D\ne\emptyset}\sigma_D\sum_S B_{D,S}
     +t_A\sum_D\sigma_D\sum_U H^A_{D,U}.
\end{equation}
Here the second sum allows $D=\emptyset$. A support $U$
is a set of blocks containing $R_h$ and the tagged blocks.
Each component meets $R_h$. Retain the blocks of all the
reads, including the tests defining the tags. At fixed places,
fixed tag locations and fixed support set add all coefficients
before taking their supremum. There is no connectivity
requirement between different prescribed places.

\begin{proposition}\label{fw:old}
There are $\chi_0,\delta,v>0$ and $D_0<\infty$ independent
of the volume and $l,h$ such that the coefficients in
\eqref{fw:oldrep} admit the bound
\begin{equation}\label{fw:oldb}
 \sum_U b_h^{v|U\setminus R_h|}
  \sup_{Y,\,\text{draws}}\frac{|H^A_{D,U}(Y)|_\kappa}{g_D(Y)}
 \le e^{D_0 L_h^4 n}\,\tau_h^a,
 \qquad n=\sum_{Z\in D}|Z|,
\end{equation}
where the supremum requires the indicated clusters to occur
and
\begin{equation}\label{fw:tau}
 \tau_h=\exp\left(-\chi_0 b_l+
              \sum_{p=1}^k b_{l+p s_1}^{-\delta}\right).
\end{equation}
\end{proposition}
\begin{proof}
Use the cover integration of Proposition~\ref{fw:gas},
with its fixed length $s_1$. All applications of
Lemma~\ref{fr:charge} in this proof have $j-i=s_1$
in the notation of that lemma. We give the counting
details for a growing number of prescribed sites.

For the first packet multiply the actual history by the
indicator at $A$. Include in the support of this factor
the mandatory set $R_h$ and all its raw arguments. Its
nonzero terms require failed blocks since the bottom
chart has faces below $v_0/2$. This is also true at
$l=0$ for this length, where the indicator is on the
original links before filling. Use \eqref{fr:pay} with
$a$ specified places, retaining also the old block gain
for a nonzero entrance. This gives $e^{-\chi b_l a}$
in addition to \eqref{fr:net}. One may discard the
indicator only after this estimate. Exponentiation
of \eqref{fw:oldrep} is the inverse operation at
each subsequent entrance. There is exactly one selected
$H^A_{D',U'}$. All other old factors form a partition
of the complementary list of clusters, by \eqref{fw:allc}.
Thus the distinguished factor consumes its old tag
even when that tag meets several components of $R_i$.
Insert it at the actual raw argument, with its own
prices divided out as for the other members. This
construction uses only the coefficient sum at each
ordinary tag. At intermediate levels one can consequently
use the fixed presentations in \eqref{fr:tag}.

For a noninitial step put $i=h-s_1$. At specified failed
blocks all possible old tags are subsets of at most
$C_r f$ blocks. Specifying $D'$ costs at most $2^{C_r f}$.
The remaining partition is counted by the old scan
in Proposition~\ref{fw:gas}. If the old list has
$q$ blocks, keep all $q$ events in \eqref{fr:pay},
including the blocks consumed by $D'$. The exponent
$-\chi b_i q$ absorbs $D_0 L_i^4|\bigcup D'|$ and the
charges of the other old members, for a large enough
floor after $D_0$. This leaves \eqref{fr:net} times
the normalized entering bound $\tau_i^a$.
At $F=\emptyset$ the old list and $D'$ are empty.
In that case this operation has factor exactly one
besides the entering norm. In particular the absolute
sum of the spin substitutions of any one monomial is
at most its original weight by Lemma~\ref{fr:station}(c).
There is no change of radius at the output of this
integration.

We explain how to use the sum over $U'$ without a
constant per prescribed place. Set $e=|U'\setminus R_i|$.
The projection of $R_i$, with all short margins, fits
in the inner three layers of $R_h$. Project the remaining
components separately, attaching each to the first point
where it touches $R_i$. If its enlarged projection leaves
$R_h$, its size $e'$ in old blocks is at least $c r$.
Indeed its projected diameter before enlargement is at most
$C L_i(e'+1)/r$, while leaving requires a displacement
of at least $L_h$. By walking its tree twice it meets
at most $C(1+e'/r)\le C'e'/r$ new blocks, with the
short margins. Use all of $R_h$ as a single support
even if only a small subset is read. Thus the distinguished
base has size at most $C a+C e/r$, with at most $C e/r$
outside $R_h$. The support can be chosen from $U'$
alone. This estimate includes the fixed filling tests
and all short leg substitutions. Take $v>0$ sufficiently
small compared with $u$ and the cell to block conversion
constant. Increase the lower bound on $s_1$ so that
\[
 b_h^{v C e/r}\le b_i^{v e/3}.
\]
All support choices inside the mandatory region have
been grouped. In particular the operation of projection
has norm at most one on the weighted sum. There is no
sum over new trees representing a fixed old support.

For precision we give the rooted estimate including the
second, logarithmic, expansion. Take at first a fixed
$U'$ and $D'$. Regard its distinguished base as one
vertex. Its coefficient is bounded by the corresponding
summand in \eqref{fw:oldb} with the weight removed.
All other objects are counted by positive envelopes
independent of the arguments, with their projected
support cells specified. Indeed the estimate of
\eqref{fr:net} was made after fixing the failures,
old candidate subset and extended trees, using the
pointwise old ordinary sums only inside those bounds.
A projected cell label can always be enlarged to the
whole blocks it meets for this calculation. Include
the resulting blocks in $U$. After multiplying by
$b_h^v$ per added block, ordinary objects, including
the discounted restorations, have incident sum at
most $b_h^{-\epsilon}$ with an additional $e^{4k}$
on $k$ blocks for some $\epsilon>0$. To see this,
use the spare $b^{2u}$ per cell of Proposition~\ref{fw:gas},
the bounded number of cells per block and $b_i/b_h=1+O_r(1/b_h)$.
For restorations use discount $e^{-D_0 L_h^4|Z|}/g_Z$,
choosing $D_0$ larger than the charge in \eqref{fr:net}.
The choices of $D'$ when $F\ne\emptyset$ enter this
estimate as a factor $2^{C_r}$ per failure. They fit
the failure gain or the discount near a restoration.
When forming a supremum at a fixed output tag one
needs only its own sublists. The bounds also sum
over possible connected cluster shapes at a block,
since there are at most $C^d$ of size $d$ through
that block. These bounds do not require that the
field maximizing one term maximize any other term.

For a root of size $M$ the first connected sum, with
the root factor omitted, costs at most
$\exp(C b_h^{-\epsilon}M)$ by the depth induction
in Proposition~\ref{fw:gas}. For the logarithm root
the spanning tree at the unique group containing
$t_A$. In degree $p$ the $p$ choices of that group
leave $1/(p-1)!$. The remaining children on the
root group of size $M+\sum k$ cost at most
$\exp(C b_h^{-\epsilon'}(M+\sum k))$, $0<\epsilon'<\epsilon$,
by the same rooted estimate on ordinary groups.
The additional factor on the ordinary objects of
sizes $k$ fits the reserved $e^{4k}$. Thus the
two sums together cost at most
\[
 \exp\{C_r b_h^{-\epsilon'}(a+e/r)\}.
\]
Both sums include the empty attachment with coefficient
one. Connectivity to an identified union is exactly
the requirement that each resulting component meet it.
The bounds hold for the sum of the suprema over final
support sets. For each fixed entering set and list of
attachment supports their union determines one final
set. In particular we may now sum the old distinguished
norm once. Its unused $b_i^{2v e/3}$ absorbs the term
in $e$. Take $0<\delta<\epsilon'$ and increase the
floor. The remaining cost is at most
$\exp(b_h^{-\delta}a)$. Undo the output discounts.
This proves \eqref{fw:oldb} by induction with
$0<\chi_0<\chi$. The first step uses the same root
argument with $e=0$ and the initial event gain.
\end{proof}

By \eqref{fw:drift} the strength grows at least linearly
with age up to a fixed additive constant. Hence, taking
$0<\delta<1$,
\begin{equation}\label{fw:tauend}
 \sum_{p=1}^k b_{l+p s_1}^{-\delta}
 \le C(1+b_l^{1-\delta}),\qquad
 \tau_h\le e^{-\chi_0 b_l/2}.
\end{equation}
The exponent is independent of the final volume.

\subsection{Integration on the last bounded grid}

\begin{lemma}\label{fw:upper}
Let $h=l+s_1\lfloor(j-l)/s_1\rfloor$.
For $|\Lambda_j|\le N$ and $b_j\ge B_*(N)$,
\[
 I(A)\le C(N)e^{\epsilon_h(T)|\Lambda_h|}
                  e^{-\gamma_3 b_l a}
\]
with $\gamma_3>0$ independent of $N$.
\end{lemma}
\begin{proof}
The grid of level $h$ has at most $N'=81^{s_1}N$
sites. On it the regular exponential divided by
$e^{\epsilon_h|\Lambda_h|}$ has norm bounded by
$C(N)m_h(V)/m_h(1)$ by \eqref{fw:regb}, (S),(D)
and cancellation of the identical classical actions.
The Berezin integral costs at most the norm times a
constant depending only on $N'$ and the fixed basis.
By \eqref{fr:ratio} and \eqref{fr:tag}, summing all
partitions costs at most
\begin{equation}\label{fw:Nupper}
 C(N)\exp(C N' L_h^4)\,m_h(Y)/m_h(1)
\end{equation}
in the same normalization, since there are at most
$N'$ clusters. When $h>l$, extracting the full list
and $t_A$ after exponentiating \eqref{fw:oldrep}
gives the additional factor $e^{-\chi_0 b_l a/2}$
by \eqref{fw:oldb} and \eqref{fw:tauend}. The choice
of its tag costs at most $2^{N'}$, absorbed in $C(N)$.
Integrate using \eqref{fw:mtotal}. When $h=l$ instead
restrict to the event in \eqref{fw:Nl}. By (P1)
on the whole torus, successive conditioning on the
disjoint price cubes gives probability at most
$24^a e^{-c b_l a}$ for the selected places. Since
$a\ge1$ and $b_h\le b_l+C$, in both cases the cost
$C N'L_h^4$ is absorbed in half the gain by raising
$B_*(N)$. This proves the lemma.
\end{proof}

\begin{lemma}\label{fw:lower}
Let $h$ be as above. Assume at least one minus sign or
$K=\fg$ with the adjoint action. For each $\epsilon>0$,
above a floor depending on $N,\epsilon$,
\[
 Z(T)\ge c(N,\epsilon)b_h^{-C N'}
             e^{-\epsilon b_h}e^{\epsilon_h(T)|\Lambda_h|}.
\]
\end{lemma}
\begin{proof}
At regular fields on this grid the algebra has bounded
dimension. By \eqref{fw:reg} and \eqref{fw:regb},
\begin{equation}\label{fw:Nlow}
 N_h(Y)=e^{\epsilon_h|\Lambda_h|-b_h\mathsf C_h(Y)-g_h(Y)}
 \left(\frac{\Pf(CD_h^{\rm cl}(Y))}{\Pf(C)}
                          +O_N(b_h^{-1})\right).
\end{equation}
If there is a minus sign take $Y_0=1$. Every momentum
has length at least $c(N)>0$, and \ref{fw:l-cl} bounds
the determinant away from zero.

For all plus signs take the adjoint representation. We construct an $\mathfrak{su}(2)$
with zero Lie algebra centralizer. In the complexified
algebra diagonalize the commuting adjoint actions of a
maximal abelian subalgebra. Its centralizer is itself by
maximality. Order the roots by a generic direction.
Every positive root is a sum of indecomposable ones by
iteration. For each such simple root choose a vector $e_i$
and put $f_i=-\overline e_i$. Invariance of the complex
bilinear extension of the negative Killing form gives
$h_i=[e_i,f_i]$ a positive multiple of the root dual
on the imaginary Cartan with the positive Killing metric.
Normalize by $\alpha_i(h_i)=2$. Distinct simple roots
have nonpositive inner product, since
$[f_i,e_j]=0$ and
$\alpha_j(h_i)\|e_j\|^2=-\|[e_i,e_j]\|^2$ by adjunction.
They are independent, since two positive sums on disjoint
subsets have nonpositive inner product and each evaluates
positively on the chosen direction. They span by simplicity.
Let $H$ sum the coroots of the shortest roots on the positive
rays. Each simple root has value two on $H$. Indeed
$\exp(\frac\pi2\operatorname{ad}(e_i-f_i))$ reflects the
Cartan by the triple relations and permutes the other positive
rays since it preserves their other simple coefficients.
Write $H=\sum d_i h_i$.
Each $d_i>0$ since every positive coroot is a
nonnegative combination of simple coroots and the
simple ones occur. Put $E=\sum\sqrt{d_i}e_i$,
$F=\sum\sqrt{d_i}f_i$. Since differences of distinct
simple roots are not roots,
$[E,F]=H$, $[H,E]=2E$, $[H,F]=-2F$.
The compact triple
\[
 \tau_1=(E-F)/2,\quad \tau_2=i(E+F)/2,\quad
 \tau_3=iH/2
\]
has $[\tau_1,\tau_2]=\tau_3$ and cyclically.
An element commuting with $H$ lies in the Cartan
subalgebra by regularity. Commuting also with $E$
forces every simple root to vanish on it, hence it
is zero.

Use constant links $e^{d\tau_\mu}$, $\tau_4=0$,
for a small $d>0$. All faces are $O(d^2)$.
By Theorem \ref{ind:run},
$\mathsf C_h(Y_0)\le A W(Y_0)\le C_N d^4$.
Translation invariance of the classical operator
and \eqref{fw:curved} give the free symbol plus
$O(d)$ at nonzero momenta. At momentum zero expand
the transported kernel on the lift. Its first moment
is $\gamma_\mu$ by \ref{fw:l-cl}, and its second
absolute moment is bounded. The constant mode is
therefore
\[
 d\sum_{\mu=1}^3\gamma_\mu\otimes\operatorname{ad}(\tau_\mu)
       +O(d^2).
\]
In a chiral basis its off-diagonal blocks to first
order are, up to signs, $D=\sum\sigma_i\otimes t_i$
with Pauli matrices $\sigma_i$ and Hermitian
$t_i=i\operatorname{ad}(\tau_i)$. Since
$[t_1,t_2]=i t_3$ cyclically, the Pauli multiplication
rule gives $D^2+D=\sum_i t_i^2$. The right side
has zero kernel by the centralizer calculation.
Thus for $d$ sufficiently small depending on $N$
the determinant is bounded away from zero uniformly
in $h$. Take also $C_N d^4\le\epsilon$.

In either case the Pfaffian ratio has modulus bounded
below by a positive constant. In the product of link
balls of radius $1/b_h$ about $Y_0$ it varies by
$O_N(1/b_h)$ by the derivative rows. The classical
action varies by $O_N(1/b_h)$ and $|g_h|\le C_N$.
The resulting lower bound in modulus in \eqref{fw:Nlow}
is a lower bound for $N_h$ by \ref{fw:l-pos}. The Haar
mass of the balls is at least $c_N b_h^{-C N'}$
by exponential coordinates. Integrate there and use
nonnegativity elsewhere.
\end{proof}

Take $\epsilon=\gamma_3/4$. Since $b_h\le b_l+C$,
the polynomial and this last exponential consume at
most $e^{\gamma_3 b_l/2}$ up to $C(N)$. Reinstating
the bounded thinning factor proves \eqref{fw:iv}.
The empty event follows from positivity. This proves
\ref{fw:l-iv}. With it Theorem~\ref{fw:main} and clauses (i)
to (iv) of Proposition~\ref{P:flow} are proved.

\subsection{Bounds on a fixed grid}\label{qk:S:stepproof}

Let $T=\Lambda_j$, $\abs T\le N$. For every choice of signs,
\begin{equation}\label{qk:e:majorant}
 \abs{P_j(Y,\cdot)}_1\le C_N\,e^{\epsilon_j(T)\abs T+N\log^5 b_j}
                    \frac{m_j(Y)}{m_j(1)} .
\end{equation}
Indeed at $Y^\natural$ the nonconstant Grassmann terms in
\eqref{fw:reg} have bounded norm depending on $N$. The body
differs from the negative log of $m_j(Y^\natural)/m_j(1)$ by
$O_N(1)$ by \ref{fw:l-chain} and \eqref{fw:regb}.
Apply \eqref{qk:e:allfields} and \eqref{fw:comp}.
By \eqref{fw:present} and \eqref{fw:mtotal} the integral of
$m_j(Y)/m_j(1)$ over fields with a rough block is at most
$C_N e^{-\gamma b_j}$ above a floor depending on $N$.
On the complement \eqref{fw:reg}
also gives $\abs{P_j(Y,\cdot)}_1\le C_N e^{\epsilon_j(T)\abs T-cb_jW(Y)}$
by Theorem~\ref{ind:run}. Integrating the two bounds gives,
for $0<\xi<1/50$ and $b_j$ sufficiently large at fixed $N,\xi$,
\[
 \int_{\max_p\abs{1-Y_p}>b_j^{-1/2+1/100}}\abs{P_j(Y,\cdot)}_1\,dY
 \le C_N e^{\epsilon_j(T)\abs T-b_j^\xi}.
\]
Here $p$ runs over all plaquettes. Finally $D_j^0(Y)$ is
Lipschitz in the maximum link distance by Lemma~\ref{mat:poly}
and the exponential row bound, since a path of length $l$
costs at most $Cl$ times that distance. At one with a minus
sign $\abs p\ge\pi/N$ for every allowed momentum, so the
inverse is bounded by \ref{fw:l-cl}.

\section{Insertions in the averaging step}\label{mk:sec}

We use four properties of the integration giving
Theorem~\ref{fw:main}, for arbitrary seam signs. Lemma~\ref{mk:cut} gives the
bounds with variables held out. Section~\ref{ct:section} proves it.
\begin{enumerate}[nosep]
\item The scalar comparison uses a positive density. It gives local
prices for prescribed clusters and a conditional bound for an old rough
face over \emph{every} output. The price is needed before the integration
over the old fields.
\item The integration outside prescribed sets gives compatible products
with a summable exponential bound for the factors of long range. This
bound includes the inverse of the regular integral, the tests and the
paths of surviving spinors. It holds in the exterior algebra.
\item In a bounded number of blocks the regular integral has a positive
link marginal, a principal Gaussian substitution on the spinors and a
small error in absolute norm. We need comparison of the link marginals
on the actual variables read, including the estimate of a change of
the exterior at fixed scaled curvature.
\item Embedded terms agree on a lift. The strengths, normalizations and
flat Hessians are common. The flat pin is the straight link average
modulo a gradient, with independent noise. In \eqref{CH:K},
$z_i=1+O(b_i^{-1})$ on each isotypic part.
\end{enumerate}
Use the group, matter and chord of Section~\ref{S:lattice}.
The link increments have colours in $\mathfrak g$, the odd
generators in $K\otimes\C$. Both fixed spaces are zero, by
simplicity and the hypothesis on $K$, respectively. Marks need only be gauge invariant.
Constants may depend on $G,K,\pi$.

\subsection{Support of a mark}

\begin{proposition}\label{mk:counter}
With unrestricted $G_U$ in \eqref{e:mark-quiet}, the three assertions
\textup{(vi)}, \textup{(viii)} and the bounded-diameter comparison in
\textup{(xi)} of Theorem~\ref{mat:insertions} are incompatible.
\end{proposition}
\begin{proof}
Use level zero. Let $F$ be the product of all the spin and colour
generators at $0$, in a fixed order. It is invariant, since the
change of the generators at that site has determinant
$(\det R(g))^4=1$. We have $F^2=0$ and
$\mathsf L_0(F)\ne0$. Indeed at one site the free covariance is
$C^{-1}/2$ on each colour. The scalar part of $D^{-1}$ is $1/2$ by
\eqref{e:GW} and its vector part is odd in momentum, by the formula
for $D_{\rm W}$. The Pfaffian of this invertible skew matrix is nonzero.
No link cutoff is needed for $F$.

At its own place $\mathbf F=(F,0)$ has bounded norm independent of $r$.
Fix $r$ so large that the error from \textup{(vi)}, both on evaluation
at $(1,0)$ and on application of $\mathsf L_s$, is less than
$\abs{\mathsf L_0(F)}/8$. By \textup{(xi)} the body $f$ of its image
at $1$ then satisfies $\abs f\ge\abs{\mathsf L_0(F)}/2$ for large
$b_0,n_s$. Put a second mark at $z$ with zero rough part. Take
$U$ to consist of the block of $z$ and a neighbouring block.
Give the mark the single summand
$G_U=\delta F$ with $\delta=b_0^{-7}e^{-2wt(U)}$.
Its norm is at most $\kappa^{4\dim K}$ by \eqref{e:mark-quiet}.
Its image at $(1,0)$ is $\delta f$ by linearity of the integral
and the positive body at quiet links. The star has zero image.
Thus the joined term has body $-\delta f^2$. Choose $z$ a quarter
period away, with the output side growing faster than $\log b_0$.
For example take even output sides of order $b_0$,
with starting sides divisible by $q_0$ and $r$. These satisfy
the volume bound by Proposition~\ref{P:flow}\textup{(iii)}. Since $0<t(U)\le C L_0$, $\delta$ is
bounded below by a fixed inverse power of $b_0$. This contradicts
\eqref{e:fl-join}.
\end{proof}

For the comparison in \textup{(x)} one must also specify the common
input. For example two different constant inputs keep their difference
on every pair of tori. We give the comparison as a bound for the
commutator with restriction to a common chart. In particular it applies
to linear combinations with cancellation.

\begin{proposition}\label{mk:centre}
For $G=\SU(2)$ a deterministic gauge-equivariant rule cannot give
a quiet $Y^\natural$ and preserve the links outside a bounded
neighbourhood of the rough places, uniformly in the periods.
\end{proposition}
\begin{proof}
Take a torus of side $8M$. All links are one except those in
direction two based at $x_2=0$, $1\le x_1\le4M$, for all $x_3,x_4$.
Give these the value $-1$. Only the $12$ squares based at
$x_2=0$, $x_1=0,4M$ have product $-1$. Every constant gauge
transformation fixes the input, hence it must fix every output
link. All output links are therefore central. Quietness forces
every output square to have product one. The boundary of
$[-M,M]^2$ in the $12$ plane is farther than the prescribed
range from the two sets of defects for large $M$. It has product
$-1$, since just one crossing is negative. Multiplying the
central output squares in this rectangle gives product one on the
same boundary, a contradiction.
\end{proof}

Use instead an auxiliary filling with equivariance in law. Use the
quiet domain of Section~\ref{S:lattice} for multipliers and a smaller
threshold $v_{\rm a}$ for the blocks of the comparison. Indeed choose
a mesh of scale $q$ large enough that $C/q^2\le v_0$, then
$v_{\rm a}\le (2q)^{-2}$. Keep every closed cell in a four-cell
passing the smaller face test, and keep all mesh edges. Fill the
remaining cells in increasing dimension as in
Section~\ref{S:lattice}. For periods not divisible by $q$ use
intervals with lengths in $[q,2q]$. To apply the cell construction
in the proof of Lemma~\ref{lem:fil-mesh}, observe that
on kept cells the tree gauge gives links within $Cqv_{\rm a}$
of one by commuting coordinate paths, and faces within
$v_{\rm a}$. These are the two induction bounds there with a
fixed constant in place of the boundary error. The extension on
the next cell uses only these bounds and the given boundary.
For measurability, the admissible interior links
and gauges form nonempty compact fibres with closed graph for each
cell type and fixed bounds. Successively choose the first closed
ball in a finite cover of mesh $2^{-l}$ meeting the preceding
intersection. These tests are measurable by compact projection
for every finite sequence of choices. The nested intersections
give one point. On each cell first apply independent Haar
gauges, a uniform coordinate frame and a uniform choice of
$1,\sigma$ as in Section~\ref{S:lattice}. Undo them after the
selection. This gives covariance in law when the auxiliary mesh
is transformed with the field. Every edit is within $Cq$ of a failed test.

Keep the same auxiliary draws for all factors, allowing a gauge
transformation to act also on the draws. At each level average the
complete decorated density in its auxiliary draws before applying
the next kernel. Bounds for a cover are uniform in the auxiliary
draws at its output. The
comparison clusters below refer to the smaller test, with its
fixed enlargement for the filling. Regular integration at a quiet
argument always uses the actual density there, even when a comparison
test fails. The regular multiplier of an image is defined by
division there before forming the cover remainder. On a field with
no comparison clusters this coincides with reading the empty cover.

\paragraph{Conventions for \eqref{e:mark-quiet} to \eqref{e:mark-norm}.}
Places have labels. They follow their cells and keep their multiplicities.
Each factor of $\mathsf X_A$ has its own exponent $g_a\ge\mathsf d+2$.
At coinciding places these exponents add. We allow an increase of
$\eta$ per place at a join and once in a comparison, where $\eta>0$
can be arbitrarily small. Fix bounds for the resulting exponents.
Use maximum distance on sites. In \eqref{e:fl-join} measure $T_I$
on the output lattice, identifying the places of each one input.
Rounding before taking the tree changes its length by at most $C_m$.

Use blocks of scale $L=\lceil C_L\log b\rceil$, of sides between $L$
and $3L$, using the whole period on a shorter axis. Neighbours include
diagonal neighbours. Put $t_A(U)$ equal to $L$ times the least number
of edges of a block forest attaching $U$ to the blocks of $A$,
identified to one vertex. Without places use an ordinary tree.
The support contains the blocks visited by reads, including those
used to test a conflict. A joining gap in a tree need not be read.
A walk retained to witness a winding or a failed
identification is charged at its lifted length in blocks. A label can
record more length than the minimum. These are the lengths in
\eqref{e:mark-quiet} and \eqref{e:mark-rough}. A collar of a set is
its enlargement by $L$ in site distance. A cluster means a whole
component of the rough blocks, linking blocks at distance at most
$2L$. A tag records the exact clusters it
carries. Members of a cover are compatible if their tags are
disjoint. Removing a member occupies its whole tag and excludes
every member that shares a cluster with it. Overlap of reads is
allowed. Before passing to members all shared integration
coordinates are resolved by the connected expansion of
Section~\ref{ct:trees}. Read the cluster tests
with their fixed local margins. Use the same convention for the
density and for every insertion.

The core $G_0$ reads links and legs within $aL$ of the places, with
$a$ a fixed large constant. A summand $G_U$ reads within the collars
of $U$ and the core range at the roots, and $B_S$ within the collar of $S$.
Each $G_0$, $G_U$ and $B_S$ is gauge invariant by itself. For $B_S$ the
gauge transformation acts on the auxiliary draws as well as on the fields.
The draws are averaged before the next kernel.
The sum for $G_U$ runs over positive lengths. Use summable majorants,
taking the supremum after division by $\mathsf X_A$, or by the
specified price in \eqref{e:mark-rough}, \emph{inside} the support sum.
At a zero price the term must vanish. Keep the presentations, including
the split into core and longer terms, in linear operations. The size of
a presentation is used until it is permissible to take an infimum.
In particular one does not change a rough representative inside a star.
We take the coefficients measurable. The two tests on the core apply
in matching frames. Estimates in the coefficient norm can equivalently
be made with a fixed multiple of the leg radius at the entrance to a
change of frame. The column sums of absolute values on one
spin and colour fibre are at most $\sqrt{4\dim K}$ by unitarity.
In a product this costs at most that factor per leg. We include
it in the strict leg bounds before summing over degrees.

Write $w$ for the rate in these norms. We reserve $\omega$ for a
common smaller rate in the conclusions. Put $\Theta_b=\exp(\log^5 b)$.
We use $\Theta_b^{\,n}$ in the norm of a rough part on $n$ blocks.
The density and the new rough terms will use at most
$\Theta_b^{\,n/2}$.

\paragraph{Order of constants.}
Fix the density parameters, including a sufficiently large $\kappa$
and the exponents $\mathfrak p,\zeta$ of Lemma~\ref{mk:cut}.
Then fix $m$, the caps, growth bounds, $\eps,c_1$ and
$0<\eta<\eps/(100m)$. The rate $c>0$ denotes a common
lower bound in the local estimates, reduced to absorb fixed powers of
distance. Take $\lambda_0$ large compared with $(1+\mathfrak p)/c$ for $\mathfrak p$
in Lemma~\ref{mk:cut}, $C_L$ large compared with $\lambda_0$ and
the inverse decay rates, $a$ large for the collars, and $C_*$
larger than the resulting geometric constants. Take $w$ small
compared with $c\eta$, $\eta/\lambda_0$,
$\min(1,\zeta)/(C_*m C_L)$ and the tree rate $u$, and
$\mu_1$ small compared with $w$ and the inverse of all fixed multiples
of $C_L$ used in local charts. The common rate $\omega$ is chosen
smaller still. Take $r=3^s$ large, then
$\mathsf r_0=A_0\log r$ with $A_0$ a fixed sufficiently large multiple
of $(1+\mathsf d)/w$, then the strength and side floors. In particular
the onset radii $\mathsf r_A$ are below $aL/10$ since
$\mathsf x_x\le C\sqrt b$. Constants $C$ are independent
of $r$, and $C_r$ may depend on $r$. Both are uniform in the level,
strength above the floor, volume, signs, positions and allowed exterior.
The same choices apply to any fixed finite collection of exponents
and caps. We can reduce the power losses below any prescribed
positive number before choosing $r$.

\subsection{The estimate on the density}

Here are details of the cut of an integral used in the proof.
Write $h$ for the entering level, $j=h+s$, $b=b_j$.
At a fixed input field leave out finitely many groups of variables
from the integration, in the following sense.
A group specifies a region, with its links and odd generators. Keep
the link variables as arguments of a measure. Keep a separate entry
for each ordered monomial of the odd variables. An ordinary group
uses the repaired links and leaves the incoming cover intact. A second
kind specifies a member of that cover, removes its coefficient, keeps
the restriction on the other members and uses the original links.
For this kind put into the measure the product of the old prices of
the specified clusters. The coefficient subsequently paired with the
measure is divided by that product. Zero prices may be omitted.
Groups may overlap. Use different slots for the monomials, multiplying
them in order before integration. Removed members must be different.

The norm of such a kernel is the supremum of the output
coefficient norm after pairing against an arbitrary measurable array
$f_{I_1\ldots I_l}$ on the retained variables with
\[
 \sum_{I_1,\ldots,I_l}\kappa^{\sum|I_i|}|f_{I_1\ldots I_l}|
 \le H .
\]
Here $H=1$ or the product of the growth functions of the ordinary
groups on the entering links. In the latter case divide also by
the same growth functions on the output. This is a bound for a
joint measure. Bounds for individual monomials with the supremum over
the variables outside the measure would not suffice.

Give each group a letter of square zero and of the parity of its
monomial. Odd letters anticommute with one another and with odd
generators. Even letters commute with everything. Thus the
decorated factors are even. For every sublist take the integral with precisely those
groups retained. Use the following expansion at the output.
Factor out the regular density at $Y^\natural$. At regular arguments
the remaining series with constant term one is written as an
exponential by its finite logarithm. At general arguments remove this
exponential at $Y^\natural$ and collect compatible products covering
the prescribed clusters. Keep the variables of the removed members
in this operation. In a product of measures use different integration
variables for the different factors. This convention applies also in
the logarithm. With the groups empty this is the expansion of the
density itself. One supported presentation of the density is fixed at
each level, by the induction of Section~\ref{ct:trees}, and is used at
the next entrance. For every packet the sum at a fixed tag is the
coefficient of \eqref{ct:log} at zero input letters. Every marked
support is kept in linear combinations, products and restrictions. A vacant ordinary group paired with $1$ can
be erased, with the factor $1+\tau$ outside the series.

For the next lemma a region consists of the blocks of its designated
sites with the core range or of an old support with its collar.
Tie the sites of one group together. Let $p$ be the sum of the old
forest lengths in site units, zero for cores. Write $q$ for the number
of blocks in the removed members' cluster lists and $n$ for the number
in the prescribed output list. A factor of the expansion carries a
forest through its regions and extra reads. Its length $D$ below
counts the additional long connections in output site units.
Use $D=0$ or $D\ge L$. Let $d_*$ be the largest distance of any read
or comparison witness from the designated sites. Use $t$ for the
output support length. In a factor without groups root the tree at a
prescribed cluster and omit $T_I$. For factors with groups we use
\begin{equation}\label{mk:geometry}
 t+T_I+d_*\le C_m\{L(1+n+q)+p/r+D\}.
\end{equation}
For $n=q=D=0$ and $p/r<L/C_m$ use a core at the output, with
$t=0$. This convention concerns the distance from the \emph{union}
of the places. Even a core factor through several groups needs
$T_I\le C_m L$ in this case.

\begin{lemma}[Integration with prescribed regions]\label{mk:cut}
For the density and kernels of \eqref{e:Z}, \eqref{e:step}, on the
admissible levels and tori of Theorem~\ref{fw:main}, with the side and
strength floors of Theorem~\ref{mat:insertions} for the packet and the
transports of Section~\ref{fw:rule}, the following bounds hold for
every fixed number of groups and every sufficiently large packet.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $m_j$ be the positive comparison density \eqref{fw:m} on
links, and let $g_Z\ge0$ be the local prices of
Section~\ref{ct:prices}, with absent exterior beyond the prescribed
collar. They satisfy the following bound. Write
$\mathcal Z(Y)$ for the full cluster list, $A$ for any prescribed
set of places and $E_A$ for the event that all of them are rough.
For prices relative to the repaired density require
\[
 \frac{\int_{E_A}p_*(Y)\,dY}{\int p_*(Y)\,dY}
 \le C e^{-\gamma b_j|A|},\qquad
 p_*(Y)=\E_{\rm aux}\left[m_j(Y^\natural)
          \prod_{Z\in\mathcal Z(Y)}g_Z(Y)\right] .
\]
The denominator is finite and positive. The numerator is summed
over exact lists. Use common price majorants on embedded supports.
At the initial level use Proposition~\ref{mk:initial}.
The same incoming density representatives can be used for every
packet length, with a floor depending on the length.
\item The expansion just described has gauge covariant kernels with
the stated reads, \eqref{mk:geometry} and common embedded expressions.
Keep a witness reaching the boundary for every unmatched expression.
For fixed old regions and exact lists, in the sum over output labels
and integration terms with weight $e^{uD}$, $u>0$ independent of $r$,
the bound when $n+q>0$ is
\begin{equation}\label{mk:roughkernel}
 C_r b^{C_m}\exp\{C_r L^4 n-\chi b_h q+\delta_b p\}
 \prod_{Z\ {\rm prescribed}} g_Z,\qquad
 \chi>0,\quad \delta_b=o_r(1).
\end{equation}
Use the majorant convention of the support sums, including all
positions of old lists or else holding those positions fixed.
For the empty-group factors use $t$ for $D$, $p=q=0$, including at
the initial level. For $n=q=0$ the bound is $C_r e^{\delta_b p}$,
with an additional $b^{-12}$ on $D>0$. In this bound use the kernel
norm with growth. All constants in the geometry are independent of
$r$. All $o_r(1)$ tend to zero at fixed $r$ as $b\to\infty$.
\item For ordinary core regions the $D=0$, $n=q=0$ logarithm on
one group or on groups with $T_I\le C_mL$ is the cumulant of the
following regular integration up to $C_r b^{-\zeta}$ in kernel norm,
for some fixed $\zeta>0$. Use a common integration for all sublists.
There is a positive law of link slots, independent normalized odd
Gaussian pairs and a linear substitution for the entering spinors.
There are at most $C_r$ slots per output site. A path contains
all its reads and the sites of its two ends, including the site
of a noise pair when present.
Write $x_a$ for the output sizes and $X$ for the fine links in
this integration. For every fixed $l$,
\begin{equation}\label{mk:mom}
 \mathsf x_a(X)\le C r^{-3/2}x_a+Z_a,\qquad
 \|Z_a\|_{L^l}\le C_l .
\end{equation}
For each entering generator the sum of absolute coefficients in
the substitution, with the output and noise radii included, is at
most $\kappa/2$, with an exponential weight $e^{cD'}$ for paths of
length $D'$ in coarse units. Noise pairs have radius one. The
fine links on a ball of radius $rD'/4$ and the substitution paths of
length $\le D'/4$ there read only slots and links within $D'$ for
$D'\ge C$. Use the same local functions on matching data.
One can first replace the regular moments by moments with these
properties at cost $C_r b^{-\zeta}$ in the kernel norm with growth.
\item For slot sets $U,V$ separated by $D'$ the joint law differs
from the product of the two marginals in total variation by
$C_r |U||V|e^{-cD'}$. For two exteriors agreeing to $R$ about the
places, also in a common chart of two tori, the slots to $R/4$
can be matched with probability of failure at most
\begin{equation}\label{mk:match}
C r^{\mathfrak p}(1+\max_a(x_a,x_a'))^{\mathfrak p} e^{-cR}.
\end{equation}
A fixed power of $1+R$ is absorbed by decreasing $c$.
Use these bounds out to $C_* L$, where $C_*$ exceeds the fixed
collar constants. The same additive error as in \textup{(c)} is
allowed. For \eqref{mk:match} take $\mathfrak p$ fixed before the growth
exponents. At fixed $r$, on bounded scaled backgrounds near the
regions, the regular marginal in a tree frame on each fixed box
converges in total variation to that of the flat Gaussian packet
with the same entering Hessian. Use scaled logarithms of the
independent tree-gauge links. The substitution converges there in
coefficient moments. The convergence is uniform in $h$ and the
exterior as $b,n_j\to\infty$, with the same assertion on any fixed
finite union in one box. The flat conditional mean is evaluated on
the output potential in that frame, with the exponentially small
tail outside a growing chart discarded.
\end{enumerate}
\end{lemma}

In \textup{(d)} bounded scaled backgrounds means bounded $\max_a x_a$,
with the bound fixed before taking the limit. In \textup{(b)} ordinary
terms with no groups and no clusters have already been divided out.
The statement about retained regions concerns the measures before
pairing with any functions of the slots. In particular it asks for
no gain in $r$ from an insertion and no decay of a cumulant at
distances below a block side.

\begin{theorem}\label{mk:imp}
The assertions \textup{(v)} to \textup{(xi)} of
Theorem~\ref{mat:insertions} and the estimate of Lemma~\ref{mk:flatread}
hold with the support and growth conventions above, the common
restriction in Lemma~\ref{mk:period}, the source space and sections
in Section~\ref{mk:rows} and the free readings specified below.
\end{theorem}

We prove the theorem in the following subsections from
Lemma~\ref{mk:cut}. We first record
two details concerning the estimate in Lemma~\ref{mk:cut}.

\paragraph{Old prices.}
Suppose the positive history estimate for one old face is
$e^{-\chi_0 b_h}$ conditionally on every output and all columns
outside a fixed box about its ancestor, as in the second price
estimate of Proposition~\ref{ind:price} for the pure run.
Then $q$ specified old rough blocks cost $e^{-c b_h q}$ in this
law. Choose one face per block, at most $(C L_h^4)^q$ choices.
Colour blocks by a bounded number of colours so the boxes of a
single colour are disjoint and no box contains another witness
of that colour. This is possible by the bounded degree of the
intersection graph for $L_h$ large at fixed $r$. Condition successively
on the complement of each box of a largest colour class. This proves
the assertion, also with $\Theta_{b_h}^{2q}$ inserted, by decreasing
$c$. With other nonnegative factors of bounded fourth moment one
may apply H\"older \emph{in the positive history law}. This argument
requires the comparison with that law for the retained variables.

\paragraph{Derivatives at a boundary.}
Here is a useful precise version of the differentiation rule. Let $J$
contain every variable on which a measurable factor $f$ depends,
including its selection tests. In local real coordinates write the
physical variables on $J$ as $v_J=d_J(y)+M_{JJ}(y)z_J+
M_{JJ^c}(y)z_{J^c}$, with $M\ge cI$. Hold $v_J,z_{J^c}$ fixed.
Then
\[
 z_J=M_{JJ}^{-1}(v_J-d_J-M_{JJ^c}z_{J^c}),\qquad
 d z=|\det M_{JJ}|^{-1}d v_J\,d z_{J^c}.
\]
For a triangular succession of charts make this change from the
last lattice downwards. The principal inverse has norm at most $1/c$
by extending vectors by zero. Its derivative is $-M_{JJ}^{-1}
(\partial M_{JJ})M_{JJ}^{-1}$. The first derivative of the logarithm
of the determinant is $\Tr(M_{JJ}^{-1}\partial M_{JJ})$ and the
second follows by the product rule. Thus through order two these
changes cost only polynomials in the number of retained variables,
the coordinate bounds and the first two derivative bounds at fixed
depth. Raw Haar variables can be retained without a chart.

More precisely, write $W_y$ for the resulting smooth density including
the Jacobian and all masks, extended by zero at a cut where its first
two jets vanish. If the differentiated densities have a locally
integrable majorant uniform in $y$ after multiplication by $|f|$,
then $\partial_y^i\int fW_y=\int f\partial_y^iW_y$ for $i\le2$,
by the fundamental theorem of calculus and dominated convergence.
Where the density is positive the second derivative inserts
$\partial_1\partial_2\log W+
\partial_1\log W\,\partial_2\log W$. If a price $P$ is measurable
on the retained variables and both scores have conditional second
moments at most $M^2$ there, their product costs at most $M^2\E P$
by the conditional inequality of Cauchy and Schwarz. This keeps the first power of the
price. A derivative bound on a normalized kernel also requires the
derivatives of its denominator by the quotient rule. The proof
of Theorem~\ref{mk:imp} uses only values of the retained kernels.

\subsection{A packet on all fields}\label{mk:packet}

Set $X=\mathsf X_A$, $x=\max_a x_a$ at the output. Divide all
entering marks by their norms, omitting a zero term. In estimates with
several marks the product of their growth functions is denoted by $X$.
Set $\rho(x)=\mathsf r_0+\lambda_0\log(2+x)$.
All conclusions involving the interacting density in this and the
following subsections use Lemma~\ref{mk:cut}.

\begin{lemma}\label{mk:book}
The terms of the expansion give \textup{(v)} and the partition identity
of \textup{(viii)}. For a factor with groups, outside the ordinary core
calculation of Lemma~\ref{mk:cut}\textup{(c)}, one has the following
bounds. For some $\xi>0$ the rough part in \eqref{e:mark-rough} costs
$C_r b^{-\xi}e^{-4wT_I}$ even with $\Theta_b^{n/2}$. Long terms of
the multiplier cost $C_r b^{-7-\xi}e^{-4wT_I}$ in the weighted sum.
The remaining core errors cost $C_r b^{-\xi} e^{-4wT_I}X$ in value.
These bounds permit an extra factor $e^{4w t}$ in the support sums.
If a removed member occurs, all bounds hold with $e^{-\gamma' b_h}$
in place of $b^{-\xi}$. For $n=q=0$, $D>0$ the factor $b^{-7-\xi}$
can also be used for terms assigned to the core.
\end{lemma}
\begin{proof}
Contract the kernels with the coefficients of the entering groups,
summing each colour index in an orthonormal basis of $K$.
The product of the input coefficient norms bounds the joint
array norm by submultiplicativity. This also holds for repeated
sites since repeated generators give zero.
The kernels are gauge covariant by Lemma~\ref{mk:cut}\textup{(b)}, so each
term at the output is gauge invariant.
Equivalently insert at the fine level
\[
 \prod_i(1+\tau_iG_i)
 \sum_\Gamma\prod_{S\in\Gamma}
 \left(B^0_S+\sum_i\tau_i B_{i,S}\right).
\]
The regular multiplier and density in this formula are evaluated on
the repaired links. The coefficient in all letters, with the sign
for moving them to the left, is exactly the star. At the output the
empty-list factors in Lemma~\ref{mk:cut} give \eqref{e:fl-density}.
Their $e^{ut}$ bound is stronger than \eqref{e:mark-rough} because
$C_rL^4+C_m\log b=o(\log^5 b)$. The price assertion is
Lemma~\ref{mk:cut}\textup{(a)}. In the exponential of the regular
logarithm take the coefficient of the letters of $I$ in the
\emph{exponent} as the multiplier of $\mathbf N_I$. In a cover
factor take their coefficient as the replacement of $\mathbf N_I$.
In the exponential the $l!$ orders cancel $1/l!$. Hence each partition
occurs once, with the exterior sign of its order. This proves the
identity, including its singleton convention. Inserting a scalar
splits off $1+\tau_i k_i$ since $\tau_i^2=0$ and the empty slot can
be erased. Thus every nonsingleton is unchanged by subtracting
$k_i$ in that input. For this identity on presentations
use the scalar projections of Section~\ref{ct:cover}.

Here are the support sums. A removed member on $q_i$ blocks contributes
$r^{\mathsf d+1}\Theta_{b_h}^{q_i}$ and a normalized majorant with
weight $e^{2wp_i}$. Each ordinary long term contributes $b_h^{-7}$
and the same weight. For a fixed list the normalized majorants sum
to at most one. Even summing over lists costs at most
$C_m^{1+p/L_h}$ at fixed total number of old tree edges. In fact
split the forest at the roots, walk each tree twice and record a
subset of the visited vertices for the rough blocks, with its
assignment to the at most $m$ groups. Whole components are determined
by their blocks. Extra choices of lengths are bounded by the same
exponential. This count also works on a wrapped grid.

By \eqref{mk:geometry}, $6wt+4wT_I$ costs at most
\[
 C_m' w\{L(1+n+q)+p/r+D\}.
\]
Choose $C_m'w<u/2$ and $C_m'wL\le(\log b)/10$. For large $r$
the projection costs at most $wp/4$. The term $\delta_b p$, the
walk count and the sum over lengths use at most $wp/2$ and a fixed
constant by increasing the floor. For $n+q>0$ the remaining exponent
besides the prices is bounded by
\[
 C_rL^4n+C_{r,m}\log b+q\log^5 b_h-\chi b_h q
 \le \tfrac12 n\log^5 b-\tfrac12\chi b_hq-10\log b
\]
at large floor. This estimate permits summation over $q$ with a
decrease in $\chi$. The fixed powers of $r$ fit in the constant.
Use Proposition~\ref{P:flow}\textup{(iii)} to compare $b_h$ with $b$.

For $n=q=0$ a new long connection leaves $b^{-12+1/10}$.
If $D=0$ and $p/r\ge L/C_m$, an old long term supplies
$b_h^{-7}$. The remaining $e^{-wp}$ pays $b^{1/10}$ and
another $b^{-\xi}$ for $r$ large. If $D=0$ and
$0<p/r<L/C_m$, keep the result in the core. Its cost in value
is at most $C_r b_h^{-7}b^{1/10}X$. A factor with no extra
support is put in the core also when it contains a failure. This
proves the assertions. For a witness reaching distance $N\ge C_*L$
the same computation gives the bounds at the
original weight $2wt$ with an extra $e^{-c_2N}$, $c_2>0$.
Indeed charge $c_2 d_*$ in the same inequality, increasing $C_m'$
first. In using this reserve one takes $C_*$ larger than the core
diameter about the places.
\end{proof}

If one of the multipliers is zero, its letter always removes a member.
The bounds of Lemma~\ref{mk:book} thus apply to the part of the
partition containing that letter. For the locality tests on a core
of range $aL$ the extra cost is at most $2e^{waL}$, which is a fixed
power of $b$. On larger balls the tests vanish. This proves the
exponential gain in \textup{(ix)} once the other factors are bounded.
In fact it applies to the part containing that letter even if it
joins other letters. The bound for factors with other letters is
multiplied by their own costs.

\paragraph{Local integration.}
Write $E$ for the integration in Lemma~\ref{mk:cut}\textup{(c)}.
For a subset $J$ of the inputs the regular moment is
$E\prod_{i\in J}G_{i,0}$. Before taking the link expectation its
coefficient norm, even with the independent noise variables retained,
is at most $\prod_{i\in J}\mathsf X_{A_i}(X_{\rm fine})$. Integration
of a monomial of independent normalized pairs has absolute value
at most one. Choosing one path longer than $D$ from $p$ entering
legs costs at most $p2^{-p}e^{-cD}$. Indeed choose the leg and apply the weighted
row bound of Lemma~\ref{mk:cut}(c) to it and the unweighted
bound to the other $p-1$ legs. The row already sums the output
spin, colour and noise indices.
By \eqref{mk:mom} the $L^l$ norm of the product of the growth factors
is at most
\begin{equation}\label{mk:growth}
 C_l\prod_a(1+r^{-3/2}x_a)^{g_a}.
\end{equation}
Here and below $l$ is fixed. Indeed expand the integer powers after
rounding up for the noise terms only, and apply H\"older with a
bounded number of factors. The constant is independent of $r$.

\begin{lemma}\label{mk:local}
For one input the output core has the size \eqref{mk:growth} plus
$C_r b^{-\xi}X$. In each core test at $R\ge\rho(x)$ its bound, with
the larger data for two fields, is
\begin{equation}\label{mk:spare}
 C r^{-\mathsf d-3} X e^{-2w(R-\rho(x))}.
\end{equation}
For a join the core has size at most
$C_r e^{-4\omega T_I} X\prod_a(1+x_a)^\eta$ and satisfies the two
core tests at rate $w$ with this majorant.
\end{lemma}
\begin{proof}
The size for one input follows from \eqref{mk:growth} and
Lemma~\ref{mk:book}. For the locality test with two link fields
match the slots to $R/4$ by \eqref{mk:match}. Delete legs farther
than $rR/64$ on the fine grid. Discard substitution paths longer
than $R/64$. On success the shorter paths and fine links up to
$rR/64$ agree. Apply the agreement test to the input there. For
the leg test use just the deletion and path bounds. The error in
either test, divided by $X$, is bounded by
\begin{equation}\label{mk:agree}
 C e^{-w(rR/64-\mathsf r_0)}(2+x)^{w\lambda_0}
 + C r^{\mathfrak p}(2+x)^{\mathfrak p} e^{-c'R}+C_r b^{-\xi}.
\end{equation}
The first term follows by \eqref{mk:mom} applied also to the power
$w\lambda_0$ of the maximum fine size. For a mismatch use
the inequality of Cauchy and Schwarz with \eqref{mk:growth} at $l=2$ and decrease $c'$.
In the tests $R\le aL$ so that the last term is harmless after
choosing $w$ small against $\xi/(a C_L)$.

Use the polynomial prefactor in \eqref{mk:match}. Take
$\lambda_0>4(\mathfrak p+1)/c'$ and $A_0$ large enough to pay this power and
$r^{\mathsf d+3}$. Since $r/64>4$, this proves \eqref{mk:spare}.
For $R<\rho(x)$ use twice the size.

For several groups the cumulant is
\begin{equation}\label{mk:cum}
 \sum_{\pi}(-1)^{|\pi|-1}(|\pi|-1)!
 \prod_{J\in\pi}E\prod_{i\in J}G_{i,0},
\end{equation}
with the letters still attached. This is the coefficient of their
product in the finite logarithm. We use the following convention
in all product differences. If two corresponding factors have size
bounds $a_i,b_i$ and difference at most $\delta\max(a_i,b_i)$,
change first the factors with $a_i\ge b_i$ and then the others.
The product of the bounds decreases and then increases. Each term
in the telescoping sum is at most
$\delta\max(\prod a_i,\prod b_i)$. Thus the agreement test needs
only the larger of the two \emph{total} growth factors. The same
rule applies before taking moments of the two coupled fine fields.
For $T=T_I$ bounded use
\eqref{mk:growth}. Otherwise put $D=T/(32m)$. The graph joining
groups at distance $\le8D$ is disconnected. A spanning tree in that
graph would give a joining tree of length at most $8(m-1)D$.
Cut input legs at $rD/4$, paths at $D/4$, and replace each remaining
function of the fine links by its conditional expectation given
the slots to $D$ of its places. For this last replacement couple two
copies conditionally independently off these slots. Their fine links
to $rD/4$ are identical and their unconditional moments are the old
ones. The input agreement test, the path sum and H\"older bound the
resulting error in each product by
\[
 C X\{e^{-w(rD/4-\mathsf r_0)}(2+x)^{w\lambda_0}
               +e^{-cD}\}+C_r b^{-\xi}X .
\]
The noise pairs on opposite sides of the split are disjoint.
The two Grassmann expectations then factor in the algebra
with the letters attached. Each decorated monomial is even,
so moving the two groups apart costs no sign. Replace the slot law by the product across this split.
For probability measures $\mu,\nu$ the error on $f$ is at most
$(\int |f|^2d(\mu+\nu))^{1/2}|\mu-\nu|(\one)^{1/2}$, by domination
of the variation by $\mu+\nu$. Apply \textup{(d)} and
\eqref{mk:growth}. The number of slots in the balls is at most
$C_r(1+D)^4$. The cost is $C_r Xe^{-c''D}$ after reducing the
exponent. Under the product law the logarithm is additive and the
coefficient vanishes. Since $T\le C_mL$ in this calculation, we
obtain $C_r X(2+x)^{\eta/2} e^{-8\omega T}$ by the choices of
$w,\omega$. For the locality tests apply \eqref{mk:agree} in each
factor of \eqref{mk:cum}, then take the geometric mean with the
size estimate. This gives rate $w$ and the asserted growth. The
estimates of Lemma~\ref{mk:book} fit the same bounds, with $\xi$
decreased if necessary.
\end{proof}

This proves \textup{(viii)} and finishes \textup{(ix)}. For a star at
a common place the product of multipliers can also be used as one
multiplier with summed exponents. To see this, telescope each core
test through the product. Unite the old trees for all terms with
a long factor, retaining the core range at the root. The union
length is at most their sum and at least one factor pays $b^{-7}$.
The same operation applies separately to each summand of a linear
combination.

\subsection{Restriction to another torus}

For two tori use a common lifted cube of radius $N$ about the
configuration, with its sites in the concentric cube of radius $N/4$.
It suffices to use $N$ below one eighth of both shortest sides.
A change of these fractions costs a constant in the exponent. Include
the mesh, cell origins, block boundaries for the large-period comparison
and seam trivializations in the identification. For a link field on
the second torus define a field on the first by folding each coordinate
onto the common cube of radius $\lfloor N/2\rfloor$. The map is the
identity inside, and returns from one endpoint to the other in steps
of size zero or one along the unused interval. Choose zero steps
next to the endpoints so that the return occurs outside the common
cube. Pull a link back to a link, its inverse or one. A square then
gives a square up to orientation and conjugation, or the identity.
Every coordinate map is nonexpanding and fixes the places.
Consequently the pulled back field is quiet if the given field is,
and each size is at most $e^{2\mu_1}$ times the corresponding size
on the second torus. The constant accounts for the initial corner
of a reflected face.

Let $J_N$ take a core to its value on this pullback and retain only
legs in the inner cube, in matching frames. It fixes $1$ and is linear.
It preserves gauge invariance by pulling back the gauge transformation.
Agreement through $R$ about the places gives agreement through $R$
after pullback, with at most a two-site change in radius. It follows
from both tests that this map costs $C$. When $N\le C_*L$ discard
the other terms. When $N>C_*L$, keep core and labels with support
length at most $N/16$ whose reads and witnesses are in the inner
cube, copying the labels including the cluster tests. A copied term is
gauge invariant, since a gauge transformation of the links and legs that
it reads extends to the first torus. The size of the image is measured by
the terms that are copied. Take $C_*$
large enough that the core is copied whole. Choose the price
majorants on common supports as in Lemma~\ref{mk:cut}\textup{(a)}.
In estimating a copied ordinary term use
the fold to bound its growth. On the input grid use the dilated
cube with the corresponding rounding. We denote that map by
$J_{rN}$. These maps are $\mathsf J_N,\mathsf J_{rN}$ in
\textup{(x)}. The latter agrees with restriction on every core read in the
concentric cube of radius $rN/3$.

\begin{lemma}\label{mk:period}
For either the singleton map or a part of the partition with
$T_I\le N/8$ one has
\begin{equation}\label{mk:comm}
 \left\|J_N\mathbf N_I^{(1)}((\mathbf F_i))-
 \mathbf N_I^{(2)}((J_{rN}\mathbf F_i))\right\|
 \le C_r e^{-\omega N}\prod_{i\in I}\|\mathbf F_i\|.
\end{equation}
Use the additional $\eta$ of growth in the target norm. The same
comparison holds for the corresponding rows at a single place.
\end{lemma}
\begin{proof}
First suppose $N>C_*L$. Terms for which both cutoffs keep every
read coincide by Lemma~\ref{mk:cut}\textup{(b)}. If an output
cutoff discards a term, it either has length at least $N/16$ or
has a witness reaching distance $N/5$ from the places, after
rounding. The spare tree weight or the reserve in
Lemma~\ref{mk:book} pays $e^{-c_3N}$. A discarded input has
$p\ge c_4 rN$, since the range outside its tree is at most a
fixed multiple of $L_h$. Here $L_h\le 2L$ above the floor.
The old weight has $e^{-wp/2}$ to spare, by the proof of that
lemma. This argument counts the unmatched terms on their own
tori, with their own prices. It includes an old rough member
reaching out from a cluster which is itself wholly visible.
For terms put in a core, the tests may cost $e^{waL}$.
A witness reaching beyond $C_*L$ pays this as well by taking
$C_*$ large, or by using the $b^{-7}$ or rough gain in
Lemma~\ref{mk:book}. In fact an ordinary core with $p=D=q=0$
has no unmatched read in this case.

Suppose $N\le C_*L$. By Lemma~\ref{mk:book}, the rough part on
either side, all the weighted long terms and the errors in the
local calculation cost at most $C_r b^{-\xi/2}$ in their respective
norms, including the core tests. This remains true if the input
cutoff keeps some long or rough terms on one side only. Choose
$\omega C_* C_L<\xi/8$. For $N$ below a fixed constant use the separate bounds on both
maps and enlarge $C_r$. Otherwise for the regular moments couple slots on
balls of radius $N/32$, using \eqref{mk:match} on the common field
and the fold. Delete fine legs beyond $rN/128$ and paths longer
than $N/128$, increasing the numerical denominators by a fixed
factor to allow the chart margin. A retained path has the same
value on the two copies on success. The input core tests apply to
the original and the folded fine links, since these links agree
near every place. Output legs discarded by $J_N$ obey the same
escape bound. As in \eqref{mk:agree}, the difference of either
moment, divided by the output growth, is bounded by
\[
 C_r\left\{(2+x)^{w\lambda_0}e^{-wrN/C}
        +\min(1,(2+x)^{\mathfrak p} e^{-cN})+b^{-\xi}\right\}.
\]
The minimum uses \eqref{mk:growth}. Use
$\min(1,z)\le z^{\eta/(4\mathfrak p+4)}$. Thus the difference of the
cumulants has the required exponential bound in size with at most
$\eta$ extra growth. The two locality tests separately have twice
the target rate by \eqref{mk:agree} and the product rule applied
to \eqref{mk:cum}, without using any of that rate for a join.
Taking the geometric mean with the difference in size gives
\eqref{mk:comm}, after decreasing $\omega$. This also explains
why one compares the signed inputs by a linear map. The row
assertion follows by Lemma~\ref{mk:read} below.
\end{proof}

For successive maps the algebraic identity
\[
 J_k T_k\cdots T_1-T'_k\cdots T'_1 J_0
 =\sum_{l=1}^k T'_k\cdots T'_{l+1}
 (J_l T_l-T'_l J_{l-1})T_{l-1}\cdots T_1
\]
follows by cancellation. Here $T_l$ can act on the linear span of
stars and $J_l$ on each factor. For the difference of products
change one factor at a time. Parts with longer trees are bounded
separately by \eqref{e:fl-join}. The extra growth of a period
comparison is used only once in each summand. The argument does
not compare two values of a rough density by division.

\subsection{The free fields and the rows}\label{mk:rows}

On the lift use $d_{\rm lat}$ for the
additive curl and $H_i$ for the free link Hessian. Potentials are
taken modulo gradients. The free law uses covariance
$d_{\rm lat}H_i^+d_{\rm lat}^*$ on curls and
$(D_i^0)^{-1}C^{-1}$ on spinors. In orthonormal real bases
these kernels have colour factors $\delta_{ab}$ on $\mathfrak g$
and $\delta_{uv}$ on $K$, respectively. Mixed pairs vanish.
Odd expectation means ordered Wick contraction. On complex
colours this uses the bilinear extension of the real metric.
In the splitting of Lemma~\ref{qk:L:chevalley} a piece pairs
only with its conjugate, since
$(u,v)_{\rm bil}=\langle\bar u,v\rangle$.
In \eqref{qk:e:prop} the second spinor index is lowered by $C$.
Indeed the continuum cross covariance with that index lowered
is $P_L(\gamma\cdot x)C^{-1}P_R^{\mathsf T}C/(2\pi^2|x|^4)$
on the paired pieces. The singularity
at momentum zero is locally integrable in dimension four.

\begin{lemma}\label{mk:flat}
In a free packet of ratio $r$ write $P$ for the link mean and $M$
for the spinor mean. The fine law is the sum of the mean applied
to the coarse law and independent Gaussian noise. The following hold
uniformly in the starting level $h$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The rows of $d_{\rm lat}P$ on potentials and of $M$, with
weight $e^{c|z/r-y|}$ from fine $z$ to coarse $y$, cost at most
$Cr^{-2}$ and $Cr^{-3/2}$ respectively. On constant spinors
$M=r^{-3/2}$. The curl estimate holds also on curls with a smaller
rate.
\item The full and noise covariances on any finite set of spinor
indices have Pfaffians on $l$ indices bounded by $C^l$.
At distance $N$ every fixed difference of order $k$ of the full
curl and spinor covariances equals the corresponding continuum
derivative plus respectively $O_k(N^{-5-k})$ and $O_k(N^{-4-k})$.
The continuum covariances have degrees $-4$ and $-3$.
\end{enumerate}
\end{lemma}
\begin{proof}
For links use Lemma~\ref{ind:free} and the quadratic identity preceding it in
Part~I, separately in each colour. In a coordinate tree gauge
a bond at distance $l$ is a sum of at most $C(1+l)$ curls in the
box between it and the root, by commuting successive steps of the
path. Since $P$ sends gradients to gradients, substitution in
$d_{\rm lat}P$ proves the last assertion in \textup{(a)}.

Suppress $C^{-1}$ in spinor covariances. At $z_i=1$ the rescaled
average $Q$ on an $r$-cell has entries $r^{-5/2}$. The accumulated
noise is $(1-r^{-1})/2$ since the one-step noise is $1/3$ and the
one-step $QQ^*=1/3$. Completing the square, or first adding a small
positive mass and then taking its limit, gives
\[
 (D_j^0)^{-1}=Q(D_h^0)^{-1}Q^*+(1-r^{-1})/2,\quad
 M=(D_h^0)^{-1}Q^*D_j^0 .
\]
Indeed the conditional precision is $D_h^0+2Q^*Q/(1-r^{-1})$.
At real momenta the Hermitian part of $D_h^0$ is
$D_h^{0*}D_h^0/2$, by the inverse formula starting with
\eqref{IX:inv}. Its only kernel is at the constant mode and the
mean is injective there. The noise covariance is the full one less
$M(D_j^0)^{-1}C^{-1}M^{\mathsf T}$, with $C^{-1}$ restored also
in the full covariance.
Every matrix in the completion of the square acts identically
on the colours. The calculation on the lift uses the inverse at
nonzero momentum only.

For the uniform estimates use the fine momenta and filters
\[
 k=(p+2\pi l)/r,\qquad
 F_l=\prod_\mu\frac{\sin(rk_\mu/2)}{r\sin(k_\mu/2)},\qquad
 |l_\mu|\le(r-1)/2 .
\]
Expanding a cell constant in the orthonormal waves on that
cell gives coefficients $F_l$ by the finite geometric sum.
Thus $\sum_l F_l^2=1$ for real $p$. Since $QQ^*=r^{-1}$,
the scalar part of the coarse inverse is $1/2$. For $h=0$,
$r=3^j$ and $p\ne0$ its vector part in \eqref{IX:inv} becomes
\begin{equation}\label{MX:free}
 v_j(p)=r^{-1}\sum_l F_l^2 v((p+2\pi l)/r).
\end{equation}
This is \eqref{fw:vj}. By Lemma~\ref{fw:free} the direct
symbols are uniformly analytic in a fixed strip. The least
singular value on the real zone is at least $c|p|$, since
the inverse has norm at most $C/|p|$. The same lemma gives
the mean row estimate for every $h$. To evaluate its sum,
apply \eqref{fw:Mk} to a wave of momentum $p$ and let $p$
tend to zero. At fixed $r$ all noncentral terms vanish since
$D_j^0(0)=0$. The central term has $F_0(0)=1$ and
$(D_h^0(p/r))^{-1}D_j^0(p)\to r\,1$ by the leading symbols.
Thus its limit is $r^{-3/2}$ at every offset.

An integrable matrix symbol of uniformly bounded $L^1$ norm gives
a matrix of inner products of vectors of bounded length. Factor its
polar decomposition through the square root of its absolute value
and include the two Fourier phases in the vectors. This applies
to the full spin covariance. Tensor its Gram vectors with the
unit colour vectors. Their lengths are unchanged. For the subtraction in the conditional
covariance take linear combinations of these vectors by the bounded
rows of $M$. Use a direct sum for the difference. The determinant
is bounded by the products of the lengths by the exterior product
inequality, and the square of a Pfaffian is a determinant. Enlarge
$\kappa$ initially so that the bound per contracted leg, including
fixed changes of frame, is at most $\kappa/4$.

For the last assertion use the leading symbols
$|p|^2I-pp^*$ and $i\gamma\cdot p$. Add the lattice gradient
times its adjoint before inverting $H_i$. It drops out between curls.
After subtracting the continuum symbol with a smooth cutoff at zero,
the derivatives of order $l$ of either error with $k$ differences
are bounded by $C_{kl}|p|^{k+\alpha-l}$ with $\alpha=1$ for
the curl pair and $\alpha=0$ for the spinor pair. This follows by
differentiating the inverse identity and using the Taylor expansions
above, including the phases of bonds. On $|p|\asymp t$ integrate
by parts $J$ times along a largest coordinate of the displacement.
The bound is $C_J t^{4+k+\alpha}(1+tN)^{-J}$. Sum the dyadic
annuli with $J>4+k+\alpha$. The same calculation on the continuum
annuli outside the cutoff gives arbitrary inverse powers away from
zero. This proves \textup{(b)}.
\end{proof}

\paragraph{The source coordinates.}
Place bonds at their midpoints. The affine sources for the link
mean in this paper are
\begin{equation}\label{mk:sources}
 J_\mu(z)=\alpha_\mu+\beta_\mu z_\mu,\qquad
 \sum_\mu\beta_\mu=0 .
\end{equation}
On coclosed
coarse currents $Q_b^*$ for the link pin ignores the arms of the
words, since the arms give a gradient. The $r$-step average then
counts straight bonds. At a fine bond with initial vertex $x$ in
the central cell it gives
\[
 r^{-4}\big[(x_\mu+(r+1)/2)J_\mu(e_\mu/2)
       +((r-1)/2-x_\mu)J_\mu(-e_\mu/2)\big].
\]
Indeed these are the counts of starting offsets whose segment
contains the bond. Thus the pullback of \eqref{mk:sources} is
$r^{-3}J_\mu((x+e_\mu/2)/r)$. A transverse slope, for example
$J_1(z)=z_2$ and all other components zero, pulls back to a step
function constant in the transverse direction inside each cell.
It is divergence free but is not reproduced as an affine polynomial.
For spinors the pullback of a constant source is $r^{-5/2}$ times
that constant.

Use polynomial curl and spinor solutions of
\[
 d_{\rm lat} f=0,\qquad H_i a=J,\quad f=d_{\rm lat}a,\qquad
 D_i^0\psi=\theta
\]
with \eqref{mk:sources} and constant $\theta$. Choose linear
coordinates on their homogeneous leading parts, with weights
$2+l$ and $3/2+l$ at degree $l$, including the sources. Take
the full space of $G$-invariant polynomials through weight $d$
and of the given parity. Thus if $U$ and $V$ are the even and
odd coordinate spaces before adjoining colours, the list is
\[
 \mathsf E_d=
 \left[\left(\operatorname{Sym}(U\otimes\mathfrak g_{\C}^*)
 \otimes\bigwedge(V\otimes(K\otimes\C)^*)\right)^G\right]_{\le d}.
\]
The brackets also select the parity. The coordinates in
$U,V$ include the sources. No restriction on the degree of an invariant tensor
other than the weight bound is used. The components
of a coordinate vector are distinguished from the polynomials on it.
On restriction to zero sources the latter give precisely the free
list. The kernel is the invariant part of the ideal generated by
the source coordinates. Indeed take a linear splitting before
averaging over the compact group and the finite lattice symmetries.

\begin{lemma}\label{mk:jets}
For each fixed degree bound $k$ the homogeneous coordinates admit
polynomial representatives $e_\alpha^i$ with bounded coefficients,
uniformly in $i$, with all source-free representatives solving the
exact lattice equations. For a place at least $c_1r$ from the walls,
the conditional means on a ball of radius $H<c_1r/8$ there have
the following expansion, separately in each species of initial
weight $b_*=2$ or $3/2$,
\begin{equation}\label{mk:taylor}
 \sum_{\deg e_\alpha\le k}r^{-w_\alpha}J_\alpha(Y)e_\alpha^h(z)
       +O_k((1+H)^{C_k}r^{-b_*-k-1}) .
\end{equation}
Here $Y$ denotes the additive coarse curl and spinor, $z$ is relative
to the fine place, and the estimate is in exponential row norm on
$Y$. The $J_\alpha$ have bounded rows at a fixed smaller rate.
The exact mean on coarse polynomial backgrounds is polynomial
modulo gradients, preserves zero sources, and sends a leading
homogeneous term of weight $w$ to $r^{-w}$ times that term plus
lower degrees.
\end{lemma}
\begin{proof}
A closed polynomial lattice curl has a polynomial potential by
coordinate path summation. Each sum of powers up to a variable
integer is polynomial by the binomial basis. The same construction
in the continuum uses integration. For the leading equations
$\gamma\cdot\partial$ is onto polynomials since its square is
$\Delta$. To solve Poisson on polynomials, integrate twice in one
coordinate, then successively cancel the other second derivatives.
This terminates since each cancellation lowers the degree in the
other coordinates. For a divergence-free right side solve
$-\Delta a=J$ componentwise. Its divergence is harmonic. For a
harmonic homogeneous $p$ of degree $l$ the vector
\[
 xp-\frac{|x|^2}{2l+2}\nabla p
\]
is harmonic and has divergence $(4+l-2l/(2l+2))p$. Subtract the
corresponding vector to make $a$ divergence free. These right
inverses correct the lower-degree residuals recursively. Indeed
the leading residual of a lattice coclosed polynomial is continuum
coclosed, and $H_i$ has coclosed range. The leading symbols are
the same at every level. Only finitely many Taylor coefficients,
uniformly bounded by analyticity, enter this construction. It
gives bounded triangular changes of coordinates in both directions.

By stationarity $H_hP=Q_b^*H_j$ for the composed link average and
$D_h^0M=Q^*D_j^0$. For a coarse polynomial solution the right sides
are polynomials by the preceding counts. Both means have polynomial
growth, by Lemma~\ref{mk:flat} and the path gauge. Their Fourier
distributions vanish off zero for spinors and for the curl, since
there the symbols are invertible modulo gradients. A distribution
of finite order supported at zero depends only on the Taylor
polynomial through that order, as follows by multiplying a remainder
by cutoffs on shrinking balls. Thus the means are polynomial in
the stated variables. For the leading part of the spinor use the
constant row sum and expand a polynomial about $z/r$ by the
binomial formula. For the curl use the same argument on the
coordinate potential at the coarse cell of $z$. Its constant-curl
part gives $r^{-2}$ times the value there by Lemma~\ref{ind:free}(b). The terms containing differences are of lower degree
in the cell position. The translation from the true fine place to
its cell centre also changes lower degrees only.

Here are details for general coarse data. Test each row against
inputs bounded by $e^{c_0 |y|}$ about the output cell, with $c_0$
small. For the link row use the coordinate potential of a curl,
so a bound on arbitrary closed curls suffices. By the counts above
the source in the inner cell is affine of sizes $Cr^{-3},Cr^{-4}$
for its constant and slope, while the odd source is constant of
size $Cr^{-5/2}$. Subtract polynomial particular solutions using
the right inverses just constructed. On a cube of radius $c_1r/2$
the subtractions cost $Cr^{-b_*}$ and their $l$th differences
cost $C_l r^{-b_*-l}$. The homogeneous remainders have the same
zeroth bound there, and globally grow at most as
$Cr^{-b_*}(1+|z|/r)^C e^{2c_0|z|/r}$.

We give the interior difference estimate. For a link vector $v$
with $H_hv=0$ in the cube, a cutoff $\chi$ supported there with
first differences bounded by $C/r$ gives
\[
 c\|d_{\rm lat}(\chi v)\|_2^2
 \le \langle\chi v,H_h\chi v\rangle
 =-\tfrac12\sum_{x,y}(\chi_x-\chi_y)^2
                         \langle v_x,H_h(x,y)v_y\rangle .
\]
Use the real part for complex entries. The right side is bounded
by $Cr^{-2}$ times the squared norm on the cube with an exponential
weight decreasing outside it. Apply this with
$v_\nu=f_{\mu\nu}=\nabla_\mu a_\nu-\nabla_\nu a_\mu$ on initial
vertices. Then $H_hv=\nabla_\mu H_h a$ and
$d_{\rm lat}v=\nabla_\mu f$. For a spinor $v$ use
$\|\nabla(\chi v)\|_2\le C\|D_h^0(\chi v)\|_2$ by its real symbol
lower bound, and $D_h^0(\chi v)=[D_h^0,\chi]v$. Exponential rows
give the same squared bound by the inequality of Cauchy and Schwarz. Repeat for differences
on successively smaller cubes a fixed number of times. At each
stage the exterior of the previous cube contributes $O(e^{-c r})$
by the global bound and the gap between cutoffs. The initial squared
norm is $O(r^{4-2b_*})$. Finally Fourier inversion with
the same inequality and weight $(1+r^2|\widehat\nabla|^2)^3$ for a last
cutoff gives the supremum bound $C_l r^{-b_*-l}$, since the
integral of the reciprocal weight is $O(r^{-4})$.

Take the Newton polynomial through degree $k$ at the place. Repeated
summation of differences bounds its error by
$C_k(1+|z|)^{k+1}r^{-b_*-k-1}$ on the smaller cube.
Inserting this polynomial in the equations gives residual
coefficients $O_k(r^{-b_*-k-1})$ apart from the allowed sources.
For $H_h$ use the coordinate potential of the closed curl polynomial.
It is closed exactly since a forward difference lowers a binomial
index by one. The potential error costs an extra factor $C(1+|z|)$
by path summation. Evaluate on a fixed interpolation set and use
exponential rows for the sum outside the cube. Correct the residuals
in descending degrees by the bounded right inverses, keeping only
allowed sources of attainable degrees. This changes the coefficients
by $O_k(r^{-b_*-k-1})$. Equivalently one projects on the solution
space along the fixed complements in the triangular construction.
The coefficient at degree $l$ costs $C_k r^{-b_*-l}$ before extracting
$r^{-w_\alpha}$. All operations on the data are linear. To read
the resulting bounded functionals as exponential rows on curls,
extend from closed curls on the weighted space of sequences tending
to zero after multiplication by $e^{-c_0|y|}$ by the theorem of Hahn and Banach.
The dual is weighted $\ell^1$. All difference operations,
right inverses and extensions can be taken in each colour
with identical coefficients. They then commute with $G$. A smaller rate covers the polynomial
factors. This proves \eqref{mk:taylor}.
\end{proof}

\subsection{Reading a measurable function in the free law}

We specify the cut in \eqref{e:mark-row}. On the lift take the box
of radius
\[
 H_i=\min(\lceil aL_i\rceil+8,\lfloor n_i/16\rfloor)
\]
about the place, writing $H_i$ here only for a radius. In a coordinate
tree gauge, exponentiate the additive potential times $b_i^{-1/2}$.
If a face in the box is outside the quiet domain use the trivial
field instead. Extend to the torus by the coordinate fold of
Lemma~\ref{mk:period}, with this box as image, and set legs outside
the box to zero. Denote the resulting linear reading of the full
multiplier by $F^\flat$. The fold acts on the physical links, after
exponentiation. It can be chosen equivariantly by averaging the finite
choices of coordinate orders and reflected cuts.

For a star, and for a mark at several places, \emph{one} reading is made
for the whole list of places. Take one sample of the Gaussian field,
with the spinor variables at their lifted sites, one choice of the
coordinate orders, and the boxes about the full list that are described
under \emph{Several boxes} below, with one tree in each box. Evaluate every
factor on the field so obtained, with the legs outside the union of the
boxes set to zero. An average over coordinate orders is taken after
the product. In a sum over partitions, as in \eqref{e:fl-join}, all terms
are read with the boxes of the full list. Separate trees for the
factors would not do. Two factors can read the same face. The logarithms of this face in two
trees differ at second order in $b_i^{-1/2}$, and a function of size
one can see this. All spin indices in the free law are in the
fixed trivialization. Write
\[
 c_i(F)(v)=
 \left[\E_{\mu_i}F^\flat(f+v_f,\lambda+v_\psi)\right]_{\le d},
 \qquad
 \mathsf L_i(\mathop{\star}_a\mathbf F_a)
       =\E_{\mu_i}\prod_a F_a^\flat .
\]
In $\mathsf L_i$ the sign ${}^\flat$ is the common reading of the star.
Here $f$ denotes the free curl. Backgrounds $v$ are the polynomial
representatives of Lemma~\ref{mk:jets}. Apply the cut to the sum of
the random field and background. Thus the coefficient operation
is on a Gaussian convolution. In even parity $c_i(1)=1$.
These prescriptions define $\mathsf c_i$ and $\mathsf L_i$ also
when the argument has a rough part, which is ignored.

\begin{lemma}\label{mk:read}
At fixed $r$, $\abs{\mathsf L_i}$ is bounded by $C$ times the
cost. The norm of $c_i$ is at most $C(1+\log r)^C$. On reducing the
reading radius to $H\ge C\mathsf r_0$, $H\le H_i$, the error on the
core in either estimate is at most $C e^{-wH/4}$, for large floors.
A long part contributes at most $C b_i^{-7}(1+L_i)^C$ to a row.
On a common lift the restriction error in the row is bounded by
$C_r e^{-\omega N}$ times the input norm.
\end{lemma}
\begin{proof}
We record three estimates for the cut.

First, on a box of radius $H$ the squared norm of a shift of the
Gaussian curl by a closed field $h$ in its covariance metric is
at most $C(1+H)^C \max |h|^2$. Indeed form its tree potential,
keep all links of the box and set the others to zero. The quadratic
cost is bounded by that expression by the row bound on $H_i$
for the Hessian. A marginal costs at most the cost of an extension,
by completing the square. For the conditional noise add the first
pin cost and leave all further variables fixed. This gives the same
bound independent of packet length. More formally the change of
all fine variables by a compact potential with zero change on the
other lattices has precisely these two terms in its quadratic cost.
Passing to the quotient by gradients only reduces the infimum.
This also proves the assertion for several separated boxes, with
the sum of their costs. Equivalently, if $M_0$ maps independent
standard variables to the curls in the boxes, the norm is
$\inf_{M_0z=h}\|z\|_2$. On a single box the independent coordinates
can be taken to be the links off a tree. For a unit Euclidean vector
in these coordinates the same extension gives a bound polynomial
in $H$ for the inverse covariance. Only the closed subspace is
used in curl coordinates.

For a shift with minimal vector $z$ the likelihood is
$\exp(\langle z,\xi\rangle-\langle z,z\rangle/2)$ with $\xi$
standard normal. Its derivatives through any fixed order at zero
have $L^2$ norms at most a constant times the product of the shift
norms, by expanding its second moment with two different parameters,
$\exp\langle z,z'\rangle$. The same derivative bound at a real
shift uses the shifted measure. This gives polynomial costs in $H$
for polynomial backgrounds of bounded degree, with no derivative
of $F$.

Second, for a polynomial in spinors, leaving $l$ generators out of
$p$ uncontracted costs at most
\begin{equation}\label{mk:bin}
 \binom pl 4^{l-p} A^l
\end{equation}
relative to its coefficient norm, when an uncontracted row costs
at most $\kappa A$. This is Lemma~\ref{mk:flat}\textup{(b)} on the
remaining indices, before summing over the choices of the $l$
indices. It works for products by concatenating the lists.
For fixed $l$ the bound after division by $A^l$ is uniform in $p$,
since the sum over $p\ge l$ is $(4/3)^{l+1}$. For $A$ small the
sum over $l\ge l_0$ is thus $O_{l_0}(A^{l_0})$.

Third, all fixed moments of the sizes of the exponentiated free
field at the places are bounded. The additive tree potential on a
bond at distance $D$ has $L^p$ norm at most $C_p(1+D)$ by the
coordinate formula and the bounded point covariance. The chord
of a product of unitary factors is bounded by the sum of the
chords, and $\abs{1-\exp(tA)}\le C t|A|$ for skew $A$ and $t>0$.
Sum with the exponential weight. The fold preserves the bound.
For several places in a common tree box use also
\[
 \sqrt{b_i}\,|1-Y_p|
 \le C|f_p|+C b_i^{-1/2}\!\!\sum_{e\in\partial p}|a_e|^2 .
\]
It follows by telescoping the exponentials through first order,
using the integral Taylor remainder. On a box of side $C_m L_i$
the second term is bounded in every fixed moment uniformly, even
after a sum over the box. The probability of a failed face in such
a box is at most $C_m(1+L_i)^4\exp(-c b_i/(1+L_i)^2)$, by the
Gaussian tail on each tree link. This is smaller than any fixed
power of $b_i^{-1}$ and any fixed exponential in $L_i$.

These estimates give the bound for $\mathsf L_i$ by H\"older.
For each core compare cuts at $H$ and $\min(2H,H_i)$ in the same
tree gauge. On success the links agree to $H-2$, and generators
inside are unchanged. The two tests and the moment bounds give an
$L^2$ cost for the coefficient norm of at most
$C e^{-w(H-\mathsf r_0)}$, including the failed faces. Apply the
first two estimates on the larger box to this difference. The
polynomial cost in $H$ is summable on the doubling sequence starting
at $C\mathsf r_0$. This proves the row and truncation bounds, using
the estimates on the first box without a difference. Apply the same
estimates on the final box to the long part with $b_i^{-7}$.
For the period comparison at $N\le C_*L_i$ cut both cores to
$\min(\lfloor N/8\rfloor,H_i,H'_i)$ in matching frames,
using the radii of the two tori. This is at least $cN$ for
large $N$. Bounded $N$ costs $C_r$. Both folds fix the smaller
box. Off it use the two exterior tests. Long parts fit the exponential
after reducing $\omega$. For $N>C_*L_i$ the core cuts are identical.
Only labels of length $\ge cN$ or with a witness that long can
differ, and $b_i^{-7}(1+L_i)^C$ is bounded. This proves the last
assertion and hence the row clause of Lemma~\ref{mk:period}.
\end{proof}

\paragraph{Several boxes.}
For a reading at several places and a cut $H$, start with coordinate
boxes of radius $H$ and join boxes at distance at most $4H$ by
their bounding box until the remaining boxes are farther than
$4H$ apart. Their diameters are at most $C_m H$. Use cuts with
$C_m H<n_i/4$ when needed, decreasing the radius by a fixed
factor. Use a common coordinate tree in each box, rooted at
the first labelled place in it. For a full
quiet extension of their data at the cut one may take any measurable
completion with controlled growth. Here are details for the cuts
used in limits. On a box of diameter $C_mH$ in its tree frame
extend the links to be one off the box. For $H=O_m(L_i)$ and
bounded scaled backgrounds the boundary faces of this extension
are quiet except on an event of probability smaller than any power
of $b_i^{-1}$, by the preceding link estimate. On failure use the
trivial field. The extension costs polynomial moments in $1+H$
at the boundary times $e^{-\mu_1 H}$, hence bounded moments at
the roots. In comparing two such cuts on nested neighbourhoods
one may first align the gauges inside the smaller boxes.

For the interaction with a measurable reading one must align
\emph{physical} tree coordinates. On a fixed box the map from
scaled logarithms in one tree to another is the invertible linear
tree change plus $O(b_i^{-1/2})$ in $C^1$ on compact sets, by
differentiating the finite products of links. The tree change and
its inverse have polynomial bounds in the radius. On fixed boxes a
nonsingular Gaussian under this change converges in total variation
to its linear image, by changing variables in the density on a
compact set and then taking Gaussian tails. The lower covariance
bound above is uniform in $i$. The spinor rotations tend to one in every fixed moment,
since $\|R(g)-1\|\le C|g-1|$ for the finite products in
these frames.
A change of one leg in a contracted product is summed with the
factor $p2^{1-p}$ by \eqref{mk:bin} or the substitution bound.
Thus one may use the true tree coordinates before taking the
Gaussian limit.

\subsection{Contraction and the one-place expansion}\label{mk:one}

For the flat conditional mean on the lift write
\[
 {\cal U}F(y,\eta)
   =\E F^\flat(d_{\rm lat}Py+Z,M\eta+\zeta),
\]
where $Z,\zeta$ are the independent conditional noises of
Lemma~\ref{mk:flat}. We use $y$ for a coarse potential, modulo
gradients. In this section $\delta>0$ is a power loss which may be
taken as small as desired before $r$ is chosen. It suffices to take
$\delta<\eps/(100(1+\mathsf d)^2)$.

\begin{lemma}\label{mk:lim}
For fixed packet and fixed diameter in input units, the following
hold uniformly on the unit balls of the marks as $b,n_j\to\infty$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On a compact set of scaled data in a fixed tree box, with the
sizes at the places bounded, the regular calculation for a product
of multipliers can be replaced by the conditional free mean, with
error tending to zero as the box and then the floors are made
sufficiently large. A bounded number of output spinor coefficients
or the full coefficient norm may be used. The output potential in
this comparison is the scaled logarithm in the tree frame.
\item If $\mathbf F$ is a star, then
\begin{equation}\label{mk:law}
 \mathsf L_j(\mathcal T\mathbf F)-\mathsf L_h(\mathbf F)=o(1).
\end{equation}
For one place, if $v$ is a polynomial background of degree through
the cap, then
\begin{equation}\label{mk:prop}
 c_j(\mathcal T\mathbf F)(v)
   =\left[\E_{\mu_h} F^\flat(f+d_{\rm lat}Pv_a,
                               \lambda+Mv_\psi)\right]_{\le d}
      +o(1)
\end{equation}
in the norm of the coefficients. In this formula $v_a$ is any
potential for the polynomial curl.
\end{enumerate}
\end{lemma}
\begin{proof}
For \textup{(i)}, cut the incoming core to a fixed large radius $H$,
including its legs. For one place use the fold. For several places
in a bounded box use a common larger cut. The errors are bounded by
$C_r e^{-wH/2}$ by the tests and \eqref{mk:mom}, since the scaled
sizes are bounded. Longer terms and removed members are negligible
by Lemma~\ref{mk:book}. A cut entry uses only finitely many physical
link logarithms off a tree. In the scaled coordinates it is the
\emph{same function} in the actual and the Gaussian integral.
This is why the convergence in Lemma~\ref{mk:cut}\textup{(d)}
is requested in total variation. On a compact set use this comparison,
including the convergence of the odd substitution, after truncating
its paths. The tails in paths are summable by the path bound in
\textup{(c)}. The tails in the variables are uniformly small by
\eqref{mk:mom}, the moment bounds of Lemma~\ref{mk:read} and
H\"older. A change of tree is justified by the last paragraph of
Section~\ref{mk:rows}. On a growing output chart the potential
outside a fixed radius affects the mean in the retained box by
$C_{r,H}e^{-cR}$ for chart radius $R$, by the exponential rows and
$\mu_1$ small. For a shift of the mean use the likelihood estimate
in Lemma~\ref{mk:read}. This proves the assertion by fixing $H$,
then $R$, then the floors. In particular the comparison is uniform
over measurable functions with the indicated bounds.

We detail the passage to a row in \textup{(ii)}. Test the difference
on a fixed coarse box of radius $R$ first. The output cut can
be reduced to that box with arbitrarily small error for the row by
Lemma~\ref{mk:read} and the core bounds of Lemma~\ref{mk:local}.
To justify the same reduction on the free side, a change beyond
$R$ in the potential or spinors of polynomial growth has exponentially
small effect on the mean on any fixed inner box by
Lemma~\ref{mk:flat}. The same holds for derivatives in the
polynomial directions, by the likelihood bound and \eqref{mk:bin}.
More explicitly one can take the inner radius $H=\lfloor R/C_r'\rfloor$
with $C_r'$ large. The mean of the tail then costs
$C_r(1+R)^C e^{-cR/2}$ in every fixed moment on the inner box.
Multiply by the polynomial likelihood costs there. Contributions of
larger incoming shells cost at most
$C_r\sum_{l\ge H}(1+l)^C e^{-wl/2}$ by the same estimates on
successive shells. In the actual integral the error from the inner
cut, tested on the output box, costs at most
$C_r(1+R)^C e^{-wH/2}$. All these errors tend to zero.

At fixed radii put the derivatives of the coarse shift on its
Gaussian density. Its likelihood derivatives have bounded second
moments. Pick out the fixed number of external odd variables by
\eqref{mk:bin}. With these tests, \textup{(i)} and truncation of
the coarse Gaussian tails give convergence. The shifted full
coarse field followed by an independent conditional noise has
exactly the shifted full fine law by Lemma~\ref{mk:flat}. This
proves \eqref{mk:prop}. In a product there are finitely many
partitions. At quiet links their sum is the regular moment up to
the errors of Lemma~\ref{mk:book}, since the exponential of the
logarithm recovers that moment. Apply the same argument without
backgrounds. Another common box or tree, and the boxes of a longer
list, give the same answer up to $o(1)$. Indeed one can cut all factors to a
fixed box with a large margin and use the physical coordinate
comparison once on the whole product. This proves
\eqref{mk:law}, with the uniformity at each fixed diameter of
\textup{(xi)}.
\end{proof}

\paragraph{Triangularity.}
Denote on the two species the polynomial map in \eqref{mk:prop}
by $\mathcal P$. In coordinates its entry from degree $l'$ to $l$
is zero for $l>l'$, is $r^{-w}$ on the diagonal and is bounded
by $C r^{-w}$ for $l<l'$, with $w$ the weight at $l$. Indeed
Lemma~\ref{mk:jets} applied to the coarse representative gives
these bounds by its difference estimates, and gives exact
reproduction on the diagonal. A polynomial of weight $w$ in the
\emph{fine} coordinates therefore pulls back to $r^{-w}$ times
itself plus higher weights with coefficients bounded by $Cr^{-w}$.
Only fine monomials through the cap can enter the truncation.
Restriction to source-free solutions commutes with this pullback.
Consequently \eqref{mk:prop} is exactly the first bound in
\eqref{e:fl-row}, with $N_j$ strictly raising weight, preserving
$\mathsf I_d$ and of norm at most $C$. The full matrix $(1+N_j)r^{-w}$ is the truncated pullback. These matrices compose because terms of higher
weight cannot return.

\begin{lemma}\label{mk:small}
Let $H=A_1\log r$ with $A_1$ sufficiently large after $A_0$.
For one input, at arbitrary places, there is a scalar of modulus
at most $C$, zero in odd parity, such that at $x\le r^{3/2}$ the
multiplier of its image differs from this scalar by at most
$C r^{-3+\delta}X$. At one good place and cap $d$ it has there
an expansion
\begin{equation}\label{mk:stencils}
 \sum_P a_P W_P + E,\qquad
 |a_P|\le C r^{-\mathrm{wt}(P)+\delta},\qquad
 |E|_\kappa\le C r^{-d-1+\delta} X .
\end{equation}
The index $P$ runs over a homogeneous basis of $\mathsf E_d$,
including the unit in even parity. The $W_P$ have zero rough part, norm at most
$C$, and their row matrix and its inverse have norm at most $C$.
The basis of output marks may depend on the position within the
incoming cell.
\end{lemma}
\begin{proof}
Cut the reading at $H$ in fine units. At $x\le r^{3/2}$ the true
growth moments are bounded by \eqref{mk:growth}. The free means
have the same property by Lemma~\ref{mk:flat}, using coordinate
paths of polynomial length and $\mu_1$ small. Thus the cut costs
at most $C r^{-\mathsf d-3}$ by the input tests, increasing $A_1$.
The error from the long part and from the regular comparison at
fixed $r$ can be made smaller than the same number by the floors.

Suppose the places of one input have unbounded diameter. Within each of the boxes
of the multiple cut use a tree gauge and extend by one outside,
as in Section~\ref{mk:rows}. On the retained boxes the actual
tree potentials in scaled units have every fixed moment bounded
by $C(1+H)^C$, by summing the face bounds in \eqref{mk:mom}
along coordinate strips. For fixed $r$ the probability of leaving
the quiet range at the new boundary tends to zero by Markov's
inequality. The sizes at the roots of the extension are bounded
in moments, since new faces cost a polynomial in $H$ times
$e^{-\mu_1 H}$. The cut readings are invariant under simultaneous
constant colour changes in all boxes. Split the boxes further
into groups by joining centres at coarse distance $\le D_r$, with
$D_r$ arbitrarily large at fixed $r$. By the slot variation bound
of Lemma~\ref{mk:cut}\textup{(d)} and the path tail, the law on
different groups can be replaced by a product with error at most
$C_{r,H} e^{-cD_r/C}+C_r b^{-\zeta/2}$. Indeed the path cutoff
can be taken $D_r/8$ before applying the variation estimate, and
the inequality of Cauchy and Schwarz applies to a joint reading even if it does not
factor. Apply Lemma~\ref{mk:lim} on each group of diameter at most
$C_m r D_r$ in fine units. A product of the Gaussian noises has
the same uniform shift and Pfaffian bounds, since the disjoint
cut potentials have additive squared costs up to a fixed factor
and the Gram spaces form a direct sum. No estimate of a derivative
will depend on $D_r$. Choose $D_r$ before the floors to put the
variation error below $r^{-\mathsf d-3}$.

At a retained fine site the shift of the curl costs $Cr^{-2}x$
and a surviving spinor row costs $Cr^{-3/2}$, by
Lemma~\ref{mk:flat}. In applying this to actual quiet data first
use the scaled face logarithms in the coordinate frame at the
output centre. They are bounded by $C x e^{\mu_1 D}$ at distance
$D$ from the centre. On each fixed box these differ from the curl
of the scaled potential by $o(1)$ uniformly for $x\le r^{3/2}$,
by multiplication of the finite words. Beyond the box the weighted
rows make the error arbitrarily small. One may work at the chosen
floors with these errors less than any fixed power of $r^{-1}$.

Take as constant the mean of the cut input at zero background
in this noise law. It vanishes in odd parity and costs $C$
by the growth and Pfaffian bounds. The law, also after splitting
into independent groups, is invariant under a common constant
$g\in G$. Indeed the curl covariance is diagonal in the adjoint
colours and the odd covariance is diagonal in the real colours
of $K$. So the linear term $L$ of the translated mean satisfies
\[
 L(f,\psi)=L(\operatorname{Ad}(g)f,R(g)\psi).
\]
Integrate in $g$. Each average on the right is the orthogonal
projection onto the fixed vectors, hence zero in both cases.
This kills both first variations, also on the subspace of closed
curls. Through second order use
the likelihood of Lemma~\ref{mk:read} on the curl boxes and
\eqref{mk:bin} on the spinors. Taylor's formula with integral
remainder bounds the nonconstant part by
\[
 C(1+H)^C(r^{-2}x+r^{-3/2})^2 .
\]
The shifted moments along the segment are bounded as at its end.
Since $X\ge(1+x)^{\mathsf d+2}$ this proves the first assertion.

Now take one good place. Taylor expand in the curl mean through
$\lfloor d/2\rfloor$ and in surviving spinors through
$\lfloor 2d/3\rfloor$. Keep only the spinor orders of the indicated
parity. For each of those orders $l$ use the curl expansion only
through $q=\lfloor(d-3l/2)/2\rfloor$. The next curl term has cost
at most
\[
 C(1+H)^C r^{-3l/2-2(q+1)}(1+x)^{q+1}.
\]
The remaining spinor orders sum geometrically by \eqref{mk:bin},
starting at the first order of the required parity above the cap.
All the omitted weights are at least $d+1$, since each weight of
that parity differs from $d$ by an integer. Insert \eqref{mk:taylor}
in every retained slot through degree $\lceil d\rceil+1$ and again
drop weights above $d$. Each slot is evaluated on an exact polynomial
curl or spinor. Its coefficient costs a polynomial in $H$ by the
shift estimate. All errors just described are bounded by
$C(1+H)^C r^{-d-1} X$. The tensor of coefficients is invariant by
simultaneous colour rotations. Translation is equivariant
when both arguments rotate. Wick expectation and the projection
onto polynomial solutions commute with $G$. At each weight Haar averaging the coordinate
monomials spans the invariant space, since the averaging operator
fixes every invariant. Choose a basis from this span. Resolution
in it costs a bounded amount by finite dimension. In particular
one retains mixed curvature and spinor terms and all cubic
invariants allowed by weight and parity. The powers of $1+H$
fit $r^\delta$.

Here is the realization of the output polynomials. Evaluate the
linear functionals $J_\alpha$ of \eqref{mk:taylor} on the scaled
face logarithms and spinors transported to the output centre on
coordinate paths, by $\operatorname{Ad}$ and $R$ respectively.
Use the seam signs on spinors. Truncate both kinds of rows at
$\lfloor\min(L_j/4,n_j/32)\rfloor$. Use a fixed
colour-equivariant extension of each row on curls, obtained by
averaging the extension of Lemma~\ref{mk:jets}. For $W_P$ use $P$
of these variables ordered by the \emph{full} free covariance on
the lift. This means apply the inverse of Wick expectation with
translation, a finite exponential of minus the contraction operator
on polynomials. Use the covariances of the linear functionals of the free
fields with the same cutoff. They contract like species with
their own invariant metrics. Thus Wick ordering preserves
invariance even when a tensor couples both species. Every contraction
is bounded uniformly by Lemma~\ref{mk:flat} and the row bounds.
Rewriting an ordinary product in this basis adds terms of lower
weight with bounded coefficients, hence preserves the coefficient
bounds. Cutoff errors on the bounded data in question tend to zero
as both floors tend to infinity. A term of weight $w'$ in the
ordinary polynomial has at most $w'/2$ curls. Its size is at most
$C(1+x)^{w'/2}$, and either core test outside radius $R$ costs
at most this bound times $Ce^{-cR}$, since the path to a site
stays in its coordinate box. This proves the claimed norm bound.

For the row matrix, first remove the finite cuts and take the
linearized links. The expected shifted ordered polynomial is just
$P(J_\alpha(v))$. On polynomial backgrounds the construction of
\eqref{mk:taylor} is exact through its degree bound since the Newton
polynomial equals the mean and the correction to the equations
is zero. Thus the row matrix is the identity plus a strictly
weight-raising matrix with bounded entries by the leading term
and bounds of Lemma~\ref{mk:jets}. Its inverse is a finite
geometric sum. At fixed $r$ the actual rows differ by $o(1)$,
uniformly in $h$. To see this, first truncate the exponential rows
at a fixed large radius, with the polynomial moment and derivative
bounds of Lemma~\ref{mk:read}. On that box the parallel transports
converge to the identity and the scaled logarithms to the additive
curls in every fixed Gaussian moment. The likelihood bound works
also for every coefficient through the cap. This proves the uniform
inverse bound after increasing the floors.
\end{proof}

\paragraph{Completion of \textup{(vi)} and \textup{(vii)}.}
If $x\ge r^{3/2}$, the quotient of \eqref{mk:growth} by $X$ is at
most $C r^{-3(\mathsf d+2)/2}$, by using a single place attaining
the maximum and bounding the other ratios by one. This pays for
subtraction of the scalar as well. At one place a listed term of
weight $k$ divided by $X$ costs at most
\[
 C r^{-k+\delta}(1+x)^{k/2-g}
 \le C r^{-3g/2-k/4+\delta}.
\]
Thus the two conclusions of Lemma~\ref{mk:small} in size hold
on the whole quiet domain. For the remainder in \eqref{mk:stencils}
use \eqref{mk:spare} and the exponential tests on $W_P$ beyond
$\rho(x)$, increasing $A_0$ initially. Inside that radius twice the
size suffices. The rough and long parts are unchanged by the
subtractions, and their costs are smaller than $r^{-\mathsf d-2}$
by Lemma~\ref{mk:book} and the choice of floors. This proves
\textup{(vi)} and gives a remainder of norm $Cr^{-d-1+\delta}$.

Write $W$ for the column map of the $W_P$ and take
$\mathsf S_j=W(c_jW)^{-1}$. At an initial place one can use
fixed finite stencils dual to the polynomial backgrounds. Indeed
restriction to a box with at least $k+1$ sites on each axis is
injective on polynomials of degree at most $k$, by interpolation
one variable at a time. Invert on the image in each colour and
extend by zero on its orthogonal complement. Use the same
transported and ordered polynomials. The
correction by the actual row matrix is again bounded by the
fixed-box argument. Use a separate section for each entering
residue and cap. By Lemma~\ref{mk:read} and the inverse bound,
$\|c_j\|+\|\mathsf S_j\|\le C(1+\log r)^C$. Applying
$1-\mathsf S_j c_j$ to the expansion kills all listed terms.
The remaining cost is at most $r^{-d-1+\eps}$ for large $r$.
Together with \eqref{mk:prop} this proves both lines of
\eqref{e:fl-row}. The uniform errors can be taken as the suprema
of the errors above the two floors, tending to zero in their
joint limit. The section need not be carried from one level to
the next.

\subsection{Reading the coefficient at the trivial field}\label{mk:constant}

\begin{lemma}\label{mk:flatread}
Let $d=3$. Let $\mathbf G$ be even at a single place centred
in its cells for $k\ge0$ admissible packets of ratio $r$.
Put $R_*=r^k$, $i=j+ks$, and let $G'$ be the multiplier of
$\mathcal T^k\mathbf G$. Write $[\,\cdot\,]_2$ for the quadratic
part on constant spinors in the frame of the place, with zero
curl and zero sources. Use a nearest lift about the place for
each site, undoing the seam signs there. Fix either choice at
a tie. Then
\[
 \left|[G'(1,\lambda)]_2-
 [\mathsf c_i(\mathcal T^k\mathbf G)]_2\right|
 \le (C R_*^{-4+\eps}+\tau_{j,k})\|\mathbf G\|.
\]
Use the sum of absolute coefficients in a fixed spin basis
and a real orthonormal colour basis. The constant $C$ is
independent of $k,r$, and $\tau_{j,k}\to0$ as $b_i,n_i\to\infty$
at fixed $k,r$.
\end{lemma}
\begin{proof}
For $k=0$ both coefficients are bounded by $C$ on the unit ball.
For the row this follows from \eqref{mk:bin} with $l=2$ on constant
spinors, using only the growth moments and no curl derivatives.
Let $k\ge1$. First take one packet of ratio $R_*$. An even row through weight
three consists of a constant and an element of
\[
 \left(\bigwedge\nolimits^2\bigl((\C^4\otimes(K\otimes\C))^*\bigr)\right)^G .
\]
Indeed a single curl or its first derivative, including a
constant link source, has no invariant component. Two curls
already cost four. Two odd letters leave no weight for a
derivative or a source. For a spin pair $a,b$ the colour
matrix $T_{ab}$ of a quadratic form satisfies
$R(g)^{\mathsf T}T_{ab}R(g)=T_{ab}$ and
$T_{ba}=-T_{ab}^{\mathsf T}$. These conditions are sufficient.
In particular a symmetric spin tensor can occur with a skew
colour tensor. The average over $(\sigma,B)$ in the density
does not project an inserted field onto its fixed part. A change
of variables carries the insertion to its transform. For
instance on a part of complex type take the central orthogonal
complex structure $J$, extended by zero on the other parts.
Its eigenvalues on the two conjugate types are $i,-i$.
Thus $BJB^{-1}=-J$ by Lemma~\ref{qk:L:chevalley}. For any
nonzero symmetric spin matrix $S$ the mark
$\lambda^{\mathsf T}(S\otimes J)\lambda$ at one site is
nonzero, since $S\otimes J$ is skew and nonzero. Its quadratic
row is the same polynomial, whereas averaging this mark over
$1,(\sigma,B)$ gives zero.

For each quadratic output stencil the value on constant spinors
at the trivial links and the row have the same quadratic part up
to $o_{R_*}(1)$ as the two floors tend to infinity at fixed
$R_*$. Indeed the stencils are
quadratic polynomials of the mean spinor rows with a scalar Wick
subtraction. In the chosen lift at trivial links these
transports are the identity on the truncated rows. On the full free
background the coefficient of two constant spinors also leaves
both legs uncontracted. The exponential tails and the convergence
of the transports in fixed moments, as in Lemma~\ref{mk:small},
give the assertion. The unit contributes zero to this comparison.
Taking a fixed quadratic coefficient after setting the spinors
constant is bounded by $C$ times the multiplier norm at the
trivial field, by summing the absolute coefficients before
identifying sites. For the row use Lemma~\ref{mk:read}. Therefore
the remainder costs at most $C R_*^{-4+\eps}$, using the expansion
with the smaller loss $\delta$. This proves the estimate for a
single packet.

For the $k$ packets use the same entering presentation. Its
cost at ratio $R_*$ is no larger, since the onset of the core tests increases
and the factor multiplying the rough norm decreases. At fixed
$k,r$ the higher floors for the longer packet are eventually
satisfied. The one long integral and the successive integrals
give identical multipliers at the trivial field. There are no
clusters there, and both integrals give the same density with
insertion divided by the same density with positive body. The rows computed with
the two presentations also agree up to $o_{r,k}(1)$ times the
initial norm, by \eqref{mk:prop} and composition of the polynomial
pullbacks. The accumulated error has this size by \textup{(vi)}
applied finitely many times. At smaller
floors use the finite bound from \textup{(vi)} and
Lemma~\ref{mk:read} for $\tau_{j,k}$. With $u_\pm$ the
coefficient vector of $\lambda_\pm^{\mathsf T}C\lambda_\pm$,
the projection coefficient of a vector $v$ is
$u_\pm^*v/(u_\pm^*u_\pm)$. This functional is bounded
in fixed dimension.
\end{proof}

\subsection{The free comparison at separated places}\label{mk:free}

We complete \textup{(xi)}. Take parity caps $d_i$ at the different
places. In \eqref{e:fl-free} use $d_i$ in the $i$th factor, including
in the row truncation. In particular one can use a common cap
$\mathsf d$ when the parities agree. Take $n\ge n_0(r)$ for a
constant in the estimate independent of $r$. On the bounded interval
of smaller $n$ allow $C_r$. The compact set of configurations is fixed. Choose
each lattice position within a bounded distance of $nv_i$.
All free fields in a polynomial at a single point are ordered
with respect to their full covariance. Thus $\Free$ contracts only
between distinct points.

\begin{proposition}\label{mk:separated}
With these conventions one has
\[
 \left|\mathsf L_j(\mathop{\star}_i\mathbf F_i)
       -\Free\left(\prod_i\widehat p_i(v_i)\right)\right|
 \le C n^{-1+\eps}
       \prod_i\left(|\widehat y_i|+n^{-d_i}\|\mathbf F_i\|\right),
 \qquad \widehat y_i=n^{-w}c_j(\mathbf F_i)
\]
for $b_j,n_j\ge B(n,r)$. Here $\widehat p_i$ is restriction of
$\widehat y_i$ to homogeneous solutions without sources.
This estimate uses only the free laws and the definition of the marks.
\end{proposition}
\begin{proof}
Normalize each nonzero mark to have norm one and put
$D=\sum_i d_i$. Throughout the proof a total error $O(n^{-D-2})$
is admissible, including for any single vertex in a bounded
multilinear expression. Indeed the product on the right before
multiplication by $n^{-1+\eps}$ is at least $n^{-D}$.
Use an integer $k_*>2D+10$ and boxes of radius $H=\lceil A\log n\rceil$
with $A$ sufficiently large for the cuts below. Take $n_0(r)$ so
that $H$ exceeds the lower bound of Lemma~\ref{mk:read} and the
boxes are disjoint, separated by $c n$. First discard the long
parts, increasing $B(n,r)$ so that their contributions even to
coefficients through degree $2k_*+4$ in individual letters are
$O(n^{-D-4})$. This uses $b^{-7}(1+L)^C\to0$ for each fixed
$C$. Cut to the boxes, with error $O(n^{-D-4})$ by the same
lemma, also in products by H\"older. These are cuts of the common
reading of the star. At fixed $n$ increase both floors until the
full reading uses a single box. Its tree restricts to the same
coordinate tree on any fixed inner box containing all the smaller
boxes, since it is rooted at the first place. In each disjoint
box pass to its own tree by a gauge transformation. The factors
are gauge invariant, so only the cut changes, at the same cost.
On the fixed inner box the scaled logarithms in these trees are a linear
function of the independent ones in the common tree, plus $O(b^{-1/2})$ in
$C^1$ on compact sets. The linear function is onto, since increments in
the disjoint boxes can be prescribed. So by the end of
Section~\ref{mk:rows} the joint law of the separate physical coordinates
converges in total variation to the Gaussian law of the separate additive
ones, and the rotations of the spinors tend to one. Increase $B(n,r)$ so
that this costs $O(n^{-D-4})$. Use $F_i$ for the cut readings in the
separate trees.

\paragraph{Expansion in the covariances between boxes.}
Use the independent tree coordinates of Lemma~\ref{mk:read}.
Write $C_i$ for the covariance on one such box and $B_{il}$
for the covariance between two distinct boxes, for the commuting
variables. For spinors write $S_i,S_{il}$. On whitening each
commuting box by $C_i^{-1/2}$ the off-diagonal matrix $B$ has norm
at most $C(1+H)^C n^{-4}$. Indeed each tree bond is a sum of
$O(1+H)$ curls. Use Lemma~\ref{mk:flat}\textup{(b)}, the inverse
bound of Lemma~\ref{mk:read} and the number of coordinates.
Likewise $\max|S_{il}|\le C n^{-3}$. Multiply all off-diagonal
blocks of both kinds by a complex parameter $z$.

On $|z|\le n^2$ the density relative to independent standard
commuting variables $\xi$ is
\[
  \det(1+zB)^{-1/2}
  \exp\{-\tfrac12\xi^{\mathsf T}[(1+zB)^{-1}-1]\xi\}.
\]
Use the branch at $z=0$. Its $L^2$ norm is bounded by
$\exp(C\,\dim(B)|z|\|B\|)\le C$, by bounding the logarithm of the
determinant by its series and integrating
$\exp(C|z|\|B\||\xi|^2)$. For the odd variables use the Gram
factorization in Lemma~\ref{mk:flat} for the block diagonal part.
The off-diagonal part has operator norm at most
$C(1+H)^4/n$ on this disc. Indeed each box has at most
$4\dim K\,(2H+1)^4$ odd indices and $|z|\le n^2$. Its polar factorization adds at most
this number to the squared vector bounds. Thus the same absolute
estimate for the Pfaffians holds within the margin of $\kappa$.
By the bounded growth moments, summing the exterior coefficients
and applying the inequality of Cauchy and Schwarz gives a bounded analytic expectation on
the disc. Its Taylor tail at one beyond $k_*$ costs at most
$C n^{-2k_*-2}$ by Cauchy's inequality. This argument sums first over
the internal odd contractions. Counting those pairings in absolute
value one at a time would not give this uniform bound.

For each vertex put
\[
 A_i(v,\psi)=\E_{C_i,S_i} F_i(f+v,\lambda+\psi).
\]
For a pair of different vertices let $\mathcal D_{il}$ contract
one derivative at each end with the corresponding unwhitened
cross covariance. In real colour bases a curl end pairs with a curl end of the
same algebra colour, and a spinor end with a spinor end of the
same matter colour. Distinct species have no cross covariance.
A tensor at a vertex can couple these indices arbitrarily.
Order the two left odd derivatives so that
$\mathcal D_{il}(\psi_{i,a}\psi_{l,b})=(S_{il})_{ab}$ for $i<l$.
The term at order $p\le k_*$ is
\begin{equation}\label{mk:cross}
 \left.\frac1{p!}\left(\sum_{i<l}\mathcal D_{il}\right)^p
                 \prod_i A_i\right|_{0}.
\end{equation}
For commuting variables this follows by differentiating the
Gaussian density. In Fourier variables one covariance derivative
multiplies it by $-\xi_i^{\mathsf T} B_{il}\xi_l$, the multiplier
of the two shift derivatives. Gaussian tails justify integration
against the cut readings. For odd variables expand Wick's rule,
selecting the $p$ cross pairs in all orders. Since pair derivatives
are even, the orders give the factorial in \eqref{mk:cross},
also for mixed pairs. Every fixed shift derivative in tree
coordinates has a bound $C(1+H)^C$ by Lemma~\ref{mk:read}.

\paragraph{Projection of both ends of a covariance.}
We give details since restricting to solutions independently at
all the vertices is essential when some of the rows vanish.
Write a cross covariance first in curls or spinors, with internal
offsets $u,v$ from the two centres. Denote the species weight by
$a=2$ or $3/2$. Its mixed differences of orders $l,l'$ in boxes
of radius $cn/4$ are bounded by $C_{l,l'} n^{-2a-l-l'}$.
This follows from Lemma~\ref{mk:flat}\textup{(b)}, since each
difference on the second end is a translated difference on the first.

At each end the homogeneous lattice equations hold locally. For
spinors multiplication by $D_j^0$ gives the contact matrix, zero
there, with the transpose identity for the second end. For a curl
use the potential-to-curl covariance $H_j^+d_{\rm lat}^*$.
Application of $H_j$ gives $d_{\rm lat}^*$, since its range
is orthogonal to gradients in Fourier space off zero. This is
supported at the other end. Closure is exact. The potential may be
changed to the tree gauge about either end because the two potentials
with the same curl differ by a gradient on the lift, by path
summation.

At each end take the Newton polynomial through degree $k_*$ and
project onto the \emph{zero-source} polynomial solutions by
the descending corrections of Lemma~\ref{mk:jets}. Denote this
linear operation by $\Pi$. For a covariance $B(u,v)$ of either
species the result is
\begin{equation}\label{mk:pair}
 B(u,v)=\sum_{\alpha,\beta} e_\alpha^j(u)
               B_{\alpha\beta}e_\beta^j(v)^{\mathsf T}
         + O((1+H)^C n^{-2a-k_*-1}),
 \quad |u|,|v|\le H,
\end{equation}
where
\begin{equation}\label{mk:leading}
 B_{\alpha\beta}
 = n^{-w_\alpha-w_\beta}
   \left(B^{\Free}_{\alpha\beta}(v_i-v_l)+O(n^{-1})\right).
\end{equation}
In \eqref{mk:leading} the $v_i$ are the prescribed points.
To verify \eqref{mk:pair}, at the first end the Newton error
on the larger box is bounded by
$C(1+|u|)^{k_*+1}n^{-2a-k_*-1}$, also after any fixed $l'$ differences
at the other end with a further $n^{-l'}$. In the equations,
convolution against the exponential rows costs a constant on a
fixed interpolation box, since outside $cn/4$ even the polynomial
extension of the covariance costs a polynomial times $e^{-c'n}$.
Thus the descending correction costs $O(n^{-2a-k_*-1})$ coefficientwise.
The same argument at the other end applies before projecting the
first end. Use
$1-\Pi_1\Pi_2=(1-\Pi_1)+\Pi_1(1-\Pi_2)$ and the polynomial bound
for evaluation of $\Pi_1$ at $u$. This proves the error bound.
The coefficients at degree $l$ of $\Pi$ use differences of orders
at least $l$. The order $l$ map on homogeneous solutions is precisely
the chosen coordinate map, with the factorials of the Taylor
polynomial. The continuum derivatives in
Lemma~\ref{mk:flat}\textup{(b)} solve the continuum equations
off the diagonal, since the fundamental solutions invert the
symbols modulo gradients. Hence the leading double coefficient
is their coordinate covariance $B^{\Free}_{\alpha\beta}$.
Higher differences and the rounding of the centres cost one more
inverse power of $n$. This proves \eqref{mk:leading}. Conversion
back to independent tree coordinates for \eqref{mk:cross} costs
only powers of $1+H$.

\paragraph{Collecting the ends at one vertex.}
Insert \eqref{mk:pair} in \eqref{mk:cross}. The error even after
summing indices is $O((1+H)^C n^{-k_*-1})$, since the number of
derivatives is bounded and the number of coordinates is polynomial
in $H$. Use the full coefficients $B_{\alpha\beta}$ until the
ends at each vertex have been collected. If their weights at
$i$ sum to $s_i$, the derivative of $A_i$ in these directions is
the corresponding coefficient on polynomial solutions, with
the Taylor multiplicities. For $s_i\le d_i$, multiplication by
$n^{-s_i}$ therefore gives a bound $C|\widehat y_i|$ up to the
cut error. If $s_i>d_i$ the coefficient is bounded by
$C(1+H)^C$. The parity of the number of odd ends is the parity
of the insertion, so $s_i\ge d_i+1$. Its scaled contribution is
bounded by $C(1+H)^C n^{-1}n^{-d_i}$. Vertices with no ends
give the internal means. This argument applies simultaneously
to all vertices, including those with rows in $\mathsf I_{d_i}$.

When no cap is exceeded, replacing the scaled edge coefficients
in \eqref{mk:leading} by their leading terms costs at most
$C n^{-1}$ times the stated product, by telescoping the fixed
number of edges. The terms left are precisely the Wick expectation
of the restricted rows. Every pairing in it is present since its
number of edges is less than $k_*$. In all other terms at least
one vertex pays $n^{-1}$ and all powers of $1+H$ together fit
$C n^\eps$. The absolute cutoff and Taylor errors fit the same
bound. This proves the proposition.
\end{proof}

\paragraph{The lower bound on $n$.}
When $\mathsf r_0$ increases with $r$, a uniform constant down to
$n=1$ would be false. Place two copies of $F-\E F$ from
Proposition~\ref{mk:counter} at $0$ and $ne_1$, both reading the
site $0$. Take $n=\lfloor\mathsf r_0/2\rfloor$ and let $r$ grow.
These are now \emph{core} readings of bounded norm. At cap three
the constant coordinates vanish, and the coefficients of the pairs
of constant spinors are bounded independently of $n$, since a
constant spinor takes the same value at both sites. The scaled
rows are $O(n^{-3})$. Yet the free product is $-(\E F)^2$, by
nilpotence. Thus uniformity requires a separation threshold in
these norms. At fixed $r$ the bounded interval follows with $C_r$
by Lemma~\ref{mk:read} and bounded continuum contractions on the
compact set of distinct configurations.

Proposition~\ref{mk:separated}, Lemma~\ref{mk:read} and
\eqref{mk:law} give all three free comparisons. Together with
Lemmas~\ref{mk:book}, \ref{mk:local}, \ref{mk:period},
\ref{mk:small} and~\ref{mk:flatread} and the row calculation
following Lemma~\ref{mk:lim}, this proves Theorem~\ref{mk:imp}.

\subsection{The all-field expansion at level zero}\label{mk:bare}

\begin{proposition}\label{mk:initial}
At level zero the assertion \textup{(v)} with the auxiliary filling
of Section~\ref{mk:sec} and the empty-group bounds of
Lemma~\ref{mk:cut} hold for the Wilson link weight of
Section~\ref{S:lattice} and the overlap operator on $K$. The estimate holds
at every fixed finite leg radius. The face thresholds and the
inverse mesh sizes are sufficiently small in terms of $G,K,\pi$.
\end{proposition}
\begin{proof}
Put $V=Y^\natural$, fixing the auxiliary draws. A block is included
in the rough set whenever its fixed enlargement contains a face
above $v_{\rm a}$, with the enlargement covering the ranges of both
fillings. Take clusters at the separation of the cover, so distinct
clusters are farther apart than $2L$. For a cluster $Z$ restore
from $V$ the edited links with initial point in $Z$, obtaining
$Y^Z$. Let
\[
 m_0(Y)=e^{-\beta W(Y)/2},\qquad
 g_Z=m_0(Y^Z)/m_0(V).
\]
No square meets two edits assigned to different clusters. Therefore
$m_0(V)\prod_Zg_Z=m_0(Y)$. Each ratio reads only the neighbourhood
of its own edits. The positive price bound follows already for
$m_0$ alone. Indeed use Theorem~\ref{ind:main}(X) at level zero
for Wilson's weight. At a fixed face given the links outside a cube
of radius $R$ it gives the $L^p$ bound
$C(R^{-2}+\sqrt{p/\beta})$, uniformly in that exterior. Choose
$R$ large and then $\delta>0$ small so that at
$p=\lfloor\delta\beta\rfloor$ this is below $v_{\rm a}/2$.
Markov's inequality gives $2^{-p}$. In a set of prescribed places
choose a fraction $c_R$ with disjoint enlarged cubes, by successively
removing the bounded neighbourhood of each place chosen. Each
selected test has only a fixed number of possible witnessing faces.
Condition successively outside the cubes, absorbing this fixed
number in $2^{-p/2}$. The side floor allows these cubes. This proves
the asserted bound for both thresholds.

Write $U=\Phi_{\omega}Y$ for the original filling. At quiet $V$ the
original filling is idle. At fixed draws the remaining ratio of
the two densities after extracting the scalar prices is
\begin{equation}\label{mk:bareexp}
 \exp\{-\tfrac12\lambda^{\mathsf T} C
                   (D(U)-D(V))\lambda\}.
\end{equation}
We need summable terms with their full reads. A diameter estimate
on an entry by itself would allow a large ball of reads. Instead
use $A,h$ of \eqref{IX:series}. Choose a fixed integer $k$ such that
\[
 4\dim K\,(1+4k)^4(99/100)^k<1/4 .
\]
Indeed $h^k$ has range $2k$, and \eqref{IX:gap} bounds every
matrix entry on the lift by $(99/100)^k$. There are at most $(1+4k)^4$
possible sites with $4\dim K$ indices each. Thus absolute row and column sums, with the supremum inside,
are below $1/4$ for this grouped matrix. In $A h^{lk+t}$,
$0\le t<k$, keep $A h^t$ and use $l$ copies of $h^k$. The first
factor has bounded such sums depending only on $k,G,K,\pi$. Keep the
intermediate sites. Contract whole spin and colour fibres
there so that every labelled product is covariant. For bounds
sum absolute entries. Each factor reads a fixed ball about one
endpoint, enlarged by a fixed filling range. Use lifted endpoints
and the seam signs before summing back to the torus.

For a sublist $J$ of clusters let $Y^J$ restore exactly their
edits in $V$. At common original draws take each labelled product
$P(J)$ at $\Phi_\omega Y^J$. Its reads lie along a walk of
length at most $C_k(1+l)$. Write
\[
 P(J)-P(\varnothing)=
 \sum_{\varnothing\ne D\subseteq J}
 \sum_{E\subseteq D}(-1)^{|D|-|E|}P(E).
\]
A nonzero inner sum reads a restoration from each cluster in $D$.
Indeed terms with and without any unread restoration cancel.
Use the full possible reads, including the decisions of the
original filling. Root at the first factor whose read ball
meets a block of a cluster in $D$. Break ties in a fixed order.
Its base is within fixed distance of that block. Thus for a
prescribed tag the rooting and possible intersections depend
only on geometry, even with the supremum inside the support sum.
Only clusters of the prescribed tag need be counted.
The whole walk can meet at most $1+C_k(1+l)/L$ clusters
since they are separated by $2L$. At each specified base the
two one-sided matrix sums thus bound all the bilinears with
$l$ full factors by
\[
 C_k\kappa^2(l+1)4^{-l}3^{1+C_k(1+l)/L}.
\]
Here $l+1$ counts the possible root factors. Each cluster can
be outside $D$, in $D\setminus E$ or in $E$. This gives the
factor with base three. Keep the walk as a witness.

Here is the conversion to block length. Use as base block
the intersected block of the root cluster. If the walk and fixed
margins fit in its collar use just that block.
Otherwise $1+l\ge c_kL$ for large $L$. Divide the walk into
pieces of length at most $L/4$. Each meets a bounded number of
blocks, since the blocks have sides at least $L$ or fill a short
axis. Record a connected set of these blocks through the base.
Its length in sites is at most $C_k'(1+l)$, including a lifted
witness when necessary. A local term that wraps in a short direction
can be kept in the collar on that whole axis. For a sufficiently
small fixed $u>0$ the preceding geometric series still converges
with weight $e^{2u t}$ on the added block lengths. The contribution
assigned to one rough block is at most $C_\kappa L^4$ in this
weighted sum.

Expand \eqref{mk:bareexp} for each restoration list $J$ using
these differences. A product occurs when the union of its
sublists is contained in $J$. Join occurrences sharing a cluster
and give each unused cluster of $J$ a separate empty occurrence.
Supply $g_Z$ once per cluster. The resulting components have
disjoint tags. They may read common links. Since the original
filling is idle on $V$, a draw in $P(E)$ is used only within
the fixed filling range of a restoration in $E$. All restorations
within that distance of one draw belong to the same cluster.
Thus the components use disjoint sets of original draws
and can be averaged separately. Interleaving the components cancels the multinomial
part of the exponential factorial. This is the partition formula
for every $J$. Its logarithm in the square-zero cluster letters
of \eqref{ct:log} selects one component.

For a component with $n$ rough blocks, joins inside the clusters
and all cluster tests cost at most $CLn$ in tree length. Every
other connection lies on a retained walk. Hence the sum of
absolute majorants for one prescribed tag with weight $e^{u t}$
is at most
\[
 \prod_Z g_Z\,
    \exp\{C u L n+C_\kappa L^4 n\}.
\]
Indeed dropping the connectivity restriction gives the exponential
of the sum at the prescribed bases. This is the required bound,
also with $\Theta_\beta^{n/2}$ in place of $\Theta_\beta^n$.
All factor choices use the actual lifted walks. Hence equal
embedded terms are identical, and a failure of identification
retains the walk or the cluster test that caused it. This proves
the level-zero assertion.
\end{proof}

\section{Cutting a packet at prescribed regions}\label{ct:section}

We prove Lemma~\ref{mk:cut} from the unmarked flow estimates
of Theorem~\ref{fw:main}, with the cover convention below. For links use the free minimum and pin of Lemma~\ref{ind:free},
the tree coordinates of Section~\ref{sec:indF} and the box, exchange
and price estimates of Theorem~\ref{ind:main}.
Lemma~\ref{ct:input} gives the estimates for the odd integral.
Exchange costs the size of the band.

We use the admissible grids of Section~\ref{fw:list}, with
the thresholds of its positive estimates chosen also at the
smaller comparison threshold of Section~\ref{mk:sec}.
Use the metric of Section~\ref{ss:lattice} and the matter
of Section~\ref{qk:S:matter}. The two positive quantities used
below are the comparison density on links and the coefficient
without legs of the density at a regular field. Both are positive
for every choice of the seam signs.
All statements are uniform in the starting grid, level, periods and
signs, in all positions and in the allowed exterior. Use the transports
of Section~\ref{fw:rule} and the auxiliary filling of Section~\ref{mk:sec}.
We condition on a draw of the auxiliary filling at the output.
Independent draws at the input are integrated once for the entire
word. We use $m_i$ for a positive link density in this section.

In \eqref{fw:core} the numerical bounds apply also to kernels
of infinite range. For example at momentum $(t,\pi,0,0)$ the
coefficient of $i\gamma_1$ in the free overlap symbol is
$\sin t/\sqrt{5-4\cos t}$ by Section~\ref{S:lattice}.
It cannot be a Laurent polynomial in $e^{it}$. Its square
has a pole at $e^{it}=2$. Even equality on a periodic grid
of size greater than $4d+4$ for a polynomial of range $d$
would imply the squared identity, by clearing the denominator
and counting roots. Thus compactness in \eqref{fw:reg} must
apply to the combined core.

\subsection{A cover determined by the density}\label{ct:cover}

Use the compatibility convention of Section~\ref{mk:sec}.
Only a common cluster forbids a product. Keep the support, reads,
and costs of every member, also when two supports intersect.
A member has a nonempty tag, the exact sublist of clusters for
which it is used. One sums over partitions of the list by these
tags, with one choice of a supported term for each part. In
particular a replacement occupies a tag, including when the old
coefficient on that support was zero. All conflicts of integration
variables must be resolved \emph{before} making this expansion.

Let $V=Y^\natural$. Assign each link changed in making $V$ to the
cluster of its initial vertex, using the enlargement of
Proposition~\ref{mk:initial}. Include in the support all
blocks used to recognize a tagged component, by testing up
to $2L$ from it with the fixed filling margin. This adds
at most $C|Z|$ blocks for a tag consisting of one cluster $Z$.
An incidental read of another cluster requires no test of its
membership in the tag. For $A\subset\mathcal Z(Y)$, restore
exactly the links of $A$ in $V$, giving $Y^A$. This definition
uses the list at $Y$ throughout. Put $\sigma_A=\prod_{Z\in A}\sigma_Z$
with commuting letters of square zero. Write $I(W;\tau)$ for the
unnormalized integral at $W$ with the input letters of
Lemma~\ref{mk:cut}. Each odd letter anticommutes with the generators
and the other odd letters. In coefficients move letters to the left
in a fixed order. Define
\begin{equation}\label{ct:log}
 {\cal L}=\log\left\{P_j(V)^{-1}
             \sum_{A\subset\mathcal Z(Y)}\sigma_A I(Y^A;\tau)\right\}.
\end{equation}
Spinor arguments are suppressed. The body of $P_j(V)$ is positive
by \eqref{fw:reg}. In taking the log the terms with
no letter have already reduced to one. For a regular multiplier
take the coefficient with no $\sigma$, using the given quiet argument
in place of $V$, without any repair at the output.

\begin{lemma}\label{ct:canonical}
The coefficients of \eqref{ct:log} with nonempty cluster tag are
cover members. At $\tau=0$ their sums over supports are independent
of the input level and subdivision of the packet. The remaining
coefficients give the partition identity of \eqref{e:fl-join}
with the compatibility just defined. A scalar letter occurs only
in its own singleton multiplier.
\end{lemma}
\begin{proof}
Exponentiate and take the coefficient of $\sigma_{\mathcal Z(Y)}$.
In degree $k$ the $k!$ orders of the nonempty parts of a partition
cancel the exponential factorial since each decoration is even.
Taking a coefficient in the input letters now gives the star with
distinct replacements and the stated signs. This argument works in
the algebra of measures on labelled slots, using separate copies for
different factors and linear extension from rectangles. At zero
input letters $I(Y^A;0)=P_j(Y^A)$ by \eqref{e:step}. Only the
sum belonging to each tag can enter a subsequent product. For example in the presence of specified replacements,
delete their tags from the list. The remaining coefficient
is the sum over partitions of the remaining list of products
of the unmarked sums. This calculation is pointwise at the
same links and in the same algebra of generators, including
when two supports meet. Thus one can fix any one bounded
presentation of the unmarked sums at each level. Multiplication of every $I$ by $1+\tau_i k$ adds just
$\tau_i k$ to the log.
\end{proof}

At level zero the coefficient for a tag is given by the
subset differences of Proposition~\ref{mk:initial}. Indeed
a factor $P$ uses a cluster $Z$ through the difference between
its values with and without the edits of $Z$. These commuting
differences applied on a sublist and evaluated at $V$ are
exactly the inner sums there. For the blocks of
Section~\ref{fw:rule} assign an edit to the unique cluster
within the filling range. Enlarge the possible read balls by
this range. Distinct clusters then have separation at least
$L_j$ before enlargement. This only changes the constant in
the count of clusters met by a walk.

For the last assertion at the level of presentations one can first
subtract the scalar at trivial links and zero generators from each
ordinary array, and add it back in the singleton. This is a bounded
operation with or without growth. For joint arrays use the commuting
projections in the separate slots and multiply out. It preserves
the original labels of nonconstant terms. For a long term put the
scalar on its original label, or in the core with the old weight
retained in the estimate.

\paragraph{Colour transformations.}
Write $\Sigma(Y,\lambda)=(\sigma Y,B\lambda)$.
For the auxiliary filling use the rule of Section~\ref{S:lattice}
with its local coin, so that the corresponding transformation
of the draws carries $V$ into $\sigma V$. Tests are unchanged
and restoration commutes with $\Sigma$. The comparison prices are
unchanged by the same change of variables in the free columns.
In the integral defining $I$ change every intermediate field by
$\Sigma$. The Jacobian on the links is one by Haar invariance and
that on the odd generators is one since $(\det B)^4=1$.
The kernels are invariant by Lemma~\ref{qk:L:exact}. Thus
transforming the arguments of \eqref{ct:log} transforms all the
input arrays together, including replacements, by composition
with $\Sigma$. Taking coefficients gives the same identity for the
sums at each tag. It starts at level zero by
Proposition~\ref{mk:initial}. The argument also works for
$(Y,M\lambda)$ with $M\in\mathsf C$. For a mark transforming
under these symmetries its coefficients transform with it.
Only for invariant inputs can one infer invariance by this argument.
In particular Lemma~\ref{qk:L:colour} applies to the invariant
density pair at one. The general marked pair is the one in
Lemma~\ref{mk:flatread}.

\subsection{Local prices from positive ratios}\label{ct:prices}

Here are the scalar properties used in this subsection. Write
$\Pi_W$ for the positive history law at top $W$ with density of
the top equal to $m_j(W)$. Assume the following two bounds.
\begin{enumerate}[nosep]
\item A specified face above $v_{\rm a}$ costs $e^{-c b}$ conditional
on the links off a fixed cube about it, for every exterior.
\item Across a free band of width at least $L/16$ with common
quiet completion, changing the exterior changes the ratio of
two positive masses for inner data by at most
$\exp(\pm b^{-10}k)$, for a band about $k$ blocks of thickness
at most $2L$. The notation means that the logarithm of the
change lies in the indicated interval. Keep free columns over the change and band. Allow prescribed
or absent exterior columns, partial exterior integrations,
two ambient grids and a common nonnegative exterior weight. An empty exterior has cost zero.
\end{enumerate}
Bands here and below can contain whole short axes. A fixed loss
of sites at their ends is allowed. For example a bound
$Cb(1+L)^4k e^{-cL}$ for this logarithm suffices by increasing
$C_L$. The comparison for an exterior weight follows by multiplying
the ratio inequalities at fixed exterior by the weighted
denominator and integrating, as in
Proposition \ref{ind:whole}.

Define $g_Z$ by the ratio for restoring the edits of $Z$ in $V$
in the positive system restricted to its $L/2$ neighbourhood.
Take the system with absent exterior and omit all factors
reading an absent link. Use the same system in both integrals.
It has a free band and reads only the top in this neighbourhood.
Gauge invariance follows by the change of variables on the
free links. If there is no exterior use the full ratio. At level zero use the plaquette ratio.
For disjoint sublists $A,B$ one obtains
\begin{equation}\label{ct:price}
 e^{-\epsilon n}\le
 \frac{m_j(Y^{A\cup B})}{m_j(Y^B)\prod_{Z\in A}g_Z}
 \le e^{\epsilon n},\qquad
 n=\sum_{Z\in A}|Z|,\quad \epsilon=C b^{-10}.
\end{equation}
Restore one cluster at a time. Its band agrees with $V$ and
contains no other restoration. In particular the prices are common
on embedded reads. Here $|Z|$ counts blocks.

\begin{lemma}\label{ct:normalized}
Under the two scalar properties just stated, these prices give
Lemma~\ref{mk:cut}\textup{(a)}.
\end{lemma}
\begin{proof}
Work at fixed auxiliary draw and write
$w(Y)=m_j(V)\prod_Zg_Z(Y)/m_j(Y)$. A global use of
\eqref{ct:price} to compare normalized probabilities would cost
the number of rough blocks in the entire volume.

Instead join the rough blocks for this proof alone at distance
$20L$. On the prescribed event take the union $D$ of the resulting
components meeting the prescribed places, including their witnessing
blocks. For the fixed local margins use all blocks within the
margin of the witnesses. Each component has a prescribed root
within a bounded number of blocks. Write $d=|D|$.
Change the field arbitrarily in a union of fixed radius cubes
centred at witnesses in $D$, obtaining $\widetilde Y$.
The old and new lists outside the $4L$ neighbourhood of $D$
and their price reads are unchanged. Every new rough block
created by the change is within a fixed distance of $D$.
Thus all affected clusters together have at most $Cd$ blocks
in either field. Restore the common exterior clusters first
in each field. The resulting fields, say $V_1,V_2$, differ
only in the changed cubes with fixed filling margins. To compare
the common factor $m_j(V)\prod_{\rm ext}g_Z/m_j(V_1)$ with its
counterpart for $\widetilde Y$, use the band comparison once
around $D$, with the two choices of the inside and with the
exterior restored or repaired. The band is unchanged and has a
quiet completion. Apply \eqref{ct:price} to the remaining clusters.
Consequently
\begin{equation}\label{ct:resample}
 w(Y)\le e^{C\epsilon d} w(\widetilde Y).
\end{equation}
This argument also applies when there are no exterior clusters.

Choose one witnessing face per block of $D$ and one for each
prescribed place. Bounded multiplicities and greedy deletion
leave at least $c(d+|A|)$ witnesses with mutually disjoint,
nonincident price cubes. Here $A$ is a set of distinct sites.
At prescribed places one can use the larger threshold $v_0$.
For a fixed choice, condition in $m_j$ off these cubes.
Successive conditioning gives a bound
$e^{-c' b(d+|A|)}$ for their simultaneous occurrence.
By \eqref{ct:resample} the supremum of $w$ on the specified event
in this fibre is bounded by $e^{C\epsilon d}$ times its conditional
mean over the whole fibre. This proves the corresponding integral
bound against $w\,m_j$ with its own denominator.

For fixed $d$ the unions cost at most $C^{d+|A|}$. To see this,
choose a subset of prescribed roots, distribute the $d$ vertices
among them and walk each spanning tree twice in a graph of bounded
degree. The choices of witnesses cost at most
$(C L^4)^d C^{|A|}$ and the thinning can be deterministic.
Summation proves the bound, including after averaging the draw.
Finiteness and strict positivity follow from \eqref{ct:price}
on the finite grid and the corresponding properties of $m_j$.
\end{proof}

\subsection{Centres and Gaussian coordinates on the lift}\label{ct:classical}

We detail the estimates on the classical section used below.
Use the classical part of Theorem \ref{ind:run}, subtracting
its value at one. At each step use the cell trees already fixed.
The statements about copies and derivatives in this subsection
refer to the unrepaired descending fields, including the intermediate
fields. We work on fields $V$ with $K(V)<\rho$ with slack for completions.

\begin{lemma}\label{ct:class}
Write $a$ for a site of the bottom grid and $\pi a$ for its ancestor.
For $r=3^s$ and any sufficiently small fixed $\mu>0$, the successive
minima give
\begin{equation}\label{ct:size}
 \sup_f e^{-\mu d(a,f)}|1-X^*_{h,f}|
 \le C r^{-3/2}\sup_p e^{-\mu d(\pi a,p)}|1-V_p|.
\end{equation}
The same composition differentiated and followed by a bottom
face, from infinitesimal link changes measured in sup norm,
has row bound $Cr^{-3/2}$ at a fixed exponential rate in top
units. For this last assertion use the derivative of the face
in a frame transported from the parent at each step, or take
the variation modulo a rotation of the face. In particular,
one may use these rows for the variation of the face chord.
All constants are uniform in the number of steps.
\end{lemma}

\begin{proof}
Here are details on the localization in this estimate. A local
equivariant function $F$ which vanishes at one, in a frame at
its anchor, has size at most
\begin{equation}\label{ct:frame}
 C\sup_p e^{-\mu d(x,p)}|1-V_p|=C d_x
\end{equation}
if its first derivative has exponential rows and its values
have exponential agreement on the lift. We use this for functions
that vanish on the identity field on the lift. The estimates
on finite periods follow by evaluating on larger periodic covers.
For the classical section this follows by induction.
The cost of a repeated field repeats per period, and uniqueness
of the critical point makes the descending section periodic.
Conversely its equation tested on periodic variations is the
equation on the smaller torus. The Hessian identity follows by
differentiation on periodic variations. This is also
Lemma~\ref{fw:centre}(c). The same rule for the square root
of the slot Hessian follows by polynomial approximation on
its spectral interval, since the Hessian commutes with the
period translations.

For \eqref{ct:frame} take a ball of radius
$H=\lceil A\log(1/d_x)\rceil$ for small $d_x>0$, with $A$
large for the agreement rate and $\mu A<1/8$. Commuting paths
puts all its links within $C(1+H)d_x e^{\mu H}$ of one.
Continue the framed links by one outside, and interpolate their
logarithms to zero. This stays in the larger chart. The
agreement error is $O(d_x^3)$, choosing $A$ large enough.
In the derivative rows use the individual bounds
$C(1+l)e^{\mu l}d_x$ at distance $l$. This proves the assertion.
For $d_x=0$ use arbitrarily large charts. The same argument with
two derivatives gives a remainder $C d_x^2$ after linearization.
The required rates follow from Lemma \ref{ind:chartS} and
Proposition \ref{ind:stat}. All uses of this argument may first
be made at a fixed number of descents. For uniform smallness
at a fixed length, one can choose the larger chart first and
then decrease the top threshold.

Apply the linearization to a bottom face for a fixed ratio $R$.
At one its derivative is the curl of the free mean, by
Lemma \ref{ind:free}. The preceding weighted coordinate-path
bound gives $C_\circ R^{-2}d_x$ with $C_\circ$ independent of
$R$. The constants for the remainder can depend on $R$.
Taking the maximum over faces with the bottom weight only
increases the coefficient by a bounded factor from rounding,
since $d(\pi a,\pi f)\le d(a,f)/R+C$. Choose a fixed large
$R=3^l$ so that the coefficient, including this factor, is
less than $R^{-3/2}/4$. Then choose $v_0$ small for the
remainder, including all intermediate images. These stay in
the larger chart by Lemma~\ref{fw:centre} and the finite
bounds at the remaining lengths. Iterate in groups of $l$
steps, using bounded constants for a last shorter group.
This proves \eqref{ct:size}. One fixed small exponent used
in the one-face bound suffices for all smaller exponents in
the weighted maximum. Indeed decreasing it on the right of
the one-face bound increases that bound.

We give the derivative detail to account for the rotations in
successive gauges. Take gauge variations with gauge parameter
zero at the anchor. At a site $x$ use the seminorm
\[
 \inf_{\omega(x)=0}\sup_e e^{-\mu d(x,e)}
     |v_e-\omega_{\rm in(e)}+\operatorname{Ad}(V_e)\omega_{\rm out(e)}| .
\]
For a variation in this seminorm the derivative of the section
in the same anchored seminorm at the descendant is bounded by
$C_\circ' R^{-2}+\varepsilon C_\mu$ times the seminorm at the
ancestor. Indeed apply Lemma~\ref{fw:centre}(b) to a representative
within an arbitrary error of the infimum, choosing the rate in
that lemma less than $12\mu$ and greater than $\mu$, then
multiply its rows by the bottom weight. The first term uses
$\sup_{d\ge0}(1+d)^2e^{-\mu d/2}<\infty$. One can first fix
the rate below the free and classical rates, then take $R$
large, and then decrease the curvature threshold. In Lemma~\ref{fw:centre}(b) take the gradient by paths from
the descendant anchor, as in the proof of
Lemma \ref{ind:chartS}(d). Its parameter vanishes there.
The parent gauge parameter lifts constantly to the cells, so
a gauge change vanishing at the parent anchor vanishes at its
descendant. Thus this choice iterates. A face based at the
anchor is unchanged even as a matrix. The derivative
of the chord is bounded by four times the local sup norm
on representatives, with a fixed rounding factor, since a
rotation preserves it. At a zero of the chord use the same
estimate for directional differences. Iteration gives the
claimed derivative estimate in the quotient. In \eqref{ct:frame}
and here the lifts of the derivative rows can equivalently
be tested on variations of finite support and then summed by
choosing their signs.
\end{proof}

\begin{lemma}\label{ct:hessian}
There is a real factor $M$ of the inverse Hessian in
Section~\ref{ct:jets} with exponential rows and columns bounded
by $Cr^{\mathfrak p}$, also for its inverse. The centre and factor have
the comparison \eqref{ct:station} and the local flat limits in
Lemma~\ref{ct:input}. For a bottom face chord its linear
variation under $M$ has squared row norm bounded by a constant
independent of $r$. The same bound applies to the linear variation
of the face product after subtraction of an infinitesimal
conjugation, and without subtraction at the anchor.
\end{lemma}
\begin{proof}
Expand the classical sum at its successive stationary points.
At step $i$ let $L_i(V)$ be the Hessian on the free slots in
left coordinates, and $P_i(V)$ the derivative of the minimum.
For perturbations $y_i$ write the slots at step $i$ as their
linear response to $y_{i+1}$ plus $L_i(V)^{-1/2}z_i$.
This triangular construction, with $y_j=0$, is $M$.
Indeed the mixed Hessian with the parent vanishes in the
difference coordinates by differentiating the stationary
equation. The remaining Hessian on the parent is that of
the next minimum. Induction gives the sum $\sum_i|z_i|^2$.
The one-step $L_i$ have a common positive floor by
Lemma \ref{ind:chart} at length one and the classical limit,
or by its proof using Lemma \ref{ind:free}. Conjugating by
$e^{\sigma d(\cdot,x)}$ changes a matrix with exponential
rows and columns by at most $C\sigma$ in operator norm, by
the row and column test. The contour formula for the square
roots on a fixed contour around the positive spectral interval
gives exponential entry bounds and then row and column sums
at half the rate. For the identity comparison use the resolvent
identity on the same contour. The $P_i$ have exponential
rows by Lemma \ref{ind:chartS} and Proposition \ref{ind:stat}. Columns
follow by summing the pointwise bounds, at fixed ratio three.

A path through the triangular construction travels at most
$\sum_{i<j}3^{i+1-j}(l_i+C)$ in final units if its individual
distances are $l_i$ in parent units. Consequently all matrix
products have exponential sums at most $C^s\le Cr^{\mathfrak p}$. The
inverse uses only the one-step differences. For the row from
$z_i$ to the bottom chord use Lemma~\ref{ct:class} on the
remaining descents and the bounded one-step square root.
The squared norms sum to at most $C\sum_{a\ge0}3^{-3a}$.
For the product based at the anchor use the preceding
anchored estimate. In fact for a whole
noise vector of Euclidean norm one, the sum of the sup bounds
is bounded by the inequality of Cauchy and Schwarz with this same geometric sum.
In the fixed dimensional face space the operator norm
bounds its Frobenius norm up to a fixed dimension factor.

For comparison at distance $R$ we spell out how to avoid a
factor $\sqrt b$ at a short period. At a common slot use the
relative logarithm of the minimum against the copy of its
parent. This is covariant at the parent and zero on the
identity. Its difference on two fields agreeing through $H$
is at most
\[
 C e^{-cH}(d_x+d'_x)
\]
with a possibly decreased rate in the definition of $d_x$.
For a proof, if $d_x+d'_x\ge e^{-c_0 H}$ use ordinary agreement
with $c_0$ below half its rate. Otherwise telescope in the frame of \eqref{ct:frame}. Complete successively larger balls
in the frame at $x$ by one, starting at radius $\lfloor H/2\rfloor$
and ending at $A\log(1/(d_x+d'_x))$ as above. Use $\mu$ so
small that all the interpolations remain in the larger chart.
Each shell increment costs
$C(1+l)^C e^{-c l}e^{\mu l}(d_x+d'_x)$ by the derivative rows.
The final agreement error is bounded by the same target by
the choice of $A$. The two initial completions coincide.
This argument uses the lift even when a shell contains two
copies of a site.

For different arguments in the common patch add the convolution
of their link differences with $Ce^{-c d}$ by interpolation of
the small edits. More explicitly truncate the comparison at the
first link difference above a fixed small tolerance, interpolate
inside that distance with the strict chart slack, and bound the
remaining agreement error by a constant times the exponential
at that distance. This last bound is absorbed by the convolution.
For the square roots and $P_i$ use unscaled agreement. It follows
for the one-step Hessians by Lemma \ref{ind:forceS}, evaluating
at the two stationary points. On the inner half one may splice
equal arguments at cost $Ce^{-cH/2}$ by the third derivative
rows. For a restricted resolvent row truncate at the inner half
and use its equation on the other grid. The residual is bounded
by the row tail plus the Hessian difference there. This proves
the agreement for the contour integral and the stationary
derivative. Iterating these convolutions costs at most $C^s$
by the path estimate above. In the scaled comparison of the
centres use \eqref{ct:size} with exponent at least $\mu_1$
for the local sizes at intermediate levels. At distance $d$
in top units those sizes, multiplied by $\sqrt b$, cost at most
$C(1+x)e^{\mu_1(d+C)}$. This is absorbed by decreasing the
path rate, since the observation sites are within $R/3$.
This proves \eqref{ct:station}. The same proof with one
configuration completed locally shows that truncating the
centre at $L/1000$ and the factor at that distance, splitting
this margin between endpoints and paths, costs $C_r b^{-100}$
for $C_L$ sufficiently large. For example at each row use a box of radius $H$ within
this allowance, doubling it by reflection as in
Lemma~\ref{mk:period} and keeping whole short axes. Evaluate
the centre and factor on that box and retain columns to
$H/4$. On the inner columns the preceding comparison without
scaling costs $Cr^{\mathfrak p} e^{-cH}$ per entry. For a column there
are at most $Cr^4(1+H)^4$ such rows. On the remaining entries
use the separate tails. The estimates thus hold also at
a smaller exponential rate. This rule commutes with a frame
change by reflecting the change on the same box. Its reads
are common on embedded boxes. The inverse bound persists by
the inverse series.

On bounded scaled data use the coordinate frame in
\eqref{ct:frame} on a growing chart. Taylor expansion of the
centre gives a scaled error $C_r b^{-1/2}(1+x)^2$ on the lift.
One may first truncate the linear mean at any fixed large
radius by the exponential rows and the bound on the individual
framed links, then send this radius to infinity. The Hessian
rows on fixed sets converge by the same argument with one
derivative, and the square roots converge by the contour bound.
The quadratic calculation is exactly that of
Lemma \ref{ind:free} with the cell trees used here. This gives
the asserted limits and proves the lemma.
\end{proof}

\subsection{The estimate before inserting any fields}\label{ct:jets}

We use only clauses \ref{fw:l-run}, \ref{fw:l-reg} to \ref{fw:l-kernel},
\ref{fw:l-chain}, \ref{fw:l-ext} and \ref{fw:l-lift} of
Theorem~\ref{fw:main}.

Clear the cell trees starting at the fine end, lifting each
subsequent change constantly to its descendants. The raw slots $v$
are the remaining group links, including the relative frames between
levels. They can be specified independently of the top field.
Eliminating leaves in a tree uses only left and right invariance
of Haar measure. Undoing the elimination uses the removed independent
Haar variables, with the same change on the odd variables, of
determinant $(\det R(g))^4=1$ at each site. The cell sizes
sum to a bounded margin in top units. For an array in the
original frames retain the Haar variables in its own copy.
Sample all local randomizations independently, including
unused ones.

Write $k(W,v)$ for the product of the link pins in these coordinates
at top $W$. Use the local positive factors after averaging the branches, as
in Proposition \ref{ind:K}. Only the odd transports
then require independent seeds. Write $X=X_h(v)$, and suppress
the lower spinor index on the entering density. On quiet arguments
put
\[
 P_h(X,\lambda)=p_h(X)e^{-O_h(X,\lambda)},\qquad
 O_h=\tfrac12\lambda^{\mathsf T}CD_h\lambda+V_h.
\]
Keep a walk through the endpoints of a matrix product, of
length $l$ in output sites. A row bound at rate $\nu$ sums
absolute entries with weight $e^{\nu l}$, fixing the initial
index and summing over the last index and all walk labels.
Include seam signs and work in orthonormal frames.
Allow local reads within $L/1000$ along the walk.
For exponents we describe the resulting bounds directly on
blocks. A short label reads a set of diameter below $L/100$,
including the walk if present. For other labels keep a connected
block set of size $k$ through the reads and the full witnesses,
counting lifted lengths. An incident bound $B$ means
\begin{equation}\label{ct:incident}
 \sup_x\sum_{\alpha\ni x} w_\alpha
        \sup|\mathcal A_\alpha|_\kappa\le C_r L^4 B ,
 \quad w_{\rm short}=1,\qquad w_{\rm other}=e^{\nu L k}.
\end{equation}
Here $x$ is a block. Include a fixed enlargement in counting
incidence. For other labels we will also have the bound with
$B=b^{-40}$, including for differences of large terms. The
radius of the added chart reads below is outside the short
diameter convention. A short circle within this margin can
be kept there. An embedded label uses a common formula in the
sense of Lemma~\ref{mk:period}.

Use the classical descending history of
Proposition \ref{ind:stat} and Theorem \ref{ind:run} starting at quiet $V$.
Denote the successive minima by $X^*$ and their raw slots by $d$.
Use link logarithms relative to these slot values. Let $M$ be the
inverse square root of the slot Hessian of the classical packet
cost
\[
 \mathsf C_h(X)+\sum_{i=h}^{j-1}\sum_e E_e(X_i,X_{i+1,e}),
\]
in those coordinates, or a real factor with $MM^{\mathsf T}$ the
inverse Hessian. Here $E$ is the ordinary pin cost with its minimum
subtracted. At fixed $r=3^{j-h}$ truncate the centre and factor to
reads within $L/1000$, writing $\widehat d,\widehat M$. Use
\begin{equation}\label{ct:chart}
 v_\nu=\exp\big(b^{-1/2}(\widehat M z)_\nu\big)\widehat d_\nu ,
 \qquad |z_\nu|\le T=b^{1/16}.
\end{equation}
Denote by $\gamma$ the product of standard Gaussian laws in $z_\nu$
restricted separately to these balls and normalized. Take
$t=b^{1/32}$. A block passes if each raw slot over it is within
$t/\sqrt b$ of $\widehat d$ in logarithm coordinates. This test
is on the raw group links, even outside the chart. Use the
invariant Euclidean ball. Denote its indicator by $T_x$ for block
$x$. The symbol $z_\nu$ in \eqref{ct:chart} is unrelated to
the normalization in \eqref{CH:K}.

In \eqref{fw:order} take $s_0$ large for the free estimates
and allow slack for the classical descents in the thresholds,
mesh and quiet domains. Write $\ell_i,\omega_{\rm f}$ for the
block length and long rate there. Choose a fixed $s_1\ge s_0$ large
enough for the old face price and for projection of trees. Take
the count, caps and growth bounds as in Section~\ref{mk:sec}.
Choose $C_L$ large for the rates and powers below, then
the block rate $u$ sufficiently small, then the fixed count
cutoff $k_0$ of Lemma~\ref{ct:gas}, then the core and comparison
constants and $w,\mu_1,\omega$ in that section. Finally take the
packet length $s\ge s_1$ and the side and strength floors. Constants
with subscript $r$ can depend on this fixed length. No rate required
before $s$ may shrink with $s$. All powers denoted by $\alpha$ below
may be decreased to a common positive power. Above the floor $L_h/L_j\in[1/2,2]$ for a fixed packet.

\begin{lemma}[Unmarked estimates in raw coordinates]\label{ct:input}
For the run of \eqref{e:Z} and \eqref{e:step} the following estimates
hold in the order just specified, for $j-h\ge s_1$, and also for
$h=0$, $0<j<s_1$ with the exceptions indicated below.

\smallskip
\noindent\textup{(i)}
There is a common positive comparison run starting at $m_0$ of
Proposition~\ref{mk:initial}. Its packet weight in raw Haar variables is
\[
 B(W,v)=m_h(X)k(W,v)\exp U(W,v),\qquad
 \int B(W,v)\,dv=m_j(W).
\]
Include the randomizations in $dv$. It has the two scalar properties
of Section~\ref{ct:prices}, also for the local boundary convention
there. In $\Pi_W$ an old face exceeding $v_{\rm a}$ costs
$e^{-c b_h}$ given the exterior of a fixed box about its ancestor,
at every $W$, for $s\ge s_1$. A block failure costs
$\exp(-b^\alpha)$ given the columns off its $L/4$ enlargement
if $W=V$ there. The latter assertion also applies with $W=Y^A$
at blocks farther than $L/2$ from the restorations. One may use
any fixed larger enlargement with the corresponding clearance.
On the regular lower fields $\log(p_h/m_h)$
extends, up to a constant, to a measurable function on all
lower fields with oscillation at most $C_r k$ for changes at
$k$ sites. The same
oscillation bound holds for $U$ itself, including changes of the
top. For $h=0$ use the Wilson body at unrestricted $X$.

\smallskip
\noindent\textup{(ii)}
The centre and factor of \eqref{ct:chart} have local truncations
as described, with error at most $C_r b^{-100}$ in sup and absolute
row and column norms respectively. They and their inverses for the
linear change have exponential rows and columns bounded by $Cr^{\mathfrak p}$
for fixed $\mathfrak p$. For the centre this row requirement concerns its
differential. In comparing two histories at common top data within
$R$ of the places, the differences at slots within $R/3$ obey
\begin{equation}\label{ct:station}
 \sqrt b\,|\Delta d|+\|\Delta M\|_{\rm row}
 \le Cr^{\mathfrak p}(1+x)^{\mathfrak p} e^{-cR}.
\end{equation}
Here $x$ is the larger maximum top size of Lemma~\ref{mk:cut},
columns outside the common ball cost their separate tails, and
the centre distance is in the common frame. At bounded $x$, in a
tree frame on fixed boxes, the scaled centres and the factors
converge to the linear means and free factors, uniformly in $h$ as
$b,n_j\to\infty$. Use the linear mean on the given scaled top
potential truncated on growing charts. The bottom of
\eqref{ct:chart} is below $v_{\rm a}/2$ in face size. At its
classical centre the bottom sizes are bounded by
$C r^{-3/2}x_a$ at each designated site. For the linearized bottom
face the row from independent standard noises has $\ell^2$ norm
bounded by $C$ at every face. At a short bare start require only
the identity range of the original filling and bounds with $C_r$.

Up to a scalar depending only on $V$, the measure
$p_h(X)k(V,v)\,dv$ in \eqref{ct:chart} is
$e^{\sum\rho_\alpha}\,d\gamma$ with incident bound
$C_r b^{-\alpha}$. Only the region with all the tests passing
needs to be covered by the chart. For changes of raw slots on
a union $F$ of blocks, from $v$ to $v'$, and changes of $V$ to
$W=Y^A$, use the log difference of
\begin{equation}\label{ct:raw}
 p_h(X^\natural)k(W,v')
 \quad\text{and}\quad p_h(X_h(v))k(V,v),
 \qquad X=X_h(v').
\end{equation}
At a short bare start use the unrepaired Wilson action.
The difference is obtained by differencing common local terms
of incident bound $C_r b^2$. In this last assertion, and for
the odd terms below, reads of the raw arguments are counted
\emph{before} \eqref{ct:chart}. The substitution adds the
$L/1000$ margin. It suffices to use the asserted bounds on
the two domains of evaluation separately.

\smallskip
\noindent\textup{(iii)}
On the quiet domain the terms of $O_h$ have incident bounds $C$
for the quadratic and $C/b_h$ for the higher terms. The difference of
the quadratic on \eqref{ct:chart} from the local classical
reference below has incident bound $C_r b^{-\alpha}$. The same bounds apply to \eqref{CH:K}, using
the classical pins with normalization $z_i=1$ as reference. At a short bare start the original filling is idle on the
chart. Elsewhere keep its individual draws. For an
elementary string $s_0\le l<2s_0$ along $X^*$, use a local
truncation of $D_i^{\rm cl}$ at its bottom and add the $l$
odd pins, all on the truncated centre. Call this the stationary
reference. Its coefficient
matrix on the integrated variables and its coupling to the top
have labelled rows and columns. They are within $\epsilon_0$,
in those rows and columns, of the free matrices transported
along coordinate paths, with $\epsilon_0$ sufficiently small
for inversion at these finitely many lengths. In comparing a
product of two such transported free kernels to the transported
product, the closed-path errors have the same small bound.
The Schur complement differs from the stationary quadratic at
the next end by $C_r b^{-\alpha}$ in incident sums. These assertions
use the intermediate quiet chart containing the classical history.
For a shorter bare string require just the inversion estimates.
At bounded scaled sizes the local matrices converge in matching
frames to the free matrices. All the incident and path estimates
in \textup{(ii)}, \textup{(iii)} have some positive rate independent
of $r$, with the common readings of \eqref{ct:incident}.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{ct:input}]
Part (i) is proved in Section~\ref{ct:positive}, independently
of the other parts. Lemmas~\ref{ct:class} and \ref{ct:hessian}
give the centre and matrix assertions. Take $s_1$ large so the
bottom faces have size less than $v_{\rm a}/4$. The displacement
$C_r T/\sqrt b$ then leaves the stated margin. At bounded bare
length the original threshold $\delta_{\rm f}$ suffices by taking
$v_0$ small. Every intermediate face lies in the ordinary pin
range, also on the segments from the centres. We use the slack
in the regular domain of Section~\ref{fw:norms} throughout.

\emph{Projection of the regular action.}
Use \eqref{fw:reg} at $h>0$, including the body of $\mathcal L_h$
in $-\log p_h$ and its positive degrees in $O_h$. Take real parts of the
scalar summands throughout, since the regular body is positive. Use compact
reads only for the three \emph{sums} called core terms there.
The estimates on $D_i^{\rm cl}$ separately are the inequalities
\eqref{fw:core} without a support restriction. Increase $C_L$
so $\ell_h\le L/10^6$ at the strengths in question. A term on
$U^{+1}$ of \eqref{fw:long} projects into
$C(1+\ell_h|U|/(rL))$ blocks by walking its tree twice in
pieces of length $rL/4$. There are at most $C_r L^4$ possible
incident old blocks at each projected block, charging the
neighbour extension to its centre. If the walk with the old
collars exceeds $L/1000$ in projection, then
$\ell_h|U|\ge c r L$. Thus half the rate $8\omega_{\rm f}$
pays $e^{\nu Lk} b^{60}$ for some $\nu>0$ by increasing $C_L$.
Use the same convention if a cube containing the read would
not embed, retaining the path to the first identification.
Indeed in this case the shortest period is bounded by a constant
times the walk with its margins. Small such witnesses are
included in the short diameter. This proves the required
bounds for the long terms by \eqref{fw:regb} and
Theorem~\ref{fw:main}(\ref{fw:l-lift}).

Here is a detail about exact agreement for compact cores.
Coefficient agreement at rate $c$ suffices. At a given strength
and level use a common even cubical torus of largest allowed
side, with fixed signs. In comparing centred cubes one translates
their origins and trivializes the signs locally. For
$n_h>rL/10^4$ evaluate the local term on this torus by folding
the read there as in Lemma~\ref{mk:period}. The value is independent
of the extension outside $Q_{\ell_h}$. For comparison one can
therefore fold a cube of radius $\lfloor n_h/8\rfloor$ instead.
The configurations used here have small enough face bound that
the fold lies in the larger regular domain. The error at one
centre is at most $C b^2 e^{-c n_h}$ by \eqref{fw:core} and
(\ref{ind:smoothnorm}) for the scalar, subtracting field-independent
constants. These agreement estimates are for equal links
on the cube. In using the local block convention keep common
blocks on the read. The same estimate with smaller $c$ holds
through two derivatives in the read, by differencing the common
cube with step $e^{-c n_h/4}$ and using the third derivative
bounds. The polynomial number of entries is harmless. Keep
the exact residual with a witness of length $n_h/r$ in the
shortest direction. The residual still reads only the local
cube. Its weight and the number of possible incident centres
are paid by the exponential, giving $b^{-60}$ per block.
For $n_h\le rL/10^4$ use the actual local term with that short
witness, without comparison. There is no common cube of radius
$C_*L$ in output units in this case. These conventions also
apply to level dependent constants in functions after taking
their differences. They never require comparison of the
extensive constant in \eqref{fw:reg}.

\emph{Scalar terms.}
At $h=0$ use $-\log p_0=\beta W/2$. The local positive pin
factors have logarithms bounded by $C_r b$ by
Proposition \ref{ind:K}, assigning a cluster factor there
to its first site. Thus the preceding projection gives
\eqref{ct:raw} by subtraction at the same centres. It is only
the value bound which is used on the changed side. In particular
a selection in the filling is never differentiated.

In the regular chart remove all constant values at $z=0$.
Retain the increments of $\mathcal L_h$ and of the compact
period errors without expansion. In the remaining scalar
action include the pins, their normalizers and the Haar
Jacobians. The linear and quadratic coefficients must be
collected \emph{before} estimating them. In left coordinates
at $\widehat d$ the gradient has sup bound $C_r$, and the
Hessian differs from $b(MM^{\mathsf T})^{-1}$ by absolute rows
and columns at most $C_r$. Indeed at $d$ the classical gradient
vanishes and the classical Hessian is the stated matrix after
multiplication by $b$. Use \eqref{fw:drift} to replace all
$b_i$ by $b$ with error $O_r(1)$. The remainder $g_h$ has
bounded derivative sums by \eqref{fw:regb} and (\ref{ind:smoothnorm}).
The logarithmic derivatives of the pin normalizers are bounded
by Proposition \ref{ind:stat}(a), and the Haar Jacobians
are smooth and positive. Moving the base costs at most
$C_r b\,b^{-100}$ by the third derivative sums, using (L3)
and Lemma \ref{ind:forceS}. The omitted compact errors have
smaller derivatives by the preceding comparison.

After \eqref{ct:chart} the term $|z|^2/2$ cancels the Gaussian
cost up to row errors $C_r b^{-100}$. The determinant of the
linear change is constant in $z$. Group the first two orders
at each first noise index, summing the second index there.
The absolute bound is $C_r(T/\sqrt b+T^2/b)$, and the reads
remain within $L/100$ by the cutoffs. A local third order
remainder costs at most $C_r(1+L)^C T^3/\sqrt b$ by Taylor's
formula with integral remainder, since each differentiated
argument moves by at most $C_r T/\sqrt b$. Here one can even
sum the individual derivatives in the local cube by counting
triples. This proves (ii), for instance with $\alpha\le1/100$.

\emph{Odd terms.}
Evaluate $D_i^{\rm cl}$ at the truncated descending field of
level $i$ by retaining each row to distance $L/10^6$ in that
grid and completing from twice this distance by reflection.
Keep whole short axes with their signs. Skew symmetrize after
multiplication by $C$. The row and column error against the
exact classical field is $C_r b^{-80}$ by \eqref{fw:core},
the first derivative rows, and exponential agreement. For
agreement on a cylinder use the lift in
Theorem~\ref{fw:main}(\ref{fw:l-cl}), applying agreement on
large periodic repeats and summing the tails. Use that centre for the pins. Allocate $L/10^5$ in final
units to the centre truncation here and in \eqref{ct:chart},
increasing $C_L$ accordingly. These definitions are local at
each level separately.

The two-leg core minus this bottom reference is small. At the
centre this follows from $[E_h]\le\mathsf K/b_h$, including
the small truncation errors. Collect the coefficient of each
pair of legs first, since its centres can differ. For example
the absolute row at $x$ of the sum with norm $[E_h]$ is
bounded by $C[E_h]\sum_y e^{-\nu d(x,y)}$ by rooting at the
first leg. All retained short contributions to such a pair
read within $L/100$ of it. Movement on the chart adds only
$C_r T/\sqrt b$ by the derivative bounds. The higher core
has the asserted size directly at each centre, using the
whole coefficient norm there. The projection estimate handles
$\mathcal L_h$. At $h=0$ use the grouped powers of
Proposition~\ref{mk:initial}, cutting off the walks at
$L/10^5$ in projection for this comparison. The remaining
tails have exponentially small incident sums and the short
sum can be compared as a matrix. For the pins use \eqref{fw:drift} and smoothness of $R$ on
the chart. Globally the transports are orthogonal.

For an elementary matrix take coordinate transports in the
bottom links of that string, identifying parent frames by the
cell trees. Each pin transport differs from this rule by
$O_{s_0}(v_0)$, since in a tree frame on a fixed box the
descending links differ from one by $O_{s_0}(v_0)$ by
\eqref{ct:frame}. The direct bottom kernel obeys
\eqref{fw:curved}, with the small threshold enlarged by a
fixed factor. For this use the proof of
\eqref{fw:curved} in Lemma~\ref{fw:curvedA} on the larger
small chart. Equivalently fix the final quiet face threshold
below that of the flow by this factor.
For the truncated row difference with transported free entries,
combine entries with the same ends through distance $L/10^6$
first. Give the other free paths their own lengths. A column
or an entrywise supremum follows by decreasing the rate and
summing the pointwise bounds. Two transports in $K$ with the same lifted ends differ
by at most $C_{s_0}(1+l)^2v_0$. Commute the steps through
faces and use $\|1-R(g)\|\le C|1-g|$. The polynomial fits a
decreased free rate. This proves the required smallness after
$s_0$ is fixed.

Finally expand the inverse by the convergent series given just
below, which uses only this smallness. In forming the Schur
difference give walks longer than $L/1000$ their full labels.
Their incident bound is below $b^{-50}$ by the exponential
rows. Sum all shorter contributions to each entry together.
Their sum differs from the exact classical Schur complement
by the walk tail and $C_r b^{-80}$ by the inverse identity
and the truncation bound. The exact complement is the next
classical operator by successive use of \eqref{fw:Dcl}.
Subtract its local representative. This proves the required
small estimate with local reads. The flat limit follows by
\eqref{ct:frame}, \eqref{fw:curved} locally by completion, and
the row tails. This proves (iii).
\end{proof}

\subsection{The odd change of variables}\label{ct:odd}

\begin{lemma}\label{ct:substitution}
At the stationary history the elementary Gaussian substitutions
compose to paths with the margin of Lemma~\ref{mk:cut}\textup{(c)}.
The normalized integral around that history in the chart uses
independent odd pairs and a remaining even exponent of incident
size $C_r b^{-\alpha}$. Changes of raw variables on $F$ and of
the top on $A$ add local differences meeting those changes, of
incident size $C_r$. The reference scalar and its external quadratic
are common to all choices of $F,A$.
\end{lemma}
\begin{proof}
Split the packet into elementary lengths, adding the remainder
to the last. Denote the skew matrix of one stationary block by
\[
 \begin{pmatrix}H&J\\-J^{\mathsf T}&D\end{pmatrix}.
\]
In the convention $e^{-\lambda^{\mathsf T}H\lambda/2}$
write $G$ for the ordered covariance of the integrated variables.
It is $H^{-1}$, as follows by integrating the left derivative of
$\lambda_i$ times the exponential. The mean is $-H^{-1}J\eta$,
by translation. Use independent pairs
$\E\xi_i\bar\xi_k=\delta_{ik}$, with the opposite order negative.
The substitution on the integrated coordinates is
\begin{equation}\label{ct:noise}
 -H^{-1}J\eta+\xi-\tfrac12G\bar\xi .
\end{equation}
The two cross terms give $G/2$ each. The full identity follows by
expanding the linear-source exponential, since completing the
square gives the exponential of half the source pairing. This
proof needs no inverse on the external variables.

The free matrices split into identical copies on the colours.
Elimination has pivots $C(D_i^0+3 Q^*Q)$ in the free
normalization, with $Q=\sqrt{27}\mathsf Q$. At nonzero momentum
the Hermitian part of $D_i^0$ is $D_i^{0*}D_i^0/2$, and the
pin sees the entire kernel at zero. There is a uniform floor by
the lower bound $c|p|$ of Lemma~\ref{mk:flat} and the fixed cell
size. Indeed on the central alias near zero the average is bounded
below, and the other aliases are bounded by the direct operator.
The exponential rows allow inversion in a uniform strip
by a geometric series. A bounded number of eliminations gives
exponential rows for the full inverse.

Transport the free inverse on coordinate paths. Multiplication on
the left by $H$ gives $1+E$ where the absolute exponential row
and column sums of $E$ are less than $1/2$ by
Lemma~\ref{ct:input}(iii), after a decrease of rate. In the free
product keep the closing path of each difference of transports.
Thus the series in $-E$ gives the inverse with all its reads.
Products concatenate at an endpoint and path length adds. For a
bound rooted at an interior read of a path, split there and use
the two one-sided sums, or spend half the exponential rate to
sum over the possible starting sites within its length. Use the
same argument for the coupling. In its free part first perform the
matrix product giving the mean and then attach the common direct
transport, retaining the closed-path differences separately.
By Lemma~\ref{mk:flat}(a) this mean on entering legs costs
$C3^{-3l/2}$ in the exponential sum. Take $s_0$ large and the
perturbations small so that this costs at most $1/8$, including
basis changes. The noise part costs a fixed constant for the
finitely many lengths. Choose $\kappa$ above eight times that
constant, with the same frame allowance. A chain from the bottom
therefore costs at most
$\kappa\{(1/8)^k+\sum_{i=1}^k8^{-i}\}<\kappa/2$ for $k\ge1$
elementary strings. The length used in this calculation is the
sum of the individual lengths converted into last units, including
the position within the parent cell. A fixed endpoint allowance
is absorbed by decreasing the rate before imposing the strict
inequalities. Intermediate legs within an elementary string
need only the bound $C_r(1+\kappa)$, since their occurrences
in the action are quadratic.

Use the successive stationary quadratics as reference. More
explicitly, replace each elementary Schur complement by the next
quadratic and insert their difference in the exponent. This is an
identity by translation with the remaining factors treated as
polynomials. All normalization constants and the last external
quadratic are independent of the changed raw slots. Each difference
has the small bound of Lemma~\ref{ct:input}(iii). The same holds
for the variation on the chart and the higher terms after substitution.
For $p$ entering legs, the bound for choosing one labelled leg as
an anchor costs at most $C_r p2^{1-p}$ times the old leg weight.
In a product the labels are joined at the original endpoints,
so this estimate and the preceding interior-read bound give the
incident estimate. For the supremum inside the support
sum with unbounded degree, group escapes at each starting
block as detailed in the proof of Lemma~\ref{ct:gas}.
For incidence away from the old read sum the exponential
tail from that block over all possible starting blocks.
Summing over the subset of starting blocks for a term
reading $k$ blocks costs at most $(1+b^{-24})^k$, absorbed
by a decrease of the block rate, or a constant for short
terms.
Differences at changed slots are obtained by
subtracting values on the two raw histories with the \emph{same}
substitution. Only labels reading a change survive. The auxiliary
repair enlarges that set by a fixed margin, since the unchanged
entering chart is in its identity range. At a short bare start
there are only quadratic terms. The grouped path argument in
Proposition~\ref{mk:initial} gives the incident bound there.

For several parts the reference still uses $z_i=1$. In
\eqref{CH:K} each transport preserves $K_\alpha$. The $\eta\eta$,
$\eta\lambda$ and $\lambda\lambda$ blocks of the quadratic pin
contain $z_i^{-1}$, $z_i^{-1/2}$ and $1$, respectively. By
\eqref{fw:drift}, $\max_\alpha|z_{i,\alpha}^{-u}-1|\le C/b_i$
for $u=1,1/2$. This bounds the changes in operator norm. The scalar normalization
is common to all histories. No decomposition of a higher term
or of a retained array is required.
\end{proof}

\subsection{Changing the positive measure in a collar}\label{ct:change}

We give the estimates on the cut. All integrations and all
inequalities on nonnegative functions in this subsection precede
pairing with any input coefficients.

Write $A$ for a sublist of output clusters and $F$ for a subset of
output blocks. In formulas involving sets of blocks, $A$ also
denotes their union. Set $n=|A|$, $f=|F|$, $W=Y^A$. In the raw
integral specify precisely the failed blocks $F$ for the tests
at $V$. Keep the actual slots there as additional Haar variables,
with the failure indicators. At the same blocks introduce dummy
slots with probability densities $a_x$ in Haar measure supported
on passing configurations. For instance use normalized indicators
of the half balls. On all other blocks the reference slots are
the actual ones. Write $v$ for the reference and $v'$ for the
actual history. In particular no tree gauge is chosen again at
the interface. The two histories have identical Haar coordinates
outside $F$.

Use $\gamma$ on the reference slots. On this product space put
\begin{equation}\label{ct:likelihood}
 H_{A,F}=
 \frac{p_h(X_h(v')^\natural)k(W,v')}{p_h(X_h(v))k(V,v)}
 \prod_{x\in F} a_x(v_x)(1-T_x(v'_x))
 \prod_{Z\in\mathcal Z(X_h(v'))}g_Z(X_h(v')) .
\end{equation}
Use the short-start convention of Lemma~\ref{ct:input}, with
no last product there. Slots of $v'$ over $F$ are integrated in
product Haar measure. All randomizations are sampled in common
where the arguments agree. The positive pins in this ratio use their averaged local
factors, and are ordinary in the denominator. In \eqref{ct:likelihood} and below we can retain the
indicators of any specified old lists, including removed tags.
There is a fixed $C_r$ such that every old rough block lies over
$F$ with a margin $C_r+CL_h/r$ in output sites. This follows from
the identity range of the entering chart off $F$. Thus at most
$C_r f$ old blocks can occur. The fixed filling range is included
in the margin. Use the estimates with all auxiliary draws at the
bottom before averaging them.

Here and below we make the following split of the local differences
in \eqref{ct:raw}. Keep only short labels of \eqref{ct:incident}, with their
witnesses, in the scalar exponent, with both their values, and expand the
others as exponentials minus one. One may use another sufficiently
small fixed fraction. At an old long term use its projected read
including the old collar. The sum of the absolute values of the
discarded log terms at changed blocks is at most
$C_r b^{-30}(n+f)$, by \eqref{ct:incident}, after increasing
$C_L$. Denote by $H^0_{A,F}$ the resulting positive near expression.
It lies between $\exp(\pm C_r b^{-30}(n+f))H_{A,F}$ in the sense of
two inequalities. It reads only the $L/4$ neighbourhood of $A\cup F$
on the product space, apart from fixed margins. Here and below a
test for a whole prescribed cluster uses the actual list at the
given field. At the old level all possible rough blocks are already
near $F$, including the blocks used to decide absence of further
members. At the top use the fixed list as an index. No remote
negative test on the output field occurs.

\begin{lemma}[Exterior tests]\label{ct:insert}
Let $S=A\cup F$ and let $O$ be the blocks at site distance greater
than $3L/4$ from $S$. Put $T_O=\prod_{x\in O}T_x$. If $H\ge0$
is measurable on the $L/4$ neighbourhood of $S$ in the product
coordinates, including independent extra variables, then for
$\mu$ the normalized regular scalar law of
Lemma~\ref{ct:input}\textup{(ii)} on the chart,
\[
 \int H\,d\gamma\ \le\
 e^{C_r L^4 |S| b^{-\alpha'}}
 \frac{\mu(H T_O)}{\mu(T_O)},\qquad \alpha'>0 .
\]
The assertion holds with an additional fixed margin small compared
with $L$. Use the Haar probability for variables not in $\gamma$.
\end{lemma}
\begin{proof}
Hold the independent coordinates reading $H$ at any values in the
product domain. For the factors $T_x$ with $x\in O$ none of these
coordinates is used, by the truncation in \eqref{ct:chart}. Write
$T_x=1-(1-T_x)$. The absolute expectation of any product of $k$
different failure indicators in $O$ is bounded by $e^{-c_r t^2 k}$.
Indeed a failure requires a Gaussian coordinate of size at least
$c_r t$ in the enlarged block by the row bound. There are at most
$C_r L^4$ choices. Greedy selection retains a fixed fraction of
disjoint enlarged blocks, and Gaussian tails on the truncated
product give the assertion. The same argument holds for the
unconditional integral.

Expand the other factors as $1+(e^{\rho_\alpha}-1)$. Their
incident sum on blocks is at most $C_r L^4 b^{-\alpha}$ at a
smaller rate. In particular it is this small with an extra
$e^{10k}$ on a factor meeting $k$ blocks, since a walk of length
$l$ visits at most $C(1+l/L)$ blocks after enlargement. To see
the latter assertion, walk the tree twice and break it at intervals
of length $L/4$. Each piece with its margin meets a bounded
number of blocks. On a short axis this number can only decrease.
Use the same bound on actual block labels. Group by intersection
of the sets of independent coordinates, enlarging to whole blocks.
Expectations factor on disjoint components. For each connected
collection the product of the uniform factor bounds and the
preceding failure estimate majorizes its integral, even with the
held coordinates fixed.

Here are details of the convergence estimate used here and below.
If the weights $a(P)$ of objects on blocks satisfy
$\sup_x\sum_{P\ni x}a(P)e^{4|P|}\le\delta<1/10$, the sum of
trees growing from a specified root $Q$, excluding its weight,
is at most $\exp(\delta |Q|)$ for edges requiring intersection.
At bounded depth this follows by induction, summing the possible
children with $1/k!$ for their orders. The child sum is at most
$\delta |Q|$ after including its descendants. Pass to the increasing
limit. Distinct labelled subsets connected by intersections are
bounded by this tree sum since each has a spanning tree. Thus
connected groups also have small incident sums with $e^{2|P|}$
on their unions. For the logarithm of the gas of disjoint groups
expand each exclusion as $1-\one_{\rm intersect}$, including
self-exclusion. The log selects connected graphs by partition into
components, with $1/k!$ for ordered vertices. For fixed vertices
the alternating sum is bounded by the number of spanning trees.
Indeed order the edges and run the increasing greedy tree algorithm.
For each resulting tree the optional edges are those later than
every edge of the tree path between their ends. They can be chosen
independently, so their alternating sum is zero or one in modulus.
Apply the rooted sum again. These absolutely convergent series
give the logarithm by exponentiation, first as power series at zero
and then up to unit activities.

In comparing the log integral with and without the held coordinates,
every collection missing their blocks cancels. All other collections
cost at most $C_r b^{-\alpha'}$ per held block by the two rooted
bounds, with $\alpha'$ decreased to absorb $L^4$. Thus the
conditional density of the held coordinates against their product
law is between $e^{\pm C_r L^4 |S| b^{-\alpha'}}$. Integration gives
the assertion. No lower bound on $\mu(T_O)$ independent of the
volume was used.
\end{proof}

\begin{lemma}[A prescribed change]\label{ct:charge}
Retain $q$ different old rough blocks required by removed tags.
Let $f_1$ count failed blocks farther than $2L$ from $A$. Then
for some $\alpha',c,\chi>0$
\begin{equation}\label{ct:charged}
 \int H^0_{A,F}\,\one_{\rm required}\,d\gamma\,dv'_F
 \le \prod_{Z\in A}g_Z\,
     \exp\{C_r L^4(n+f)-c b^{\alpha'} f_1-\chi b_h q\}.
\end{equation}
In a short bare start take $q=0$. The estimate remains valid
after multiplying by $\exp(C_r L^4 f)$ with a change of $C_r$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{ct:insert} and restore the discarded log terms
pointwise. In the numerator pass to physical variables on the
reference chart. Its Jacobian is precisely the one in the scalar
law. Cancel the denominator of \eqref{ct:likelihood}. Drop the
chart restriction and integrate the dummies, of mass one. This
is an upper bound, since the integrand after cancellation is
nonnegative. In the denominator insert all remaining successes.
They imply membership in the chart since
$\|\widehat M^{-1}\|_\infty t<T$ at fixed $r$. Use
\eqref{ct:price} at $h$ to restore the old body of the comparison
chain from the product of all its prices and $m_h(X^\natural)$.
Only $C_r f$ blocks are involved. The individual factors for
removed tags are part of this product exactly once.

More explicitly, let $w$ be the exponential of the extension of
$\log(p_h/m_h)-U$ in Lemma~\ref{ct:input}(i) at $V$, read on the exterior by
setting the coordinates in blocks within $L/2$ of $S$ to fixed
values. The chart ratio at the repaired lower field uses the same
extension there. For this use the extension of
$\log(p_h/m_h)$ on the regular lower fields, with $-U$ added
separately. Replacing the repaired lower field and the actual
history in these two logarithms by the exterior reading costs
$C_r L^4(n+f)$ in the logarithm. The filling changes only that
many sites, and one can use a slightly wider deletion for $w$,
still leaving a free band inside the tests. Thus the remaining
ratio is bounded, apart from the asserted costs, by
\begin{equation}\label{ct:ratio}
 \frac{\int B(W,v')\,w T_O
       \one_{\rm required}\prod_{x\in F}(1-T_x)\,dv'}
      {\int B(V,v)\,w T_O T_{O^c}\,dv}.
\end{equation}
Here the displayed failure indicators are on actual variables.
One may restrict the numerator to its original passing slots
during the replacement by $w$ and drop this restriction afterwards.
In particular the comparison never extends a signed density by
an inequality. At the bare start the ratio of bottom bodies is one.

We justify the two estimates on \eqref{ct:ratio} separately.
In the denominator use the probability with weight $w B(V,\cdot)$
before imposing any tests. A block failure given data outside
its enlargement has probability at most
$p=\exp(C_r L^4-b^\alpha)$, by the bound on oscillations.
Join two blocks if the raw reads of one's test can meet the
other's enlargement. The degree $d_0$ is bounded. Given avoidance
of failures on any other set, the probability of failure at a
block is at most $2p$. Induct on the size of this set. First
keep only the nonneighbours, for which the bound is $p$ by
disintegration. Restoring the neighbours divides by at least
$(1-2p)^{d_0}$ by the preceding induction bounds. This proves
the claim, including positivity of all the denominators. Hence
$T_{O^c}$ costs at most $(1-2p)^{-C(n+f)}$ in the ratio. This
step takes place before prescribing any adjacent raw variables.

With this factor removed the denominator compares to the numerator
without events by \eqref{ct:price} and the band estimate. Indeed
$w T_O$ uses only exterior variables, so compare the two inner
outputs at each prescription of those variables and then integrate.
For the events, under the normalized numerator law with $wT_O$
but without the events, use disjoint boxes in the $L/2$
neighbourhood of $S$. The outside weight is untouched there.
For the far failures select a separated fraction, giving
$\exp(-c b^\alpha f_1)$. For the old blocks pick one witnessing
face in each, at most $(C L_h^4)^q$ choices. The fixed boxes
at their ancestors fit in this neighbourhood by projection.
A bounded colouring gives a fraction with disjoint boxes, since
$L_h$ tends to infinity at fixed $r$. Conditional on all younger
data at the age of the old price, integrate one box after another.
This gives $e^{-2\chi b_h q}$ with $\chi$ decreased to absorb
the choices. Apply the inequality of Cauchy and Schwarz to the two indicators
in this probability law. This keeps the first power of each
price and proves \eqref{ct:charged}.
\end{proof}

\paragraph{One removed member crossing the band.}
The length or shape of the read of a removed member did not
enter Lemma~\ref{ct:charge}. For a bounded joint reading we
first majorize its coefficient array at \emph{each} retained
value. Only the prescribed old blocks remain in the positive
comparison. An auxiliary part of its read outside the band
therefore requires neither an additional success nor an additional
likelihood in \eqref{ct:ratio}. For a reading with polynomial
growth in this estimate one can take its deterministic bound
$C b^{C_m}$ by compactness. The extra cost for an arbitrarily
long read in the expansion below comes from small factors
attached to that read.

\subsection{What is used from the positive run}\label{ct:positive}

We derive the scalar assertions from Theorem~\ref{fw:main}. Take \eqref{fw:m}, so that
$U=-\sum_{i=h+1}^j c_i W(X_i)/2$. Its local oscillation is bounded
by \eqref{fw:drift}. Use the comparison threshold $v_{\rm a}$
in the choices of the least chord and of the old threshold in
Theorem~\ref{fw:main}\textup{(\ref{fw:l-chain})}. The fixed cube
and old prices are (P1), (P2) there, applied at $h+r_0$ for the
second, conditioning first on that output. For exchange with
a width which is a small fixed fraction of $L$, use
\eqref{fw:ext} with the flow scale $\ell_j<L/1000$.
A union of $k$ blocks costs at most $Ck$ smaller blocks,
since $L/\ell_j$ is bounded. One may use a site
neighbourhood instead of this union by covering the change by
the smaller blocks, keeping a free margin on the outer side.
In comparing ratios for different exteriors only the change of
the inner output is used in \eqref{ct:ratio}. For the local
price choose a system with absent exterior, omitting the crossing
factors, as in the system convention of Section \ref{ind:conv}.
The common quiet completion here is $V$, also on a band about
several components. In particular Lemma~\ref{ct:normalized}
does not require a uniform lower bound for the mass of the
everywhere passing event.

On the regular lower fields the difference
$\log(p_h/m_h)$, modulo a number, has oscillation bounded by
$Ck$ for a change of $k$ links. Indeed the two terms
$-b_h\mathsf C_h$ cancel by \eqref{fw:reg} and (S),(D) for the
chain. Sum the agreement estimates for the two smooth remainders
over the distance from the changed links, using (\ref{ind:smoothnorm}).
For the long part use \eqref{fw:long}, charging an incident block
or its neighbours. In (D1) the cost at distance $d$ is at most
$Ce^{-c b_h}e^{-c\psi_{b_h}(\min(d,e^{c_0 b_h/2}))}$
at each site, plus $Ce^{-c' b_h^2}$. The sum up to the cap is
bounded by a constant times $k$ since
$\psi_b(d)=b(1+\log(d/b))$ above $b$. Beyond it use the volume
bound in Section~\ref{fw:list}, also for the discarded error.
For a nonempty change this error is bounded by $Ck$. An extension
is the infimum over regular $X'$ of the log difference there
plus $C$ times the number of unequal links. It agrees on the
regular set by the inequality in both directions and has the same
oscillation bound by the triangle inequality. It is measurable
by compact projection on each fixed set of coincidences, using
the continuous regular densities.

\begin{lemma}\label{ct:shrink}
In the comparison run of Theorem~\ref{fw:main} the failure
probability in Lemma~\ref{ct:input}(i) is at most
$\exp(-b^{1/40})$ at a sufficiently high floor for the fixed packet.
\end{lemma}
\begin{proof}
First take one descent, denoting its top strength also by $b$.
Use a cube of radius $6H$, $H=\lceil A\log b\rceil$, about the
desired site, with free columns and top agreeing there with a
regular completion. Use whole axes if needed. Assume the completion
has maximum chord sufficiently small compared with $\rho$, and enough
slack that slots in balls of the fixed box tolerance about its
classical section give old faces below $\rho/2$. These choices
are possible by Lemma \ref{ind:chartS} and Proposition \ref{ind:stat}
and the order of the box tolerance in Table \ref{ind:table}.
By (B) for \eqref{fw:m}, all slots through radius $4H$ are in
these balls except for a set of probability $CH^4e^{-c b}$.
One may double the tolerance for this assertion. In fact
the centres for the smooth action and for its classical
part differ by $O(1/b)$ by the inverse Hessian rows
at the fixed depth in (B) and the
bounded smooth remainder gradient. Changing the completion
costs $Ce^{-cH}$ by agreement. These estimates follow also
by integrating the stationary equation with the smooth remainder
multiplied by a parameter in $[0,1]$.

Restrict to these balls, then hold the recent slots off radius
$2H$. Keep the older levels integrated on the free columns.
On the remaining slots compare the conditional density with that
on the completion torus, retaining the common slots to $4H$
and using centres beyond. For any two choices of the remaining
slots the older densities have cross ratio between
$e^{\pm C b^C H^4 e^{-cH}}$ by \eqref{fw:ext} at the preceding
level. To apply it use the annulus of the common old slots,
of width at least $H$ in the old units after fixed margins.
The stronger hypothesis of a regular completion is satisfied
by the comparison configuration. Take $A$ so large that
the flow block scale is smaller than $H/10$. At the bare end the comparison
is exact by locality. One may hold all older exterior columns
first and integrate the cross inequality, as in (E) of
Section \ref{ind:list}. Clearing trees changes only the
fixed margin, since free interior gauges integrate to one.
The pins on the varying sites are identical. Choose $A$ large
so the oscillation in this comparison is at most one.

On the comparison torus use (S),(D). In the product of balls
the negative log in the varying coordinates has Hessian with
spectrum in $[cb,Cb]$ and entries bounded by $Cb e^{-c d}$
on this box. For the classical action plus pins use
Lemma \ref{ind:chart} at one step. For this calculation use logarithms against the parent's
copy and balls centred at the corresponding stationary
logarithms. The transition to logarithms against the stationary
links has uniformly bounded first derivative and inverse
derivative by smoothness near the identity. The Haar and pin normalizers
have bounded second derivatives by the proof of
Proposition \ref{ind:stat}(a). The extra plaquette factors
in \eqref{fw:m} have bounded derivatives. The smooth remainder
has bounded rows by Lemmas \ref{ind:taylorS} and \ref{ind:forceS}, and
(D2) gives the stated decay on the box since $H\ll b$.
At the central configuration of slots the gradient at site $i$
is bounded by $C+Cb e^{-c d(i,\partial)}$, by stationarity,
the same remainder estimates and the prescribed exterior within
the balls. Distances to the boundary use only interval directions.

Let $u$ be the displacement from the centres and $J$ this cost.
Put $w_i=e^{-\sigma d(i,0)}$ for a small fixed $\sigma$.
Conjugation by $w^{1/2}$ changes the Hessian by at most
$C\sigma b$ in operator norm as in Lemma~\ref{ct:hessian}.
The mean value formula and Young's inequality give
\[
 \sum_i w_i u_i\cdot\partial_i J
       \ge c b\sum_iw_i|u_i|^2-C .
\]
Indeed $b\sum_i w_i e^{-2c d(i,\partial)}$ is bounded for
large $A$. The same inequality holds with smaller $c$ for
$J-\delta b\sum w_i|u_i|^2$ with $\delta$ in a fixed interval
$[0,\delta_*]$. Integrate the divergence of $(w_i u_i)_i$
against each tilted density. The boundary flux is nonnegative,
so the mean of $b\sum w_i |u_i|^2$ is bounded by a constant,
using $\sum w_i\le C$. Integrate this bound on the derivative
of the log normalizer in $\delta$. This gives
$\Pr\{|u_0|>b^{-1/2+1/48}\}\le C e^{-c b^{1/24}}$.
The conditional comparison and the first exceptional set give
the same estimate in the original law.

Descend successively, conditioning on the younger grids before
each application. Enlarge the target block by $8H$ in the
parent units of each still required step, using the strength
of that step in $H$. The sum in final units is below $L/8$
for $C_L$ large, since the scales are geometric. On success
the next parent has a small completion there. Outside
the prescribed patch continue by its classical values, keeping
the small slot displacements only inside. At a cut use a fixed
margin for the crossings. Its distance in links from the original
classical descent is at most $C_r b^{-1/2+1/48}$, by the section
rows, with $C_r e^{-cH}$ for the completions. Thus all completions
stay inside the slack above. On each grid the estimate applies
before any conditioning on the slots of that grid, even with
all exterior columns prescribed beyond the enlargement. There
are at most $C_r L^4$ tests in this argument. The resulting
bound on the raw displacement is less than $t/\sqrt b$,
including the truncation of $d$. This proves the lemma.
\end{proof}

\subsection{The retained reads}\label{ct:reads}

\paragraph{The norm for a real read.}
A function of a local read bounded on quiet completions by a
growth function can use the least bound over these completions.
Indeed its value is unchanged on every completion. For local
estimates on a product of such functions use the completion
provided by the full sample for each one. In the measure
formulation one may push forward the positive majorants with these
growth factors attached. For a joint array dominated by the growth
on the separate samples this follows first for rectangles by
linearity, then for measurable arrays by integration against the
finite dominating measures. Equivalently take the infimum of the
growth over the completions of each retained argument. Such
envelopes are Borel for restrictions of quiet links, by compact
projection. The norm on a coefficient array is taken at each set
of retained link values. In particular if its bound is $H$ and
the substitutions of the individual generators have norm at most
$\kappa/2$, the bound on the substituted array is
\[
 \sum_{I_1,\ldots,I_l}|f_{I_1\ldots I_l}|
        (\kappa/2)^{\sum |I_i|}\le H .
\]
When paths are separated into short and long ones, sum the short
ones first. For $p'$ legs and $k$ escaping paths the bound relative
to $H$ is at most
$\binom{p'}k2^{k-p'}\delta^k$ if the weighted long sum per leg
is at most $\kappa\delta$. Indeed select $k$ positions in the
ordered input, use $\kappa\delta$ at those positions and
$\kappa/2$ elsewhere. The positions include the spin and colour
indices. Each row sums all target indices, even when a tensor
connects different real isotypic parts. The sum over $p'\ge k$ of the binomial
factor is $2^{k+1}$. For a bound summed over the possible \emph{supports}
of the escaped paths one must also locate their first sites.
We give the counting detail below.

\paragraph{Projection.}
The projection of an entering forest of length $p$ is covered,
in the output grid, by at most $C(m+p/(rL))$ blocks, including
the core ranges and collars after projection. Indeed walk the
forest twice starting at the roots, one walk per rooted tree.
A segment of length $rL/4$ and its margin meets a bounded number
of blocks. Take $r$ large relative to the core range constant.
The same argument for an old unmarked member of length $p_0$
gives $C(1+p_0/(rL))$ blocks attached to its tag. If the tag
already has several blocks one may instead use
$C(q_0+p_0/(rL))$ with $q_0$ its size. Distances in these
bounds include paths retained in a difference of readings.
For the unmarked induction use a fixed elementary ratio
$r_*=3^{s_1}$ and all shorter bare starts. Fix $u>0$ small for
the following estimates. The induction bound on a member with
tag of size $q_0$ is the sum with weight $e^{u p_0}$, at most
$\Theta_{b_h}^{q_0/2}\prod g_Z$. The base is
Proposition~\ref{mk:initial}. Projection with any of the fixed multiples
of $u$ used below costs at most $u p_0/2+C uL q_0$ upon increasing
$r_*$. This choice in the unmarked induction uses no marked
count.

\paragraph{Counting projections with a prescribed attachment.}
We record a bound for use with the two tree sums below.
Attach an unmarked old member at the first block of its tag.
This block lies over a failed block up to the fixed margins.
If $p_0<c_0 rL$, for a fixed small $c_0$, its projected read
fits a fixed enlargement of this failure. For longer members
retain a connected block set through the projection, of size
$k\le C p_0/(rL)$, increasing $C$ for the first block and
including witnesses. For each fixed tag the sum of the bounds
divided by $\Theta_{b_h}^{q_0/2}\prod g_Z$ is at most
$e^{-u p_0}$ at fixed length. Even if the set of $k$ blocks
is specified before this sum, we may thus keep
\[
 e^{-u p_0/2}\,e^{-u rL k/(2C)} .
\]
At size $k$ there are at most $C_1^k$ possible sets or
walks of that size containing an assigned block, by a doubled
tree walk, with a choice of starting point. This counts a
projected support even when its exact preimage is summed by
the old norm. The first exponential pays for choosing old
tags at each length. The second pays for summing the sets,
including a weight $e^{vLk}$ with $v$ any required fixed
multiple of $u$ by increasing $r_*$. At a specified failure
there are at most $C_r$ incident old blocks from which to
start such members. After the old block costs are paid, the
sum with at least one long extension there is at most
$C_r e^{-u rL/(8C)}$ with this weight. Thus one may first
sum the short decorations on a list of failures, charging
only a fixed enlargement per failure. Each long extension
is a separate small attachment rooted in that enlargement.
The bound is also small when rooted at any other block of
the extension, by the same doubled walk count. This argument
uses the old support sum only once.

\subsection{The connected sums with retained variables}\label{ct:trees}

We use the statements of Lemma~\ref{ct:input} and the independent
variables of Lemma~\ref{ct:substitution}. An ordered monomial of independent pairs has mean of modulus
at most one. We take absolute values before summing terms.

\begin{lemma}\label{ct:gas}
With this induction bound the expansion \eqref{ct:log} has the
absolute estimates and geometry of Lemma~\ref{mk:cut}\textup{(b)}
for the compatibility of Section~\ref{ct:cover}. For $n=q=0$
and a bounded number of core regions, the part of the log with
no additional factors is the ordinary cumulant in the product
chart with the short substitutions. The other terms of length
$D=0$ cost $C_r b^{-\zeta}$ for some $\zeta>0$.
\end{lemma}

\begin{proof}
Use the stationary scalar, external quadratic and
Gaussian normalizations as common factors. Their ratio to
$P_j(V)$ cancels in every log coefficient containing a letter.
The scalar density on the reference chart supplies
$\prod_\alpha(1+(e^{\rho_\alpha}-1))$. Use the same expansion
of the small even exponent in Lemma~\ref{ct:substitution}.
On the unchanged blocks insert $T_x=1+(T_x-1)$.
Together with the dummy densities on $F$ these factors make
the change of variables exact. In fact the integrand then
vanishes outside the product of passing reference slots.
Conversely every such raw configuration has a unique preimage
in the product chart. The sum over $F$ restores the raw integral.
For prescribed restorations and failures retain the factor
$H^0_{A,F}$, the omitted far scalar increments, and the odd
increments on the changed slots from Lemma~\ref{ct:substitution}.
Keep short changed labels with short substitutions exponentiated
and expand all remaining changes, including long witnesses. Divide each old coefficient, or array in a removed
slot, by its own prices, now in $H^0_{A,F}$. Use the old list
at $v'$, and require every tag exactly once. Old members and the
ordinary groups read actual histories, with the specified repair
for ordinary groups. Keep whole spin and colour fibres when separating supports.
A gauge change acts on link increments by $\operatorname{Ad}(g)$.
On the integrated spinors put $U=1_4\otimes R(g)$ site by site.
In \eqref{ct:noise} the covariance becomes $UGU^{\mathsf T}$.
The noises transform by $U,U^{-\mathsf T}$, preserving their
pairing. Thus the substitution transforms by $U$. Internal
changes cancel upon contraction. The indicators and product
laws are invariant. The retained kernels are therefore covariant
with the draws transformed as in Section~\ref{mk:sec}. Products include the independent dummy
variables even when their incident factors have been expanded.

Here are precise conventions for grouping this sum.
Give each restoration its cluster blocks, each failure or
test difference its block, and each retained group its projected
forest. Give each old member the projection just described,
including its tag. Include the actual reads of every selected
increment, every escaping path and each support used in a
subtraction. Take a bounded neighbourhood of each of these
sets in blocks so that every local dependence and every exclusion
is included. At a restoration or failure include the whole near
calculation, at a group or an old member all its short paths.
Two objects are joined if the enlarged sets intersect. A projection
tied at several marked places is one object, with the places
identified. The constant enlargement here can be used for the
intersection graph only. The support of the resulting function
uses the blocks actually needed for its reads.

To see the factorization explicitly, on each connected part
evaluate every difference with just the changes of that part.
A near term that sees two changes joins them. A far term is
selected only if it sees a change, and it retains its entire
read. A block test omitted because its block has failed conflicts
with that failure. All tests determining the old list are local
to the failed blocks, with the fixed enlargement. If an old
cluster could join two parts, a chain of these neighbourhoods
would already join the parts. Thus the requirements to use
every old tag and to omit a removed coefficient can be applied
separately. The old choices of tags use no exclusion on their
remote reads. The choices of paths, old terms and test differences
on separate parts therefore recombine in exactly one way. Product
integration gives a gas of disjoint enlarged supports. For a
joint array this identity is a product of measures before
pairing. The log is the connected graph sum in the proof of
Lemma~\ref{ct:insert}, with repeated occurrences allowed in the
log and a separate copy of the measure per occurrence. Repetition
of a letter gives zero. Thus a cluster of the output can occur
only once even in this graph sum.

In one
part, all the selected small factors can be bounded by their
suprema. A test difference outside a fixed number of block
layers of $A\cup F$ retains $e^{-c_r t^2}$ per selected block
by the disjoint Gaussian estimate in Lemma~\ref{ct:insert}.
Indeed their coordinates miss $H^0_{A,F}$, and we have already
bounded the other factors. The choices within those layers
cost $2^{C(n+f)}$. The near odd change costs
$\exp(C_r L^4(n+f))$ by submultiplicativity. Apply
Lemma~\ref{ct:charge}, retaining the removed block event.
For given $F$ the possible old rough blocks are in a fixed
list of size $C_r f$. For $k$ such blocks the possible subsets
and partitions cost at most $2^{C_r f}$ times the weighted
count of the connected old supports. Scan
the candidate list in a fixed order. At the first unassigned
rough block choose the whole tag containing it. A tag with
old tree length $p_0$ can be specified by a doubled walk of
$p_0/L_h$ steps up to a fixed factor, recording a subset of
visited vertices. Its cost is at most $C^{1+p_0/L_h}$, including
splitting into the determined old clusters. Continue from the
next unassigned block. The bound for each fixed tag already
sums the supports. The geometric sum over the old lengths uses
at most another $u p_0/4$ from projection and a constant per
block. This argument applies with supports chosen by suprema
inside the sum. The prices have been put in the integral once,
so the remaining old cost is bounded by
\[
 \exp\{C_r f(1+L+\log^5 b_h)\}.
\]
For failed blocks close to restorations this last estimate can
be improved as follows. Keep also the event of the actual $k$
old rough blocks in Lemma~\ref{ct:charge}. The old face proof
there supplies $e^{-c b_h k}$, retaining $e^{-\chi b_h q}$
by halving the exponent. Apply this estimate before summing the
subsets. It absorbs $\Theta_{b_h}^{k/2}$ and all the charges
$C uL k$. Thus the net cost, including the extra exponential
weights on the unmarked projections, is bounded by
\begin{equation}\label{ct:net}
 \prod_{Z\in A}g_Z\,
 \exp\{C_r L^4 n-c b^{\alpha'} f_1-\chi b_h q\}.
\end{equation}
Decrease $\alpha'$ if necessary. There are only $Cn$ possible
near failure blocks. The far ones pay for the old cost even
without the improvement. At the bare short start there are
no old members. All these estimates can be used separately
on connected parts and multiplied, since the counts add.

Use the deterministic bound $b^{C_m}$ for growth if $n+q>0$
or if there is a failure. In the absence of all three use
H\"older on the product chart, with the moment estimate proved
in Lemma~\ref{ct:slots} below, dividing by the output growth.
If there are test differences use half of their Gaussian
exponent for this application of H\"older. When $n=q=0$ a
failure absorbs the deterministic power with its price.
Only parts carrying a group require a growth estimate.

Here are details of the tree summation with nonsmall factors.
A small increment has, per incident block, total majorant at
most $b^{-\theta}$ for a fixed $\theta>0$ with weight
$e^{vL k}$ on the $k$ blocks of its enlarged tree, for some
$v>0$. This follows from the walk count, \eqref{ct:incident}
and the factor $C_r L^4$, taking $v C_L$ small against
$\alpha$. For a far increment one can in addition keep
$b^{-24}$ by splitting its exponential rate before choosing
$C_L$. Test differences and far failures have the same bounds.
An escaping leg travels at least $L/100$ before it is called
long. To sum over its block labels first sum the weighted rows
with the start fixed. For a prescribed enlarged walk of $k$
blocks one can alternatively bound the sum by the row tail at
length $\max(cL,cLk-C L)$, decreasing $c$ to account for the
walk conversion. There are at most $C^k$ possible trees from
a block by the doubled walk, and at most $C_r L^4(4\dim K)$
possible starts there. For multiple escapes retain only the \emph{union} of all
escape walks at each start block. Its extra tree length is
bounded by the sum of their lengths. At fixed starts of the
generators the weighted sum over all substitutions at that
block is at most one relative to the input leg weight, and
the sum with at least one escape is at most $C_r b^{-30}$,
by $p'2^{1-p'}$ and the weighted row tail. This uses only
the number of legs starting in that block. It holds uniformly
in the monomial. For any specified union tree use half the
rate on its size before taking the supremum. Summing the
$C^k$ trees then leaves $b^{-24}$ per occupied start block.
The same device groups terms before taking suprema for the
ordinary short paths. No factor exponential in the number of
retained generators is needed.

Assign each specified
cluster an anchor block and each group its index. Treat them
as distinguished objects. Their mandatory enlarged sets
together have size at most
\[
 M=C\{m+n+q+p/(rL)\}.
\]
In this count the old removed supports are part of the fixed
regions. For the near failures assign each possible block to its
first incident restoration, with a fixed order. Their choices
and short decorations are paid by \eqref{ct:net}, with a
change of constant. For far failures the same charges fit
within half their gain. Use the projection count of
Section~\ref{ct:reads} for long extensions from either kind.
These counts can be used on a whole intersecting family.
First fix restorations, failures and the projected sets of
its extended members, including their starting blocks. The
old scan and \eqref{ct:net} bound the sum for precisely these
data by the product of the indicated bounds. It is now an
upper bound to allow the extensions independently and to
drop constraints on their endpoints. Connectivity is preserved,
since every short projection lies in its assigned enlargement
and every longer one has its own tree. A part without letters
then needs a far failure or a small increment. Root choices
on a paid tree fit a decrease of $v$.

Here are the two tree sums. Decrease $\theta$ to include the
long extensions of Section~\ref{ct:reads}. Put
$\delta=b^{-\theta/2}$ and $a(Q)=1+\delta|Q|$ on a nonempty
block set. Multiply the weight of each prescribed cluster by
$e^{-C'_r L^4|Z|}/g_Z$ and that of group $i$ by
$c_m e^{-3\delta M_i}$, where $M_i$ bounds its mandatory
size and $\sum_i M_i\le M$. At zero price use zero terms.
Take the growth power $b^{C_m}$ outside the sums when needed.
For the resulting elementary majorants $w(P)$, writing $P$
also for the enlarged support, we have
\[
 \sum_{P\cap Q\ne\varnothing} w(P)e^{2a(P)}
 \le C b^{-\theta}|Q|+C_m c_m\le a(Q).
\]
Indeed all extensions are separate small objects. For the small
objects sum at each block of $Q$, using a fraction of $v$.
A cluster with its short decorations costs at most
$e^{-L^4|Z|}$ even with this weight, by \eqref{ct:net} and
large $C'_r$. Only boundedly many prescribed clusters can meet
one block after the fixed enlargement. For the groups sum over
all their indices once, irrespective of intersection. Their
mandatory sets are fixed. Choose $c_m$ small, then the floors.

Write $W(D)$ for the summed majorant of a connected collection
of elementary objects with union $D$. For $D$ meeting $Q$
root its tree at an object meeting $Q$. Use
$a(D)\le\sum_{P\ {\rm in\ the\ tree}}a(P)$.
With weights $w(P)e^{a(P)}$ the descendants at $P$ cost at
most $e^{a(P)}$ by the depth induction of Lemma~\ref{ct:insert}
and the displayed bound. Hence
\[
 \sum_{D\cap Q\ne\varnothing} W(D)e^{a(D)}\le a(Q).
\]
The same induction now bounds the descendants of $D$ in the
logarithm by $e^{a(D)}$. Root the log tree at the collection
carrying one specified index or cluster. In the first sum for
that collection root at the object carrying this letter. Its
weight with $e^{2a}$ sums to at most one. Thus only the
discounts on the specified letters have to be undone.
This costs $\exp(C_r L^4 n+C_m+3\delta M)\prod g_Z$.
The last term in the exponent is $O_m(1)+o_r(1)p+O(n+q)$.
This argument counts overlap of distant additions also when the
underlying densities in the log are evaluated on separate copies.

Finally let $k$ count paid blocks with multiplicity, including
one per small object. A connected graph gives a walk through
the mandatory trees and these blocks, identifying the places
of one group. Thus $t+T_I+d_*$ is bounded by
$C_m(L(1+n+q+k)+p/r)$. This holds also for the farthest read
from the union of the places. Trace its part to the first
root, stopping at an identified site. Keep every winding or
failed matching path. Take $D=Lk$ for $k$ above a fixed
threshold $k_0$, and $D=0$ below. In the summation above
one may charge also $b^{\theta_1 k}$ for some $\theta_1>0$
by reducing $v,\theta$ and using the original tree rates.
To arrange the rates, reserve first the fixed factors converting
paid blocks to the unmarked tree length. Choose $u$ so small
that $v$ can exceed $u$ times all these factors even after
the two tree bounds. For the old projections this requires
only the fixed lower bound on $r_*$ in Section~\ref{ct:reads}.
Take $k_0\theta_1>13$. This gives the gain $b^{-12}$ on
$D>0$, retaining a smaller exponential rate. In the absence
of a group use $D=t$, paying the mandatory tree by $C_r L^4 n$.
For $p/r<L/C_m$ and $n=q=D=0$ all reads fit in the core by
choosing $a$ larger than the fixed overhead and $r$ large
relative to $a$. With several groups the distance is from
their union. Small objects of positive count in this core
give $C_r b^{-\zeta}$ by the spare weight. With none present
the coefficient is precisely the finite log for the common
chart, since separated empty calculations factor. Restoring
the short-path truncations costs $C_r b^{-24}$ in this
calculation. The unmarked bound closes the induction since
$C_{r_*} L^4=o(\log^5 b)$, and Lemma~\ref{ct:canonical}
then allows every fixed sufficiently large packet. This proves
the lemma.
\end{proof}

\subsection{The ordinary cumulant and the two periods}\label{ct:end}

\begin{lemma}\label{ct:slots}
Use the raw slots \eqref{ct:chart} with law given by $\gamma$ and
the independent removed frames. With the substitutions of
Lemma~\ref{ct:substitution}, localized as below, this gives the
law and the estimates of Lemma~\ref{mk:cut}\textup{(c),(d)}.
\end{lemma}

\begin{proof}
In a regular calculation the scalar marginal with the exterior
odd variables integrated can be formed first. Indeed set the
external spinors to zero and integrate the stationary pairs at
fixed link slots, expanding the remaining small even exponent.
The rooted estimate of Lemma~\ref{ct:insert}, now on the pairs
alone, gives an absolutely convergent log with incident sums
$C_r b^{-\alpha'}$ after the common stationary body is removed.
Every diagonal contraction costs at most one. Put $U=C\gamma_5$ on spin, acting identically on $K$.
Then $U^{\mathsf T}\bar C U=C$ by Lemma~\ref{fw:pf}.
All transports and all $z_i$ are real. Thus the symmetry
$\mathsf K$ of Lemma~\ref{qk:L:exact} passes to the stationary
matrices by inversion and real truncation. In particular
$\bar G=UGU^{\mathsf T}$ in \eqref{ct:noise}. Under coefficient
conjugation send $\xi,\bar\xi$ to $U\xi,U^{-\mathsf T}\bar\xi$.
This preserves the pairing and sends the substituted spinor
to $U$ times itself. Thus the translated exponent is invariant. At each real
multiple of this exponent from zero to one, the normalized
odd integral is real. The log bound excludes zero. Its ratio
to the stationary body starts at one and stays positive.

To check the stationary sign compose the interior pins first.
Their normalizations are positive, since a positive pin precision
on each colour contributes its square to the normalized Pfaffian
on four spins. At $z_i=1$ the exact remaining pivot is
$C\mathsf A$ of Theorem~\ref{fw:main}(\ref{fw:l-kernel}).
It is the product of $C$ with an accretive invertible operator.
Accretivity follows by adding the positive pin to $D_i^{\rm cl}$.
Invertibility follows from Lemma~\ref{ct:substitution}, also
for shorter bare lengths. The positive shift argument of
Lemma~\ref{fw:pf} gives strictly positive sign. Interpolation
to the truncated pivot preserves invertibility by the inverse
bound and preserves reality. Thus the
regular scalar comparison includes the odd body. For a retained
calculation one can integrate pairs off the reads first and keep
all incident contractions. The expansion in Lemma~\ref{ct:gas}
uses precisely these contractions. Contributions to the exterior
log missing all retained regions cancel. This is why the
independent slot law is used only up to an error in the normalized
calculation. No probability on odd generators is required.

For a bottom face Taylor expand its product of links at the
centre. Its scaled difference from the centre, apart from the
linear row applied to $z$, is at most
$C_r(b^{-1/2}T^2+b^{1/2-100})$. This follows by differentiating
the four exponentials in \eqref{ct:chart} and using their bounded
row sums at fixed $r$. Each linear row has bounded moments of
every fixed order, uniformly in $r$. In fact the moment generating
function of a real projection of a standard Gaussian conditioned
on a centred ball is bounded by the unrestricted one, by radial
integration of the even part of the exponential. Multiply these
bounds and use the squared row estimate of Lemma~\ref{ct:input}.
The $L^l$ norm of the weighted maximum over faces is at most
the sum of these bounds times $e^{-\mu_1 d}$, finite in four
dimensions independently of the periods. Since $b_h/b=1+O_r(1/b)$,
the deterministic centre estimate gives \eqref{mk:mom} after
increasing the floor at fixed $r$.

For the short local calculation use the elementary mean and
covariance also at the sampled raw links. This costs
$C_r b^{-\zeta}$ per row by the first derivative bound and the
inverse identity $A^{-1}-B^{-1}=A^{-1}(B-A)B^{-1}$, since each
slot moves by at most $C_r T/\sqrt b$. Here use the smooth
classical matrices only, as in \eqref{fw:Dcl}. The paths for
these substitutions can use radius instead of tree length in
this local calculation. To specify them, truncate an elementary
row at distance $D$ by using the links there and completing by
reflection in each coordinate outside it. Use the whole circle
in a direction reached at both ends and keep its sign. Take the
difference of consecutive truncations. The difference has absolute
row sum at most $C_{s_0} e^{-cD}$ by the agreement bound for the
direct matrix and the inverse identity, summing separately indices
outside the inner half of the chart. For two tori this identity
can equally be applied to an inverse row cut off in the inner
half. Its error in the other equation is the omitted tail plus
the direct-matrix difference there. A reflected field has the same
face bound, and the fixed classical domain has slack for these
completions. In the lifted comparison use the same local signs
up to the first seam not included in the common chart.

Start this telescoping at a fixed large $D_0$. For the mean keep
the first truncation as a single row. The total error of the
remaining increments is at most $C_{s_0}e^{-cD_0/2}$. Choose
$D_0$ large after the finitely many elementary lengths, then
the path rate small enough that the first read costs at most
twice its unweighted bound. Use slack in the $1/8$ estimates of
Lemma~\ref{ct:substitution}. Concatenate the paths, retaining
the noise site and both ends and charging the sum of the read
radii in output units with a fixed allowance at each end.
The geometric series in that lemma gives the required $\kappa/2$.
The raw links themselves require only the local tree changes.
Thus within $rD'/4$ of a place the links and paths of length
at most $D'/4$ read within $D'$ for $D'$ above a fixed constant.
Changing one row in a monomial costs at most the row error times
$k2^{1-k}$ for $k$ legs relative to the leg weight, after a
fixed basis allowance. H\"older and \eqref{mk:mom} apply to
products. This proves the replacement in the joint array norm.

For variation estimates remove the truncations on all normals
actually used. For sets of
at most $C_r(1+L)^C$ slots this costs at most
$C_r(1+L)^{C+4}e^{-T^2/4}$. For larger sets in the separation
estimate the same union bound costs
$C_r(|U|+|V|)(1+L)^4e^{-T^2/4}$, absorbed in
$C_r|U||V|e^{-cD'}$ for $D'\le C_* L$. The slot logarithms
in their own frames now have covariance
$\widehat M\widehat M^{\mathsf T}$ in scaled units, bounded
above and below by powers of $r$ by Lemma~\ref{ct:input}.
So are all principal restrictions by extension by zero.
For Gaussian densities with mean $m$ and covariance $\Sigma$,
differentiation along a segment gives the centred score
\[
 \dot m^{\mathsf T}\Sigma^{-1/2}z+
 \tfrac12\big(z^{\mathsf T}Bz-\Tr B\big),\qquad
 B=\Sigma^{-1/2}\dot\Sigma\Sigma^{-1/2}
\]
at a standard normal $z$. Its squared mean norm is
$|\Sigma^{-1/2}\dot m|^2+\Tr B^2/2$, by pairing. Integrate
the first absolute moment to bound variation. For separation,
interpolate to the block diagonal covariance. The cross entries
are at most $C_r e^{-cD'}$ by the row bounds. Pushing forward
to links cannot increase variation. This proves the first
assertion of (d), with the bound one for intersecting sets.

For matching, compare the chart logarithms at the same physical
links. Changing the base of one logarithm by $a$ in group distance
is a translation by its scaled displacement up to an error
$C a |z|$ at scaled coordinate $z$, with derivative error $Ca$.
Indeed apply the mean value formula twice to
$\log(\exp u\exp v)$ in a fixed small chart. A direct density
bound is useful here. Move the base along its short geodesic.
The velocity in scaled coordinates is bounded by $C\sqrt b\,a$,
its derivative by $Ca$. Cut the normal density smoothly to a
fixed smaller unscaled chart at a cost $C_r e^{-c_r b}$ per
slot. Differentiating the transported density gives the negative
divergence of density times velocity, by change of variables
against a smooth test function. Its $L^1$ norm is bounded by the
sum over moved slots of $Cr^{\mathfrak p}\sqrt b\,a$, since each coordinate
of the Gaussian score has second moment bounded by a diagonal
entry of $\Sigma^{-1}$. The cutoff derivative obeys the same
bound. For large shifts use variation at most one. Use
\eqref{ct:station}, the covariance score, and at most
$C r^4(1+R)^4$ slots in the common balls. The row tails outside
the common chart and the truncation errors cost
$Cr^{\mathfrak p} e^{-cR}+C_r b^{-\zeta}$ with a decreased rate.
Absorb the polynomial in $R$ and increase $\mathfrak p$ once. Maximal
coupling, obtained by taking the common part of the densities
first, proves \eqref{mk:match}. All added Haar variables can be
taken identical.

On a fixed box the scaled logarithms about the given linear mean
have the asserted total variation limit by this calculation and
the convergence of the centre and Hessian factor. One can also
pass to independent links of another local tree in this argument.
Retain a finite box containing the tree paths. In additive
coordinates the new independent links are a surjective linear
image of the joint slot variables, after discarding gradients.
Indeed the raw bottom tree coordinates span the quotient by
the cell interior gauges, and passing to the box quotient kills
these gauge directions. Equivalently prescribe link increments
in the box, extend by zero and clear the cell trees. Complete
the independent rows to an invertible linear map by extra rows.
On bounded scaled sets the actual change, with the extra rows,
converges in first derivatives and value to this map by the
product formula in exponential coordinates. On a fixed ball
the inverse exists for large $b$ by the lower singular value
bound and the mean value formula. Change variables in the
density there, using a smooth cutoff inside the ball, then
let the radius increase by Gaussian tails. The finite cuts and
bounds are uniform in $h$. Discarding the extra rows decreases
variation. For the spinor rows use first a fixed read radius,
then the summable path tail. Boundedness of the rows gives
convergence in all fixed coefficient moments. This proves the
local limits.
\end{proof}

\begin{theorem}\label{ct:conclusion}
Lemma~\ref{mk:cut} holds with the compatibility of
Section~\ref{ct:cover}. So Theorem~\ref{mk:imp} holds.
\end{theorem}
\begin{proof}
Use Lemmas~\ref{ct:normalized}, \ref{ct:gas} and \ref{ct:slots}.
A missing identification retains its first missed read or path,
including in a normalization term, since the connected sum kept
all vertices before subtraction. Lemma~\ref{ct:canonical} gives the partitions of
Lemma~\ref{mk:book}, whose bounds sum over supports at fixed
tag before summing over tags. Lemma~\ref{mk:period} copies
reads and tags together. Thus the estimates hold for all
seam signs.
\end{proof}

\part{One theory in a box}\label{st:part}
\section{Two starts}\label{st:starts}

The size of a box can be prescribed by two partition functions.
This choice makes the comparison of cutoffs summable using just
the first term of the drift. In particular the same equation
fixes the size on a single grid and during a change of grid.

\subsection{The normalization}

Keep $G,\pi,K$ of Section~\ref{S:setting}, with \eqref{qk:e:window}.
Write $Q$ for the unit cube with four minus signs. A box $x$ has
four positive sides in $\Z[1/3]$, no twist and any four spin signs.
Write $|x|$ for its volume. Fix a positive integer $p$.
A spacing $1/\ell$, $\ell=p3^i$, gives
$\ell x_\mu$ links on side $\mu$. For all sufficiently large $i$
these integers are multiples of the mesh $q=q_0$. Write $Z(x)$ for
the integral and put
\begin{equation}\label{st:size}
 g_\ell=\log Z(Q)-81^{-1}\log Z(3Q),\qquad
 [P]_x=\frac{\int_x P}{Z(Q)^{|x|}} .
\end{equation}
In the numerator the insertion acts on the density before integration.
In particular $[1]_x=Z(x)/Z(Q)^{|x|}$. All logarithms in
\eqref{st:size} exist at large strength. We take the solution of
$g_\ell=g$ on the increasing branch from $\beta=\infty$.

\begin{definition}\label{st:class}
Use the following starts, with common bounds on their data.
Use the same local rules on all periods, with signs inserted
only on crossing the seams.
\begin{enumerate}[nosep]
\item The link cost is $\beta A$. Here $A$ is independent of $\beta$,
belongs to Definition~\ref{def:class} with kinetic number one,
has bounded derivatives of every fixed order and is invariant under
$\sigma$. Take the site shares invariant under $\sigma$ by
averaging. Subtract the value at one. Use fixed range and uniform
bounds in that definition, including the analytic neighbourhood.
\item Use the filling of Section~\ref{S:lattice} with the same $q$
and face test. The local choices of extensions can vary. They use
independent draws in each cell, have the symmetries there and obey
the same extension bounds. Take $q$ sufficiently large, then the
face threshold sufficiently small.
\item Use the overlap of Section~\ref{S:lattice} with
$D_{\rm W}$ replaced inside its sign function by
\[
 \sum_{\mu=1}^4\sum_{a=1}^{a_*}
 \left\{\xi_a(1-(T_\mu^a+T_\mu^{*a})/2)
        +\tfrac12\gamma_\mu\eta_a(T_\mu^a-T_\mu^{*a})\right\}.
\]
Fix $a_*$. Take real $\xi,\eta$ sufficiently close to
$(1,0,\ldots,0)$ with $\sum a\eta_a=1$.
\end{enumerate}
\end{definition}

For example one can add to $W/2$ a bounded nonnegative
multiple of $\sum_p d_p^4$. The matter operator in the density satisfies
\eqref{e:GW} throughout.

\begin{theorem}[One theory in a box]\label{st:theorem}
There is $g_*$ such that the branch in \eqref{st:size} exists
and takes every value in $(g_*,\infty)$ once, for large $i$.
On it, for $g_\ell\to g\in(g_*,\infty)$,
\[
 \beta=i\delta_K+O(\log(2+i)).
\]
The divided partition functions and all divided words at separate
points have limits common to the starts of Definition~\ref{st:class}.
The limits are continuous in $g$, locally uniformly at separate
points in suitable field coordinates. On a box with at least one
minus sign the limiting partition function is positive. Thus the
ordinary means on such boxes have the same convergence.

More precisely, take the local lattice fields of
Section~\ref{st:columns}, one for each member of a homogeneous basis
of $\cV_d^{\Free}$, at mesh vertices tending to the indicated points.
There are invertible linear changes on these lists preserving the
unit, parity and the filtration by weight. They intertwine the
signed permutations with their spin lifts, spin reality, the
symmetries of \eqref{qk:e:sym} and all phases of $\mathbb T_0$
in \pref{P:chiral}. They can be chosen together
for all $d$, independently of the box, the signs, the word and the
points. Every nonzero limiting field has a nonzero pair on $Q$.
The limiting words are smooth at separate points. Each partial
derivative acts by a linear map raising the cap by one.
For each fixed finite set of boxes the positive lower bound holds
also for the periodic adjoint theory if $g_*$ is increased for that set.
\end{theorem}

The integer $p$ is fixed in comparing starts. The parameter $g$
is dimensionless. Changing $x$ allows boxes
arbitrarily large or small relative to the cube that fixes it.
In particular $[1]_{3Q}=e^{-81g}$, so different values give
different sizes. We use local spin frames throughout.

\begin{corollary}\label{st:images}
One may begin with the joint integral after any number of exact
averages, carrying each word by the same averages. One may also
change the start at each spacing within the common bounds.
\end{corollary}
\begin{proof}
The output integral of each kernel in \eqref{e:step} is one.
This preserves both numbers in \eqref{st:size}, including the
normalization of words. The estimates below are uniform in the data.
\end{proof}

\section{The joint law of two grids}\label{pa:grids}

This section and the next concern the links alone. They treat one
lattice inside a finer one with both fields kept. Write $A=W/2$ for the
energy of the coarse field. The constants are uniform in the lattice,
the sides, the twist and the exterior. Bounds for local functions on a
torus refer to cubes that embed, with the twist moved off the cube, and
the sides are large enough for the fixed ranges.

Let $X$ be on the torus $\ell N$ and $Y$ on $N$. Use the plain kernel
of \eqref{eq:kernel} with cells of odd width $\ell=3,5$.
We use the following density $M(X|Y)$. Give the faces within individual
cells the weight $\exp(-\beta t W_{\rm in}/2)$, where $t>0$ is fixed
below. For each crossing link $v$ over $e$, take the normalized density
in $v$ with exponent
\[
 -\beta t f'_v,\qquad f'_v=\tfrac12\operatorname{avg}|A v B-Y_e|^2 .
\]
The two arms are shortest coordinate paths from the first centre to
the tail and from the head to the second centre. Average independently
over orders of axes on each arm. Normalize the internal weight in
each cell as well. The crossings integrate out first, so $\int M\,\dd X=1$.
Use
\begin{equation}\label{pa:II}
 \rho_{r,B}(X,Y)=
 \{e^{-\beta W(X)/2}k_\beta(Y|X)\}^{1-r}
 M(X|Y)^r e^{-B W(Y)/2},\qquad 0\le r\le1 .
\end{equation}
At $r=0$, $B=0$ the marginal on $X$ is Wilson's weight on the finer
lattice. At $r=1$ the marginal on
$Y$ is Wilson's weight. A central change of a coarse link lifts to
the same change of all its crossings. Each word crosses once.
Consequently both end identities hold with the same twist, and every
share can be taken covariant under the lattice symmetries. Assign
a cell term to its centre and split a term on several cells equally
among them.

Set $E'_v=f'_v-\min_v f'_v$. Up to constants and normalized
one-link integrals, the cost divided by $\beta$ is
\begin{equation}\label{pa:cost}
 \Phi=(1-r)\big(W(X)/2+\sum_e E_e\big)
       +rt\big(W_{\rm in}/2+\sum_v E'_v\big)+(B/\beta) A(Y) .
\end{equation}
We work on $0\le B\le2\beta$, $1-r+B/\beta\ge1/4$.
In a tree gauge in each cell put $z_x$ equal to the sum of squared
distances of its slots to the copy $IY$ of Section~\ref{sec:indI},
counting crossings at both ends. Denote the nonnegative local terms
in \eqref{pa:cost} by $e_\alpha$. With fixed enlargements of each
neighbourhood,
\begin{equation}\label{pa:slots}
 z_x+\sum_{p'\ni x}d_{p'}(Y)^2\le C\sum_{\rm near}e_\alpha,\qquad
 e_\alpha\le C\sum_{\rm near}\big(z_x+\sum_{p'\ni x}d_{p'}(Y)^2\big).
\end{equation}
Indeed each internal slot closes a loop filled by internal faces.
For a crossing, $|v-Y_e|^2\le C(E'_v+W_{\rm in,near})$ by comparing
both arms with one and testing the minimum at $v=Y_e$.
The first bracket controls the same distance by \lref{ind:pins}(iii),
using a word through that crossing. The proof of that lemma works for
either fixed width. Four corresponding words around a face bound
its squared chord by the first bracket locally, since the resulting
fine loop has a bounded filling. More explicitly, insert one
word for each edge and telescope the four chord errors, using
bi-invariance. Contract the resulting loop by commuting successive
coordinate steps in a box of bounded size and erasing backtracks.
Each commutation costs one face chord, so Cauchy--Schwarz
bounds the squared error by the local sum of squares. The last term supplies the remaining
coefficient $B/\beta$. At the copy, each fine face is trivial or a
coarse face, and both kinds of pins have zero mismatch. The triangle
inequality on each word gives the upper bound.

\begin{lemma}\label{pa:kin}
The minimum of the quadratic part of the first two terms of
\eqref{pa:cost} in the fine slots has kinetic number $\kappa(r)$ with
\[
 \kappa(0)=1,\quad \kappa(1)=0,\qquad
 \tfrac12\le-\kappa'(r)\le\ell^2,\qquad 1-r\le\kappa(r)\le1-r/2 .
\]
\end{lemma}
\begin{proof}
The slot Hessian lies between $c$ and $C$ by \eqref{pa:slots} at
$Y=1$ (the $B$ term is independent of the slots). It has finite
range. Its inverse has exponential rows by the series in $1-H/C$
for this Hessian $H$. The minimum is smooth in $r$ and its coefficient
can be read on a constant curl by \lref{ind:coeflem}. It is concave
in $r$ by minimization of affine functions on each wave and passage
to its quadratic coefficient at zero momentum. At $r=0$ a coarse
constant curl $F$ lifts to the constant curl $F/\ell^2$. In fact
a linear potential with this curl averages to the coarse potential
up to a gradient, by the symmetry of the offsets. Adjust the gradient
at the roots and set the trees to zero. The pin then has zero
quadratic cost and the Wilson force vanishes. This solves the
stationary equation and $\ell^4\ell^{-4}=1$. At $r=1$ the copy
has zero cost. The derivative at either end is the difference of
the two costs at its minimizer. At zero the second costs at most
$C_\ell t$ in units of $|F|^2/2$, by bounded areas of the loops.
Choose $t$ with $\max_\ell C_\ell t\le1/2$. At one the first costs
$\ell^2$ in these units, since there are $\ell^2$ copies of each
coarse face. Concavity gives all the inequalities.
\end{proof}

\section{The first integral for the links}\label{pa:first}

We extend the induction of the first part to the joint law \eqref{pa:II}.
The grid of $Y$ has level zero. The links of $X$ belong to the
columns below level zero. A free cube has the joint specification
in these variables. Use \eqref{ind:weight} with the joint weight
at its base. A factor reading an absent variable is omitted,
including its normalizer. Partial cells at the boundary may be
left in the original links. In particular, a test may depend on
exterior links of both grids.

\begin{proposition}\label{pa:start}
For \eqref{pa:II} on the stated parameter set, the list of
\tref{ind:main} holds from level zero onwards, with
\[
 b_0=B+\beta\kappa(r)+O(1).
\]
The error is independent of $B$, with bounded first derivative in
$r$. At $r=1$ take $b_0=B$ and the Wilson smooth action. At $r=0$,
$B=0$, $\ell=3$ the smooth recursion can be the Wilson recursion
from its first image onwards. At $\ell=5$ the first strength at this
end is $\beta+\delta^{(5)}+O(1/\beta)$ with constant $\delta^{(5)}$.
In both cases \eqref{sev:secondeq} holds for the subsequent steps.
The constants are uniform also in $r,B$.
\end{proposition}

\subsection{The charge and the conditional fine integral}

Fix the coarse field and put tree gauges in every free cell. The
derivatives in any one link of the log of \eqref{pa:II} are bounded
at order $j\ge1$ by $C_j\beta^j$, also after integrating out any
other links. This follows by the cumulant formula of \lref{ind:pins}.
The minima subtracted in \eqref{pa:cost} cancel against the
normalizers. Up to constants, the log of a factor differs from
$-\beta e_\alpha$ by $O(\log\beta)$ by the ball estimate of that
lemma. On a fixed number of cells replacing the negative log of a
slot integral divided by $\beta$ by the minimum therefore costs
$O(\log\beta/\beta)$ uniformly. For the lower bound on the integral
use balls of radius $1/\beta$ about a minimizer.

For \textup{(Q)} suppose $Y=Z$ off $Q_s$, $s\le S$. Prescribe all
fine data off $Q_{s+m}$, and let $H(u)$ sum the costs of a minimizing
history for $Y$ in $Q_u$, assigning a centre to each term.
Replace its slots inside $Q_u$ by the copy of $Z$. At the cut the
two copies coincide. By \eqref{pa:slots}, with $a$ larger than twice
all the ranges, the minima satisfy
\[
 m_Z-m_Y\le-H(u)+C\{W(Z|Q_{u+a})+H(u+a)-H(u-a)\},
 \qquad s+a\le u\le s+m-a.
\]
Also $W(Y|Q_s)\le CH(s+a)$. This is precisely the first case of
\eqref{ind:step}, with $a_1=1$ and $\xi=0$. While
$C(H(u+a)-H(u-a))>H(u)/2$ at $u=s+(2j-1)a$, the inner sum is
at most $\theta H(u+a)$ with $\theta<1$. At the first failure use
this cut if $H(u)/4$ pays for the $Z$ energy beyond $Q_{s+2a}$.
Otherwise the initial $H(s+2a)$ is bounded by that outer energy
times $C\theta^j$, for $j\ge2$, and one uses the first cut. For
$j=1$ use it directly. If there is no failure, $H(s+2a)$ is at
most $C(S+m)^4\theta^{\lfloor m/(2a)\rfloor-2}$. Choose $m$ to
make this smaller than a prescribed multiple of $\eta$, then
$\beta$ to pay for the integrations. This gives \eqref{ind:Q}
since $b_0\asymp\beta$. The bound is independent of the extra
prescribed data, so survives their integration.

We give the two estimates for the fine integral that replace finite
range of the marginal. Use slots $v_\nu$ in logarithms relative to
the copy. Choose a small fixed $\Delta$ and then $\delta'>0$
sufficiently small. In a region with $K(Y)\le\delta'$ we may
test any slots by balls $|v_\nu|\le\Delta$. On the product of
these balls when all slots are tested, the full cost including the
Haar densities has slot Hessian between $c\beta$ and $C\beta$
in the interior, with finite range. In fact the flat Hessian has
these bounds by \eqref{pa:slots}. On a cube of fixed side $L$ enlarged by the range, gauge $Y$ to within
$C_L\delta'$ of one. The changes of the entries divided by $\beta$
are $O_L(\Delta+\delta'+1/\beta)$ by Taylor's formula. For the
normalizers, at nearby words the minimum is unique and nondegenerate
by compactness and the Hessian at coincident words. Split the
integral outside a fixed chart, where the excess is positive, and
rescale by $\beta^{-1/2}$ in the chart as in \pref{ind:stat}(a).
The normalized integrals, with the factor $\beta^{\dim G/2}$, have
bounded derivatives of every fixed order and positive lower bounds.
To compare quadratic forms restrict a variation to each translate of
the cube, extending by zero at frozen slots. Use the coordinate tree
on the local lift, restricted to the regular rectangle with its collar
at a boundary. The cell gauges act orthogonally on the slots.
Sum the bounds and divide by $L^4$. Each pair within range occurs
with relative multiplicity $1+O(1/L)$. The absolute row sums divided
by $\beta$ are bounded independently of $L$, so the error in the
lower bound is $C/L+C_L(\Delta+\delta'+1/\beta)$. Take $L$ large
first, the least period larger than twice the enlarged side, then
$\Delta,\delta'$ small and $\beta$ large.

\begin{lemma}\label{pa:hidden}
With any subset of the tests imposed, a free slot in a regular
region violates $|v_\nu|\le\Delta$ with conditional probability
at most $e^{-c\beta}$ if a fixed surrounding cube is free. Here
a slot outside the logarithm chart counts as a violation.
In two systems with common output and tests in a regular free
box, the laws of the slots in a set $D$ at distance $x$ from
its boundary differ in total variation by at most
$C|D|\beta^C e^{-cx}$. There is no upper bound on $x$.
\end{lemma}
\begin{proof}
For the first assertion let $h(u)$ sum the squared distances to
the copy in $Q_u$ about the slot. A violation gives $h(a)\ge c\Delta^2$
and $h(u)\le C(1+u)^4$. Thus $h(u+2a)\le(1+\epsilon)h(u)$
at some $u$ bounded in terms of $\epsilon,\Delta,a$, by iteration.
Reset the slots in $Q_{u+a}$ to the copy. By \eqref{pa:slots}
the decrease is at least $c h(u)-C\epsilon h(u)-C_u(\delta')^2$.
First choose $\epsilon$, then $\delta'$. Balls about the reset
values obey all tests and the preceding integral comparison, applied
conditionally off this cube and summed over the finitely many $u$,
gives the bound.

Here are details of the passage to arbitrary distances. For a cube
of radius $m$ with regular output, compare two arbitrary boundary
conditions. Test every slot in the middle three quarters of the
cube. The change in either law is at most $Cm^4e^{-c\beta}$ for
$m$ large, by the first assertion. Condition on the outer part of
this tested region, leaving the concentric cube of half radius.
Its boundary slots are small. Interpolate their values by segments.
The derivative of a mean is a covariance with a sum of boundary
forces. For a function of the slots in the central
quarter bounded in absolute value by one, first integrate these slots given the rest. The
result has derivatives bounded by $C\beta$ per adjacent slot,
zero elsewhere, by the conditional covariance formula. The boundary
force is unchanged by this integration. Applying \eqref{ind:covbound}
to the new function and the boundary force gives a bound
$C\beta^C m^C e^{-cm}$, independent of which slots were originally
tested. Small slots here are measured from the same copy in both
laws. The same argument works on boxes wrapping in some directions.
With $m=\lceil H\log\beta\rceil$, $H$ sufficiently large, the
distance for the central quarter is at most $\beta^{-10}$.

The block estimate remains true if common slots anywhere in the
cube are frozen at distances at most $t_* \ll\Delta$ from the copy.
Indeed reset only the free slots. This costs an additional
$C_u t_*^2$ in the first argument, and restriction to the free
coordinates preserves the Hessian bounds. Choose $t_*$ after the
finite list of radii for $\Delta$. Then decrease $\delta'$ so the
first assertion also holds at threshold $t_*$ without frozen slots.

Partition into blocks of side between $m$ and $2m$ (a shorter circle
is one block). Use the maximum distance of block indices. The
preceding argument with the four surrounding layers of blocks gives
error at most $\beta^{-9}$ on the centre block, increasing $H$.
As in disagreement percolation~\cite{vdBM}, reveal blocks at distance
five from the set of discrepancies, initially the exterior, coupling
maximally given the past. Count partial boundary blocks as exterior.
Use a fresh independent uniform at each block to decide disagreement.
If a block differs, add it to the set. When no unrevealed block
is at distance five, a common layer separates the deeper unrevealed
blocks, which can be taken equal by finite range. Each failure
requires either its uniform below $\beta^{-9}$ or a revealed common
slot above $t_*$ within four blocks. Thus a discrepancy deep inside
requires a chain of distinct failures, with steps at most five,
of length at least $cx/m-C$. Among $h$ such blocks choose at least
$c'h$ with disjoint five-layer neighbourhoods. Either half of these
have small uniforms or half have large slots in the first completed
sample. For a specified subset the latter probability is at most
$(Cm^4e^{-c\beta})^{\#\mathrm{subset}}$ by conditioning successively
off the disjoint neighbourhoods in the original law. No conditioning
on the exploration order enters this estimate. Summing over subsets
and at most $C^h$ chains per terminal block gives the assertion,
since $\log\beta/m$ is bounded below.
\end{proof}

\subsection{The exchange at level zero}

Use the four fields, their references and the core of
\pref{ind:exch}. At level zero allow $K\le\delta'$ on the references.
With $v$ the number of their sites, we claim
\begin{equation}\label{pa:exchange}
 \mathsf D_0\le C\beta v e^{-cG}\qquad(G\ge C).
\end{equation}
Test the slots in the core and in the first $\lfloor 3G/4\rfloor$
layers on both sides, a set $\mathsf I$. On the references continue
the tests to all slots. Use the same order on $\mathsf I$ and then
on its complement. In the chain rule for log probabilities compare
each test in $\mathsf I$ with its reference. For tests beyond, pair
the references by exchange. By \lref{pa:hidden} failures have
probabilities at most $e^{-c\beta}$ and the paired probabilities
differ by at most $C\beta^Ce^{-cG}$. Taking the geometric mean
bounds the total error by $Cv e^{-c'(\beta+G)}$.

For the tested weights use \eqref{ind:quot} with the entire joint
density in numerator and denominator and with the tested reference
slot law for $\mu_a$. Indeed the denominator cancels this density
and $\mathsf u_a$ integrates to one off $\mathsf I$. Use the same
trees in the four systems. In the common balls of slot logarithms
exchange the two independent reference samples of the sources
as in part (c) of the proof of \pref{ind:exch}. Couple the result
to the product of the two target reference laws with error at most
$Ce^{-c l_\nu}$ in slot $\nu$ at distance $l_\nu$ from the core.
To see this, the difference of the two forces divided by $\beta$
is bounded and supported within fixed distance of the core. The
Hessians divided by $\beta$ have finite range and lower bound $c$.
In Step 3 there use the weight
$e^{a l_\nu-2a d(\nu,\nu_0)}$ with $a$ small. Conjugation costs
$O(a)$ in operator norm and the weighted force difference has
bounded Euclidean norm. The differential inequality there holds
without its last error term, proving the coupling.

Outside the core enlarged by $G/4$ replace the targets by exact
exchanges. By the link derivative bound of order one this costs
at most $C\beta v e^{-cG}$ in the logarithm of the product of
ratios. The constant densities off $\mathsf I$ use balls of equal
Haar volume. All factors reading the enlarged core cancel against
the references in each ratio. The rest exchange exactly, including
the variables of integration off $\mathsf I$. Integration over the
coupling proves \eqref{pa:exchange}. This gives \textup{(E)} and
\textup{(W)} at level zero. In \eqref{ind:Drec} it adds at age $h$
at most $C\beta81^hv e^{-c3^hG_0}$ by the width estimate there.
This is absorbed in \eqref{ind:agesum} for small $c_F$ since
$\psi_b(y)\le y$ and $\beta\le C(b_h+h)$.

\subsection{The smooth part of the fine integral}

Use \eqref{ind:smchart} with $L_i$ replaced by the flat slot
Hessian of $\Phi$, and $P_i-I$ replaced by the linear stationary
displacement from the copy. The latter is minus the inverse Hessian
times the mixed derivative in slot and output coordinates relative
to the copy. It kills gradients. All kernels, also after one
$r$ derivative, have bounded exponential rows. For the logarithm
of the Hessian use the series in $1-H/C$ as in \lref{pa:kin},
whose differentiated terms have norm at most $Cj(1-c/C)^{j-1}$
and range $O(j)$. In \eqref{ind:Psi2} use $\beta\Phi$, noise
strength $\beta$, and both kinds of normalized pins with their
respective powers. Drop field independent constants. Choose the
mask radius $w$ sufficiently small, $\Delta$ sufficiently small
compared to $w$, then $t_*,\delta'$ as above with $\delta'\ll\Delta$.

We detail why the smooth estimates apply. In a frame at a parent,
at distance $u$ the links cost $C(1+u)\delta'$ by the strip estimate
of Section~\ref{sec:indI}. Products, exponentials and transport
of the kernels have the estimates of \eqref{ind:smchart} by the
same path sums, with any fixed number of derivatives. In particular
the stationary displacement has size $C\delta'$, and the residual
slot force there divided by $\beta$ is $O((\delta')^2+1/\beta)$,
since the linear term vanishes. In the unmasked noise variable
$\zeta$ the Hessian of the leading cost divided by $\beta$ differs
from the identity in exponential rows by $C(\delta'+w)$ on
$|\zeta|_\infty\le2w$, by the flat completion of the square.
For a transported product of two kernels the difference from the
transport of the product is bounded by $C\delta'$ in these rows,
by filling the two paths and absorbing the square of their lengths.
The derivatives of the normalizing terms are bounded as above.
After subtracting $|z|^2/2$ in the divided cost, the force in $z$
is therefore bounded by $C(w^2+1/\beta)$ and its derivative by
$C(w+1/(w\beta))$, since the second derivative of the radial map
costs $C/w$. The mixed derivative with $Y$ is small as well, by
the flat stationarity identity. These are the contraction and
displacement bounds in \pref{ind:stat}. The integral equation
\eqref{ind:OU} gives all the stated differentiated and agreement
estimates, with a fixed exponential rate. In particular inserting
one $r$ derivative gives bounded rows, since the unknown derivative
has the same contracting kernel and the differentiated force has
bounded rows.

Write $C_{\min}$ for the value of the first two terms of
\eqref{pa:cost} at the small stationary point. It is the minimum
in the small convex slot balls containing the point and the copy,
by the Hessian bound. Use the original shares evaluated there.
The lower bound of \eqref{pa:slots} and comparison with the copy
give the two bounds of \textup{(S3)} after addition of the $B$
term and division by $b_{\rm cl}=B+\beta\kappa$. The flat Hessian
of
\[
 \mathsf C_0=(\beta C_{\min}+B A)/b_{\rm cl}
\]
satisfies the hypotheses of \lref{ind:free}. Indeed the minimum
is the Schur complement at the quadratic level, with exponential
rows, invariant under the symmetries by uniqueness modulo the cell
gauges. Its curl coefficient is one by \lref{pa:kin}, and the lower
bound follows by linearizing \eqref{pa:slots}. Here $b_{\rm cl}\asymp
\beta$ throughout the domain.

The masked integral \eqref{ind:smrec} has action
$\beta C_{\min}+B A+J$, with $\|J\|_5+\|\partial_rJ\|_5\le C$
and $c(J)=j(r)+O(1/\beta)$. Indeed the proof of
\pref{ind:strength} at $g=0$ uses the critical value and the
second difference in $\beta^{-1/2}$ at zero of the transported
force. The stationary equation and the centred Gaussian noise
give zero first derivative of the mean there. Higher derivatives
are bounded by the differentiated contraction above and the
normalizing integrals, smooth and even in $\beta^{-1/2}$. This
argument also applies with one parameter derivative, and $B A$
comes out unchanged.

We verify the error in replacing the true integral. For fixed trees
test all actual slot logarithms in balls of radius $\Delta$ at zero.
In the masked integral impose these tests on the affine coordinates
\[
 u=(P-I)y^{[x]}+\mathsf N z
\]
with the just specified kernels. On the full tested set
$|z|_\infty\le C(\Delta+\delta')<w$ by the inverse rows, so the
two restricted integrals agree up to the dropped constants. Average
their logarithms over the trees. We claim that the difference of
the unrestricted log integrals has shares of size $Ce^{-c\beta}$
with agreement bound $Ce^{-c(\beta+L)}$ at radius $L$, and
exponentially small derivative rows through order five.

Order the tests by independent continuous marks as in
\lref{ind:losses}. For the true integral this follows for values
from \lref{pa:hidden}, by geometric means. For the masked law
the Hessian in $u$ is bounded below by $c\beta$ with exponential
rows of size $C\beta$. Its force at zero is bounded by
$C(\beta\delta'+1)$. The weighted divergence argument of
\lref{ind:slotmoment} gives
\[
 \|u_\nu\|_{2p}\le C(\delta'+\sqrt{p/\beta})
\]
with any earlier tests. Indeed in the divergence of the weighted
radial vector field times the $(p-1)$st power of its weighted
squared norm, all wall terms have the favourable sign. The weights
$e^{-a d(\nu,\cdot)}$ have bounded sum and conjugating the Hessian
by their square roots costs at most $Ca\beta$. The linear force
is absorbed by half the lower bound plus $C\beta(\delta'+1/\beta)^2$.
Taking $p=\lfloor c\Delta^2\beta\rfloor$ gives the failure bound.

For agreement, condition off $Q_{L/2}$ as in \lref{ind:losses}.
In that proof there is now no tilt. The two gradients at depth
$l$ differ in $L^2$ by at most $C\beta^C(1+\mathsf M)^C e^{-cl}$,
where $\mathsf M$ is the exponentially weighted sum of exterior
norms measured from the box. This follows by substituting the
affine inverse in the force and summing the exponential tails.
On the segment of conditional costs the moment argument adds at
most $C\mathsf M$ to the bound above, and
$\|\mathsf M\|_p\le C_p(1+L)^4$ under either original law.
Integrate the central slot first as in \lref{pa:hidden}. The
derivative of its conditional failure probability in another slot
at distance $l$ costs at most $C\beta^Ce^{-cl}$ by the mixed
Hessian bound and the conditional variance bound. Changing just
this conditional cost costs $C\beta^C(1+\mathsf M)^Ce^{-cL}$
in mean by the same interpolation. Apply \eqref{ind:covbound}
on the segment to the smoothed function and the cost difference.
The convolution gives $C\beta^C(1+L)^Ce^{-cL}$ after averaging,
as required.

At fixed $u$ the walls do not move. Each differentiated probability
through order twelve is bounded entrywise by $C\beta^C$, by
cumulants. Indeed each derivative of a cost with one specified
output link has summable rows times polynomials in local slot
norms, with bounded moments. For the true integral use the original
compact groups relative to the copy. Interpolating in a link farthest
from the test gives an exponential bound in its distance for a
first difference, by agreement. Interpolate the other derivatives
using the higher bounds as in \eqref{ind:interp}, on a slightly
smaller domain. The resulting $Ce^{-c(\beta+\max d)}$ sums in
exponential rows. This proves the claim. The masked action also
has the orders required at the start of \lref{ind:orders}.
Differentiate the force eleven times by the stationary equation,
as in that lemma. This uses only bounded derivatives on a fixed
small neighbourhood of the two types of words.

At $r=1$ the resulting $J$ is exponentially small up to constants
by the exact normalization. Subtract $rJ(1)$ from the smooth part,
transferring the same correction to the error in the log density.
At $r=0,\ell=3$ use the Wilson first step mask. If its radius
$\alpha_0\rho$ is smaller, add $1-r$ times the difference of the
two masked actions there. This too has exponentially small shares
on $K\le C'\rho$ for any fixed required $C'$ and sufficiently small
$\rho$. Indeed now the affine coordinates and the trees coincide.
Test $|z_\nu|$ at half the smaller radius in both integrals.
The divided gradient at zero is $O((C'\rho)^2+1/\beta)$, so the
same proof with balls in $z$ applies. The exponential rates in
distance here can be fixed before $\rho$ because the conjugation
bounds use only the Hessian. Only the smallness exponent in $\beta$
and the derivative constants need depend on $\rho$. The classical
critical values coincide.

With these corrections understood in $J$ put
\[
 b_0=b_{\rm cl}+c(J),\qquad g_0=J-c(J)\mathsf C_0 .
\]
The recurrence now starts with bounded $g_0$ of zero coefficient.
The estimates of \tref{ind:run} and \pref{sev:second} apply.
Indeed their initial classical estimates are the flat bounds of
\lref{ind:free}, the bounds for the higher rows and agreement,
and comparison with $W$ just proved. The force expansion uses
\lref{ind:taylorS} with this Hessian. The comparison in
\pref{sev:second} starts with an arbitrary bounded difference of
the two remainders. Parameters of the classical part are held fixed
in these statements. The constant $\delta^{(5)}$ is $j(0)$ at
width five.

\subsection{Closing the induction}

The error estimates give \textup{(D2)} directly by summation, and
\textup{(D1)} after the cut of \lref{ind:losses}, with error
$Ce^{-c\Lambda_0/16}$ on long tori. For \textup{(C1)} at zero
use \eqref{pa:exchange} with the two completions and sum the error
shares on the reference torus. This works on $K\le C'\rho$,
with the first error $C\beta n^4 e^{-cg}$ even at fixed large
$g$. For the comparison with the Wilson mask take $C'$ larger
than the constants multiplying $\rho$ in the finitely many levels
of \pref{ind:box}. The weaker \textup{(C2)} follows on this domain
as in \tref{ind:main}, using the comparison with $W$. At zero
the force of the log density is a conditional mean of a bounded
local force of size $C\beta$. Its comparison when outputs agree
uses \lref{pa:hidden}, in particular in Step 1 of the coupling
in \pref{ind:exch}.

Here are the remaining changes to the proof of \tref{ind:main}.
Use the order of Table~\ref{ind:table}, with the extra classical
choices above before $\rho$. Decrease $\rho$ so the fixed multiples
in the short histories are below $\delta'$. Enlarge the free radius
in \textup{(Q)} for the initial cut after $S,\eta$ are known.
Specifically use the initial cut through size $3^{r_0}(S+m)$
and with error $\xi$ in \eqref{ind:step0}, with $m$ as in
Table~\ref{ind:table}. Its extra width is
$O(1+r_0+\log((S+m)/\xi))$ by geometric decay against the fourth
power of the side. Thus one may increase the constant in $m$ and
then take $M$ as in the table. These widths are $O(1+\log R)$
as $R$ increases with the earlier constants fixed, so the regular
boxes still contain the required buffers. At level zero use the
original charge constants in \eqref{ind:step0}, and thereafter
the smaller ones returned by \pref{ind:charge}. In
\pref{ind:box} with $h=0$ the interpolation in Step 2 stays within
$C'\rho$ by the short string bound, even with fewer than $s+r_1$
levels. In Step 3 the separation is at least $cR$ and the first
error divided by $b_0$ is at most $C R^4e^{-cR}$ with a constant
for these finitely many levels. Enlarge $R$ to pay it. Choose the
small rates $\kappa,c_F,c_0$ in their order, allowing the smaller
exponents at the initial integral.

In \pref{ind:forget} the bottom field when $k=0$ on the good
layers has $K\le C_s\rho$ for fewer than $s$ levels and otherwise
$K\le\rho/2$. For the former use \eqref{pa:exchange} with the
reflected completion in the larger domain. In the first case of
that proof the extra error is $C_s\beta n^4e^{-cx}$, absorbed
by decreasing $c_F$ and increasing the polynomial prefactor.
In the integral over the middle layer the completed output
throughout the interpolation is in the larger domain. Its
Hessian has the bounds of \lref{ind:chart}(i) by the same
flat comparison, since there are at most $s$ levels. The
error Hessian has exponentially small rows even without a
distance cutoff by the initial integral estimate. Thus
\eqref{ind:covbound} applies there as well.
In the recursion \eqref{ind:Trec} for $k=0$ the extra error for
division $i$ is at most $C_N\beta n^4 e^{-cx/2^i}$, with $c$ free
of $N$. For $i\ge1$ multiply by $e^{-3\zeta 2^{i-1}b/4}$, the
bound for failure of the preceding division. Since
$x/2^i+b2^i\ge2\sqrt{xb}$ and $\psi_b(x)\le C\sqrt{xb}$ for
$x\ge b$, the sum, including $i=0$, is at most
$\tfrac18 e^{-c_F\psi_b(x)}$ by first decreasing $c_F$, then
$c_0$, then increasing the strength threshold. This replaces the
zero bottom error within the allowance in \eqref{ind:Trec}.
Only levels from zero up are counted in the last $N$ levels.
The extra fine variables can be retained below zero in
\textup{(W)} by the same density ratio argument of \pref{ind:whole}.
This completes the induction and proves \pref{pa:start}.

\section{The paths}\label{st:path}

The spin compression below was used for the adjoint representation
in \cite{Gluino}.
The comparison needs a path of integrals only at the bottom.
A convex combination of two logarithms at a higher level would
require taking a logarithm at a rough field.

On the same grid join $W/2$ to $A$ by the segment, at strength
$B$, and vary both arrays on their segments from the ordinary
kernel. Use the given filling.
Two different choices of filling can be joined one dimension at
a time by independent switches of probability $t$ in the cells.
Use common extension bounds at each dimension on all the admitted
boundaries. Equivalently use a common intermediate rule on these
boundaries. All the link actions on the segment satisfy
Definition~\ref{def:class} uniformly.

For the change of spacing use $A=W/2$ and the ordinary kernel
at both ends. Denote the fine links by $X$, the visible ones by $Y$.
Use the joint law \eqref{pa:II} of width three, with the parameter
$t=r$. The initial value of $B$ is zero. By \lref{pa:kin} the minimum
in the internal and crossing slots, after subtracting the pin minima,
has kinetic number
\begin{equation}\label{st:strip}
 b=\beta\chi(t)+B,\qquad
 \chi(0)=1,\quad\chi(1)=0,\quad 1/2\le-\chi'(t)\le9 ,
\end{equation}
where $\chi=\kappa$ in the notation there.
We work in $|b/\beta-1|\le1/8$, $0\le B\le2\beta$.
Indeed $\chi(t)\le 1-t/2$ gives $1-t+B/\beta\ge3/8$.
The positive estimates are those of
\pref{pa:start}. On the single grid put $b=B$.

\begin{lemma}\label{st:polar}
There is a spin factor for \eqref{pa:II}, followed by a bounded
number of intervals at $t=1$, with the following properties.
At the first end the integral is the fine integral. At the last end
it is the ordinary visible integral of strength $B$. On every draw
the spin factor is a positive scalar times a Gaussian satisfying
\eqref{e:GW} with the index formula of \tref{IX:T} for a common
integer on all pieces. Its integral is nonnegative. Its quadratic
kernel and the local shares of the logarithm of its scalar have
absolutely summable expansions with exponential weight in a tree
through their reads and endpoints. This holds also for one parameter
derivative on each smooth piece and for each fixed number of link
derivatives in the small charts.
\end{lemma}

\begin{proof}
Write $U=\Phi_\omega X$. Let $T$ send a spinor to its parallel
copies on the block of $3^4$ sites, divided by $9$, using the
group mean in Section~\ref{fw:rule} on $U$. Thus $T^*T=1$.
Use $h=d=1/3$, and put
\[
 H=D(U)+(h/d)TT^*,\quad
 A_1=d^{-1}(1-(h/d)T^*H^{-1}T),\quad
 l=\tfrac12\Tr\log H+\tfrac12\Tr_{\rm visible}\log(d I).
\]
At flat links the real part of $H$ is strictly positive on every
momentum fibre. Indeed $\Re D=D^*D/2$ and only a constant wave can
be in its kernel. That wave belongs to the range of $T$. Compactness
and \lref{IX:box}, first truncating \eqref{IX:series}, give a
uniform gap on the filled fields. Integration with the normalized
spin pin of mean $\sqrt h\,T^*\lambda$ and covariance $d C^{-1}$
gives $e^{l-\eta^{\mathsf T}CA_1\eta/2}$ by completing the square.
The sign follows along the segment from $1$ to $H$ as in
\lref{fw:spin}. With $L=\sqrt h H^{-1}T/d$ one has
$DL=\sqrt h\,TA_1$ and $\sqrt h\,T^*L=1-dA_1$.
Thus $A_1+A_1^*=(h+2d)A_1^*A_1$. Transpose and $\gamma_5$
Hermiticity pass through the formula. The two maps $L,\sqrt h T^*$
identify the kernels inversely, preserving chirality there.

Let $S_e$ be the straight word in $U$ over $e$. Choose $V_e=Y_e$
with probability a smooth cutoff in $|Y_e-S_e|^2$, one for
$|Y_e-S_e|\le q^{-2}$ and zero above $2q^{-2}$. Otherwise take
$V_e=S_e$. Make the choices independently on unoriented links.
Every face of $V$ has chord $O(q^{-2})$. On the first interval use
\begin{equation}\label{st:polarform}
 R_t=(1-t)(A_1-1)+t(D(V)-1),\quad
 D_t=1+R_t(R_t^*R_t)^{-1/2},\qquad
 e^{(1-t)l-\eta^{\mathsf T}CD_t\eta/2}.
\end{equation}

Here is the gap for the polar operation. At trivial links
$A_1^{-1}=d+hT^*D^{-1}T$ off zero. Its vector in \eqref{fw:vj}
has the sign of $\sin p_\mu$ in component $\mu$ whenever this
sine is nonzero. For $0<p_\mu<\pi$ and fixed other aliases, the
three absolute angles are $p_\mu/3,(2\pi-p_\mu)/3,(2\pi+p_\mu)/3$.
The signs alternate starting with plus. The magnitudes are
proportional to
$\cot(|u_\mu|/2)/(\omega_u+w(u)-1)$ in the notation of
\lref{fw:free}. The denominator is positive and nondecreasing
by \eqref{IX:free}. At least one choice of the other aliases
has nonzero weight. Use reflection in the other half. The vector
part of $A_1-1$ therefore points into the same orthant as that of
$D-1$. At the corners both matrices are $1$ except at zero where
both are $-1$. Consequently the squared modulus of the scalar
plus Clifford vector $R_t$ has a positive minimum. The polar
operator has only the zero at zero, with linear term
$i\gamma\cdot p$ by the principal alias.

On one grid the finite shifts preserve the transpose relation,
spin reality and the adjoint identity. The perturbation in
operator norm is bounded by
$8\sum_a(|\xi_a-\delta_{a1}|+|\eta_a-\delta_{a1}|)$
since the shifts are unitary. Hence \eqref{IX:gap} gives
a common gap on all filled fields, with a reduced constant.
At trivial links put $w=\sum_{\mu,a}\xi_a(1-\cos(ap_\mu))$
and $s_\mu=\sum_a\eta_a\sin(ap_\mu)$. Then the overlap is
\[
 1+(w-1+i\gamma\cdot s)/\sqrt{(w-1)^2+s^2}.
\]
Here $s_\mu/\sin p_\mu$ is uniformly close to one by
$|\sin(ap_\mu)|\le a|\sin p_\mu|$, and has value one at
zero by continuity. At the nonzero corners $w>1$. This proves
the unique zero and the normalized linear term. In
\eqref{IX:series} enlarge the upper spectral bound to a fixed
one for this family. Its grouped powers then have range at
most $2a_*$ times the power and the same geometric decay
with a possibly smaller rate.

On a fixed box the tree frame of $U$ makes both $U$ and $V$
close to one, since $V$ is close to the straight words. Truncate
the series and use the box argument of \lref{IX:box} again,
now for $R_t^*R_t$. In detail, truncate at fixed range with
operator error below one eighth of the flat lower bound.
Average compressions to translated cubes of a fixed large
side, using translations by whole cells. The lost boundary
entries cost at most the absolute row bound times a constant
times range over side. In each enlarged cube gauging by the
tree changes the truncated matrix from its flat value by
$o(1)$ as $q$ increases, uniformly in the choices of $V_e$.
The three errors leave half the gap. On periodic lifts test
on larger and larger unions of periods with the seam signs.
The polar factor has both adjoint symmetries by uniqueness.
Unitarity gives \eqref{e:GW}, and continuity of the integral
index on each piece gives the index at the first endpoint.
The same argument on the two array segments uses \tref{IX:T}. Positivity follows
from \lref{fw:pf}.

At $t=1$ mark each closed visible mesh cube failing the original
test on $Y$ or containing a choice of the straight word in place
of $Y_e$. Off these cubes $V=Y$. The following switches use
independent probabilities increasing from zero to one.
\begin{enumerate}[nosep]
\item Force each marked cube to be filled, keeping the other
cubes and the mesh edges of $V$.
\item With all marked cubes forced, restore the bonds of the
mesh edges to $Y$.
\item Release the forced cubes that pass the original test on
$Y$, using the links of $Y$ on release.
\item In dimensions two, three and four successively, change
the extension law to the given one.
\end{enumerate}
At each stage fill from the retained data in increasing dimension
and take the overlap on the result. On release the boundary data
on intersections of kept cubes agree. Before the last three
changes use smooth auxiliary extension densities. Indeed for
each admitted boundary choose one extension by
\lref{lem:fil-mesh}. With twice the constants its bounds hold on
a product of neighbourhoods of that boundary and that extension.
Take a finite subcover of the compact boundary set, smooth mixing
weights and smooth interior densities on those neighbourhoods.
Average over frames, $\sigma$ and gauges. Choose the constants
successively in dimension and $q$ after all these choices of
bounds. When a given law is first used its boundary already
satisfies the original bounds. On the regular domain of $Y$
no original extension is needed in these last changes.
Thus at fixed $X$ the visible derivatives on that domain act
on smooth probabilities, densities and copied links. Every
effective switch requires a nearby failed face or a discrepancy
of the original pin larger than a fixed tolerance. All switches
are idle near the small stationary history. At the two ends
integrate out respectively the two forward pins and the reverse
kernel. This gives the asserted equalities including constants.

For locality group fixed powers in \eqref{IX:series} as in
\pref{mk:initial}. Products concatenate the trees. To iterate
this argument for $1-cH$ or $1-cR_t^*R_t$ with sufficiently small
$c>0$, let $K_1$ denote the contraction, $\|K_1\|\le a_1<1$.
Truncate its presentation at tree length $M$. In the $k$th power
the discarded products cost at most $k C_1^k e^{-c_1M}$ in absolute
row and column sums. Keep the other products together for each
endpoint. They read a ball of radius $kM$ and cost at most
$C(1+kM)^4((1+a_1)/2)^k$ in those sums. Take $M$ a large
multiple of $k$, then $k$ large and finally a positive tree rate
so the combined cost is below $1/2$. The inverse, logarithm and
inverse square root series now converge in the required sums.
At any fixed order the choices of differentiated groups cost a
polynomial in their number. These arguments apply on the lift
before summing endpoints with the seam signs. A change of data
must be reached by a read.
\end{proof}

\subsection{A share of the variation}\label{st:variation}

Use the $q^4$ sites nearest each mesh vertex as a cell. Share a
face equally at its four corners and sum these shares in a cell.
Write $A_z$ for the sum of the site costs in a cell, using the
current action on a single grid and $W/2$ on the double grid.
The derivative in $B$ inserts $-A_z$ summed over cells.
For the time derivative at fixed $B$ write $J_z$ for its share
acting on the density, with any field independent constants
subtracted. Use equal shares of incident terms and diagonal
traces for scalar logarithms.

One can make each $J_z$ invariant under all of $\mathbb T_0$.
Indeed for $U_t=D_t-1$ and the cell projection $P_z$ take
\[
 B_z=(P_z\dot D_t+\dot D_tP_z)/2,\qquad
 L_z=(B_z-U_t B_z^*U_t)/2 .
\]
The sum is $\dot D_t$ by unitarity. Each $L_z$ is the derivative
of the unitary polar factor of $U_t+sB_z$ at zero. This curve
preserves the transpose and spin adjoint symmetries and the index.
The matrices commute with the piece projections. Apply
\lref{CH:L4} on this curve to the symmetric generators in
\eqref{qk:e:Gtheta} and differentiate the resulting phase
identity. The vector factors commute with the curve. This proves the assertion for
the quadratic insertion $-\eta^{\mathsf T}CL_z\eta/2$. Use the
same division for a change of the arrays. For a switch subtract the two
whole densities with its choice fixed. Both satisfy the same
phase identities for $\mathbb T_0$ by the index formula. Average shares about the
cell centre over the lattice symmetries. All shares preserve the
colour symmetries of \eqref{qk:e:sym} and spin reality.

\section{The first integral with matter}\label{st:first}

We record the entrance estimates. A level counts visible steps only.
At a double grid, level zero includes integration of $X$.
Use \eqref{e:step} from level zero on.

\begin{lemma}\label{st:entrance}
On the paths of Section~\ref{st:path}, put $b_0=b$, $a_0=1$.
There are continuous choices of the strengths and spin factors up
to each admissible end, common to all signs and periods. They
agree at junctions and at the ordinary visible endpoint. Uniformly
on the paths, in the range of Section~\ref{fw:list},
\begin{equation}\label{st:age}
 b_{j+1}-b_j=-\delta_K+O(\theta^j+b_j^{-1}),\qquad
 |a_j-1|+|z_j-1|\le C/b_j,\qquad
 b_h\ge b_j+\delta_K(j-h)/2-C\quad(h\le j).
\end{equation}
Use the maximum over the real isotypic parts.
The regular form and bounds \eqref{fw:reg} to \eqref{fw:rows}
hold with the classical minimum and spin kernel of the start.
The two subtracted moments of the core remainders may have size
$b_j^{-6}$ after the first step. The constant in \eqref{fw:eps}
starts with $d_0+O(e^{-\gamma n_0})$, $|d_0|\le C\log b$.
The full insertion theorem \ref{mat:insertions} holds with the
corresponding free laws. The link marginal is nonnegative.

The insertions $b A_z$, $J_z$ modulo numbers, and the columns
specified below enter as full marks of bounded cost. Products
have the partition expansion \eqref{e:fl-join} at entrance,
with exponential bounds in the original distances and the
common restriction estimate of \lref{mk:period}. This includes
one time derivative of a column at fixed $B$, or $b$ times its
$B$ derivative. At the first end of \eqref{pa:II} a physical
column also has a bounded local representative on the fine grid
with the same estimates for separated products.
\end{lemma}

\subsection{The classical and positive estimates}

\begin{proof}[Proof of the density assertions of \lref{st:entrance}]
At one grid the positive start is $e^{-b A}$. On two grids use
\eqref{pa:II}. The comparisons below use the same positive
start as the density under consideration. For the first use
\tref{ind:main}. For the second use
\pref{pa:start}, omitting a whole
normalized factor if an argument is absent. Its smooth coefficient
is $b+O(1)$. Bring it to $b$ by a bounded multiple of $W/2$.
At later levels make the adjustment of \eqref{fw:m}.
The proof of \pref{fw:mchain} applies with this initial condition.
Indeed the initial smooth remainder is bounded, and the extra
source is a bounded multiple of $W/2-\mathsf C_j$. Its kinetic
number is zero. Each new face cancels in exchange, leaves the
difference (D) unchanged and adds $O(1/b_j)$ per site in (Q).
In a fixed number of steps the conditional Hessian changes by
bounded finite range terms. The estimates at the hidden end
conditional on $Y$ are unchanged. In the site sum for
\eqref{fw:ext} the last hidden exchange has an additional cost
at most $C\beta^C e^{-cD}$ per slot at distance $D$ by the
same proposition. Summing over a band about $n$ blocks costs
at most $C n L^4\beta^C e^{-cD/2}$ starting at distance $D$.
Thus the summation over ages of Section~\ref{fw:secB} still applies.
At level zero on two grids use the restricted ratio of
Section~\ref{ct:prices}, keeping the hidden slots in both
integrals. The exchange estimate just given on the free band
yields \eqref{ct:price}. With (P1) this gives \lref{ct:normalized}.
On one grid use the ratio of the changed local costs. The
exterior moment bound (X) gives the same price estimate as
in \pref{mk:initial}.

Let $v$ be the hidden tree slots relative to the copy, and
$\beta\Phi(v,Y)$ the leading cost of \eqref{pa:II} with
the minima of the pins subtracted at their current arguments.
Write $d(Y)$ for the small stationary solution, $H=\Phi_{vv}(d,Y)$.
Use $\mathsf C_0=(\beta/b)\Phi(d,Y)$ and the spin operator of
\lref{st:polar} at $d,Y$. In the single grid case these data
are just $A$ and the chosen overlap. The slot inequalities of
\lref{pa:kin} and \pref{pa:start}
bound $H$ above and below by positive constants. It has fixed
range. Expanding in $1-H/C$ gives exponential rows for the
inverse, also for the averaged Hessian between nearby sections.
The force at the copy is bounded by the maximum nearby chord,
up to a constant, by commuting the steps in each word.
Hence the stationary displacement is $O(K(Y))$. The identity
$\partial d=-H^{-1}\Phi_{v\partial}$ gives exponential derivative
rows at every fixed order by differentiation. Agreement follows
by putting the differences outside a common box on the right
of the equation with the averaged Hessian. Thus on a sufficiently
small chart every original test passes. In a tree frame the
difference of a walk from its flat reading with the endpoint
transport costs $C(1+l)^2K(Y)$ for length $l$, by the derivative
bound and the areas of the path comparisons. Use the absolute
bound when this product is large. This proves \eqref{fw:curved}
at entrance, with periodization by the signs.

The free spin symbol has the hypotheses used in \lref{fw:free}.
Indeed its inverse is $1/2-i\gamma\cdot v$ with $v$ odd, the
only pole is the principal one, and the symbol is analytic in a
common strip by \lref{st:polar}. In \eqref{fw:vj} the nonprincipal
terms use only $|v(u)|\le C/|u|$ in a small cone about the real
zone. For the principal one invert using the analytic matrix
$l D_0^0(p/l)/F_0^2$ and the bounded remaining part of the inverse.
This gives \eqref{fw:Mk} and the same pole cancellations.
The free symbols converge geometrically to the same limit.
For $0<|k|\le\sqrt l$ the error of replacing
$l^{-1}D_0^0(u_k)^{-1}$ by
$(i\gamma\cdot(p+2\pi k))^{-1}$ is $O(l^{-1})$,
and the relative denominator error in $F_k$ is $O(l^{-1})$.
The tail of squared filters is $O(l^{-1/2})$.
At $k=0$ compare the analytic matrices before inverting back.
The estimates hold in a smaller strip. The free link Hessian
is comparable to the curl form by the slot inequalities and the
copy, with leading coefficient one by \eqref{st:strip}.
Consequently \lref{ind:free} and \lref{fw:centre} apply.
The proofs of \lref{fw:curvedA} and \eqref{fw:resolv} now give
the curved bounds. In \lref{fw:classlim} compare with the ordinary
start at the same depth. The two link centres converge together
by Part I, and the difference of the two free spin kernels has
vanishing value and slope at zero. The mixed inverse identity
and \lref{fw:twoleg} therefore give the same contraction.
In particular the limiting stationary coefficient is the one of
\pref{fw:number}, with $\Tr_{\KC}$ over all the pieces.

\subsection*{The extra slots}

We verify the initial calculation for the logarithm and the
cover. This is needed also when the first visible packet is too
short to apply the price for an old block. At every such length
include the original integration in the packet. For a single grid
the only change to \pref{mk:initial} is to put $b A$ in the
positive cost. No term of its fixed range meets edits from two
distinct clusters at large floor. On a double grid append the
hidden slots at the fine end of the triangular chart. For visible
variation $u$ and hidden variation $v$ the quadratic form at the
minimum, in units of $b$, is
\[
 \mathsf C_0''[u,u]+(\beta/b)
 (v-d_Yu)^{\mathsf T}H(v-d_Yu).
\]
Thus the additional factor and inverse have bounded exponential
rows and columns. The scaled comparison \eqref{ct:station} follows
by applying these rows to the chords. In the tree at the anchor
the displacement of the copy on a ball of radius $m$ is bounded
by $C(1+m)^2$ times the largest chord there. Sum over shells
with the exponential tail, taking $\mu_1$ small. On a shell
where this bound exceeds the chart margin use the absolute bound
instead, paid for by the same weighted maximum of chords.
This also gives the linear stationary reading on bounded scaled
data.

For the failure estimate use
\lref{pa:hidden} on a box of radius
$6D$, $D=\lceil C_0\log b\rceil$. Except at cost
$CD^4e^{-cb}$ the slots through $4D$ are inside the fixed
tolerance of the stationary section. Hold the exterior of $2D$
there. In these balls the cost $J$ has Hessian between $cb$ and
$Cb$ of fixed range, by the bound on $H$ and the bounded second
derivatives of the remaining normalizations. Its gradient at
the section is bounded except for $O(b)$ within fixed range
of the boundary. For displacements $u_i$ and
$w_i=e^{-\sigma d(i,0)}$ this gives, for small $\sigma,\tau>0$,
\[
 \sum_i w_i u_i\cdot\partial_i
   (J-\tau b\textstyle\sum_i w_i|u_i|^2)
 \ge c' b\sum_i w_i |u_i|^2-C .
\]
Conjugating by $\sqrt w$ costs $O(\sigma b)$ and
$b\sum_{\partial}w_i\le1$ for $C_0$ large. Integrate by parts
on the balls, where the outward flux is nonnegative. The tilted
mean of $b\sum w_i|u_i|^2$ is bounded. Integration in $\tau$
bounds the chance of $|u_0|> b^{-1/2+1/48}$ by
$Ce^{-c b^{1/24}}$. For a fixed preceding string use
\lref{fr:fail} with the same smaller displacement exponent
in its tilted bound, then the Lipschitz estimate for $d$.
Summing over a block proves the shrinking estimate used in
\lref{ct:charge}. Circular directions require no boundary term.

Here are the changes in \lref{fr:station}. On the product chart
the hidden leading cost loses its constant at the minimum and its
quadratic part to the Gaussian. Its linear part vanishes. The
remainder costs $C b^{-1/2}T^3$ per site for $T=b^{1/16}$.
The changes in $(1-t)l$, the pair and the remaining normalizers
cost $C b^{-1/2}T$ in the same sums, with a constant for each
fixed packet. These bounds follow by Taylor's formula with the
stationary rows above. For the discarded terms use the walks of
\lref{st:polar}. A tree of length $l$ visits at most $C(1+l/J_0)$
cells of scale $J_0=\lceil A_0\log b\rceil$, by walking it twice
in pieces of length $J_0/4$. Thus the cuts, with derivatives,
cost $b^{-5P}$ by increasing $A_0$ before choosing the cell
rate. The short increments fit $b^{-1/5}$ with the weights of
\lref{fr:station}. Through twelve derivatives the polynomial
allowance there suffices, by the product rule on the original
normalized pins. The new stationary scalar consists of the
hidden Hessian determinant, Haar and pin normalizers and
$-(1-t)l$ at the section. After removal of dimension constants
it has bounded derivative sums and agreement. In the proof of
\lref{fr:orders} the first noise terms are odd and every product
of two increments costs $C/b$ in fixed moments. This gives
bounded scalar correction, and pair correction and higher terms
of order $1/b$, also for the hidden integral alone. There are
only quadratic spin terms before that integral.

On failed blocks and restored regions leave the joint positive
weight \eqref{pa:II} intact in \eqref{ct:likelihood}.
The changed short odd and log scalar terms cost
$C_r L^4(n+f)$ in the exponent for $n$ restored and $f$ failed
blocks. Indeed each changed read visits the enlarged region and
the absolute sums per site are bounded. Integrate all draws
once. On a regular visible argument the auxiliary probabilities
and extension densities can be differentiated on their compact
supports. A derivative replaces at most twelve local factors by
bounded signed measures with the same extension bounds. Integrate
their absolute values at fixed links. The positive comparison
is independent of those draws. Thus this operation also costs
only the polynomial allowance and a fixed enlargement of the
reads. No likelihood for a spin integral is required.

Specifically \lref{ct:charge} and \lref{fr:charge} give, up to
the product of the prescribed prices,
\[
 \exp\{C_r L^4(n+f)-c b^{\alpha'} f_1-\chi b_h k\}
\]
with $\alpha'>0$, $f_1$ as in \eqref{ct:charged},
$k=0$ at a bare start, and $k$ the number of required old
blocks at a later cover entrance $h$. For the latter, the
oscillation assumption of \lref{ct:input}(i) follows as in
Section~\ref{ct:positive} since the two scalar actions have the
same leading minimum. The positive law includes all the hidden
slots. Hence (P2) at age $r_0$ holds at every output and gives
the last term. These are precisely the bounds for
\pref{fw:gas} and \lref{ct:gas}. At a short bare length the
original spin terms have bounded degree and summable walks, so
no contraction of an entering leg is needed there. At length
zero on a double grid the visible spinor is unchanged. In
\eqref{ct:log} use the actual quiet argument for the logarithm
and the common repair for the restored coefficients. This proves
the initial cover with cost $\exp(C_rL^4 n)$ times the prices
and the estimate \eqref{fw:longc} for the regular remainder.
For longer packets the preceding estimates supply the hypotheses
of the same two connected sums with the entering cover.
Use \lref{ct:canonical} before regrouping tags. In
particular no estimate sums the price of a single old place
over all its possible descendants.

\subsection*{Choosing continuous coefficients}

Use the following slight change to \eqref{fw:newcore}. For the
output at $j\ge1$ do the last spin pin with factor one. On periodic
cubes with side $N$ a multiple of $q$ between $u=b_{j-1}$ and
$2u$, take the full negative logarithm at trivial links and its
link derivatives. Average the rows over their origins. Take the
coefficient of $p_1^2$ in the transverse $22$ entry of the scalar
Hessian in a unit colour direction, and that of $i\gamma_1 p_1$
by normalized projection in each pair symbol. In both moments
keep displacements below $N/4$. Average the answers with weights
proportional to $\varphi(N/u)$ for a nonnegative smooth function supported in
$(1,2)$ and positive on $[5/4,7/4]$. Use the scalar answer as
$b_j$ and the pair answers as $z_{j-1,\alpha}$, by \eqref{fw:scale}.
The cubes and all their ancestors fit the enlargement of
\lref{fr:order}. These are continuous readings. The scalar
derivatives act on the last link kernel only. The pair reading
uses no link derivative. All integrals are finite, the bodies at
one positive by \pref{fw:log}, and the normalized kernels depend
continuously on their strength by bounded integration locally at
each positive value. Neither the cell division nor a cut occurs
in these definitions.

For precision about induction, first calculate the short cores
at the trial end as in Section~\ref{fw:secF}. With their proposed
strength and rescaling one can apply the comparison estimates
above and \pref{fw:log}, using the slack in \lref{fr:order}.
The proposed and actual moments differ by $O(u^{-P+4})$.
Indeed the compact rules fit wholly within the cube and their
moments are the infinite ones by \lref{ind:coeflem} and
\eqref{qk:e:jets}. For the long remainder use \eqref{fw:longc}
and two powers of the side. The trial comparison can now be
changed to the actual one. Its last face factor changes by this
same order in the logarithm per face, and the prices by at most
$\exp(Cu^{-P+4} L^4 |Z|)$ for a cluster $Z$. The estimates
have room for this factor, or one can simply repeat the cover
with the actual comparison. Spin rescaling uses the spare leg
radius in \pref{fw:smooth}.

The two vanishing moments used in \lref{fw:slope},
\pref{fw:bounds} and \lref{fw:onepacket} now cost
$O_r(u^{-P+4})$ in their right sides. To see this, subtract
these multiples of the two unit stencils $W/2$ and $\mathsf s$
of \lref{fw:twoleg} before applying the contractions and
bound their images by the fixed length estimates.
At the first finitely many ends, including the hidden entrance,
use the bare calculation above for both lengths, with no
vanishing moment required of the hidden correction. In particular
the mass is $O_r(1/b)$ there. Until the mesh divides $3^j$
only the translations preserving the mesh are used for the
full law. On the passing chart the short rules are translation
invariant since all filling tests are idle. Put the mesh dependent
errors in the long terms by the failure estimate. Take $s_0$
larger than $\log_3 q$ before choosing the chart sizes.
At every subsequent entrance
the mesh divides $3^j$ and \lref{qk:L:stepmass} applies without
change, since \lref{st:polar} and \lref{CH:L5} give the full
rotation identity. This bounds the mass by the higher terms
plus $b_j^{-6}$. Thus the order of choices in \lref{fr:order}
closes the induction. Additivity and the common limiting
coefficient give \eqref{st:age}, absorbing any bounded initial
string into $C\theta^j$. The comparison uses bounded $c_j$
exactly as in that lemma. The argument gives a next step while
the entering strength has a fixed margin above the floor.

For the constants use Section~\ref{fr:capped}, including the
hidden integral at $j=0$. Its dimension constants are independent
of the box and of size $O(\log b)$ per site. Its remaining
stationary traces and short cumulants have the same exponential
agreement by the row bounds above. The discarded terms have
\eqref{fw:longc}. This proves the asserted initial error and
\eqref{fw:eps}. At fixed volume the regular factors after removal
of the leading action and the constant are equicontinuous by
the derivative estimates. Finally the spin pins integrate to one
and the original marginal is nonnegative on every draw.
\end{proof}

\subsection{The local columns}\label{st:columns}

Use $\mathsf E_d$ of Section~\ref{mk:rows}. Choose
a homogeneous basis adapted to the source ideal. The following
operators at a mesh vertex represent it. Their physical part
represents $\cV_d^{\Free}$. We include the unit.

Use finite differences of $\sqrt b$ times the Lie algebra
projection of $Y_p-1$ and of
$a=\eta+C^{-1}\partial_\eta/2$, transported to the vertex.
On the single grid $\eta$ is the original spinor.
Use invariant contractions and Wick order the linear stencils
before adding transports. For the spin covariance subtract
$C^{-1}/2$ from the free covariance. In fact
$a=e^{-\mathsf H_0/4}\eta e^{\mathsf H_0/4}$ by the
anticommutators. Thus
\begin{equation}\label{st:transpose}
 \int f(a)P\,d\eta=\int(e^{\mathsf H_0/4}f)(\eta)P\,d\eta .
\end{equation}
It factors on disjoint supports. Use homogeneous leading
coordinates dual to the free solutions of \lref{mk:jets}.
Differences of order $k$ vanish on polynomials of smaller
degree and give the ordinary derivatives in degree $k$.
The leading spin and curvature coordinates therefore have fixed
lifts, independent of the lower order terms in those solutions.
For the squared curvature use
\[
 F=2q^{-4}(b A_z-\text{free constant})
\]
where the constant is the free mean of the quadratic term.
This stencil has coefficient one on constant curl by the
kinetic normalization. Average the lifts of the whole list
equivariantly under the lattice symmetries, spin reality and
the colour symmetries. Use also the actions of $\mathbb T_0$. The subtracted
covariance for $a$ pairs opposite chiralities with dual colours
by \eqref{e:GW}. Hence Wick ordering preserves the phases.
Conjugation by $\mathsf R_0^\theta$ acts on the operators
as on their letters by \cref{CH:O}. All these actions generate
a compact group on the letters, taking the closure in the
unitary and antiunitary matrices. They preserve the splitting
into physical jets and equations at leading order on source-free
jets, so averaging the physical stencils preserves their diagonal
on these jets. For spin equations use the dual action on the
outer derivative.

For an equation column select one source in its tensor. Put
a derivative on the outside of the remaining ordered expression
times the density. Use $-C^{-1}\partial_\eta$ for a spin source
and $-b^{-1/2}$ times a left link derivative for a link source.
Use the corresponding difference for a slope and put all
transports inside. Other sources use their leading difference
stencils. For a link derivative put a smooth cutoff inside,
one near trivial data and zero unless all affected filling tests
and choices of the original words are idle in a fixed enlarged
neighbourhood. In \eqref{pa:II} this includes fine faces
and pin discrepancies. Take these derivatives before integrating
the hidden variables. Such columns integrate to zero at disjoint
supports by Haar and Berezin integration. Through four the
invariant spin equations can be taken as
$\mathcal K_\alpha=\sum_{i\in K_\alpha}\partial_i a_i$ at
the vertex, summing over spins as well.

\begin{proof}[Proof of the insertion assertions of \lref{st:entrance}]
The visible integration satisfies \lref{ct:input} by the
positive and stationary estimates just proved. The hypotheses
on the free kernels in \lref{mk:flat} follow from the free
bounds above. In particular the inverse symbols are bounded
by $C/|p|^2$ on transverse potentials and $C/|p|$ on spinors.
After the leading homogeneous terms are removed the curl and
spin covariances have derivatives of order $k$ of size
$O(|p|^{1-k})$ and $O(|p|^{-k})$, by differentiating the
analytic symbols on annuli. This gives the same free comparison.
Source pullbacks involve only the visible pins.
Thus \lref{ct:gas}, \lref{ct:slots} and \tref{mk:imp} give
the insertion theorem. The extra fixed slots at a bare length
have the triangular factor above. In particular all the
statements with retained regions use the same full comparison
with their old prices.

For the entrance, attach a square-zero letter to each operator
and apply the ordered operators on each draw. For a switch
differentiate by fixing the two choices and subtracting. Use
\eqref{ct:log} before extracting the letters. A spin derivative
on a Gaussian fixes one endpoint of a walk. A scaled first
link derivative of the leading cost is bounded by a local sum
of scaled chords and pin discrepancies. Indeed it vanishes at
coincidence and the derivative of a minimum is the partial
derivative there. Higher scaled derivatives of order $k\ge2$
cost $C_k b^{1-k/2}$. Subtracted scalar normalizers have bounded
derivatives on the chart. The time derivative of the link
cost, modulo constants, costs a constant times one plus squares
of those scaled sizes. The same holds for $b A_z$.
On the stationary chart each such size at distance $m$ has
every fixed moment in root mean power bounded by
$C e^{C\mu_1 m}(1+\mathsf x_z)$, by the shell estimate above
and the bounded noise rows. The free Wick constants and their
parameter derivatives are bounded by the two integrable symbol
bounds, since the leading symbols are fixed. This proves the
growth bounds after summing the walks. For agreement, change
the centre and the rows on the common noises. Their difference
has exponential decay with a fixed power of the scaled sizes.
The logarithmic delay of \eqref{e:mark-quiet} absorbs this power.
For the leg test cut the walks reaching the specified distance.

At a failed block a fixed number of roots costs at most
$C b^C$ times the walk bounds. This fits the failure exponential
or the allowance $\exp(C L^4 n)$ at a nonempty tag.
On the independent chart, cutting every root and its noise rows
at distance $D$ costs $Ce^{-cD}$ in fixed moments with growth.
Across a split at distance greater than $3D$ the cut cumulant
vanishes. Take one third of the longest tree edge with a fixed
margin. This proves the join bound for the principal cumulant.
Through distances $C_m L$ the power gain of \lref{ct:gas}
pays the same estimate at a smaller rate, and beyond these
distances use the paid trees of \lref{mk:book}. A missed read
on a common lift is paid in exactly this sum. At smaller radii
combine the agreement bound with the size bound as in
\lref{mk:period}. This proves the stated entrance bounds,
including products with a variation acting first on the density.
At a single grid the same computation omits the hidden noises
and uses the subset differences of \pref{mk:initial}.

On bounded scaled data the entrance rows tend to the Gaussian
readings by the fixed ball argument of \lref{mk:lim}. In the
shifted mean $a$ reads $\psi-D_0^0\psi/2$ and the second term
raises weight. Wick ordering cancels internal contractions.
Integration by parts in a shifted Gaussian turns the selected
outer derivative into the source times the mean of the remaining
expression. For instance
$\E((H(X+u))_i f(X+u)-\partial_i f(X+u))=(Hu)_i\E f(X+u)$
for precision $H$. The exterior product rule gives the spin
formula with the sign of the selected slot. Thus the row matrix
is triangular with identity diagonal up to $o(1)$, in compatible
normalizations of the sources. For a hidden derivative the
precision is the Schur form, since the derivative is outside
the hidden integral. On a double grid the curvature coefficient
of $J_z$ is
\begin{equation}\label{st:speed}
 -q^4\beta\chi'(t)/(2b)
\end{equation}
in the free limit, and zero on the switches. Indeed the
conditional mean of a quadratic cost is its value at the
minimum plus a number. Its summed variation there is the
variation of the minimum by stationarity. A constant curl gives
equal payments per cell by translation up to gauge. The log
scalar and spin variation at fixed scaled data read only flat
links to leading order. On a single grid the coefficient is zero
since the kinetic number is constant.

Finally \eqref{st:transpose} pulls $a$ back at the fine end
to $\sqrt h\,T^*a_{\rm fine}$ inside the word. Each contraction
has subtraction $1/2-d=h/2$. The factors of the ordinary link
pin that meet disjoint stencils integrate separately. Their
scaled displacements from their modes have bounded moments by
the quadratic pin estimate on quiet data. Their modes differ
from the straight words by a bounded sum of chords. Elsewhere
use the polynomial bound in the initial tag estimate, keeping
shared draws together. This gives bounded entrance cost on
the fine side, with support enlarged by a fixed amount.
\end{proof}

\section{The two cubes}\label{st:cubes}

Put $d_G=\dim G$, $\iota=\one_{\{G=\SU(2)\}}$ up to isomorphism.
For $V$ sites put
\[
 p(V)=(3V-1)d_G/2,\qquad H_V(u)=u^{-p(V)}(\log u)^\iota,
 \qquad \mathfrak e_j=\sum_{h=0}^j81^{-h}d_h .
\]
Use the constants of \eqref{fw:eps} and \lref{st:entrance}.
In the following estimates remove $\exp(\mathfrak e_j|\Lambda_0|)$ from
every integral on its own torus.

\begin{lemma}\label{st:last}
On any fixed terminal grid of $V$ sites with four minus signs,
as $u=b_j\to\infty$, the remaining integral is comparable to
$H_V(u)$ and
\begin{equation}\label{st:virial}
 \langle u\mathsf C_j(Y^\natural)\rangle=p(V)+o(1).
\end{equation}
Here brackets with angles divide by the integral on the same box.
Bounded stars have bounded normalized integrals there. On bounded
terminal grids at strengths in a compact interval above the floor,
the integrals of bounded stars after the volume subtraction are
bounded for every sign. The constants may depend on the grids.
\end{lemma}

\begin{proof}
By \eqref{fw:eps} the error per last site at one costs at most
$C\sum_{a\ge0}81^a e^{-c3^a n}$ for least side $n$.
On the regular domain used for the repair the remaining density
has the form
\[
 e^{-u\mathsf C_j(Y)}\mathcal B_j(Y,\lambda),\qquad
 c W\le\mathsf C_j\le C W .
\]
The bounds follow from (S3) by taking the classical limit and
repeating on covers of increasing side. The unique stationary
section repeats, so the error per site disappears. The factors
$\mathcal B_j$ are bounded and equicontinuous there, with bodies
bounded below, by \lref{st:entrance}. The same comparison with
the leading exponential holds for $m_j/m_j(1)$ by (S),(D).
At bounded strength the individual prices are bounded. Indeed
the derivative of the log of the last positive kernel in a link
is bounded by $C u$, also with absent exterior. At entrance use
the conditional mean of the joint derivative. There are boundedly
many links. At large $u$ the integral of the repaired comparison
times all the prices over nonempty lists is exponentially small.
By \lref{mk:cut}(a) it is at most $C_V e^{-cu}$ times the total
in that estimate, whose empty part divided by $m_j(1)$ is bounded.
Absorb. For the density with insertions sum over the bounded
number of partitions of the list using \eqref{e:mark-rough}.
The cost $\exp(C_V\log^5 u)$ and the growth powers are absorbed
in half the exponential. This argument works for every sign.

We give the volume calculation, including the effect of the
centre on the spin integral.
In a tree gauge of ordered coordinate paths retain the four
axis holonomies $U_i$ and divide the remaining $3(V-1)$ free
links by the copy having just these seam values. Call the
quotients $Y_e'$. Haar measure is unchanged. At fixed grid
\[
 W\asymp_V \sum_e |1-Y_e'|^2+
                  \sum_{i<k}|1-U_i U_k U_i^{-1}U_k^{-1}|^2 .
\]
Indeed each quotient loop and each commutator lifts to a closed
loop after cancellation of the winding. Commuting adjacent steps
bounds its chord by a finite sum of face chords. For the reverse
bound replace each link of a face by the copy.

For the four holonomies the integral with cost $u$ times the
second sum is comparable to $u^{-d_G}(\log u)^\iota$ and
concentrates at the central tuples. Here are details. Around a
commuting tuple let $\mathfrak k$ be its infinitesimal centralizer,
$k=\dim\mathfrak k$ and $z=\dim Z(\mathfrak k)$. Apart from
conjugation parameters there are $X_i\in\mathfrak k$ and
$3(d_G-k)$ transverse variables $y$. The cost without $u$ is
comparable to
\[
 |y|^2+\sum_{i<l}|[X_i,X_l]|^2 .
\]
In fact on $\mathfrak k^\perp$ the linearized commutators are
$D_i y_l-D_l y_i$, $D_i=\operatorname{Ad}(U_i)-1$.
On simultaneous eigenspaces the kernel is the conjugation
direction. Choose a complement. Its projection to perpendicular
outputs has a lower bound by the differential on a small chart,
since these outputs vanish at $y=0$. There the remaining outputs
are comparable to the brackets by the exponential map and
$(e^{\ad X}-1)Z=(1+O(|X|))[X,Z]$. Their change costs $O(|y|)$.
The same charts apply to commuting algebra tuples with
$D_i=\ad X_i$.

For a proper centralizer $d_G-k\ge2z$, strictly in rank greater
than one. The centre acts faithfully on the complement by commuting
skew matrices. Equality would give $z$ rotation planes with
independent weights. The derived algebra of $\mathfrak k$ then
acts trivially there and hence is an ideal, thus zero. Distinct
planes commute by addition of weights. Each plane with its
brackets generates an ideal commuting with the others, by
Jacobi. Simplicity leaves one plane and one central direction.
On an algebra annulus $1/2\le |X|\le1$ all centralizers are
proper. Induction on dimension, integrating the transverse
variables and the smaller simple ideals of $\mathfrak k$, bounds
each chart by
$C u^{-3(d_G-k)/2-(k-z)}(1+\log u)^C$.
In rank one the algebra annulus has order $u^{-3}$ by the
same charts with $k=z=1$, including a lower bound on one chart.
In higher rank the upper bound is $O(u^{-d_G-c})$.
A finite cover suffices outside an exponentially small remainder.
On a dyadic shell of radius $s$ replace $u$ by $us^4$ and
multiply by $s^{4d_G}$. Summing to $s=u^{-1/4}$ and including
the inner ball proves the assertion in an algebra ball.
The group charts now give the stated concentration, also for
commuting tuples outside a common torus.

Together with the $Y_e'$ integrations this gives $H_V(u)$.
All fixed powers of $1+uW$ are allowed by decreasing the
exponential rate. At the trivial tuple the free spin momenta
avoid zero. Thus the normalized classical Pfaffian is strictly
positive uniformly by the free bound and \lref{fw:pf}.
The correction after spin integration is $O_V(1/u)$ relative
to the scalar body by \eqref{fw:regb}. A fixed neighbourhood
of this tuple supplies the lower bound by equicontinuity and
nonnegativity. At another central tuple a central character can
cancel the spin signs. We use only the upper bound there.
The growth of the marks is paid by the moments just estimated.

For \eqref{st:virial} near each central tuple write $y=\log Y'$
and use $X$ for the four central displacements. Set $A=\mathsf C_j$,
$D^2=\sum|[X_i,X_l]|^2$ and
$\mathcal D=y\cdot\partial_y/2+X\cdot\partial_X/4$.
Uniformly there $A\asymp_V |y|^2+D^2$. For rank greater than one put
$y=u^{-1/2}v$, $X=u^{-1/4}w$. The annulus estimate makes
$\exp(-c(|v|^2+\sum|[w_i,w_l]|^2))$ integrable.
Terms of weighted degree below one vanish by the upper bound.
Take a converging subsequence of the degree one coefficients,
the central amplitudes and their Jacobians. Bounded Taylor
remainders give convergence of $uA$ on compact sets. Integrate
it directly using the majorant above with reduced rate. The limiting integral with exponent multiplied
by $t$ scales by $t^{-p(V)}$ and differentiation at one
gives \eqref{st:virial}.

For rank one write $X=s\theta$, $|\theta|=1$.
Taylor expansion gives
$A=s^4 a(s,\theta)+s^2 y\cdot b(s,\theta)+y^{\mathsf T}H(y,X)y$
with bounded derivatives through three by the classical estimates.
The bound on $\partial_y A(0,X)$ is $CD$ by testing
$|y|=D$ in both directions. On the commuting set $a$ and
its first angular derivatives vanish, as does $b$, also after
one radial derivative. The distance to that set on the sphere
is at most $C D(\theta)$, by projection on the longest vector
in the cross product model of $\mathfrak{su}(2)$.
Thus $|\partial_s a|\le C D(\theta)^2$ and
$|\partial_s b|\le C D(\theta)$. This gives
$\mathcal D A-A=o(|y|^2+D^2)$ pointwise. Freeze the Jacobian and the spin integral
of $\mathcal B_j$ at each centre by concentration and the moment
bounds. Integrate the divergence of the vector field
$\mathcal D$ times $e^{-uA}$ with a cutoff near the centre.
The cutoff error is $o(H_V(u))$ and the divergence is $p(V)$.
This proves the formula even when some frozen amplitudes vanish.
\end{proof}

\subsection{A measurement of the action}

Use a packet ratio $r=3^s$ large for cap four. Write
$\ell=n3^J$ with $J$ a multiple of $s$ and $n$ of the form
$p3^a$ in a fixed interval $[n_0,r n_0)$. Choose $n_0$ above $p$ and the
side floors. Write $\Delta$ for the difference of the two
ordinary means on $Q,3Q$ in that order. By \lref{st:last},
for sufficiently high $b_J$,
\begin{equation}\label{st:barrier}
 g_\ell=A_G\log b_J+(80/81)\iota\log\log b_J+O_n(1),
 \qquad A_G=40d_G/81 .
\end{equation}
The volume subtractions cancel exactly.

\begin{lemma}\label{st:signal}
Fix $0<\delta<1/20$. For large enough $r$, then $n_0$, then
the strength floor depending on these choices, and large $J$,
\[
 |\ell^4\Delta F|\ge c\,3^{-\delta J}.
\]
For the variation of Section~\ref{st:variation},
$\Delta J_z/\Delta F$ differs from its free curvature coefficient
by a quantity uniformly as small as desired with these choices.
\end{lemma}

\begin{proof}
Use centred cells on both cubes, reading the rows on $Q$.
Through four, modulo numbers,
the invariant rows are the squared curvature and one spin equation
per real isotypic part. Indeed there is no invariant linear
letter. The reflections force two planes to agree and permutations
equate their coefficients. The orientation tensor is odd under a
reflection. Simplicity gives one colour metric. The four spin
reflections make a constant scalar pair proportional to $C$
and a first derivative scalar proportional to $C\gamma_\mu$
in direction $\mu$, by expansion in Clifford monomials.
The colour factors are precisely those of \lref{qk:L:colour}.
The derivative is the Dirac source. The constant pair has two
chiralities with phases $e^{\pm2\pi i/T_K}\ne1$.

Choose the polynomial representatives equivariantly under
the signed permutations and the colour symmetries by averaging.
On the centred grid these symmetries act exactly in the regular
reading. For an invariant inserted density the omitted coordinates are
$o(1)$ times the mark norm. We give the detail concerning the
phase. Put $S=e^{i\pi\gamma_5/T_K}$,
$Z=a_j(S-S^{-1})/2$. Conjugating multiplication by a spinor
through the rotation and the regular density replaces it by
\[
 (S-ZD_j)\lambda+Z C^{-1}\partial-Z C^{-1}(\partial V_j)
\]
acting on the remaining factors. This follows from
\lref{CH:L1} and the product rule. On a fixed scaled box in
the free reading we may set $a_j=1$, $D_j=D_j^0$, $V_j=0$
up to $o(1)$. Indeed each displayed operator has bounded norm
on the coefficient algebra at a smaller fixed leg radius.
For a fixed derivative index removal of a generator costs at
most the reciprocal radius. Choose the original radius larger
than twice this operator bound. The degree tail then sums
geometrically. Spatial cuts use \lref{mk:read}, the exponential
rows and the incident norms, with the same spare radius.
For the remaining fixed reads take bounded scaled data first
and use the Gaussian moments to remove that bound.
With $Z_0=(S-S^{-1})/2$, $L=S-Z_0D_j^0$ and
$V=(D_j^0)^{-1}C^{-1}$, the resulting contraction is
\[
 (LV+Z_0C^{-1})L^{\mathsf T}=V ,
\]
since $(D_j^0)^{-1}-1/2$ anticommutes with $\gamma_5$.
The mean is $L\psi$. Its source term raises weight. At weight
three invert $1-S$ in the induced action on the two forbidden
scalar pairs. The error remains $o(1)$ at fixed $r$ as the
floors increase. The identity persists by \lref{CH:L5}.
Only the regular multiplier is used in this computation.
Indeed on the field of the cut in \eqref{e:mark-row} the
cluster list is empty. Dividing out the regular density there
is exact since its body is positive. The same reasoning applies
after each subtraction, as the unit, $F$ and the divergences
are invariant. For the latter the two factors transform by
contragredient actions.

Carry $F$ and the spin equations from the entrance, removing
common constants, and normalize their indicated rows to the
identity at each packet end $h$. Call the columns $U_h$.
At entrance the row matrix before normalization is
$I+o(1)$ with the equations scaled to unit source coefficient. Inductively \eqref{e:fl-row} gives
\[
 \mathcal T U_h=U_{h+s}A_h\bmod 1,\qquad
 A_h=r^{-4}I+o(1),\qquad
 \|A_h^{\pm1}\|\le r^{\mp4+\delta}.
\]
Indeed if $\|U_h\|\le C r^\eps$, the error is uniform, and
after multiplication by the inverse the second line of
\eqref{e:fl-row} costs $C r^{-1+2\eps+\delta}$.
The section costs at most $C r^\eps$ on the normalized rows.
This closes the bound with a fixed enlarged constant.
Take $\eps$ small compared with $\delta$.

For any invariant mark $G$ of bounded cost at $h$ subtract its
rows in $U_h$ and the unit. Repeat with the residual after
each packet through $J$. The new coordinates to be removed are
$o(1)$ times the preceding residual norm. By \eqref{e:fl-row}
the residual contracts by $r^{-5+\delta}$. Pull the payments
back to $h$ by the inverse matrices. Their sum $d$ modulo the
unit is bounded and differs from the initial row by $o(1)$.
At each $l\ge h$ the signed difference $G-U_h d$ carried to
$l$ costs at most $C_r3^{-(5-\delta)(l-h)}$ modulo numbers.
In fact future payments multiply this bound by at most
$C\sum_{k\ge0}r^{(-1+2\delta)k}$.

Use the same numbers on both cubes. For marks with the
entrance restriction estimate the first discrepancy at $l$
costs an additional factor $C_r e^{-c n3^{J-l}}$ by
\lref{mk:period} and clause (x) of \tref{mat:insertions}.
For $U_h$ before $h$ sum this factor times
$C_r3^{(4+\delta)(h-l)}$. From $h$ onwards use the signed
bound just obtained. Subsequent transport is bounded since
(vi) splits off a scalar and contracts the rest by less
than $1/2$. Restriction preserves constants. Thus
\begin{equation}\label{st:fast}
 |(n3^{J-h})^4\Delta(G-U_h d)|
       \le C_{n,r}3^{-(1-\delta)(J-h)}
\end{equation}
by \lref{st:last}. The constants are independent of $J-h$.

To detect $F$ use $h=J-ms$ for a fixed large $m$.
Take for $G$ one share of $b_h\mathsf C_h$ evaluated at the
common repair. Here are uniform bounds for that share.
Use the shares of (S) on the periodic lift, normalized at one.
They sum to the classical minimum on a period by repetition of
the section and passage to covers. Put
$\rho_x=\sup_p e^{-\nu d(x,p)/1000}|\log Y_p|$.
By \lref{ind:taylorS} the share before multiplication is its
quadratic Taylor term on the cut tree logarithms plus
$O(\rho_x^3)$. The logarithms cost
$C(1+l)e^{\nu l/1000}\rho_x$ at distance $l$, giving
$C\rho_x^2$. For agreement through $D$ use the larger $\rho_x$.
If it exceeds $e^{-cD}$, ordinary agreement gives
$Ce^{-cD}\rho_x^2$ for small enough $c$. Otherwise the Taylor
cuts reach a fixed positive fraction of $D$, so the common
quadratic terms cancel there and their tails and cubic errors
give the same estimate with a smaller rate. Hence the scaled
share is a bounded core with spare agreement rate when both
sides of the comparison fit inside $L_h$. We need just these
sides, $nr^m$ and $3nr^m$. Increase the floor after choosing
$m$ so they fit. On a common ball use the fold of
\lref{mk:period}. The two readings then agree on its inner
third, and taking the geometric mean of the resulting error
and the ordinary agreement estimate gives the required
restriction bound. The estimates of the share are independent
of $m$. Symmetrize about its site.

On the everywhere passing fields translation gives
\[
 (nr^m)^4\Delta G
 =p((nr^m)^4)-81^{-1}p((3nr^m)^4)+o_{n,m}(1)
 =-A_G+o_{n,m}(1).
\]
Here the omitted fields have exponentially small contribution
at these fixed sides by \lref{st:last}. First choose $m$ so
the right side of \eqref{st:fast} is below $A_G/4$, then the
floor so the last error is below $A_G/4$. Write $U_h d$ in
the bare columns as $aF+\sum_\alpha c_\alpha\mathcal K_\alpha$ modulo
a number. The equations have zero integral. Thus
\begin{equation}\label{st:detect}
 |a\Delta F|\ge A_G/(2(nr^m)^4),\qquad
 |a|+\sum|c_\alpha|\le C_r3^{(4+\delta)h}.
\end{equation}
This proves the lower bound. Apply \eqref{st:fast} again at
zero to $J_z$. Divide by $\ell^4\Delta F$ and use
\eqref{st:speed} and the entrance rows. The final error is
$o(1)+O_{n,r}(3^{-(1-2\delta)J})$.
\end{proof}

\subsection{Following the prescribed value}\label{st:matching}

At a fixed spacing use $J$ as above. On a single grid with fixed
start, the component reaching infinity on which $b_J>D$ and the
prefix exists has a finite lower endpoint with $b_J=D$.
Here $D$ exceeds the floors in \lref{st:signal} by more than
the intercept in \eqref{st:age} and the bound on one increment.
Indeed for large enough starting strengths the prefix exists
by bounded increments. On continuation the earlier strengths
have margin by \eqref{st:age}, and the continuous readings of
\lref{st:entrance} therefore extend the prefix at a finite
endpoint. The same age inequality bounds $b_0$ from below.
The value of $g_\ell$ tends to infinity at infinity by
\eqref{st:barrier}. On the whole component
\[
 \partial_B g_\ell=-(\ell/q)^4\Delta A_z
                  =-\ell^4\Delta F/(2b)\ne0 .
\]
All cells have equal means since the integrated law has mesh
translations. Hence $g_\ell$ increases. Take $g_*$ larger than
the upper bounds at $D$ for the finite set of $n$ and all paths.
No other component with $b_J>D$ can reach $g>g_*$ since both
finite ends would have $b_J=D$ and the derivative never vanishes.
This proves the branch assertion. For $g$ in a compact subinterval
the terminal strengths are bounded above by \eqref{st:barrier}.
Summing \eqref{st:age} backwards gives the asserted formula
for $\beta$.

Match the chosen value along each path. For the double grid
begin at the calibrated fine strength $\beta$ with $B=0$.
The visible prefix exists there with $b_J>D$. Indeed decrease
the fine strength from infinity to $\beta$ at this endpoint.
The two partition functions are exactly the fine ones by
\lref{st:polar}. Their combination stays above $g_*$ on that
branch, which precludes a first crossing of $D$ in the visible
calculation. At each time the implicit equation for constant
$g_\ell$ gives
\begin{equation}\label{st:ode}
 B'=(2b/q^4)\Delta J_z/\Delta F .
\end{equation}
Finite integrals and their derivatives are continuous on each
closed piece. At $B=0$ they extend locally to negative $B$ by
compactness. On the first interval $B'/\beta=-\chi'(t)+o(1)$
and on the others $B'/\beta=o(1)$, with errors smaller than
$1/32$ divided by the total length by \lref{st:signal}.
Thus $B$ increases initially and stays positive, and
$|b/\beta-1|<1/16$ throughout. On the single grid $|B'|\le C B$.
The lower barrier at $D$ cannot be reached and the upper bound
on $b_J$ follows from the fixed value of $g_\ell$. These bounds
and bounded speed at fixed spacing permit continuation to the
end, restarting at the junctions. The final strength belongs
to the specified branch by uniqueness. Hence the same calibration
works for the comparison of starts and for each successive
pair of spacings.

\section{The last spin integral}\label{st:spin}

In what follows $g$ ranges over a compact subinterval of
$(g_*,\infty)$. On any finite set of boxes we may stop at a
packet end $j$ a bounded distance before $J$, taking this
distance large enough for any prescribed side and strength
floors. Indeed use \eqref{st:age}. For a stop $k$ steps before $J$
the log volume grows as $k\log81+O_x(1)$, while
$C_T b_{J-k}\ge C_T\delta_K k/2-O(1)$ with larger slope.
Thus the volume restriction holds. The sides and strengths
at the stop are bounded above as well. At this stop
\lref{st:last} bounds the divided integrals of bounded stars.
To see this, the integral on $Q$ after the volume subtraction
is bounded below at $J$. Changing $J$ to $j$ changes the
logarithm of the divisor by a bounded amount by \eqref{fw:eps}.
The same holds on $3Q$.

\begin{lemma}\label{st:lower}
For $W/2$ with the ordinary kernel the divided partition
functions on any fixed finite family with a minus sign in each
box are bounded below by a positive constant. This holds also
for the periodic adjoint on increasing $g_*$ for that family.
\end{lemma}

\begin{proof}
For the periodic assertion choose the grids first. By
\eqref{st:barrier} and \eqref{st:age} we can meet the strength
floor of \lref{fw:lower}, whose proof uses only the regular
estimates and the classical operator. Use that lemma and the
upper bound on $Q$.

For a minus sign we need the floor independent of the volume
of the grid chosen at the stop. We integrate the spins further
at trivial links.
At $j$ the law there has all translations in local frames
since $q\mid3^j$. Set $\lambda=\sqrt{a_j}\psi$ separately
on the pieces to give contact one by \eqref{CH:conj}.
Remove the scalar body and the Jacobian. The exponent is
\[
 -\tfrac12\psi^{\mathsf T}C(D+E)\psi-U
\]
with $D$ the signed free periodization. Write $u$ for the
exponential row bound of $E$ at rate $\mu$ and $v$ for the
sum of absolute coefficients of $U$ per site with weights
$e^{\mu\operatorname{diam}}\kappa_1^{\deg}$, using shortest
distances. The degrees in $U$ are at least four. By
\eqref{fw:regb}, \eqref{fw:core} and \eqref{fw:long},
$u+v\le C/b_j$ for small fixed $\mu$ and a large fixed
$\kappa_1$ below the leg radius by a fixed factor. Indeed the
diameter costs at most twice the read radius on a core and
$CL_j$ times the support count on a long term.

Repeat the spin pin alone with $z=1$ in groups of width
$R$, a fixed large power of three. Stop when a side would
cease to be integral or the new least side would be below
$n_1$. The remaining lengths are bounded in terms of $R,n_1,x$
since the starting sides are a power of three times a fixed
integer vector. The symmetries persist by \lref{CH:L5}.
Write $m,L$ for the value and first derivatives of $E(p)$
at zero, taking the shortest lift with seam signs undone and
ties divided equally. For least side $n$, $n'=n/R$, we claim
\begin{equation}\label{st:frozen}
\begin{aligned}
 v'&\le CR^{-2}v+C_Rv^2, & |m|&\le C(v+u/n^2),\\
 |L'-L|&\le C_R(|m|+v+ue^{-c n'}),\\
 u'&\le(C/R+C_Ru)u+C_R(|m|+|L|+v).
\end{aligned}
\end{equation}
Here the reference advances by \eqref{fw:vj}. Primes denote
one group. The estimates hold in a small ball depending on $R$.

First integrate the quadratic part. For $E=0$ the mean rows
cost $CR^{-3/2}$ and the conditional covariance rows $C_R$
at rate $2\mu$ in output units by \lref{fw:free}.
The covariance has a Gram representation with vector lengths
bounded independently of $R$. Indeed it is the free covariance
minus the output covariance between the two means, by completion
of the square. Factor the Fourier matrices of each free covariance
by splitting the singular values equally. Squared lengths are
bounded by the average of $C/|p|$. Outside $|p|\le C_0/n$ compare
with the integral over momentum cells. Inside, the cost is
$C_x/n^3$ since a minus direction excludes zero. Increase $n_1$
for $x$ to make this at most one. The inverse series for small
$u$ changes the rows by $C_Ru$ and the Gram bound by at most
one by the operator norm bound. The input exponential rate
becomes $R\mu$ in output units. The absolute value of the
scalar factor lies between $e^{-C_R V}$ and $e^{C_R V}$ on
$V$ input sites by the same penalized inverse and the bounded
direct matrix.

Expand the logarithm in $U$ by trees. In the Wick
formula on $l$ vertices lower all covariances between distinct
components from factor one towards zero. A derivative selects
a pair and unites its components, freezing their mutual factor.
Iteration and addition of the ordered simplices give forests
with factors the minima along paths and zero across components.
This matrix is Gram with unit diagonal by integration of the
equivalence matrices at each height. Tensor the covariance
vectors with these unit vectors. The remaining Pfaffian on
$k$ legs costs $C^k$ by squaring and using the determinant
bound. Components factor since the vertices are even. Hence
the logarithm takes the trees with factor $1/l!$.
Sum translates from the leaves with one row bound per edge,
paying the output diameter by input diameters, edges and mean
legs. There are $R^4$ root translations per output site.
At a vertex of degree $k$ and valency $d$ the leg cost is
at most
\[
 k^d(C+2C_\circ R^{-3/2}\kappa_1)^k
 \le \kappa_1^k C_1^d d!
\]
for large $R,\kappa_1$, retaining a geometric margin.
For $l\ge2$ there are $(l-2)!/\prod(d_i-1)!$ trees of fixed
valencies by leaf deletion. Summing the remaining products
$\prod d_i$ over $\sum d_i=2l-2$ costs at most $C_2^l$.
The series beyond one vertex thus costs $C_Rv^2$ and converges,
proving the exponential identity first near zero and then in
the ball. At one vertex reserve four mean legs for the higher
part, gaining $R^{-6}$ before counting translates. The scalar
per site and pair rows cost $C_Rv$ by translation. This proves
the first inequality.

For the mass apply \eqref{fw:quadward} with contact one.
Its error is $O(v)$ by the same tree bound at width one using
a smaller output leg radius just in this identity. Indeed for
$S=e^{i\pi\gamma_5/T_K}$ and $c=(S^2-1)/2$ the Gaussian
operation is
$P\mapsto SP(1+cP)^{-1}S$. It fixes $D$ since
$D^{-1}-1/2$ anticommutes with $\gamma_5$. The inverse at $D$
is $1-c S^{-1}DS^{-1}$, giving bounded rows also for small
$E$. With $P=D+E$ on the lift the difference from $P$ has
derivatives through two of size $Cu$. Average at the allowed
momenta with components zero for plus and $\pm\pi/N_\mu$
for minus on sides $N_\mu$. Replacing the average by the zero
value costs $Cu/n^2$. The four spin reflections make $m$ scalar
on spin and \lref{qk:L:colour} makes it scalar on each real
piece. The difference at zero is $(S^2-1)m+O(|m|^2)$.
Inversion proves the mass bound.

For the Schur operation first work on the lift. Periodization
commutes with the penalized inverse. The change from the
reference costs $C_Ru$ at rate $2\mu$ in output units, so
lifting back changes its slope by $C_Rue^{-c n'}$.
Removing $m$ in the operation costs $C_R|m|$. At zero mass
the two stationary means on constants are $R^{-3/2}$ per
site. Differentiating the stationary form in momentum drops
both derivatives of the means. The penalty in a cell frame
is constant in momentum and the fine derivative on constants
is the symbol derivative divided by $R$, since derivatives
of the wave vectors multiply the zero matrix on constants.
Thus the slope factor is $R^4 R^{-3}/R=1$.

The nonlinear remainder costs $C_Ru^2$ by the inverse series.
Remove $m+\sum L_\nu\sin p_\nu$ from the linear term, leaving
$E_2$. By \eqref{fw:Mk} its image has symbol
\[
 R^{-1}D'(p)\sum_l F_l^2 D(u_l)^{-1}
                E_2(u_l) D(u_l)^{-1} D'(p).
\]
On a strip of width $2\mu$ the middle product is $O(u)$
for $l\ne0$ by the quadratic zero. For $l=0$ the two pole
cancellations cost $CR$ each and the middle perturbation
costs $Cu/R^2$. The squared filters have bounded sum.
Contour displacement gives $Cu/R$ at rate $\mu$. Together
with the higher interaction estimate this proves \eqref{st:frozen}.

Choose $R$ so both contraction factors are below $1/2$ in
a small ball. The sum of $n^{-2}+e^{-c n'}$ over any string
is at most $C_R/n_1^2$. Thus the maximum slope is bounded by
$C_R(u_0+v_0)+C_R n_1^{-2}\max u$ in terms of the initial
sizes. Substitute in the last inequality and absorb by increasing
$n_1$. This keeps the whole string within $C_R(u_0+v_0)$.
On the remaining bounded grids the free integral has modulus
bounded below by \lref{fw:free} at the allowed momenta. Take
$j$ sufficiently early that the perturbation preserves half
this bound by continuity. The product of the removed scalars
has modulus bounded below by $e^{-C_R V}$ relative to the
initial body since volumes decrease geometrically. Each pin
integrates to one. The original marginal is nonnegative.
At the chosen stop the volumes and strengths are bounded.
Equicontinuity therefore gives a fixed neighbourhood of one
with a positive lower bound after volume subtraction.
Integration and the upper bound on $Q$ prove the lemma.
\end{proof}

\section{Reading a local field}\label{st:read}

Fix finitely many boxes including $Q,3Q$, counts and caps.
Include the tests below and one extra derivative. Use
$0<\delta<1/20$ with smaller losses for individual factors
when necessary. Use the largest cap in \eqref{e:mark-norm}
throughout, adding growths for products. Take $\eps$ sufficiently
small, then the packet ratio $r=3^s$ large, then the floors
large. These choices here may differ from the ones used to
fix $g_*$. Write $v=3^j$ in links for a packet end and
$v_*\asymp\ell$ for a stop as in Section~\ref{st:spin}.
Take all stops early enough, also for any fixed additional
packets specified below. All estimates apply on the paths.

Let $\mathcal B_d$ be the span of the physical columns of
Section~\ref{st:columns} through $d$ of the given parity.
We take $d\ge3$. The unit alone will be carried unchanged.
There is a translated grid good at all packets for any fixed
number $m$ of specified places. In one coordinate at most
$2c_1 r/q+2$ first shifts per point out of $r/q$ are forbidden.
Thereafter at most $2c_1r+2$ new digits per point out of $r$
are forbidden. Use $c_1\le1/(8m)$ and $r>16mq$. Choose from
low to high. Grid independence of the integrals follows by
normalization. Take the same shifts on common charts.

\subsection{Propagation}

Use full columns, including the equations. Let $C_v$ be their
row matrix in the chosen grid on $Q$. Write $H_v$ for the
carried list multiplied on the right by $C_v^{-1}$. Then
\begin{equation}\label{st:carry}
 \norm{H_v}\le Cr^\eps,\qquad
 C_{rv}=\big((1+N_j)r^{-w}+O_r(\tau_j)\big)C_v,\qquad
 \norm{C_w C_v^{-1}}\le C(v/w)^{d+\delta}\quad(w\le v)
\end{equation}
where $w$ in the last expression is a spacing.
Indeed at entrance use \lref{st:entrance}. Given the first
bound, apply \eqref{e:fl-row}. The inverse of the multiplying
matrix costs at most $r^{d+\delta}$ by the finite series for
$(1+N_j)^{-1}$. The difference of $H_{rv}$ from the section
costs at most $Cr^{-1+2\eps+\delta}$, closing the induction.

For an arbitrary star, after $k$ packets the cost apart from
a number is at most $C2^{-k}$ times its original cost.
Split off the numbers in clause (vi) of \tref{mat:insertions}.
A number cannot join. On a surviving term at most $2m$ steps
have a join or a termination by a number. At every other step
the active factor contracts by a ratio at most $1/4$.
The number of choices is bounded by $C_m(1+k)^{2m}$.
Sum over the last active step to bound the numbers.
Thus forward cost is bounded. In particular for groups
separated by $D$ links with costs bounded at $w\le v$ by
$M_i(v/w)^K$, the first join between groups costs in total
through $v\le D$
\begin{equation}\label{st:join}
 C\prod_i M_i\sum_{w\le v}(v/w)^{mK}e^{-cD/w}
 \le C' e^{-c'D/v}\prod_i M_i .
\end{equation}
Use \eqref{e:fl-join} at the first such partition, including
simultaneous joins and the entrance calculation. All spacing
sums are geometric in the spacing. Bounded changes of the
last ratio are allowed by changing constants.

\begin{lemma}[Short pairs]\label{st:pair}
On $Q$ scale the rows at $v$ by $n^{-w}$ in weight $w$ for
a large multiple $n$ of $q$. Modulo the scaled rows of the bare
equations, choose the representative with zero source entries.
This identifies $\mathcal B_d$ with the physical row space.
Denote the map at centred residue by $U$. At every good
residue it is $(1+O(\zeta))U$. At displacement $nv\xi$ in
links, $1\le|\xi|\le8$, the divided pair of $Y,Y'$ is
\[
 \Free\big((UY)(\xi)(UY')(0)\big)
        +O(\zeta)|UY|\,|UY'|.
\]
Here $\zeta$ can be arbitrarily small, taking $n$ large,
then $v_*/\ell$ small. Any fixed enlargement of the annulus
is allowed within the punctured space.
\end{lemma}

\begin{proof}
First use full scaled rows at the actual residues. By
\eqref{st:carry} and \eqref{st:join}, joins up to $v$ cost
$C_r n^{2d}e^{-cn}$ times the product of the scaled lengths.
The remaining star costs $C_r n^{2d}$ in these units.
Compare its divided mean with its free mean by carrying it
$k$ more packets. The scalar parts have exactly the same
evaluation. On the rest use the forward bound and telescope
clause (xi) of \tref{mat:insertions}. This costs
\[
 C_r n^{2d}\left(2^{-k}+\sum_{l<k}\tau_{j+ls}(C_n)\right).
\]
For the first term continue to a fixed terminal range chosen
before $n,k$ with the original packet floors. The terminal
bound of Section~\ref{st:spin} there is fixed.
Use \eqref{e:fl-free} for the free mean. Rounding displacement
changes the free matrix by $O(1/n)$. The additional error is
$C_r n^{-1+\eps}$. Choose $n$, then $k$, then the test floors.
This proves the formula at actual residues with error
$\zeta_0$ times the two full scaled lengths, and with only
physical entries in the free pair.

We recall why the free matrix $M_\xi$ is nonsingular. At
$\xi=t e_1$, $t>0$, reflect the first argument in direction
one, conjugating coefficients, reversing order and sending
each spinor to $C\gamma_1$ times itself. Call this $\Theta$.
On each parity it is a constant phase times the product of
the geometric reflection and $\mathsf K_{\rm spin}$ by
\lref{qk:L:exact}, since $i^l(-1)^{l(l-1)/2}=i^{l^2}$.
The reflected form is positive definite. In fact Fourier
transformation in the other three coordinates gives the
positive measure $e^{-t|p|}d^3p/(2|p|(2\pi)^3)$ on each
particle. For curvature take the curl of the vector propagator.
The time and longitudinal terms cancel on the curl, leaving
the two transverse polarizations. For the spinor the numerator
after reflection is conjugate to
$|p|I-i\gamma_1\sum_{\nu>1}\gamma_\nu p_\nu$, twice $|p|$
times an orthogonal projection. At zero spatial separation
the unreflected kernel is $\gamma_1 C^{-1}/(2\pi^2t^3)$.
Wick ordering and reversal therefore give squared norms
on symmetric and exterior tensors with independent colours.

For injectivity, rescale each momentum independently to
separate the derivative orders. In two spinor coordinates
a null momentum is $u\otimes v$. The two spinor polarizations
are $u,v$, and the two curls $u^2,v^2$ in the respective
symmetric squares. Indeed the equation on each chiral index
is contraction with its momentum spinor, whose kernel is its
span. Symmetric derivatives give the corresponding powers of
$u\otimes v$. These exhaust the free jets since the
antisymmetric contractions of derivative indices are traces
or the field equations, and the Laplacian vanishes by those
equations. A polynomial vanishing on the positive cone
$v=\bar u$ in Minkowski coordinates vanishes identically by
expansion in real and imaginary parts. Polarization now gives
all symmetric powers and independent momenta test every tensor,
also after projection onto invariants. The vacuum tests the unit.
Rotations and scaling give bounded inverses on compact annuli.

Pair an equation combination with arbitrary full rows at a
translation of the same residue. The integral is zero by
integration by parts. Thus its physical projection costs
$C\zeta_0$ times its full length. By \eqref{st:carry} and
dimension the equation space is a graph of this size over
the source entries. This proves the identification and the
pair estimate at actual residues.

Let $1+E_z$ compare the map at residue $z$ with the centred
one and put $D=\max_z\norm{E_z}$. For $D\le1$, grid independence
at a fixed displacement shows that
\[
 E_z^{\mathsf T}M_\xi+M_\xi E_{z'}
\]
depends only on the displacement up to $C(D^2+\zeta_0)$.
For $z=z'$ compare with $0,0$ at displacements on the mesh
of step $1/n$ in scaled units. Bounded first derivatives of
$M_\xi$ give a bound $C(D^2+\zeta_0+D/n)$ on $2\le|\xi|\le6$.
Subtract and invert $M_\xi$. Thus to this accuracy $E_{z'}-E_z$
depends only on $z'-z$ modulo $v$, since two pairs with that
difference admit the same displacement there. Call one value
$l(b)$ for difference $b$. A good grid for three points with
increments $b,b$ gives
$l(2b)=2l(b)+O(D^2+\zeta_0+D/n)$. Maximize, then compare
with the centred residue to get
$D\le C_0(D^2+\zeta_0+D/n)$.
Initially $D=0$. In scaled rows the next matrix is
$r^{-w}+O_r(n^{-1}+n^d\tau_j)$ by \eqref{st:carry}.
Passing to the quotient adds $O_r(\zeta_0)$ by the graph bound.
Thus $D\le2C_0\zeta_0$ implies the next maximum is below
$\min(1,1/(4C_0))$ for the stated choices. The quadratic
inequality gives the same $2C_0\zeta_0$ bound there.
\end{proof}

\subsection{A fixed pair form}

Take $e$ a sufficiently small power of $1/3$. Use the Hermitian
part of the form with diagonal
\begin{equation}\label{st:form}
 [(\Theta Y)(e e_1)Y(0)]_Q .
\end{equation}
Choose $v$ with $n\le e\ell/v<rn$, using the enlarged annulus.
At a centred residue the rows intertwine reflection and reality
by the symmetric cut and the equivariant columns. Hence the
form is positive definite by \lref{st:pair}, uniformly equivalent
to squared quotient length in every good grid. Average over the compact group of Section~\ref{st:columns}
and denote the norm by $|Y|_*$. To see the uniform equivalence,
the geometric transformations give just the reflected axis
tests by change of variables. The internal actions commute
with $\Theta$ and preserve the integral. Indeed
$\overline{\exp(i\mathcal G_\theta)}C\gamma_1
=C\gamma_1\exp(i\mathcal G_\theta)$ by \eqref{qk:e:Gtheta},
and the colour actions are real. These identities apply also
to the geometrically transformed tests. Thus the average uses
only finitely many axis forms.
By \eqref{st:carry} and bounded forward transport, equivalence
persists at any bounded number of earlier packets, also on the
quotient since the full transport identifies the equation spaces.

Lift $Y$ by adding bare equations to minimize its full row at
such a stop. For $|Y|_*=1$ this gives at $v$ up to that stop
\begin{equation}\label{st:cost}
 C(\ell/v)^{d+\delta}.
\end{equation}
In particular physical bare coefficients cost $C\ell^{d+\delta}$
by the entrance inverse. On another box use the same combination.
At a first difference at $w$ apply clause (x) of
\tref{mat:insertions} on a ball of radius $c_x\ell/w$ and then
bounded forward transport. The extra sum
$\sum_w C(\ell/w)^{d+\delta}e^{-c\ell/w}$ is bounded.
For several points choose one good grid and apply
\eqref{st:join} through $v\asymp h\ell$ for minimum separation
$h\le1$ in physical units. Continue by bounded transport.
At disjoint supports this proves
\begin{equation}\label{st:words}
 |[Y_1\cdots Y_m]_x|\le
 C h^{-\sum d_i-\delta}\prod_i|Y_i|_* .
\end{equation}
Use smaller individual losses. Any two fixed choices of form
are uniformly equivalent on common subspaces by applying
\eqref{st:words} to each other's pairs.

\begin{lemma}[Projection]\label{st:fit}
Let a group $P$ lie within $C_0h$ of a point $y$, with
$1/\ell\le h$ sufficiently small. Suppose its cost at
$v_0\asymp h\ell$ is at most $M$ and at $v\le v_0$ at most
$CM(v_0/v)^K$ in every good grid. Assume the entrance and restriction estimates of
\lref{st:entrance} with these same cost bounds, also on
the separate products before a first join. There is a linear projection by pairs onto
$\mathcal B_d$ at $y$, denoted by $\Pi_d$, such that
\[
 |[(P-\Pi_d P)W]_x|\le C M h^{d+1-\delta}
\]
for bounded spectators $W$ at fixed positive mutual clearance
and clearance from $y$ on each prescribed box. For one mark
at $y$ of initial cost one, the difference has a lift by
bare equations of cost $Cv^{-d-1+\delta}$ at every packet
end up to the stop in a grid good also for the determining
pairs. For covariant families the projection may be averaged
over symmetries.
\end{lemma}

\begin{proof}
Choose one grid also good for the spectators and the determining
pairs. By the margin of $y$ a bounded enlargement of $v_0$
brings all places to one cell. At this common output split
each factor into its multiplier and its rough part.
Multiply pure multipliers at this place by \eqref{e:fl-density}.
Unite the trees and add growths, telescoping for leg and
agreement tests. Any remaining star contains a pure rough
factor. In the absence of an outside join it gains
$C_r e^{-\gamma'b_j}$ at the next packet by clause (ix),
including internal joins. Repeat. For fixed $L>d+2$ raise
the floor so that even with splitting this costs at most
$r^{-L}$ per step. Thus at ratios $w=v/v_0$ single marks
enter with cost $CMw^{-L}$, with the same bound for the
unresolved stars.

At each entrance subtract $H_v$ times the row. Continue
subtracting after each step. On the residual of row zero
the cost ratio is at most
\[
 r^{-d-1+\eps}+
 (\norm{H_{rv}}+\norm{\mathsf S_{j+s}})\tau_j
 \le r^{-p},\qquad p=d+1-\delta .
\]
Pull the subtractions through the stop back to the original
columns by \eqref{st:carry}. For one entrance at $w$ the
signed remainder at ratio $t\ge w$ costs
\[
 CM w^{-L}(t/w)^{-p}
 \left(1+\sum_{l>t}(l/t)^{d+\delta-p}\right).
\]
The extra terms are future subtractions evaluated at $t$.
For $t<w$ the bound is $CM w^{-L}(w/t)^{d+\delta}$.
Both sums converge, giving $CM t^{-p}$ after coalescence
and polynomial cost before. Call the resulting bare subtraction
$Q'$.

Here are details for restriction in this argument. Splitting
commutes with restriction. So does multiplication of the cores
by pullback and removal of legs. For chart radius $N\le C_* L_j$
all long terms are dropped on both sides. Otherwise the cores
fit and a discrepancy between restricting the union and
restricting each factor requires $\sum t_i>N/16$ in long tree
lengths. Indeed keep all witnesses and collars in the union.
After payment for the output tree, \lref{mk:book} leaves
$e^{-4w\sum t_i}\le e^{-wN/4}$ here with the rate $w$ of
\eqref{e:mark-quiet}. One long factor supplies $b_j^{-7}$.
For the packet before multiplication use \eqref{mk:comm}
one factor at a time. At the first multiplication the prefactor
is $CM$. Subsequently only the unresolved stars need this
operation, with prefactor at most $C_rM(v/v_0)^{-L}$.
A difference once made is carried by bounded forward transport,
continuing the split on any unresolved terms.

Apply the first period difference to the signed singles after
coalescence. For an outside join use \eqref{e:fl-join} there
instead. Before coalescence use the polynomial bounds on both
terms separately. Trees too long for clause (x) already pay
the exponential by (viii). Thus the error including the
unjoined remainder at the stop is bounded by
\[
 CM\left(h^p+
 \sum_{v<v_0}(v_0/v)^{K'}e^{-c\ell/v}
 +\sum_{v\ge v_0}(v/v_0)^{-p}e^{-c\ell/v}\right)
 \le C'Mh^p .
\]
All spectator powers of $\ell/v$ have been absorbed in the
exponential. Only the first difference needs extra growth.

Determine $\Pi_d P$ by requiring the same pairs as $P$
against a basis at the displacement of \eqref{st:form} on
$Q$. The pair matrix has bounded inverse in unit coordinates
by \lref{st:pair}. Hence $|\Pi_d P-Q'|_*\le CMh^p$ modulo
equations. Use \eqref{st:words} for this change. For a single
mark start at $v_0=1$ with no split. The change lifts at cost
$C\ell^{-p}(\ell/v)^{d+\delta}\le Cv^{-p}$ by \eqref{st:cost}.
On other boxes the first difference of this signed residual
adds at most $\sum_{w\le v}Cw^{-p}e^{-c\ell/w}\le C'v^{-p}$.
The same grid works for the finitely many transformed
positions. Internal transformations use only linear combinations
of partners with bounded coefficients in unit coordinates.
For these transformations use the identity of the corresponding
words by change of variables before estimating the fit.
The estimates therefore hold for equivariant averages.
\end{proof}

\paragraph{Mesh differences.}
The difference $\ell(Y(y+q e_\mu)-Y(y))/q$ in link coordinates
for a unit field through $d$ costs $C\ell^{d+1+\delta}$ at
entrance. Project through $d+1$. The error in separated words
is $O(\ell^{-1+2\delta})$. The projection has bounded norm.
Indeed average its pairs against the larger list with a smooth
nonnegative bump of integral one about the test displacement.
The averaged matrix has bounded inverse in unit coordinates
by \lref{st:pair}, using one spacing throughout the bump.
Take the radius so the free matrix varies by less than a
quarter of its least singular value and take the pair error
still smaller. Replace the projection in this average by the
difference. Summation by parts on the mesh places the difference
on the bump, giving a bounded answer by \eqref{st:words}.
This proves the norm bound and hence bounded first differences
of all separated words by the same estimate. In particular
rounding positions by boundedly many links costs $O(1/\ell)$.

\section{The sum over cells}\label{st:sum}

We prove \tref{st:theorem}. Centre a cell insertion by its
ordinary mean on $Q$, using a circle for this operation.
First observe that
\begin{equation}\label{st:sensitivity}
 |F^\circ|_*\le C|\Delta F|
\end{equation}
in the cap four norm. In fact the combination in
\eqref{st:detect} has bounded mark cost modulo numbers on
$Q$ at $h$. At each earlier packet end $l$ its cost modulo
numbers is at most $C_r3^{(4+\delta)(h-l)}$ by the inverse
estimate of \lref{st:signal}. After centring, this bound
holds also for the numbers. Indeed subtract the mean of the
remaining mark, bounded by forward transport and
\lref{st:last}. The equation columns have zero mean.
Use two copies a fixed distance $e$ apart on an axis,
$e$ a power of $1/3$ as in \eqref{st:form}. Stop at a
packet end a bounded distance before $h$ such that $3^l$
divides $e\ell$ and $3^l\le e\ell/4$ there. Both places
are centred throughout. Sum the earlier joins by
\eqref{st:join} and continue by bounded transport.
Here take the original packet of \lref{st:signal} large for
two marks and their growths at the outset. The resulting
pair is bounded. The equations again drop out, so this gives
$|a F^\circ|_*\le C$ since $F$ is a real scalar. Now use
\eqref{st:detect}. The constants can depend on $e,n,m$.

\subsection{The distant cells}

On a matched interval put $H_z=J_z-B'A_z$. Also allow an
interval at fixed start, parametrized by $\log B$ in either
direction, with $H_z=-B'A_z$. Write $g(t)$ for the value of
\eqref{st:size}. The entrance cost of $H_z^\circ$ is bounded
by \eqref{st:ode} and forward transport. With the physical
operators held fixed, variation of a divided word inserts
\[
 \sum_{z}H_z^\circ
\]
on the density before the word. This is the quotient rule
since there are $|x|(\ell/q)^4$ cells. It holds for a switch
by differentiating the finite mixture. Field independent
constants disappear. In particular
\[
 g'(t)=(\ell/q)^4\Delta H .
\]

Project $H_z^\circ$ through four by \lref{st:fit}.
Average over the lattice and colour symmetries, spin reality
and the finite rotation. These act on words by change of
variables and by \lref{CH:L2} applied to the rotation, which
fixes the integral. For the latter action use the conjugated
generators $a$ of Section~\ref{st:columns}. Only the determining
partners change in this average. The colour commutant is compact
and its images lie in a fixed finite span. By the classification
in \lref{st:signal}, after removing equations the projection
is $c1+\alpha F^\circ$. Taking the mean on $Q$ bounds $|c|$
by $C\ell^{-5+\delta}$. Taking the difference of means on the
two cubes gives
\[
 |\Delta H-\alpha\Delta F|\le C\ell^{-5+\delta}.
\]
The denominator on $3Q$ is bounded away from zero by
\eqref{st:size}. Thus by \eqref{st:sensitivity}
\[
 |\Pi_4 H_z^\circ|_*\le C\ell^{-4}D(t),\qquad
 D(t)=|g'(t)|+\ell^{-1+\delta}.
\]
Lift the residual by \lref{st:fit} and the projection by
\eqref{st:cost}. Modulo bare equations this gives two terms
of costs
\begin{equation}\label{st:two}
 Cv^{-5+\delta},\qquad
 C\ell^{-4}D(t)(\ell/v)^{4+\delta}
\end{equation}
on every required period. The added equations have coefficients
bounded by a fixed power of $\ell$. Indeed the subtraction for
a single bounded mark costs a convergent series in bare
coordinates by \eqref{st:carry}, and the projection is bounded
in unit coordinates by pairing at fixed clearance and using
\eqref{st:join}. Its last lift has the polynomial inverse bound.

Here and below use equation lifts only within disjoint products.
For precision, the total derivative at a spectator acts on
the varied density as well, before any integration. For the
sum over cells take the physical columns first and then replace
one spectator at a time by its lift in a separated word. A spin
derivative integrates to zero with all other stencils outside
its support. The same holds for a link derivative when the
differentiated argument is smooth there. At a distant switch or
variation one can first discard its reads reaching the spectator.
The discarded terms cost $C\ell^C e^{-cD_0}$ at distance $D_0$
in links, including all equation coefficients. Indeed cut the
presentations of \lref{st:polar} at $D_0/3$ and use the spare
exponential in the entrance calculation of \lref{st:entrance}.
A changed switch at fixed draws alters only a bounded region
of the filled links. For the untouched density the cutoff
inside the derivative keeps the affected local tests idle.
For the switched density use the same cutoff away from the
switch. These estimates also apply to a product with several
equations. Equivalently, at a separated variation one may
apply the spectator equations after the variation and the
added equations of \eqref{st:two} inside them. The exterior
derivatives integrate to zero in that order. No differentiation
of a probability at a failed test is needed.

\subsection{The cells at a field}

For finitely many compact sets of separated points, include all
partners for the norms. Take disjoint balls of a fixed radius
$\rho$ about the points, smaller than a quarter of all test
clearances. In the exterior apply \eqref{st:two} to each cell
and \eqref{st:cost} to unit spectators up to $v\asymp\rho\ell$.
Earlier joins cost at most a constant times this product by
\eqref{st:join}. Thus summation over the exterior costs
$C_\rho D(t)$. This includes the empty word.

For a column $Y\in\mathcal B_k$ at $y$ define a linear map
$U_k(t)$ by projecting
\begin{equation}\label{st:local}
 \dot Y(y)+\sum_{|z-y|\le\rho\ell} H_z^\circ Y(y)
\end{equation}
through $k$ at $y$, with distances in links. The dot varies
the column at fixed bare coefficients. The order means that
the variation acts on the density first. Use the same partners
at each point by translation. For $|Y|_*=1$ the dot and
each term within $C_0\log\ell$ cost $C\ell^{k+\delta}$
before coalescence by \lref{st:entrance}, \eqref{st:carry}
and bounded forward transport. Use the original stencils
here. By \lref{st:fit} with $h=C(1+\log\ell)/\ell$ the
total projection error against separated unit fields is
at most
\[
 C(1+\log\ell)^{k+5}\ell^{-1+2\delta}
 \le C'\ell^{-1+3\delta}.
\]
In this use the outside fields can be lifted even at contact
inside the group since the group is far from them.

For the remaining cells use dyadic shells of radii $t_0$
in links and put $h=t_0/\ell$. Take $C_0$ large enough to
make the preceding exponential errors less than $\ell^{-6}$
per term, including the determining pairs. At $v\asymp t_0$
use \eqref{st:two} and \eqref{st:cost}. The earlier costs
grow only polynomially in $t_0/v$, so \eqref{st:join}
supplies the product bound for \lref{st:fit}. The error on
a shell is at most
\[
 C t_0^4\left(t_0^{-5+\delta}
             +\ell^{-4}D(t) h^{-4-\delta}\right)
              h^{-k-\delta}h^{k+1-\delta}
 \le C'\left(\ell^{-1+\delta}h^{-\delta}
                      + D(t)h^{1-3\delta}\right).
\]
The first sum is $O(\ell^{-1+2\delta})$ and the second
$O(D(t))$. All uses of \lref{st:fit} here require a small
upper bound on $\rho$ fixed after the test distances.

Average the maps over the compact group of
Section~\ref{st:columns}, acting on domain and range.
Include the transformed boxes and words. This costs only
finitely many positions. The same error holds by changing
variables in \eqref{st:local}. In fact every $H_z$ preserves
the phase identities for $\mathbb T_0$ by Section~\ref{st:variation}.
The bare columns intertwine all the actions for every value
of the parameters, so their dotted columns do also. In particular the resulting
maps commute with $\Theta$. For each basis vector of initial
weight $k$ let its coefficients solve $b'=-U_k(t)b$ within
$\mathcal B_k$. Keep the initial unit fixed, treating it as
an empty insertion. All matrices are bounded and piecewise
continuous at fixed cutoff by the finite integrals and the
invertible determining pairs. The iterated integral series
gives unique solutions. By cancellation of \eqref{st:local},
\begin{equation}\label{st:transport}
 \left|\frac{d}{dt}[Y_1(t)\cdots Y_l(t)]_x\right|
 \le C\big(D(t)+\ell^{-1+3\delta}\big)\prod_i |Y_i(t)|_* .
\end{equation}

\subsection{Comparison and convergence}

Begin with a basis orthonormal for the averaged form and
adapted to the filtration, with the unit fixed. Reflections
of moved columns are moves of the reflected columns within
their initial caps. On matched paths $g'=0$. On strength
intervals $\int|g'|=|\Delta g|$ by monotonicity, where here
$\Delta g$ denotes the endpoint change. The time lengths
are bounded by construction and \eqref{st:age}. Apply
\eqref{st:transport} to the squared norms and use Gronwall's
inequality. They stay bounded. Apply it also to pairs with
different initial caps. Thus every entry of the Gram matrix
and every required word changes by at most
\begin{equation}\label{st:modulus}
 C\big(\ell^{-1+3\delta}+|\Delta g|\big).
\end{equation}
This does not require the maps at different caps to coincide
on smaller spaces. For small error restore an orthonormal
basis by projection off earlier grades followed by the positive
inverse square root of each Gram block. This costs the same
order since the blocks after projection are within this order
of the identity. For errors bounded below use \eqref{st:words}.

At the first end of \eqref{pa:II} pull the visible columns
back by \lref{st:entrance}. Project these local insertions
on the fine lattice through their initial caps. Their original
costs are at most $C\ell^{k+\delta}$ by \eqref{st:cost}.
The residual after lifting costs at most
\[
 C\ell^{k+\delta}v^{-k-1+\delta}
 \le C\ell^{-1+2\delta}(\ell/v)^{k+1}
\]
by \lref{st:fit} at the fine spacing. Average also this
projection over the same compact group. The pullback commutes
with the phases since the mean transports commute with the
piece projections and act trivially on spin.
If $P$ is the projected column, expand both arguments of
its original pair into projection and residual. The original
pair is bounded by the endpoint identity. By \eqref{st:join}
a pair of residuals costs $C\ell^{-2+4\delta}$ and the mixed
terms cost $C\ell^{-1+2\delta}|P|_*$. Hence $|P|_*$ is bounded.
Expanding any separated word in the same manner gives error
$O(\ell^{-1+2\delta})$. This argument uses the pulled back
operators also on the shared draws, as in \lref{st:entrance}.
Their fixed enlarged supports are disjoint at this clearance.
The Gram estimate makes the projected list a basis, by equality
of dimensions. Use the same orthonormalization. Mesh differences
allow rounding to the common coarser mesh.

For consistency choose on each grade the orthogonal complement
of the earlier grades in a fixed averaged test form for that
cap. These choices persist on adding grades. By equivalence
of the forms the changes from the single form on a finite
list are bounded with bounded inverses. Include all their
pairs in the comparison. The preceding block operations,
now in the prescribed forms successively, give
\eqref{st:modulus} in these coordinates. The remaining choices
are unitary changes within the grades commuting with all
the actions and fixing the unit. Indeed each orthogonal
complement carries the prescribed quotient representation.
A linear intertwiner can be made isometric by its polar
decomposition since its squared modulus commutes also with
the antilinear symmetries.

For a fixed $g$ take the ordinary start and compare successive
powers of three. In the supremum norm of the finite tensors
on compact separated sets, minimize distance over these
unitary groups. Use multilinear interpolation on the mesh
in local frames. The mesh error is $O(1/\ell)$ there.
The triangle inequality follows by composition. Since
$\sum_i3^{-i(1-3\delta)}<\infty$, the orbits converge.
Indeed align successive bases and sum the bounds. The same
estimate on one grid compares any two starts by the paths
through the ordinary start. The strength estimate gives
continuity of the limiting orbit and convergence for
$g_\ell\to g$, uniformly on compact size intervals.

We give the details for simultaneous coordinates. Use countably
many tests by exhausting the caps, boxes, signs and a dense
set of separated positions. Every finite orbit restricts to
the prescribed smaller orbit by the common choice of forms.
The product of the compact grade groups is compact. Thus the
finite projections determine one orbit of the countable
tensors, by the finite intersection property. Equicontinuity
extends the representatives to all separate positions.

A continuous curve of such orbits on a closed interval has
a continuous representative. First consider a compact matrix
group acting on countably many finite tensors. Induct on its
dimension and then on its number of components. Near a nonfixed
value take a finite projection with nonfixed value $x$. Require
the nearest point on its orbit to be $x$. Indeed the orbit
is a compact smooth submanifold by the constant rank theorem.
The normal map $(y,u)\mapsto y+u$ is locally invertible at
$(y,0)$, and compactness gives uniqueness of the nearest
point nearby. The remaining group is the proper stabilizer.
Its quotient on this slice has the original local topology
by taking convergent subsequences of the aligning group elements.
Induction gives local lifts. Concatenate on each interval
of nonfixed orbits by a locally finite subdivision and constant
rotations at the joins. At a fixed orbit all these lifts
converge to its sole representative by compactness.

For the product of groups lift one grade at a time modulo
the tail. To represent the quotient by the remaining tail
in countably many tensors take all real tensor moments of
the Haar translates of each finite projection under that tail.
These moments are equivariant for the grade in question.
They determine the projected orbit by polynomial approximation
on a compact box, since the support of the measure is the
whole orbit. The topology agrees by compactness on the bounded
product containing the curve. Successive lifts therefore
give a continuous representative on every finite list.
On adjoining compact size intervals identify the endpoint
bases by constant invertible filtered changes. At the cutoff
align to these representatives on increasing finite tests,
increasing their number slowly enough by the uniform orbit
convergence. This chooses one change per start and cutoff,
independent of the word and box. The limiting pair forms
remain definite.

The projected mesh derivatives are bounded matrices on each
finite list. Any limit point represents the distributional
derivative off the diagonals by summation by parts, since the
projection errors there tend uniformly to zero. The limiting
words are continuous, so the derivatives are classical. The
determining pairs give uniqueness of the matrices. Repeat
with each target list to obtain smoothness. Translation
invariance follows by mesh rounding in local frames and
graded symmetry by the exterior product at disjoint supports.
Positivity now follows from \lref{st:lower}
by comparison of the empty words. This proves \tref{st:theorem}.

\begin{corollary}\label{st:examples}
The conclusion holds for one adjoint Majorana field. It holds
for $m$ massless Dirac fields in a unitary representation $W$
without fixed vectors when $2\le m I(W)<11\hv/2$.
\end{corollary}
\begin{proof}
For the former $T_K=\hv$. For the latter take the underlying
real space of $W^{\oplus m}$. Its complexification pairs
the two dual summands as in Section~\ref{S:tori}, giving
$T_K=mI(W)$ and the Dirac integral.
\end{proof}

For $T_K=1$ the factor $S^2-1$ vanishes. The scalar spin pair
then has weight three and its summed coefficient grows by
$r$ per packet at the free law. For two simple factors even
with a common charged field there are two independent squared
curvatures. One difference of means has a kernel on this plane,
so the inference of \eqref{st:two} fails. In infinite volume
the box limits for the two starts have the same limits along
the same sequences of increasing boxes.

\section{A running unit}\label{st:unit}

Here is a form with the size specified by a function of the
initial strength alone. Keep $p$ fixed. Take a fixed recipe
of Definition~\ref{st:class}, including the two arrays and the
filling law. The same two calibration values are used for
all recipes.

\begin{theorem}\label{st:length}
For each recipe there is a continuous strictly increasing
length $L(\beta)$ for all sufficiently large $\beta$, with
\[
 \log L(\beta)=\frac{\log3}{\delta_K}\,\beta+O(\log\beta).
\]
For $\ell=p3^i$, $i\to\infty$, $\ell/L(\beta)\to c\in(0,\infty)$, the
divided partition functions and divided words of
\tref{st:theorem} have common limits for all recipes,
continuous in $c$. The field changes, smoothness and positivity
for boxes with a minus sign are as in that theorem. At fixed
target $c$ the field changes can be taken to depend on
$\beta$ alone. On every compact interval of such sizes the
limiting divided partition functions of small cubes with four
minus signs satisfy
\[
 [1]_{3^{-k}Q}\asymp (1+k)^{d_G/2}
                       \big(\log(2+k)\big)^\iota,\qquad k\ge0 .
\]
\end{theorem}

\begin{proof}
Write $g_i(\beta)$ in this section for \eqref{st:size} with
$\ell=p3^i$. On the branch of \tref{st:theorem}, for $g_i(\beta)\to g>g_*$
define
\begin{equation}\label{st:iterate}
 f_k(g)=\lim g_{i-k}(\beta)
 =\log[1]_{3^{-k}Q}-81^{-1}\log[1]_{3^{1-k}Q}
 \qquad(k\ge0)
\end{equation}
using limiting divided functions on the right. These limits
exist by \tref{st:theorem} and are continuous. There is a
common $g_0^*>g_*$ above which the following hold.
For each fixed $k$, the smaller cube is itself on its
increasing branch at all sufficiently fine spacings, and
$f_k(g)>g_*$. Indeed from \eqref{st:barrier} the strength
$b_J$ can be made uniformly large, also on the whole ray
from the calibrated $\beta$ to infinity by monotonicity.
The stopping index for $i-k$ is at most $J$, using the
same packet and side floor. Its strength is at least $b_J-C$
by \eqref{st:age}, and the readings are common to the two
grids at equal bare strength. Thus this ray stays above
$D$ also for the smaller cube. Use \eqref{st:barrier} again.
All constants here are independent of $k$ once $i-k$ is
large.

Consequently $f_k$ is nondecreasing there. It is strictly
increasing. For if two arguments give the same value, use
\tref{st:theorem} at that value on $3^kQ$ and $3^{k+1}Q$.
The difference of their log integrals with the volume term
cancelled recovers the argument. In particular $f_0(g)=g$.
On compact subintervals of this ray,
\begin{equation}\label{st:small}
 f_k(g)=A_G\log(1+k)
       +(80/81)\iota\log\log(2+k)+O(1).
\end{equation}
In fact use \lref{st:last} on the grids of sides $n,3n$
at level $J-k$. By \eqref{st:age} the corresponding strength
is comparable with $1+k$, uniformly for $i$ sufficiently
large depending on $k$. This proves \eqref{st:small} after
taking the limit in $i$.

Take $a>g_0^*$ so large that $f_1(g)>g_0^*$ for $g\ge a$.
By applying \eqref{st:iterate} twice,
$f_k(f_1(g))=f_{k+1}(g)$ there. If $f_1(g)\le g$, monotonicity
would give $f_{k+1}(g)\le f_k(g)$ for all $k$, contrary to
\eqref{st:small}. Thus $f_1(g)>g$ on this ray.
Write $b=f_1(a)$. These are the two calibration values.
For each recipe let $\beta_i$ solve $g_i(\beta_i)=a$.
Then $g_i(\beta_{i+1})\to b>a$ on the increasing branch.
Hence the $\beta_i$ increase eventually and tend to infinity.
On $[\beta_i,\beta_{i+1}]$ set
\[
 L(\beta)=p3^{i+t},\qquad
 t=\frac{g_i(\beta)-a}{g_i(\beta_{i+1})-a}.
\]
This is continuous and strictly increasing. The estimate of
$\log L$ follows from that of both endpoints in \tref{st:theorem}.

For $0<c<1$ write $c=3^{-k-t}$ with $k\ge0$ integral
and $0\le t\le1$. Then
\[
 g_i(\beta)\longrightarrow f_k(a+t(b-a))
 \quad\text{when}\quad p3^i/L(\beta)\to c .
\]
Indeed if $\beta$ is in the interval indexed by $j$, then
$j-i$ is eventually $k$ for interior $t$ and the fraction
on that interval tends to $t$. Apply \eqref{st:iterate}
with that index $j$. At a shared endpoint the two formulas
agree by composition. This also shows that the limiting
two-cube ratio is strictly monotone for $0<c<1$.
Apply \tref{st:theorem} at the indicated limit.

For any compact interval of positive $c$ choose an integer
$M\ge0$ with $3^{-M}c<1$ throughout. Use spacing parameter
$\ell'=3^{-M}\ell$, size $3^{-M}c$ and boxes $3^Mx$.
The actual lattice boxes coincide. To normalize a word on
$x$, divide its value in these new units by
$[1]_{3^M Q}^{|x|}$ in the same units. This factor has a
positive limit. Bring the positions back by the same dilation.
All assertions on this interval follow, with derivatives
multiplied by $3^M$. A field is detected on $Q$ also in the
new normalization. Indeed the short pair test on $Q$ in the
original units is now a test on $3^M Q$. In \lref{st:pair}
divide by its own integral, bounded below after volume
subtraction by \lref{st:lower} for the ordinary start and
then by comparison for every start. The proof applies
unchanged. Equivalence of its form with the earlier one
follows by \eqref{st:words} in both directions.

For adjacent compact intervals choose a common sequence at
the shared endpoint. The transition matrices on each cap
and their inverses are bounded by this same norm comparison.
Take a limit of the matrices simultaneously on the countable
lists. This identifies all the endpoint tensors, preserves
the filtrations and intertwines the symmetries. Apply this
constant change on the next interval. Exhaust $(0,\infty)$
by such intervals meeting at their ends. The choices on
either side then give the same limits on crossing a join.
At fixed target size the integer $i$ is eventually the
nearest integer to $\log_3(cL(\beta)/p)$. This proves the
assertion on dependence on $\beta$.

Finally for $c<1$ the logarithm of the divided partition
function on $3^{-k}Q$ is
$\sum_{j=1}^k81^{j-k}f_j(g)$ by \eqref{st:iterate}.
In \eqref{st:small} replacing $j$ by $k$ inside the two
logarithmic terms costs a bounded error after summation,
by splitting at $k/2$. The factor $81/80$ changes the
coefficients to $d_G/2$ and $\iota$. The fixed change by
$M$ above changes $k$ by a bounded amount and the logarithm
of the divisor by $O(81^{-k})$. This proves the claimed bounds.
\end{proof}

\part{Several forces on the same matter}\label{sf:forces}

Let $G=\prod_{a=1}^kG_a$ be a product of compact, connected,
simply connected simple groups as in Section~\ref{ss:lattice}.
The factors act on the same Majorana field in a finite dimensional
real orthogonal space $K\ne0$ with $K^G=0$. A particle can carry
several charges. Each factor has its own strength.

Under two conditions the averaging and insertion bounds of Part II
hold while all strengths are large and their ratios bounded.
For large starts in a fixed neighbourhood of the ratios of the
drifts, one can refine the grid indefinitely. Each ordinary start
there gives common box limits for all the actions, fillings and
spin operators of \tref{sf:box}. One refinement of the start
multiplies the length unit in links by three.

Use the real isotypic parts $K_\alpha$ and the complex pieces
$V_j=\bigotimes_a V_{aj}$ of Section~\ref{S:setting}, with
multiplicity. Use the long root index in each factor, zero on
the trivial representation. Put
\begin{equation}\label{sf:index}
 I_{aj}=I(V_{aj})\prod_{c\ne a}\dim V_{cj},\qquad
 T_{a\alpha}=\tfrac12\sum_{j\in\alpha} I_{aj},\qquad
 T_a=\sum_\alpha T_{a\alpha}.
\end{equation}
Write $I=(I_{aj})$, $\mathsf T=(T_{a\alpha})$ and let $h_a$
be the dual Coxeter number. The two conditions are
\begin{equation}\label{sf:conditions}
 2T_a<11h_a\quad(1\le a\le k),\qquad
 e_\alpha\notin\mathsf T^{\mathsf T}\Z^k\quad\text{for every }\alpha .
\end{equation}
The first gives positive rates of decrease. The second keeps
each coordinate vector out of the integer row lattice. It
excludes every mass by an exact rotation.

In the table $V_m$ is the defining representation of $\SU(m)$
and $\mathrm{Ad}_m$ its complex adjoint. Each tensor uses
two distinct factors. Take the underlying real space unless
a real form is specified.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Matter & Columns of $\mathsf T$ & When both conditions hold\\
\midrule
$m(V_M\otimes V_N)$ & $(mN,mM)$ & $m\gcd(M,N)>1$, $2mN<11M$, $2mM<11N$\\
$m(V_3\otimes V_2)$ & $(2m,3m)$ & $m=2,3$\\
$(V_3\otimes V_2)\oplus V_3$ & $(2,3),(1,0)$ & Always\\
$m$ real forms of $V_2\otimes V_2$ & $(m,m)$ & $2\le m\le10$\\
$V_2\otimes\mathrm{Ad}_3$ & $(8,12)$ & Always\\
$\bigoplus_a\fg_a$ over $\R$ & $h_a e_a$ & Always\\
\bottomrule
\end{tabular}
\end{center}

At one separation the covariances of local readings of squared
curvature give a matrix diagonal in the factors at the free law.
This pair separates the strengths even when they fall together.
Two cube sizes then confine them by strict convexity of
$v\mapsto\log(e^v+1/4)$.

\section{Rotations and averaging}\label{sf:averaging}

Use the sum of squared chords, the direct sum metric and the
kernel \eqref{sev:b}. With $s_a$ of \eqref{eq:rate} put
\[
 d_a^0=s_a\log3,\qquad d_a=d_a^0(1-2T_a/(11h_a)),\qquad
 d_*=\min_a d_a,\qquad C_T=2+10/d_* .
\]

\begin{lemma}\label{sf:rotation}
The entries of $\mathsf T$ are integers. The filled field gives integers
$Q_a$ common to the pieces, with
\[
 \ind D_j=\sum_a I_{aj}Q_a
\]
on piece $j$. The group of piece rotations preserving the starting
density on every filled background, on all grids, is
\[
 \mathbb T_0=\{\theta:I\theta=0\bmod 2\pi\}.
\]
On the contribution with vector $Q$ the multiplier in
\pref{P:chiral} is $\exp(iQ^{\mathsf T}I\theta)$ at every level.
On a charged insertion it has the further factor $\exp(iq\cdot\theta)$.
These rotations exclude every scalar mass invariant under
\eqref{qk:e:sym} and the lattice symmetries exactly when the
second condition of \eqref{sf:conditions} holds.
\end{lemma}

\begin{proof}
Restrict to one root subgroup at a time in \lref{qk:L:integer}.
This gives integrality on each real part, including trivial summands,
and for a unit $X\in\fg_a$ gives
\begin{equation}\label{sf:trace}
 -\Tr_{\KC} dR(X)^2=C_a T_a/h_a .
\end{equation}
A trace with one generator in each of two factors vanishes. On a
tensor product it contains the trace of a single generator, zero
since each algebra is its own derived algebra.

Use one face test on the sum of squares. Componentwise
extensions from the common kept cells give the required chord
bounds with a fixed enlargement. For any admissible filling
apply the index argument to the resulting product field.
The rule estimates from \eqref{IX:size} through \lref{IX:coarse} use
a unitary transport and the bound by the group distance. Use the
product distance there. Refinement in \lref{IX:refine} projects to
the same refinement in each factor. The cocycle of \pref{IX:bundle}
is the tuple of the resulting cocycles. Thus \pref{IX:fine} applies
to a connection on this product bundle in each tensor representation.
The clutching group is now $\bigoplus_a\Z$, with the generators used
in \tref{IX:T}. The trace of the curvature square is the sum of the
traces in the factors with the multiplicities in \eqref{sf:index},
by the trace calculation above. The last index calculation of
Section~\ref{S:proof-index} gives the assertion. Every coordinate
generator occurs by sampling a smooth connection on that bundle
sufficiently finely. The filling then keeps the whole field.

Use the product of the torus inversions for $\sigma$. The proof of
\lref{mat:poly} uses $\det\pi=1$, which holds on each factor. Apply
it to their direct sum. In \lref{qk:L:chevalley} the inversion takes
each tensor representation to its conjugate. An irreducible tensor
is self-dual just when all its factors are. Then the tensor of the
antilinear structures squares to the product of their signs. Thus
the three multiplicity constructions there apply, also for two
quaternionic factors giving real type. The proof of
\lref{qk:L:colour} is unchanged. In particular the invariant
constant scalar pairs have one coefficient per real part.
Use the product mean for the one group element in \eqref{CH:Q}.
The path choice in the transition region may be common to all
factors. Orthogonality gives \eqref{CH:Q} exactly.
In \lref{CH:L4} the trace is now $-\sum_{a,j}Q_a I_{aj}s_j$ after
division by two. Lemmas~\ref{CH:L1}, \ref{CH:L2} and \ref{CH:L5}
give the two multipliers as in \pref{P:chiral} and \cref{CH:O}.
The starting exponential has nonzero body even at nonzero index.
The coordinate bundles therefore give necessity as well.

Use angles $-\phi_\alpha/2$ on the pieces of part $\alpha$.
The substitutions are $S_\alpha=\exp(i\phi_\alpha\gamma_5/2)$,
and the allowed $\phi$ satisfy $\mathsf T\phi=0\bmod 2\pi$. A mass on
this part has the two characters $\exp(\pm i\phi_\alpha)$.
The annihilator of this kernel is the integer row lattice
$\mathsf T^{\mathsf T}\Z^k$.
Indeed integer changes of coordinates reduce the matrix to Smith
form, where each nonzero diagonal entry $l$ allows multiples of
$2\pi/l$ and a zero allows all angles. This also gives a finite
choice of angles testing each forbidden mass.

Conversely if $\mathsf T^{\mathsf T}u=e_\alpha$ with $u$ integral, the
entries of $I^{\mathsf T}u$ are constant on each real part since
dual pieces have equal indices. On $\alpha$ the entry is $2/m$
where $m$ is the number of pieces there. Hence $m=1$ or $2$.
It is zero elsewhere. Two copies of real type are impossible
since \lref{qk:L:integer} makes each index even. For $m=1$
the two chiralities have charges $\pm2$ on that coordinate.
For $m=2$ conjugation exchanges the pieces by
\lref{qk:L:chevalley}, so the charges are $\pm(1,1)$.
In both cases they are $\pm I^{\mathsf T}u$. Every exact
piece rotation fixes this mass.
\end{proof}

\begin{corollary}\label{sf:examples}
The table gives exactly the solutions of \eqref{sf:conditions}
for the indicated matter, with $M,N\ge2$ and $m\ge1$.
For one factor the second condition is $T_1\ge2$.
\end{corollary}
\begin{proof}
The defining index is one by restriction to two coordinates.
The adjoint index of $\SU(M)$ is $2M$ by the trace on
endomorphisms. Complexifying an underlying real space gives
the representation and its dual. Thus the first row has one
column with entries of greatest common divisor $m\gcd(M,N)$.
The tensor of two doublets has real type, so one real form
contributes half the column of the underlying real space.
The doublet times the complex adjoint has quaternionic type.
In the third row every lattice vector $(u,v)$ satisfies
$3\mid u-2v$. These facts and \eqref{sf:index} give the table.
For one factor the row has positive integer entries. It
generates a coordinate vector just when its sum is one.
\end{proof}

\begin{theorem}[Averaging with several strengths]\label{sf:flow}
Assume \eqref{sf:conditions}. Start with $\exp(-\sum_a\beta_a W^a/2)$
and the filled overlap of Section~\ref{S:lattice}. Fix
$\mathcal R<\infty$. Theorem~\ref{fw:main}, Proposition~\ref{P:flow}
and Theorem~\ref{mat:insertions} hold with the following conventions.
Use the side, mesh and volume conditions of Section~\ref{fw:list}
with $C_T$ above. At every level through the stated end require
$b_l=\min_a b_{a,l}\ge B_*$ and $\max_a b_{a,l}\le\mathcal R b_l$.
Use $b_l$ in all bounds and cutoffs. The constants may depend on
$\mathcal R$.
\begin{enumerate}[nosep]
\item $b_{a,0}=\beta_a$. In \eqref{fw:drift} the first two terms
are, for each $a$,
\[
 |b_{a,l+1}-b_{a,l}+d_a|+|c_{a,l+1}-d_a^0+d_a| .
\]
Use one comparison density with face exponent
$-\sum_a c_{a,l}W^a/2$ at level $l>0$. In \eqref{e:step}
and \eqref{fw:m} every link kernel is the product at the
individual strengths. In the admissibility and chain
statements read the smooth coefficient and drift separately
for each factor, with $\delta_0=d_a^0$ and $\delta_K=d_a$.
\item Replace $b_l\mathsf C_l$ by $\sum_a b_{a,l}\mathsf C_l^a$
and require $c_a(g_l)=0$ for all $a$. Use the tuple of classical
minima in \eqref{fw:Dcl}. Use one normalization, contact and mass
per real isotypic part. In \eqref{fw:mass} take the maximum
of the absolute masses on the left and the full incident norm
on the right. The periodic adjoint alternative means
$K=\bigoplus_a\fg_a$.
\item Use the free link law in each ideal separately, independently,
and $b_{a,l}^{-1/2}$ in its exponential in \eqref{e:mark-row}
and in the free comparison. The rows and sections take invariants
under the full product. Use \lref{sf:rotation} for the phases.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Positive comparison.}
For bounded face coefficients and
\begin{equation}\label{sf:age}
 b_{a,h}\ge b_{a,j}+\tfrac12 d_a(j-h)-C,\qquad h\le j ,
\end{equation}
combine \tref{sev:main} and \pref{fw:mchain}. The comparison
at fixed output is a product, also for the separate starts
and joint laws of \pref{pa:start}. In \eqref{sev:runrec}
add $c_{a,l}$ to the new strength and the bounded source
$c_{a,l}(W^a/2-\mathsf C_l^a)$ of coefficient zero to the
remainder. Each face cancels in exchange and in (D).
Use the volume error of \pref{fw:mchain} in (S3).

For \lref{fr:fail} add the Hessians. The bounds use $b_l$
below and $\mathcal R b_l$ above. Separate slot tests give
a product between two balls of fixed radii. In (P1), (P2)
a witnessing chord has a component at least its size divided
by $\sqrt k$. Choose the thresholds accordingly before $R$
in Table~\ref{ind:table}.

The minimum satisfies \eqref{sf:age} with $d_*$. This sums
the age bounds of Section~\ref{fw:secB} including the caps
since $C_Td_*/2>\log81$. Restore all components in the
same neighbourhood in \eqref{fw:price}. The prices multiply
for a fixed restoration. Use one list of blocks and thin its
witnesses in \eqref{fw:ext}, \eqref{fw:comp} and
\cref{fw:cor-present}. At zero \lref{fw:start} uses this
factorization and \lref{mat:poly}. Reality, \eqref{e:GW}
and normalized pins give \ref{fw:l-pos} by \lref{fw:pf}.

\paragraph{The regular integral.}
In Lemmas~\ref{fw:free}, \ref{fw:curvedA}, \ref{fw:subst},
\ref{fw:twoleg} and \ref{fw:spin} the spin rows use the full
transport, with $\|\sum_a dR(X_a)\|\le C|X|$. The stationary
rows of \lref{fw:centre} form a direct sum. Thus the area
bound on transports and the inverse and square root estimates
of Section~\ref{fr:jets} apply. Use \lref{qk:L:colour} in
\eqref{qk:e:jets}.

Freeze each leading cost and its pins at $b_{a,i}$ on a
packet from $i$ to $j$. With $b=b_i$ the triangular factor
in \eqref{fr:chart} and the offset in \eqref{fr:offset} are
\[
 H=\bigoplus_a (b/b_{a,i})^{1/2}H^a,\qquad
 \sum_{a,l,e}(b_{a,l}-b_{a,i})E_e^a(X_l^*,X_{l+1,e}^*) .
\]
The unit factors $H^a$ of \lref{ct:hessian} give identity
Hessian in these noises. The inverse costs an extra
$\sqrt{\mathcal R}$ at most. Offset coefficients are bounded
at fixed length. Sum the dimension constants in \eqref{fw:J}
with $\log b_{a,i}$ in the respective dimensions.
They are common to all tori as in Section~\ref{fr:capped}.

In \lref{fr:station} a link increment costs $C_r b_{a,i}^{-1/2}T$,
a cubic error $C_r b^{-1/2}T^3$ per site. After subtraction
of the classical terms the raw force and Hessian errors cost
$O_r(1)$. In \lref{fr:charge} the leading costs in
$\log(p_i/m_i)$ cancel separately. The new face terms have
bounded oscillation per changed site. This keeps the full
prices in \eqref{fr:pay}. Propositions~\ref{fw:gas} and
\ref{fw:log} use these bounds with common tapers and draws.

For \lref{fr:orders} the scalar Hessian at one is diagonal
by \lref{sev:mixed}. At zero noise the image of constant curl
$F_a$ is $r^{-2}F_a$ in its own ideal. Thus \lref{sev:onestep}
gives the scalar contraction on the simultaneous kernel of all
$c_a$. In the higher orders the leading term in a differentiated
substitution has one stationary row per differentiated argument,
also when the arguments belong to different factors. Hence the
coefficients $C_p r^{4-2p}$ for order $p$ and the additional
leg factors of \eqref{fw:substb} are unchanged up to fixed
constants. At fixed ratios of strengths the first noise terms
are odd under simultaneous reversal of the noises. Two increments
cost $C_r/b$ in fixed moments. These are the estimates of
\pref{fw:smooth}, with its scalar subtraction in every ideal.
In \eqref{fw:newcore} take every $c_a$ of the same averaged scalar.
The proof of \pref{fw:bounds} adds at most
$\sum_a |c_a(g')|\norm{\mathsf C_j^a}\le C_r$ in the scalar
bound. The slope computation of \lref{fw:slope} and the
two subtractions in \eqref{fw:zbound} use only the spin pole
on each part.

\paragraph{The drift.}
In \lref{fw:classlim} the convergence of the centres holds
in every ideal. The mixed inverse identity for the spin
operator has the same two means as before. For \lref{fw:onepacket}
the linear pin discrepancy on constant curl is zero.
Averaging at fixed $b_i/b_{a,i}$ gives the same even expansion
in $b_i^{-1/2}$. Elimination in \lref{fw:additive} preserves
every $c_a$ since $r^4(r^{-2})^2=1$. In \pref{fw:number}
choose the wave in $\fg_a$. All other stationary link histories
stay trivial. The first derivative of the scalar at one is zero
since $(\fg^*)^G=0$. The two vertices in \eqref{fw:bubble}
have trace factor $C_a T_a/(2h_a)$ by \eqref{sf:trace}.
The alias estimates of Section~\ref{fr:wave} use the free
minimum in that same ideal. Thus the increment is
\[
 -d_a^0+\frac{C_a T_a\log3}{12\pi^2 h_a}
   +O(\theta^l+b_l^{-1}).
\]
This includes a factor acting trivially. Reserve the errors
$\min(1,d_*/4)$ in \lref{fr:order}. Its comparison of two
computations of an end uses one transverse Hessian in each
ideal and one spin slope per part. It gives \eqref{sf:age}
before the use of the comparison at the new level. The
equations fixing $c_{a,l}$ have identity matrix, since
$c_a(W^c/2)=\delta_{ac}$. This closes the reservations and
the comparison induction. A $\mathrm U(1)$ factor has an invariant
linear curvature and zero adjoint trace. A nontrivial matter
trace there contributes a positive increment. At $2T_a\ge11h_a$
the strictly positive slope in \eqref{sf:age} is lost.

\paragraph{The mass.}
For each part choose one of the rotations of \lref{sf:rotation}
with $e^{i\phi_\alpha}\ne1$. In \lref{fw:conv} set
$S=\bigoplus_\tau S_\tau$ and $\mathsf c=a_j(S^2-1)/2$.
A zero covariance means evaluation at zero in those variables.
The free inverse in \eqref{fw:freeward} is the direct sum
on the parts. In \eqref{fw:quadward} first sum the connected
pairs with all colours. The tree estimate uses the full
incident norm. Only then take the short row and the positive
chirality on $\alpha$. The left side of \eqref{qk:e:masseq}
becomes
\[
 m_{j,\alpha}\left(1-
 \frac{e^{i\phi_\alpha}}{1+\mathsf c_{\alpha,+}m_{j,\alpha}}\right).
\]
The brackets are bounded away from zero for the finite set
of choices. This proves \lref{qk:L:stepmass} and \eqref{fw:mutom}.

In \lref{fr:early} the covariance of the spatial averages in
units of $b_0^{-1/2}$ is scalar on each ideal, with positive
coefficient $v_a b_0/b_{a,0}$ by the same cell Hessian test.
Cross terms vanish. The coefficient on the four selected
generators is proportional to
\[
 \det C_{++}\sum_{a,c}v_a(b_0/b_{a,0})
             |\langle u,dR(T_{ac})w\rangle|^2
\]
in a real colour basis, with $T_{ac}$ an orthonormal basis
in ideal $a$. At least one summand can be made positive
since $K^G=0$. The tails in relative displacements are uniform
in the ratios. Truncate to a fixed finite set losing less
than half this lower bound. This suffices for the incident
norm, even if the largest coefficient changes location.
This proves the early mass estimate.

\paragraph{Older places and insertions.}
Proposition~\ref{fw:old} and \lref{fw:upper} use
\eqref{fr:pay} and the same scalar cancellation. In
\lref{fw:lower} the minus sign test is at one. For the
periodic adjoint use the three generators constructed there
in each simple ideal, taking the tuples of these generators.
The common Lie algebra centralizer is zero. The first order
operator on the zero modes is the direct sum of the invertible
Pauli blocks there. The cost of the links is at most
$C_N\mathcal R b_h$ times the fourth power of the displacement.
This gives the required arbitrarily small exponent.

The initial ratios of \pref{mk:initial} factor over disjoint
edits. Use the joint restoration in Lemmas~\ref{ct:canonical}
and \ref{ct:normalized}. In Lemmas~\ref{ct:class},
\ref{ct:hessian} and \ref{ct:input} use $H$ above. Freezing
at $b_{a,i}$ costs $O_r(1)$ in the raw Hessian. Use
$U=-\sum_{a,l}c_{a,l}W^a/2$ in Section~\ref{ct:positive}.
These bounds and the spin rows give Lemmas~\ref{ct:shrink},
\ref{ct:insert}, \ref{ct:charge} and \ref{ct:substitution},
hence \lref{ct:gas}. In \lref{ct:slots} the sizes scaled by
$\sqrt{b_{a,i}}$ and $\sqrt{b_i}$ are equivalent. Since
$b_{a,i}/b_{a,j}=1+O_r(b_i^{-1})$, the change in the Gaussian
law on fixed tree boxes tends to zero in total variation by
rescaling. This gives \lref{mk:cut}.

Use these kernels in Lemmas~\ref{mk:book}, \ref{mk:local}
and \ref{mk:period}. In Lemmas~\ref{mk:flat}, \ref{mk:jets}
and \ref{mk:read} take the curl covariance and polynomial
right inverses in each ideal. Use the same scaled exponential
in both integrals of \lref{mk:lim}. In \lref{mk:small} the
linear average vanishes since $\fg^G=K^G=0$. In
\lref{mk:flatread} project onto all invariant tensors.
In \pref{mk:separated} each covariance joins two ends of
the same species and colour.
\end{proof}

\begin{corollary}\label{sf:mixed}
One may add $U=\sum_x U_x$ to the initial link cost, where
the $U_x$ are real gauge invariant shares with the lattice
symmetries and $\sigma$ symmetry, vanishing at one, of
uniformly bounded range and with uniform bounds on the values
and derivatives of each fixed order. Use the same local rules
on all periods. They may depend on all the factors.
Assume $c_a(U)=0$ for every $a$. In the upper bound at level
zero in \ref{fw:l-pos} replace $m_0$ by $e^{-U}m_0$.
For example one can take
$\sum_p t\,d_p(Y^a)^2d_p(Y^c)^2$ for $a\ne c$ and bounded
real $t$.
\end{corollary}
\begin{proof}
Omit $U$ in the positive comparison. The bound at zero
follows from \lref{fw:pf}. At zero take $g_0=U$ in \lref{fw:start}. Its
norm and all required higher site sums are bounded by
the range and derivative bounds. For the cover substitute
\[
 \sigma_Z\longmapsto
 \sigma_Z\exp\{U(V)-U(Y^{\{Z\}})\}
\]
in \eqref{fw:allc}. This is exact since no share meets two
edits of distinct clusters. The factor for a tag of $n$
blocks costs at most $\exp(C L_0^4 n)$. Its reads lie
within fixed range of the edits. Including their collars
costs at most $C n(1+L_0/J)^4$ more cells for cell side
$J$ proportional to $\log b_0$. The cell weights therefore
fit \eqref{fr:tag} with an enlarged constant, also at fixed
block support by summing the possible old supports inside
the new collars. The same substitution in \pref{mk:initial}
fits the rough allowance since $L_0^4=O(\log^4 b_0)$.

In the regular integral the additional term at the centre
is $U(\widehat X)$. Its increments are $O_r(b_0^{-1/2}T)$
per site on the tapered chart. The linear noise has zero
mean. Thus \eqref{fw:smg} starts with a bounded source at
each short bare length, and \lref{fw:onepacket} gives a
change of order $O_r(1/b_0)$ in each coefficient since
$c_a(U(\widehat X))=c_a(U)=0$. In \lref{fr:early} a scalar
vertex has no external legs and cannot enter the variance
of the two quadratics. In the mark estimates the extra
regular factor has the same bounded derivatives and zero
linear term at one. Its variation on bounded scaled data
is $O_r(1/b_0)$, so the free readings are unchanged.
\end{proof}

\section{Measuring the strengths separately}\label{sf:pairs}

Assume \eqref{sf:conditions}. Use the boxes and signs of
Section~\ref{st:starts}. Fix $p$, the mesh and the common bounds
of Definition~\ref{st:class}. A recipe has link cost
$\sum_a B_a A^a(Y^a)+U(Y)$. Each $A^a$ satisfies the first
clause in its factor. Take fixed $U$ as in \cref{sf:mixed},
allowing arbitrary $c_a(U)$. Use the other clauses on the product,
with the same spin arrays on all colours. Fix an ordinary
recipe with $A^a=W^a/2$, $U=0$ and the ordinary overlap.

\begin{theorem}[Box limits from a start]\label{sf:box}
There is a refinement map $T$ on ordinary starts and a map $P$
from each recipe to the ordinary one, given by \eqref{sf:ode}
with the initial shift below. Both are diffeomorphisms onto
their images on $\min_a B_a>u_0$, $\max_a(B_a/d_a)<2\min_a(B_a/d_a)$
for some $u_0$. They are independent of the box and spacing.

There are $\rho>0$ and $D_0$ such that for every integer $D\ge D_0$
one may take any ordinary seed
\begin{equation}\label{sf:seeds}
 B\in V_D=\{B:\max_a |B_a/d_a-5D|<\rho D\}.
\end{equation}
The $B_a/d_a$ range independently from $(5-\rho)D$ to
$(5+\rho)D$. Thus every fixed set of seed ratios satisfying
\[
 \frac{\max_a(B_a/d_a)}{\min_a(B_a/d_a)}
 <\frac{5+\rho}{5-\rho}
\]
is covered at all sufficiently large scales.
All forward iterates are defined. At $\ell=p3^i$ use
\[
 B^{(i)}=P^{-1}T^i B,\qquad
 B^{(i)}_a/d_a=i+O(\log(2+i))
\]
with the bound uniform on compact sets of seeds.

As $i\to\infty$ the divided integrals \eqref{st:size} and all
divided words at separate points have common limits for all
recipes, even varying with $i$. The limits are continuous in the
seed and convergence is locally uniform in the seed and the
separate points. For each recipe the invertible filtered field
changes can be chosen continuously in the seed.
The assertions of \tref{st:theorem} on symmetries, pairs,
derivatives and positivity on boxes with a minus sign hold
with $\mathbb T_0$ of \lref{sf:rotation}.

One choice of frames serves on the union of the $V_D$ and
their forward translates. The limits agree on overlaps.
Replacing $B$ by $TB$ rescales the unit by three. There is a
continuous invertible filtered identification of the fields
under which every word $W$ at positions $y$ satisfies
\begin{equation}\label{sf:scale}
 [W(y)]^{TB}_x=
 \frac{[W(y/3)]^B_{x/3}}{([1]^B_{Q/3})^{|x|}} .
\end{equation}
On compact sets of seeds, uniformly for $j\ge0$,
\[
 [1]^B_{3^{-j}Q}\asymp (1+j)^{\dim G/2}
                  (\log(2+j))^{\#\{a:G_a\simeq\SU(2)\}} .
\]
\end{theorem}

\subsection{The variation}\label{sf:variation}

Write $u=\min_a B_a$. Allow $\max_a(B_a/d_a)/\min_a(B_a/d_a)$
up to four on paths and up to ten on prefixes.
First replace $B_a$ by $B_a+c_a(U)$ and subtract
$\sum_a c_a(U)A^a$ from $U$. This preserves the law.
Use the shifted $B$ in the path formulas and in the free
normalizations of Section~\ref{st:columns}.
On one grid turn off the remaining $U$ on a segment and
use the paths of Section~\ref{st:path} to a common ordinary
recipe. On two grids use the
product of \eqref{pa:II} with the parameters
\begin{equation}\label{sf:path}
 \beta_a=B_a,\qquad B_{\rm visible}^a=B_a(1-\chi(t)).
\end{equation}
Thus the independent variables $B_a$ multiply the whole leading
costs of kinetic number one. Here $\chi$ is from \eqref{st:strip}
at width three. Use the same parameter in the spin interpolation
of \lref{st:polar}, then the switches at the visible end.
At fixed $B$ the ends give the ordinary fine and visible
integrals at $B$, respectively. Use a common pin width and
a common internal coefficient in \eqref{pa:cost} for all factors.

\begin{lemma}\label{sf:entrance}
Lemma~\ref{st:entrance} holds with $b_{a,0}=B_a$,
\eqref{sf:age}, the drift and the conventions of
\tref{sf:flow}. Let $J$ be the cell share of the time variation
at fixed $B$ and $D_a$ the share for $\partial_{\log B_a}$,
acting on the density, modulo numbers. They have bounded entrance
cost. Their free rows in the squared curvatures are respectively
zero and $-q^4 e_a/2$. Take $F_a=-2D_a/q^4$ as the curvature
columns, with their free means removed.
\end{lemma}

\begin{proof}
On one grid use the positive comparison of \lref{st:entrance}
with $A^a$ in each factor. The proof of \cref{sf:mixed} applies
to the remaining $U$. Its time share has zero free reading
modulo numbers. A scaled link derivative falling on it costs
$O(u^{-1/2})$.

In \lref{pa:kin} the quadratic minimization in an orthonormal
basis is a sum of identical scalar problems. Thus $\chi$ is
common and $1-t+1-\chi(t)\ge1-t/2$. Apply \pref{pa:start}
in each factor. The hidden Hessian in Section~\ref{st:first},
in units of $u$, is the direct sum with multipliers $B_a/u$.
These lie in a fixed compact subinterval of $(0,\infty)$.
The triangular chart with scales $B_a^{-1/2}$ therefore has
the same row bounds. Take the union of the failure events in
\lref{pa:hidden}. The exchange costs add. The remaining
oscillation per changed site is bounded since each comparison
has the same leading minimum as its factor in the density.
This gives the initial connected estimates of \lref{st:entrance}.

For \lref{st:polar} use the product mean and cut off in the
sum of squared distances. Each retained link is close to its
straight word in every factor. The polar gap follows from the
same free symbol and \lref{IX:box}. The index on each piece
stays equal to its compressed value. At a switch the two
index vectors may differ. Both densities have the same exact
phases by \lref{sf:rotation}. The matrices $L_z$ of
Section~\ref{st:variation} commute with the piece projections.
Thus each time share preserves the exact phases.

Take the continuous transverse readings of Section~\ref{st:first}
in each ideal on the same auxiliary cubes, using the entering
minimum $u'$ for their size. The long term costs $O((u')^{-P+4})$
in each reading. Correct by the separate face terms and the
spin stencils of \lref{st:entrance}. The proof of \tref{sf:flow}
then gives the drift with these errors absorbed. The readings
at the ordinary visible end agree with those on the single
grid since the hidden law integrates to one.

In $D_a$ include every normalizer of \eqref{pa:II}. For a
normalized factor of cost $B_a f$ let brackets denote its
conditional mean. Its logarithmic derivative and the derivative
of that insertion are
\[
 S=-B_a(f-\langle f\rangle),\qquad
 \partial_{\log B_a}S=S-B_a^2\Var(f).
\]
Multiply by the power of the factor in \eqref{pa:II}.
A time derivative differentiates that power and the visible
coefficient. On the regular chart centre $f$ at its minimum
in the integration variables. In the internal cell first
fix a tree. The minimum is nondegenerate by the slot bounds.
After translation to it and rescaling as in \pref{pa:start},
$B_a(f-\min f)$ and its fixed chart derivatives in the
parameters are bounded by a polynomial in the rescaled
variables. The Gaussian bound pays all fixed moments.
In particular the conditional mean tends to half the number
of free coordinates. The complementary chart costs exponentially
little. On a failed block fixed powers of $u$ suffice.
Thus $S$ and its derivative have the growth and product bounds
of the action insertion in \lref{st:entrance}. Agreement
follows from the fixed ranges and the stationary row bounds.

In the free row the hidden Gaussian adds only a number to a
quadratic insertion evaluated at its stationary mean.
The rescaled pin normalizers contribute only their flat values.
The sum of the latter terms differentiates the minimum, since
the slot gradient vanishes. Its kinetic number in factor $a$ is
$B_a\chi(t)+B_a(1-\chi(t))=B_a$. A constant curl gives the same
share in every cell. With the scaling $B_a^{-1/2}$ this gives
$-q^4/2$ for $D_a$ and zero for $J$ by \eqref{st:speed}.
The spin variation reads flat links to this order. The switches
are idle there. On one grid the kinetic number is again $B_a$.

The $F_a$ are local link functions on the joint variables.
At the fine end the score of a forward pin integrates to zero
at fixed fine links. At the ordinary visible end first integrate
the crossing scores, then the internal scores at fixed visible
links. Each vanishes conditionally. For separated products
the other stencils miss the integrated slots. This proves the
endpoint assertions of \lref{st:entrance}, with constants
subtracted as in Section~\ref{st:columns}.
\end{proof}

\subsection{Pair tests}\label{sf:tests}

Here and below a stop on a cube of side $m=p3^i$ in links
leaves a fixed large side $n=p3^l$ and has depth $i-l$.
A bounded number of levels can be left over to fit a packet.
Use four minus signs for every measuring cube.

\begin{lemma}\label{sf:last}
The terminal bounds of \lref{st:last} hold with
$\prod_a H^a_V(b_{a,j})$ in place of $H_V(u)$, the superscript
denoting the function of the simple group. With the terminal
strengths in a bounded interval above the required floor on
the reference cube, Sections~\ref{st:spin} and \ref{st:read}
apply with the conventions of \tref{sf:flow}. On the reference
cube alone, the pair and projection estimates there are uniform
also as the minimum terminal strength tends to infinity, using
ordinary means on that cube.
\end{lemma}

\begin{proof}
The tree coordinates of \lref{st:last} and the bounds by the
energy are products. Apply its proper centralizer estimate to
each simple algebra separately. The joint spin amplitude is
bounded, and bounded below near the tuple of identities.
This gives both bounds and the moments by reducing the rates.
For the virial in ideal $a$ first freeze the joint amplitude
at each central tuple. The error divided by the product of
the $H^a_V$ tends to zero by equicontinuity, concentration
and the moment bounds. In each neighbourhood the integral
then factors. Apply the last calculation of \lref{st:last}
to the $a$ integral. The tuple at one gives a uniform lower
bound after division by the product, so the normalized mean
of $b_{a,j}\mathsf C_j^a$ is $p_a(V)+o(1)$.
The integrated rough error still beats every power of the
largest strength. For bounded terminal strengths the change
of stop in Section~\ref{st:spin} costs a bounded amount by
\eqref{sf:age} and \eqref{fw:eps}. For a minus sign on another
box, in \eqref{st:frozen} use the rotations of \lref{sf:rotation}
at contact one. The linear term on $\alpha$ is
$(S_\alpha^2-1)m_\alpha$. Taking the maximum of these mass
bounds and using the full spin norm gives \lref{st:lower}.

In \eqref{st:carry} use all the columns of \lref{sf:entrance}
and the remaining columns of Section~\ref{st:columns} with
the indicated colour scalings. In \lref{st:pair} the free
reflected form is the tensor form for independent colours,
restricted to the invariants of the product. The injectivity
test by independent momenta precedes this restriction and
remains valid on it. The source graph argument, the comparison
of residues, \eqref{st:join} and \lref{st:fit} use just the
row, join and restriction bounds and this invertible form.
The phases commute with the reflected test by
\eqref{qk:e:Gtheta}. On the cube alone use the moment bound
at the original terminal side for the last forward transport
in \lref{st:pair}. It is uniform up to infinite strength.
\end{proof}

The even scalar rows through four invariant under the symmetries
of the density are the unit, the $k$ curvatures squared and the
spin equations $\mathcal K_\alpha$ of Section~\ref{st:columns}.
Indeed a single occurrence of an ideal in a pure link tensor
vanishes by averaging. Two different ideals in a pure link
monomial require weight at least eight. For two occurrences
the invariant metric is unique within each ideal, and the
reflection and permutation argument of \lref{st:signal} applies.
A mixed pair of spinors and one curvature costs five. For
the remaining pair use \lref{qk:L:colour}, the Clifford
reflections and \lref{sf:rotation}. In the regular reading
of an invariant density the omitted entries are $o(1)$ times
its mark norm. In the conjugation calculation of \lref{st:signal}
take $S=\bigoplus_\alpha S_\alpha$, $Z=a_j(S-S^{-1})/2$.
The contraction there is unchanged on each part, and one
inverts the induced action subtracted from one on each
forbidden pair with its chosen rotation. This works on
residuals of invariant columns too.

Let $[F,H]_m$ denote the covariance on this cube of $F$ at
$e m e_1$ with $H$ at zero. Here $e$ is a small fixed power
of $1/3$ as in \eqref{st:form}. The insertion $H$ can act
on the density. On these real scalars the form on the $F_a$
is symmetric by reflection and spin reality. For a bounded
invariant share $X$ set
\begin{equation}\label{sf:fit}
 \sum_c [F_a,F_c]_m\, w_c(X;m)=[F_a,X]_m .
\end{equation}
Use the same $p$ for all tests. The measurements involve
finite integrals only.

\begin{lemma}\label{sf:match}
Fix $0<\delta<1/40$. Choose the packet, terminal side and
floors as in \lref{sf:last} for cap four. For large $m$ the
matrix in \eqref{sf:fit} is positive definite and
\[
 c m^{-8-2\delta}|v|^2\le
 \sum_{a,c}v_a[F_a,F_c]_m v_c
 \le C m^{-8+2\delta}|v|^2 .
\]
The coefficients $w$ are bounded for the shares of
\lref{sf:entrance}. Two admissible tests of sides $m,m'$ with
the same packet, possibly with different fixed terminal sides
and different sufficiently short fixed displacement fractions,
at the same path parameters and strengths satisfy, for the
same share of \lref{sf:entrance},
\begin{equation}\label{sf:agreement}
 |w(X;m)-w(X;m')|\le C\min(m,m')^{-\lambda}
\end{equation}
with $\lambda=1/3$. For $J$, $w=o(1)$ as the side and
minimum starting strength tend to infinity.
\end{lemma}

\begin{proof}
Use $r=3^s$ large for two marks and their joins.
Carry $F_a,\mathcal K_\alpha$ at centred places as
in \lref{st:signal}. Normalize the indicated rows together
modulo constants at each packet. Write $U_h$ for the normalized
columns at depth $h$ and $C_h$ for the coordinate matrix of
the original list in them. Thus
\[
 C_{h+s}=A_h C_h,\qquad
 A_h=r^{-4}I+o(1),\qquad
 \|A_h^{\pm1}\|\le r^{\mp4+\delta},\qquad
 \|U_h\|\le Cr^\eps .
\]
Here $o(1)$ tends to zero with increasing strength and side
floors at fixed $r$. Indeed the entrance matrix is $I+o(1)$
after scaling the equations. In \eqref{e:fl-row} the omitted
pairs cost $o(1)$ and the retained rows all have weight four.
After inversion the remainder costs $Cr^{-1+2\eps+\delta}$,
as in \lref{st:signal}. This closes the bound for $U_h$.

Centre the original link columns by their means on the cube.
Their cost at $h$ is at most $C_r3^{-(4-\delta)h}$. This
holds first modulo numbers by the matrix bound, then for the
numbers by taking the mean and using bounded forward transport.
Carry two such columns to $3^h\asymp em$ with $3^h\mid em$
and $em/3^h$ large. Both places stay centred. Sum the earlier
joins by \eqref{st:join}. This gives the upper bound.
On these real scalars the reflected pair of the centred
columns is exactly the covariance. By \lref{st:pair} and
\eqref{st:cost} the bare coefficients of a combination cost
at most $Cm^{4+\delta}$ times its pair norm. Adding equations
leaves its physical coefficients fixed. This gives the lower
bound.

For $X$ remove the rows in the unit and in $U_0$ at entrance.
After every packet remove the same rows in the unit and
$U_{h+s}$. For residuals $R_h$ the argument of \eqref{st:fast}
gives
\begin{equation}\label{sf:payments}
 \|R_h\|\le C_r3^{-(5-\delta)h},\qquad
 v_{h+s}-v_h=C_{h+s}^{-1}\mathsf c_{h+s}^{\,4}
                           (\mathcal T R_h),
\end{equation}
where $v_h$ is the cumulative subtraction in the original
columns apart from the unit and $\mathsf c^{\,4}$ selects
the retained rows. Indeed the new rows cost $o(1)\|R_h\|$
by \eqref{e:fl-row}. Removing them leaves a contraction
$r^{-5+\eps}+o(1)\le r^{-5+\delta}$. The increments cost
$C_r3^{-(1-2\delta)h}$. Each fixed increment tends to zero
as the initial side and strength grow. Thus their sum is
$o(1)$, and for $J$ the initial curvature subtraction is
also $o(1)$ by \lref{sf:entrance}.

Choose $H$ a bounded number of packets before the test
distance so $3^H$ divides $em$ and both points are centred
through $H$. Pair the signed difference after all payments
through $H$ with each $F_a$. At $h\le H$ the difference
costs $C_r3^{-(5-\delta)h}$ modulo numbers, by summing
the future payments with ratios $r^{-1+2\delta}$ as in
\eqref{st:fast}. The centred partner costs
$C_r3^{-(4-\delta)h}$. Thus the covariance costs at most
\[
 C_r\left(3^{-(9-2\delta)H}
 +\sum_{h<H}3^{-(9-2\delta)h}e^{-cm/3^h}\right)
 \le C m^{-9+2\delta}
\]
by \eqref{st:join} and bounded forward transport. This includes
the entrance join. Constants drop out of the covariance and
spin divergences integrate to zero against the link partners.
The inverse matrix costs $Cm^{8+2\delta}$. Hence the curvature
part of $v_H$ differs from $w$ by at most $C m^{-1+4\delta}$.

For two tests compare only through the largest packet depth
$h$ with $3^h\le\min(m,m')^{1/2}$. The full carried columns
and $X$ at this depth agree in their rows to
$C_r(1+h)e^{-c\min(m,m')^{1/2}}$ by the first restriction
difference, bounded forward transport and \lref{mk:period}.
On each cube $C_h v_h=\mathsf c_h^{\,4}(X_h)$ for the
unsubtracted column $X_h$. Subtract these two equations
before inverting. The $v_h$ are bounded and either inverse
costs at most $C_r3^{(4+\delta)h}$. The remaining increments
cost $C_r3^{-(1-2\delta)h}$ on each cube. Together with
the two covariance errors this gives \eqref{sf:agreement}.
\end{proof}

\section{A change of grid}\label{sf:grid}

On either path put $\bar u(B)=(\sum_a B_a^{-1})^{-1}$.
For a sufficiently small constant $\alpha>0$ measure at
\[
 m=p3^l,\qquad |l-\alpha \bar u(B)|\le1 .
\]
On these grids the strengths remain comparable with $u$.
Indeed choose $\alpha$ so the increment bound times
$\alpha u+1$ is below $u/4$, with room in the ratio and volume
bounds. This gives each prefix by induction.
Average the solutions of \eqref{sf:fit}
with a smooth partition of unity in $\alpha \bar u(B)$ subordinate
to these intervals. Write $\bar w$ for this average. Solve
\begin{equation}\label{sf:ode}
 (\log B_a)'=2\bar w_a(J)/q^4,\qquad
 H=J-\sum_a\bar w_a(J)F_a .
\end{equation}
Here $H$ is the total variation per cell, modulo numbers.
Fix the reference measurements independently of the spacing,
$n$ and $D$ used below. Fix $C_0>4+4(\log3)/d_*$ and put
$\zeta=\min(1,\alpha\log3/(k C_0))$. Use fixed choices in
\lref{sf:match} with $\delta<\zeta/10$. The drift and
$\alpha$ can be fixed before this choice since only the
insertion estimates require the new packet.

\begin{lemma}\label{sf:map}
On a closed cone of bounded ratios in the interior of the
chosen range and at large minimum, the paths exist in either
direction. Every intermediate map is a diffeomorphism onto
its image with displacement $o(u)$ uniformly. Take $T$ from
the ordinary visible end to the fine end. Take $P$ from a
recipe to the ordinary one at the same spacing, including
the initial shift. Thus the ordinary recipe has $P=1$.

Suppose the visible side $M=n3^h$ has a prefix through $h$
admissible on both cubes $M,3M$ at the packet floors,
$n$ fixed sufficiently large, $h$ large and $\log M\le C_0 u$.
Then on each smooth piece, for some $\eta>0$,
\begin{equation}\label{sf:smallchange}
 \left|\frac{d}{dt}g_M\right|\le C_n M^{-\eta}.
\end{equation}
At the fine end of the double path $g_M$ means $g_{3M}$
of the ordinary start.
\end{lemma}

\begin{proof}
The local choices are independent of $B$. All derivatives
in $B$ fall on smooth weights on compact groups. A switch
derivative is a finite sum of differences. By local finiteness
and \lref{sf:match} the vector field is smooth in $B$ on
each piece with logarithmic speed $o(1)$ uniformly.
In bounded time this keeps the strengths in the larger cone
above $u/2$. The reverse flow gives the inverse.

Use the centred subtractions of \eqref{sf:payments} at $M$.
Let $a_M$ be the curvature part of the cumulative bare
subtraction of $H$ down to a fixed number of packets before
the end. Then
\begin{equation}\label{sf:cancel}
 |a_M|\le C_n\min(M,3^{\alpha \bar u})^{-1/3}.
\end{equation}
Indeed compare the subtractions of $J$ on $M$ with those
on each measuring cube $m$ through $3^j\asymp\min(M,m)^{1/2}$
as in \eqref{sf:agreement}. The tails cost
$C_n3^{-(1-2\delta)j}$ and only $m$ incurs the pair error
$Cm^{-1+4\delta}$. Average in $m$. The subtraction of each
$F_a$ on $M$ is exact already at entrance.

Write $\Delta$ for the difference of ordinary means on
$M,3M$. Use the subtractions from $M$ on both cubes.
By the first period difference in \eqref{st:fast},
\[
 M^4|\Delta H|\le C_n M^{-1+\delta}
                   + C_n M^\delta |a_M|.
\]
Indeed at depth $j$ the signed residual and the original
columns cost $C_r3^{-(5-\delta)j}$ and $C_r3^{-(4-\delta)j}$
modulo numbers. Sum the first differences with $e^{-cM/3^j}$
and use \lref{sf:last} on each cube with its own denominator.
The spin equations have zero means.
Since $\bar u\ge u/k$ the minimum in \eqref{sf:cancel} is at least
$M^\zeta$, and $\delta<\zeta/10$.
Now $g_M'=(M/q)^4\Delta H$ as in Section~\ref{st:sum}.
\end{proof}

\subsection{Two terminal readings}

Set $A_a=40\dim G_a/81$.

\begin{lemma}\label{sf:sharp}
Take two admissible cubes $M=n3^h$ and $\widetilde M=n3^{\tilde h}$
on any of the paths, with four minus signs. Require admissibility
also at triple side through the same depths. Suppose all terminal
strengths $b_a,\tilde b_a$ have bounded ratios. For fixed
sufficiently large $n$,
\begin{equation}\label{sf:ratio}
 g_M-\tilde g_{\widetilde M}
 =\sum_a A_a\log(b_a/\tilde b_a)+O(n^4e^{-cn})+o_n(1)
\end{equation}
as both depths and the least terminal strength tend to infinity.
The first error has constants independent of $n$.
\end{lemma}

\begin{proof}
At each terminal side $N=n,3n$ put $V=N^4$ and subtract
the volume term of \lref{st:last}. The error in its logarithm
is at most $CV\sum_{j\ge0}81^j e^{-c3^jN}$ by \eqref{fw:eps}
and \lref{sf:entrance}. Nonempty lists cost $o_n(1)$ in
relative error by \lref{sf:last}.

Use the tree coordinates of \lref{st:last}. The classical
cost is unchanged by central seam multiplication. Indeed on
a finite cover killing the central holonomies this change is
a gauge. The stationary section repeats by uniqueness and
the classical value divides by the number of copies.
This applies also to the minimum in \eqref{pa:cost}.
Write $I_{a,h}(b)$ for the pure integral of
$\exp(-b\mathsf C_h^a)$ on a small fixed neighbourhood of
the identity tuple in these coordinates, including Haar
measure. Its translates about the other central tuples
have identical integrals.

Freeze the remaining amplitude at those tuples. Equicontinuity,
concentration and the lower bound at one in \lref{sf:last}
give relative error $o_n(1)$. The scalar $g_h$ of
\eqref{fw:reg} at a tuple costs $CV e^{-cN}$ by
\eqref{ind:smoothnorm}, since each ball of radius $N/4$
is gauge equivalent to the trivial field there.
By \eqref{fw:curved} the classical spin kernel at a tuple
is the free periodization with the central actions and
spin signs. Its limit is common to both paths by
\lref{fw:classlim} and Section~\ref{st:first}.
The other spin terms and the long term vanish in the limit
by \eqref{fw:regb}. Thus the logarithm after subtraction is
\[
 \sum_a\log I_{a,h}(b_a)+\log S_N+O(Ve^{-cN})+o_n(1),
\]
where $S_N$ is the sum of the limiting spin integrals at
the tuples. They are nonnegative and the one at identity
is positive. Hence restoring the scalar factors changes
the logarithm by at most $CV e^{-cN}$, uniformly in $S_N$.

In each pure integral replace $\mathsf C_h^a$ by the common
limit $\mathsf C^{*a}$ with relative error $o_n(1)$.
Indeed on the fixed period there is convergence in $C^4$
near one by \tref{ind:run} and \lref{fw:classlim}.
Repeat the section on the lift and sum the derivative tails
over translates. Redistributions cancel in the period sum.
Both costs are comparable to $|y|^2+D(X)^2$ in the notation
of \lref{st:last}, where $D(X)^2=\sum_{i<l}|[X_i,X_l]|^2$.
In higher rank put $y=b^{-1/2}v$, $X=b^{-1/4}w$.
Terms below weighted degree one vanish by the upper bound.
The two rescaled exponents agree up to $o_n(1)$ on compact
sets by Taylor expansion. The integrable majorant of
\lref{st:last} gives the assertion.

In rank one let $E$ be the difference of the costs.
For $X=s\theta$, $|\theta|=1$, Taylor's formula gives
\[
 \|E(0,s\,\cdot)\|_{C^2}\le o_n(1)s^4,\qquad
 \|\partial_y E(0,s\,\cdot)\|_{C^1}\le o_n(1)s^2 .
\]
Indeed the first function of $X$ vanishes through degree
three and the second through degree one. Each angular
derivative supplies a factor $s$ with the space derivative.
On the commuting sphere both functions vanish, as does
the angular gradient of the first, since both costs attain
their minimum there. The distance to this set is at most
$C D(\theta)$ by \lref{st:last}. Expanding also in $y$ gives
\[
 |E(y,X)|\le o_n(1)(D(X)^2+|y|D(X)+|y|^2).
\]
The moment bound at reduced rate now pays the factor $b$
in the difference of exponentials.

For the limiting action the logarithmic derivative of the
pure integral in $b$ is $-p_a(V)+o_n(1)$ by the proof of
\eqref{st:virial} with constant amplitude. Integrate in
$\log b$ over the bounded interval between the two readings.
The $S_N$ cancel at each side. Since
$p_a(V)=(3V-1)\dim G_a/2$, the coefficient
$-p_a(n^4)+p_a((3n)^4)/81$ is $A_a$.
\end{proof}

\subsection{Keeping all strengths in range}

Write $x_a=B_a/d_a$ in this subsection, with the shifted
strengths along a path. Use the maximum norm and put
$\mathbf e=(1,\ldots,1)$. Fix $n=p3^\nu$ and set
$J_i=4D+i$ for an integer $D$.

\begin{lemma}\label{sf:confine}
For every sufficiently small $\epsilon>0$ there is $\rho>0$
such that for every sufficiently large $n$ and then every
$D\ge D_0(n)$ all seeds in \eqref{sf:seeds} admit every
forward iterate. At $T^iB$, throughout the change to the
fine grid in visible units and throughout the inverse single
path from $T^iB$, the prefix through $J_i$ is admissible
on the cubes of sides $n3^{J_i}$ and $3n3^{J_i}$. There
\begin{equation}\label{sf:terminal}
 \left|b_{a,J_i}/d_a-D\right|\le\epsilon D,\qquad
 \left|x_a-(5D+i)\right|\le\epsilon D+C\log(2+i+D).
\end{equation}
\end{lemma}

\begin{proof}
Call a prefix at depth $h\le J=J_i$ in range if at each
$l\le h$ the strengths divided by $d_a$ lie between
$\tfrac12 E_l$ and $2E_l$, where $E_l=D+J-l$.
Take the prefix ratio bound above $9\max_a d_a/d_*$.
At the first step beyond this range of normalized strengths
the bounded increment still gives $E_h/3\le b_{a,h}/d_a\le3E_h$.
Here and below the floors have room for that step.
On such a prefix the drift gives
\begin{equation}\label{sf:back}
 b_{a,l}/d_a=b_{a,h}/d_a+h-l+
                    O(1+\log(E_l/E_h)),\qquad l\le h .
\end{equation}
Indeed sum $\theta^l+1/E_l$ up to $h$, also at a first
exit. The log volume at $l$ is at most
$4\log(3n)+(J-l)\log81$. This fits $C_T b_l$ in range,
and at a first exit by the bounded increment from the preceding
level. Also $\log(n3^J)\le C_0u$ in range. Induction from the
seed gives $|b_{a,h}/d_a-E_h|\le\rho D+O(1)$ through $4D$
since $E_0/E_{4D}=5$.

At depth $h\ge E_h/2$ put $E=E_h$, $y_a=b_{a,h}/(d_a E)$.
Use the cubes with depths $h$ and $h-\lfloor E/4\rfloor$.
At the second depth the normalized values in units $d_a E$
are $y_a+1/4+O(1/E)$ by \eqref{sf:back}.
Suppose the two $g$ values are within $\gamma$ of those
of a reference with corresponding normalized readings within
$\gamma$ of $1,5/4$. The reference uses the same $E,n$
but can have different depths. By \lref{sf:sharp} both
\[
 \sum_a A_a\log y_a,\qquad
 \sum_a A_a\log\big((y_a+1/4)/(5/4)\big)
\]
are $O(\gamma+n^4e^{-cn})+o_n(1)$ as the depths and $E$
grow. At a common zero the weighted mean of $\log y_a$
is zero. Equality in Jensen's inequality for the strictly
convex function $v\mapsto\log(e^v+1/4)$ forces $y_a=1$
for all $a$. Thus on $[1/3,3]^k$ any prescribed accuracy
for $y$ follows by compactness. Choose $\gamma$ small,
then $n$ large, then the lower bound on depths and $E$.

Use the test first with accuracy $1/4$ to fix an upper
bound on $\epsilon$, less than half the resulting $\gamma$.
For accuracy $\epsilon$ take $\rho$ below half the new
$\gamma$ and below $\epsilon/2$. Fix $n$ and then $D$
large for both tests.

Suppose the preceding paths stayed in range.
While the current prefix is in range through $J_i$, compare
both cubes at $h=J_i$ with the seed. At every preceding refinement their depths are
$J_j$ and $J_j-\lfloor D/4\rfloor$. The fine endpoint
identity is exact on both cubes. The sum of the errors of
\eqref{sf:smallchange} is at most
$C_n\sum_{j\ge0}3^{-\eta(3D+j)}$. A partial last path,
including a single path, has the same bound. The seed readings
have errors at most $\rho+O(1/D)$. The test gives the first
bound of \eqref{sf:terminal}. By \eqref{sf:back} the relative
error at every earlier level is at most
$\epsilon D/E_l+C(1+\log(E_l/D))/E_l$. This gives the
second bound and improves the range strictly. The bare path
exists by \lref{sf:map}. Continuity and the margin for the
next step in \lref{sf:entrance} exclude a first exit on it.

Restart the ordinary prefix at the fine end with $J=J_{i+1}$.
The endpoint estimate for $x$ gives
$|x_a-E_0|\le1+\epsilon D+C\log(2+J+D)$.
Through $J/2$ this and \eqref{sf:back} keep the prefix strictly
in range by induction, since $E_h\ge D+J/2$. A first
possible exit $h>J/2$ satisfies $h\ge E_h/2$ and
$1/3\le y_a\le3$. At the fine end of the preceding path use
depths $h-1$ and $h-1-\lfloor E_h/4\rfloor$.
Their $g$ values agree exactly with the new ones by the
endpoint identity. The reference values in the test differ
from $1,5/4$ by at most
\[
 \epsilon D/E_h+C(1+\log(E_h/D))/E_h
\]
by \eqref{sf:back} from the preceding terminal level.
Indeed $(D+J-1)-(h-1)=E_h$.
The first test gives $|y_a-1|<1/4$, precluding exit. At $J$ the seed
comparison again gives the better accuracy $\epsilon$.
Induction proves the lemma.
\end{proof}

\section{Limits along the refinements}\label{sf:limits}

\subsection{Comparison of words}

Fix $n=p3^\nu$ and $D$ as in \lref{sf:confine}. Take seeds
in a compact cube inside $V_D$. At $\ell=p3^i$ use $T^iB$
and the two paths from it. On $Q$ the stop at side $n$ has
depth $i-\nu$, earlier than $J_i$ by $4D+\nu$.
By \eqref{sf:back} the terminal strengths are comparable to
$5D+\nu$ and lie in a fixed compact interval above the floor.
For finite lists use earlier stops as in Section~\ref{st:spin}.
They meet any fixed floors since $C_Td_*/2>\log81$.
The divided estimates of \lref{sf:last} apply.

\begin{lemma}\label{sf:words}
For fixed finite lists of boxes, caps and word lengths,
the comparisons from $T^i B$ to $P^{-1}T^i B$ at $\ell$ and
to $T^{i+1}B$ at $3\ell$ admit invertible filtered field
changes continuous in $B$. They preserve the unit and
intertwine the symmetries of \tref{sf:box}. In unit pair
coordinates the errors in the divided words are
$O(\ell^{-\xi})$ for some $\xi>0$, uniformly on the seed
cube and on compact sets of separate points.
\end{lemma}

\begin{proof}
Centre on $Q$ as in Section~\ref{st:sum}. Use the averaged
pair form of \eqref{st:form} on the invariant real scalars
through four. Choose the displacement $e$ short enough for
both \lref{st:fit} on the full list and \lref{sf:match} with
its original packet. In each case choose the terminal range,
annulus and extra packets of \lref{st:pair} first. Decreasing
$e$ supplies the required floors by \eqref{sf:age}.

Fit $H^\circ$ of \eqref{sf:ode} against the invariant space
in this form. Its basis consists of the unit and the
$F_a^\circ$. The scalar tests agree on every axis. Thus
the unit gives zero mean and the other equations are
\eqref{sf:fit}. The fit is
\[
 Z=\sum_a w_a(H;\ell)F_a^\circ .
\]
It has the single mark estimate of \lref{st:fit}.
Indeed let $Z'$ be the equivariant projection there.
Against every invariant unit partner the pair of $Z-Z'$
is the pair of $H^\circ-Z'$, of size $O(\ell^{-5+\delta})$
by that lemma. Both fits are invariant. Hence
$|Z-Z'|_*\le C\ell^{-5+\delta}$. By \eqref{st:cost} the
correction lifts at cost
$C\ell^{-5+\delta}(\ell/v)^{4+\delta}\le Cv^{-5+\delta}$.

Now $w(F_a;m)=e_a$ on every measuring cube.
By \eqref{sf:agreement}, $\log\ell\le C_0 u$ and
$\bar u\ge u/k$,
\[
 |w(H;\ell)|=|w(J;\ell)-\bar w(J)|
 \le C\ell^{-\zeta/3},\qquad
 |Z|_*\le C\ell^{-4+\delta-\zeta/3}.
\]
The second bound uses \lref{sf:match}. It holds in every
fixed cap four form by \eqref{st:words}. Thus \lref{st:fit}
and \eqref{st:cost} give \eqref{st:two} with
$D(t)=C\ell^{-\xi_0}$, $\xi_0=\zeta/3-\delta>0$.
Keep the measurements in \eqref{sf:ode} fixed. The lifts
can use larger packets and smaller losses for longer lists.

In \eqref{st:local} the dot includes all logarithmic
strength derivatives, with bounded speeds. By \lref{sf:entrance}
the terms within $C_0'\log\ell$ links have the entrance bound
there, including contact with the variation. At larger distances
use the equation lifts of Section~\ref{st:sum}. Its shell sum
and exterior bound give \eqref{st:transport} with error
$O(\ell^{-1+3\delta}+\ell^{-\xi_0})$. Solve the coefficient
equations there and include the determining pairs. Bounded
time gives the same order for the word and Gram errors.
At the visible end integrate the reverse scores as in
\lref{sf:entrance}. At the fine end pull back and project
through each initial cap as in Section~\ref{st:sum}, at cost
$O(\ell^{-1+2\delta})$. The endpoint identities hold for
the denominators too.

Use fixed test positions and a fixed radius in
\eqref{st:local} on the compact set. For each recipe the
finite integrals, inverse pair matrices and solutions on
each path piece are continuous in $B$. Averaging, projection
off earlier grades and positive inverse square roots of the
Gram blocks preserve continuity. The blocks in unit coordinates
are within the stated error of the identity after projection.
This proves the assertion, including invertibility.
\end{proof}

\subsection{Continuous frames}

\begin{proof}[Proof of \tref{sf:box}]
Use the maps of \lref{sf:map}. Write $t_a=B_a/d_a$.
A first application of \lref{sf:confine} gives a radius
$\rho_0$. The corresponding
open cubes for all large integers $D$ cover a convex region
\[
 \Omega=\{\min t_a>L,\quad \max t_a<(1+\sigma)\min t_a\}
\]
for small enough $\sigma>0$ and large $L$. Indeed the interval
\[
 \frac{\max t_a}{5+\rho_0}<D<\frac{\min t_a}{5-\rho_0}
\]
then has length greater than one. Apply the lemma again with
$\epsilon<\sigma/4$ to obtain the radius $\rho$ of the theorem.
Fix $n$ large for both applications and then $L$ so the
interval lies above the first threshold. By \eqref{sf:terminal}, increasing
$D_0$ puts all $V_D$ and all their forward translates inside
$\Omega$. The same interval argument with $\rho$ proves the
ratio assertion. On each cube the growth estimate follows
from \eqref{sf:terminal} along the inverse single path,
since undoing the shift costs $O(1)$.

On any compact subset of $\Omega$ finitely many compact
cubes of the first application suffice. Take the largest
terminal bounds and the earliest required stops for this
finite family. Thus \lref{sf:words} holds there with common
choices. Both the starts $P^{-1}T^iB$ and the spacing are
independent of $D$.

For each cap prescribe a continuous family of averaged
pair forms on $Q$. Locally one sufficiently short fixed
displacement works for all large $i$. Combine these forms
by a locally finite partition of unity on $\Omega$. On a
compact set only finitely many tests enter. They lie on the
mesh for large $i$ and are uniformly equivalent on common
subspaces by \eqref{st:words}. Use for each grade the
orthogonal complement of the earlier grades in its own
cap form. A continuous reference frame is obtained by
projecting a fixed equivariant splitting onto this complement
and taking the positive inverse square root of its Gram
matrix in a fixed invariant metric. These operations commute
also with the antilinear actions. The unit has norm one.

Exhaust $\Omega$ by nested compact convex sets $K_j$ with
interiors covering it. Exhaust at the same time the grades,
boxes, word lengths and compact sets of separate points.
Include all active pair tests on $K_j$. Transport an adapted
frame from one ordinary grid to the next by \lref{sf:words}.
Project the images off the earlier grades and normalize in
the prescribed forms. By the Gram estimates this costs the
same order on each finite list. These operations give
continuous isometries on the grades.

At step $i$ use stage $j(i)$ increasing to infinity by
increments of at most one, slowly enough that the error
through this stage is at most $i^{-2}$ and all its frames
exist at both ends. Include mesh interpolation in local spin
frames, whose error is $O(1/\ell)$ by Section~\ref{st:read}.
Start with reference frames. When $K_j$ increases, extend the
old unitary matrices relative to the reference frames by
composition with nearest point projection onto $K_j$.
Start new grades in the reference frames. Use the single path at each
cutoff to transfer the ordinary frames to every recipe, with
the same error bound. Unused grades can be completed by the
fixed splitting. Extend the finite changes in bare coordinates
outside the current compact set by its nearest point projection.

The errors sum on each fixed list. The ordinary tensors
therefore converge locally uniformly in continuous frames,
and the other recipes have the same limits. In particular
two choices of $D$ give identical tensors on the overlap.
The auxiliary cube for $D'$ is simply $3^{4(D'-D)}$ times
the one for $D$ in these units. This proves convergence also
for seeds tending to a point of the domain. The determining forms remain definite.
The projected mesh differences of Section~\ref{st:read} are
bounded in these coordinates. Each subsequential limit gives
the distributional derivative off the diagonals by summation
by parts. The pairs determine its matrix uniquely. Iterating
gives continuous derivatives of every order. Positivity for
a minus sign follows from \lref{st:lower}, \lref{sf:last}
and the empty word comparison.

\paragraph{Change of unit.}
The ordinary start for $TB$ at $\ell$ is the one for $B$
at $3\ell$. In the latter units the lattice box for $x$ is
$x/3$. Dividing by the integral on $Q/3$ to the power $|x|$
gives \eqref{sf:scale} exactly at the cutoff in the same
bare fields. The two frame norms on these fields are uniformly
equivalent on each finite list by \eqref{st:words} in both
units and positivity of the divisors.

To compare frames take mixed pairs on the common lattice.
The two comparisons follow the same path of strengths.
For centring $H$ the means differ by
$(q/\ell)^4g_\ell'=O(\ell^{-4-\eta})$ by \eqref{sf:smallchange}.
In
\eqref{st:local} this constant times a column projects to
itself. Summing over the ball costs $O(\ell^{-\eta})$.
Thus the proof of \eqref{st:transport} applies with either
centring and the respective projections at the two points.
The other column is a bounded spectator in either norm.
The endpoint projection estimates apply to mixed pairs by
the same expansion in residuals.

At stage $j$ include the tests for both units through
$j+1$, so adjacent stages are covered. Take the local radii
below a quarter of the clearances in both units. Include
the finitely many extra bounds in the choice of $j(i)$. The mixed pairs then converge
locally uniformly. Pairing the two frames against the same
determining partners and inverting the Gram matrix gives
the asserted continuous identification, with bounded inverse
on each compact set. Iteration gives the rule on every orbit.

For one factor with a recipe of Part III,
$p3^i/L(P^{-1}T^iB)$ tends to the size of \tref{st:length}
by bracketing the limiting $g$ on its strictly monotone branch,
above the calibration interval by \eqref{st:barrier} for large $D$.

\paragraph{Small cubes.}
For fixed $j$ and large $i$ stop on $3^{-j}Q$ at depth
$i-\nu-j$. By \eqref{sf:back} the strengths there are
comparable to $1+j$, uniformly on each compact set of seeds.
Apply \lref{sf:last} there and on $3^{1-j}Q$ at the same
depth. In the limit the difference of their logarithms
with multiplier $-1/81$ is
\[
 \sum_a A_a\log(1+j)
 +\tfrac{80}{81}\#\{a:G_a\simeq\SU(2)\}\log\log(2+j)+O(1).
\]
Sum with the geometric weights of \eqref{st:iterate}.
The factor $81/80$ gives the two exponents in \tref{sf:box}.
\end{proof}

\end{document}